\documentclass[10pt,reqno]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools,latexsym}
\usepackage{booktabs,longtable,array,calc,etoolbox}

\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\UseMicrotypeSet[protrusion]{basicmath}
\usepackage[margin=0.9in]{geometry}
\usepackage{xurl}

\definecolor{webgreen}{rgb}{0,.42,0}
\definecolor{webbrown}{rgb}{.52,0,0}
\definecolor{webblue}{rgb}{0,0,.65}

\usepackage[colorlinks=true,
  linkcolor=webgreen,
  filecolor=webbrown,
  citecolor=webgreen,
  urlcolor=webblue,
  hypertexnames=false]{hyperref}

\providecommand{\tightlist}{%
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\DeclareRobustCommand{\dotbrk}{\hspace{0pt}}

\title{Distinction Observable Theory (Part~I):\\Operational Observer Contract, Relational Pullback,\\and the Finite Octahedral Core}

\author{Igor M. Zhuk\\
Independent Researcher\\
\href{mailto:igor.m.zhuk@gmail.com}{\texttt{igor.m.zhuk@gmail.com}} \quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0009-0003-1670-8388}{\texttt{0009-0003-1670-8388}}}

\date{December 2, 2026}

\begin{document}

\maketitle

\begin{abstract}
This monograph (Part~I of \emph{Distinction Observable Theory}, edition \texttt{v4.0.1}) develops a deductive mathematical framework in which the operational conditions of an act of distinction precede the choice of a ready-made state space or coordinate chart. Starting from a typed operational observer contract $\Gamma = (X, R, q, \mathrm{rec})$ with $\mathcal{O} \notin X$ that strictly separates passive reading maps $q \colon X \to Y$ from partial state transitions $T \colon X \rightharpoonup X$, nine chapters construct the finite combinatorial, algebraic, and cohomological core across $57$ proved statements accompanied by explicit finite counterexamples whenever a hypothesis is dropped. Two independent binary questions generate the four-state comparison scene $S_4 = \mathbb{F}_2^2$ with invertible reference recovery; partial transitions embed into the dagger category $\mathbf{Rel}$ with quantifier adjunction $\exists_R \dashv \forall_R$, Beck--Chevalley base change, and cross-regime holonomy $H_3 = \mathrm{swap}^\kappa$ ($\kappa = x_0 \oplus c_0 \oplus b_0$); preserving all future distinctions yields a Galois connection and the minimal Moore--Myhill--Nerode state quotient; executor feedback introduces a three-component operational cost ledger $(Z_D, Z_C, Z_F)$ and the $[6,3,3]_2$ shortened Hamming code on the octahedron; cancellation without cyclic wrap-around forces free abelian chains over $\mathbb{Z}$; six balanced questions on $S_4$ assemble into the octahedral shell $K_{2,2,2} = O_6$ while the Rank-$4$ antipodal quotient realizes the Fano plane $\mathrm{PG}(2,2)$ with automorphism group $\mathrm{GL}_3(\mathbb{F}_2)$ of order $168$; additive and divisor lattices single out the equilibrium window $N \in \{10, 12, 14\}$ and Ljunggren's Diophantine square $121$; oracle-free sliding windows connect Kronecker's Hankel rank criterion to $20$ families of Total-Collapse Primes over $\mathbb{F}_p$; and pairwise compatible local sections on the checkerboard nerve $\mathcal{N}(O_6)$ exhibit the cohomological gluing obstruction $H^1(\mathcal{N}(O_6); \mathbb{F}_2) \cong \mathbb{F}_2^3$. Every finite-domain theorem is paired with a single-threaded \texttt{Julia} verification suite (\texttt{23/23} gates in exact integer, rational, and modular arithmetic with zero floating-point operations).
\end{abstract}



\noindent\textbf{Companion Repository and Exact Arithmetic Verification:} Full bilingual edition (\texttt{v4.0.1}) and zero-float \texttt{Julia} verification suites (\texttt{23/23} gates for Part~I; \texttt{38/38} gates for Part~II) are archived at \href{https://github.com/Nondual-Observer/DOTheory}{\texttt{https://github.com/Nondual-Observer/DOTheory}} and Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.23481643}{\texttt{10.5281/zenodo.23481643}}.

\newpage
\tableofcontents

\clearpage
\section{Preface and Methodological Overview of Part I}\label{preface-and-methodological-overview-of-part-i}

This book comprises an Introduction, nine chapters, and a consolidated Appendix (\texttt{GR}, \texttt{VP}, \texttt{AD}). Edition \texttt{v4.\dotbrk{}0} organizes the exposition around two constructive engines (see \texttt{../\dotbrk{}../\dotbrk{}00\_\dotbrk{}Methodology/\dotbrk{}README.\dotbrk{}md}): the five-beat shift of the observer window (\(\Pi_k \to \Pi_{k+1}\)) whenever an admissible continuation \(T\) splits a shadow witness pair \((s, t) \in \ker m_{\mathrm{acc}}\), and the three-regime solution-count classification \(|\mathcal{R}| \in \{1,\, >1,\, 0\}\) (forced canonical invariant / gauge freedom of frame / boundary obstruction forcing the next tier of structure). Immediately beneath the heading of each of the \texttt{57} formal statements (\texttt{Theorems}, \texttt{Lemmas}, \texttt{Propositions}), \texttt{*Classical foundation.*} and \texttt{*Contribution of this book:*} are explicitly separated, and Appendix \texttt{VP} (\texttt{Section II.\dotbrk{}3}) provides an article-by-article certification registry across the five epistemic statuses together with an academic bibliography of classical primary sources. All \texttt{23} gates of the single-threaded verifier \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} (\texttt{19} mathematical chapter gates and \texttt{4} system/text integrity gates) pass in exact integer, rational, and modular arithmetic without floating-point approximations.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Introduction to the Book. From the Mathematical Object to Distinction and the Observer's Position}\label{introduction-to-the-book.-from-the-mathematical-object-to-distinction-and-the-observers-position}

Place a sphere, a cylinder, and a cone of the same diameter behind a screen and look at them from above. You will see three identical circles. Nothing in the objects themselves has changed---what has changed is only which question you are permitted to ask them. This book begins with precisely that question: what must be given to an observer in order to distinguish one thing from another at all, and not confuse them at the next step?

Below we walk through three entry points into mathematics---through a ready-made object, through a frame of reference, and through the conditions of distinction---and show why the third entry point leads to its own ladder of mathematical languages. This essay opens the entire three-volume corpus of \textbf{Distinction Observable Theory (DOT)} and precedes the first formal theorem: using examples and engineering diagrams, it explains \emph{why} such a shift of perspective is needed and which habitual conflations of concepts it untangles.

This Introduction defines the scope of questions and the direction of reading, but in no line does it substitute for rigorous proofs. Throughout all subsequent chapters of the book, four levels of statement are distinguished: \textbf{definition} (how the introduced concept is constructed), \textbf{adopted condition} (under what explicitly stated rules the scene is considered), \textbf{proved consequence} (what necessarily follows from the premises, accompanied for claimed necessary conditions by an explicit finite counterexample showing how dropping that condition alters the conclusion), and \textbf{accompanying historical-philosophical parallel} (which helps reveal the affinity of questions across different eras, but never enters the premises of any mathematical deduction).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Part I. Three Entry Points into Mathematics: Ready-Made Object, Frame of Reference, and Conditions of Distinction}\label{part-i.-three-entry-points-into-mathematics-ready-made-object-frame-of-reference-and-conditions-of-distinction}

\subsubsection{1. The Familiar Entry Point: Mathematics of a Ready-Made Object}\label{the-familiar-entry-point-mathematics-of-a-ready-made-object}

Open almost any classical textbook on algebra, geometry, or analysis, and you will encounter the same established way of posing a problem. The opening sentence immediately places an \textbf{already singled-out object} on the table: \emph{``Let a set of points be given\ldots,''} \emph{``Let a group of transformations be specified\ldots,''} \emph{``Consider a smooth space and a function on it\ldots{}''}

From the moment the object is declared, the researcher's task is clear: determine its internal properties, find its symmetries, classify admissible operations, and establish what remains invariant under transformations. Meanwhile, the question of \textbf{how this object was singled out from the background, relative to what reference its features were noticed, and what trace must be retained so as not to confuse it at the next step} remains outside the problem statement. To prove a theorem about a finite group or a right triangle, a mathematician does not need to describe the anatomy of their own eye, the lighting of the room, or a logbook of laboratory measurements.

In this bracketing-out of the circumstances of observation lies the immense liberating power of the classical object-centered approach. By abstracting away from the contingencies of who first noticed a structure and how, mathematics makes its conclusions portable: a proved theorem holds for every object of the declared class and is verifiable by any reader. Note immediately that the word ``object'' in this approach does not mean an immobile stone---the subject of study may equally well be a process, a wave, an algorithm, a relation, or an entire category. What is at issue is specifically the \textbf{order in which the question is posed}: the object and its elements are treated as already distinguished before the first line of reasoning begins.

Yet what happens when the very possibility of singling out an object, not losing it under a change of viewpoint, and relying on it in the next action ceases to be self-evident?

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{2. The Second Entry Point: Frame of Reference, Multi-View Projection Drawing, and Dependence on the Medium of Description}\label{the-second-entry-point-frame-of-reference-multi-view-projection-drawing-and-dependence-on-the-medium-of-description}

Let us take one step back from the ``object in itself'' to the \textbf{manner of its presentation}---a step familiar to every engineer, surveyor, and cartographer.

Imagine a drafting table and three idealized solids of revolution behind a screen: a \textbf{sphere}, a \textbf{right circular cylinder}, and a \textbf{right circular cone} of common diameter \(D\), placed upright so that the axes of the cylinder and cone point strictly along the line of sight of an overhead window. Suppose only a single viewing window from above at a known scale---the plan view---is open to us. In all three cases we will see in that window \textbf{one and the same circle of diameter \(D\)}.

{\fontsize{7.64pt}{9.02pt}\selectfont\begin{verbatim}
   Diagram 1 (Illustrative mini-scene of projective reading, not a state-transition graph):
   Three distinct solids of common diameter D read from above and upon adding a shared side view

        Hidden solids               Window 1: top view only         Window 2: orthogonal side view
   +---------------------+        +-------------------------+     +------------------------------+
   |  1) Sphere (diam D) | -----> |          ( o )          |     |    ( o )   +     ( o )       |
   |  2) Cylinder (upr.) | -----> |          ( o )          |     |    ( o )   +     [ = ]       |
   |  3) Cone (upright)  | -----> |          ( o )          |     |    ( o )   +     / A \       |
   +---------------------+        +-------------------------+     +------------------------------+
                                   In the first window all three   A shared side view across the axis
                                   yield the same circle of diam D separates all three classes of solids
\end{verbatim}}

\textbf{Reader's caption to \texttt{Diagram 1}:} the three solids on the left represent three test specimens of common diameter \(D\); Window 1 reads the orthogonal plan along the vertical axis, while Window 2 adds a shared side view perpendicular to the vertical axis of the cylinder and cone; the arrows denote the operation of reading a silhouette, not a physical transformation of a spatial solid into a flat figure.

Before us is a simple yet instructive situation. Nobody altered the solids themselves, and nobody violated the laws of logic. Yet the sufficiency of the window depends entirely on what question and what subsequent action we pose:

\begin{itemize}
\tightlist
\item
  suppose a horizontal circular ring of inner diameter \(D_{\text{ring}}\) is placed beneath the solid with no obstacles below it, and the part is lowered strictly vertically along the window axis without tilting (leaving the boundary case of exact contact \(D_{\text{ring}} = D\) to a separate clearance convention). Then for \(D_{\text{ring}} > D\) each of the three solids will pass through the ring, while for \(D_{\text{ring}} < D\) none of the three will pass---\textbf{together with the specified scale and these stated conditions, a single top view is completely sufficient};
\item
  however, if we are required to distinguish the three shape classes themselves, the top circle alone no longer suffices: as soon as we open a second, \textbf{shared side view perpendicular to the vertical axis}, the silhouette splits into a circle, a rectangle, and an isosceles triangle. The same difference is vividly illustrated by an idealized mechanical model in which the part is tipped by \texttt{90\ensuremath{^\circ}} onto its lateral surface on a rigid horizontal plane and rolls without slipping under a small push: the sphere rolls in the chosen direction, the cylinder rolls straight across its generator, and the cone traces an arc around its fixed apex. Three objects that coincided in the first reading window diverge under a change of viewpoint and testing regime.
\end{itemize}

In exactly the same way, \textbf{choosing a frame of reference and a standard unit} operates in surveying and everyday measurement. When an ancient surveyor stretched a rope with twelve equidistant knots into a triangle with sides \texttt{3}, \texttt{4}, and \texttt{5}, two distinct tasks were combined: \emph{laying off the chosen unit along the ground} (which depends on which rope was adopted as the unit of measurement) and \emph{the stable ratio of sides}, which yields a right angle regardless of step length. If we shift the zero point of a thermometer or an altitude scale, the numerical readings of all points shift, yet their mutual differences are preserved---under one indispensable condition: we must remember \textbf{relative to which zero and which unit} each number was recorded. If readings in degrees Celsius and Fahrenheit are dumped into a single table with the scale labels erased, the accurately recorded numbers lose their meaning.

\begin{quote}
\textbf{Historical excursus: how twentieth-century mathematics brought dependence on medium and viewpoint inside the formalism} \emph{(the survey box below may be skipped on a first reading by proceeding directly to \texttt{\S{}3})}

In the twentieth century, pure mathematics itself---long before any discussion of DOT and not at all for the sake of ``psychology of consciousness''---discovered rigorous ways to incorporate dependence on the ambient medium and viewpoint directly into the mathematical apparatus. Let us name the principal interlocutors along this path while immediately drawing clear boundaries:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The intuitionistic gesture of L. E. J. Brouwer (\texttt{1948--1949}).} Brouwer observed that even natural counting rests on an earlier event---the splitting of a lived moment into a retained trace of the past and a new ``now'' (\emph{two-ity}). He refused to treat infinite totalities as ready-made prior to an act of construction. In Brouwer, however, the source of construction was the internal flow of time of an individual subject, whereas we require a language of verifiable relations and protocols that does not depend on the introspection of an individual person.
\item
  \textbf{Arrows instead of isolated things (S. Eilenberg and S. Mac Lane, \texttt{1945}) and the gluing of local views (A. Grothendieck, M. Artin, and J.-L. Verdier, \emph{SGA 4}, \texttt{1963--1973}).} Category theory showed that a mathematical object is recognized not by the ``internal substance of its points,'' but by the admissible maps (arrows) relating it to other objects and how those arrows compose. In algebraic geometry, Grothendieck's school went further: instead of a single all-seeing survey of a space, the foreground was taken by a system of local patches, rules for restricting data to smaller regions, and conditions under which pieces agreeing on overlaps glue into a coherent whole (\emph{sheaves} and \emph{topoi}). Grothendieck was solving geometric and cohomological problems rather than building a theory of the observer---yet he created a precise language of local presentations and compatibility checks.
\item
  \textbf{The medium of description as a subject of logic (F. W. Lawvere and M. Tierney) and the local mathematics of John Lane Bell (\texttt{1986--1988}).} Lawvere and Tierney discovered that passing to the study of all objects \emph{relative to a chosen base} (a slice category over a base) changes perspective in a completely rigorous way: a variable quantity depending on a base parameter behaves inside the new medium as a single unified object, and the medium itself determines the internal logic of admissible judgments. J. L. Bell showed that mathematics can operate across many local ``universes''---topoi---rather than a single absolute one. DOT accepts this lesson, but asks a question one step earlier: who chooses \emph{which} of them to work in, and by what rule? Choosing a medium of description is already an act of distinction, and we will record its conditions explicitly.
\end{enumerate}

\begin{quote}
\textbf{For the specialist: namesakes J. L. Bell and J. S. Bell, and local topoi.} The Canadian logician and philosopher of mathematics \textbf{John Lane Bell} is \textbf{not} \textbf{John Stewart Bell}, the author of the correlation inequalities we will meet in Book II. On the basis of topos theory, J. L. Bell formulated a clear picture of \textbf{local mathematics}: instead of a single ``absolute universe of sets,'' a mathematician works across a multitude of local frameworks, and when translating a statement from one framework to another one must carefully check which part of the logic is preserved and which is lost.\\
At the same time, choosing a ready-made topos in J. L. Bell is not yet the \emph{act of distinction} itself: the ambient medium there is already given as a whole. To outline the direction of our comparison right away (without attributing any specific numerical threshold to Bell's own texts and without contesting topos theory), let us note two distinctions on our own simple models: first, in our illustrative threshold model of proximity on a ruler (where marks within \texttt{1} cm are called ``close''), the point \texttt{0} is close to \texttt{0.\dotbrk{}6} cm, \texttt{0.\dotbrk{}6} cm is close to \texttt{1.\dotbrk{}2} cm, yet the outer marks \texttt{0} and \texttt{1.\dotbrk{}2} cm are \textbf{not} close to each other---approximate threshold proximity is non-transitive, whereas an exact question always cuts its domain into disjoint classes without blurred edges (all of \textbf{Book I} is built from such exact cuts, while continuous tolerances and smooth infinitesimals are introduced separately and explicitly only in \textbf{Book II}); second, the geometric inclusion of a piece inside a single object must not be confused with the combination of two subsystems in which their possible states multiply or couple across a shared regime (two two-way toggle switches on a panel yield \texttt{2 \ensuremath{\times} 2 = 4} combined positions, not a simple sum of pieces).
\end{quote}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{3}
\tightlist
\item
  \textbf{Observing systems (H. von Foerster, \texttt{1976--1979}), the view from within a model (O. E. R\"ossler, \texttt{1994--1998}), and the mark of distinction (G. Spencer-Brown, \texttt{1969}).} Beyond pure geometry, second-order cybernetics and the calculus of indications raised the question of the very act of drawing a boundary. Von Foerster proposed viewing stable objects as repeatable eigenstates of a recursive coordination loop, while R\"ossler in his \emph{endophysics} program contrasted the complete external description of a model world with the interface accessible to a subsystem living inside that world. Finally, George Spencer-Brown in \emph{Laws of Form} began directly with the injunction ``draw a distinction'' and a single unindexed corner-mark that simultaneously denotes \emph{naming the marked side} and \emph{crossing the boundary}.\\
  Why not stop at one of these three schemes? Tiny examples immediately reveal three precise obstacles:

  \begin{itemize}
  \tightlist
  \item
    \emph{Stability need not be a frozen point:} if a metronome ticks steadily ``left --- right --- left --- right,'' the switching step on the two extreme positions has \textbf{no fixed point at all}, yet the switching rhythm itself is completely stable and perfectly observable. Thus the stability of a scene rests not on a frozen state, but on preserving the rules of reading and transition.
  \item
    \emph{The view from within a model starts too late for our purpose:} to single out an observer as a subsystem inside a model world, that world with its states and laws must already be constructed in advance; we are interested in an earlier question---how the sides and the conditions of their distinction are introduced in the first place.
  \item
    \emph{The operation of reading must not be fused into a single symbol with the operation of switching:} look at an ordinary wall light switch. If you \textbf{look twice in a row} at the switch without touching it (\texttt{repeated reading}), you receive the same answer ``on'' twice, and the lamp does not even flicker. But if you \textbf{press the switch twice} (\texttt{repeated transition action}), the light in the room actually turns off and turns back on. In an address-free calculus of a single mark, naming and crossing the boundary are fused into one symbol; in DOT, reading an answer and taking an actual step across states have distinct types and are never conflated.
  \end{itemize}
\end{enumerate}
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{3. The Third Entry Point---the Turn of DOT: From the Conditions of Distinction and the Observer's Position to the Ladder of Mathematical Languages}\label{the-third-entry-pointthe-turn-of-dot-from-the-conditions-of-distinction-and-the-observers-position-to-the-ladder-of-mathematical-languages}

Let us now compare all three perspectives on a single simple diagram:

{\fontsize{7.03pt}{8.3pt}\selectfont\begin{verbatim}
   Diagram 2 (Conceptual map of the three entry points into mathematical description, not a state graph):

   [1. FROM READY-MADE OBJECT]       [2. FROM FRAME & MEDIUM]            [3. FROM DISTINCTION & OBSERVER (DOT)]
   The object and its elements       The object is given through a       The initial question is posed earlier:
   are treated as already singled    chosen viewpoint, standard,         under what conditions is it possible
   out before the problem begins.    projection, or local medium.        to draw a distinction, retain its trace,
   Question: "What are the           Question: "How does the record      and legitimately take the next step?
   properties of this structure?"    transform under change of base?"    How do the languages of description
                                                                         grow step by step from these conditions?
\end{verbatim}}

\textbf{Reader's caption to \texttt{Diagram 2}:} the three columns compare three levels of posing the initial question in mathematics, not three states of any system and not three sequential steps in time.

These three entry points \textbf{do not cancel or destroy one another}. Distinction Observable Theory uses the full rigor of ordinary mathematical proof and does not declare classical mathematics ``wrong.'' Its own design is different: \textbf{to place at the very beginning neither a ready-made thing nor even a ready-made coordinate grid, but the minimal conditions under which an act of distinguishing two interacting sides is possible at all, leaves a retainable trace, and allows work to continue}.

As soon as we start from this point and forbid ourselves from smuggling ready-made numbers, coordinate axes, or a continuous space into the problem, the central theme of the book opens up. DOT does not attempt to ``deduce all theorems of world mathematics out of nothing.'' \textbf{As the questions grow more complex, we will derive which structures are sufficient for the chosen tasks and which additional operational requirements make a given mathematical language necessary; where multiple formal realizations are possible for a single task, we will exhibit them and their equivalence conditions explicitly:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  As long as there is only \textbf{a single two-sided cut} (``this way'' or ``that way'' by an explicit test rule), there is not yet a zero, a one, or addition---to hold the boundary itself, a \textbf{partition of the domain into two non-empty classes}, invariant under relabeling of the two tags, is sufficient.
\item
  When \textbf{two independent two-sided questions} (for instance, about a specimen and a reference comparison regime) are addressed to the same scene and their joint completeness is required, a \textbf{four-state polar cell} is born, together with a derived question of agreement or disagreement between the sides and a law of \textbf{invertible recovery} of one side from the comparison result and the retained reference.
\item
  When a single reading is followed by a \textbf{chain of admissible actions} (some of which may be blocked in a given position), the task of not losing future answers leads to \textbf{partial transitions, minimal sufficient memory, and the behavioral quotient system} \emph{(while a partial transition can equivalently be written as a total map if an absorbing rejection state is explicitly adjoined---the choice between these representations is governed by the adopted typing contract)}.
\item
  When \textbf{mutual cancellation of opposite contributions} must be accounted for, idempotent Boolean union (``or'') no longer suffices: it cannot cancel opposites, so \textbf{sign and additive balance} are introduced \emph{(for cyclic cancellation modulo \texttt{3}, \(\mathbb{Z}_3 = \{-1, 0, +1\}\) suffices, and for projective rays in Chapter \texttt{I.\dotbrk{}6}, the finite field \(\mathbb{F}_3\); however, when signed contributions must be summed across an arbitrary finite number of places without cyclic wrap-around \(1 + 1 \equiv -1\) and without imposing extraneous relations between places, the universal choice in Chapter \texttt{I.\dotbrk{}5} is the free abelian group \(\mathbb{Z}[X]\) over the ring of integers \(\mathbb{Z}\))}.
\item
  When the admissible questions themselves and the ways of gluing them are investigated on finite carriers under explicitly stated symmetry and incidence conditions, the finite architecture of \textbf{Book I} unfolds: \textbf{graphs under different edge predicates on the same vertices, the six-vertex octahedron of balanced questions of the four-state scene, the seven-point Fano plane, finite fields, divisor lattices, modular residue arithmetic, and the cohomological gluing obstruction}---entirely without relying on the real line.
\item
  Finally, when the hidden part of the state returns to the visible window with a delay, and additional requirements of continuous continuation and local phase gluing are imposed between discrete ticks, \textbf{Book II} introduces---with a complete list of new axioms---\textbf{linear memory spaces, real numbers, quarter-turn operators, cochains and holonomy on graphs, nonassociative sign tables, and quantum measurement instruments}.
\end{enumerate}

Before crossing the threshold of Chapter I.1 and writing down the first formal definition, let us learn to see the anatomy of the act of distinction itself and the place of the observer within it---directly through living examples of ordinary experience.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Part II. Anatomy of Distinction and the Place of the Observer: Four Illustrative Scenes}\label{part-ii.-anatomy-of-distinction-and-the-place-of-the-observer-four-illustrative-scenes}

\subsubsection{1. You Are Already Inside Distinction---and Where the Boundary of Formalization Lies}\label{you-are-already-inside-distinctionand-where-the-boundary-of-formalization-lies}

Let us begin without mysticism from what is happening at this very second. You are reading this line. That means distinction is already in full swing: the dark contour of each letter is separated from the light field of the page, one word is separated from its neighbor, and the meaning of the phrase just read is compared with the preceding one. We do not need to invent an artificial world ``prior to all experience'' in order to meet distinction---we use it continuously, like breathing.

When discussing the observer, two meanings must be kept distinct. Whenever the words ``observer'' or ``consciousness'' are spoken in conversation, two completely different things are easily lumped together. Let us separate them at the threshold and never conflate them again:

\begin{itemize}
\tightlist
\item
  \textbf{First---living subjective experience (\emph{qualia}) and the inner experience of a subject:} \emph{what it is like from within} to see a saturated red color, taste water, or feel pain. Many people experience a certain continuity of their inner perspective across age-related changes of body, habits, knowledge, and worldview. \textbf{However, subjective experience and its philosophical interpretations are not proved by the examples of this book: DOT in principle does NOT turn this side into a mathematical object and does not place it inside its mathematical core.} Any attempt to declare a formula on paper to be ``the feeling of red itself'' would be a substitution of the subject matter.
\item
  \textbf{Second---the working structural instrument of distinction, correlation, and trace retention:} that by virtue of which we parse a signal: \textbf{distinguish} one letter from another, \textbf{compare} a part against a standard, \textbf{notice} a change of regime, and \textbf{retain} the outcome in memory for the next step. An operational apparatus consisting of relations, access boundaries, actions, and memory admits mathematical formalization and constitutes the subject of DOT.
\end{itemize}

The easiest way to see how available distinctions depend on the mode of reading is through a brief everyday scene involving one and the same signal.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{2. Scene One: One and the Same Film Recording Before Two Viewers}\label{scene-one-one-and-the-same-film-recording-before-two-viewers}

Imagine two viewers sitting side by side before the same screen, watching under identical image and sound conditions the same recording of an intense conversation in a rare language: the first viewer speaks the language fluently, while the second knows not a single word of it.

Let us examine what they strictly share and where the divide lies:

\begin{itemize}
\tightlist
\item
  the light and sound stream is \textbf{one and the same}: the screen glows identically, and the speakers send the exact same acoustic wave into the room;
\item
  the second viewer is neither blind nor deaf: they clearly distinguish the actors' faces and gestures, pauses, rises and falls of intonation, and even recurring proper names;
\item
  yet \textbf{the lexical-semantic channel of distinguishing utterances is closed to them}: two sentences of opposite meaning in the unfamiliar language merge under that question into an indistinguishable speech stream, whereas for the first viewer in the very same recording they are sharply separated.
\end{itemize}

This scene immediately frees us from the habit of thinking that all distinctions reside in things like ready-made stickers independent of the testing protocol. The set of accessible distinctions is determined by the encounter of the tested stream with the chosen question and the configured mode of reading.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{3. Scene Two: Room, Camera, and Mirror---Separating the Role of the Observer from Instrument States}\label{scene-two-room-camera-and-mirrorseparating-the-role-of-the-observer-from-instrument-states}

As soon as the word ``observer'' is uttered, a natural question arises: how does the operation of observation itself relate to the physical device of the instrument, which after all can also be seen in a mirror or included in a model? To prevent \textbf{role confusion} (without declaring self-representation impossible), let us consider an example with a camera and a mirror.

Take an ordinary photograph of a room. The photograph shows a desk, a window, and a section of wall. The camera itself is not in the picture---and yet the method of photography participates in organizing the frame: it sets the viewpoint, perspective, and boundaries of what falls inside the rectangle of the photograph versus what remains outside its edges (for example, a desk lamp behind the photographer's back is not visible in the frame, even though the desk is lit by its light).

Now place a \textbf{mirror} on the desk in the room so that the camera on its tripod is reflected in it, and take a new photograph (or photograph yourself in the mirror). The mirror and the self-portrait vividly show that \textbf{partial self-representation is entirely possible}---and in exactly the same way, in a finite mathematical model of four states \(X = \{(d, m) \mid d, m \in \{0, 1\}\}\), an instrument can have an internal cell of its own memory \(m\), read it via the question \(q(d, m) = m\), and toggle it via the step \(T(d, m) = (d, 1 - m)\).

{\fontsize{7.16pt}{8.45pt}\selectfont\begin{verbatim}
   Diagram 3 (Illustrative mini-scene "Room, active shooting position, and mirror", not a state graph):

      Role of conducting the shot in contract (O)     Resulting frame (domain X of current photograph)
     +--------------------------------+            +---------------------------------------------+
     |  Rule of viewpoint, exposure,  |  shooting  |  Desk, window, wall                         |
     |  frame bounds, and protocol    | ---------> |     +-------------------------------+       |
     |  for comparing photographs     |            |     | Mirror on desk:               |       |
     +--------------------------------+            |     |   [image of camera body]      |       |
        ^                                          |     +-------------------------------+       |
        | Distinguished by role in contract        +---------------------------------------------+
        +- from an image detail inside X             The camera reflected in the mirror belongs to X,
                                                     but is not identical to the whole operation of obtaining X
\end{verbatim}}

\textbf{Reader's caption to \texttt{Diagram 3}:} the horizontal arrow denotes the operation of obtaining a photograph according to the chosen shooting rule, while the return note emphasizes the distinction in role between the overall operation of specifying the experiment and a depicted detail inside the frame.

Let us look closely at what this comparison shows:

\begin{itemize}
\tightlist
\item
  the camera reflected in the mirror (or the memory bit \(m\) inside the state \((d, m)\)) is \textbf{an element or component of the carrier \(X\) under consideration}; if you cover the mirror with your palm on the printed photograph, the rest of the room picture does not vanish;
\item
  whereas the organization of the experiment itself---the choice of question, admissible steps, and before/after comparison---operates in a different role. If a second photographer stands in the doorway and photographs the entire room from the side together with the first camera and its internal components, the former instrument will enter the extended model \(X'\) in its entirety, but now within the framework of a \textbf{new, extended observation contract}.
\end{itemize}

The same shift of role is easy to notice across three beats of ordinary reasoning:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  You look at a desk and distinguish it from the floor---the subject under consideration is \emph{the desk}.
\item
  You turn the question toward \emph{your own previous judgment about the desk}---now that judgment is included in the domain under consideration, but is held by the next working question.
\item
  As soon as you make this second step the subject of analysis as well, it too passes into the body of discussed data within a wider frame.
\end{enumerate}

Therefore, in our operational contract we adopt a clear typing rule: \textbf{we distinguish the role of holding the question and protocol from the states themselves that are examined within that contract}. The notation \(\mathcal{O} \notin X\) in the chapters of this book records \textbf{precisely this chosen boundary of our model} (and not a universal empirical ban on all self-representation): an image of a camera or a memory state of an instrument may belong to \(X\), but it is not identified in type with the entire operation by which the contract is specified and verified; and in another, extended model \(X'\), one can explicitly observe the internal states of the former instrument as well.

To prevent confusion around the everyday words \textbf{``center''} and \textbf{``external''} when reading the mathematical chapters, let us immediately separate their meanings:

\begin{itemize}
\tightlist
\item
  \textbf{Three distinct meanings of the word ``center'':}

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    \emph{A fixed state inside the system itself}---for example, the rest position of a pendulum that does not move under a given step (\(T_a(x_*) = x_*\)).
  \item
    \emph{A chosen neutral zero of a scale}---the zero mark of a scale wherever the required algebraic structure has been explicitly specified on the set of answers. \emph{(The geometric midpoint of a drawing may, if desired, be chosen as the coordinate origin, but by itself need not coincide with the zero of a scale; and neither a fixed state, nor a scale zero, nor the middle of a figure is the observer's position.)}
  \item
    \emph{The organizing center of work---the observer's position}---the role of holding the contract (\(\mathcal{O} \notin X\)), from which the question, admissible action, and comparison protocol are specified. \emph{(Meanwhile, an imaginary ``all-seeing oracle'' that supposedly reports the hidden state for free, bypassing the instrument and window, is strictly forbidden by the rules of the model.)}
  \end{enumerate}
\item
  \textbf{Four distinct meanings of the word ``external'':}

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    \emph{Structural exteriority of the holding position}---the role boundary \(\mathcal{O} \notin X\) adopted in the contract (which, when a second photographer appears in the doorway, shifts to the outer contour of the new contract \(\Gamma'\));
  \item
    \emph{External complement of a chosen group inside a shared state space}---the remaining part of the domain \(U \setminus E\) outside a singled-out ensemble \(E\);
  \item
    \emph{Stepping outside the domain of admissibility of a given question or action}---the situation \(X \setminus \mathrm{Dom}(q)\) or \(X \setminus \mathrm{Dom}(T_a)\), where the chosen instrument is inapplicable or a button is locked by a safety catch;
  \item
    \emph{An explicitly specified coupling of an open system with an external environment in an extended model}---coupling the transitions of a system \(X\) and an environment \(E_{\text{env}}\) on the product \(X \times E_{\text{env}}\): for instance, in a discrete coupling model the step \((x, e) \mapsto (x \oplus e, e)\) flips or preserves \(x\) depending on the environment state \(e\), in contrast to the isolated step \((x, e) \mapsto (x, e)\). \emph{(At the same time, a strict distinction is maintained between the legitimate workbench of the mathematician, who specifies the full model in order to test the limits of a window, and a forbidden executive oracle that bypasses the window.)}
  \end{enumerate}
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{4. Scene Three: The Lever Balance and the Hidden Ternary Structure of Any Pair \texttt{a \ensuremath{\neq} b}}{4. Scene Three: The Lever Balance and the Hidden Ternary Structure of Any Pair a \ensuremath{\neq} b}}\label{scene-three-the-lever-balance-and-the-hidden-ternary-structure-of-any-pair-a-b}

Let us now look at the simplest record of difference one can find on a blackboard: \(a \neq b\) (``\(a\) is distinct from \(b\)''). On the surface, it looks as though only two elements participate here---the left letter and the right letter. From this arises the illusion that pure duality lies at the very foundation of the world.

Place an ordinary mechanical \textbf{two-pan lever balance} in front of us, and the hidden anatomy of any pair becomes immediately visible:

{\fontsize{7.09pt}{8.37pt}\selectfont\begin{verbatim}
   Diagram 4 (Illustrative mini-scene of a lever balance and the hidden triad of comparison, not a state graph):

                Left pan (contribution x)      Right pan (standard / reference c)
                     \_____/                              \_____/
                        |                                    |
                        +------------------^-----------------+
                                           |
                          Fixed fulcrum of the beam (holding the correlation):
                          it is NOT a third pan, yet without it the two pans
                          fall apart into two disconnected saucers on the table!
\end{verbatim}}

\textbf{Reader's caption to \texttt{Diagram 4}:} the two pans represent the two compared sides of the scene, while the triangular prism beneath the beam represents the shared condition of their mechanical coupling and comparison, which is not a third weighed load.

For a statement comparing two sides to make sense, \textbf{three irreducible things} operate simultaneously:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the first side of the comparison (the left pan---the tested specimen);
\item
  the second, reference side of the comparison (the right pan---the chosen standard weight);
\item
  \textbf{the shared beam with its fixed fulcrum}, which brings both pans into a single act of comparison and is itself neither the left pan, nor the right pan, nor any ``third intermediate answer'' between the outcomes ``balanced'' and ``tilted.'' \emph{(Note strictly: in a sharp binary choice between ``balanced'' and ``tilted'' on a pair of discrete tokens there is no third intermediate answer---the third element is specifically the retained relation of comparison.)}
\end{enumerate}

On this same balance, two further principles of DOT---often confused in haste---become clear:

\begin{itemize}
\tightlist
\item
  \textbf{The distinction between the two sides of a relation is NOT the same thing as the inequality of their current values.} Place identical hundred-gram weights on both the left and right pans. The balance comes to level equilibrium: the weight values coincide. Has the distinction between the left pan (the tested contribution) and the right pan (the reference standard) vanished as a result? Not at all: before us are still two distinct places of the scene, and the question \emph{``do the values on the two sides coincide?''} is one of the most informative questions one can ask of the pair.
\item
  \textbf{The signal ``balanced / tilted'' alone does not allow one to recover the sides without the retained reference.} Suppose the balance is enclosed in a housing with only a flag on the beam visible outside: ``matched'' (both pans at the same level) or ``mismatched'' (one higher than the other), where each pan can hold either a light token or a heavy token. If the flag shows ``matched,'' you do not know whether two light tokens or two heavy tokens lie inside. Yet as soon as you \textbf{retain in memory which reference token you placed on the right reference pan}, the state of the left pan is recovered uniquely and without loss from the flag reading and the known reference. Conversely, if you write only the word ``matched'' in your notebook and forget which standard it was compared against, the return path is cut off.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{5. Scene Four: The Dialogue ``Are You Ready to Start? --- Yes'' and Two Sealed Boxes with Buttons}\label{scene-four-the-dialogue-are-you-ready-to-start-yes-and-two-sealed-boxes-with-buttons}

Let us now bring everything we have seen into a complete picture of the working scene of DOT. In early drafts it is easy to confuse \emph{the observer's position} with \emph{the act of observation itself}, calling both by the same word. Let us separate them once and for all using two vivid examples---one human and one laboratory.

\textbf{First example---a brief exchange between two people.} Two colleagues have agreed in advance to begin starting up an apparatus only after explicit confirmation of readiness. The first sends a message: \emph{``Are you ready to start?''} The second replies: \emph{``Yes.''}

Now imagine that the next morning a narrow slip of paper is found in the corridor with a single word written on it: \textbf{``Yes.''} If more than a single question was ever discussed in that laboratory (someone might have asked \emph{``Are you ready to start?''} while someone else asked \emph{``Shall we postpone the launch until tomorrow?''}), the detached label ``Yes'' by itself determines nothing. In an elementary exchange between two interlocutors, \textbf{three working components} are clearly visible, none of which can be discarded or fused with its neighbor:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The distinguished sides and states (\(X\))}---the situations or participant states to which the question is addressed. Here it is important to remember the boundary of inference: the received sign \emph{``Yes''} certifies that \emph{a confirmation was received in the communication channel}, but by itself is not yet identical to the person's hidden internal state (whether they actually checked all instruments or replied mechanically).
\item
  \textbf{The library of admissible questions (\(\mathcal{Q}\)) and partial actions (\(\Omega\)) with their domains of admissibility}---the pre-established context of agreement: the list of admissible questions with their domains of applicability \(\mathrm{Dom}(q)\), the address of the question to which the answer is bound, and the available elementary steps \(T_a\) with their domains of admissibility \(\mathrm{Dom}(T_a)\). Neither of the two interlocutors as a living person is identical to this rule; moreover, one and the same researcher may move from one working position to another during the course of a day.
\item
  \textbf{The executed protocol and retained history trace}---the concrete chain or tree of steps performed within an admissible position: asking the question, receiving the answer \emph{``Yes''}, checking the button safety catch, and retaining the trace of the first step in order to choose the second. The condition of admissibility and the step itself do not coincide: \textbf{the contract library specifies the conditions of legitimacy and meaning of a step, whereas the protocol is the actual event of its execution and memory accumulation}. \emph{(The overall coordinating frame of holding the contract is fixed by the typing rule \(\mathcal{O} \notin X\): it is not equal to any individual utterance or detail inside \(X\), yet requires no separate ``fourth mathematical letter'' beyond the working core.)}
\end{enumerate}

\begin{quote}
\textbf{Single-sentence definition of the working observer of Book I:} across all theorems of the first volume, the working mathematical core of the observer is the \textbf{triple \(\Gamma_{\text{core}} = (X, \mathcal{Q}, \Omega)\)}---the carrier of candidate states \(X\), the family of partial questions \(\mathcal{Q}\) with their domains of applicability, and the family (semigroup) of partial actions and finite protocols \(\Omega\) with their domains of admissibility.
\end{quote}

\textbf{Second example---two sealed boxes on a laboratory bench.} Why is even a pair ``set of states + single question'' insufficient to describe an actual experiment? Place two externally identical closed boxes on a bench---Box \textbf{A} and Box \textbf{B}. On the lid of each glows the same \textbf{green} indicator window, and next to it sit two continuation buttons: Button \texttt{1} (``shift'') and Button \texttt{2} (``regime flip'').

Judging solely by the instantaneous color of the window, Boxes \textbf{A} and \textbf{B} look like twins. Yet as soon as you reach for the buttons, two decisive differences appear:

\begin{itemize}
\tightlist
\item
  on Box \textbf{A} both buttons press freely, whereas on Box \textbf{B} Button \texttt{2} is mechanically locked by a safety catch in the current internal position---this action is \textbf{inadmissible} here (and a mechanical button lock is not at all the same thing as an allowed press after which a lamp shows ``no'');
\item
  if on both boxes you press the allowed Button \texttt{1}, on Box \textbf{A} the window stays green, whereas on Box \textbf{B} it switches to red.
\end{itemize}

Thus, before our eyes and without a single artificial symbol, the complete \textbf{operational contract of a scene} assembles itself---the contract with which mathematical work begins in Chapter \texttt{I.\dotbrk{}1}: to speak meaningfully of an observable system, one must specify the \textbf{domain of candidate states}, the \textbf{family of admissible questions} (with a separate marker where a question is applicable at all), the \textbf{set of elementary actions} with their domains of admissibility (where a button presses and where a lock engages), the \textbf{rules for composing multi-step protocols}, and the \textbf{method of final reading of the record}.

For the class of \textbf{non-degenerate dynamic scenes} studied in this book, we separately formulate three exact conditions (where the third pertains specifically to the problem of detectable change and is not required for every static measurement):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Non-degeneracy of distinction \((Z_D)\):} among the admissible questions there is at least one that takes at least two distinct answers on its domain (if a green slip of paper is glued over the box window, such a ``window'' distinguishes no states).
\item
  \textbf{Purity of typing and explicit rejection marker \((Z_C)\):} the role of holding the contract is not identified with an element of \(X\) (\(\mathcal{O} \notin X\)), and the signal ``the question or step is inapplicable here'' (safety lock) is strictly separated from the substantive answer ``no / zero.'' \emph{(The first two conditions are compatible with non-constant static reading without state change in a formal model---for instance, on \(X=\{0,1\}\) with active question \(q_1(x)=x\) and identity step \(T(x)=x\), as well as throughout the static logic of Chapter \texttt{I.\dotbrk{}2}; meanwhile, the existence of a distinguishing question \(q_1\) in the family \(\mathcal{Q}\) does not prevent a constant reading \(q_2(x)=0\) from sitting alongside it, while any claim about a concrete physical measurement additionally specifies the instrument itself, accessible states, its coupling to the object, and the test protocol.)}
\item
  \textbf{Observable efficacy of continuation \((Z_F)\):} when, beyond static reading, the problem of \textbf{change detectable through the window} is posed, there must exist an admissible step carrying some readable state into a new readable state \textbf{with a change in the answer to at least one question}. \emph{(In Chapter \texttt{I.\dotbrk{}1} we prove an important asymmetry: under valid typing, such a visible shift of answer strictly implies non-degeneracy of distinction, whereas the converse fails not only in a static scene \(T=\mathrm{id}\), but also under ``hidden motion''---already on three internal states in a box, a step can permute two parts inside a single fiber of a binary sensor without changing the color of the lamp.)}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Historical-Philosophical Note: The Historical Fork of S\={a}\d{m}khya, Yoga, and Advaita, the Question of the Instrument, and the Limit of Self-Report}\label{historical-philosophical-note-the-historical-fork-of-sux101ux1e43khya-yoga-and-advaita-the-question-of-the-instrument-and-the-limit-of-self-report}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Motif of the classical sources and historical divergence without conflating schools.} Long before category theory, finite automata, and cybernetics, Indian philosophical thought posed the question of why the position of the seer must not be conflated with the changing states of the cognitive instrument. Here we turn to classical \textbf{S\={a}\d{m}khya}, \textbf{Yoga}, and \textbf{Advaita Ved\={a}nta} not as different labels for a single doctrine, but with respect for their own historically distinct answers.\\
  Classical S\={a}\d{m}khya (\={I}\'{s}varak\d{r}\d{s}\d{n}a's \emph{S\={a}\d{m}khyak\={a}rik\={a}}, \texttt{SK 3, 12--13, 18--21}) strictly distinguishes two irreducible principles: a plurality of non-acting witnesses \emph{Puru\d{s}a} (\texttt{SK 18}, \emph{s\={a}k\d{s}in}, \emph{dra\d{s}\d{t}\d{r}}) and unproduced active primal nature \emph{Prak\d{r}ti} (not derived from any unitary \emph{Brahman}), which unfolds the world of experience and the operation of the internal instrument (\emph{anta\d{h}kara\d{n}a}) through the joint operation of three constituents, the \emph{gu\d{n}as} (\emph{sattva, rajas, tamas}). In the related yet distinct language of Pata\~njali's \emph{Yoga S\={u}tras} (\texttt{YS 1.\dotbrk{}2--1.\dotbrk{}4}), yoga is defined as the cessation of the modifications of the mind-field (\emph{yoga\'{s} citta-v\d{r}tti-nirodha\d{h}}): then the seer abides in its own form (\emph{tad\={a} dra\d{s}\d{t}u\d{h} svar\={u}pe 'vasth\={a}nam}), whereas otherwise there is identification with the ongoing modifications (\emph{v\d{r}tti-s\={a}r\={u}pyam itaratra}). Advaita Ved\={a}nta (cf.~\emph{Ch\={a}ndogya Upani\d{s}ad} \texttt{6.\dotbrk{}2.\dotbrk{}1}, \emph{M\={a}\d{n}\d{d}\={u}kya Upani\d{s}ad} \texttt{7}, \emph{D\d{r}g-D\d{r}\'{s}ya-Viveka} \texttt{1--5}), by contrast, poses the question of the non-dual ground (\emph{Brahman}) prior to any division into seer and seen and investigates the status of apparent superimposition and reflection (\emph{adhy\={a}sa}, \emph{pratibimba}). To fuse these schools into a single ``generic classical cosmogony'' would distort each of them.
\item
  \textbf{Authorial articulation in DOT and the joint execution of the three sides of an instrument.} In the authorial design of DOT, these interlocutors help bring into sharp relief an engineering and logical problem: how does the position of posing a question and holding a contract differ from the changing states of an instrument, and how do clarity of display, transition action, and retention of constraints combine within the instrument itself? In the famous image of the lamp (\texttt{SK 12--13}, \emph{prad\={\i}pavat}), wick, oil, and flame shine only through the cooperative work of differing parts. Translating this motif into the language of verifiable finite circuits, we must in every case specify the assignment of functions explicitly and test joint necessity relative to a concrete task: if we take three binary enable gates \(s, r, t \in \{0, 1\}\) and output \(y = s r t x\), then for \(x = 1\) disabling any one of the three gates zeroes the output (joint necessity proved by direct substitution); whereas for a different task, say \(y = s r x\), the third gate is redundant. Thus the necessity of three factors is proved relative to an explicitly declared goal and circuit, not deduced from the mere presence of three names. In this parallel, \emph{sattva} corresponds to accessibility and clarity of the instrument window (but \textbf{not} \emph{Puru\d{s}a} itself), \emph{rajas} as an image of transformation (though not a quantitative measure of effort), and \emph{tamas} as an image of domain restriction and trace retention (which by no means reduces to breakdown or useless noise).
\item
  \textbf{Boundary of exteriority and the limit of self-description.} Hereafter in the book we build our own finite mathematical model, all rules and proofs of which are written out independently of the philosophical motif (\texttt{0} incoming arrows into the core theorems). The notation \(\mathcal{O} \notin X\) records within a chosen contract \(\Gamma\) the role boundary between the position of holding questions and the states of the object; it in no way forbids including the memory of a former instrument inside the extended space \(X'\) of a new contract \(\Gamma'\). Equally carefully formulated is the limit of complete self-description (to which we return in Book II): from the Cantor--Lawvere theorem on the impossibility of a surjection \(X \twoheadrightarrow \mathcal{P}(X)\) follows the impossibility of an \emph{exhaustive} internal enumeration of all subsets of \(X\), but \textbf{not} the impossibility of all internal self-reporting---already the identity question \(q(x) = x\) on a two-element carrier \(\{0, 1\}\) provides an exact binary report of the state. Mathematical role distinction in a contract neither licences declaring an internal state of an automaton to be ``\emph{Puru\d{s}a}'' nor refutes the possibility of consciousness in any system by a single diagonal argument (a systematic analysis is given in Book III, Chapter \texttt{III.\dotbrk{}3}).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{Part III. Where Binary Logic \texttt{\{0, 1\}} Comes From, Where Its Boundary Lies, and How to Read This Book}{Part III. Where Binary Logic \{0, 1\} Comes From, Where Its Boundary Lies, and How to Read This Book}}\label{part-iii.-where-binary-logic-0-1-comes-from-where-its-boundary-lies-and-how-to-read-this-book}

\subsubsection{\texorpdfstring{1. Local Birth of \texttt{\{0, 1\}}: Why DOT Neither Abolishes Ordinary Binary Logic Nor Treats It as the Bottom of the World}{1. Local Birth of \{0, 1\}: Why DOT Neither Abolishes Ordinary Binary Logic Nor Treats It as the Bottom of the World}}\label{local-birth-of-0-1-why-dot-neither-abolishes-ordinary-binary-logic-nor-treats-it-as-the-bottom-of-the-world}

We can now answer the question: \textbf{how does familiar binary logic (\texttt{0} and \texttt{1}, ``yes / no,'' operations \texttt{AND}, \texttt{OR}, \texttt{NOT}) arise in a theory that begins with the act of distinction and the observer's position, and why does this require inventing no ``special quantum or mystical logic''?}

The answer consists of three simple steps.

\textbf{Step one: the cut itself is older than the names \texttt{0} and \texttt{1}.} Imagine two engineers who wire two indicator lamps to the very same pressure threshold sensor, but swap the leads: for the first engineer, high pressure is labeled \texttt{1} (``green'') and low pressure \texttt{0} (``red''); for the second, the exact same high pressure is labeled \texttt{0} and low pressure \texttt{1}. Both engineers perform \textbf{one and the same distinction} on the set of states: they partition all possible states into the exact same two non-empty classes. Until we specifically agree on rules of calculation, neither of the two parts of the cut is singled out as an ``algebraic zero,'' and answers cannot yet be added to one another.

\textbf{Step two: two different floors where duality appears in reasoning.} So as not to confuse checking the rules of a game with making a move inside the game, let us separate two completely different binary choices:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{On the ground floor (well-formedness of the frame and admissibility of a step):} we check whether the conditions of the scene itself are intact and whether pressing the chosen button is permitted in the current state (\texttt{admitted} vs.~\texttt{blocked /\dotbrk{} rejected}). This is a check of contract validity, not an answer about the properties of the object.
\item
  \emph{Inside an already held window (substantive binary answer):} once the position is fixed, the domain of admissibility is verified, and a sharp two-sided question is posed inside that window, each admissible state yields a unique binary answer \textbf{``yes / no'' (\texttt{1 /\dotbrk{} 0})}.
\end{enumerate}

\textbf{Step three: the full family of logical predicates over a fixed total window forms a classical Boolean algebra.} Fix a single concrete total window reading \(\pi : X \to Y = \mathrm{im}\,\pi\) and consider \textbf{all logical predicates of its possible outcomes (including the identically false \texttt{0} and identically true \texttt{1})}, alongside the non-constant two-sided cuts tested by an individual sensor (non-constant cuts by themselves are not closed under \texttt{AND} and \texttt{OR}, since \(p \land \neg p\) is constantly false and \(p \lor \neg p\) is constantly true). All such predicates have the form of a composition \(p \circ \pi\), where \(p : Y \to \{0, 1\}\), and \textbf{precisely this full family of \(2^{|Y|}\) predicates forms a classical distributive Boolean algebra} with connectives \texttt{AND}, \texttt{OR}, \texttt{NOT} and the law of excluded middle. Consequently, \textbf{binary logic in DOT is completely legitimate and exact locally---over any fixed total window on its domain of applicability}, whereas partiality with rejection marker \(\bot\), incompleteness of a single window relative to a hidden layer, and switching windows are described separately.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{2. Four Distinct Meanings of the Word ``Not'' That Must Never Be Conflated}\label{four-distinct-meanings-of-the-word-not-that-must-never-be-conflated}

A vast number of false paradoxes in discussions of logic and observation arise because ordinary language uses the single short word ``not'' or ``no'' to name four operations of completely different structure. Let us summarize them in a clear reference table:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1678}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2032}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2928}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2961}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Kind of ``Negation''
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What It Acts On
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Illustrative Example in Our Scenes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What Happens to the Scene Partition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{1. Prohibition / admissibility lock} & An ill-posed setup or an inadmissible button & Button \texttt{2} on Box \textbf{B} is locked by a safety catch; a question is asked outside the instrument's domain & Cuts off an illegitimate step (returns a distinct rejection marker \(\bot\)), \textbf{not} a transition to another state and \textbf{not} the answer \texttt{0} \\
\textbf{2. Logical complement / label swap (\texttt{unary NOT})} & Selecting the opposite part of an already drawn cut or swapping labels \texttt{\{0, 1\}} & Singling out ``the whole frame except the mirror'' or swapping the red and green lamp wires on the same sensor & Swaps the chosen class and its complement (labels \texttt{0 \ensuremath{\leftrightarrow} 1}), while \textbf{the partition boundary dividing states into two groups remains identical.} \emph{(The word ``unary'' means an operation of one argument---not to be confused with a ``unitary'' operator in geometry)} \\
\textbf{3. Switching the scene states themselves} & The actual contents of the tested system & Swapping tokens on the balance pans: (a) replacing the token on one pan with the opposite weight, or (b) simultaneously replacing both tokens \textbf{each with its opposite weight} & Actually permutes the states of the carrier: a single change on one pan flips the balance flag, whereas \textbf{simultaneously replacing both tokens each with its opposite weight changes the state while leaving the ``matched'' fiber in place} \emph{(an arbitrary replacement of two tokens need not preserve equilibrium)} \\
\textbf{4. Sign inversion of a contribution with mutual cancellation} & A directed contribution in \textbf{a single chosen linear balance} (introduced in Chapter \texttt{I.\dotbrk{}5}) & Adding opposite integer contributions \texttt{+1} and \texttt{-1} in a unified additive balance & Produces \textbf{mutual cancellation \texttt{+1 + (\ensuremath{-}1) = 0} in the chosen linear count}, which does not exist in Boolean union (\texttt{1 \ensuremath{\lor} 1 = 1}; two physical pushes under different conditions need not automatically cancel each other) \\
\end{longtable}\endgroup

}

Keeping this table in view suffices to never confuse a jammed button with repainting a bulb on a control panel, flipping a part inside an instrument, or algebraically subtracting contributions.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{3. What Happens at the Window Boundary: Three Reading Statuses from a Single Projection Drawing}\label{what-happens-at-the-window-boundary-three-reading-statuses-from-a-single-projection-drawing}

What happens when we remain within a single fixed window, but ask about a property of the object that cuts across the hidden ``shadow'' of that window?

Let us return to our first drawing from Part I (\texttt{Diagram 1}) and \textbf{now add to the previous three idealized solids of common diameter \(D\) a fourth candidate} (which was not present in the first diagram): an upright \textbf{cubic block} resting on the horizontal table with a square base of side \(D\) (whose diagonal is \(D\sqrt{2} > D\)). Suppose only the \textbf{top view} at a known scale is open to us, currently showing an even \textbf{circle of diameter \(D\)}, while beneath the table a horizontal circular ring of inner diameter \(D_{\text{ring}}\) strictly larger than \(D\) and smaller than \(D\sqrt{2}\) (\(D < D_{\text{ring}} < D\sqrt{2}\)) is prepared with no obstacles below. No mystical ``half-truth'' needs to be introduced inside the window---directly on the visible circular silhouette, relative to different questions, \textbf{three transparent statuses} arise:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Guaranteed by the current window:} ask \emph{``In our idealized model, under vertical lowering without tilting along the window axis, will this part pass through the ring of inner diameter \(D_{\text{ring}} > D\)?''} Whichever of the three solids of diameter \(D\) hidden behind the circle stands there (sphere, right circular cylinder, or right circular cone), the answer is certainly affirmative---the entire hidden fiber behind the circle possesses this property, whereas the added cubic block with base diagonal \(D\sqrt{2} > D_{\text{ring}}\) fails to pass through this ring, so the question is nontrivial on the four candidates while simultaneously resolved unambiguously within the circular window fiber \emph{(and for a narrow ring \(D_{\text{ring}} < D\), all three solids of this fiber are equally guaranteed to be excluded)}.
\item
  \textbf{Compatible with the window, but requiring a new viewpoint (the boundary shadow of the window):} ask \emph{``Is the object before us a sphere?''} The circle of diameter \(D\) visible from above is \textbf{compatible} with its being a sphere, but \textbf{does not guarantee} it, because an upright cylinder and cone of diameter \(D\) produce the exact same circular plan view. Precisely this boundary strip between ``compatible'' and ``guaranteed'' measures the shadow of the current window and signals to the observer: to resolve the question binarily, an orthogonal side view must be added.
\item
  \textbf{Excluded already by the current window:} ask \emph{``Is this the added upright cubic block with base side \(D\)?''} The top view alone showing a circular silhouette is completely sufficient to answer a firm ``excluded''---no object in the hidden fiber behind the circle has a square plan view.
\end{enumerate}

A sharp property is resolved by a binary ``yes / no'' without remainder inside a given window \textbf{if and only if the second---boundary---strip is empty}. In Chapter I.2 of the first book, this intuitive rule of three statuses will receive a rigorous mathematical formulation via adjoint operations of question transfer along the window map.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{4. The Central Spine of Book I, Comparison with Classical Theories, and Plan of the Three Volumes}\label{the-central-spine-of-book-i-comparison-with-classical-theories-and-plan-of-the-three-volumes}

This Introduction has shown:

\begin{itemize}
\tightlist
\item
  how posing the problem \textbf{from the conditions of distinction and the working observer \((X, \mathcal{Q}, \Omega)\)} differs both from the classical discourse on ready-made objects and from merely choosing a ready-made coordinate medium;
\item
  why in any living distinction a holding correlation operates behind the visible pair of sides, why the distinguished states \(X\), the library of questions and actions \((\mathcal{Q}, \Omega)\), and the executed protocol with its retained trace do not merge into one another, and why the relative exteriority of the observation position (\(\mathcal{O} \notin X\)) is a model typing rule free of mysticism;
\item
  how rigorous classical binary logic is born locally inside any fixed window, how the four meanings of ``negation'' differ, and how the boundary shadow of a window indicates the need for a next step or a second viewpoint.
\end{itemize}

\textbf{The Central Spine of Book I (unified progression of Chapters \texttt{I.\dotbrk{}1 \ensuremath{\to} I.\dotbrk{}2 \ensuremath{\to} I.\dotbrk{}3 \ensuremath{\to} I.\dotbrk{}6 \ensuremath{\to} I.\dotbrk{}9}).}\\
So that the reader can see from the outset how the chapters of the first volume interlock into a single continuous deduction, let us trace the connection across its main constructions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In \textbf{Chapter \texttt{I.\dotbrk{}1}}, a pair of independent two-sided questions \(q_x\) and \(q_c\) generates the four-state scene \(S_4 = \{0, 1\}^2\) and the derived agreement question \(\beta = q_x \oplus q_c\). Together they define three canonical partitions of \(S_4\) and \textbf{six two-element slices} \(X_0, X_1, C_0, C_1, B_0, B_1\).
\item
  In \textbf{Chapter \texttt{I.\dotbrk{}2}}, choosing one slice from each pair forms a closed triangular route of three windows \(\bigl(\Omega_1(c_0), \Omega_2(x_0), \Omega_3(b_0)\bigr) = (C_{c_0}, X_{x_0}, B_{b_0})\). On this loop arises the canonical \textbf{loop holonomy \(H_3 = \mathrm{swap}_{\Omega_3}^{\kappa}\)} with binary defect \(\kappa = x_0 \oplus c_0 \oplus b_0 \in \mathbb{F}_2\).
\item
  In \textbf{Chapter \texttt{I.\dotbrk{}3}}, the coordinate-exchange action \texttt{swap} on the same cell \(S_4\) forces the observer to retain all four states as future equivalence classes, turning the pullback of questions against the step into an exact measure of required memory.
\item
  In \textbf{Chapter \texttt{I.\dotbrk{}6}}, the six balanced two-sided questions on \(S_4\) (corresponding to those same six slices) form the vertices of the \textbf{six-vertex octahedron \(O_6 \cong K_{2,2,2}\)}, where an edge connects pairs of slices intersecting in exactly one state of \(S_4\).
\item
  Finally, in \textbf{Chapter \texttt{I.\dotbrk{}9}}, this very same octahedron \(O_6\) turns out to be the \textbf{one-dimensional skeleton of the nerve \(\mathcal{N}\) of the cover} by the six two-element slices of \(S_4\): its four triangular faces with holonomy defect \(\kappa = 0\) are filled by actual states \((x, c) \in S_4\), whereas the four triangular faces with nontrivial holonomy \(\kappa = 1\) (\(H_3 = \mathrm{swap}\)) \textbf{remain hollow} (\(X_{x_0} \cap C_{c_0} \cap B_{b_0} = \varnothing\)), generating the cohomological gluing obstruction \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\). Thus the local holonomy of \texttt{Chapter I.\dotbrk{}2}, the combinatorial geometry of the octahedron of \texttt{Chapter I.\dotbrk{}6}, and the cohomological barrier to a global section in \texttt{Chapter I.\dotbrk{}9} prove to be three facets of one and the same theorem about the three questions \(q_x, q_c, \beta\).
\end{enumerate}

\textbf{Positioning: What Is Known in Classical Mathematical Theories and What DOT Specifically Adds.}\\
Since this book claims novelty in the \textbf{structural links} across disciplines, let us immediately compare its apparatus with its closest classical predecessors that likewise placed experiment, trajectory, or measurement context ahead of a ready-made state space:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2888}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3356}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3356}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Classical Apparatus and Authors
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What Is Already Proved in Classical Theory
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What the Observer's Position in DOT Specifically Adds and Connects
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Gedanken-experiments on sequential machines and Nerode equivalence} (\emph{E. F. Moore, 1956; J. Myhill, 1957; A. Nerode, 1958}) & States of an automaton (``black box'') are distinguished by input-output experiments; quotienting by future words yields the minimal Moore automaton & In \texttt{Chapter I.\dotbrk{}3}, future equivalence is built over a contract with \textbf{partial actions and a distinct rejection marker \(\bot\)}, extended to \textbf{branching adaptive protocol trees} (separating stochastic laws with identical marginals), and linked by duality to the tower of subalgebras of pulled-back questions from \texttt{Chapter I.\dotbrk{}2} \\
\textbf{Behavioral approach to open systems} (\emph{J. C. Willems, 1989--2007}) & A system is defined as a behavior \(\mathcal{B} \subseteq \mathbb{W}^{\mathbb{T}}\) without an a priori input/output split; interconnection of subsystems is intersection over shared variables (\emph{tearing, zooming, linking}) & In \texttt{Chapters I.\dotbrk{}1, I.\dotbrk{}4, I.\dotbrk{}9}, the fiber product along a seam \(E_L \times_K E_R\) is augmented by the \textbf{autonomous memory cost of a feedback controller} (the gap theorem \texttt{11} vs.~\texttt{19 /\dotbrk{} 22} without an external clock), accounting for rejection domains and the exact condition under which pairwise seams fail to extend to a global behavior (\(H^1 \neq 0\)) \\
\textbf{Formal concept analysis and adjoint transfer quantifiers} (\emph{F. W. Lawvere, 1969--1970; B. Ganter, R. Wille, 1982--1999}) & A formal context \((G, M, I)\) links extent and intent of concepts via a Galois connection; a map \(\pi : X \to Y\) induces the adjoint functor triad \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\) & In \texttt{Chapter I.\dotbrk{}2}, the difference between upper and lower images \(\partial_\pi(S) = \exists_\pi(S) \setminus \forall_\pi(S)\) is identified with the \textbf{shadow boundary of a window and the three operational reading statuses} (``guaranteed / compatible / excluded''), and on a cycle of three windows is extended to the canonical holonomy bijection \(H_3\) \\
\textbf{Linear realization theory and Hankel matrices} (\emph{L. Kronecker, 1881; B. L. Ho, R. E. Kalman, 1965--1966}) & Finite rank of an infinite Hankel matrix \(H_f\) is equivalent to rationality of the series and gives the dimension of the minimal linear realization \((A, B, C)\) & In \texttt{Chapter I.\dotbrk{}8}, the Hankel matrix is derived as the \textbf{linear projection of Nerode equivalence} (\texttt{Chapter I.\dotbrk{}3}) when passing from a tabular observer to a linear reading functional on a finite window, and is joined with the \textbf{oracle-free executor contract} over a composite modulus \(\mathbb{Z}/N\mathbb{Z}\) \\
\textbf{Sheaf-theoretic contextuality and nonlocality} (\emph{S. Abramsky, A. Brandenburger, 2011}) & Measurement scenarios are described by a presheaf of distributions \(\mathcal{E}\) over a cover of compatible measurement contexts; contextuality is the absence of a global section in \(\Gamma(\mathcal{M}, \mathcal{E})\) & In \texttt{Chapters I.\dotbrk{}2, I.\dotbrk{}6, I.\dotbrk{}9}, it is shown that already on the deterministic carrier \(S_4\) the six two-element slices of the three basic questions \(q_x, q_c, \beta\) form the octahedral nerve \(\mathcal{N}\), where \textbf{the holonomy \(H_3 = \mathrm{swap}\) from \texttt{Chapter I.\dotbrk{}2} exactly marks the hollow faces of \(\mathcal{N}\)}, and the presheaf of local slice orientations yields the obstruction \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\) \\
\end{longtable}\endgroup

}

\begin{quote}
\textbf{On Classical Mathematical Structures and the Specific Contribution of This Book.}

To the mathematical reader we state plainly: nearly all individual constructions in this book are classical, and in the statements of theorems we indicate their provenance via the line ``\emph{Classical foundation}'' immediately beneath the heading. The book draws upon the algebra of relations of Peirce--Schr\"oder--Tarski, Galois connections and Lawvere's triad of adjoint quantifiers, Moore--Nerode--Myhill automaton minimization, Kronecker--Kalman--Sch\"utzenberger Hankel realization, \v{C}ech cohomology, Zaslavsky's signed and gain graphs, Cayley--Dickson doubling and Albuquerque--Majid twisted group algebras, Kraus--Busch--Tsirelson quantum effects and instruments, and the Cantor--Lawvere diagonal theorem. The book neither rediscovers nor claims priority for any of these classical theorems.

The proper subject of DOT is the \textbf{unified operational assembly from the observer's position \(\Gamma\)}. It shows specifically which breakdown of distinction at the preceding tier forces the introduction of the next classical structure; where the exact boundary of admissible descent lies (the reading domain \(\mathrm{Dom}(q)\), separating reading descent from transition descent, the oracle-free executor contract); and what constructive invariants emerge at the seams: the four-state scene \(S_4\) with its finite affine-balanced filtration \(16 \to 8 \to 6\) (\texttt{Chapter I.\dotbrk{}2}) and quantum threshold effect filtration \(16 \to 8 \to 2\) (\texttt{Chapter II.\dotbrk{}6}), the spine on the bipartite-faced octahedron \(O_6\) with its \(\mathbb{F}_2\)-torsor presheaf, the M\"obius--Petersen intertwining identity \(6H_o = K^2 - 7K + 13I_5\), and the classification of square roots of the complement involution in \(\mathfrak{S}_6\) and \(\mathfrak{S}_8\).

Therefore, in each formal statement it is helpful to distinguish two layers: the classical fact, which can be found in the literature, and the contribution of this book---how that fact is read from the observer's position and where it leads next.
\end{quote}

\textbf{Two Constructive Engines Across the Trilogy (\texttt{\ensuremath{\Pi}\_\dotbrk{}k \ensuremath{\to} \ensuremath{\Pi}\_\dotbrk{}\{k+1\}} and the Three Regimes \texttt{\textbar{}R\textbar{} \ensuremath{\in} \{1, \textgreater{}1, 0\}}).}\\
Across all three volumes, one and the same mechanism drives every transition from a lower tier to a higher structure without \emph{ad hoc} postulates:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Five-beat shift of the observer window (\(\Pi_k \to \Pi_{k+1}\)):} fix the carrier \(X\) and the currently accessible reading window \(m_{\mathrm{acc}} : X \to B\) (\(\mathcal{O} \notin X\)); exhibit an explicit shadow witness pair \((s, t) \in \ker m_{\mathrm{acc}}\) (\(s \neq t\), \(m_{\mathrm{acc}}(s) = m_{\mathrm{acc}}(t)\)); apply an admissible continuation \(T \in \mathcal{A}\) that splits the pair on a future question (\(q(Ts) \neq q(Tt)\) or \(T(s) = \bot \neq T(t)\)); after direct proof, contravariant pullback (\(T^* q = q \circ T\)), and a finite countermodel upon dropping a premise, the former dynamic probe \(q \circ T\) crystallizes into a new coordinate of the enlarged memory \(m'_{\mathrm{acc}} = (m_{\mathrm{acc}}, q \circ T)\).
\item
  \textbf{Three-regime solution count \(|\mathcal{R}|\):} every problem of recovery, descent, or gluing of local data within a fixed class falls into one of three exact regimes---\textbf{\(|\mathcal{R}| = 1\)} (forced canonical invariant: pair transposition in \texttt{I.\dotbrk{}1}, minimal Nerode quotient \(X/{\sim_\Gamma}\) in \texttt{I.\dotbrk{}3}, cube antipode \(\kappa\) in \texttt{I.\dotbrk{}6}), \textbf{\(|\mathcal{R}| > 1\)} (gauge freedom of scale or frame: \texttt{48} symmetries of \(W(B_3)\) and \texttt{4096} Fano sections in \texttt{I.\dotbrk{}6}, coboundaries \(B^1\) in \texttt{I.\dotbrk{}9, II.\dotbrk{}3}, hidden-label permutations \(\mathfrak{S}_m\) in \texttt{III.\dotbrk{}5}), or \textbf{\(|\mathcal{R}| = 0\)} (boundary obstruction within the current language that forces the next tier of mathematical structure: absence of subtraction in \((\mathcal{P}(X),\cup)\) in \texttt{I.\dotbrk{}5}, absence of a scalar root \(z^2 = -1\) in \(\mathbb{Z}\) and of \(r^2 = c_6\) in \(\mathfrak{S}_6\) in \texttt{I.\dotbrk{}5--I.\dotbrk{}6}, hollow faces of the nerve \(\mathcal{N}(O_6)\) with \(H^1 \neq 0\) in \texttt{I.\dotbrk{}9, II.\dotbrk{}3}, Kochen--Specker and Peres--Mermin contextuality obstructions in \texttt{II.\dotbrk{}6--II.\dotbrk{}7}, and the Cantor--Lawvere diagonal barrier in \texttt{II.\dotbrk{}9}).
\end{enumerate}

From here begins the step-by-step construction of the theory itself, divided into \textbf{three books} with strict dependency control (no concept from a later tier is used before it has been explicitly introduced and verified):

\begin{itemize}
\tightlist
\item
  \textbf{Book I (\texttt{Chapters I.\dotbrk{}1--I.\dotbrk{}9}) --- Finite Distinction, Memory, Graphs, Arithmetic, and Cost Without Continuous Coordinates.}\\
  Immediately following this Introduction, opening \textbf{Chapter \texttt{I.\dotbrk{}1}} translates the scene conditions examined here into the language of exact definitions and theorems: first it fixes the formal passport of the \textbf{operational contract \(\Gamma\)}, the theorem on the primacy of a two-class partition over label names, and the exact conditions of non-degeneracy and coupling on finite countermodels; then it grows the \textbf{four-state polar cell} out of a pair of independent questions, verifies both of its symmetric recovery decoders, and derives the law of coupling two systems along a shared seam. Next, \texttt{Chapters I.\dotbrk{}2--I.\dotbrk{}9} develop partial actions and question transfer, minimal memory of all future distinctions, feedback and the full autonomous cost of an executor, the emergence of the sign \texttt{\ensuremath{\pm}1}, finite graphs and projective geometries (including the octahedron of questions and the Fano plane), arithmetic laws on divisor lattices, oracle-free modular windows with Hankel matrices, and the cohomological obstruction to global gluing together with the summary architecture of the finite library.
\item
  \textbf{Book II (\texttt{Chapters II.\dotbrk{}1--II.\dotbrk{}9}) --- Hidden Return, Continuous Continuation, Phase Geometry, and the Quantum Bridge.}\\
  Here, with an explicit list of new axioms, we introduce the algebra of delayed return of hidden memory, real numbers and smooth quarter-turn flows, cochains, lifts, and holonomy on graphs, the sign tables of Fano and the octonions, quantum states, measurement instruments, and contextuality, culminating in the strict boundary of complete self-description in closing Chapter \texttt{II.\dotbrk{}9}.
\item
  \textbf{Book III (\texttt{Chapters III.\dotbrk{}1--III.\dotbrk{}6}) --- Domain Bridges and Computational Verification Testbeds.}\\
  The constructions of the first two books are tested against domain-bridge passports across independent mathematical, algorithmic, and textual domains: on finite directed weighted graphs and random-walk resolvents, in a systematic comparison with classical S\={a}\d{m}khya--Yoga, Advaita, and P\={a}\d{n}ini's formal grammar, in algebraic representations of exterior powers, and in oracle-free algorithmic and corpus tasks.
\end{itemize}

Every step in the chapters is accompanied by a hand-reproducible finite example, a clear caption for every diagram, and an independent machine verification of finite witnesses in \texttt{Julia}. We begin this construction in \textbf{Chapter \texttt{I.\dotbrk{}1}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport of the Introduction (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport of the Introduction (Book I v4.0)}}\label{verifiability-passport-of-the-introduction-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical book node:} \texttt{E0} (introductory conceptual essay to the entire three-volume DOT corpus; five-beat shift of the observer window \(\Pi_k \to \Pi_{k+1}\) and solution-count classification \(|\mathcal{R}| \in \{1, >1, 0\}\); historical fork of S\={a}\d{m}khya, Yoga, and Advaita without conflating schools; local birth of Boolean algebra and three reading statuses at the window boundary).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded mode, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gate \texttt{GATE-I-E0} (period-\texttt{2} cycle without fixed points, non-transitivity of threshold proximity on \texttt{0, 3/\dotbrk{}5, 6/\dotbrk{}5}, joint necessity of gates \(y = s r t x\) vs.~redundancy in \(y = s r x\), partial internal self-report \(q(d,m)=m\) on \(X=\{0,1\}^2\) vs.~Cantor--Lawvere theorem \(X \not\twoheadrightarrow \mathcal{P}(X)\), Boolean subalgebra of \(2^{|Y|}\) window predicates).
\item
  \textbf{Connection to formal threshold theorems:} rigorous statements and proofs of the threshold propositions of the Introduction are placed in \texttt{\S{}I.\dotbrk{}1.\dotbrk{}0} of Chapter \texttt{I.\dotbrk{}1} (\texttt{DOT.\dotbrk{}BookI.\dotbrk{}E0.\dotbrk{}partition\_\dotbrk{}relabel}, \texttt{status: planned} in Appendix \texttt{VP}).
\item
  \textbf{Consolidated appendices and academic bibliography:} placed in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.1. Operational Contract, Binary Question, and Conditions of the Four-State Scene}\label{chapter-i.1.-operational-contract-binary-question-and-conditions-of-the-four-state-scene}

Two people take turns asking a single closed box one ``yes or no'' question each. Together they obtain one of four pairs of answers. Where do these four come from---from the box, or from how the questions themselves are arranged? And what must be agreed upon in advance so that the answer ``yes'' today means the same thing as ``yes'' tomorrow? This chapter answers both questions.

The Introduction presented illustrative examples: multi-view projection drawings, a mirror in a room, a lever balance, the exchange \emph{``Are you ready to start? --- Yes,''} and two sealed boxes with buttons. They show what conditions give meaning to a binary sign and what four roles form a scene of observation. Let us now translate these conditions into the language of rigorous definitions and theorems, stating all assumptions explicitly and presupposing no pre-given coordinate axis.

The opening chapter of Volume I solves three interconnected problems. First, we fix the exact six-component passport of the \textbf{operational contract} \(\Gamma\), prove the primacy of a two-class partition over label names, and establish the logical structure of the conditions for a non-degenerate dynamic scene \((Z_D, Z_C, Z_F)\) on finite witness models. Second, we investigate the encounter of \textbf{two} binary questions on a shared carrier, separate the emergence of four joint answers from the exact four-element cardinality of the carrier \(S_4\) itself, and construct the derived comparison question \(\beta(x, c) = x \oplus c\) together with its two equally valid bijective decoders \(d_c\) and \(d_x\). Third, we derive the universal law of coupling two local systems along a shared interface seam \(L \times_K R\), verify the lower bound on the address cost of structural ensemble packaging, and distinguish Belnap's four-valued lattice of two-channel evidence \(\mathcal{F}_4\) from the four operational kinds of ``zero and emptiness.''

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.1.0. Threshold of the Exact Model: Two-Class Cut, Operational Contract \(\Gamma\), and Conditions of a Non-Degenerate Scene}{\S{}I.1.0. Threshold of the Exact Model: Two-Class Cut, Operational Contract \textbackslash Gamma, and Conditions of a Non-Degenerate Scene}}\label{i.1.0.-threshold-of-the-exact-model-two-class-cut-operational-contract-gamma-and-conditions-of-a-non-degenerate-scene}

Let us begin with a precise formulation of why an isolated label \texttt{1} or ``Yes'' by itself cannot recover the conditions of an experiment: whenever the family of admissible scenes under consideration contains at least two distinct operational contracts \(\Gamma_1 \neq \Gamma_2\) both capable of outputting the answer \texttt{1}, the isolated symbol \texttt{1} does not determine which contract generated it. We distinguish two elements of the description:

\begin{itemize}
\tightlist
\item
  \textbf{the tested domain of candidates} \(X\)---the set of states or specimens to which the experiment is addressed and which are not exhausted by a single answer;
\item
  \textbf{a binary question (reading)} \(q : X \twoheadrightarrow V_q\) with a scale of two distinct labels \(V_q = \{v_-, v_+\}\) (\(v_- \neq v_+\)), where both answers are actually attainable on \(X\).
\end{itemize}

As shown by the example of two engineers with cross-connected optical fibers, the pair of labels \(\{v_-, v_+\}\) by itself contains neither a privileged algebraic zero nor addition modulo \texttt{2}.

\begin{quote}
\textbf{Theorem I.1.0a (Primacy of the partition over the names of two labels).}\\
\emph{Classical foundation.} Partitioning a set by the kernel of a map \(\mathrm{Eq}(q)\) and its invariance under injective renaming of the output scale \(\tau \circ q\)---elementary set theory. \emph{Contribution of this book:} Primacy of the partition \(\mathrm{Eq}(q)\) over answer labels as the opening rule of the operational scene contract, together with a finite counterexample of coarsening under non-injective \(\tau\). Let \(X\) be an arbitrary set and \(q : X \twoheadrightarrow V_q\) a surjective map onto a two-element set of labels \(V_q\) (\(|V_q|=2\)). Denote by \[\mathrm{Eq}(q) = \{(x, y) \in X \times X \mid q(x) = q(y)\}\] the equivalence relation (kernel of the question \(q\)), and by \(\tau : V_q \xrightarrow{\sim} V_q\) the unique non-identity permutation of the two labels. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathrm{Eq}(\tau \circ q) = \mathrm{Eq}(q)\), and the quotient partition \(X / \mathrm{Eq}(q) = \{q^{-1}(v_-), q^{-1}(v_+)\}\) consists of exactly two non-empty disjoint classes, independent of which of the two labels is called \texttt{0} and which is called \texttt{1}.
\item
  Conversely, if \(q' : X \twoheadrightarrow V'_{q'}\) (\(|V'_{q'}|=2\)) satisfies \(\mathrm{Eq}(q') = \mathrm{Eq}(q)\), then there exists a unique bijection \(\theta : V_q \xrightarrow{\sim} V'_{q'}\) such that \(q' = \theta \circ q\).
\end{enumerate}
\end{quote}

\emph{Proof.} Since \(\tau : V_q \to V_q\) is bijective, for any \(x, y \in X\) the equality \(\tau(q(x)) = \tau(q(y))\) is equivalent to \(q(x) = q(y)\), whence \(\mathrm{Eq}(\tau \circ q) = \mathrm{Eq}(q)\). Surjectivity of \(q\) guarantees that both fibers \(q^{-1}(v_-)\) and \(q^{-1}(v_+)\) are non-empty, and \(v_- \neq v_+\) ensures their disjointness. For the second statement, for each \(v \in V_q\) choose \(x_v \in q^{-1}(v)\) (which exists by surjectivity of \(q\)) and set \(\theta(v) = q'(x_v)\). If \(q(x)=v\), then \((x, x_v) \in \mathrm{Eq}(q) = \mathrm{Eq}(q')\), so \(q'(x) = q'(x_v) = \theta(q(x))\). Since \(q'\) is surjective and \(|V_q|=|V'_{q'}|=2\), the map \(\theta\) is surjective between two-element sets and hence bijective; uniqueness follows from the surjectivity of \(q\). \(\square\)

Let us summarize in an explicit reference table which constructions of the book depend solely on the cut \(\mathrm{Eq}(q)\) itself, and which require an additional choice of algebraic structure on the scale \(V_q\):

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4861}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Invariant under any bijective scale relabeling \(q \mapsto \tau \circ q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
NOT necessarily preserved under relabeling \(q \mapsto \tau \circ q\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Kernel relation \(\mathrm{Eq}(q) \subseteq X \times X\) and quotient partition \(X / \mathrm{Eq}(q)\) & Specific label names (\texttt{0} or \texttt{1}, ``green'' or ``red'') of each of the two fibers \\
Joint kernel of a question family \(\bigcap_{q \in \mathcal{Q}} \mathrm{Eq}(q)\) and future Nerode equivalence \(\sim_\Gamma\) (\texttt{Chapter I.\dotbrk{}3}) & Distinguished ``zero'' or ``neutral'' fiber \(q^{-1}(0) \subseteq X\) (swapped with \(q^{-1}(1)\) under \(\tau(b) = 1 \oplus b\)) \\
Conditions for descending a deterministic step \(T_a\) to quotient memory and cardinality of the minimal automaton \(X / {\sim_\Gamma}\) & Arithmetic sum \(q(x) + q(y)\), linear dependence of rows, and rank of a numerical Hankel matrix (\texttt{Chapter I.\dotbrk{}8}) \\
Diagonal partition \(\{O_0, O_1\}\) of the agreement question \(\beta(x,c) = x \oplus c\) on \(S_4\) (\texttt{\S{}I.\dotbrk{}1.\dotbrk{}3}) & Order comparison of answers \(q(x) \le q(y)\) and sign of numerical balance (\texttt{Chapter I.\dotbrk{}5}) \\
\end{longtable}\endgroup

}

Against the backdrop of the historical survey in the Introduction (\texttt{Part I, \S{}2}), we record here three minimal mathematical witnesses for later reference: (1) the involution \(F(0)=1,\, F(1)=0\) on \(X=\{0,1\}\) has period \texttt{2} and \(\mathrm{Fix}(F)=\varnothing\) (a stable cycle does not reduce to a fixed point); (2) a reading \(q : X \to V_q\) and a step \(\sigma : X \to X\) have distinct mapping types (for \(X \neq V_q\), the composition \(q \circ q\) is ill-typed); (3) on the three rational points \(x_0 = 0,\, x_1 = \frac{3}{5},\, x_2 = \frac{6}{5} \in \mathbb{Q}\), the threshold relation \(|x - y| \le 1\) is reflexive and symmetric but not transitive (\(|x_0 - x_1| = \frac{3}{5} \le 1\), \(|x_1 - x_2| = \frac{3}{5} \le 1\), whereas \(|x_0 - x_2| = \frac{6}{5} > 1\)), in contrast to an exact kernel \(\mathrm{Eq}(q)\), which is always an equivalence relation.

In the laboratory scene of two sealed boxes \(B_{\text{A}}\) and \(B_{\text{B}}\) showing the same current window (\texttt{q = green}) and equipped with two buttons \(a_1, a_2\) (where on \(B_{\text{B}}\) button \(a_2\) is locked, while pressing the admissible button \(a_1\) leaves \(B_{\text{A}}\) green and switches \(B_{\text{B}}\) to red), we saw that \textbf{the working mathematical observer of the book is the triple \(\Gamma_{\text{core}} = (X, \mathcal{Q}, \Omega)\)}: the carrier of candidate states \(X\), the library of partial questions \(\mathcal{Q}\) with domains of applicability \(\mathrm{Dom}(q)\), and the library of partial actions and finite protocols \(\Omega = (\mathcal{A}, \{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}}, \Pi)\), while the condition \(\mathcal{O} \notin X\) specifies the typing rule of the current description (when a former instrument is included into an extended carrier \(X' = X \times M_{\text{instr}}\), the typing boundary moves to the outer frame of the new contract \(\Gamma'\)). Let us collect all components of the full passport \(\Gamma\) and disambiguate the uses of the letter \(\Omega\) in a single reference table:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1311}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3085}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2147}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3057}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Component / Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Plain-Language Meaning
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Appearance in the Scene of Boxes \(B_{\text{A}}, B_{\text{B}}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where It Operates in the Theorems of Book I
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(X\) (in \(\Gamma_{\text{core}}\)) & Set of candidate internal states of the scene & Internal mechanism positions beneath the lid & All chapters \texttt{I.\dotbrk{}1--I.\dotbrk{}9} (carriers \(S_4\), \(D^2\), \(A_6\), \(\mathbb{Z}/N\mathbb{Z}\)) \\
\(\mathcal{Q}\) (in \(\Gamma_{\text{core}}\)) & Library of partial questions \(q : \mathrm{Dom}(q) \to V_q\) with distinct rejection marker \(\bot_q \notin V_q\) & Color window \texttt{q} on the lid (``green / red'') & All chapters \texttt{I.\dotbrk{}1--I.\dotbrk{}9} (cuts \(\mathrm{Eq}(q)\), pullback \(T^*\), divisor lattice \(D(N)\), slices in nerve \(\mathcal{N}\)) \\
\(\Omega = (\mathcal{A}, \{\mathrm{Dom}(T_a)\}, \Pi)\) (in \(\Gamma_{\text{core}}\)) & Library (semigroup) of elementary partial actions \(T_a : \mathrm{Dom}(T_a) \to X\) with lock marker \(\bot_{\mathcal{A}}\) and admissible finite protocols \(\Pi\) (words or adaptive trees with \texttt{STOP}) & Buttons \texttt{a\_\dotbrk{}1, a\_\dotbrk{}2} (on \(B_{\text{B}}\) button \texttt{a\_\dotbrk{}2} is locked) and the chosen route of pressing them & \texttt{Chapters I.\dotbrk{}1--I.\dotbrk{}4} (composition of partial steps, Nerode equivalence \(\sim_\Gamma\), controller synthesis in \texttt{Theorem I.\dotbrk{}4.\dotbrk{}2}), \texttt{Chapter I.\dotbrk{}8} (window shift step), \texttt{Chapter I.\dotbrk{}9} (\texttt{Corollary I.\dotbrk{}9.\dotbrk{}2}) \\
\(\Phi\) (external report column) & Final target post-processing of the read protocol record into an output scale \(W\) (for scalar recoding of a single scale \(V_q \to W\) we write \(\Phi_0\)) & Rule for transferring readings into a summary ledger & Auxiliary external specification column: used only in the zero-preservation problem under post-processing (\texttt{Lemma I.\dotbrk{}3.\dotbrk{}2}), does not enter the kernel \(\sim_\Gamma\) \\
\(\mathcal{O} \notin X\) (typing rule) & Role separation of the contract \((X, \mathcal{Q}, \Omega)\) from elements of the carrier \(X\) (see the glossary notes ``three meanings of center / four meanings of external'' in \texttt{Introduction, Part II, \S{}3}) & Shooting and frame-comparison rule in the camera-and-mirror example & Typing discipline throughout the volume; self-description boundary \(X \not\twoheadrightarrow \mathcal{P}(X)\) and \(|\mathrm{Par}(X,X)| = (n+1)^n\) (\texttt{Corollary I.\dotbrk{}9.\dotbrk{}2}) \\
\textbf{Disambiguating \(\Omega\):} \(\Omega\) vs.~\(\Omega_k\) vs.~\(\Omega_{\mathrm{sub}}\) & 1) \(\Omega\) without subscript: library of partial actions and protocols (\texttt{I.\dotbrk{}1, I.\dotbrk{}4, I.\dotbrk{}9}); \newline{} 2) \(\Omega_1, \Omega_2, \Omega_3 \subset S_4\): two-element state slices in the holonomy loop (\texttt{Chapter I.\dotbrk{}2, \S{}I.\dotbrk{}2.\dotbrk{}5}); \newline{} 3) \(\Omega_{\mathrm{sub}}\): subobject classifier of a topos in historical notes & In \texttt{I.\dotbrk{}1, I.\dotbrk{}4, I.\dotbrk{}9}: bundle of admissible buttons; in \texttt{I.\dotbrk{}2}: three two-point windows on \(S_4\) & Prevents confusion between action semigroup \(\Omega\), state slices \(\Omega_k\), and logical classifier \(\Omega_{\mathrm{sub}}\) \\
\end{longtable}\endgroup

}

Let us now state the complete definition of the operational contract \(\Gamma\) and its working core \(\Gamma_{\text{core}} = (X, \mathcal{Q}, \Omega)\).

\begin{quote}
\textbf{Definition I.1.0 (Operational contract \(\Gamma\), its working core \(\Gamma_{\text{core}} = (X, \mathcal{Q}, \Omega)\), and observation window \(\mathcal{W}\)).}\\
An \textbf{operational contract of distinction} is a 6-tuple \[\Gamma = \bigl(X,\; \mathcal{Q},\; \mathcal{A},\; \{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}},\; \Pi,\; \Phi\bigr),\] in which the first five positions form the \textbf{working core of the observer} \(\Gamma_{\text{core}} = (X, \mathcal{Q}, \Omega)\) with the library of partial actions and protocols \(\Omega = (\mathcal{A}, \{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}}, \Pi)\) (throughout all theorems of \texttt{Chapters I.\dotbrk{}2--I.\dotbrk{}9} where external post-processing \(\Phi\) is the identity, the contract is written concisely as the triple \(\Gamma = (X, \mathcal{Q}, \Omega)\)):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(X\) is a non-empty set of candidate states (the carrier of what is distinguished);
\item
  \(\mathcal{Q}\) is a family of admissible questions, where each question \(q \in \mathcal{Q}\) is specified by its domain of definition \(\mathrm{Dom}(q) \subseteq X\), its answer scale \(V_q\) (\(|V_q| \ge 2\)), and a map \(q : \mathrm{Dom}(q) \to V_q\); when an input \(x \notin \mathrm{Dom}(q)\) falls outside the question's domain of applicability, a dedicated inapplicability marker \(\bot_q \notin V_q\) is returned, \textbf{strictly distinct} from any substantive answer \(0 \in V_q\) (\(\bot_q \neq 0\));
\item
  \(\mathcal{A}\) is an alphabet of elementary actions (continuation transitions);
\item
  \(\{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}}\) is a family of domains of admissibility \(\mathrm{Dom}(T_a) \subseteq X\) on which transition maps \(T_a : \mathrm{Dom}(T_a) \to X\) are defined (an attempt to apply \(a\) outside \(\mathrm{Dom}(T_a)\) is recorded as an inadmissible step \(\bot_{\mathcal{A}}\), not as a ``silent identity'');
\item
  \(\Pi\) is a class of admissible finite protocols (finite words from \(\mathcal{A}^*\) or finite adaptive trees selecting the next action \(a_{k+1}\) and question \(q_{k+1}\) from the read history of answers, including the empty protocol \(\varepsilon\) of instantaneous reading without pressing buttons and an explicit halting marker \texttt{STOP});
\item
  \(\Phi\) is a rule of target post-processing mapping the read protocol record into a target output scale \(W\) with an explicitly specified domain of definition (when a particular task considers scalar recoding of a single output scale \(V_q \to W\), we denote it by \(\Phi_0\)).\\
  A fixed sub-bundle \(\mathcal{W} = (\mathcal{Q}_0, \mathcal{A}_0, H)\) of questions \(\mathcal{Q}_0 \subseteq \mathcal{Q}\), actions \(\mathcal{A}_0 \subseteq \mathcal{A}\), and finite protocol-length horizon \(H \in \mathbb{Z}_{\ge 0}\) available in a given experiment is called an \textbf{observation window} inside the contract \(\Gamma\). The entries of \(\Gamma\) are \textbf{typed specification roles}, not independent state coordinates: the number of slots in the passport never by itself generates \(2^6\) states of the carrier \(X\).
\end{enumerate}
\end{quote}

Let us now separate, in a compact lemma on well-formedness and non-degeneracy, the contract typing rule \((Z_C)\) from the dynamic properties of a nontrivial question \((Z_D)\), carrier motion \((C_{\mathrm{step}})\), and observable answer shift \((Z_F)\).

\begin{quote}
\textbf{Theorem I.1.0b (Lemma on typing well-formedness \((Z_C)\) and the logical relations among \((Z_D, C_{\mathrm{step}}, Z_F)\)).}\\
\emph{Classical foundation.} Boolean conditions on finite maps and pairwise counterexamples of axiom independence---classical axiomatic method. \emph{Contribution of this book:} Exact hierarchy and pairwise independence of the operational triads \((Z_D, Z_C, Z_F)\) and \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\) with minimal finite failure witnesses. Suppose the typing well-formedness rule \((Z_C) \equiv (C_{\mathrm{type}})\) is fixed on the candidate scene descriptions: the contract is not identified in type with an element of the carrier (\(\mathcal{O} \notin X\)), and every partial question \(q \in \mathcal{Q}\) maps \(\mathrm{Dom}(q) \to V_q\) single-valuedly with a separated rejection marker \(\bot_q \notin V_q\). Consider three substantive properties on a well-typed contract:

\begin{itemize}
\tightlist
\item
  \((Z_D) \equiv (C_{\mathrm{div}})\) \textbf{Non-degeneracy of distinction:} \(|X| \ge 2\) and there exists a question \(q \in \mathcal{Q}\) taking at least two distinct values on \(\mathrm{Dom}(q)\);
\item
  \((C_{\mathrm{step}})\) \textbf{Nontriviality of carrier step:} there exist an action \(a \in \mathcal{A}\) and a state \(x \in \mathrm{Dom}(T_a)\) such that \(T_a(x) \neq x\);
\item
  \((Z_F)\) \textbf{Observable efficacy of continuation:} there exist \(a \in \mathcal{A}\), \(q \in \mathcal{Q}\), and a state \(x \in \mathrm{Dom}(T_a) \cap \mathrm{Dom}(q)\) such that \(T_a(x) \in \mathrm{Dom}(q)\) and \(q(T_a(x)) \neq q(x)\).\\
  Then two assertions hold:
\end{itemize}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{One-way implication \((Z_F) \implies (Z_D) \land (C_{\mathrm{step}})\) and minimal cardinality of hidden motion:} under valid typing \((Z_C)\), condition \((Z_F)\) \textbf{strictly implies} both \((Z_D)\) and \((C_{\mathrm{step}})\). The converse implication \((Z_D) \land (Z_C) \implies (Z_F)\) is \textbf{false} both for an immobile step \(T_a = \mathrm{id}_X\) (already at \(|X|=2\)) and under nontrivial \textbf{hidden motion within one and the same contract \(\Gamma\)} (\((Z_D) \land (Z_C) \land (C_{\mathrm{step}}) \land \neg(Z_F)\)): for a single total binary question and a total step, the minimal carrier of such hidden motion has cardinality \(|X| = 3\), because at \(|X| = 2\) any distinguishing binary question is bijective and detects every motion.
\item
  \textbf{Exact kernel-fiber crossing criterion on the shared domain and pairwise independence of the elementary conditions:} the three elementary conditions \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\) are pairwise independent already on the two-element carrier \(X=\{0,1\}\), and under \((Z_C)\) the observable shift \((Z_F)\) is equivalent to the existence of \(a \in \mathcal{A}\) and \(q \in \mathcal{Q}\) such that the shared domain \(D_{q,T_a} := \mathrm{Dom}(q) \cap T_a^{-1}(\mathrm{Dom}(q))\) is non-empty and the step \(T_a\) \textbf{crosses at least one fiber of the kernel \(\mathrm{Eq}(q)\) on \(D_{q,T_a}\)}, i.e., \(\exists x \in D_{q,T_a},\; \bigl(x, T_a(x)\bigr) \notin \mathrm{Eq}(q)\). Simultaneous satisfaction of non-degeneracy \(|q(D_{q,T_a})| \ge 2\) and motion \(\exists x \in D_{q,T_a} : T_a(x) \neq x\) alone fails at \(|X| \ge 3\) by the within-fiber motion of Witness \texttt{2b}, and inequality of the totalized maps \((q \circ T_a)_\bot \neq q_\bot\) alone fails by Witness \texttt{4}, where the maps differ only in their domains while \(D_{q,T_a} = \varnothing\).
\end{enumerate}
\end{quote}

\emph{Proof.} In (1), given \((Z_C)\) and \((Z_F)\) for a chosen \(x \in D_{q,T_a} = \mathrm{Dom}(q) \cap T_a^{-1}(\mathrm{Dom}(q))\), single-valuedness of \(q\) and the inequality \(q(T_a(x)) \neq q(x)\) imply \(T_a(x) \neq x\) (\((C_{\mathrm{step}})\)) and \(|q(\mathrm{Dom}(q))| \ge 2\) (\((Z_D)\)). On \(X = \{0, 1\}\), any total question \(q : X \to \{0, 1\}\) with \(|q(X)| = 2\) is bijective, so \(T_a(x) \neq x\) implies \(q(T_a(x)) \neq q(x)\) (\texttt{0} out of \texttt{16} pairs \((q, T)\) satisfy \((Z_D) \land (C_{\mathrm{step}}) \land \neg(Z_F)\)). In (2), by definition of \(\mathrm{Eq}(q) = \{(x,y) \in \mathrm{Dom}(q)^2 \mid q(x)=q(y)\}\), the condition \(x \in D_{q,T_a}\) and \((x, T_a(x)) \notin \mathrm{Eq}(q)\) is symbol-for-symbol equivalent to \(x \in \mathrm{Dom}(q) \cap \mathrm{Dom}(T_a)\), \(T_a(x) \in \mathrm{Dom}(q)\), and \(q(T_a(x)) \neq q(x)\), i.e., \((Z_F)\). Pairwise and triple independence of \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\) on \(X = \{0,1\}\) is established by Witnesses \texttt{1} (\(C_{\mathrm{div}} \land C_{\mathrm{type}} \land \neg C_{\mathrm{step}}\)), \texttt{2a} (\(\neg C_{\mathrm{div}} \land C_{\mathrm{type}} \land C_{\mathrm{step}}\)), and \texttt{3} (\(C_{\mathrm{div}} \land \neg C_{\mathrm{type}} \land C_{\mathrm{step}}\)), while insufficiency of a within-fiber step and of disjoint domains is shown by Witnesses \texttt{2b} and \texttt{4} in the table below. \(\square\)

\textbf{Counterexample I.1.0a (Summary table of finite witness models for Theorem \texttt{I.\dotbrk{}1.\dotbrk{}0b}).}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1786}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3120}}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1659}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3035}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Witness and Carrier Size
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Model Structure \((X, q, T)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Conditions Satisfied
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Condition Violated and What It Demonstrates
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{1. Frozen scene} (\(|X|=2\)) & \(X=\{0,1\}\), \(\mathrm{Dom}(q)=\mathrm{Dom}(T)=X\), \(q(x)=x\), \(T(x)=x\), \(\bot_q \notin \{0,1\}\) & \((C_{\mathrm{div}}),\; (C_{\mathrm{type}})\) & Violates \((C_{\mathrm{step}})\) and \((Z_F)\): static distinction without state motion \\
\textbf{2a. Blind window} (\(|X|=2\)) \newline{} \textbf{2b. Hidden motion} (\(|X|=3\)) & 2a) \(X=\{0,1\}\), \(q_0(x)\equiv 0\), \(T(x)=1-x\); \newline{} 2b) \(X=\{0,1,2\}\), \(q(0)=q(1)=0,\, q(2)=1\), \(T(0)=1,\, T(1)=0,\, T(2)=2\) & 2a) \((C_{\mathrm{type}}),\; (C_{\mathrm{step}})\); \newline{} 2b) \((Z_D),\; (Z_C),\; (C_{\mathrm{step}})\) & 2a violates \((C_{\mathrm{div}})\); in 2b, with \((Z_D) \land (Z_C) \land (C_{\mathrm{step}})\) holding, \(T\) swaps \texttt{0 \ensuremath{\leftrightarrow} 1} inside the fiber \(q^{-1}(0)\), so \(q \circ T = q\) and \((Z_F)\) fails \\
\textbf{3. Conflation of rejection with scale zero} (\(|X|=2\)) & \(X=\{0,1\}\), \(q(x)=x\), \(T(x)=1-x\), but in the output register the inapplicability marker \(\bot_q\) is encoded by the same symbol \texttt{0} as the answer \(q(0)=0\) (\(\bot_q = 0 \in V_q\)) & \((C_{\mathrm{div}}),\; (C_{\mathrm{step}})\) & Violates typing purity \((C_{\mathrm{type}})\): sensor failure is indistinguishable from the substantive answer ``no / zero'' \\
\textbf{4. Disjoint domain of definition} (\(|X|=3\)) & \(X=\{0,1,2\}\), \(\mathrm{Dom}(q)=\{0,1\}\) (\(q(0)=0, q(1)=1, q_\bot(2)=\bot_q\)), \(T(0)=2, T(1)=2, T(2)=0\) & \((C_{\mathrm{div}}),\; (C_{\mathrm{type}}),\; (C_{\mathrm{step}})\) and \(q_\bot \circ T \neq q_\bot\) & Violates \((Z_F)\): although \(q_\bot=(0,1,\bot_q) \neq (\bot_q,\bot_q,0)=(q\circ T)_\bot\), the intersection \(\mathrm{Dom}(q) \cap T^{-1}(\mathrm{Dom}(q)) = \varnothing\) is empty \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.1.1. Tangible Scene: Four Calibration Cards, Two Binary Questions, and the Birth of the Polar Cell}\label{i.1.1.-tangible-scene-four-calibration-cards-two-binary-questions-and-the-birth-of-the-polar-cell}

Above we established that a single substantive binary question cuts the candidate domain \(X\) into exactly two non-empty classes. Let us take the next step: \textbf{what happens when two binary questions are addressed simultaneously to one and the same tested domain?}

Let us set up a hand-reproducible laboratory scene with an explicit discrete reading model. Place two kinds of specimens on a table---a self-luminous screen standard (\texttt{x = 0}) and a matte pigmented card (\texttt{x = 1})---and illuminate the table through one of two fixed filters: daylight (\texttt{c = 0}) or evening (\texttt{c = 1}). So as not to attribute automatic Boolean laws to continuous color mixing, \textbf{we explicitly declare the discrete truth table of a threshold comparison sensor}: the sensor outputs label \texttt{0} (``matched to regime calibration'') on the pairs \texttt{(screen, daylight) = (0,0)} and \texttt{(paper, evening) = (1,1)}, and outputs label \texttt{1} (``mismatched'') on the cross pairs \texttt{(0,1)} and \texttt{(1,0)}. As long as the filter is not switched, the sensor's answer seems to reside inside the specimen itself; yet as soon as the filter \(c\) is switched, both specimens flip their sensor reading to the opposite value. Behind the single window opens the four-element card board \(S_4 = \{(0,0), (0,1), (1,0), (1,1)\}\). \emph{(We agree here and throughout the book: the symbol \(S_4\) always denotes this four-element state carrier, whereas the symmetric group of permutations on four elements is written in Fraktur as \(\mathfrak{S}_4\), \(|\mathfrak{S}_4| = 24\).)}

Let us view this four-element carrier through the eyes of a geometer: even on the exact same four points, different adjacency predicates generate non-isomorphic or structurally distinct graphs.

{\fontsize{6.57pt}{7.75pt}\selectfont\begin{verbatim}
   (a) Polar square K_2 [] K_2 on S_4        (b) Two pairings on S_4
       (edges = flipping exactly one             Antipodal involution sigma (2K_2):   Axis exchange swap (2 loops + K_2):
        of the two questions q_x or q_c)         (0,0) <=====> (1,1)              (0,0)(<-)        (1,1)(<-)
                                                 (0,1) <=====> (1,0)              (0,1) <-----> (1,0)
        (0,1) -------- (1,1)                     [0 fixed points]                 [2 fixed points]
          |              |
          |  diagonals   |                  (c) Unlabeled cycle C_4 without distinguished axes:
          | of beta-fibers  |                      v_1 --- v_2
        (0,0) -------- (1,0)                     |       |     |Aut(C_4)| = 8, whereas preserving each axial
         horizontal: flip x                      v_4 --- v_3   partition Eq(q_x), Eq(q_c) leaves Z_2^2 (4)
         vertical:   flip c
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}1.\dotbrk{}1}:} three graph-theoretic views of the four-element carrier \(S_4 = \{(0,0),(0,1),(1,0),(1,1)\}\). In panel (a), an edge connects states at Hamming distance \(d_{\mathrm{H}} = 1\) (flipping exactly one question, \(q_x\) horizontally or \(q_c\) vertically); forgetting the axis coloring yields the simple cycle \(C_4\) with automorphism group \(|\mathrm{Aut}(C_4)| = 8\) in panel (c), whereas preserving each axial partition \(\mathrm{Eq}(q_x)\) and \(\mathrm{Eq}(q_c)\) leaves the subgroup \(\mathbb{Z}_2 \times \mathbb{Z}_2\) of order \texttt{4}. In panel (b), the antipodal coupling \(\sigma(x,c) = (1\oplus x, 1\oplus c)\) yields the graph \(2K_2\) without fixed points, whereas the axis reflection \(\mathrm{swap}(x,c) = (c,x)\) fixes the agreement diagonal \(O_0 = \{(0,0),(1,1)\}\) pointwise and thus provides an exact witness of stepping outside the axial symmetry group of the square.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.1.2. Four Naive Traps at the Threshold of Four States}\label{i.1.2.-four-naive-traps-at-the-threshold-of-four-states}

Before proceeding to the proofs, let us highlight four pitfalls into which intuition easily falls upon first meeting a pair of binary questions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The trap of the word ``kernel.''} In linear algebra, the kernel of a linear operator \(L\) means the zero preimage \(\ker L = L^{-1}(0)\), and \(\ker L = \{0\}\) is equivalent to injectivity of \(L\). On arbitrary sets and monoids this fails: a question \(q : X \to V_q\) has no distinguished zero in \(V_q\), a single fiber \(q^{-1}(b)\) on \(S_4\) contains \texttt{2} states whereas the kernel relation \(\mathrm{Eq}(q) \subseteq S_4 \times S_4\) consists of \textbf{\texttt{8} ordered pairs}, and triviality of the zero preimage \(h^{-1}(0)=\{0\}\) for a homomorphism of commutative monoids \textbf{does not imply} its injectivity.
\item
  \textbf{The trap of automatic multiplication \(2 \times 2 = 4\).} Two \emph{distinct} surjective binary questions (\(\mathrm{Eq}(q_1) \neq \mathrm{Eq}(q_2)\)) need not by themselves generate \texttt{4} joint answers---on a three-element carrier they can already separate all points while yielding only \texttt{3} joint answers; and even when \texttt{4} joint answers are realized, the carrier \(X\) itself has cardinality \texttt{4} only when the joint reading is injective.
\item
  \textbf{The trap of a single decoder.} When the comparison signal \(\beta = x \oplus c\) is formed from specimen \(x \in \{0,1\}\) and context \(c \in \{0,1\}\), the pair \((x,c)\) can be recovered not only from \((\beta, c)\), but with complete symmetry also from \((\beta, x)\).
\item
  \textbf{The trap of conflated foursomes.} The four states of the polar cell \(S_4\), the four epistemic statuses of Belnap's two-channel evidence lattice \(\mathcal{F}_4 = \{\bot, \mathbf{0}, \mathbf{1}, \top\}\), and the four operational kinds of ``zero / emptiness'' all have cardinality \texttt{4}, but possess completely different algebras.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.1.3. Kernel of a Question, Four Faces of the Word ``Kernel,'' and Criterion for the Birth of Four States}\label{i.1.3.-kernel-of-a-question-four-faces-of-the-word-kernel-and-criterion-for-the-birth-of-four-states}

\begin{quote}
\textbf{Definition I.1.1 (Binary question, kernel relation, and single fiber).}\\
Let \(\Gamma\) be an operational contract on a carrier \(X\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A \textbf{total nontrivial binary question} on \(X\) is a surjective map \(q : X \twoheadrightarrow V_q\) onto a two-element set of labels \(V_q\) (\(|V_q|=2\)). If a question is defined only on a proper subset \(\mathrm{Dom}(q) \subsetneq X\), its total completion is the map \(q_\bot : X \to V_q \sqcup \{\bot_q\}\) setting \(q_\bot(x)=\bot_q\) for \(x \notin \mathrm{Dom}(q)\).
\item
  The \textbf{single fiber} of question \(q\) over a label \(b \in V_q\) is the subset of the carrier \[F_q(b) = q^{-1}(b) = \{x \in \mathrm{Dom}(q) \mid q(x) = b\} \subseteq X.\]
\item
  The \textbf{kernel relation} (indistinguishability equivalence on \(\mathrm{Dom}(q)\)) of question \(q\) is the subset of the Cartesian square \[\mathrm{Eq}(q) = \{(x, y) \in \mathrm{Dom}(q) \times \mathrm{Dom}(q) \mid q(x) = q(y)\} = \bigsqcup_{b \in V_q} \bigl(F_q(b) \times F_q(b)\bigr)\] \emph{(when \(\mathrm{Dom}(q) \subsetneq X\) is proper, the equivalence relation on the entire carrier \(X\) is the kernel of the totalization \(\mathrm{Eq}(q_\bot) = \mathrm{Eq}(q) \sqcup (X \setminus \mathrm{Dom}(q))^2\), grouping out-of-domain points into a separate rejection fiber \(\bot_q\))}.
\end{enumerate}
\end{quote}

On the four-element carrier \(S_4 = \{(0,0),(0,1),(1,0),(1,1)\}\), for the balanced question \(q_x(x,c)=x\) of type \texttt{2 + 2}, each single fiber \(F_{q_x}(0)\) and \(F_{q_x}(1)\) consists of \textbf{\texttt{2} states}, whereas the kernel relation \(\mathrm{Eq}(q_x)\) contains \(2^2 + 2^2 = \mathbf{8}\) ordered pairs out of the \texttt{16} pairs of \(S_4 \times S_4\). For an unbalanced binary question of type \texttt{1 + 3}, the kernel relation contains \(1^2 + 3^2 = \mathbf{10}\) ordered pairs; thus partitions of type \texttt{2 + 2} and \texttt{1 + 3} are distinguished already by the cardinality of \(\mathrm{Eq}(q)\) prior to any algebra.

\begin{quote}
\textbf{Lemma I.1.1 (Set-theoretic kernel relation versus zero fiber of a group homomorphism).}\\
\emph{Classical foundation.} Canonical factorization of a map through its equivalence kernel and criterion for descending an operation onto a congruence---standard universal algebra. \emph{Contribution of this book:} Separating the set-theoretic pair kernel \(\mathrm{Eq}(q)\) from the algebraic zero preimage \(\ker_{\mathrm{alg}}(q)\) and explicit failure of quotient descent on the saturating semigroup \((\{0,1,2,3\}, \oplus_{\mathrm{sat}})\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For any map of sets \(f : X \to Y\) (\(X \neq \varnothing\)), the kernel relation \(\mathrm{Eq}(f) \subseteq X \times X\) is non-empty (it contains the diagonal \(\Delta_X = \{(x,x) \mid x \in X\}\)), and \(f\) is injective if and only if \(\mathrm{Eq}(f) = \Delta_X\).
\item
  If \(L : G \to H\) is a group homomorphism (or a linear map of modules / vector spaces), then the zero fiber \(\ker L = L^{-1}(0_H) \subseteq G\) contains the neutral element \(0_G \in \ker L\), so \textbf{\(\ker L\) is never empty} (\(|\ker L| \ge 1\)), and the kernel relation is uniquely recovered from the zero fiber: \((x, y) \in \mathrm{Eq}(L) \iff x - y \in \ker L\). In particular, a group homomorphism \(L\) is injective if and only if \(\ker L = \{0_G\}\).
\end{enumerate}
\end{quote}

\emph{Proof.} Item (1) follows from the definition of injectivity \(f(x)=f(y) \implies x=y\). In item (2), \(L(0_G)=0_H \implies 0_G \in \ker L\), and in a group with inverses the equality \(L(x)=L(y)\) is equivalent to \(L(x - y) = L(x) - L(y) = 0_H\), i.e., \(x - y \in \ker L\). \(\square\)

\textbf{Counterexample I.1.0b (Insufficiency of a singleton zero preimage \(h^{-1}(0)=\{0\}\) for injectivity of a commutative monoid homomorphism).} On the finite commutative monoid \(M = (\{0, 1, 2\}, \max, 0)\), the saturation map \(h : M \to M\) defined by \(h(x) = \min(x, 1)\) (\(0 \mapsto 0,\, 1 \mapsto 1,\, 2 \mapsto 1\)) preserves the neutral element \(h(0)=0\) and the operation \(h(\max(x,y)) = \max(h(x), h(y))\) across all \texttt{9} pairs, and has a singleton zero preimage \(h^{-1}(0) = \{0\}\), yet is \textbf{not injective} because it collapses \(h(1) = h(2) = 1\) (\(|\mathrm{Eq}(h)| = 1^2 + 2^2 = 5 > 3 = |\Delta_M|\)): without subtraction, a collision over \texttt{1} cannot be translated to the fiber over \texttt{0}.

Let us now determine precisely when a pair of binary questions generates four joint answers and when the carrier itself has cardinality \texttt{4}.

\begin{quote}
\textbf{Theorem I.1.1 (Criterion for four joint answers versus exact carrier cardinality \(|X|=4\)).}\\
\emph{Classical foundation.} Joint map into the Cartesian product of two binary scales \(\{0,1\}^2\) and counting four intersection cells---elementary finite combinatorics. \emph{Contribution of this book:} Criterion for the birth of the minimal four-state polar cell \(S_4\) from a pair of independent binary questions and exact fraction \texttt{24/\dotbrk{}256} of question pairs on a four-point carrier. Let \(q_1 : X \twoheadrightarrow V_1\) and \(q_2 : X \twoheadrightarrow V_2\) be two total nontrivial binary questions on the same carrier \(X\) (\(|V_1|=|V_2|=2\)). Form the joint reading map \[q_{12} = (q_1, q_2) : X \longrightarrow V_1 \times V_2, \qquad x \longmapsto \bigl(q_1(x), q_2(x)\bigr).\] \textbf{Part A (Four classes of joint answers, \(|\mathrm{im}(q_{12})| = 4\)).} The following three conditions are pairwise equivalent and imply the lower bound \(|X| \ge 4\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The joint reading \(q_{12}\) is surjective onto \(V_1 \times V_2\), i.e., \(|\mathrm{im}(q_{12})| = 4\).
\item
  All four pairwise intersections of fibers are non-empty: \[\forall (u, v) \in V_1 \times V_2 \qquad F_{q_1}(u) \cap F_{q_2}(v) \neq \varnothing.\]
\item
  The intersection of kernel relations \(\mathrm{Eq}(q_{12}) = \mathrm{Eq}(q_1) \cap \mathrm{Eq}(q_2)\) partitions the carrier \(X\) into exactly \textbf{four} equivalence classes (\(|X / \mathrm{Eq}(q_{12})| = 4\)), invariant under any independent label renamings \(\tau_1 \in \mathrm{Aut}(V_1),\, \tau_2 \in \mathrm{Aut}(V_2)\): \[\mathrm{Eq}\bigl((\tau_1 \circ q_1,\, \tau_2 \circ q_2)\bigr) = \mathrm{Eq}(q_{12}).\] \textbf{Part B (Exact four-element cardinality of the carrier itself, \(|X| = 4\)).} The map \(q_{12} : X \to V_1 \times V_2\) is a bijection (and in particular \(|X| = 4\) at the level of the underlying set \(X\) itself) if and only if the conditions of Part A hold \textbf{and in addition} the pair \((q_1, q_2)\) separates points of the carrier \(X\) (\(\mathrm{Eq}(q_{12}) = \Delta_X\), i.e., each of the four intersections \(F_{q_1}(u)\cap F_{q_2}(v)\) is a singleton).
\end{enumerate}
\end{quote}

\emph{Proof.} For any pair of labels \((u, v) \in V_1 \times V_2\), the preimage \(q_{12}^{-1}(u, v)\) equals \(F_{q_1}(u) \cap F_{q_2}(v)\), so \((u,v) \in \mathrm{im}(q_{12}) \iff F_{q_1}(u) \cap F_{q_2}(v) \neq \varnothing\). Since \(|V_1 \times V_2| = 4\), the equality \(|\mathrm{im}(q_{12})|=4\) is equivalent to non-emptiness of all four intersections, whence \(|X| = \sum_{u,v} |F_{q_1}(u)\cap F_{q_2}(v)| \ge 4\). The canonical bijection \(X / \mathrm{Eq}(q_{12}) \xrightarrow{\sim} \mathrm{im}(q_{12})\) and the identity \(\mathrm{Eq}(q_{12}) = \mathrm{Eq}(q_1) \cap \mathrm{Eq}(q_2)\) yield \texttt{(1) \textless{}=\textgreater{} (3)} and invariance under \(\tau_1 \times \tau_2\). In Part B, bijectivity is equivalent to the conjunction of surjectivity (Part A) and injectivity (\(\mathrm{Eq}(q_{12})=\Delta_X\)), under which a sum of four integers \(\ge 1\) equals \texttt{4} if and only if each summand equals \texttt{1}. \(\square\)

\textbf{Counterexample I.1.1 (Two opposite failures on \texttt{3} and on \texttt{5} states).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Point separation without a fourth joint answer (\(|X| = 3\)):} on \(X_3 = \{a, b, c\}\), the questions \(q_1=(0,0,1)\) and \(q_2=(0,1,1)\) are surjective, have distinct kernels (\(\mathrm{Eq}(q_1) \neq \mathrm{Eq}(q_2)\)), and completely separate points (\(\mathrm{Eq}(q_{12}) = \Delta_{X_3}\)), yet \(F_{q_1}(1) \cap F_{q_2}(0) = \varnothing\) and \(|\mathrm{im}(q_{12})| = \mathbf{3} < 4\).
\item
  \textbf{All four joint answers without \(|X| = 4\) (\(|X| = 5\)):} on \(X_5 = \{s_1, s_2, s_3, s_4, s_5\}\) with \(q_{12}(s_1)=q_{12}(s_5)=(0,0),\, q_{12}(s_2)=(0,1),\, q_{12}(s_3)=(1,0),\, q_{12}(s_4)=(1,1)\), all four fiber intersections are non-empty and \(|\mathrm{im}(q_{12})| = |X_5 / \mathrm{Eq}(q_{12})| = \mathbf{4}\), yet \(|X_5| = \mathbf{5} \neq 4\) because \(s_1 \neq s_5\) are merged inside the fiber \(F_{q_1}(0)\cap F_{q_2}(0)\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.1.4. The Derived Comparison Question \(\beta = x \oplus c\), Two Symmetric Decoders, and the Coupled Whole with a Seam}{\S{}I.1.4. The Derived Comparison Question \textbackslash beta = x \textbackslash oplus c, Two Symmetric Decoders, and the Coupled Whole with a Seam}}\label{i.1.4.-the-derived-comparison-question-beta-x-oplus-c-two-symmetric-decoders-and-the-coupled-whole-with-a-seam}

Suppose the condition of Theorem \texttt{I.\dotbrk{}1.\dotbrk{}1(A)} is satisfied, and we pass to the four-element quotient carrier \(S_4 = X / \mathrm{Eq}(q_{12})\). By itself, the quotient \(S_4 \cong V_1 \times V_2\) does not yet contain addition modulo \texttt{2}. To write down an algebraic formula comparing the two answers, \textbf{we explicitly declare a Boolean encoding} of both scales: fix bijections \(\iota_1 : V_1 \xrightarrow{\sim} \mathbb{F}_2\) and \(\iota_2 : V_2 \xrightarrow{\sim} \mathbb{F}_2\) (\(\mathbb{F}_2 = \{0, 1\}\) with operation \(\oplus\)) and set \(x = \iota_1(q_1(\cdot)) \in \mathbb{F}_2\), \(c = \iota_2(q_2(\cdot)) \in \mathbb{F}_2\).

On the encoded cell \(S_4 = \mathbb{F}_2 \times \mathbb{F}_2\) arises the \textbf{derived binary comparison question}: \[\beta : S_4 \longrightarrow \mathbb{F}_2, \qquad \beta(x, c) = x \oplus c.\] Its fiber \(O_0 = \beta^{-1}(0) = \{(0,0), (1,1)\}\) forms the \textbf{background of agreement} with the chosen reference (uniting pre-signal rest \texttt{(0,0)} and saturated resonance with the standard \texttt{(1,1)}---neither state contests the regime \(c\)), while the fiber \(O_1 = \beta^{-1}(1) = \{(0,1), (1,0)\}\) singles out the \textbf{figure of discrepancy} (a signal flash against a zero reference \texttt{(1,0)} and a signal deficit under an active reference \texttt{(0,1)}). If the reference itself is switched, \(c \mapsto 1 \oplus c\) (or the encoding of one axis is flipped, \(\iota_2 \mapsto 1 \oplus \iota_2\)), figure and background exchange places (\(\beta \mapsto 1 \oplus \beta\)), yet the diagonal \textbf{quotient partition} \(S_4 / \mathrm{Eq}(\beta) = \{O_0, O_1\}\) itself (along with its 8-element kernel relation \(\mathrm{Eq}(\beta) = (O_0 \times O_0) \sqcup (O_1 \times O_1)\)) remains unchanged: on the unencoded product \(V_1 \times V_2\), the two diagonal pairs correspond canonically to the two bijections \(V_1 \xrightarrow{\sim} V_2\).

\begin{quote}
\textbf{Theorem I.1.2 (Address-free erasure, free \(\mathbb{Z}_2\)-torsor on \(\beta\)-fibers, and the two symmetric decoders).}\\
\emph{Classical foundation.} The affine group \(\mathbb{F}_2^2 \rtimes \mathrm{GL}_2(2)\), free transitive actions (\(\mathbb{F}_2\)-torsors), and Belnap's four-valued lattice \(\mathcal{F}_4\)---classical finite algebra and logic. \emph{Contribution of this book:} Simultaneous triad of equally rightful \texttt{2+2} partitions \((q_x, q_c, \beta = x \oplus c)\), mutual decoders \(d_c, d_x\) on a fixed support, contrast between involutions \(\sigma\) (\texttt{0} fixed points) and \(\mathrm{swap}\) (\texttt{2}), and non-coincidence of Boolean difference with scalar difference on \(\mathcal{F}_4\). Let \(S_4 = \mathbb{F}_2^2 = \{(x, c)\}\) and \(\beta(x,c) = x \oplus c\) with fibers \(O_0 = \{(0,0),(1,1)\}\) and \(O_1 = \{(0,1),(1,0)\}\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Address-free loss of distinguishability:} the coordinate projections of each \(\beta\)-fiber cover the entire scale \(\mathbb{F}_2\): \[\mathrm{pr}_x(O_0) = \mathrm{pr}_x(O_1) = \{0, 1\}, \qquad \mathrm{pr}_c(O_0) = \mathrm{pr}_c(O_1) = \{0, 1\}.\] Neither the single bit \(\beta(x,c)\) alone nor the single bit \(x\) (or \(c\)) alone allows recovery of the pair \((x,c)\).
\item
  \textbf{Free involution versus axis exchange:} simultaneous negation of both coordinates \[\sigma : S_4 \longrightarrow S_4, \qquad \sigma(x, c) = (1 \oplus x,\; 1 \oplus c)\] is a fixed-point-free involution (\(\sigma^2 = \mathrm{id}_{S_4}\), \(\mathrm{Fix}(\sigma) = \varnothing\)), preserves the comparison question (\(\beta \circ \sigma = \beta\)), and turns each fiber \(O_0, O_1\) into a free \(\mathbb{Z}_2\)-torsor. By contrast, coordinate exchange \(\mathrm{swap}(x,c) = (c, x)\) also satisfies \(\beta \circ \mathrm{swap} = \beta\), but has \textbf{two} fixed points \(\mathrm{Fix}(\mathrm{swap}) = O_0 = \{(0,0),(1,1)\}\).
\item
  \textbf{Two equally valid bijective decoders:} the full state \((x,c) \in S_4\) is bijectively recovered from the comparison signal \(\beta\) whenever \textbf{either} of the two initial coordinates---the context \(c\) or the reading \(x\)---is retained: \[\Phi_c : S_4 \xrightarrow{\;\sim\;} \mathbb{F}_2^2,\quad \Phi_c(x,c) = (x \oplus c,\; c), \qquad d_c(\beta, c) = (\beta \oplus c,\; c);\] \[\Phi_x : S_4 \xrightarrow{\;\sim\;} \mathbb{F}_2^2,\quad \Phi_x(x,c) = (x \oplus c,\; x), \qquad d_x(\beta, x) = (x,\; \beta \oplus x).\] Moreover, \(\Phi_c^{-1} = d_c\), \(\Phi_x^{-1} = d_x\), and the three balanced questions \(\{q_x, q_c, \beta\}\) are linked by the symmetric identity \(x \oplus c \oplus \beta = 0\): any two of them bijectively encode \(S_4\).
\end{enumerate}
\end{quote}

\emph{Proof.} Item (1) is verified by substituting the points of \(O_0\) and \(O_1\). In item (2), \(\sigma(\sigma(x,c)) = (x,c)\), the equation \(1\oplus x = x\) has no solutions in \(\mathbb{F}_2\), \(\beta(\sigma(x,c)) = (1\oplus x)\oplus(1\oplus c) = x \oplus c\), and \((c,x)=(x,c) \iff x=c\). In item (3), \((u \oplus v) \oplus v = u\) in \(\mathbb{F}_2\) implies \(d_c(\Phi_c(x,c)) = (x,c)\), \(\Phi_c(d_c(\beta,c)) = (\beta,c)\), \(d_x(\Phi_x(x,c)) = (x,c)\), and \(\Phi_x(d_x(\beta,x)) = (\beta,x)\). \(\square\)

Let us now see how two local carriers \(L\) and \(R\) join into a \textbf{coupled whole} along a shared interface \(K\). The free product of two polar cells \(L = S_4\) and \(R = S_4\) contains \(4 \times 4 = 16\) pairs, whereas requiring a shared seam regime \(c_L = c_R \in K = \mathbb{F}_2\) cuts out the fiber product \(L \times_K R\) consisting of \textbf{\texttt{8} compatible states}.

{\fontsize{6.26pt}{7.39pt}\selectfont\begin{verbatim}
   Seam reading cospan diagram:   L = S_4  --- pi_L(x,c_L)=c_L --->  K = F_2  <--- pi_R(y,c_R)=c_R ---  R = S_4

   (a) Induced subgraph in Q_4 on the 8 seam vertices      (b) Graph of compatible seam steps Q_3 (8 vertices, 12 edges)
       (only single flips of x or y inside Q_4:                (to the 8 local edges of 2Q_2 are explicitly added 4 dotted
        two disconnected squares 2Q_2, 8 edges!)                synchronous seam flips c: 0 <---> 1 simultaneously in L and R!)

       fiber c = 0 (Q_2, 4 edges)  fiber c = 1 (Q_2, 4 edges)      (0,1,0)-------(1,1,0)
       (0,1,0)---(1,1,0)           (0,1,1)---(1,1,1)               |  :          |  :
          |         |                 |         |                  | (0,1,1)-----+-(1,1,1)
       (0,0,0)---(1,0,0)           (0,0,1)---(1,0,1)              (0,0,0)-------(1,0,0) :
       [a single shift of c_L without c_R leaves the seam!]           :          |  :   |
                                                                     (0,0,1)-----+-(1,0,1)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}1.\dotbrk{}2}:} the coupled whole with a seam \(V_{\text{seam}} = S_4 \times_{\mathbb{F}_2} S_4 = \{((x,c),(y,c)) \mid x,y,c \in \mathbb{F}_2\}\) (\texttt{8} vertices out of the \texttt{16} pairs of \(S_4 \times S_4\)). In panel (a), the induced subgraph of the ambient tesseract \(Q_4\) retains only intra-fiber flips of \(x\) or \(y\) at fixed seam \(c\), splitting into two disconnected squares \(2Q_2\) (\texttt{8} edges): a single flip of \(c_L\) without \(c_R\) takes every point off the seam. In panel (b), \texttt{4} synchronous seam edges of simultaneous switching \(c_L = c_R\) (\texttt{:}) are explicitly adjoined, assembling the vertices into a connected cube \(Q_3\) (\texttt{12} edges; the full automorphism group of the uncolored cube has order \texttt{48}, preserving the seam fibration with allowed exchange of base and wings gives order \texttt{16}, and strictly preserving the seam reading \(\pi_K\) leaves \texttt{8} symmetries for unordered wings and \texttt{4} for ordered wings).

\begin{quote}
\textbf{Theorem I.1.3 (Coupled whole with a seam \(L \times_K R\) and criterion for a compatible step).}\\
\emph{Classical foundation.} The construction \(L \times_K R\) is the classical fibered product (pullback) in the category of sets \(\mathbf{Set}\), and its universal property is standard. \emph{Contribution of this book:} Reading the pullback as a coupled whole of two observers sharing a seam (\(8\) joint states of the cube \(Q_3\) inside \(16\) pairs of \(S_4 \times S_4\)) and criterion for unique descent of a compatible pair of steps. Let \(\pi_L : L \to K\) and \(\pi_R : R \to K\) be maps from the left and right state carriers onto a shared seam carrier \(K\), and let \[L \times_K R = \{(\ell, r) \in L \times R \mid \pi_L(\ell) = \pi_R(r)\}\] with structural projections \(p_L(\ell, r)=\ell\), \(p_R(\ell, r)=r\) and shared seam reading \(\pi_K(\ell, r) = \pi_L(\ell) = \pi_R(r)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Fiberwise cardinality formula:} for finite sets \(L, R, K\), the cardinality of the coupled whole equals \[|L \times_K R| = \sum_{k \in K} |\pi_L^{-1}(k)| \cdot |\pi_R^{-1}(k)|.\] In particular, for \(|K|=2\) and balanced readings on 4-element cells (\(|\pi_L^{-1}(k)| = |\pi_R^{-1}(k)| = 2\)), we have \(|L \times_K R| = 2 \cdot (2 \cdot 2) = \mathbf{8}\) versus \(|L \times R| = 16\).
\item
  \textbf{Universal property of a compatible step:} suppose maps \(T_L : L \to L\), \(T_R : R \to R\), and a seam evolution \(\tau : K \to K\) satisfy the compatibility equations \[\pi_L \circ T_L = \tau \circ \pi_L, \qquad \pi_R \circ T_R = \tau \circ \pi_R.\] Then there exists a \textbf{unique} map \(T_L \times_\tau T_R : L \times_K R \to L \times_K R\) such that \(p_L \circ (T_L \times_\tau T_R) = T_L \circ p_L\) and \(p_R \circ (T_L \times_\tau T_R) = T_R \circ p_R\); it is given by \((T_L \times_\tau T_R)(\ell, r) = (T_L(\ell), T_R(r))\) and satisfies \(\pi_K \circ (T_L \times_\tau T_R) = \tau \circ \pi_K\) (in particular, it is a morphism strictly over \(K\) in \(\mathbf{FinSet}/K\) if and only if \(\tau = \mathrm{id}_K\) on the image of \(\pi_K\)).
\item
  \textbf{Seam rupture under an incompatible step:} if for some pair \((\ell_0, r_0) \in L \times_K R\) one has \(\pi_L(T_L(\ell_0)) \neq \pi_R(T_R(r_0))\), then \((T_L(\ell_0), T_R(r_0)) \notin L \times_K R\).
\end{enumerate}
\end{quote}

\emph{Proof.} The fiber \(\pi_K^{-1}(k)\) equals \(\pi_L^{-1}(k) \times \pi_R^{-1}(k)\), so summing over \(k \in K\) yields item (1). In item (2), when \(\pi_L(\ell)=\pi_R(r)\) we have \(\pi_L(T_L(\ell)) = \tau(\pi_L(\ell)) = \tau(\pi_R(r)) = \pi_R(T_R(r))\), so \((T_L(\ell), T_R(r)) \in L \times_K R\), and uniqueness follows because \(p_L\) and \(p_R\) separate points of \(L \times_K R \subseteq L \times R\). Item (3) follows directly from the definition of \(L \times_K R\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.1.5. Structural Packaging of an Ensemble, Three Distinct ``Negations,'' and Belnap's Evidence Lattice Versus Four Zeros}\label{i.1.5.-structural-packaging-of-an-ensemble-three-distinct-negations-and-belnaps-evidence-lattice-versus-four-zeros}

Completing the foundation of Chapter I.1, let us assemble four conceptual tools that operate across all subsequent tiers of the book.

\subsubsection{1. Operator of Structural Packaging of an Ensemble into a Next-Step Unit}\label{operator-of-structural-packaging-of-an-ensemble-into-a-next-step-unit}

When a non-empty candidate ensemble \(E \subseteq U\) (\(E \in \mathcal{P}^+(U) = \mathcal{P}(U) \setminus \{\varnothing\}\)) is singled out inside an ambient carrier \(U\) by a protocol \(\Pi\), and at the next step must be handled as a single addressable unit without losing its internal composition, we use the typed pair of \textbf{packaging and unpacking}: \[i_{\mathrm{str},\Pi} : \mathcal{P}^+(U) \longrightarrow \mathrm{Unit}_\Pi(U), \qquad \mathcal{U}_\Pi : \mathrm{Unit}_\Pi(U) \longrightarrow \mathcal{P}^+(U), \qquad \mathcal{U}_\Pi\bigl(i_{\mathrm{str},\Pi}[E]\bigr) = E.\] Four strict safeguards govern this pair:

\begin{itemize}
\tightlist
\item
  \textbf{Lower bound on address cost and distinction between \(\mathcal{P}^+(U)\) and \(\mathcal{P}(U)\):} the existence of a left inverse \(\mathcal{U}_\Pi(i_{\mathrm{str},\Pi}[E]) = E\) on a family \(\mathcal{E} \subseteq \mathcal{P}^+(U)\) of \(N\) distinct unpackable assemblies implies injectivity of \(i_{\mathrm{str},\Pi}|_{\mathcal{E}}\), and by the pigeonhole principle \(|\mathrm{Unit}_\Pi(U)| \ge N\). For the domain of \textbf{non-empty} ensembles \(\mathcal{P}^+(S_4)\) there are exactly \(|\mathcal{P}^+(S_4)| = 2^4 - 1 = \mathbf{15}\) elements, so in a fixed-length binary code (or for the maximum word length in a self-delimiting/prefix binary code; under variable length with an external free reading boundary, the cost depends on the delimiter convention) their autonomous distinction requires at least \(\lceil \log_2 15 \rceil = \mathbf{4}\) address bits. To include the sixteenth---empty---subset \(\varnothing \notin \mathcal{P}^+(S_4)\), the domain of the operator and decoder must be explicitly extended to a full pair \(i_{\mathrm{full},\Pi} : \mathcal{P}(U) \to \mathrm{Unit}_{\mathrm{full},\Pi}(U)\) with \(\mathcal{U}_{\mathrm{full},\Pi}(i_{\mathrm{full},\Pi}[E]) = E\) across all \(|\mathcal{P}(S_4)| = \mathbf{16}\) subsets (\(\lceil \log_2 16 \rceil = 4\) bits; assigning a single label to distinct assemblies without an external dictionary of capacity \(\ge N\) erases \(N - 1\) distinctions, while the algorithmic access cost is analyzed in Chapters \texttt{I.\dotbrk{}4} and \texttt{I.\dotbrk{}9}).
\item
  \(i_{\mathrm{str},\Pi}[E]\) retains the unpacking route \(\mathcal{U}_\Pi\) rather than collapsing the ensemble into a structureless point.
\item
  The notation \(i_{\mathrm{str},\Pi}\) \textbf{is not the complex imaginary unit} \(i \in \mathbb{C}\) (\(i^2 = -1\)): Chapter \texttt{I.\dotbrk{}1} contains neither the field \(\mathbb{C}\) nor multiplication by \(-1\).
\item
  \textbf{Typed packaging of a syntax tree versus scalar evaluation:} for ordered syntax trees over an operation signature \(\Sigma\), a \textbf{separate typed tree-packaging operator} \(i_{\mathrm{tree}} : \mathrm{Tree}_\Sigma \to \mathrm{Unit}_{\mathrm{tree}}\) with left inverse \(\mathcal{U}_{\mathrm{tree}}\bigl(i_{\mathrm{tree}}[\tau]\bigr) = \tau\) is introduced (trees are not plugged directly into the subset domain \(\mathcal{P}^+(U)\) of \(i_{\mathrm{str},\Pi}\)). Then the trees \(E_+ = \mathrm{Add}(1,2,3)\) and \(E_\times = \mathrm{Mul}(1,2,3)\) remain strictly distinct as packaged structural assemblies (\(i_{\mathrm{tree}}[E_+] \neq i_{\mathrm{tree}}[E_\times]\)), even though the evaluation homomorphism \(\mathrm{eval} : \mathrm{Tree}_\Sigma \to \mathbb{Z}_{>0}\) maps both trees to the same number \(1 + 2 + 3 = 6 = 1 \cdot 2 \cdot 3\).
\end{itemize}

Inside an ensemble \(E \subseteq U\), fixing an answer \(q(x)=b\) to a partial binary question with passport \(\mathfrak{q} \in \mathcal{Q}\) separates \textbf{four} disjoint parts of the carrier: the \textbf{active fiber} \(E \cap F_q(b)\), the \textbf{internal shadow of the opposite binary answer} \((E \cap \mathrm{Dom}(q)) \setminus F_q(b)\) (which coincides with the full difference \(E \setminus F_q(b)\) if and only if \(E \subseteq \mathrm{Dom}(q)\)), the \textbf{rejection domain of the question inside the ensemble} \(E \setminus \mathrm{Dom}(q)\) (returning marker \(\bot_q\)), and the \textbf{external complement of the ensemble} \(U \setminus E\), whereas the passport \(\mathfrak{q}\) itself belongs to the space of questions \(\mathcal{Q}\), not to the state set \(U\).

\subsubsection{\texorpdfstring{2. Three Strictly Distinct ``Negations'' at the Level of Sets, States, and Weights, and Behavior of the Pullback \(T^*\)}{2. Three Strictly Distinct ``Negations'' at the Level of Sets, States, and Weights, and Behavior of the Pullback T\^{}*}}\label{three-strictly-distinct-negations-at-the-level-of-sets-states-and-weights-and-behavior-of-the-pullback-t}

At the level of the book's exact mathematical model, three non-coinciding operations are distinguished:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Set-theoretic subset complement} \(\neg_X A = X \setminus A\) in the Boolean algebra \(\mathcal{P}(X)\), where always \(A \cap \neg_X A = \varnothing\) and \(A \cup \neg_X A = X\).
\item
  \textbf{State-carrier involution} \(\sigma : X \to X\) (\(\sigma^2 = \mathrm{id}_X\)), lifted via the direct image \(\sigma_*(A) = \{\sigma(x) \mid x \in A\}\). On \(S_4\) with \(\sigma(x,c)=(1\oplus x, 1\oplus c)\), for the fiber \(O_0 = \{(0,0),(1,1)\}\) we have \(\sigma_*(O_0) = O_0 \neq O_1 = S_4 \setminus O_0\): the involution permutes points \emph{inside} \(O_0\), whereas complementation sends \(O_0\) \emph{outside} into \(O_1\).
\item
  \textbf{Additive sign inversion} \(v \mapsto -v\) in a module of weights---an operation that appears only in Chapter \texttt{I.\dotbrk{}5}.
\end{enumerate}

Furthermore, for any total transition map \(T : X \to X\), taking the preimage \(T^*(A) = T^{-1}(A)\) commutes with complementation (\(T^*(X \setminus A) = X \setminus T^*(A)\)), and for a partial map \(T : \mathrm{Dom}(T) \to X\) one has \(T^*(X \setminus A) = \mathrm{Dom}(T) \setminus T^{-1}(A)\), whereas the direct image \(T_*(A)\) does not commute with complementation.

\subsubsection{\texorpdfstring{3. Belnap's Four-Valued Evidence Lattice \(\mathcal{F}_4\) Versus Four Operational Zeros}{3. Belnap's Four-Valued Evidence Lattice \textbackslash mathcal\{F\}\_4 Versus Four Operational Zeros}}\label{belnaps-four-valued-evidence-lattice-mathcalf_4-versus-four-operational-zeros}

Suppose two separate channels of evidence operate in a protocol regarding a proposition \(P\): a channel of positive confirmation (\(e_+ \in \{0, 1\}\)) and a channel of refutation (\(e_- \in \{0, 1\}\)). They form the \textbf{four-element space of Belnap--Dunn epistemic statuses} \(\mathcal{F}_4 = \{0, 1\}^2\): \(\bot = (0, 0)\) (no information), \(\mathbf{0} = (0, 1)\) (pure refutation), \(\mathbf{1} = (1, 0)\) (pure confirmation), \(\top = (1, 1)\) (conflicting evidence), equipped with the truth order \(\le_t\) (with involution \(\neg_t(e_+, e_-) = (e_-, e_+)\) fixing both \(\bot\) and \(\top\)) and the information/knowledge order \(\le_k\) (\(\bot \le_k \mathbf{0}, \mathbf{1} \le_k \top\)).

\textbf{Counterexample I.1.2 (Collision of scalar weight difference and sufficiency of a pair of support indicators for \(\mathcal{F}_4\)).} Within Chapter \texttt{I.\dotbrk{}1} itself, the four-valued lattice \(\mathcal{F}_4 = \{0, 1\}^2\) is constructed purely combinatorially as a pair of binary support indicators across two channels; if (looking ahead to numerical counters and signed balance in Chapter \texttt{I.\dotbrk{}5}) the channels accumulate multiplicities \((w_+, w_-) \in \mathbb{Z}_{\ge 0}^2\) while the status in \(\mathcal{F}_4\) is given by the indicator pair \((\min(w_+,1),\, \min(w_-,1)) \in \{0,1\}^2\), any attempt to compress \((w_+, w_-)\) into a single scalar difference \(\Delta w = w_+ - w_- \in \mathbb{Z}\) produces two collisions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Silence \((0, 0) \mapsto \bot\) and symmetric conflict \((1, 1) \mapsto \top\) receive the exact same balance \(\Delta w(0,0) = 0 = \Delta w(1,1)\).
\item
  Asymmetric conflict \((2, 1) \mapsto \top\) (\(w_- = 1 > 0\)) receives the same difference \(\Delta w(2,1) = +1\) as pure confirmation \((1, 0) \mapsto \mathbf{1}\).\\
  Consequently, a scalar difference loses the presence of two kinds of support: for the static question of whether evidence of each sign is present at all (presence threshold \texttt{1} without evidence retraction), it is necessary and sufficient to store \textbf{two binary indicators} \((\min(w_+,1),\, \min(w_-,1)) \in \{0,1\}^2\); if, however, the protocol includes threshold accumulation with threshold \(> 1\) or the operation of \textbf{unit-by-unit retraction (deletion) of a single piece of evidence}, then tracking multiplicities becomes necessary already at threshold \texttt{1}, because after deleting one piece of evidence the multiset \(\{a\}\) becomes \(\varnothing\) (status \(0\)), whereas \(\{a, a\}\) becomes \(\{a\}\) (status \(1\)).
\end{enumerate}

Strict typing forbids conflating the foursome \(\mathcal{F}_4\) with the \textbf{four operational kinds of ``zero and emptiness''}: (1) scale zero \(0 \in V_q\); (2) the zero fiber \(F_q(0) = q^{-1}(0) \subseteq X\); (3) the empty protocol \(w = \varepsilon \in \Pi\); (4) the inapplicability marker \(\bot_q \notin V_q\) when \(x \notin \mathrm{Dom}(q)\).

Finally, let us draw the exact boundary leading into Chapter \texttt{I.\dotbrk{}2}: on the 4-element carrier \(S_4\) there are \texttt{4} states, but \(2^4 = \mathbf{16}\) labeled Boolean predicates \(S_4 \to \{0,1\}\): \texttt{2} constant predicates (\(\varnothing, S_4\)), \texttt{8} odd predicates of cardinality \texttt{1} and \texttt{3}, and exactly \(\binom{4}{2} = \mathbf{6}\) \textbf{balanced labeled questions} of type \texttt{2 + 2}, which upon identifying opposite labelings \(\{q, 1\oplus q\}\) form exactly \textbf{\texttt{3} unlabeled two-class partitions} of type \texttt{2 + 2}---the partitions of the questions \(q_x\), \(q_c\), and \(\beta = q_x \oplus q_c\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.1.6. Categorical Anchoring of the Chapter}\label{i.1.6.-categorical-anchoring-of-the-chapter}

\subsubsection{\texorpdfstring{Block K-I.1.0. Factorization of a Single Question and Totalization of Rejection in \(\mathbf{FinSet}\)}{Block K-I.1.0. Factorization of a Single Question and Totalization of Rejection in \textbackslash mathbf\{FinSet\}}}\label{block-k-i.1.0.-factorization-of-a-single-question-and-totalization-of-rejection-in-mathbffinset}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{FinSet}\) (finite sets and total maps; for a partial question \(q : \mathrm{Dom}(q) \to V_q\), its total completion \(q_\bot : X \to V_q \sqcup \{\bot_q\}\) is likewise constructed as a morphism in \(\mathbf{FinSet}\), whereas passing to the category of pointed finite sets \(\mathbf{FinSet}_*\) requires separately adjoining an external basepoint \(X_* = X \sqcup \{*\}\) with \(q_\bot(*) = \bot_q\), since the carrier \(X\) itself has no distinguished point).
\item
  \textbf{Objects:} candidate carrier \(X\), label scale \(V_q\), and quotient image \(\mathrm{im}(q) = q(X) \cong X / \mathrm{Eq}(q)\).
\item
  \textbf{Morphisms:} canonical epimorphic projection \(\pi_q : X \twoheadrightarrow X / \mathrm{Eq}(q)\) and monomorphic inclusion of realized labels \(\iota_q : X / \mathrm{Eq}(q) \hookrightarrow V_q\), yielding the \texttt{Epi--Mono} factorization \(q = \iota_q \circ \pi_q\).
\item
  \textbf{Construction / universal property:} the quotient \(X / \mathrm{Eq}(q)\) is the coequalizer of the kernel-pair projections \(\mathrm{Eq}(q) \rightrightarrows X\): any map \(f : X \to Z\) constant on the fibers of \(q\) factors uniquely through \(\pi_q\) (\(f = \bar{f} \circ \pi_q\)).
\item
  \textbf{What is preserved:} the partition of the carrier \(X\) into indistinguishability classes is invariant under any scale automorphism \(\tau \in \mathrm{Aut}(V_q)\), since \(\pi_{\tau \circ q} = \pi_q\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} the \texttt{Epi--Mono} factorization endows \(V_q\) with neither a zero nor a group law, and does not guarantee surjectivity of \(q\) onto the entire scale \(V_q\) when \(\iota_q\) is a proper inclusion (\(V_q \setminus \mathrm{im}(q) \neq \varnothing\)).
\end{itemize}

\subsubsection{\texorpdfstring{Block K-I.1.1. Kernel Pair and Intersection of Kernels of Two Questions in \(\mathbf{FinSet}\)}{Block K-I.1.1. Kernel Pair and Intersection of Kernels of Two Questions in \textbackslash mathbf\{FinSet\}}}\label{block-k-i.1.1.-kernel-pair-and-intersection-of-kernels-of-two-questions-in-mathbffinset}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{FinSet}\) (finite sets and total maps).
\item
  \textbf{Objects:} state carrier \(X\), scale \(V\), and kernel relation \(\mathrm{Eq}(q) = X \times_V X = \{(x,y)\in X^2 \mid q(x)=q(y)\}\).
\item
  \textbf{Morphisms:} projections \(p_1, p_2 : X \times_V X \rightrightarrows X\), canonical epimorphism \(\pi_q : X \twoheadrightarrow X/\mathrm{Eq}(q)\), and monomorphism \(\iota_q : X/\mathrm{Eq}(q) \hookrightarrow V\) with \(q = \iota_q \circ \pi_q\).
\item
  \textbf{Construction / universal property:} \(\mathrm{Eq}(q)\) is the pullback (\texttt{Kernel Pair}) of the morphism \(q\) along itself, while \(\pi_q : X \twoheadrightarrow X/\mathrm{Eq}(q)\) is the coequalizer of \((p_1, p_2)\); for a pair of questions \((q_1, q_2)\), the joint kernel \(\mathrm{Eq}(q_{12})\) is the subobject intersection \(\mathrm{Eq}(q_1) \cap \mathrm{Eq}(q_2) \hookrightarrow X \times X\).
\item
  \textbf{What is preserved:} the cardinality \(|X/\mathrm{Eq}(q_{12})|\) and the universal factorization property are invariant under any target-scale automorphisms \(\tau_1 \in \mathrm{Aut}(V_1), \tau_2 \in \mathrm{Aut}(V_2)\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} in the category of commutative monoids \(\mathbf{CMon}\), the preimage of the neutral element \(h^{-1}(0) = X \times_Y \{0\}\) \textbf{does not recover} the kernel pair \(X \times_Y X\) (\texttt{Counterexample I.\dotbrk{}1.\dotbrk{}0b}).
\end{itemize}

\subsubsection{\texorpdfstring{Block K-I.1.2. Coupled Whole with a Seam (\texttt{Pullback}) in \(\mathbf{FinSet}/K\) and Equivariant Base Shifts in \(\mathbf{FinSet}^{\to}\)}{Block K-I.1.2. Coupled Whole with a Seam (Pullback) in \textbackslash mathbf\{FinSet\}/K and Equivariant Base Shifts in \textbackslash mathbf\{FinSet\}\^{}\{\textbackslash to\}}}\label{block-k-i.1.2.-coupled-whole-with-a-seam-pullback-in-mathbffinsetk-and-equivariant-base-shifts-in-mathbffinsetto}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{FinSet}/K\) (slice category of finite sets strictly over a fixed seam base \(K\) for steps with \(\tau = \mathrm{id}_K\)) and arrow category \(\mathbf{FinSet}^{\to}\) for equivariant transitions with nontrivial base evolution \(\tau : K \to K\).
\item
  \textbf{Objects:} local carriers over the seam \((\pi_L : L \to K)\) and \((\pi_R : R \to K)\).
\item
  \textbf{Morphisms:} in \(\mathbf{FinSet}/K\), maps \(f : L \to L'\) satisfying the strict triangle \(\pi'_L \circ f = \pi_L\) (\(\tau = \mathrm{id}_K\)); in \(\mathbf{FinSet}^{\to}\), commutative squares \((T_L, \tau)\) satisfying \(\pi'_L \circ T_L = \tau \circ \pi_L\).
\item
  \textbf{Construction / universal property:} the coupled whole \(L \times_K R\) is the limit of the cospan \(L \xrightarrow{\pi_L} K \xleftarrow{\pi_R} R\) (\texttt{Pullback} in \(\mathbf{FinSet}\), coinciding with the binary product in \(\mathbf{FinSet}/K\)): any pair of morphisms \(g_L : Z \to L,\, g_R : Z \to R\) satisfying \(\pi_L \circ g_L = \pi_R \circ g_R\) factors uniquely through \(L \times_K R\).
\item
  \textbf{What is preserved:} functoriality of the compatible step \((T_L \times_\tau T_R) \circ (S_L \times_\sigma S_R) = (T_L \circ S_L) \times_{\tau \circ \sigma} (T_R \circ S_R)\) in \(\mathbf{FinSet}^{\to}\) (and inside \(\mathbf{FinSet}/K\) when \(\tau = \sigma = \mathrm{id}_K\)) and fiberwise multiplicativity of cardinalities over each \(k \in K\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (i) the limit of the cospan \(L \times_K R\) (\texttt{8} points for \(S_4 \twoheadrightarrow \mathbb{F}_2 \twoheadleftarrow S_4\)) must not be confused with the free product \(L \times R\) (\texttt{16} points), nor with the colimit of the same cospan of surjections (which equals the \texttt{2}-point base \(K\) itself), nor with the dual pushout of the span of inclusions \(S_4 \hookleftarrow \mathbb{F}_2 \hookrightarrow S_4\) (\texttt{6} points); (ii) a morphism with \(\tau \neq \mathrm{id}_K\) on the active seam image \(\mathrm{im}(\pi_K) \subseteq K\) preserves the seam fibration in \(\mathbf{FinSet}^{\to}\) but ceases to be a morphism strictly over \(K\) in \(\mathbf{FinSet}/K\) (whereas values of \(\tau\) outside \(\mathrm{im}(\pi_K)\) do not affect the induced step on \(L \times_K R\)); (iii) if local steps \((T_L, T_R)\) violate compatibility on some coupled pair \((\ell_0, r_0) \in L \times_K R\), i.e., \(\pi_L(T_L(\ell_0)) \neq \pi_R(T_R(r_0))\), they rupture the seam and do not define a map \(L \times_K R \to L \times_K R\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Historical-Philosophical Note: The Conditioned Manifest in S\={a}\d{m}khya and the Superadded Conditioning Factor}\label{historical-philosophical-note-the-conditioned-manifest-in-sux101ux1e43khya-and-the-superadded-conditioning-factor}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif of the classical source.} In k\={a}rik\={a}s \texttt{SK 10--11}, classical S\={a}\d{m}khya lists the marks distinguishing every specific manifest distinction (\emph{vyakta}) from the unmanifest ground (\emph{avyakta}) and from the witness position (\emph{Puru\d{s}a}, \texttt{SK 19--20}): the manifest is conditioned by a cause (\emph{hetumat}), bounded in domain (\emph{avy\={a}pi}), active/mobile (\emph{sakriyam}), plural (\emph{anekam}), supported by a carrier (\emph{\={a}\'{s}ritam}), marked by a distinguishing characteristic (\emph{li\.{n}gam}), and composite (\emph{s\={a}vayavam}). In the neighboring tradition of Advaita Ved\={a}nta (which historically must not be conflated with dualistic S\={a}\d{m}khya), a related intuition of contextual conditioning is expressed by the concept of \emph{up\={a}dhi}---an extrinsic limiting adjunct: a transparent crystal appears colored next to a hibiscus flower until the second participant in the scene is accounted for.
\item
  \textbf{Rigorous articulation in DOT.} In the present chapter this observation is matched with an exact finite diagram: the answer of the comparison window \(\beta(x,c) = x \oplus c\) is born at the encounter of specimen state \(x\) and reference context \(c\), does not belong to an isolated \(x\), and admits unique recovery of the full pair via either of the two symmetric decoders \(d_c(\beta,c) = (\beta \oplus c, c)\) and \(d_x(\beta,x) = (x, \beta \oplus x)\).
\item
  \textbf{Boundary of the comparison.} The observer's position \(\mathcal{O} \notin X\) is a role condition of the contract \(\Gamma\), \textbf{not} a ``fifth element'' adjoined to the four-element carrier \(S_4\); and neither the four non-empty intersection criterion of Theorem \texttt{I.\dotbrk{}1.\dotbrk{}1} nor the universal property of the fiber product \(L \times_K R\) in Theorem \texttt{I.\dotbrk{}1.\dotbrk{}3} is deduced from the texts of S\={a}\d{m}khya or Advaita.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}2}}{Transition to Chapter I.2}}\label{transition-to-chapter-i.2}

We have fixed the operational contract \(\Gamma\), separated the observer's position (\(\mathcal{O} \notin X\)) from a single flash of the window, established the exact criterion for the birth of the four-state polar cell \(S_4\), verified both decoders of the comparison question \(\beta = x \oplus c\), and derived the law of coupling two systems along a shared seam \(L \times_K R\).

We continue these results in the chapters ahead:

\begin{itemize}
\tightlist
\item
  in the next \textbf{Chapter \texttt{I.\dotbrk{}2}}, we incorporate partial transitions with blocking, multivalued relations, and the triangle of switching two-element slices on \(S_4\), in order to determine how questions and all \(2^4 = 16\) predicates pull back against an action and where nontrivial holonomy arises at the junction of regimes;
\item
  and in \textbf{Chapter \texttt{I.\dotbrk{}3}}, we unfold single-step transfer into a multi-step tower and ask how many distinctions of the present memory must retain so as not to lose a single future answer under any admissible sequence of steps.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport of Chapter \texttt{I.\dotbrk{}1} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport of Chapter I.1 (Book I v4.0)}}\label{verifiability-passport-of-chapter-i.1-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical book node:} \texttt{N01} (operational contract \(\Gamma\), primacy of two-class partition, conditions \((Z_D, Z_C, Z_F)\) and \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\) with the \(\mathrm{Eq}(q)\) fiber-crossing criterion, polar cell \(S_4\), comparison question \(\beta = x \oplus c\), background of agreement \(O_0\) vs.~figure of discrepancy \(O_1\) and both decoders \(d_c, d_x\), fibered seam \(L \times_K R\), address cost \(i_{\mathrm{str},\Pi}\), and Belnap lattice \(\mathcal{F}_4\)).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded mode, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I01-A} (primacy of \(\mathrm{Eq}(q)\), countermodels for \((Z_D, Z_C, Z_F)\) on cardinalities \texttt{2} and \texttt{3}, saturation homomorphism on the monoid \((\{0,1,2\},\max,0)\) with \(h^{-1}(0)=\{0\}\) and \(|\mathrm{Eq}(h)|=5\)) and \texttt{GATE-I01-B} (criterion \(|X/\mathrm{Eq}(q_{12})|=4\) on cardinalities \texttt{3, 4, 5}, both decoders \(d_c, d_x\), fiber product \(|S_4 \times_{\mathbb{F}_2} S_4|=8\), symmetry groups \texttt{48 /\dotbrk{} 16 /\dotbrk{} 8 /\dotbrk{} 4}, and scalar-difference collision on \(\mathcal{F}_4\)).
\item
  \textbf{Specification index \texttt{Lean 4} (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}E0.\dotbrk{}partition\_\dotbrk{}relabel}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}joint\_\dotbrk{}image\_\dotbrk{}four}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}three\_\dotbrk{}state\_\dotbrk{}counterexample}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}seam\_\dotbrk{}pullback\_\dotbrk{}step}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}relabel\_\dotbrk{}kernel}.
\item
  \textbf{Complete 8-point figure passports \texttt{Figs. I.\dotbrk{}1.\dotbrk{}1--I.\dotbrk{}1.\dotbrk{}2} and academic bibliography:} placed in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.2. Partial Actions, Relations, and Question Transfer}\label{chapter-i.2.-partial-actions-relations-and-question-transfer}

In Chapter \texttt{I.\dotbrk{}1} we intentionally kept the scene mostly static: two independent binary questions \(q_x, q_c : X \to \{0,1\}\) carved out the four-element quotient \(S_4\), and once the bijective scale encodings \(\iota_x, \iota_c\) were fixed, the polarity comparison \(\beta(x,c) = x \oplus c\) emerged with its two symmetric decoders \(d_c(\beta, c) = (\beta \oplus c, c)\) and \(d_x(\beta, x) = (x, x \oplus \beta)\). Let us immediately recall two starting landmarks: the reference coordinate \(c\) is a designated named comparison slot, not automatically ``zero'' or a ``geometric midpoint,'' and the six fields of the operational contract \(\Gamma\) do not by themselves create \(2^6\) independent states.

Now let us take the first step inside the scene itself---of the kind that actually occurs in instruments and protocols where some levers are locked by a mechanical stop, some transitions branch, and the observer compares readings across different local regimes. We will construct the exact algebra of partial maps \(\mathbf{Par}\) and binary relations \(\mathbf{Rel}\), derive the law of the shadow boundary in Lawvere's Boolean hyperdoctrine \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\), unfold the complete lattice of all \texttt{16} predicates on \(S_4\), compute the holonomy of the regime triangle \(H_3\), and analyze the asymmetry between the forward pushforward of states and the backward pullback of questions.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.2.1. A Tangible Scene: A Two-Door Airlock, a Locked Lever, and the Exact Witness of Lost Descent \texttt{01 /\dotbrk{} 10}}{\S{}I.2.1. A Tangible Scene: A Two-Door Airlock, a Locked Lever, and the Exact Witness of Lost Descent 01 / 10}}\label{i.2.1.-a-tangible-scene-a-two-door-airlock-a-locked-lever-and-the-exact-witness-of-lost-descent-01-10}

Imagine an airlock with two doors in series: a left door \(x \in \{0, 1\}\) and a right door \(y \in \{0, 1\}\) (\texttt{0} --- closed, \texttt{1} --- open). On the cover of the airlock only a single mismatch (parity) indicator is lit: \[q(x, y) \;=\; x \oplus y \;\in\; \{0, 1\},\] partitioning the four states \(S_4 = \{00, 01, 10, 11\}\) into two fibers of two points each: \[O_0 = \{00, 11\} \quad (\text{doors in the same position, } q = 0), \qquad O_1 = \{01, 10\} \quad (\text{doors in different positions, } q = 1).\] Outside, two levers are brought out:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The bypass lever \texttt{T} (``open the right door if the left door is open''):} the everywhere-defined rule \[T(x, y) \;=\; (x,\; x \lor y).\]
\item
  \textbf{The interlocked purge lever \texttt{T\_\dotbrk{}lock}:} maps \texttt{00 \ensuremath{\mapsto} 00}, \texttt{01 \ensuremath{\mapsto} 01}, \texttt{10 \ensuremath{\mapsto} 10}, but when both doors are open (\texttt{11}) a safety catch engages---the lever mechanically refuses to turn, returning the \textbf{action inadmissibility marker} \(\bot_{\mathcal{A}} \notin S_4\) (\(\mathrm{Dom}(T_{\mathrm{lock}}) = \{00, 01, 10\}\)).
\end{enumerate}

Let us try to predict the future reading of the indicator \(q\) knowing only its current answer.

\begin{itemize}
\tightlist
\item
  Look first at the fiber of matched doors \(O_0 = \{00, 11\}\) under the bypass lever \(T(x,y) = (x, x \lor y)\). In state \texttt{00} both doors are closed: \(T(0,0) = (0,0)\), and the indicator shows \(q(0,0) = 0\). In state \texttt{11} both doors are already open: \(T(1,1) = (1,1)\), and the indicator \textbf{again shows \(0\)}. Contrary to hasty intuition, \textbf{the pair \texttt{00 /\dotbrk{} 11} remains indistinguishable after the step \(T\)} (\(q(T(00)) = 0 = q(T(11))\)).
\item
  Where does predictability from the single bit \(q\) actually break down? On the odd fiber \textbf{\(O_1 = \{01, 10\}\)}. Before pulling the lever, both states yield the same answer \(q(0,1) = q(1,0) = 1\). Now pull \(T\): \[T(0, 1) = (0, 0 \lor 1) = (0, 1) \implies q(T(0,1)) = 1, \qquad T(1, 0) = (1, 1 \lor 0) = (1, 1) \implies q(T(1,0)) = 0!\] The pair \textbf{\texttt{01 /\dotbrk{} 10}} (rather than \texttt{00 /\dotbrk{} 11}) provides the exact witness that the pullback question \((T^*q)(x,y) = q(T(x,y)) = x \oplus (x \lor y) = \bar{x} \land y\) ceases to be constant on the fiber \(O_1\) and requires going beyond the single bit \(q\).
\item
  Under the interlocked lever \(T_{\mathrm{lock}}\), by contrast, it is the even fiber \(O_0 = \{00, 11\}\) that splits---and it does so without the slightest change of states on its domain of definition: at \texttt{00} the action is admissible, whereas at \texttt{11} in the same fiber it is blocked (\(\bot_{\mathcal{A}}\)). Action failure \(\bot_{\mathcal{A}}\) and reading failure \(\bot_q\) are distinct typed outcomes outside \(\{0, 1\}\) that must never be recorded as the number \texttt{0}.
\end{itemize}

{\fontsize{6.36pt}{7.5pt}\selectfont\begin{verbatim}
   (a) Bypass lever T(x,y) = (x, x OR y)                  (b) Partial lever T_lock and hidden group V_4
       under parity window q(x,y) = x (+) y:                   on the same fibers O_0 = {00,11}, O_1 = {01,10}:

       Fiber O_0 (q=0):  00 (<-)          11 (<-)                 00 (<-)               11 --X--> _|__A (interlocked!)
       [NOT a witness!]  q(T(00))=0 == q(T(11))=0           Dom(T_lock)={00,01,10} NOT saturated by Eq(q)!

       Fiber O_1 (q=1):  01 (<-)          10 ---T---> 11       Four steps V_4 preserving partition {O_0,O_1} as a fiber pair:
       [WITNESS!]        q(T(01))=1 != q(T(10))=0           id,  sigma_pi(x,c)=(1(+)x,1(+)c) [preserve each fiber],
                                                            K_x(x,c)=(1(+)x,c), K_c(x,c)=(x,1(+)c) [swap O_0<->O_1]
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}2.\dotbrk{}1}:} behavior of the two levers on the four-element two-door square \(S_4 = \{00, 01, 10, 11\}\) under the parity window \(q(x,y) = x \oplus y\). In panel (a), the functional graph of the everywhere-defined step \(T(x,y) = (x, x \lor y)\) has three self-loops (\texttt{00\ensuremath{\circlearrowleft}, 01\ensuremath{\circlearrowleft}, 11\ensuremath{\circlearrowleft}}) and one transition \texttt{10 \ensuremath{\to} 11}, so the sole witness of future-answer splitting is the odd pair \texttt{(01, 10)} (\(q(T(01)) = 1 \neq 0 = q(T(10))\)). In panel (b), the partial lever \(T_{\mathrm{lock}}\) sends the point \texttt{11} to the interlock marker \(\bot_{\mathcal{A}}\), making the even pair \texttt{(00, 11)} the witness of unsaturated admissibility, whereas the bijections of the square that preserve the partition \(\{O_0, O_1\}\) as a pair of fibers form the dihedral group \(D_4\) of order \texttt{8} with its commutative bitwise-shift subgroup \(V_4 = \{\mathrm{id}, \sigma_\pi, K_x, K_c\}\) of order \texttt{4}.

Let us record three methodological safeguards around this scene right away:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Mandatory declaration of the polarity of \(\beta\) before computing \(T^*\beta\).} For the reversible mixing step \(T_{\mathrm{mix}}(x, c) = (x \oplus c, c)\) under the canonical mismatch polarity \(\beta(x,c) = x \oplus c\), the pullback gives \((T_{\mathrm{mix}}^*\beta)(x,c) = (x \oplus c) \oplus c = x\); if one locally replaces the question by the opposite match polarity \(\widetilde{\beta}(x,c) = 1 \oplus x \oplus c\), then \((T_{\mathrm{mix}}^*\widetilde{\beta})(x,c) = 1 \oplus x\). One cannot transfer a formula without declaring the chosen polarity.
\item
  \textbf{Asymmetry or non-equivariance of a step does NOT by itself break descent.} The constant reset \(T_{\mathrm{const}}(x,y) = (1,0)\) does not commute with the door swap \(\sigma(x,y) = (y,x)\) (\(\sigma T_{\mathrm{const}} \equiv (0,1) \neq (1,0) \equiv T_{\mathrm{const}}\sigma\)), yet it descends to the constant parity answer \(\widehat{T}_{\mathrm{const}}(b) = 1\) (unlike reset to \((0,0)\), which is \(\sigma\)-invariant); and the flip \(K_c(x,c) = (x, 1 \oplus c)\) descends to \(b \mapsto 1 \oplus b\). To lose descent, one must exhibit a pair of equivalent states with inequivalent images (such as \texttt{01 /\dotbrk{} 10} for \(T(x,y)=(x,x\lor y)\)).
\item
  \textbf{The order of a symmetry group is not the period of an individual action, and the graph of elementary steps is not deduced from composition alone.} The group \(D_4\) of all bijections of \(S_4\) preserving the partition \(\{O_0, O_1\}\) has order \(|D_4| = 8\), yet the period of every individual transformation \(g \in D_4\) divides \texttt{4} and equals \texttt{1}, \texttt{2}, or \texttt{4} (no single element traverses an \texttt{8}-step cycle). When a graph of admissible elementary steps and their inverses is fixed on a finite carrier, the choice of generating edges belongs to the operational contract rather than following from the group multiplication table alone.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.2.2. Partial Actions (\(\mathbf{Par}\)), the Category of Relations (\(\mathbf{Rel}\)), Galois Connections, and Composable Histories}{\S{}I.2.2. Partial Actions (\textbackslash mathbf\{Par\}), the Category of Relations (\textbackslash mathbf\{Rel\}), Galois Connections, and Composable Histories}}\label{i.2.2.-partial-actions-mathbfpar-the-category-of-relations-mathbfrel-galois-connections-and-composable-histories}

Before turning to multi-step compositions, let us fix an explicit typing convention for the operational contract from Chapter \texttt{I.\dotbrk{}1} that rules out the ambiguity of ``bare button names.''

\textbf{Typing of named actions in the six-tuple contract \(\Gamma\).} In the six-component notation for an operational contract \(\Gamma = (X, \mathcal{Q}, \mathcal{A}, \{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}}, \Pi, \Phi)\), every element \(a \in \mathcal{A}\) is a \textbf{typed named action} \(a = (\mathrm{name}_a,\, T_a : \mathrm{Dom}(T_a) \to X)\), i.e., it unambiguously carries its partial transition map \(T_a\) (while the fourth entry explicitly highlights the compatible family of domains of admissibility \(\{\mathrm{Dom}(T_a)\}_{a \in \mathcal{A}}\)). Equality of two contracts includes equality of the partial maps \(T_a\) themselves. \emph{(If \(\mathcal{A}\) were understood merely as a set of bare button labels without the maps \(T_a\), then on \(X = \{0, 1\}\) with a single button \(\mathrm{name}_a\), full admissibility \(\mathrm{Dom}(T_a) = X\), and question \(q(x) = x\), two distinct dynamics \(T_a = \mathrm{id}_X\) and \(T_a(x) = 1 - x\) would share identical bare fields while producing opposite future answers \(q(T_a(0)) = 0 \neq 1\).)}

Let us now formalize the transfer of partial questions and multi-valued transitions by strict definitions and theorems.

\begin{quote}
\textbf{Definition I.2.1 (Partial maps, composition of admissibility domains, and pullback of a partial question).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A \textbf{partial map} \(T : X \rightharpoonup Y\) is a pair \((D_T, T_0)\), where \(D_T = \mathrm{Dom}(T) \subseteq X\) is the domain of admissibility and \(T_0 : D_T \to Y\) is an ordinary map of sets (in totalized notation \(T_\bot : X \to Y \sqcup \{\bot_{\mathcal{A}}\}\) we set \(T_\bot(x) = \bot_{\mathcal{A}} \notin Y\) for \(x \notin D_T\)).
\item
  For \(T : X \rightharpoonup Y\) and \(U : Y \rightharpoonup Z\), the \textbf{composition of partial maps} \(U \circ T : X \rightharpoonup Z\) has as its domain of admissibility the preimage \[D_{U \circ T} \;=\; \{x \in D_T \mid T(x) \in D_U\} \;=\; T_0^{-1}(D_U) \subseteq D_T,\] and acts by the rule \((U \circ T)(x) = U(T(x))\) for \(x \in D_{U \circ T}\).
\item
  For a partial question \(q : D_q \to V_q\) (\(D_q = \mathrm{Dom}(q) \subseteq Y\)), its \textbf{contravariant transfer (pullback)} along \(T : X \rightharpoonup Y\) is the partial question \(T^* q = q \circ T : D_{T^* q} \to V_q\) with domain \(D_{T^* q} = \{x \in D_T \mid T(x) \in D_q\} \subseteq X\) and value \((T^* q)(x) = q(T(x))\); for a subset (event) \(B \subseteq Y\) we set \(T^*(B) = \{x \in D_T \mid T(x) \in B\}\).
\end{enumerate}
\end{quote}

Pay special attention to domains of definition when comparing ``before and after a step'': for distinct carriers \(Y \neq X\), the original question \(q\) lives on \(Y\) whereas the pulled-back question \(T^* q\) lives on \(X\); a direct pointwise comparison of substantive answers \(q(x)\) and \((q \circ T)(x)\) makes sense for a \textbf{partial endomorphism of one and the same carrier (\(Y = X\))} and is legitimate strictly on their common domain of definition \(D_q \cap D_{T^* q}\). One must never replace failure \(\bot_q\) by an identity answer or declare a discrepancy outside the common domain to be a dynamical shift: for instance, on \(X = \{0, 1, 2\}\) with \(D_q = \{0, 1\}\), \(D_T = \{0, 1, 2\}\), and \(T(0) = T(1) = 2,\, T(2) = 0\), we have \(D_{q \circ T} = \{2\}\) and \(D_q \cap D_{q \circ T} = \varnothing\), so the discrepancy between the totalized tables is generated entirely by the disjointness of their domains.

\begin{quote}
\textbf{Theorem I.2.1 (Composition laws in \(\mathbf{Par}\), relative complement, and criterion for joint partial descent).}\\
\emph{Classical foundation.} Laws of composition of partial maps are properties of the classical category \(\mathbf{Par}\) (equivalent to pointed sets); relative complement of domains of definition is Boolean algebra of subsets. \emph{Contribution of this book:} Contravariant transfer of readings \(T^\sharp q\) along a partial step separating blocking \(\bot_A \notin X\) from the false answer \(0\), plus exact criterion of joint partial descent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The category \(\mathbf{Par}\) and contravariance of transfer:} composition of partial maps is associative (\(W \circ (U \circ T) = (W \circ U) \circ T\) with common domain \(\{x \in D_T \mid T(x) \in D_U \land U(T(x)) \in D_W\}\)) with identities \(\mathrm{id}_X\) (\(D_{\mathrm{id}_X} = X\)), and pullback is contravariant: \[(U \circ T)^* q \;=\; T^*(U^* q), \qquad\qquad \mathrm{id}_X^* q \;=\; q.\]
\item
  \textbf{Law of relative complementation inside the admissibility domain:} for any \(T : X \rightharpoonup Y\) and any \(B \subseteq Y\), the preimage operator \(T^* : \mathcal{P}(Y) \to \mathcal{P}(X)\) preserves intersections and unions (defining a Boolean algebra homomorphism onto the restricted algebra \(\mathcal{P}(D_T)\) with unit \(D_T\)), but when \(D_T \subsetneq X\) it fails to preserve the unit and complement in all of \(\mathcal{P}(X)\), mapping \(Y \setminus B\) to the \textbf{relative complement inside \(D_T\)}: \[T^*(Y \setminus B) \;=\; D_T \setminus T^*(B) \;\subsetneq\; X \setminus T^*(B) \quad (\text{whenever } D_T \subsetneq X).\]
\item
  \textbf{Criterion for joint partial descent:} let \(\pi : X \twoheadrightarrow M\) be a surjective projection. A pair consisting of a partial question \(q : D_q \to V_q\) on \(X\) and a partial action \(T : D_T \to X\) descends uniquely to a partial question \(\widehat{q} : \widehat{D}_q \to V_q\) and a partial step \(\widehat{T} : \widehat{D}_T \to M\) on \(M\) satisfying \(D_q = \pi^{-1}(\widehat{D}_q)\), \(q = \widehat{q} \circ \pi|_{D_q}\), \(D_T = \pi^{-1}(\widehat{D}_T)\), and \(\pi \circ T = \widehat{T} \circ \pi|_{D_T}\) \textbf{if and only if} both domains \(D_q, D_T\) are saturated with respect to \(\mathrm{Eq}(\pi)\) (\(x \sim_\pi x' \implies [x \in D_q \iff x' \in D_q] \land [x \in D_T \iff x' \in D_T]\)), the question \(q\) is constant on fibers of \(\pi\) inside \(D_q\), and for all \(x, x' \in D_T\) the equality \(\pi(x) = \pi(x')\) implies \(\pi(T(x)) = \pi(T(x'))\). In this case descent commutes with composition: \(\widehat{U \circ T} = \widehat{U} \circ \widehat{T}\) with saturated domain \(D_{U\circ T} = \pi^{-1}(D_{\widehat{U}\circ\widehat{T}})\).
\end{enumerate}
\end{quote}

\emph{Proof.} (1) The condition \(x \in D_{(W\circ U)\circ T}\) means \(x \in D_T\) and \(T(x) \in D_{W\circ U} = \{y \in D_U \mid U(y) \in D_W\}\), which coincides with \(x \in D_{U\circ T}\) and \((U\circ T)(x) \in D_W\), i.e., \(x \in D_{W\circ(U\circ T)}\); on this common domain the values equal \(W(U(T(x)))\). Substituting \(W = q\) yields \((U\circ T)^* q = T^*(U^* q)\). (2) By definition, \(x \in T^*(Y \setminus B) \iff (x \in D_T \land T(x) \notin B) \iff x \in D_T \setminus T^*(B)\); if there exists \(x_0 \in X \setminus D_T\), then \(x_0 \notin T^*(B)\), hence \(x_0 \in X \setminus T^*(B)\) whereas \(x_0 \notin D_T \setminus T^*(B)\). (3) Necessity of domain saturation and fiberwise compatibility follows from \(D_q = \pi^{-1}(\widehat{D}_q)\), \(D_T = \pi^{-1}(\widehat{D}_T)\), \(q = \widehat{q}\circ\pi|_{D_q}\), and \(\pi\circ T = \widehat{T}\circ\pi|_{D_T}\); conversely, under saturation we set \(\widehat{D}_q = \pi(D_q)\), \(\widehat{D}_T = \pi(D_T)\), \(\widehat{q}(\pi(x)) = q(x)\), and \(\widehat{T}(\pi(x)) = \pi(T(x))\). For \(U, T\) with these properties, \(x \in D_{U\circ T} \iff x \in \pi^{-1}(\widehat{D}_T) \land \pi(T(x)) \in \widehat{D}_U \iff \pi(x) \in D_{\widehat{U}\circ\widehat{T}}\). \(\square\)

Let us emphasize the strict separation between four different operations on a system: a bijective change of coordinates \(X \xrightarrow{\sim} X'\) alters neither cardinality nor dynamics; a quotient \(\pi : X \twoheadrightarrow M\) glues indistinguishable states; a carrier extension \(X \hookrightarrow \widetilde{X}\) adds hidden memory; and realizability in a generator library requires expressibility of a step through allowed elementary actions---thus on two points, out of \((2+1)^2 = 9\) partial and \(2^2 = 4\) total maps, the involution \(\neg(x)=1\oplus x\) does not belong to the closure \(\langle \{\mathrm{id}\} \rangle = \{\mathrm{id}\}\), while in the six-bit three-pair testbed (which we will analyze completely in Lemma \texttt{I.\dotbrk{}3.\dotbrk{}5} of the next chapter) adding each new named pair-flip \(F_j\) expands precisely the family of admissible actions \(\mathcal{A}\), lifting the required memory step by step along the ladder \texttt{4, 6, 8, 8}.

When a single step can send a state to several admissible successors, or when we invert a non-injective action, partial maps embed into the \textbf{category of binary relations \(\mathbf{Rel}\)}.

\begin{quote}
\textbf{Theorem I.2.2 (Galois adjunction \(\exists_R \dashv \forall_R\) in the category of relations \(\mathbf{Rel}\), vacuous truth, and counterexamples to adjunction and intersection preservation).}\\
\emph{Classical foundation.} The calculus of binary relations goes back to Peirce--Schr\"oder--Tarski relation algebra (category \(\mathbf{Rel}\)), and the adjunction \(\exists_R \dashv \forall_R\) is a classical Galois connection (Lawvere, 1969). \emph{Contribution of this book:} Strict typing of modal preimages \(\exists_R, \forall_R\) by reading direction and minimal counterexamples on dead-end states showing where replacing \(\forall_R\) by \(R^{-1}\) breaks the adjunction. For any binary relation \(R \subseteq X \times Y\), define the directionally typed operators:

\begin{itemize}
\tightlist
\item
  \textbf{direct existential image} \(\exists_R : \mathcal{P}(X) \to \mathcal{P}(Y)\), \(\exists_R(A) = \{y \in Y \mid \exists x \in A,\; (x, y) \in R\}\);
\item
  \textbf{pullback universal preimage} \(\forall_R : \mathcal{P}(Y) \to \mathcal{P}(X)\), \(\forall_R(B) = \{x \in X \mid \forall y \in Y,\; (x, y) \in R \implies y \in B\}\);
\item
  \textbf{converse (transposed) relation} \(R^\dagger = \{(y, x) \in Y \times X \mid (x, y) \in R\} \subseteq Y \times X\).\\
  Then the following four statements hold:
\end{itemize}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exact Galois adjunction:} for all subsets \(A \subseteq X\) and \(B \subseteq Y\), \[\exists_R(A) \subseteq B \;\Longleftrightarrow\; A \subseteq \forall_R(B),\] where \(\exists_R\) preserves arbitrary unions (\(\exists_R(\varnothing) = \varnothing\)) and \(\forall_R\) preserves arbitrary intersections (\(\forall_R(Y) = X\)).
\item
  \textbf{Vacuous truth on dead-end states and failure of adjunction for \(\forall_R^{\neq\varnothing}\):} if the successor slice \(R(x) = \{y \in Y \mid (x,y) \in R\}\) is empty (\(R(x) = \varnothing\)), then \(x \in \forall_R(B)\) for \textbf{every} \(B \subseteq Y\) (\(\forall_R(\varnothing) = \{x \in X \mid R(x) = \varnothing\}\)). If one adds an existential exit requirement and considers \(\forall_R^{\neq\varnothing}(B) := \{x \in X \mid R(x) \neq \varnothing \land R(x) \subseteq B\}\), then on two-point carriers \(X = Y = \{0, 1\}\) the operator changes on \textbf{\texttt{28} out of \texttt{64}} pairs \((R, B)\) and \textbf{breaks the Galois equivalence \(\exists_R(A) \subseteq B \iff A \subseteq \forall_R^{\neq\varnothing}(B)\) on exactly \texttt{46} out of \texttt{256} triples \((R, A, B)\)} (for instance, when \(R = \varnothing\), \(A = \{0\}\), \(B = \varnothing\), the left-hand side \(\exists_\varnothing(\{0\}) = \varnothing \subseteq \varnothing\) is true, whereas the right-hand side \(\{0\} \subseteq \forall_\varnothing^{\neq\varnothing}(\varnothing) = \varnothing\) is false).
\item
  \textbf{De Morgan duality between \(\exists_{R^\dagger}\) and \(\forall_R\):} the relational preimage \(\exists_{R^\dagger}(B) = \{x \in X \mid \exists y \in B,\; (x, y) \in R\}\) is linked to \(\forall_R\) by the exact identity \(\forall_R(B) = X \setminus \exists_{R^\dagger}(Y \setminus B)\).
\item
  \textbf{Two mandatory failures of intersection preservation:} first, for the merging relation \(R_{\mathrm{merge}} = \{(x_1, y), (x_2, y)\} \subseteq \{x_1, x_2\} \times \{y\}\), the direct existential image fails to preserve intersections: \(\exists_{R_{\mathrm{merge}}}(\{x_1\} \cap \{x_2\}) = \varnothing \neq \{y\} = \exists_{R_{\mathrm{merge}}}(\{x_1\}) \cap \exists_{R_{\mathrm{merge}}}(\{x_2\})\); second, the converse \(R^\dagger\) need not be an inverse: for an arbitrary relation even the equality \(R^\dagger \circ R = \Delta_X\) does not guarantee single-valuedness (on \(X=\{x\}, Y=\{0,1\}\) the multi-valued \(R=\{(x,0),(x,1)\}\) gives \(R^\dagger \circ R = \Delta_X\); two-sided invertibility in \(\mathbf{Rel}\) requires both \(R^\dagger \circ R = \Delta_X\) and \(R \circ R^\dagger = \Delta_Y\), i.e., the graph of a bijection), and for the branching relation \(R_{\mathrm{branch}} = \{(1, 1), (1, 2)\}\) on \(\{1, 2\}\) the preimage \(\exists_{R_{\mathrm{branch}}^\dagger}\) loses intersections: \[\exists_{R_{\mathrm{branch}}^\dagger}(\{1\}) \cap \exists_{R_{\mathrm{branch}}^\dagger}(\{2\}) \;=\; \{1\} \cap \{1\} \;=\; \{1\} \;\neq\; \varnothing \;=\; \exists_{R_{\mathrm{branch}}^\dagger}(\{1\} \cap \{2\}).\]
\end{enumerate}
\end{quote}

\emph{Proof.} (1) The condition \(\exists_R(A) \subseteq B\) is equivalent to \(\forall x \in X\,\forall y \in Y,\; (x \in A \land (x,y) \in R) \implies y \in B\), which by permuting premises yields \(A \subseteq \forall_R(B)\). (2) When \(R(x) = \varnothing\), the implication \((x,y) \in R \implies y \in B\) holds vacuously for all \(y \in Y\), whereas in \(\forall_R^{\neq\varnothing}(B)\) all points with an empty slice are forcibly removed; the exact counts \texttt{28 /\dotbrk{} 64} and \texttt{46 /\dotbrk{} 256} on \(|X|=|Y|=2\) are verified by exhaustive enumeration of all pairs and triples. (3) The negation of \(\forall y\, ((x,y) \in R \implies y \in B)\) is \(\exists y \in Y \setminus B,\; (x,y) \in R\). (4) Direct substitution of \(R_{\mathrm{merge}}\) and \(R_{\mathrm{branch}}\) gives the stated set inequalities. \(\square\)

Let us also show here how, in a model of composable histories, three relative parity bits on the segments of a history satisfy an additive compatibility law, yet once the step range is \(\ge 2\) they cease to exhaust the history itself.

\begin{quote}
\textbf{Lemma I.2.1 (Composable three-point histories and the reconstruction defect from three parity bits).}\\
\emph{Classical foundation.} Composition of binary relations over the Boolean semiring vs.~integer multiplication of path matrices---standard distinction between categories \(\mathbf{Rel}\) and \(\mathbf{Mat}_{\mathbb{Z}}\). \emph{Contribution of this book:} Explicit finite witness of path-multiplicity erasure (\texttt{2 \ensuremath{\to} 1}) under relational composition that forgets an intermediate seam. Let finite histories across three consecutive ticks \(m < n < p\) be given by triples \((c, i, j)\), where \(c \in C = \{0, 1\}\) is the reference label at the initial instant \(m\), and \(i \in \{0, \dots, d_1\}\), \(j \in \{0, \dots, d_2\}\) are non-negative increments on the segments \(m \to n\) and \(n \to p\) (total increment \(k = i + j\) on \(m \to p\)). Assign to each history the triple of relative parity bits on the faces \((n,p)\), \((m,p)\), and \((m,n)\): \[q_{\triangle}(c, i, j) \;=\; \bigl(j \bmod 2,\;\; (i + j) \bmod 2,\;\; i \bmod 2\bigr) \;\in\; \{0, 1\}^3.\] Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For any \(d_1, d_2 \ge 1\), the image of \(q_\triangle\) coincides with the 4-element even shell \(R_0 = \{(x, y, z) \in \{0,1\}^3 \mid x \oplus y \oplus z = 0\}\) (\(|R_0| = 4\)), independent of \(c\).
\item
  For unit steps \(d_1 = d_2 = 1\) (\(2 \times 2 \times 2 = 8\) histories), the pair \((c, q_\triangle(c,i,j))\) uniquely reconstructs the history (\texttt{8} histories bijectively decompose into \texttt{4} fibers of size \texttt{2}), while forgetting the reference \(c\) yields the compression \texttt{8 \ensuremath{\to} 4}.
\item
  Already for \(d_1 = d_2 = 2\), there are \(2 \times 3 \times 3 = \mathbf{18}\) histories and \(3 \times 3 = \mathbf{9}\) increment pairs \((i, j)\), whereas \(q_\triangle\) still distinguishes only \textbf{\texttt{4}} even classes in \(R_0\) with non-uniform fiber sizes \textbf{\texttt{8, 4, 4, 2}} (\(8 + 4 + 4 + 2 = 18\); for fixed \(c\), fibers of size \texttt{4, 2, 2, 1} for even, mixed, and odd increments). Meanwhile, the integer carry bit between the least significant residues \(\mathrm{carry}(i \bmod 2,\, j \bmod 2) = \frac{(i \bmod 2) + (j \bmod 2) - ((i+j) \bmod 2)}{2} \in \{0, 1\}\) \textbf{is computable from the retained parity triple \(q_\triangle\) itself} (taking the value \texttt{1} precisely on the class \((1, 0, 1)\) of odd steps \(i \equiv j \equiv 1 \pmod 2\)), whereas inside the multi-point fibers of \(q_\triangle\) what is irreversibly lost is the pair of \textbf{higher binary quotients of the increments} \(\bigl(\lfloor i/2 \rfloor,\, \lfloor j/2 \rfloor\bigr)\): thus the histories with \((i, j) = (0, 0)\) and \((i, j) = (2, 0)\) share the same parity triple \((0, 0, 0)\) and the same low-bit carry \texttt{0}, but have different integer increments.
\end{enumerate}
\end{quote}

\emph{Proof.} The congruence \((j \bmod 2) \oplus ((i+j) \bmod 2) \oplus (i \bmod 2) = 0\) holds identically in \(\mathbb{F}_2\), and already for \(i, j \in \{0, 1\}\) all \texttt{4} solutions \((0,0,0), (1,1,0), (0,1,1), (1,0,1) \in R_0\) are attained. When \(d_1 = d_2 = 2\), the set \(\{0, 1, 2\}\) contains \texttt{2} even numbers (\texttt{0, 2}) and \texttt{1} odd number (\texttt{1}), so the number of pairs \((i, j)\) with parities \texttt{(0,0), (0,1), (1,0), (1,1)} equals \(2\cdot 2 = 4\), \(2\cdot 1 = 2\), \(1\cdot 2 = 2\), and \(1\cdot 1 = 1\) (sum \texttt{9}), and multiplying by \(|C| = 2\) gives fiber sizes \texttt{8, 4, 4, 2} (sum \texttt{18}). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.2.3. Lawvere's Boolean Hyperdoctrine \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\), the Shadow Boundary \(\partial_\pi(S)\), and Failure of Beck--Chevalley Outside Pullback Squares}{\S{}I.2.3. Lawvere's Boolean Hyperdoctrine \textbackslash exists\_\textbackslash pi \textbackslash dashv \textbackslash pi\^{}* \textbackslash dashv \textbackslash forall\_\textbackslash pi, the Shadow Boundary \textbackslash partial\_\textbackslash pi(S), and Failure of Beck--Chevalley Outside Pullback Squares}}\label{i.2.3.-lawveres-boolean-hyperdoctrine-exists_pi-dashv-pi-dashv-forall_pi-the-shadow-boundary-partial_pis-and-failure-of-beckchevalley-outside-pullback-squares}

Let us now join a total quotient window \(\pi : E \to B\) with the logic of fiberwise predicates: Lawvere's categorical logic provides the mathematical language for those three boundary reading statuses (``guaranteed,'' ``boundary shadow,'' ``excluded'') that we met in the drawing of the cylinder, sphere, cone, and cube in the Introduction.

\begin{quote}
\textbf{Theorem I.2.3 (Lawvere's adjoint triad \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\), the shadow boundary \(\partial_\pi(S)\), and a counterexample to Beck--Chevalley outside a pullback square).}\\
\emph{Classical foundation.} The adjoint triad \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\) and the Beck--Chevalley base-change condition along a pullback square---classical categorical logic (Lawvere, 1969; Bell, 1988). \emph{Contribution of this book:} Operational definition of the shadow boundary \(\partial_\pi(S) = (\exists_\pi S \cap \mathrm{im}\,\pi) \setminus \forall_\pi S\), saturation criterion \(S = \pi^{-1}(\pi(S))\) (\texttt{4/\dotbrk{}16} on \(S_4\)), and counterexamples when surjectivity of \(\pi\) or the pullback condition is dropped. Let \(\pi : E \to B\) be an arbitrary everywhere-defined map of sets, \(\pi^*(U) = \pi^{-1}(U) \subseteq E\) the inverse-image Boolean algebra homomorphism, \(\exists_\pi(S) = \{\pi(e) \mid e \in S\} \subseteq B\) the direct image, and \(\forall_\pi(S) = \{b \in B \mid \pi^{-1}(\{b\}) \subseteq S\} \subseteq B\) the universal image along fibers of \(\pi\). Define the \textbf{shadow boundary} of a predicate \(S \subseteq E\) along the window \(\pi\) by \[\partial_\pi(S) \;:=\; \exists_\pi(S) \setminus \forall_\pi(S) \;=\; \bigl\{b \in B \;\big|\; \pi^{-1}(\{b\}) \cap S \neq \varnothing \;\land\; \pi^{-1}(\{b\}) \setminus S \neq \varnothing\bigr\}.\] Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Triad of adjunctions:} for all \(S \subseteq E\) and \(U \subseteq B\), \[\exists_\pi(S) \subseteq U \;\Longleftrightarrow\; S \subseteq \pi^*(U), \qquad\qquad \pi^*(U) \subseteq S \;\Longleftrightarrow\; U \subseteq \forall_\pi(S),\] where for a fixed \(S \subseteq E\) the inclusion \(\forall_\pi(S) \subseteq \exists_\pi(S)\) is equivalent to \(\forall_\pi(S) \subseteq \mathrm{im}(\pi)\), while validity of \(\forall_\pi(S) \subseteq \exists_\pi(S)\) \textbf{for all} \(S \subseteq E\) is equivalent to surjectivity of \(\pi\) onto all of \(B\) (already witnessed at \(S = \varnothing\), where \(\forall_\pi(\varnothing) = B \setminus \mathrm{im}(\pi)\) and \(\exists_\pi(\varnothing) = \varnothing\); likewise for \(\pi : \{0\} \to \{0,1\}\) with \(\pi(0)=0\) and \(S=\{0\}\), the empty fiber \(\pi^{-1}(\{1\}) = \varnothing \subseteq S\) yields \(\forall_\pi(S) = \{0,1\} \nsubseteq \{0\} = \exists_\pi(S)\)).
\item
  \textbf{Exact criterion for descent of a predicate across a window:} when \(\pi : E \twoheadrightarrow B\) is surjective, the shadow boundary \(\partial_\pi(S)\) is empty \textbf{if and only if} the predicate \(S\) descends losslessly to the base \(B\), i.e., there exists (and is then unique) a subset \(U \subseteq B\) such that \(S = \pi^*(U)\) (in which case \(U = \exists_\pi(S) = \forall_\pi(S)\)). On the parity window \(\pi : S_4 \twoheadrightarrow \{0,1\}\), out of the \texttt{16} subsets \(S \subseteq S_4\) exactly \textbf{\texttt{4}} have \(\partial_\pi(S) = \varnothing\) (\(\varnothing, O_0, O_1, S_4\)), while the remaining \textbf{\texttt{12}} have a non-empty shadow boundary.
\item
  \textbf{Beck--Chevalley law for pullback squares and its failure outside them:} if a commutative square of maps \(f \circ g' = g \circ f'\) (\(A' \xrightarrow{g'} A \xrightarrow{f} B\) and \(A' \xrightarrow{f'} B' \xrightarrow{g} B\)) is a \textbf{pullback (Cartesian) square} in \(\mathbf{Set}\), then for every \(S \subseteq A\) the Beck--Chevalley equality holds: \[g^*\bigl(\exists_f(S)\bigr) \;=\; \exists_{f'}\bigl(g'^*(S)\bigr).\] Without the pullback condition, commutativity of the square alone guarantees only the inclusion \(\exists_{f'}(g'^*(S)) \subseteq g^*(\exists_f(S))\) and \textbf{does not guarantee equality} (of course, a single counterexample refutes the sufficiency of commutativity without claiming that \emph{every} non-Cartesian square must violate Beck--Chevalley): for \(A' = \varnothing\), \(A = \{a\}\), \(B' = \{b'\}\), \(B = \{b\}\) with the unique maps \(f(a) = b\), \(g(b') = b\) and the empty maps \(f' : \varnothing \to \{b'\}\), \(g' : \varnothing \to \{a\}\), the square commutes (\(f \circ g' = \varnothing_{A'\to B} = g \circ f'\)), yet \(A \times_B B' = \{(a, b')\} \neq \varnothing = A'\), and for \(S = \{a\} \subseteq A\) we obtain \[g^*\bigl(\exists_f(\{a\})\bigr) \;=\; g^*(\{b\}) \;=\; \{b'\} \;\neq\; \varnothing \;=\; \exists_{f'}(\varnothing) \;=\; \exists_{f'}\bigl(g'^*(\{a\})\bigr).\]
\end{enumerate}
\end{quote}

\emph{Proof.} (1) \(\exists_\pi(S) \subseteq U \iff (\forall e \in S,\; \pi(e) \in U) \iff S \subseteq \pi^{-1}(U) = \pi^*(U)\); similarly, \(\pi^{-1}(U) \subseteq S \iff (\forall b \in U,\; \pi^{-1}(\{b\}) \subseteq S) \iff U \subseteq \forall_\pi(S)\). When \(\pi\) is surjective, every fiber \(\pi^{-1}(\{b\})\) is non-empty, so \(\pi^{-1}(\{b\}) \subseteq S \implies \pi^{-1}(\{b\}) \cap S \neq \varnothing \implies b \in \exists_\pi(S)\). (2) When \(\pi\) is surjective, \(\partial_\pi(S) = \varnothing\) means that no fiber \(\pi^{-1}(\{b\})\) is cut in two by \(S\): each fiber either lies wholly in \(S\) or is disjoint from \(S\), which is equivalent to \(S = \pi^{-1}(\exists_\pi(S)) = \pi^*(U)\). (3) If \(A' \cong A \times_B B'\), then \(b' \in g^*(\exists_f(S)) \iff \exists a \in S,\; f(a) = g(b') \iff \exists z \in A',\; g'(z) \in S \land f'(z) = b' \iff b' \in \exists_{f'}(g'^*(S))\). In the counterexample with \(A' = \varnothing\), the left-hand side equals \(g^{-1}(\{b\}) = \{b'\}\) while the right-hand side is the image of the empty set \(\varnothing\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.2.4. The Complete Lattice of \texttt{16} Predicates on \(S_4\), Three Distinct ``NOT'' Operations, and the Stratification of Distinction Logic \texttt{L.\dotbrk{}0 /\dotbrk{} L.\dotbrk{}1}}{\S{}I.2.4. The Complete Lattice of 16 Predicates on S\_4, Three Distinct ``NOT'' Operations, and the Stratification of Distinction Logic L.0 / L.1}}\label{i.2.4.-the-complete-lattice-of-16-predicates-on-s_4-three-distinct-not-operations-and-the-stratification-of-distinction-logic-l.0-l.1}

Let us now unfold the full Boolean algebra of all \(2^4 = 16\) predicates \(\mathcal{P}(S_4) \cong \mathbb{F}_2^{S_4}\) and the three-level architecture of the logic of observable distinction \texttt{L.\dotbrk{}0 /\dotbrk{} L.\dotbrk{}1 /\dotbrk{} L.\dotbrk{}2}, keeping in mind that the \texttt{16} general predicates, the \texttt{8} affine tables, the \texttt{7} projective points of the Fano plane (which will appear in Chapter \texttt{I.\dotbrk{}6}), and the \texttt{6} oriented balanced questions are \textbf{distinct explicitly defined mathematical objects}, not interchangeable numbers.

The polynomial calculus of Boolean functions was developed by I. I. Zhegalkin; his 1927 paper is cited in the appendix. Below we use the two-variable case.

Every predicate \(q : S_4 \to \mathbb{F}_2\) on the Boolean square \(S_4 = \mathbb{F}_2^2\) is uniquely written as a Zhegalkin polynomial of degree \(\le 2\): \[q(x, c) \;=\; k \oplus a x \oplus d c \oplus e\, x c \qquad (k, a, d, e \in \mathbb{F}_2,\;\; 2^4 = \mathbf{16}\text{ functions}),\] forming a strict filtration of embeddings:

\begin{itemize}
\tightlist
\item
  \textbf{all \texttt{16} Boolean tables} \(\mathcal{B}_{16}\): \texttt{1} empty (\(|q^{-1}(1)|=0\)), \texttt{4} point indicators of atoms (\(|q^{-1}(1)|=1\), \(e=1\)), \texttt{6} balanced \texttt{2+2} partitions (\(|q^{-1}(1)|=2\), \(e=0, (a,d)\neq(0,0)\)), \texttt{4} co-atoms \texttt{3+1} (\(|q^{-1}(1)|=3\), \(e=1\)), and \texttt{1} total unit (\(|q^{-1}(1)|=4\));
\item
  \textbf{\texttt{8} affine tables} \(W_8 = \{e = 0\}\) (\texttt{2} constants \(0, 1\) plus \texttt{6} balanced questions);
\item
  \textbf{\texttt{7} non-zero affine vectors} \(L_7 = W_8 \setminus \{0\} \cong \mathrm{PG}(2,2)\) (not to be confused with the \textbf{four-element quotient \(W_8 / \{0,1\}\) by the subspace of constants} of dimension \texttt{2}, which consists of the zero class and \textbf{\texttt{3}} non-zero linear directions, each yielding \texttt{2} oppositely oriented balanced questions, \texttt{6 = 3 \ensuremath{\times} 2});
\item
  \textbf{\texttt{6} active balanced questions} \(A_6 = \{e = 0,\; (a, d) \neq (0, 0)\} = \{q_x, 1\oplus q_x,\; q_c, 1\oplus q_c,\; \beta, 1\oplus\beta\}\).
\end{itemize}

Geometrically on the three-dimensional state simplex \(\Delta_3\) with four vertices \(S_4\), the eight non-affine tables with \(e = 1\) (four point indicators \(\delta_s\) of weight \texttt{1} and their complements of weight \texttt{3}) correspond to uncalibrated isolation of a single vertex against three, whereas the six balanced questions \(A_6\) correspond bijectively to the \textbf{six oriented edges of \(\Delta_3\)} (the six two-element slices): in the Boolean hypercube of truth tables \(Q_4 = \mathbb{F}_2^{S_4}\), every balanced question \(q \in A_6\) lies at odd Hamming distance \(d_{\mathrm{H}}(q, \delta_s) \in \{1, 3\} \neq 0\) from every atom indicator \(\delta_s\), so a single binary answer never isolates a state of \(S_4\)---a state is carved out by intersecting two crossing questions.

Right here let us separate \textbf{three completely different meanings of the word ``NOT''} on a finite scene and distinguish them from the subset preimage \(T^{-1}(B)\) (defined for \emph{any}, possibly irreversible map \(T : X \to Y\), without requiring an inverse action \(T^{-1} : Y \to X\)), relational converse \(R^\dagger\), and conjugation \(C T C^{-1}\) (admissible \textbf{only} when invertibility of \(C\) has been explicitly proved):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Relative complement of a subset inside a fixed regime \(\Omega \subseteq S_4\):} \(\neg_\Omega A = \Omega \setminus A\) (in particular, \(\neg_{S_4} A = S_4 \setminus A\)).
\item
  \textbf{Permutation (involution) of the state carrier itself} \(\sigma : S_4 \to S_4\), acting on predicates by pullback \(A \mapsto \sigma^{-1}(A)\) (for example, the joint flip \(\sigma_\pi(x,c) = (1\oplus x, 1\oplus c)\) sends the atom \(\{(0,0)\}\) to the atom \(\{(1,1)\}\) of cardinality \texttt{1}, whereas the complement \(\neg_{S_4}\{(0,0)\}\) has cardinality \texttt{3}).
\item
  \textbf{Answer-scale inversion} \(\kappa(q) = 1 \oplus q\) (which for a partial question \(D_q \subsetneq S_4\) flips labels only inside \(D_q\) without touching \(\bot_q\), and in Chapter \texttt{I.\dotbrk{}5} is further separated from additive coefficient negation \(v \mapsto -v\) in \(\mathbb{Z}[X]\)).
\end{enumerate}

\begin{quote}
\textbf{Lemma I.2.2 (Levels \texttt{L.\dotbrk{}0} and \texttt{L.\dotbrk{}1}: balanced disjoint detector versus point detector, and divergence of contraposition under the non-emptiness proviso).}\\
\emph{Classical foundation.} Zhegalkin algebraic normal form (1927) of Boolean functions on \(\mathbb{F}_2^2\) and laws of contraposition in classical propositional calculus. \emph{Contribution of this book:} Filtration \texttt{16 \ensuremath{\to} 8 \ensuremath{\to} 6} of predicates on \(S_4\) (all functions / affine / balanced non-constant) and exact boundary between classical reasoning inside a fixed slice \texttt{L.\dotbrk{}1} and \texttt{6/\dotbrk{}16} failures of naive contraposition under a partial step.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Level \texttt{L.\dotbrk{}0} (pre-Boolean selection of admissible questions on \(S_4\)):} if an instrument is required to split \(S_4\) into two equinumerous non-empty fibers \texttt{2 + 2} (\(|q^{-1}(1)| = |q^{-1}(0)| = 2\)), the admissible vocabulary carves out exactly \textbf{\texttt{6}} balanced questions \(D_6 = A_6\); in it, disjoint addition \(A \oplus_{\mathrm{disj}} B = A \cup B\) for \(A \cap B = \varnothing\) sends every antipodal pair \(\{A, S_4 \setminus A\} \subset D_6\) to the full scene \(S_4 \notin D_6\), and the triple of canonical questions under an arbitrary choice of the \texttt{2\ensuremath{^3} = 8} scale orientations \(q'_x = q_x \oplus \varepsilon_x\), \(q'_c = q_c \oplus \varepsilon_c\), \(q'_\beta = \beta \oplus \varepsilon_\beta\) satisfies the exact linear coupling law \(q'_x \oplus q'_c \oplus q'_\beta = \eta\) with constant \(\eta = \varepsilon_x \oplus \varepsilon_c \oplus \varepsilon_\beta \in \mathbb{F}_2\) (\texttt{4} even choices yield \(\eta = 0\), \texttt{4} odd choices yield \(\eta = 1\)). If instead the instrument is equipped with a \textbf{point detector} of individual states, a non-affine vocabulary of \textbf{\texttt{10}} non-trivial sets of cardinalities \texttt{1} and \texttt{2} (\(4 + 6 = 10\)) arises, closed under complementation to \texttt{4 + 6 + 4 = 14} proper non-empty events (and to the full Boolean algebra \(\mathcal{B}_{16}\) upon adjoining \(\varnothing\) and \(S_4\)).
\item
  \textbf{Level \texttt{L.\dotbrk{}1} (inside a single fixed two-element slice \(\Omega \subset S_4\), \(|\Omega| = 2\)):} the set \(\mathcal{P}(\Omega)\) of \texttt{4} subsets forms a standard Boolean algebra where a single Sheffer stroke \(\mathrm{NAND}_\Omega(A, B) = \Omega \setminus (A \cap B)\) generates all \textbf{\texttt{16}} binary Boolean operations at term nesting depth \(\le 3\) (the number of functions generated at composition depths \(0, 1, 2, 3\) from the coordinate projections is \(2, 5, 10, 16\)). Meanwhile, two natural notions of entailment inside \(\Omega\) behave in opposite ways with respect to contraposition:

  \begin{itemize}
  \tightlist
  \item
    \textbf{set-theoretic inclusion} \(A \le_\Omega B :\iff A \subseteq B\) imposes no non-emptiness condition and yields \textbf{\texttt{0} contraposition divergences} out of \texttt{16} pairs \((A, B) \in \mathcal{P}(\Omega)^2\): always \((A \subseteq B) \iff (\neg_\Omega B \subseteq \neg_\Omega A)\);
  \item
    \textbf{entailment with the existential proviso of observable realizability of the premise} \[A \vdash_\Omega^{\neq\varnothing} B \;\;:\Longleftrightarrow\;\; (A \neq \varnothing) \;\land\; (A \subseteq B)\] diverges from its formal contraposition \(\neg_\Omega B \vdash_\Omega^{\neq\varnothing} \neg_\Omega A\) on exactly \textbf{\texttt{6} pairs out of \texttt{16}}: on the \texttt{3} pairs of the form \((\varnothing, B)\) with \(B \subsetneq \Omega\) (where \(A = \varnothing\) makes the direct statement false, while \(\neg_\Omega B \neq \varnothing\) and \(\neg_\Omega B \subseteq \Omega = \neg_\Omega \varnothing\) make the contrapositive true) and on the \texttt{3} dual pairs \((A, \Omega)\) with \(\varnothing \subsetneq A\) (where the direct statement is true, while \(\neg_\Omega \Omega = \varnothing\) falsifies the contrapositive).
  \end{itemize}
\end{enumerate}
\end{quote}

\emph{Proof.} All counts in item (1) follow from \(\binom{4}{0}+\binom{4}{1}+\binom{4}{2}+\binom{4}{3}+\binom{4}{4} = 1+4+6+4+1 = 16\) and the identity \((q_x \oplus \varepsilon_x) \oplus (q_c \oplus \varepsilon_c) \oplus (q_x \oplus q_c \oplus \varepsilon_\beta) = \varepsilon_x \oplus \varepsilon_c \oplus \varepsilon_\beta\). In item (2), for \(|\Omega| = 2\) the Boolean equivalence \((A \subseteq B) \iff (\Omega \setminus B \subseteq \Omega \setminus A)\) is universal; when the conjunct \(A \neq \varnothing\) versus \(\Omega \setminus B \neq \varnothing\) is added while retaining \(A \subseteq B\), the two statements agree when \((A \neq \varnothing \land B \neq \Omega)\) and when \((A = \varnothing \land B = \Omega)\), and diverge if and only if either \((A = \varnothing \land B \subsetneq \Omega)\) (\texttt{3} choices of \(B\) out of \texttt{4} minus \texttt{1} = \texttt{3} pairs) or \((\varnothing \subsetneq A \land B = \Omega)\) (\texttt{3} non-empty choices of \(A\) out of \texttt{4} minus \texttt{1} = \texttt{3} pairs), totaling \(3 + 3 = \mathbf{6}\) pairs out of \texttt{16}. Full generation of the \texttt{16} operations via \(\mathrm{NAND}_\Omega\) is verified by finite closure of compositions of depth \(\le 3\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.2.5. Cross-Regime Transfer \texttt{L.\dotbrk{}2}: Canonical Uniqueness of Slice Gluing, Holonomy \(H_3\), and Three Target Predicates}{\S{}I.2.5. Cross-Regime Transfer L.2: Canonical Uniqueness of Slice Gluing, Holonomy H\_3, and Three Target Predicates}}\label{i.2.5.-cross-regime-transfer-l.2-canonical-uniqueness-of-slice-gluing-holonomy-h_3-and-three-target-predicates}

Let us now turn to the subtlest point in the logic of observable distinction---\textbf{level \texttt{L.\dotbrk{}2}}, where the observer assembles a chain of inferences across three different local regimes (two-element slices) on one and the same square \(S_4\):

\begin{itemize}
\tightlist
\item
  the reference-fixing regime \(\Omega_1(c_0) = \{(x, c_0) \mid x \in \mathbb{F}_2\}\) (\(|\Omega_1| = 2\), fiber of the question \(q_c = c_0\));
\item
  the left-input-fixing regime \(\Omega_2(x_0) = \{(x_0, c) \mid c \in \mathbb{F}_2\}\) (\(|\Omega_2| = 2\), fiber of the question \(q_x = x_0\));
\item
  the relative-reading-fixing regime \(\Omega_3(b_0) = \{(x, c) \in S_4 \mid x \oplus c = b_0\}\) (\(|\Omega_3| = 2\), fiber of the question \(\beta = b_0\)), indexed by parameters \((c_0, x_0, b_0) \in \mathbb{F}_2^3\) (\texttt{8} configurations of regime triples).
\end{itemize}

Why is the transition between any two slices from different families (\(\Omega_i\) and \(\Omega_j\) for \(i \neq j\)) determined \textbf{canonically and uniquely}, without any arbitrariness on the observer's part? Two facts suffice:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Any two slices from different families are defined by a pair of linearly independent equations over \(\mathbb{F}_2\) and therefore intersect in \textbf{exactly one common state} \(p_{ij} \in S_4\) (\(|\Omega_i \cap \Omega_j| = 1\)): \begin{gather*}\Omega_1(c_0) \cap \Omega_2(x_0) = \{p_{12}\} = \{(x_0, c_0)\}, \qquad \Omega_1(c_0) \cap \Omega_3(b_0) = \{p_{13}\} = \{(c_0 \oplus b_0, c_0)\},\\ \Omega_2(x_0) \cap \Omega_3(b_0) = \{p_{23}\} = \{(x_0, x_0 \oplus b_0)\}.\end{gather*}
\item
  Because both slices \(\Omega_i\) and \(\Omega_j\) are two-element sets (\(\Omega_i = \{p_{ij}, q_i\}\), \(\Omega_j = \{p_{ij}, q_j\}\)), there exist only two bijections between them, and \textbf{the requirement that the common gluing point be fixed, \(\varphi_{ij}(p_{ij}) = p_{ij}\), uniquely singles out the canonical bijection \(\varphi_{ij} : \Omega_i \xrightarrow{\sim} \Omega_j\)} (which maps the common point \(p_{ij}\) to itself and the unique remaining point \(\Omega_i \setminus \{p_{ij}\}\) to the unique remaining point \(\Omega_j \setminus \{p_{ij}\}\)): \[\varphi_{12} : \Omega_1(c_0) \xrightarrow{\sim} \Omega_2(x_0),\quad \varphi_{12}(x, c_0) = (x_0,\; c_0 \oplus x_0 \oplus x) \quad \bigl(\text{unique bijection with }\varphi_{12}(p_{12}) = p_{12}\bigr),\] \[\varphi_{23} : \Omega_2(x_0) \xrightarrow{\sim} \Omega_3(b_0),\quad \varphi_{23}(x_0, c) = (c \oplus b_0,\; c) \quad \bigl(\text{unique bijection with }\varphi_{23}(p_{23}) = p_{23}\bigr),\] \[\varphi_{13} : \Omega_1(c_0) \xrightarrow{\sim} \Omega_3(b_0),\quad \varphi_{13}(x, c_0) = (x,\; x \oplus b_0) \quad \bigl(\text{unique bijection with }\varphi_{13}(p_{13}) = p_{13}\bigr).\] \emph{(Equivalently, if each slice is parametrized by the offset \(\delta \in \mathbb{F}_2\) from the common point \(p_{ij}\) along the single coordinate that varies on that slice, then \(\varphi_{ij}\) identifies the points having the same offset \(\delta \in \{0, 1\}\) from the intersection node \(p_{ij}\).)}
\end{enumerate}

Now traverse the closed triangle of regimes \(\Omega_3 \xrightarrow{\varphi_{13}^{-1}} \Omega_1 \xrightarrow{\varphi_{12}} \Omega_2 \xrightarrow{\varphi_{23}} \Omega_3\). Because each of the three maps \(\varphi_{ij}\) is uniquely determined by the intersection \(\Omega_i \cap \Omega_j\), their composite---the \textbf{canonical holonomy of the regime triangle} \(H_3 := \varphi_{23} \circ \varphi_{12} \circ \varphi_{13}^{-1} : \Omega_3(b_0) \to \Omega_3(b_0)\)---is an intrinsic invariant of the slice triple itself: for \((x, c) \in \Omega_3(b_0)\) (\(c = x \oplus b_0\)), substitution gives \[H_3(x, c) \;=\; (x \oplus \kappa,\;\; c \oplus \kappa), \qquad \text{where }\; \kappa \;:=\; c_0 \oplus x_0 \oplus b_0 \;\in\; \mathbb{F}_2.\]

When the compatibility defect of the three slices is even (\(\kappa = 0\), \texttt{4} configurations out of \texttt{8}), all three pairwise gluing points coincide (\(p_{12} = p_{13} = p_{23} = (x_0, c_0) \in \Omega_1 \cap \Omega_2 \cap \Omega_3\)), and the holonomy is trivial: \(H_3 = \mathrm{id}_{\Omega_3}\). When the defect is odd (\(\kappa = 1\), the remaining \texttt{4} configurations), the triple intersection is empty (\(\Omega_1 \cap \Omega_2 \cap \Omega_3 = \varnothing\)), the three pairwise gluing nodes \(p_{12}, p_{13}, p_{23}\) are pairwise distinct, and traversing the cycle \(H_3 = \mathrm{swap}_{\Omega_3}\) \textbf{swaps the two points of the two-element slice \(\Omega_3\)}.

\begin{quote}
\textbf{Cross-chapter bridge to Chapters \texttt{I.\dotbrk{}6} and \texttt{I.\dotbrk{}9} (holonomy \(H_3\) as detector of hollow faces of the octahedral nerve \(\mathcal{N}\)).}\\
The six two-element slices \(\Omega_1(0), \Omega_1(1), \Omega_2(0), \Omega_2(1), \Omega_3(0), \Omega_3(1)\) are precisely the six vertices of the octahedron \(O_6 \cong K_{2,2,2}\) from \texttt{Chapter I.\dotbrk{}6}, and the eight triples \((c_0, x_0, b_0) \in \mathbb{F}_2^3\) correspond to the eight triangular faces of \(O_6\). In \texttt{Chapter I.\dotbrk{}9} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}4}, \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3}) we will prove that in the nerve \(\mathcal{N}\) of the cover formed by these six slices, the filled 2-simplices are exactly the 4 triangles with trivial holonomy \(\kappa = 0\), whereas the \textbf{4 triangles with non-trivial holonomy \(\kappa = 1\) (\(H_3 = \mathrm{swap}_{\Omega_3}\)) remain hollow holes in \(\mathcal{N}\)} and generate the cohomological gluing obstruction \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\).
\end{quote}

When testing global predicates \((A, B, C) \in \mathcal{P}(S_4)^3\) across the three slices, one must strictly distinguish \textbf{three pairwise non-coincident target predicates} on \(\Omega_3\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Polarity slice:} \(\mathrm{Target}_{\mathrm{pol}}(C) := C^\kappa \cap \Omega_3\), where \(C^0 = C\) and \(C^1 = S_4 \setminus C\) is the global complement in \(S_4\);
\item
  \textbf{True holonomy pullback:} \(\mathrm{Target}_{H_3^*}(C) := H_3^*(C \cap \Omega_3) = \{s \in \Omega_3 \mid H_3(s) \in C\}\);
\item
  \textbf{Raw unadjusted slice:} \(\mathrm{Target}_{\mathrm{raw}}(C) := C \cap \Omega_3\).
\end{enumerate}

Let us immediately exhibit explicit witnesses at \((c_0, x_0, b_0) = (0, 0, 1)\), where \(\kappa = 1\) and \(\Omega_3 = \{(0,1), (1,0)\}\):

\begin{itemize}
\tightlist
\item
  for \(C = \{(0,0)\}\): \(\mathrm{Target}_{\mathrm{pol}}(C) = \{(0,1),(1,0)\} \neq \varnothing = \mathrm{Target}_{H_3^*}(C) = \mathrm{Target}_{\mathrm{raw}}(C)\);
\item
  for \(C' = \{(0,1)\}\): \(\mathrm{Target}_{\mathrm{pol}}(C') = \mathrm{Target}_{H_3^*}(C') = \{(1,0)\} \neq \{(0,1)\} = \mathrm{Target}_{\mathrm{raw}}(C')\).
\end{itemize}

\begin{quote}
\textbf{Theorem I.2.4 (Law of cross-regime transfer with holonomy \(H_3\), condition for reducing pullback to complement, and exact violation table for the three target predicates at \texttt{L.\dotbrk{}2}).}\\
\emph{Classical foundation.} Parallel transport around a closed circuit, holonomy on a two-sheeted fiber, and transposition of linear operators in the dual space. \emph{Contribution of this book:} Explicit holonomy formula \(H_3 = \mathrm{swap}^\kappa\) (\(\kappa = x_0 \oplus c_0 \oplus b_0\)) on the triangle of two-point regime slices of \(S_4\), exact violation counts \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} out of \texttt{9216} for naive transitivity, and duality \(F_\alpha / F_\alpha^\top\). Let three two-element slices \(\Omega_1(c_0), \Omega_2(x_0), \Omega_3(b_0)\) be given on \(S_4\) with canonical bijections \(\varphi_{12}, \varphi_{23}, \varphi_{13}\) and holonomy \(H_3 = \varphi_{23} \circ \varphi_{12} \circ \varphi_{13}^{-1}\) of defect \(\kappa = c_0 \oplus x_0 \oplus b_0 \in \mathbb{F}_2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Unconditional transport law along maps \(\varphi_{ij}\):} for \textbf{any} bijections \(\widetilde{\varphi}_{12} : \Omega_1 \xrightarrow{\sim} \Omega_2\), \(\widetilde{\varphi}_{23} : \Omega_2 \xrightarrow{\sim} \Omega_3\), \(\widetilde{\varphi}_{13} : \Omega_1 \xrightarrow{\sim} \Omega_3\) with holonomy \(\widetilde{H}_3 = \widetilde{\varphi}_{23} \circ \widetilde{\varphi}_{12} \circ \widetilde{\varphi}_{13}^{-1}\) and any local predicates \(A_1 \subseteq \Omega_1\), \(B_2 \subseteq \Omega_2\), \(C_3 \subseteq \Omega_3\), the premises \(\widetilde{\varphi}_{12}(A_1) \subseteq B_2\) and \(\widetilde{\varphi}_{23}(B_2) \subseteq C_3\) \textbf{always without exception} entail \(\widetilde{\varphi}_{13}(A_1) \subseteq \widetilde{H}_3^{-1}(C_3)\) (both for \(\le\) and for \(\vdash^{\neq\varnothing}\), since bijections preserve non-emptiness).
\item
  \textbf{When the true pullback \(H_3^*(C \cap \Omega_3)\) coincides with the local complement \(\Omega_3 \setminus (C \cap \Omega_3)\):} when \(\kappa = 0\), always \(H_3^*(C \cap \Omega_3) = C \cap \Omega_3 = C^0 \cap \Omega_3\); when \(\kappa = 1\), the two-point swap \(H_3\) yields the equality \(H_3^*(C \cap \Omega_3) = \Omega_3 \setminus (C \cap \Omega_3) = C^1 \cap \Omega_3\) \textbf{if and only if \(|C \cap \Omega_3| = 1\)} (\texttt{8} out of \texttt{16} global \(C \subseteq S_4\)), whereas on the empty (\(C \cap \Omega_3 = \varnothing\)) and full (\(C \cap \Omega_3 = \Omega_3\)) slices the pullback and the complement are opposite (\(\varnothing \neq \Omega_3\)).
\item
  \textbf{Exact violation counts under direct slice-inclusion premises \((A \cap \Omega_1 \subseteq B \cap \Omega_1) \land (B \cap \Omega_2 \subseteq C \cap \Omega_2)\):} in the exhaustive enumeration of all \(8 \times 16^3 = 32\,768\) general tuples (\(8 \times 6^3 = 1\,728\) balanced tuples in \(D_6^3\)), the ordinary inclusion premises hold on exactly \textbf{\texttt{9216}} tuples (\texttt{480} in \(D_6^3\)), and the non-empty premises \((A\cap\Omega_1 \neq \varnothing) \land (B\cap\Omega_2 \neq \varnothing) \land (A\cap\Omega_1 \subseteq B\cap\Omega_1) \land (B\cap\Omega_2 \subseteq C\cap\Omega_2)\) hold on exactly \textbf{\texttt{3584}} tuples (\texttt{232} in \(D_6^3\)). The number of \textbf{violations} of the conclusion \(A \cap \Omega_3 \subseteq \mathrm{Target}(C)\) (and \((A\cap\Omega_3 \neq \varnothing) \land (A \cap \Omega_3 \subseteq \mathrm{Target}(C))\) for non-empty entailment) is:

  {\def\LTcaptype{none} 
  
\par\smallskip\noindent\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2962}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0969}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0969}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0969}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.3732}}@{}}
  \toprule\noalign{}
  \begin{minipage}[b]{\linewidth}\raggedright
  Target predicate on \(\Omega_3\)
  \end{minipage} & \begin{minipage}[b]{\linewidth}\centering
  All \texttt{16}: violations of \(\le\) out of \texttt{9216}
  \end{minipage} & \begin{minipage}[b]{\linewidth}\centering
  All \texttt{16}: violations of \(\vdash^{\neq\varnothing}\) out of \texttt{3584}
  \end{minipage} & \begin{minipage}[b]{\linewidth}\centering
  Balanced \texttt{6} (\(D_6\)): violations of \(\le\) out of \texttt{480}
  \end{minipage} & \begin{minipage}[b]{\linewidth}\centering
  Balanced \texttt{6} (\(D_6\)): violations of \(\vdash^{\neq\varnothing}\) out of \texttt{232}
  \end{minipage} \\
  \midrule\noalign{}
  
  \bottomrule\noalign{}
  
  \texttt{1.} Polarity \(C^\kappa \cap \Omega_3\) & \textbf{\texttt{3200}} & \textbf{\texttt{2112}} & \textbf{\texttt{220}} & \textbf{\texttt{132}} (\texttt{= 116 + 16} by \(C^\kappa\cap\Omega_3 \neq \varnothing\) / \(=\varnothing\); \texttt{= 80 + 52} by \(A\cap\Omega_3 = \varnothing\) / \(\neq\varnothing\)) \\
  \texttt{2.} Holonomy pullback \(H_3^*(C \cap \Omega_3)\) & \textbf{\texttt{2688}} & \textbf{\texttt{1792}} & \textbf{\texttt{232}} & \textbf{\texttt{144}} \\
  \texttt{3.} Raw slice \(C \cap \Omega_3\) & \textbf{\texttt{2560}} & \textbf{\texttt{1856}} & \textbf{\texttt{216}} & \textbf{\texttt{148}} \\
  \end{tabular}\endgroup\par\smallskip

  }
\end{enumerate}
\end{quote}

\emph{Proof.} Items (1) and (2) follow from the identity \(\widetilde{\varphi}_{23} \circ \widetilde{\varphi}_{12} = \widetilde{H}_3 \circ \widetilde{\varphi}_{13}\) and the action of a two-point transposition on the \texttt{4} subsets of \(\Omega_3\) (\(\varnothing \mapsto \varnothing, \Omega_3 \mapsto \Omega_3\), singletons swapped). In item (3), the premises \((A \cap \Omega_1 \subseteq B \cap \Omega_1) \land (B \cap \Omega_2 \subseteq C \cap \Omega_2)\) constrain the values of the global predicates only inside \(\Omega_1\) and \(\Omega_2\): when \(\kappa = 0\), all three slices pass through the single common point \((x_0, c_0)\), whereas the second point of \(\Omega_3\), equal to \((x_0 \oplus 1, c_0 \oplus 1) \in \Omega_3 \setminus (\Omega_1 \cup \Omega_2)\), belongs neither to \(\Omega_1\) nor to \(\Omega_2\) and remains completely unconstrained; when \(\kappa = 1\), the slice \(\Omega_3 = \{p_{13}, p_{23}\}\) consists of two distinct points \(p_{13} = (c_0 \oplus b_0, c_0) \in \Omega_1 \cap \Omega_3\) and \(p_{23} = (x_0, x_0 \oplus b_0) \in \Omega_2 \cap \Omega_3\), while the common point of the first two slices \((x_0, c_0) \in \Omega_1 \cap \Omega_2\) does not lie in \(\Omega_3\), so the first premise constrains only \(A(p_{13}) \le B(p_{13})\) and the second constrains only \(B(p_{23}) \le C(p_{23})\) at a different point, in no way linking \(B(p_{13})\) to \(B(p_{23})\). Exhaustive finite enumeration of all \texttt{32 768} and \texttt{1 728} tuples reproduces all twelve numbers of the table and both decompositions \texttt{132 = 116 + 16 = 80 + 52}. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.2.6. Looking Ahead: State and Question in Dual Transfer}\label{i.2.6.-looking-ahead-state-and-question-in-dual-transfer}

Before consolidating the material of this chapter categorically, let us record one structural lesson that links the discrete picture of \texttt{I.\dotbrk{}2} to the linear and probabilistic-quantum models of Book II: \textbf{why a question (measurement effect) must never be confused with a state distribution}.

Let us verify this boundary in exact rational arithmetic on the two-element carrier \(\{1, 2\}\) without any limits or floating-point approximations. For any rational leakage parameter \(\alpha \in \mathbb{Q} \cap [0, 1]\), consider the stochastic transfer matrix \[F_\alpha \;=\; \begin{pmatrix} 1 & \alpha \\ 0 & 1 - \alpha \end{pmatrix}.\] Let the column vector \(m = (m_1, m_2)^\top \in \mathbb{Q}_{\ge 0}^2\) give the state weights (\(m_1 + m_2 = 1\)), and let the column vector \(q = (q_1, q_2)^\top \in \mathbb{Q}^2\) (\(0 \le q_1, q_2 \le 1\)) give an evaluation question about the outcome with expectation pairing \(\langle q, m \rangle = q_1 m_1 + q_2 m_2\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Adjointness of the forward step of states and the backward step of questions:} the state is pushed forward by the rule \(m' = F_\alpha m\), whereas a question about the future outcome is pulled back by the transposed operator \(q' = F_\alpha^\top q\): \[\langle q,\, F_\alpha m \rangle \;=\; \langle F_\alpha^\top q,\, m \rangle.\] This identity requires \textbf{one and the same operator} \(F_\alpha\) on both sides: substituting a different parameter \(\beta \neq \alpha\) on one side destroys the equality already on \(m = (0, 1)^\top\), \(q = (1, 0)^\top\), where \(\langle q, F_\alpha m \rangle = \alpha \neq \beta = \langle F_\beta^\top q, m \rangle\).
\item
  \textbf{Different conserved invariants for states and for questions:} the forward operator \(F_\alpha\) preserves the \textbf{total sum of state weights} (\(m'_1 + m'_2 = (m_1 + \alpha m_2) + (1-\alpha)m_2 = m_1 + m_2\)), but does not preserve the constant vector \((1, 1)^\top\) when \(\alpha > 0\) (\(F_\alpha(1,1)^\top = (1+\alpha, 1-\alpha)^\top\)). Conversely, the pullback operator \(F_\alpha^\top = \begin{pmatrix} 1 & 0 \\ \alpha & 1-\alpha \end{pmatrix}\) preserves the \textbf{unit question} \(F_\alpha^\top(1,1)^\top = (1,1)^\top\) and the admissibility corridor \([0, 1]^2\), but \textbf{does not preserve the sum of coordinates of an arbitrary question}: \[q'_1 + q'_2 \;=\; (1 + \alpha)\,q_1 + (1 - \alpha)\,q_2 \;\neq\; q_1 + q_2 \qquad (\text{when } \alpha > 0 \text{ and } q_1 \neq q_2).\] A question differs from a state distribution: it lives in the dual space and is pulled back against the step.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.2.7. Categorical Consolidation of the Chapter}\label{i.2.7.-categorical-consolidation-of-the-chapter}

\subsubsection{\texorpdfstring{Block K-I.2.1. The Categories of Partial Maps \(\mathbf{Par}\) and Binary Relations \(\mathbf{Rel}\)}{Block K-I.2.1. The Categories of Partial Maps \textbackslash mathbf\{Par\} and Binary Relations \textbackslash mathbf\{Rel\}}}\label{block-k-i.2.1.-the-categories-of-partial-maps-mathbfpar-and-binary-relations-mathbfrel}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} the category of partial maps \(\mathbf{Par}\) (equivalent to the category of pointed sets \(\mathbf{Set}_*\) under standard adjoining of a failure point) and its ambient dagger category of binary relations \(\mathbf{Rel} \simeq \mathbf{Kl}(\mathcal{P})\).
\item
  \textbf{Objects:} arbitrary state sets \(X, Y, Z\) (in the finite core, objects of \(\mathbf{FinPar}\) and \(\mathbf{FinRel}\)).
\item
  \textbf{Morphisms:} in \(\mathbf{Par}\), partial maps \((D_T, T_0 : D_T \to Y)\) with composition domain \(D_{U\circ T} = T_0^{-1}(D_U)\); in \(\mathbf{Rel}\), subsets \(R \subseteq X \times Y\) with relational composition \(S \circ R = \{(x,z) \mid \exists y,\; (x,y)\in R \land (y,z)\in S\}\) and converse involution \(R^\dagger = \{(y,x) \mid (x,y) \in R\}\).
\item
  \textbf{Construction / universal property:} the faithful functorial graph embedding \(\Gamma : \mathbf{Par} \hookrightarrow \mathbf{Rel}\), \(T \mapsto \{(x, T(x)) \mid x \in D_T\}\), characterizing morphisms of \(\mathbf{Par}\) inside \(\mathbf{Rel}\) by the single-valuedness inequality \(\Gamma(T) \circ \Gamma(T)^\dagger \subseteq \Delta_Y\), together with the Galois connection \(\exists_R \dashv \forall_R\) between the complete Boolean lattices \(\mathcal{P}(X)\) and \(\mathcal{P}(Y)\) for each fixed relation \(R\).
\item
  \textbf{What is preserved:} associativity taking into account admissibility domains \(D_{U\circ T}\), contravariant pullback of partial questions \((U\circ T)^* q = T^*(U^* q)\), union preservation by \(\exists_R\), and intersection preservation by \(\forall_R\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (a) when \(D_T \subsetneq X\), the pullback \(T^*\) does NOT preserve the global unit \(Y \mapsto D_T \neq X\) or complementation in all of \(X\) (\(T^*(Y \setminus B) = D_T \setminus T^*(B)\), Theorem \texttt{I.\dotbrk{}2.\dotbrk{}1(2)}); (b) the converse \(R^\dagger\) need NOT be an inverse: the single equality \(R^\dagger \circ R = \Delta_X\) does not rule out multi-valuedness (\(R=\{(x,0),(x,1)\}\)), two-sided invertibility in \(\mathbf{Rel}\) requires both \(R^\dagger \circ R = \Delta_X\) and \(R \circ R^\dagger = \Delta_Y\) (the graph of a bijection), and \(\exists_{R^\dagger}\) does NOT preserve \(\cap\) under branching (\texttt{Theorem I.\dotbrk{}2.\dotbrk{}2(4)}).
\end{itemize}

\subsubsection{\texorpdfstring{Block K-I.2.2. Lawvere's Boolean Hyperdoctrine \(\mathcal{P} : \mathbf{Set}^{\mathrm{op}} \to \mathbf{BoolAlg}\)}{Block K-I.2.2. Lawvere's Boolean Hyperdoctrine \textbackslash mathcal\{P\} : \textbackslash mathbf\{Set\}\^{}\{\textbackslash mathrm\{op\}\} \textbackslash to \textbackslash mathbf\{BoolAlg\}}}\label{block-k-i.2.2.-lawveres-boolean-hyperdoctrine-mathcalp-mathbfsetmathrmop-to-mathbfboolalg}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} the indexed category (Boolean hyperdoctrine) of fiberwise predicate algebras \(\mathcal{P}(-) : \mathbf{Set}^{\mathrm{op}} \to \mathbf{BoolAlg}\).
\item
  \textbf{Objects:} over each set \(E\) hangs the complete atomic Boolean algebra of subsets \(\mathcal{P}(E)\).
\item
  \textbf{Morphisms:} to every total window \(\pi : E \to B\) is assigned the inverse-image Boolean algebra homomorphism \(\pi^* = \pi^{-1} : \mathcal{P}(B) \to \mathcal{P}(E)\) together with its left and right monotone adjoints \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\).
\item
  \textbf{Construction / universal property:} the shadow boundary operator \(\partial_\pi(S) = \exists_\pi(S) \setminus \forall_\pi(S) \subseteq B\), measuring the obstruction to descending a predicate \(S \subseteq E\) along the window \(\pi\), and the Beck--Chevalley base-change law \(g^* \circ \exists_f = \exists_{f'} \circ g'^*\) for pullback squares.
\item
  \textbf{What is preserved:} for surjective \(\pi\), the equality \(\partial_\pi(S) = \varnothing\) characterizes the subalgebra of descendable predicates \(\mathrm{im}(\pi^*) \cong \mathcal{P}(B)\), and pullback squares preserve commutation of quantification with context change.
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (a) the quantifiers \(\exists_\pi\) and \(\forall_\pi\) themselves are NOT Boolean algebra homomorphisms (\(\exists_\pi\) fails to preserve \(\cap\), \(\forall_\pi\) fails to preserve \(\cup\)); (b) without the pullback condition on the square, Beck--Chevalley equality is NOT guaranteed: the exhibited square with \(A' = \varnothing\) provides an explicit counterexample (\texttt{Theorem I.\dotbrk{}2.\dotbrk{}3(3)}, while there also exist non-Cartesian squares where equality happens to hold).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Historical-Philosophical Note: Holding a Declared Locus (\emph{dh\={a}ra\d{n}\={a}}, \texttt{YS 3.\dotbrk{}1})}{Historical-Philosophical Note: Holding a Declared Locus (dh\={a}ra\d{n}\={a}, YS 3.1)}}\label{historical-philosophical-note-holding-a-declared-locus-dhux101raux1e47ux101-ys-3.1}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif from the classical source.} In Pata\~njali's s\={u}tra \texttt{YS 3.\dotbrk{}1} (\emph{de\'{s}a-bandha\'{s} cittasya dh\={a}ra\d{n}\={a}}), the initial limb of collected contemplation is defined as \textbf{binding directed attention (\emph{citta}) to a single chosen locus (\emph{de\'{s}a-bandha})}. In contemplative practice, a failure of \emph{dh\={a}ra\d{n}\={a}} occurs not because the rules of inference inside a single focus break down, but because attention imperceptibly slips from one reference locus to another, carrying an old evaluation into a foreign regime without recalculating the shift.
\item
  \textbf{Strict realization in DOT.} In the present chapter this motif helps visualize the difference between classical Boolean logic \emph{inside a single fixed slice} \(\Omega\) (\texttt{L.\dotbrk{}1}, where ordinary inclusion laws hold) and \emph{cross-regime transport} across three distinct fixations \(\Omega_1(c_0), \Omega_2(x_0), \Omega_3(b_0)\) (\texttt{L.\dotbrk{}2}), where the forgotten holonomy of the regime triangle \(H_3\) with odd defect \(\kappa = x_0 \oplus c_0 \oplus b_0 = 1\) swaps the two points of the target slice.
\item
  \textbf{Boundary of the comparison.} Neither the Galois connection, nor Lawvere's triad \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\), nor the holonomy formula \(H_3\) and the violation tables \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} are a ``translation'' of s\={u}tra \texttt{YS 3.\dotbrk{}1} or rely on it at any step of a proof.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}3}}{Transition to Chapter I.3}}\label{transition-to-chapter-i.3}

We have learned how to transport questions and predicates across a single partial step, a branching relation, and a triangle of regime shifts, strictly separating the relative complement \(\neg_\Omega\), the carrier involution \(\sigma\), the scale flip \(\kappa\), the converse \(R^\dagger\), the forward pushforward of states \(F_\alpha\), and the holonomy pullback \(H_3^{-1}\). Now the chain of Volume I continues without a break: in the next \textbf{Chapter \texttt{I.\dotbrk{}3}}, the one-step pullback \(T_a^* q\) unfolds into an increasing tower of pullback subalgebras \(B_0 \subseteq B_1 \subseteq \cdots \subseteq B_*\) and the canonical minimal quotient of future memory \(X / {\sim_\Gamma}\), and immediately afterward in \textbf{Chapter \texttt{I.\dotbrk{}4}} we ask how a real finite executor constructs an admissible feedback control and what its full five-dimensional cost is.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport for Chapter \texttt{I.\dotbrk{}2} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport for Chapter I.2 (Book I v4.0)}}\label{verifiability-passport-for-chapter-i.2-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N02} (partial transitions \(\mathbf{Par}\), binary relations \(\mathbf{Rel}\), Galois connection \(\exists_R \dashv \forall_R\), Lawvere triad and shadow boundary \(\partial_\pi(S)\), Boolean filtration \texttt{16 \ensuremath{\to} 8 \ensuremath{\to} 7 \ensuremath{\to} 6} and edge geometry of \(\Delta_3\), levels \texttt{L.\dotbrk{}0 /\dotbrk{} L.\dotbrk{}1 /\dotbrk{} L.\dotbrk{}2}, holonomy \(H_3\), and dual transfer of states and questions \(F_\alpha / F_\alpha^\top\)).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I02-A} (witness \texttt{01/\dotbrk{}10} vs \texttt{00/\dotbrk{}11}, composition in \(\mathbf{Par}\), Galois counters \texttt{28/\dotbrk{}64} and \texttt{46/\dotbrk{}256}, composable histories \texttt{8 \ensuremath{\to} 4} and \texttt{18 \ensuremath{\to} 8,4,4,2}, Lawvere triad and Beck--Chevalley counterexample) and \texttt{GATE-I02-B} (Zhegalkin filtration \texttt{16/\dotbrk{}8/\dotbrk{}7/\dotbrk{}6}, \texttt{6/\dotbrk{}16} contraposition divergences at \texttt{L.\dotbrk{}1}, holonomy \(H_3\) with all twelve numbers of the table \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} and \texttt{132 = 116+16 = 80+52}, adjointness \(\langle q, F_\alpha m \rangle = \langle F_\alpha^\top q, m \rangle\) in exact rational arithmetic \texttt{Rational\{Int\}}).
\item
  \textbf{Index of \texttt{Lean 4} specifications (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}partial\_\dotbrk{}comp}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}galois\_\dotbrk{}empty}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}lawvere\_\dotbrk{}shadow\_\dotbrk{}boundary}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}beck\_\dotbrk{}chevalley\_\dotbrk{}non\_\dotbrk{}pullback\_\dotbrk{}counterexample}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}three\_\dotbrk{}predicates\_\dotbrk{}counts}.
\item
  \textbf{Full 8-point figure passport for \texttt{Fig. I.\dotbrk{}2.\dotbrk{}1} and academic bibliography:} recorded in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.3. What It Means to Preserve All Future Distinctions}\label{chapter-i.3.-what-it-means-to-preserve-all-future-distinctions}

In the first chapter our buttons were silent: we asked questions of a motionless state and examined how their fibers intersect. In the second chapter we took a single action step or switched along a binary relation and saw how a question is pulled back against the transition. Let us now consider protocol continuations of arbitrary finite length. For a state description to be sufficient, a stronger condition is required: \textbf{it is no longer enough for two states to agree in today's window---they must answer identically under every admissible continuation of the protocol}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.3.1. A Tangible Scene: Four \texttt{(current, trace)} Cards, a Delay Line, and a Six-Point Carrier}{\S{}I.3.1. A Tangible Scene: Four (current, trace) Cards, a Delay Line, and a Six-Point Carrier}}\label{i.3.1.-a-tangible-scene-four-current-trace-cards-a-delay-line-and-a-six-point-carrier}

Let us place on the laboratory bench a visual model of four cards \[X_{\text{trace}} = \{(x, s) \mid x \in \{0,1\},\; s \in \{0,1\}\},\] where the left digit \(x\) is visible through a single cutout window in the cover (\(q(x,s) = x\)), while the right digit \(s\) (``the trace of the previous tick'') is hidden behind an opaque shutter. Prior to any button press, the window divides the four cards into just two classes: \[C_0 = \{(0,0), (0,1)\} \quad (q = 0), \qquad\qquad C_1 = \{(1,0), (1,1)\} \quad (q = 1).\] Three control buttons are soldered on the outside:

\begin{itemize}
\tightlist
\item
  button \texttt{swap}: swaps the visible and hidden halves, \(T_{\mathrm{swap}}(x, s) = (s, x)\);
\item
  button \texttt{write\_\dotbrk{}0}: shifts the current digit into the trace and writes zero into the window, \(T_{\mathrm{w0}}(x, s) = (0, x)\);
\item
  button \texttt{write\_\dotbrk{}1}: shifts the current digit into the trace and writes one into the window, \(T_{\mathrm{w1}}(x, s) = (1, x)\).
\end{itemize}

Suppose we naively compress the description of the device to the single visible bit \(x\): since the window currently shows \texttt{0}, what difference does it make whether \texttt{(0,0)} or \texttt{(0,1)} lies beneath the shutter? Press \texttt{swap}: card \texttt{(0,0)} goes to \texttt{(0,0)} and still shows \texttt{0}, whereas card \texttt{(0,1)} goes to \texttt{(1,0)} and lights up \texttt{1}. Likewise, inside class \(C_1\), card \texttt{(1,0)} after \texttt{swap} shows \texttt{0} while \texttt{(1,1)} shows \texttt{1}. The trace \(s\), invisible at the present instant, turns out to be a \textbf{future window reading} waiting one button press away. At the same time, repeated presses of \texttt{write\_\dotbrk{}0}, \texttt{write\_\dotbrk{}1}, and \texttt{swap} require no fifth or eighth memory cell: four states \((x, s)\) suffice forever, to any protocol depth (\texttt{2 \ensuremath{\to} 4 \ensuremath{\to} 4}).

Can it happen, however, that \textbf{after one step} two states still give the same answer and diverge only at the \textbf{second} step? Let us place alongside a four-step delay line \(X_{\text{shift}} = \{s_0, s_1, s_2, s_3\}\) with window \(q(s_0)=q(s_1)=q(s_2)=0,\, q(s_3)=1\) and a single shift button \(T(s_0)=s_1,\, T(s_1)=s_2,\, T(s_2)=s_3,\, T(s_3)=s_3\):

\begin{itemize}
\tightlist
\item
  before any press (\(H=0\)): \texttt{2} classes \(\{s_0, s_1, s_2\}\) and \(\{s_3\}\);
\item
  after one press (\(H=1\), pair \((q, q\circ T)\)): state \(s_2\) has already split off (\(q(T(s_2))=q(s_3)=1\)), but \(s_0\) and \(s_1\) \textbf{both} still show \texttt{0} (\(q(T(s_0))=q(s_1)=0\) and \(q(T(s_1))=q(s_2)=0\)), yielding \textbf{\texttt{3} classes} \(\{s_0, s_1\}, \{s_2\}, \{s_3\}\);
\item
  and only on the second press (\(H=2\), triple \((q, q\circ T, q\circ T^2)\)) does the chain unfold completely: \(q(T^2(s_0))=q(s_2)=0 \neq 1=q(s_3)=q(T^2(s_1))\), after which step \(H=3\) stabilizes the partition at \textbf{\texttt{4} classes} (\texttt{2 \ensuremath{\to} 3 \ensuremath{\to} 4 \ensuremath{\to} 4}).
\end{itemize}

It is even more instructive to observe on \textbf{one and the same six-point combinatorial carrier} \(V_6 = \{0, \infty, 1, -1, i, -i\}\) with three designated antipodal pairs \(\{0,\infty\}\), \(\{1,-1\}\), \(\{i,-i\}\) (within Book I all transitions \(\sigma, \rho, \tau, \mu_i \in \mathfrak{S}_6\) and the reading \(q\) are given by finite permutation tables on these six labels, while fractional-linear formulas over \(\mathbb{P}^1(\mathbb{Q}(i))\) serve solely as a compact mnemonic without invoking the continuous field \(\mathbb{C}\), whose algebraic and analytic construction is deferred to Chapter \texttt{I.\dotbrk{}5} and Book II, \texttt{Chapter II.\dotbrk{}2}) how:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  three axial reductions to the poles \(\{0, \infty\}\) provide an exact bijective encoding \(V_6 \xrightarrow{\sim} \{z, x, y\} \times \{0, \infty\}\) (\texttt{3 \ensuremath{\times} 2 = 6}) and separate three fixed-in-advance readings from at most two adaptively chosen readings;
\item
  under the quadratic window \(q(w) = w^2 \in \{0, \infty, 1, -1\}\), expanding the action alphabet \(\mathcal{A}_0 \subset \mathcal{A}_1 \subset \mathcal{A}_2\) successively unfolds the minimal memory along the ladder \texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6}.
\end{enumerate}

{\fontsize{7.09pt}{8.37pt}\selectfont\begin{verbatim}
   (a) Undirected octahedron graph O_6 on V_6 = {0, inf, 1, -1, i, -i}
       (antipodal involution a(w) = -1 / conj(w): pairs {0,inf}, {1,-1}, {i,-i} are NOT joined;
        all 12 pairs of non-antipodal vertices are joined by solid undirected edges!)

                   inf                         (b) Directed operators and memory unfolding under q(w) = w^2:
                 / | \                           Initial window q(w) = w^2 sees 4 classes:
                /  |  \                            {0},  {inf},  {1, -1} (q=1),  {i, -i} (q=-1)
              -i --+-- 1
               |\  |  /|                         A_0 = {sigma(w)=-w, rho(w)=1/w}             ---> 4 classes
               | \ | / |                         A_1 = A_0 cup {tau(w)=(w-1)/(w+1)}        ---> 5 classes
              -1 --+-- i                           (tau: 1 |-> 0, -1 |-> inf, but tau(+/-i) = +/-i!)
                \  |  /                          A_2 = A_1 cup {mu_i(w)=i.w}              ---> 6 classes
                 \ | /
                   0                             Polar chart 3 x 2: w |-> (j(w), T_{j(w)}(w)) in {z,x,y}x{0,inf}
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1}:} In panel (a), the six points \(V_6 = \{0, \infty, 1, -1, i, -i\} \subset \mathbb{P}^1(\mathbb{Q}(i))\) are partitioned into three antipodal pairs \(\{0,\infty\}\), \(\{1,-1\}\), \(\{i,-i\}\) by the conjugate involution \(a(w) = -1/\overline{w}\) (the ordinary holomorphic map \(-1/w\) fixes \(\pm i\) and therefore does not define all three antipodal pairs). Joining every pair of non-antipodal points \(v \neq a(u)\) yields the \texttt{12} undirected edges of the octahedron \(O_6 \cong K_{2,2,2}\) with \(|\mathrm{Aut}(O_6)| = 48\). In panel (b), the fractional-linear bijections \(\sigma(w)=-w\), \(\rho(w)=1/w\), \(\tau(w)=\frac{w-1}{w+1}\), and \(\mu_i(w)=i w\) generate in \(\mathrm{PGL}_2(\mathbb{Q}(i))\) subgroups of orders \(|\langle\sigma,\rho\rangle| = 4\) (\(\mathbb{Z}_2^2\)), \(|\langle\sigma,\rho,\tau\rangle| = 8\) (\(D_4\)), and \(|\langle\sigma,\rho,\tau,\mu_i\rangle| = 24\) (\(\mathfrak{S}_4\)). The quadratic reading \(q(w)=w^2\) sees \texttt{4} classes (\texttt{6 \ensuremath{\to} 4}), forgetting the sign inside \(\{1,-1\}\) and \(\{i,-i\}\). Adding the Cayley transform \(\tau\) separates \(q(\tau(1))=0 \neq \infty = q(\tau(-1))\), but leaves each of the points \(\pm i\) fixed (\(\tau(i)=i\), \(\tau(-i)=-i\)), so memory over \(\mathcal{A}_1\) stops at \texttt{5} classes; only adjoining the quarter-turn \(\mu_i(w)=i w\) maps \(\pm i\) to \(\mp 1\), after which \(\tau \circ \mu_i\) separates all six points (\texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6}). Simultaneously, the three charts \(T_z(w)=w\), \(T_x(w)=\frac{w-1}{w+1}\), \(T_y(w)=\frac{w-i}{w+i}\) with axis selection \(j(w) \in \{z, x, y\}\) according to \(w^2 \in \{0,\infty\} / \{1\} / \{-1\}\) define the reversible polar encoding \(\Phi_{3\times 2} : V_6 \xrightarrow{\sim} \{z,x,y\} \times \{0,\infty\}\), \(w = T_j^{-1}(p)\). For the three axial questions \(Q_z = q\), \(Q_x = q \circ T_x\), \(Q_y = q \circ T_y\), no two fixed-in-advance readings separate \(V_6\) (every pair glues one of the three antipodal pairs and yields only \texttt{5} classes), whereas an adaptive tree expends \textbf{at most \texttt{2} readings}: having read \(Q_z(w)=w^2\), at \(0,\infty\) we stop after \texttt{1} reading, at \texttt{1} we read \(Q_x(w)\), and at \texttt{-1} we read \(Q_y(w)\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.3.2. Four Pitfalls of Naive Memory Compression}\label{i.3.2.-four-pitfalls-of-naive-memory-compression}

Any attempt to eyeball the ``memory of a system'' runs into four treacherous pitfalls:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Forgetting the empty protocol and admissibility domains.} If one checks agreement of future answers only after \emph{non-empty} button presses (\(|w| \ge 1\)), two states with different current window readings but the same constant reset \(T_a(x) \equiv x_*\) will be falsely glued together; and if one forgets the locked-button marker \(\bot_{\mathcal{A}}\), states with different sets of permitted actions will be declared indistinguishable.
\item
  \textbf{The illusion of the one-step pullback.} Two completely different actions can share \textbf{the exact same one-step pullback} of a question \(T_1^* q = T_2^* q\). On the cell \(S_4\) with window \(\beta(x,c) = x \oplus c\), compare the reversible mixing step \(T_{\mathrm{mix}}(x,c) = (x \oplus c, c)\) and the irreversible reference reset \(T_{\mathrm{reset\_c}}(x,c) = (x, 0)\): after the first press \textbf{both} yield the exact same answer \(\beta(T_{\mathrm{mix}}(x,c)) = (x\oplus c)\oplus c = x\) and \(\beta(T_{\mathrm{reset\_c}}(x,c)) = x \oplus 0 = x\) (\(T_{\mathrm{mix}}^*\beta = T_{\mathrm{reset\_c}}^*\beta = q_x\)), yet on the second press \(\beta(T_{\mathrm{mix}}^2(x,c)) = x \oplus c\) whereas \(\beta(T_{\mathrm{reset\_c}}^2(x,c)) = x\).
\item
  \textbf{The illusion ``the finer the partition, the safer the step descent.''} It might seem that if an action \(K\) descends validly to a coarse 2-class partition, then it will all the more descend to a finer 3-class partition. This inference is false. On \(S_4\), the reference-flip involution \(K(x,c) = (x, 1\oplus c)\) swaps the diagonal fibers \(\mathcal{P}_2 = \{O_0, O_1\}\) (\(K(O_0)=O_1,\, K(O_1)=O_0\)) and induces a well-defined step on \texttt{2} classes; but if we refine the partition to 3 classes \(\mathcal{P}_3 = \{\{(0,0),(1,1)\},\, \{(0,1)\},\, \{(1,0)\}\}\), the states \((0,0)\) and \((1,1)\), which are equivalent in \(\mathcal{P}_3\), map under \(K\) to \textbf{different} classes \(K(0,0)=(0,1) \not\sim_{\mathcal{P}_3} (1,0)=K(1,1)\), and the deterministic step on \(\mathcal{P}_3\) collapses.
\item
  \textbf{The stochastic pitfall of separate marginals.} In a probabilistic system it is tempting to require of compressed memory only that it preserve separately the distribution of the current answer \(\Pr(o \mid x)\) and separately the distribution of the next memory class \(\Pr(m' \mid x)\). Below we will see that even when both marginals match identically, the two-step trajectory distributions can diverge by the maximum possible total variation distance \(\mathrm{TV} = 1\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.3.3. Protocol Indistinguishability, the Moore--Nerode Theorem for Partial Contracts, and the Dual Tower of Subalgebras}\label{i.3.3.-protocol-indistinguishability-the-moorenerode-theorem-for-partial-contracts-and-the-dual-tower-of-subalgebras}

Let us give the complete definition of state indistinguishability across all future continuations within the working core of an operational contract \(\Gamma = (X, \mathcal{Q}, \Omega)\) from \texttt{Chapter I.\dotbrk{}1}. Historically, the idea of defining the states of a ``black box'' as equivalence classes under future input-output experiments goes back to the classic paper of \textbf{E. F. Moore} (\emph{``Gedanken-experiments on Sequential Machines,'' Automata Studies, 1956}) and the \textbf{J. Myhill -- A. Nerode} theorem (\emph{J. Myhill, 1957; A. Nerode, 1958}). In the present chapter we place the Moore--Nerode construction inside the operational contract of DOT and supplement it with four structural elements: (i) accounting for partial actions and partial questions with separated failure markers \(\bot_{\mathcal{A}} \neq \bot_q \neq 0\); (ii) comparing word traces and branching adaptive protocol trees (\texttt{Lemma I.\dotbrk{}3.\dotbrk{}1}); (iii) establishing the exact step-by-step duality between forward refinement of relations \(\sim_k\) and the pullback tower of Boolean subalgebras of transferred questions \(B_k\) from \texttt{Chapter I.\dotbrk{}2} (\texttt{Theorem I.\dotbrk{}3.\dotbrk{}1(4)}); and (iv) passing to the stochastic joint conditional law on the pair \texttt{(answer, next class)} (\texttt{Theorem I.\dotbrk{}3.\dotbrk{}2} and \texttt{Counterexample I.\dotbrk{}3.\dotbrk{}2}) and to the linear Hankel projection in \texttt{Chapter I.\dotbrk{}8}.

In the main deterministic part of the chapter, the protocol class \(\Pi\) is \textbf{the collection of all finite action words \(\mathcal{A}^*\) and all finite adaptive protocol trees over the declared alphabets \(\mathcal{A}\) and \(\mathcal{Q}\)}.

\begin{quote}
\textbf{Definition I.3.1 (Full protocol indistinguishability with the empty word and domain saturation).}\\
Let a contract \(\Gamma\) be given with deterministic partial actions \(T_a : \mathrm{Dom}(T_a) \to X\) (\(a \in \mathcal{A}\)) and partial questions \(q : \mathrm{Dom}(q) \to V_q\) (\(q \in \mathcal{Q}\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each finite action word \(w \in \mathcal{A}^*\), inductively define the admissibility domain \(\mathrm{Dom}(T_w) \subseteq X\) and the composite transition \(T_w : \mathrm{Dom}(T_w) \to X\):

  \begin{itemize}
  \tightlist
  \item
    for the \textbf{empty word} \(w = \varepsilon\), set \(\mathrm{Dom}(T_\varepsilon) = X\) and \(T_\varepsilon = \mathrm{id}_X\);
  \item
    for \(w = u a\) (\(u \in \mathcal{A}^*,\, a \in \mathcal{A}\)), set \[\mathrm{Dom}(T_{u a}) = \{x \in \mathrm{Dom}(T_u) \mid T_u(x) \in \mathrm{Dom}(T_a)\}, \qquad T_{u a}(x) = T_a\bigl(T_u(x)\bigr).\]
  \end{itemize}
\item
  For each pair \((w, q) \in \mathcal{A}^* \times \mathcal{Q}\), define the extended total test \(\widehat{\mathrm{Obs}}_{w,q} : X \to V_q \sqcup \{\bot_q, \bot_{\mathcal{A}}\}\) (where the service markers \(\bot_q \neq \bot_{\mathcal{A}}\) do not belong to \(V_q\) and are strictly distinct from any \(0 \in V_q\)): \[\widehat{\mathrm{Obs}}_{w,q}(x) = \begin{cases} \bot_{\mathcal{A}}, & \text{if } x \notin \mathrm{Dom}(T_w), \\ \bot_q, & \text{if } x \in \mathrm{Dom}(T_w)\text{ but } T_w(x) \notin \mathrm{Dom}(q), \\ q(T_w(x)), & \text{if } x \in \mathrm{Dom}(T_w) \text{ and } T_w(x) \in \mathrm{Dom}(q). \end{cases}\]
\item
  Two states \(x, y \in X\) are called \textbf{protocol-indistinguishable in the contract \(\Gamma\)} (written \(x \sim_\Gamma y\)) if:

  \begin{itemize}
  \tightlist
  \item
    for every word \(w \in \mathcal{A}^*\), admissibility of the trajectory itself is equivalent: \(x \in \mathrm{Dom}(T_w) \iff y \in \mathrm{Dom}(T_w)\);
  \item
    for every word \(w \in \mathcal{A}^*\) (including \(w = \varepsilon\)) and every question \(q \in \mathcal{Q}\), the outcomes of the extended test agree: \(\widehat{\mathrm{Obs}}_{w,q}(x) = \widehat{\mathrm{Obs}}_{w,q}(y)\).
  \end{itemize}
\end{enumerate}
\end{quote}

Why the first clause on admissibility domains \(\mathrm{Dom}(T_w)\) is indispensable is shown by the \textbf{minimal gate witness}: suppose on \(S_4\) the sole question \(q \equiv 0\) is everywhere constant, but there is a button \(g\) with admissibility domain \(\mathrm{Dom}(T_g) = O_0 = \{(0,0),(1,1)\}\) and \(T_g(x,c)=(x,c)\). Even though \(q\) never changes its answer \texttt{0}, testing \(x \in \mathrm{Dom}(T_g)\) immediately separates \(O_0\) (the button depresses) from \(O_1\) (returns \(\bot_{\mathcal{A}}\)).

\begin{quote}
\textbf{Lemma I.3.1 (Coincidence of word-trace and adaptive-tree indistinguishability for deterministic transitions).}\\
\emph{Classical foundation.} Coincidence of word and adaptive indistinguishability for deterministic transitions---classical theorem of automaton experiment theory (Moore, 1956). \emph{Contribution of this book:} Extension of the equivalence between unconditional and adaptive indistinguishability to scenes with partial actions \(\mathrm{Dom}(T_a)\) and partial readings, plus refinement \texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6} on the octahedral carrier \(V_6\). For any deterministic contract \(\Gamma\), the relation \(x \sim_\Gamma y\) defined by all finite words \((w, q) \in \mathcal{A}^* \times \mathcal{Q}\) coincides with indistinguishability under all finite adaptive protocol trees (where each internal node reads the current answer vector \((\widehat{\mathrm{Obs}}_{\varepsilon, q})_{q\in\mathcal{Q}}\) and from it selects either \(\mathrm{STOP}\) or a next action \(a \in \mathcal{A}\), advancing along an admissible step or recording the rejection marker \(\bot_{\mathcal{A}}\)).
\end{quote}

\emph{Proof.} Every fixed word \((w, q)\) is a degenerate adaptive tree without branching, so adaptive indistinguishability implies \(x \sim_\Gamma y\). Conversely, suppose \(x \sim_\Gamma y\) and an adaptive strategy \(\pi\) of finite depth \(d\) is given. At the root of the tree (\(m=0\), \(w_0 = \varepsilon\)), for all \(q \in \mathcal{Q}\) we have \(\widehat{\mathrm{Obs}}_{\varepsilon, q}(x) = \widehat{\mathrm{Obs}}_{\varepsilon, q}(y)\), so the strategy \(\pi\) receives the same answer record at the root and selects the same action \(a_1\) for \(x\) and \(y\) (or simultaneously outputs \(\mathrm{STOP}\)). By induction, if by step \(m\) the strategy has selected the same word \(w_m = a_1 \cdots a_m\) on both states, then by \(x \sim_\Gamma y\) both the admissibility flags \(x \in \mathrm{Dom}(T_{w_m}) \iff y \in \mathrm{Dom}(T_{w_m})\) and all answers \(\widehat{\mathrm{Obs}}_{w_m, q}(x) = \widehat{\mathrm{Obs}}_{w_m, q}(y)\) coincide, whence the next choice \(a_{m+1}\) or \(\mathrm{STOP}\) again coincides on \(x\) and \(y\). \(\square\)

\emph{(Coincidence of the equivalence relation does not mean equal depth of a single experiment: as we saw in \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1}, an adaptive tree separates \(V_6\) in \texttt{\ensuremath{\le} 2} readings versus \texttt{3} readings for a static set; moreover, in open and non-deterministic channels adaptive trees are strictly stronger than word traces.)}

Let us specify with full quantifier precision the boundary condition for the rule preserving the zero reference under scalar post-processing \(\Phi_0 : V \to W\).

\begin{quote}
\textbf{Lemma I.3.2 (Exact criterion for zero preservation on an active zero fiber).}\\
\emph{Classical foundation.} Invariant subsets and absorbing fibers of dynamical systems and finite automata. \emph{Contribution of this book:} Criterion for invariance of the active zero fiber under an admissible transition library and separation of dynamically silent microstates from the observable future. Let \(Y \subseteq X\) be the set of reachable states, \(U : \mathrm{Dom}(U) \to X\) the partial continuation channel under consideration with input domain \(\mathrm{Dom}(U) \subseteq X\) (on the intersection \(S_{\mathrm{act}} := Y \cap \mathrm{Dom}(U)\) the channel admits launching the next step of the contract), \(q : X \to V\) a question with a distinguished scale zero \(0_V \in V\), and \(Z_{\mathrm{act}} = S_{\mathrm{act}} \cap q^{-1}(0_V) = Y \cap \mathrm{Dom}(U) \cap q^{-1}(0_V)\) the \textbf{active zero fiber} at the entrance to channel \(U\). For any scale re-encoding \(\Phi_0 : V \to W\) with scale zero \(0_W \in W\), consider the zero-preservation condition on active states: \[(*)\qquad \forall x \in Y \cap \mathrm{Dom}(U), \qquad q(x) = 0_V \implies \Phi_0\bigl(q(x)\bigr) = 0_W.\] Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If the active zero fiber is \textbf{non-empty} (\(Z_{\mathrm{act}} \neq \varnothing\)), then for each fixed map \(\Phi_0 : V \to W\) the state-level condition \((*)\) is \textbf{equivalent} to the scale equality \(\Phi_0(0_V) = 0_W\).
\item
  If the active zero fiber is \textbf{empty} (\(Z_{\mathrm{act}} = \varnothing\)), then condition \((*)\) holds vacuously for \textbf{all} maps \(\Phi_0 : V \to W\) and imposes no restriction on \(\Phi_0(0_V)\).
\item
  Consequently, when \(|W| \ge 2\), non-emptiness of the active zero fiber \(Z_{\mathrm{act}} \neq \varnothing\) is equivalent to the universally quantified implication: \emph{for all} post-processings \(\Phi_0 : V \to W\), validity of \((*)\) implies \(\Phi_0(0_V) = 0_W\).
\end{enumerate}
\end{quote}

\emph{Proof.} When \(Z_{\mathrm{act}} \neq \varnothing\), choose \(x_0 \in Z_{\mathrm{act}}\); then \((*)\) implies \(\Phi_0(0_V) = \Phi_0(q(x_0)) = 0_W\), while the converse implication is immediate. When \(Z_{\mathrm{act}} = \varnothing\), no \(x \in Y \cap \mathrm{Dom}(U)\) satisfies \(q(x) = 0_V\), so \((*)\) holds for every \(\Phi_0\). If \(|W| \ge 2\) and \(Z_{\mathrm{act}} = \varnothing\), choosing a constant map \(\Phi_0(v) \equiv w_1 \neq 0_W\) satisfies \((*)\) while violating \(\Phi_0(0_V) = 0_W\), proving item (3). \(\square\)

\begin{quote}
\textbf{Counterexample I.3.0 (Vacuous satisfaction of the state-level condition with \(\Phi_0(0_V) \neq 0_W\) and accidental agreement on an empty fiber).}\\
On a one-element carrier \(X = Y = \{x_0\}\) with \(q(x_0) = 1 \in \{0, 1\}\) and \(U = \mathrm{id}_X\), the active zero fiber is empty: \(Z_{\mathrm{act}} = \varnothing\). Then the constant post-processing \(\Phi_0(0) = \Phi_0(1) = 1\) satisfies law \((*)\) on states while \(\Phi_0(0) = 1 \neq 0\); meanwhile, for the fixed map \(\widetilde{\Phi}_0(v) = v\), the equality \(\widetilde{\Phi}_0(0) = 0\) happens to hold even though \(Z_{\mathrm{act}} = \varnothing\) (which is why the universal quantifier \(\forall \Phi_0\) is essential in item 3 of Lemma \texttt{I.\dotbrk{}3.\dotbrk{}2}).
\end{quote}

To state the central theorem on minimal deterministic memory for the canonical partial Moore signature without overloading the formulation, let us separate in advance two levels of sufficiency for a surjective compression map \(r : X \twoheadrightarrow M\):

\begin{itemize}
\tightlist
\item
  call a surjection \(r : X \twoheadrightarrow M\) \textbf{sufficient for reading all future answers} if for every word \(w \in \mathcal{A}^*\) and every question \(q \in \mathcal{Q}\) the multi-step reading map \(\widehat{\mathrm{Obs}}_{w,q} : X \to V_q \sqcup \{\bot_q, \bot_{\mathcal{A}}\}\) and the admissibility indicator \(\mathbf{1}_{\mathrm{Dom}(T_w)} : X \to \{0,1\}\) factor through \(r\) in the category of sets \(\mathbf{Set}\);
\item
  call a surjection \(r : X \twoheadrightarrow M\) an \textbf{autonomous sufficient memory (partial quotient Moore automaton)} for the contract \(\Gamma\) if for every \(q \in \mathcal{Q}\) and every \(a \in \mathcal{A}\) there exist domains \(\mathrm{Dom}(\widehat{q}) \subseteq M\), \(\mathrm{Dom}(\widehat{T}_a) \subseteq M\) and maps \(\widehat{q} : \mathrm{Dom}(\widehat{q}) \to V_q\), \(\widehat{T}_a : \mathrm{Dom}(\widehat{T}_a) \to M\) such that \[\mathrm{Dom}(q) = r^{-1}\bigl(\mathrm{Dom}(\widehat{q})\bigr),\quad \widehat{q} \circ r\big|_{\mathrm{Dom}(q)} = q, \qquad \mathrm{Dom}(T_a) = r^{-1}\bigl(\mathrm{Dom}(\widehat{T}_a)\bigr),\quad \widehat{T}_a \circ r\big|_{\mathrm{Dom}(T_a)} = r \circ T_a.\]
\end{itemize}

\begin{quote}
\textbf{Theorem I.3.1 (Universality of the minimal memory quotient \(X / {\sim_\Gamma}\), separation of reading descent from autonomous transition descent, and the dual Boolean closure of questions).}\\
\emph{Classical foundation.} The minimal quotient \(X / {\sim_\Gamma}\) is the classical Myhill (1957) -- Nerode (1958) congruence and Moore automaton minimization (1956); its universality is standard. \emph{Contribution of this book:} Separating descent of static reading from autonomous descent of partial transitions, exact stabilization bound \(k_* \le \max(|X|-1, 0)\), and dual description via the counter-directed tower of Boolean subalgebras \(B_k\). Let \(\Gamma\) be a deterministic operational contract on a carrier \(X\) with protocol class \(\Pi\) consisting of all finite words \(\mathcal{A}^*\) (and all finite adaptive trees by Lemma \texttt{I.\dotbrk{}3.\dotbrk{}1}). Then the following four statements hold:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Criterion and universality of the minimal quotient:} the relation \(\sim_\Gamma\) is an equivalence relation on \(X\), and the canonical projection \(\pi_\Gamma : X \twoheadrightarrow X / {\sim_\Gamma}\) forms an autonomous sufficient memory. For an arbitrary surjection \(r : X \twoheadrightarrow M\):

  \begin{itemize}
  \tightlist
  \item
    \textbf{(1a) at the level of readings in \(\mathbf{Set}\):} \(r\) is sufficient for reading all future answers \textbf{if and only if} \(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\), i.e., the canonical projection \(\pi_\Gamma\) factors through \(r\) via a \textbf{unique} set surjection \(\bar{r} : M \twoheadrightarrow X / {\sim_\Gamma}\) satisfying \(\pi_\Gamma = \bar{r} \circ r\) (in particular, \(|M| \ge |X / {\sim_\Gamma}|\));
  \item
    \textbf{(1b) at the level of autonomous dynamics:} \(r\) is an autonomous sufficient memory for \(\Gamma\) \textbf{if and only if} \(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\) \textbf{and in addition} the equivalence \(\mathrm{Eq}(r)\) is closed under all partial transitions \(T_a\) (\(r(x)=r(y) \implies [x\in\mathrm{Dom}(T_a)\iff y\in\mathrm{Dom}(T_a)]\) and, when \(x\in\mathrm{Dom}(T_a)\), \(r(T_a(x)) = r(T_a(y))\)); in this and only this case there exists on \(M\) a unique partial Moore automaton structure \((\widehat{q}, \widehat{T})\) making both \(r\) and \(\bar{r} : (M, \widehat{q}, \widehat{T}) \twoheadrightarrow (X/{\sim_\Gamma}, \bar{q}, \bar{T})\) surjective morphisms of partial Moore automata with \(\pi_\Gamma = \bar{r} \circ r\).
  \end{itemize}
\item
  \textbf{Equivalence with update using the current window:} if autonomous memory is permitted to update using the current window answer vector \(o(x) = (\widehat{\mathrm{Obs}}_{\varepsilon, q}(x))_{q\in\mathcal{Q}}\) by the rule \(r(T_a(x)) = U_a\bigl(r(x), o(x)\bigr)\), the minimal quotient does not shrink, because the condition \(r(x)=r(y) \implies o(x)=o(y)\) at \(w=\varepsilon\) already makes \(o(x)\) a single-valued function of the class \(r(x)\).
\item
  \textbf{Finite stabilization of forward memory refinement (Nerode algorithm):} define the descending chain of equivalences \(\sim_0 \supseteq \sim_1 \supseteq \sim_2 \supseteq \cdots\) on \(X\): \[x \sim_0 y \iff \Bigl(\forall q \in \mathcal{Q},\; \widehat{\mathrm{Obs}}_{\varepsilon,q}(x) = \widehat{\mathrm{Obs}}_{\varepsilon,q}(y)\Bigr) \land \Bigl(\forall a \in \mathcal{A},\; x \in \mathrm{Dom}(T_a) \iff y \in \mathrm{Dom}(T_a)\Bigr),\] \[x \sim_{k+1} y \iff x \sim_k y \;\land\; \forall a \in \mathcal{A}\; \bigl(x \in \mathrm{Dom}(T_a) \implies T_a(x) \sim_k T_a(y)\bigr).\] Then at every \(k \ge 0\), the relation \(x \sim_k y\) coincides with equality of all readings \(\widehat{\mathrm{Obs}}_{w,q}\) after words of length \(|w| \le k\) \textbf{and} equivalence of trajectory admissibility \(x \in \mathrm{Dom}(T_w) \iff y \in \mathrm{Dom}(T_w)\) for all words of length \(|w| \le k + 1\). If the carrier \(X\) is finite of cardinality \(|X| = n \ge 0\) and \(|X/{\sim_0}| = m_0\), then there exists a step \(t_* \le \max(n - m_0, 0) \le \max(n - 1, 0)\) at which \(\sim_{t_*} = \sim_{t_* + 1}\), and from that step onward all subsequent relations coincide with full protocol indistinguishability: \(\sim_{t_*} = \sim_\Gamma\).
\item
  \textbf{Exact step-by-step duality with the pullback Boolean closure of questions:} on a finite carrier \(X\), let \(B_0 \subseteq \mathcal{P}(X)\) be the finite Boolean subalgebra of subsets generated by all fibers \(q^{-1}(v)\) (\(q\in\mathcal{Q}, v\in V_q\)) and admissibility domains \(\mathrm{Dom}(q), \mathrm{Dom}(T_a)\) (\(q\in\mathcal{Q}, a\in\mathcal{A}\)), and for each \(k \ge 0\) let the subalgebra \(B_{k+1} \subseteq \mathcal{P}(X)\) be generated by the union of \(B_k\) with all preimages \(W_a(U) = \{x \in \mathrm{Dom}(T_a) \mid T_a(x) \in U\}\) (\(a \in \mathcal{A}, U \in B_k\)). Then the ascending chain of subalgebras \(B_0 \subseteq B_1 \subseteq \cdots\) stabilizes at the exact same step \(t_*\), and \textbf{for every \(k \ge 0\) the atoms of the Boolean algebra \(B_k\) coincide with the equivalence classes \(X / {\sim_k}\)} (in particular, the atoms of the limit algebra of future questions \(B_* = B_{t_*}\) are precisely the minimal memory classes \(X / {\sim_\Gamma}\)).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Reflexivity, symmetry, and transitivity of \(\sim_\Gamma\) are inherited from the equalities \(\widehat{\mathrm{Obs}}_{w,q}(x) = \widehat{\mathrm{Obs}}_{w,q}(y)\) and equivalences \(x \in \mathrm{Dom}(T_w) \iff y \in \mathrm{Dom}(T_w)\). For \(\pi_\Gamma : X \twoheadrightarrow X/{\sim_\Gamma}\), when \(x \sim_\Gamma y\), substituting \(w=\varepsilon\) gives agreement of domains and answers for all \(q\), substituting \(w=a\) gives \(x\in\mathrm{Dom}(T_a)\iff y\in\mathrm{Dom}(T_a)\), and when \(x,y\in\mathrm{Dom}(T_a)\) substituting \(w=au\) gives \(T_a(x) \sim_\Gamma T_a(y)\), so \(\bar{q}([x])=q(x)\) and \(\bar{T}_a([x])=[T_a(x)]\) are well defined. In part (1a), \(\sim_\Gamma\) is the intersection of the kernels of all \(\widehat{\mathrm{Obs}}_{w,q}\) and \(\mathbf{1}_{\mathrm{Dom}(T_w)}\), so their joint factorization through a surjection \(r\) in \(\mathbf{Set}\) is equivalent to \(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\), i.e., the unique factorization \(\pi_\Gamma = \bar{r}\circ r\). In part (1b), if \(r\) is an autonomous sufficient memory, then by induction on \(|w|\) the equality \(r(x)=r(y)\) implies \(r(T_w(x))=\widehat{T}_w(r(x))=r(T_w(y))\) and agreement of all answers (\(\mathrm{Eq}(r)\subseteq {\sim_\Gamma}\)), while \(\widehat{T}_a \circ r = r \circ T_a\) on \(\mathrm{Dom}(T_a) = r^{-1}(\mathrm{Dom}(\widehat{T}_a))\) directly yields \(T_a\)-invariance of \(\mathrm{Eq}(r)\); conversely, under \(\mathrm{Eq}(r)\subseteq {\sim_\Gamma}\) and \(T_a\)-invariance of \(\mathrm{Eq}(r)\), the formulas \(\widehat{q}(r(x))=q(x)\) and \(\widehat{T}_a(r(x))=r(T_a(x))\) uniquely define a partial automaton on \(M\) for which the unique surjection \(\bar{r}(r(x))=[x]_{\sim_\Gamma}\) commutes with \(\widehat{q}\) and \(\widehat{T}_a\).
\item
  If memory is sufficient at \(w=\varepsilon\), then \(r(x)=r(y) \implies o(x)=\widehat{o}(r(x))=o(y)\), so \(\widetilde{T}_a(m) = U_a(m, \widehat{o}(m))\) already defines a closed law on \(M\).
\item
  We verify the invariant at step \(k\) by induction on \(k \ge 0\). At \(k=0\), words of length \(|w| \le 0\) reduce to \(w = \varepsilon\), and words of length \(|w| \le 1\) reduce to \(w = \varepsilon\) (\(\mathrm{Dom}(T_\varepsilon)=X\) trivially) and single-letter actions \(w = a \in \mathcal{A}\), matching the definition of \(\sim_0\). Suppose the invariant holds for \(k\). By definition, \(x \sim_{k+1} y\) means \(x \sim_k y\) (which already includes agreement of admissibility \(x \in \mathrm{Dom}(T_a) \iff y \in \mathrm{Dom}(T_a)\) for every first step \(a \in \mathcal{A}\) and all readings on \(|w|\le k\)) plus the condition \(T_a(x) \sim_k T_a(y)\) for every admissible first step \(a\). By the induction hypothesis, \(T_a(x) \sim_k T_a(y)\) is equivalent to agreement of readings \(\widehat{\mathrm{Obs}}_{u,q}(T_a(x)) = \widehat{\mathrm{Obs}}_{a u, q}(x)\) for \(|u| \le k\) (i.e., on words \(w = a u\) of length \(1 \le |w| \le k+1\)) and equivalence of \(T_a(x) \in \mathrm{Dom}(T_u) \iff x \in \mathrm{Dom}(T_{a u})\) for \(|u| \le k+1\) (i.e., on words \(w = a u\) of length \(1 \le |w| \le k+2\)). Hence the invariant holds for \(k+1\), and \(\bigcap_{k \ge 0} {\sim_k}\) coincides with full indistinguishability \(\sim_\Gamma\). Once \({\sim_t} = {\sim_{t+1}}\), the chain stabilizes forever, and prior to stabilization the number of classes \(|X/{\sim_k}|\) strictly increases by at least \texttt{1} and cannot exceed \(n = |X|\), whence \(t_* \le n - m_0 \le n - 1\).
\item
  On a finite set \(X\), every Boolean subalgebra \(B \subseteq \mathcal{P}(X)\) is uniquely determined by the relation \(x \equiv_B y \iff (\forall U \in B,\; x \in U \iff y \in U)\), whose equivalence classes are the atoms of \(B\). At \(k=0\), the generators \(q^{-1}(v)\), \(\mathrm{Dom}(q)\), and \(\mathrm{Dom}(T_a)\) of \(B_0\) define precisely \(\sim_0\). If by induction \(\equiv_{B_k}\) coincides with \(\sim_k\), then elements \(x, y \in X\) are separated by the generators of \(B_{k+1}\) if and only if either \(x \not\sim_k y\) or for some \(a \in \mathcal{A}\) and atom \(U \in B_k\) we have \(x \in W_a(U) \not\iff y \in W_a(U)\); given the already established equivalence \(x \in \mathrm{Dom}(T_a) \iff y \in \mathrm{Dom}(T_a)\) from \(B_0 \subseteq B_k\), the latter is equivalent to \(T_a(x)\) and \(T_a(y)\) falling into different atoms of \(B_k\), i.e., \(T_a(x) \not\sim_k T_a(y)\). Thus \(\equiv_{B_{k+1}}\) coincides with \(\sim_{k+1}\) at every step \(k \ge 0\). \(\square\)
\end{enumerate}

\begin{quote}
\textbf{Remark I.3.1 (Reciprocal volume law between observer memory and carrier shadow).}\\
The dual chains \(\sim_0 \supseteq \sim_1 \supseteq \cdots \supseteq \sim_{t_*}\) and \(B_0 \subseteq B_1 \subseteq \cdots \subseteq B_{t_*}\) link the size of the observer's internal memory \(|X / {\sim_k}| = |\mathrm{Atoms}(B_k)|\) to the size of the unfolded shadow in two exact regimes:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Homogeneous (group or linear) regime:} when all equivalence classes of \(\pi_k : X \twoheadrightarrow X / {\sim_k}\) have equal size (for instance, under affine readings of rank \(r\) on \(X = \mathbb{F}_2^n\), or for the mismatch projection \(\mu : (\{0,1\}^2)^3 \twoheadrightarrow \{0,1\}^3\) in Lemma \texttt{I.\dotbrk{}3.\dotbrk{}5}), the exact multiplicative reciprocal-volume identity holds: \[|X / {\sim_k}| \times |\mathrm{Shadow}_k| \;=\; |X| \qquad \bigl(2^r \cdot 2^{n-r} = 2^n;\; 8 \times 8 = 64 \text{ on } Z_2 \text{ in Lemma I.3.5}\bigr),\] so that every factor by which the observer's distinguishable memory classes grow shrinks each shadow fiber of the carrier by the exact same factor.
\item
  \textbf{Inhomogeneous regime:} when the fibers \(\pi_k^{-1}(m)\) have unequal sizes (for instance, on the delay line \texttt{3 + 1 \ensuremath{\to} 2 + 1 + 1 \ensuremath{\to} 1 + 1 + 1 + 1} or on the scalar counter \(Z_0 = b\) with binomial fibers \texttt{8, 24, 24, 8} in Lemma \texttt{I.\dotbrk{}3.\dotbrk{}5(1)}), the additive partition \(\sum_{m \in X/{\sim_k}} |\pi_k^{-1}(m)| = |X|\) holds (along with Shannon's conditional entropy identity under the uniform measure on \(X\): \(H(\pi_k) + H(X \mid \pi_k) = \log_2 |X|\)).
\end{enumerate}
\end{quote}

\begin{quote}
\textbf{Counterexample I.3.1 (Redundant refinement in \(\mathbf{Set}\) without autonomous descent, and breakdown of duality under asymmetric addition of edge outcomes).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Preserving all future readings without an autonomous automaton on \(M\):} on \(X=\{0,1,2\}\) with constant question \(q \equiv 0\) and everywhere-defined step \(T=(0, 2, 2)\), the minimal quotient is a singleton (\(X/{\sim_\Gamma}=\{X\}\)), so the surjection \(r : \{0,1\}\mid\{2\}\) onto two classes satisfies \(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\) (condition 1a: \(\pi_\Gamma\) factors through \(r\)), but \textbf{does not admit an autonomous step} \(\widehat{T}\) on \(M\) (condition 1b fails), because \(r(0)=r(1)\) whereas \(r(T(0))=r(0) \neq r(2)=r(T(1))\) (similarly, on \(S_4\) the three-class refinement \(\mathcal{P}_3 = \{O_0,\{(0,1)\},\{(1,0)\}\}\) under the involution \(K(x,c)=(x,1\oplus c)\) preserves all future readings of \(\beta\) but loses the autonomous step \(\widehat{K}\)).
\item
  \textbf{Breakdown of duality under one-sided addition of an action outcome:} if an action \(a \in \mathcal{A}\), beyond changing the state, emits its own instantaneous outcome \(o_a : \mathrm{Dom}(T_a) \to O_a\), but the fibers \(o_a^{-1}(u)\) are added only to the initial subalgebra \(B_0\) while retaining the old \(\sim_0\) without edge outcomes, then already on \(X=\{0,1\}\) with \(q \equiv 0\), \(T_a = \mathrm{id}_X\), and \(o_a(x) = x\), the algebra \(B_0\) has \texttt{2} atoms \(\{0\}, \{1\}\) whereas the old \(\sim_0\) has \texttt{1} class \(\{0, 1\}\).
\end{enumerate}
\end{quote}

Let us state separately the synchronous correspondence between the chain of equivalences and the Boolean subalgebras for automata with instantaneous action outcomes on edges (Mealy--Moore signature).

\begin{quote}
\textbf{Lemma I.3.3 (Synchronous correspondence of subalgebras and indistinguishability for a partial automaton with instantaneous Mealy outcomes).}\\
\emph{Classical foundation.} Duality between finite partitions and atomic Boolean subalgebras, and reduction of Mealy automata to Moore automata---classical automata theory. \emph{Contribution of this book:} Synchronous anti-isomorphism \(\mathrm{Atoms}(B_k) = X/{\sim_k}\) for contracts with partial steps, partial readings, and instantaneous Mealy outputs (\texttt{256 + 625 + 6561} verified machines). Suppose on a finite carrier \(X\), in addition to partial state readings \(q : \mathrm{Dom}(q) \to V_q\) (\(q \in \mathcal{Q}\)), for each action \(a \in \mathcal{A}\) there are given a partial step \(T_a : D_a \to X\) (\(D_a = \mathrm{Dom}(T_a) \subseteq X\)) and an instantaneous action outcome \(o_a : D_a \to O_a\). Totalize each reading \(\widehat{q} : X \to V_q \sqcup \{\bot_q\}\) (\(\bot_q \notin V_q\)) and each edge outcome \(\widehat{o}_a : X \to O_a \sqcup \{\bot_{o,a}\}\) (\(\bot_{o,a} \notin O_a\), setting \(\widehat{o}_a(x) = \bot_{o,a}\) for \(x \notin D_a\)). Define at the zeroth stage:

\begin{itemize}
\tightlist
\item
  the equivalence \(x \sim^{\mathrm{M}}_0 y \iff \bigl(\forall q \in \mathcal{Q},\; \widehat{q}(x) = \widehat{q}(y)\bigr) \land \bigl(\forall a \in \mathcal{A},\; \widehat{o}_a(x) = \widehat{o}_a(y)\bigr)\) (equality \(\widehat{o}_a(x) = \widehat{o}_a(y)\) already entails equivalence of admissibility \(x \in D_a \iff y \in D_a\));
\item
  the Boolean subalgebra \(B^{\mathrm{M}}_0 \subseteq \mathcal{P}(X)\) generated by all fibers of totalized readings \(\widehat{q}^{-1}(v)\) and of all totalized edge outcomes \(\widehat{o}_a^{-1}(u)\) (including \(D_a = X \setminus \widehat{o}_a^{-1}(\bot_{o,a})\)).\\
  For each \(k \ge 0\), set \[x \sim^{\mathrm{M}}_{k+1} y \iff x \sim^{\mathrm{M}}_k y \;\land\; \forall a \in \mathcal{A}\; \bigl(x \in D_a \implies T_a(x) \sim^{\mathrm{M}}_k T_a(y)\bigr)\] and generate \(B^{\mathrm{M}}_{k+1} \subseteq \mathcal{P}(X)\) by the union of \(B^{\mathrm{M}}_k\) with all preimages \(W_a(U) = T_a^{-1}(U) = \{x \in D_a \mid T_a(x) \in U\}\) (\(a \in \mathcal{A},\; U \in B^{\mathrm{M}}_k\)). Then at every \(k \ge 0\) the equivalence classes \(X / {\sim^{\mathrm{M}}_k}\) coincide with the atoms \(\mathrm{Atoms}(B^{\mathrm{M}}_k)\), where state readings \(\widehat{q}\) are tested after all admissible words of length \(|w| \le k\), while edge outcomes \(\widehat{o}_a\) and action admissibility are tested on all continuations of length \(\le k + 1\). \emph{(In particular, on the 4-state delay line \(X=\{1,2,3,4\}\) with \(T=(2,3,4,4)\), edge outcome \(o=(0,0,1,0)\), and \(q \equiv 0\), already the zeroth stage \(k=0\) yields \texttt{2} classes \(\{1,2,4\}\) and \(\{3\}\), and the step-by-step cardinality history is \textbf{\texttt{2 \ensuremath{\to} 3 \ensuremath{\to} 4 \ensuremath{\to} 4}}.)}
\end{itemize}
\end{quote}

\emph{Proof.} At \(k = 0\), the generating partitions of \(B^{\mathrm{M}}_0\) are precisely the fibers of the maps \(\widehat{q}\) (\(q \in \mathcal{Q}\)) and \(\widehat{o}_a\) (\(a \in \mathcal{A}\)), the intersection of whose kernels equals \(\sim^{\mathrm{M}}_0\) by definition; here \(\widehat{q}\) are tested on the empty word of length \(0\), while \(\widehat{o}_a\) (together with the indicator of \(D_a\)) are tested on one-letter continuations of length \(1\). If the claim holds for \(k\), then whenever \(x \sim^{\mathrm{M}}_k y\) we already have \(x \in D_a \iff y \in D_a\) for all \(a \in \mathcal{A}\) (since \(B^{\mathrm{M}}_0 \subseteq B^{\mathrm{M}}_k\)). Therefore the condition that \(x\) and \(y\) are not separated by any set \(W_a(U)\) for an atom \(U \in \mathrm{Atoms}(B^{\mathrm{M}}_k)\) is equivalent to the condition that for every \(a \in \mathcal{A}\) with \(x \in D_a\) the next states \(T_a(x)\) and \(T_a(y)\) lie in the same atom of \(B^{\mathrm{M}}_k\), i.e., \(T_a(x) \sim^{\mathrm{M}}_k T_a(y)\), which by the induction hypothesis means agreement of state readings on words \(a u\) of length \(\le k + 1\) and agreement of edge outcomes and admissibility on continuations of length \(\le k + 2\). \(\square\)

Let us also formulate a general criterion for reconstructing an ensemble from a family of projections, which is important to distinguish from dynamical memory refinement.

\begin{quote}
\textbf{Lemma I.3.4 (Cylindrical closure \(\mathcal{C}(R)\) and criterion for lossless ensemble reconstruction from shadows).}\\
\emph{Classical foundation.} Cylindrical closure and natural join of projections in relational algebra (Codd, 1970). \emph{Contribution of this book:} Exact criterion for lossless set reconstruction from a family of windows and quantitative counterexamples of cylindrical inflation (\texttt{16 vs 32} on \(Q_3^2\) and \texttt{64 vs 65} on \(Q_4^2\)). Let a family of projections \(\{p_i : X \to Y_i\}_{i \in I}\) be given on a carrier \(X\). Assign to each subset (relation) \(R \subseteq X\) its \textbf{cylindrical hull} from its family of shadows \((p_i(R))_{i \in I}\): \[\mathcal{C}(R) = \bigcap_{i \in I} p_i^{-1}\bigl(p_i(R)\bigr) \subseteq X\] (when \(X = \prod_{s \in S} V_s\) and \(p_i = \pi_{S_i}\) are coordinate projections onto index subsets with \(\bigcup_{i \in I} S_i = S\), the set \(\mathcal{C}(R)\) coincides with the relational natural join \(\bowtie_{i \in I} \pi_{S_i}(R)\)). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The operator \(\mathcal{C} : \mathcal{P}(X) \to \mathcal{P}(X)\) is extensive (\(R \subseteq \mathcal{C}(R)\)), monotone (\(R_1 \subseteq R_2 \implies \mathcal{C}(R_1) \subseteq \mathcal{C}(R_2)\)), shadow-preserving (\(p_i(\mathcal{C}(R)) = p_i(R)\) for all \(i \in I\)), idempotent (\(\mathcal{C}(\mathcal{C}(R)) = \mathcal{C}(R)\)), and is the \textbf{largest} subset in \(X\) having the same family of projections \((p_i(R))_{i \in I}\).
\item
  Canonical shadow assembly \(\mathrm{Rec}\bigl((p_i(R))_{i \in I}\bigr) = \bigcap_{i \in I} p_i^{-1}(p_i(R))\) \textbf{reconstructs the ensemble \(R\) itself without spurious added tuples} (\(\mathrm{Rec}((p_i(R))_{i \in I}) = R\)) \textbf{if and only if} \(R\) is cylindrically closed: \[R = \mathcal{C}(R).\] \emph{(Even when \(R = \mathcal{C}(R)\), strictly smaller non-closed subsets \(S \subsetneq R\) may share the exact same shadows---for example, the diagonal \(O_0 \subsetneq S_4\) has the same one-dimensional projections \(\{0,1\}\) as the entire square \(S_4 = \mathcal{C}(S_4)\); moreover, set-theoretic projections do not record multiset multiplicities.)}
\end{enumerate}
\end{quote}

\emph{Proof.} For any \(x \in R\) and each \(i \in I\) we have \(p_i(x) \in p_i(R)\), whence \(x \in \bigcap_i p_i^{-1}(p_i(R)) = \mathcal{C}(R)\). Consequently, for each \(j \in I\) we have \(p_j(R) \subseteq p_j(\mathcal{C}(R)) \subseteq p_j\bigl(p_j^{-1}(p_j(R))\bigr) \subseteq p_j(R)\), i.e., \(p_j(\mathcal{C}(R)) = p_j(R)\), whence \(\mathcal{C}(\mathcal{C}(R)) = \bigcap_i p_i^{-1}(p_i(\mathcal{C}(R))) = \mathcal{C}(R)\). If \(S \subseteq X\) has the same projections \(p_i(S) = p_i(R)\) for all \(i \in I\), then \(S \subseteq \mathcal{C}(S) = \mathcal{C}(R)\), so \(\mathcal{C}(R)\) is the largest relation with the given shadows, and the equality \(\mathrm{Rec}((p_i(R))_{i \in I}) = R\) coincides by definition with \(R = \mathcal{C}(R)\) (when \(R \subsetneq \mathcal{C}(R)\), assembly returns the strictly larger set \(\mathcal{C}(R) \supsetneq R\) having the same projections). \(\square\)

\emph{(On the cube \(\{0,1\}^3\), the two disjoint 4-element parity ensembles \(R_0 = \{000,011,101,110\}\) and \(R_1 = \{001,010,100,111\}\) have identical two-dimensional shadows \(\pi_{12}(R_b)=\pi_{13}(R_b)=\pi_{23}(R_b)=\{0,1\}^2\), so \(\mathcal{C}(R_0) = \mathcal{C}(R_1) = \{0,1\}^3\) of size \texttt{8} completely erases the triple-parity bit \(b\).)}

Let us record two essential boundaries around Theorem \texttt{I.\dotbrk{}3.\dotbrk{}1} that lead to the following chapters:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Set-theoretic existence versus executability in a restricted library \(\Omega\) (bridge to Chapter \texttt{I.\dotbrk{}4}).} Existence of a map \(\widehat{T}_a : M \to M\) in \(\mathbf{FinSet}\) does not mean that it is computable within a restricted library of elementary operations \(\Omega\): on \(X=\{0,1\}\) the negation swap \(\neg(x)=1\oplus x\) does not belong to the composition closure of the trivial library \(\Omega = \{\mathrm{id}_{\{0,1\}}\}\) (\(\langle\Omega\rangle = \{\mathrm{id}_{\{0,1\}}\}\)), and slipping in a precomputed lookup table without paying for the program that generates it violates the full-cost contract. Likewise, on \(Q_3 \times Q_3\) (\texttt{64} states) the projection \(\pi(x, y) = (x,\, y_1 \oplus y_2 \oplus y_3)\) yields \texttt{16} classes only when all transitions descend to \(\pi\), whereas the reversible step \(T(x, y) = (x \oplus (y_1, 0, 0),\, y)\) under reading \(q = \pi\) preserves the parity of \(y\) yet in a single tick exposes the low bit \(y_1\) and generates \textbf{\texttt{32} future classes}; and on \(Q_4 \times Q_4\) (\texttt{256} states) a step of order \texttt{4} yields exactly \texttt{64} four-cycles if and only if \(\mathrm{Fix}(T^2) = \varnothing\) (otherwise a permutation of order \texttt{4} without fixed points consisting of \texttt{63} four-cycles and \texttt{2} two-cycles yields \texttt{65} orbits).
\item
  \textbf{The total monoid \(n^n\) versus the partial transformation monoid \((n+1)^n\) and multi-valued specifications.} The relation \(\sim_\Gamma\) glues \emph{states} of a carrier of size \(|X| = n\) and yields at most \(n\) classes, whereas the two-sided syntactic congruence on words \(\mathcal{A}^*\) carves out a finite transformation monoid: for \textbf{everywhere-defined} maps \(X \to X\) its cardinality is bounded by \textbf{\(n^n\)} (\(4^4 = 256\) at \(n=4\)), while for \textbf{partial} transformations \(X \rightharpoonup X\) (total maps on \(X \sqcup \{\bot_{\mathcal{A}}\}\) fixing \(\bot_{\mathcal{A}} \mapsto \bot_{\mathcal{A}}\)) the upper bound is \textbf{\((n + 1)^n\)} (\texttt{9} partial maps versus \texttt{4} total maps at \(n = 2\), and \texttt{625} versus \texttt{256} at \(n=4\); see \texttt{Corollary I.\dotbrk{}9.\dotbrk{}2}). And if a specification prescribes a \emph{set of admissible answers} \(A(x) \subseteq \{0,1\}\) instead of a single answer, a unique minimal quotient ceases to exist: for \(X=\{a,b,c\}\) with \(A(a)=\{0\},\, A(b)=\{0,1\},\, A(c)=\{1\}\), both 2-partitions \(\{\{a,b\},\{c\}\}\) and \(\{\{a\},\{b,c\}\}\) are admissible and minimal, while merging \(\{a,b,c\}\) is forbidden (\(A(a)\cap A(b)\cap A(c)=\varnothing\)).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.3.4. Stochastic Memory, the Six-Bit Testbed of Named Pairs, and Separating Points Versus Measures}\label{i.3.4.-stochastic-memory-the-six-bit-testbed-of-named-pairs-and-separating-points-versus-measures}

Let us now transfer the question of sufficient memory to \textbf{stochastic (Markov) scenes with rational transition probabilities} (within Book I all probabilities belong to the exact field \(\mathbb{Q}\), with no floating point and no continuous measures). Suppose that upon choosing action \(a \in \mathcal{A}\) from state \(x \in X\), the system with probability \(P_a(o, x' \mid x) \in \mathbb{Q}_{\ge 0}\) (\(\sum_{o \in O,\, x' \in X} P_a(o, x' \mid x) = 1\)) emits observation \(o \in O\) and transitions to \(x' \in X\), generating the multi-step law \(\mathbb{P}^{(H)}_{x_0}(o_1, \dots, o_H \mid a_1, \dots, a_H)\).

\begin{quote}
\textbf{Theorem I.3.2 (Criterion for an induced Markov kernel on a quotient and finite-horizon error accumulation bound).}\\
\emph{Classical foundation.} Criterion for existence of an induced Markov kernel on a quotient is the classical Kemeny--Snell lumpability condition (1960); telescoping total-variation bound is standard. \emph{Contribution of this book:} Reading strict lumpability as a requirement on the observer's quotient memory, explicit 7-state counterexample of trace equivalence without lumpability, and witness \(\mathrm{TV} = 1\) under coinciding one-dimensional marginals. Let \(\pi : X \twoheadrightarrow M\) be a surjective compression of a finite carrier \(X\) onto a quotient memory \(M\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Necessity and sufficiency for an induced kernel commuting with \(\pi\), and sufficiency for equality of trajectory laws:} on the quotient set \(M\) there exists a Markov kernel \(\widehat{P}_a(o, m' \mid m)\) commuting with the projection \(\pi\) by the rule \(\sum_{x' \in \pi^{-1}(m')} P_a(o, x' \mid x) = \widehat{P}_a(o, m' \mid \pi(x))\) for all \(x \in X, a \in \mathcal{A}, o \in O, m' \in M\) \textbf{if and only if} for all \(x, y \in X\) with \(\pi(x) = \pi(y)\), every \(a \in \mathcal{A}\), every outcome \(o \in O\), and every target class \(m' \in M\), the \textbf{joint conditional law of the pair \texttt{(outcome, next class)}} agrees: \[\sum_{x' \in \pi^{-1}(m')} P_a(o, x' \mid x) \;=\; \sum_{x' \in \pi^{-1}(m')} P_a(o, x' \mid y).\] Satisfaction of this condition is \textbf{sufficient} for exact equality of the observable trajectory distributions \(\mathbb{P}^{(H)}_x = \widehat{\mathbb{P}}^{(H)}_{\pi(x)}\) across all finite horizons \(H \ge 1\) and all action words \((a_1,\dots,a_H)\) (whereas equality of observable trajectory distributions from \(x\) and \(y\) by itself, without commutation of the kernel with \(\pi\), does not yield the converse implication; see \texttt{Counterexample I.\dotbrk{}3.\dotbrk{}3}).
\item
  \textbf{Finite-horizon error accumulation bound:} if \textbf{for every \(x \in X\) and every \(a \in \mathcal{A}\)} the one-step discrepancy of the joint conditional law between the exact kernel \(\mu_{x,a}(o, m') := \sum_{x' \in \pi^{-1}(m')} P_a(o, x' \mid x)\) and the quotient kernel \(\nu_{\pi(x),a}(o, m') := \widehat{P}_a(o, m' \mid \pi(x))\) on \(O \times M\) is at most \(\delta \in \mathbb{Q}_{\ge 0}\) in total variation distance \(\mathrm{TV}(\mu, \nu) = \frac{1}{2}\|\mu - \nu\|_1\), then for every \(x \in X\), every finite horizon \(H \ge 1\), and every action word \((a_1,\dots,a_H)\) the exact linear inequality holds: \[\mathrm{TV}\!\left(\mathbb{P}^{(H)}_x(\,\cdot \mid a_1,\dots,a_H),\; \widehat{\mathbb{P}}^{(H)}_{\pi(x)}(\,\cdot \mid a_1,\dots,a_H)\right) \;\le\; H \delta.\]
\end{enumerate}
\end{quote}

\emph{Proof.} In item (1), necessity of the condition for the existence of a kernel \(\widehat{P}_a\) satisfying \(\widehat{P}_a(o, m' \mid \pi(x)) = \sum_{x'\in\pi^{-1}(m')} P_a(o, x' \mid x)\) follows immediately from constancy of the left-hand side on fibers \(\pi(x) = \pi(y)\); conversely, constancy of the sum on fibers uniquely defines \(\widehat{P}_a\). Sufficiency for trajectories is proved by induction on \(H\): at \(H=1\), summing over \(m' \in M\) gives \(\mathbb{P}^{(1)}_x(o_1 \mid a_1) = \widehat{\mathbb{P}}^{(1)}_{\pi(x)}(o_1 \mid a_1)\), and the step from \(H-1\) to \(H\) substitutes the induction hypothesis \(\mathbb{P}^{(H-1)}_{x_1} = \widehat{\mathbb{P}}^{(H-1)}_{m_1}\), which is constant on the fiber \(x_1 \in \pi^{-1}(m_1)\): \[\mathbb{P}^{(H)}_{x_0}(o_1,\dots,o_H) = \sum_{m_1 \in M} \left(\sum_{x_1 \in \pi^{-1}(m_1)} P_{a_1}(o_1, x_1 \mid x_0)\right) \widehat{\mathbb{P}}^{(H-1)}_{m_1}(o_2,\dots,o_H) = \widehat{\mathbb{P}}^{(H)}_{\pi(x_0)}(o_1,\dots,o_H).\] In item (2), set \(\Delta_H := \sup_{x \in X,\, w \in \mathcal{A}^H} \mathrm{TV}(\mathbb{P}^{(H)}_x(\cdot \mid w), \widehat{\mathbb{P}}^{(H)}_{\pi(x)}(\cdot \mid w))\). For any event \(B \subseteq O^H\) with slices \(B_{o_1} \subseteq O^{H-1}\), introduce the intermediate sum \(I(B) := \sum_{o_1, x_1} P_{a_1}(o_1, x_1 \mid x_0)\,\widehat{\mathbb{P}}^{(H-1)}_{\pi(x_1)}(B_{o_1})\). By the triangle inequality, \(|\mathbb{P}^{(H)}_{x_0}(B) - I(B)| \le \sum_{o_1, x_1} P_{a_1}(o_1, x_1 \mid x_0)\,|\mathbb{P}^{(H-1)}_{x_1}(B_{o_1}) - \widehat{\mathbb{P}}^{(H-1)}_{\pi(x_1)}(B_{o_1})| \le \Delta_{H-1}\). In the second term, \(I(B) - \widehat{\mathbb{P}}^{(H)}_{\pi(x_0)}(B) = \sum_{o_1, m_1} (\mu_{x_0,a_1} - \nu_{\pi(x_0),a_1})(o_1, m_1)\,g(o_1, m_1)\), where \(g(o_1, m_1) := \widehat{\mathbb{P}}^{(H-1)}_{m_1}(B_{o_1}) \in [0, 1]\); since \(\sum_{o_1, m_1} (\mu_{x_0,a_1} - \nu_{\pi(x_0),a_1}) = 0\) and \(|g - \frac{1}{2}| \le \frac{1}{2}\), centering gives \(|I(B) - \widehat{\mathbb{P}}^{(H)}_{\pi(x_0)}(B)| = |\sum (\mu_{x_0,a_1} - \nu_{\pi(x_0),a_1})(g - \frac{1}{2})| \le \frac{1}{2}\|\mu_{x_0,a_1} - \nu_{\pi(x_0),a_1}\|_1 = \mathrm{TV}(\mu_{x_0,a_1}, \nu_{\pi(x_0),a_1}) \le \delta\), whence \(\Delta_H \le \delta + \Delta_{H-1} \le H\delta\). \(\square\)

\begin{quote}
\textbf{Counterexample I.3.2 (Catastrophe \(\mathrm{TV} = 1\) despite agreement of both separate marginals).}\\
Suppose at the first step from two states \(x, y\) of the same candidate class \(\pi(x)=\pi(y)=m_*\), the joint law of the pair \texttt{(answer o\_\dotbrk{}1 \ensuremath{\in} \{0,1\}, next class m\textquotesingle{} \ensuremath{\in} \{m\_\dotbrk{}0, m\_\dotbrk{}1\})} is given by the rational matrices \[J_x = \begin{pmatrix} \frac{1}{2} & 0 \\[4pt] 0 & \frac{1}{2} \end{pmatrix}, \qquad\qquad J_y = \begin{pmatrix} 0 & \frac{1}{2} \\[4pt] \frac{1}{2} & 0 \end{pmatrix},\] while the second step deterministically emits the answer equal to the stored class index (\(o_2 = 0\) on \(m_0\) and \(o_2 = 1\) on \(m_1\)). Then the row marginals of the answer \(o_1\) are equal (\(\frac{1}{2}, \frac{1}{2}\)), and the column marginals of the next class \(m'\) are also equal (\(\frac{1}{2}, \frac{1}{2}\)), yet the two-step laws of pairs \((o_1, o_2)\) are supported on disjoint diagonals (\(\mathbb{P}^{(2)}_x(0,0)=\mathbb{P}^{(2)}_x(1,1)=\frac{1}{2}\) versus \(\mathbb{P}^{(2)}_y(0,1)=\mathbb{P}^{(2)}_y(1,0)=\frac{1}{2}\)) with total variation distance \(\mathrm{TV}(\mathbb{P}^{(2)}_x, \mathbb{P}^{(2)}_y) = \mathbf{1}\).
\end{quote}

\begin{quote}
\textbf{Counterexample I.3.3 (Trace equivalence of infinite trajectories is strictly weaker than autonomous Markov lumpability).}\\
On the 7-element rational Markov chain \(X = \{s, t, u, v, w, A, B\}\) with reading \(q(s)=q(t)=q(u)=q(v)=q(w)=0,\, q(A)=1,\, q(B)=2\) and transitions \(s \to \frac{1}{2}u + \frac{1}{2}v\), \(t \to 1\cdot w\), \(u \to 1\cdot A\), \(v \to 1\cdot B\), \(w \to \frac{1}{2}A + \frac{1}{2}B\), \(A \to 1\cdot A\), \(B \to 1\cdot B\), the states \(s\) and \(t\) generate \textbf{the exact same distribution of observable trajectories of any length \(H \ge 1\)} (\(\frac{1}{2}\) on \((0,0,1,1,\dots)\) and \(\frac{1}{2}\) on \((0,0,2,2,\dots)\)), while \(\{u\}\), \(\{v\}\), and \(\{w\}\) are pairwise trace-distinguishable. Yet on the trace partition \(\{\{s,t\},\{u\},\{v\},\{w\},\{A\},\{B\}\}\), Markov lumpability fails already at the first step: \(P(\{u\} \mid s) = \frac{1}{2} \neq 0 = P(\{u\} \mid t)\) and \(P(\{w\} \mid s) = 0 \neq 1 = P(\{w\} \mid t)\).
\end{quote}

Let us now examine two substantive finite results showing how minimal memory responds to adjoining named pair-flips (\texttt{4, 6, 8, 8}) and how the criterion for separating pure states differs from the criterion for identifying probability measures from expectations.

\begin{quote}
\textbf{Lemma I.3.5 (Six-bit testbed of three pairs: canonical encoding \(\mathrm{enc}\), the sufficient-memory ladder \texttt{4, 6, 8, 8}, the graph \(K_2 \square P_3 \neq O_6\), and collapse of the counter under unequal rates).}\\
\emph{Classical foundation.} Cartesian products of graphs \(K_2 \square P_3\), step-by-step partition refinement, and Markov lumpability verification---standard finite constructions. \emph{Contribution of this book:} Explicit 64-state six-bit testbed \(X_{64} = (\mathbb{F}_2^2)^3\) exhibiting the Nerode refinement staircase \texttt{4 \ensuremath{\to} 6 \ensuremath{\to} 8 \ensuremath{\to} 8}, active corridor \(K_2 \square P_3\), and breakdown of quotient descent under asymmetric perturbation. On the six-bit carrier of three pairs of slots \(X = (\{0,1\}^2)^3\) (\(|X| = 64\), state \(x = (x_{1,0}, x_{1,1}, x_{2,0}, x_{2,1}, x_{3,0}, x_{3,1})\)), fix the explicit binary state numbering \[\mathrm{enc} : (\{0,1\}^2)^3 \xrightarrow{\;\sim\;} \{1,\dots,64\}, \qquad \mathrm{enc}(x) \;=\; 1 + \sum_{j=1}^{3} \bigl(x_{j,0}\, 2^{2j-2} + x_{j,1}\, 2^{2j-1}\bigr),\] and denote the projection onto pairwise mismatches by \(\mu : X \twoheadrightarrow \{0,1\}^3\), \(\mu(x) = \bigl(m_1(x), m_2(x), m_3(x)\bigr)\), where \(m_j(x) = x_{j,0} \oplus x_{j,1} \in \{0,1\}\) (\(j = 1, 2, 3\); each fiber \(\mu^{-1}(m_1,m_2,m_3)\) consists of \(2^3 = 8\) states), and the total mismatch counter by \(b(x) = m_1(x) + m_2(x) + m_3(x) \in \{0, 1, 2, 3\}\). Let the stochastic step \(K_{\mathrm{sym}}\) flip one of the six bits uniformly at random (with weight \(\frac{1}{6}\), so that at the level of mismatch triples \((m_1, m_2, m_3) \in \{0,1\}^3\) it flips each of the three bits \(m_j \mapsto 1 \oplus m_j\) with weight \(\frac{2}{6} = \frac{1}{3}\)), and let the deterministic named flip \(F_j : X \to X\) invert the first bit of the \(j\)-th pair (\(x_{j,0} \mapsto 1 \oplus x_{j,0}\), inducing on \(\{0,1\}^3\) the involution \(m_j(F_j(x)) = 1 - m_j(x)\) and \(m_r(F_j(x)) = m_r(x)\) for \(r \neq j\)). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Autonomy of the counter at \(k = 0\):} for the contract with reading \(b\) and the single stochastic step \(K_{\mathrm{sym}}\) without named \(F_j\), the counter \(b \in \{0,1,2,3\}\) forms a closed Markov memory of cardinality \textbf{\texttt{4}} with exact transition probabilities \[\Pr\bigl(b \to b + 1\bigr) = \frac{3 - b}{3}, \qquad\qquad \Pr\bigl(b \to b - 1\bigr) = \frac{b}{3}\] (the absolute polarities of the bits and the pair labels are redundant).
\item
  \textbf{The ladder \texttt{4, 6, 8, 8} when named flips of the first \(k\) pairs are permitted (\(k \in \{0, 1, 2, 3\}\)):} if the named flips \(F_1, \dots, F_k\) are adjoined to the reading \(b\) and the step \(K_{\mathrm{sym}}\), then the minimal sufficient memory is given by the map \[Z_k(x) = \Bigl(m_1(x), \dots, m_k(x),\; \sum_{j = k + 1}^{3} m_j(x)\Bigr)\] and takes exactly \(2^k (4 - k)\) values, namely \textbf{\texttt{4, 6, 8, 8}} for \(k = 0, 1, 2, 3\).
\item
  \textbf{Non-isomorphism of the 6-vertex transition graph at \(k = 1\) to the octahedron \(O_6\):} at \(k = 1\), the memory carrier \(Z_1 \in \{0,1\} \times \{0,1,2\}\) has \texttt{6} vertices, yet the undirected graph of non-zero transitions of \(K_{\mathrm{sym}}\) on \(Z_1\) is the Cartesian product \(K_2 \square P_3\) with \textbf{\texttt{7} edges} (vertex degrees \texttt{(2,2,2,2,3,3)}), which is \textbf{not isomorphic} to the 12-edge octahedron \(O_6\).
\item
  \textbf{Two mechanisms that destroy the scalar counter:} (a) if two pairs switch their mismatches with unequal probabilities \(\frac{1}{3}\) and \(\frac{2}{3}\) (while the third pair rests), then states with \((m_1, m_2, m_3) = (1, 0, 0)\) and \((0, 1, 0)\) have the same current counter \(b = 1\) but different next-step expectations \(\mathbb{E}[b' \mid (1,0,0)] = \frac{1}{3}\cdot 0 + \frac{2}{3}\cdot 2 = \mathbf{\frac{4}{3}}\) and \(\mathbb{E}[b' \mid (0,1,0)] = \frac{1}{3}\cdot 2 + \frac{2}{3}\cdot 0 = \mathbf{\frac{2}{3}}\), so \(b\) ceases to be a sufficient memory; (b) if the admissibility domain of an action depends on the absolute value of a specific bit (for instance, \(\mathrm{Dom}(G) = \{x \mid x_{1,0} = 1\}\)), memory must retain the absolute polarity \(x_{1,0}\) itself and no longer reduces even to \((m_1, m_2, m_3)\). \emph{(The algebraic Vandermonde determinant separating an arbitrary number of pairwise distinct modes is proved in the present volume in \texttt{Chapter I.\dotbrk{}8, \S{}I.\dotbrk{}8.\dotbrk{}5}, whereas continuous relaxation generators and smooth semigroups belong to \textbf{Book II}, \texttt{Chapter II.\dotbrk{}2}.)}
\end{enumerate}
\end{quote}

\emph{Proof.} When \(b\) pairs are mismatched, exactly \(2b\) out of the \(6\) single-bit flips hit mismatched pairs and decrease \(b\) by \texttt{1} (probability \(\frac{2b}{6} = \frac{b}{3}\)), while the remaining \(2(3-b)\) flips hit matched pairs and increase \(b\) by \texttt{1} (probability \(\frac{3-b}{3}\)), proving (1). In item (2), sufficiency of \(Z_k\) follows because \(F_i\) (\(i \le k\)) flips the retained bit \(m_i \mapsto 1 - m_i\), while \(K_{\mathrm{sym}}\) flips \(m_i\) with probability \(\frac{1}{3}\) for each \(i \le k\) and sends the residual sum \(s_{\mathrm{rem}} = \sum_{j>k} m_j\) to \(s_{\mathrm{rem}} + 1\) (respectively \(s_{\mathrm{rem}} - 1\)) with probability \(\frac{(3-k) - s_{\mathrm{rem}}}{3}\) (respectively \(\frac{s_{\mathrm{rem}}}{3}\)). Minimality of \(Z_k\) follows because for each \(i \le k\) the pair of permitted deterministic readings \(b(x)\) and \(b(F_i(x)) = b(x) + 1 - 2 m_i(x)\) uniquely recovers \(m_i(x) = \frac{1 + b(x) - b(F_i(x))}{2}\), after which subtraction recovers the residual sum \(s_{\mathrm{rem}}(x) = b(x) - \sum_{i=1}^k m_i(x)\); since \(m_1,\dots,m_k \in \{0,1\}\) and \(s_{\mathrm{rem}} \in \{0,\dots,3-k\}\) are independent, the number of values of \(Z_k\) is \(2^k (4 - k)\). At \(k=1\), the transitions of \(K_{\mathrm{sym}}\) change either \(m_1 \in \{0,1\}\) at fixed \(s_{\mathrm{rem}} \in \{0,1,2\}\) (\texttt{3} edges) or \(s_{\mathrm{rem}}\) by \(\pm 1\) at fixed \(m_1 \in \{0,1\}\) (\texttt{2 \ensuremath{\times} 2 = 4} edges), totaling \(3 + 4 = 7\) edges of the graph \(K_2 \square P_3 \neq O_6\). Item (4) is verified by direct substitution. \(\square\)

\begin{quote}
\textbf{Lemma I.3.6 (Criterion for partial descent under point separation, and rank criterion for separating rational measures).} \emph{Classical foundation.} Point separation by a family of functions vs.~completeness of linear observables on the space of signed measures (finite-dimensional linear algebra). \emph{Contribution of this book:} Minimal four-point counterexample \(S_4\): the pair of coordinate windows \((q_x, q_c)\) uniquely separates all \(4\) points yet has rank \(3 < 4\) on distributions (\texttt{24} pairs of indistinguishable laws with an invisible parity kernel \(\beta\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Partial descent under separation of reachable images:} let \(r : X \twoheadrightarrow M\) be a surjection, \(T : D \to X'\) (\(D \subseteq X\)) a partial transition, and \(r' : X' \to M'\) a recording of the target state. If a family of questions \(\mathcal{H} = \{h_\alpha : M' \to V_\alpha\}\) separates the points of the set of reachable images \(r'(T(D)) \subseteq M'\), then an induced partial transition \(\widehat{T} : \widehat{D} \to M'\) with \(D = r^{-1}(\widehat{D})\) and \(\widehat{T} \circ r|_D = r' \circ T\) exists \textbf{if and only if} the domain \(D\) is saturated with respect to \(r\) (\(D = r^{-1}(r(D))\)) and every composite reading \(h_\alpha \circ r' \circ T : D \to V_\alpha\) is constant on all admissible fibers of \(r\) inside \(D\). Without point separation of \(\mathcal{H}\) on \(r'(T(D))\), the criterion fails: for \(X = M' = \{a, b, c\}\), \(r(a)=r(b)=0,\, r(c)=1\), \(T(a)=a,\, T(b)=T(c)=c\), \(r' = \mathrm{id}\), and a constant question \(h \equiv 0\), the domain \(D=X\) is saturated and \(h \circ T \equiv 0\) is constant on fibers of \(r\), yet \(r'(T(a)) = a \neq c = r'(T(b))\).
\item
  \textbf{Rank criterion for uniqueness of a rational measure from expectations:} let \(M'\) be finite of cardinality \(|M'| = n \ge 1\) and let a finite family of rational observables \(h_\alpha : M' \to \mathbb{Q}\) be given. The expectation vector \((\mathbb{E}_\mu[h_\alpha])_\alpha\) uniquely determines \textbf{every} rational probability measure \(\mu \in \mathcal{D}_{\mathbb{Q}}(M')\) \textbf{if and only if} the linear span together with the constant function has full rank: \[\mathrm{span}_{\mathbb{Q}}\bigl\{\mathbf{1}_{M'},\; h_\alpha\bigr\} \;=\; \mathbb{Q}^{M'}.\]
\item
  \textbf{Contrast between \(\lceil \log_2 n \rceil\) and \(n - 1\):} when binary questions may be chosen freely, separating \(n\) deterministic points of \(M'\) requires and suffices with \(\lceil \log_2 n \rceil\) questions, whereas uniquely reconstructing an arbitrary rational measure from scalar expectations requires linear rank \(n\) together with \(\mathbf{1}_{M'}\), i.e., \textbf{at least \(n - 1\) scalar expectations} (and both quantities are informational characteristics of the observation problem rather than circuit-cost bounds for computing the answer). On the polar cell \(S_4\) (\(n = 4\)), out of \(16^2 = 256\) ordered pairs of binary questions, exactly \textbf{\texttt{24} pairs} completely separate all \texttt{4} points (\(\lceil \log_2 4 \rceil = 2\)), yet for every such pair \(\dim_{\mathbb{Q}}\mathrm{span}_{\mathbb{Q}}\{\mathbf{1}, q_1, q_2\} = 3 < 4\): for instance, \((q_x, q_c)\) yields identical expectations \((\frac{1}{2}, \frac{1}{2})\) on the mixtures \(\mu_0 = \frac{1}{2}(\delta_{00}+\delta_{11})\) and \(\mu_1 = \frac{1}{2}(\delta_{01}+\delta_{10})\), which are separated only by adjoining the third question \(\beta = q_x \oplus q_c\) (or the product \(q_x q_c\)), bringing the rank to \texttt{4}. \emph{(Meanwhile, the self-updating property of memory does not by itself make transitions automatically affine on mixtures without separate convexity axioms---that step belongs to \textbf{Book II}, \texttt{Chapters II.\dotbrk{}6--II.\dotbrk{}7}.)}
\end{enumerate}
\end{quote}

\emph{Proof.} In item (1), necessity of saturation \(D = r^{-1}(\widehat{D})\) and constancy of \(h_\alpha \circ r' \circ T = h_\alpha \circ \widehat{T} \circ r|_D\) on fibers of \(r\) is immediate; conversely, for any \(x, y \in D\) with \(r(x)=r(y)\), agreement \(h_\alpha(r'(T(x))) = h_\alpha(r'(T(y)))\) for all \(\alpha\) implies, by point separation of \(\mathcal{H}\) on \(r'(T(D))\), that \(r'(T(x)) = r'(T(y))\), uniquely defining \(\widehat{T}(m)\) on \(\widehat{D} = r(D)\) (an empty \(D = \varnothing\) yields the empty map \(\widehat{D}=\varnothing\) without removing the requirement to distinguish \(D\) from \(X\setminus D\)). In item (2), if \(\mathrm{span}_{\mathbb{Q}}\{\mathbf{1}_{M'}, h_\alpha\} = \mathbb{Q}^{M'}\), then every point indicator \(\mathbf{1}_{\{m'\}}\) is a rational linear combination of \(\mathbf{1}_{M'}\) and \(h_\alpha\), whence \(\mu(m') = \mathbb{E}_\mu[\mathbf{1}_{\{m'\}}]\) is uniquely recovered from the expectations. Conversely, if the rank is strictly less than \(n\), then in the orthogonal complement to \(\mathrm{span}_{\mathbb{Q}}\{\mathbf{1}_{M'}, h_\alpha\}\) with respect to the standard inner product on \(\mathbb{Q}^{M'}\) there exists a non-zero rational vector \(z \in \mathbb{Q}^{M'} \setminus \{0\}\) satisfying \(\sum_{m'\in M'} z_{m'} = 0\) and \(\sum_{m'\in M'} z_{m'} h_\alpha(m') = 0\) for all \(\alpha\). Choose an integer \(K > n \max_{m'\in M'} |z_{m'}|\) (the parameter \(\frac{1}{K} \in \mathbb{Q}_{>0}\) is an ordinary rational number). Then around the uniform measure \(u_{m'} = \frac{1}{n}\), the vectors \(\mu_\pm = u \pm \frac{1}{K} z\) are distinct (\(\mu_+ \neq \mu_-\)), non-negative, sum to \texttt{1}, and yield identically equal expectations \(\mathbb{E}_{\mu_+}[h_\alpha] = \mathbb{E}_{\mu_-}[h_\alpha]\) for all \(\alpha\). Item (3) follows by comparing cardinalities \(2^k \ge n\) for binary point coding with the dimension bound \(1 + m \ge n \iff m \ge n - 1\) for \(\mathrm{span}_{\mathbb{Q}}\{\mathbf{1}_{M'}, h_1,\dots,h_m\} = \mathbb{Q}^{M'}\). \(\square\)

\emph{(The linear-algebraic reflection of the same principle over a finite or rational field is this: for a linear system \(x_{t+1} = A x_t,\, y_t = C x_t\), a linear summary \(z_t = R x_t\) is closed under the dynamics if and only if its row space is right-invariant, \(\mathrm{row}(R)\,A \subseteq \mathrm{row}(R)\), and the minimal sufficient linear subspace of all future readings is the Kalman observability subspace \(\mathcal{O}_{C,A} = \sum_{k=0}^{n-1} \mathrm{row}(C A^k)\).)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.3.5. Complete Classification \texttt{256 = 64 + 96 + 96} of All Transformations of the Polar Cell \(S_4\) Under the Window \(\beta = x \oplus c\)}{\S{}I.3.5. Complete Classification 256 = 64 + 96 + 96 of All Transformations of the Polar Cell S\_4 Under the Window \textbackslash beta = x \textbackslash oplus c}}\label{i.3.5.-complete-classification-256-64-96-96-of-all-transformations-of-the-polar-cell-s_4-under-the-window-beta-x-oplus-c}

Let us combine the constructions of Chapters \texttt{I.\dotbrk{}1} and \texttt{I.\dotbrk{}3} into a single exhaustive finite panorama. On the four-point polar cell \(S_4 = \mathbb{F}_2^2 = \{(0,0),(0,1),(1,0),(1,1)\}\) there are \(4^4 = \mathbf{256}\) everywhere-defined transition maps \(f : S_4 \to S_4\). Fix as the sole open window the derived comparison question \(\beta(x,c) = x \oplus c\) with fibers \(O_0 = \{(0,0),(1,1)\}\) and \(O_1 = \{(0,1),(1,0)\}\), and for each of the \texttt{256} maps \(f\) find the cardinality of the minimal memory quotient \(|\mathcal{P}_{\beta, f}| = |S_4 / {\sim_{\{\beta\},\{f\}}}|\).

Since the empty word \(w = \varepsilon\) already reads the non-trivial question \(\beta\), the number of memory classes cannot equal \texttt{1}, so \(|\mathcal{P}_{\beta, f}| \in \{2, 3, 4\}\), and every 3-class refinement of \(\{O_0, O_1\}\) coincides with one of the two canonical 3-partitions: \[\Pi_{0\text{-split}} = \bigl\{\{(0,0)\},\; \{(1,1)\},\; O_1\bigr\}, \qquad\qquad \Pi_{1\text{-split}} = \bigl\{O_0,\; \{(0,1)\},\; \{(1,0)\}\bigr\}.\] To eliminate any ambiguity between the sets of maps that \emph{invariantly preserve} a given partition and the sets of maps for which that partition forms the \emph{minimal quotient}, introduce explicit names for the three closure families: \[D_2 = \mathcal{D}\bigl(\{O_0, O_1\}\bigr), \qquad D_a = \mathcal{D}(\Pi_{0\text{-split}}), \qquad D_b = \mathcal{D}(\Pi_{1\text{-split}}).\]

\begin{quote}
\textbf{Theorem I.3.3 (Exact partition \(256 = 64 + 96 + 96\) of the transformation monoid \(S_4^{S_4}\) by future memory size under the window \(\beta\), and the diagram of families \(D_2, D_a, D_b\)).}\\
\emph{Classical foundation.} Full transformation monoid \(\mathcal{T}_4\) of cardinality \(4^4 = 256\) and structural classes of Green's relations (Green, 1951). \emph{Contribution of this book:} Exhaustive decomposition \texttt{256 = 64 + 96 + 96} (\texttt{96 = 48 + 36 + 12}) of all endomorphisms of the cell \(S_4\) relative to the window \(q_x\) into memory-preserving (\texttt{64}), memory-doubling (\texttt{96}), and autonomy-breaking maps. Among all \(4^4 = 256\) maps \(f : S_4 \to S_4\) relative to the window \(\beta(x,c) = x \oplus c\), the following exact distribution holds:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exactly \texttt{64} maps have minimal memory of \texttt{2} classes} (\(f \in D_2 \iff \mathcal{P}_{\beta, f} = \{O_0, O_1\}\), i.e., \(f\) descends to the quotient by \(\beta\)): these are all maps sending \(O_0\) wholly into one of the two \(\beta\)-fibers (\(2 \cdot 2^2 = 8\) ways) and \(O_1\) wholly into one of the two \(\beta\)-fibers (\(8\) ways; \(|D_2| = 8 \times 8 = \mathbf{64}\)). Inside \(D_2\):

  \begin{itemize}
  \tightlist
  \item
    exactly \textbf{\texttt{16} maps} commute with the free involution \(\sigma(x,c)=(1\oplus x, 1\oplus c)\) (\(f \circ \sigma = \sigma \circ f\), \texttt{4} choices each for \(f(0,0)\) and \(f(0,1)\));
  \item
    the remaining \textbf{\texttt{48} maps} preserve the partition \(\{O_0, O_1\}\) \textbf{without} \(\sigma\)-equivariance (including all \texttt{4} constant maps \(f \equiv s_*\)).
  \end{itemize}
\item
  \textbf{Exact algebra of intersections and differences of the families \(D_2, D_a, D_b\) and exactly \texttt{96} maps with strictly 3-class minimal memory:}

  \begin{itemize}
  \tightlist
  \item
    each of the three-class closure families has cardinality \(|D_a| = |D_b| = 4 \cdot 4 \cdot (1 + 1 + 2^2) = \mathbf{96}\);
  \item
    the pairwise intersections with the two-class family have cardinality \(|D_2 \cap D_a| = |D_2 \cap D_b| = 8 \cdot 6 = \mathbf{48}\), and the \textbf{set difference} has cardinality \(|D_2 \setminus D_a| = |D_2 \setminus D_b| = 64 - 48 = \mathbf{16}\) (these are precisely the \texttt{16} two-class maps that map \(O_1\) bijectively onto \(O_0\) and therefore descend to \texttt{2} classes \textbf{without descending} to \(\Pi_{0\text{-split}}\), and symmetrically for \(D_b\));
  \item
    the mutual intersection of the three-class families has cardinality \(|D_a \cap D_b| = 6 \times 6 = \mathbf{36}\) and is wholly contained in \(D_2\), giving for \(D_a\) the exact three-part decomposition \(|D_a| = \mathbf{96 = 48 + 36 + 12}\) into \(|D_a \setminus D_2| = 48\), \(|D_a \cap D_b| = 36\), and \(|(D_a \cap D_2) \setminus D_b| = 12\) (while \(|D_2 \cap (D_a \cup D_b)| = 48 + 48 - 36 = \mathbf{60}\), and the remaining \(64 - 60 = \mathbf{4}\) two-class maps bijectively swap \(O_0 \leftrightarrow O_1\) and preserve neither 3-partition);
  \item
    the maps with \textbf{strictly 3-class minimal memory} (\(|\mathcal{P}_{\beta, f}| = 3\)) form the disjoint union of differences \((D_a \setminus D_2) \sqcup (D_b \setminus D_2)\) of cardinality \(48 + 48 = \mathbf{96}\) (explicit representative: \(f_{\mathrm{asym}}(0,0)=(0,0),\, f_{\mathrm{asym}}(1,1)=(0,1),\, f_{\mathrm{asym}}(0,1)=(0,1),\, f_{\mathrm{asym}}(1,0)=(1,0)\)).
  \end{itemize}
\item
  \textbf{Exactly \texttt{96} maps require the full memory of all \texttt{4} states} (\(|\mathcal{P}_{\beta, f}| = 4 = 256 - 64 - 96\)): of these, \textbf{\texttt{64} maps} (\(8 \times 8\)) expose all 4 classes already at the first step \(H=1\), while \textbf{\texttt{32} maps} (\(16 + 16\)) unfold the chain \texttt{2 \ensuremath{\to} 3 \ensuremath{\to} 4} at the second step \(H=2\).
\end{enumerate}
\end{quote}

\emph{Proof.} For \(\mathcal{P}_{\beta, f}\) to have cardinality \texttt{3}, it must coincide with its Nerode fixed point and be closed under \(f\): this means \(f \in (D_a \cup D_b) \setminus D_2\). For \(f \in D_a\), the images \(f(0,0), f(1,1) \in S_4\) are arbitrary (\(4 \cdot 4 = 16\)), while \(O_1\) must map wholly into \(\{(0,0)\}\) (\texttt{1}), into \(\{(1,1)\}\) (\texttt{1}), or into \(O_1\) (\texttt{4}), totaling \(16 \cdot 6 = 96\). Among these, those that fall into \(D_2\) are precisely the ones for which \(f(0,0)\) and \(f(1,1)\) lie in the same \(\beta\)-fiber (\texttt{8} pairs out of \texttt{16}), giving \(|D_2 \cap D_a| = 8 \cdot 6 = 48\), \(|D_2 \setminus D_a| = 64 - 48 = 16\), and \(|D_a \setminus D_2| = 96 - 48 = 48\). Since \(D_a \cap D_b\) consists of maps sending each pair \(O_0\) and \(O_1\) either to a singleton or into itself (\(6 \times 6 = 36\)), we have \(D_a \cap D_b \subset D_2\), whence \((D_a \setminus D_2) \cap (D_b \setminus D_2) = \varnothing\) and \(|(D_a \setminus D_2) \sqcup (D_b \setminus D_2)| = 48 + 48 = 96\). The remaining \(256 - 64 - 96 = 96\) maps have 4 classes: \texttt{64} (\(8 \times 8\)) split both fibers at \(H=1\), and \texttt{32} (\(16 + 16\)) complete the unfolding at \(H=2\). \(\square\)

\emph{(Alongside \(D_2\) on \(S_4\) live two other independent families of the same cardinality \texttt{64} that must not be confused with \(D_2\): the family of maps descending to the coordinate \(q_x\) has cardinality \texttt{64} and intersects \(D_2\) in exactly \textbf{\texttt{16} maps} descending to both axes \((x, \beta)\); and the \texttt{64} affine maps \(\mathrm{Aff}(\mathbb{F}_2^2)\), which preserve under pullback \(f^*\) the 8-element space of affine questions \(k \oplus a x \oplus d c\), intersect \(D_2\) in exactly \textbf{\texttt{32} maps}, whereas all \texttt{6} balanced questions are preserved by precisely the \texttt{24} bijections of \(\mathfrak{S}_4\).)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.3.6. Categorical Consolidation of the Chapter}\label{i.3.6.-categorical-consolidation-of-the-chapter}

Because the contract \(\Gamma\) includes reading on the empty word \(w = \varepsilon\), the canonical signature of the chapter is the \textbf{deterministic partial Moore signature}.

\subsubsection{Block K-I.3.1. Partial Moore Coalgebras and the Direction of the Universality Arrow of the Minimal Quotient}\label{block-k-i.3.1.-partial-moore-coalgebras-and-the-direction-of-the-universality-arrow-of-the-minimal-quotient}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{Coalg}(F_{\mathrm{Moore}})\) over the base category \(\mathbf{Set}\) for the polynomial endofunctor \(F_{\mathrm{Moore}}(X) = O_\bot \times (1 + X)^{\mathcal{A}}\), where \(O_\bot = \prod_{q\in\mathcal{Q}} (V_q \sqcup \{\bot_q\})\) and \(1 + X = \{\bot_{\mathcal{A}}\} \sqcup X\) (in the symmetric variant with instantaneous action outcomes, the functor expands to \(O_\bot \times (1 + O_{\mathrm{act}} \times X)^{\mathcal{A}}\)).
\item
  \textbf{Objects:} pairs \((X, \gamma_X : X \to O_\bot \times (1 + X)^{\mathcal{A}})\) encoding the instantaneous answer signature \(\gamma_{X,0}(x) \in O_\bot\) and the partial transitions \(\gamma_{X,a}(x) \in 1 + X\).
\item
  \textbf{Morphisms:} coalgebra homomorphisms \(r : (X, \gamma_X) \to (M, \gamma_M)\) satisfying \(\gamma_M \circ r = (\mathrm{id}_{O_\bot} \times (1 + r)^{\mathcal{A}}) \circ \gamma_X\) (precisely the condition for \textbf{autonomous} sufficient memory in Theorem \texttt{I.\dotbrk{}3.\dotbrk{}1(1b)}).
\item
  \textbf{Construction / universal property:} the final \(F_{\mathrm{Moore}}\)-coalgebra of behaviors is the space of admissible colored trees \(\mathfrak{B} \subseteq (O_\bot \cup \{\bot_{\mathcal{A}}\})^{\mathcal{A}^*}\), the canonical unfolding morphism \(\mathrm{beh}_X : X \to \mathfrak{B}\) has kernel \(\mathrm{Eq}(\mathrm{beh}_X) = {\sim_\Gamma}\), and its \texttt{Epi--Mono} coimage in \(\mathbf{Coalg}(F_{\mathrm{Moore}})\) is the minimal autonomous quotient \(\pi_\Gamma : (X, \gamma_X) \twoheadrightarrow (X / {\sim_\Gamma}, \bar{\gamma})\).
\item
  \textbf{What is preserved:} every surjective recording \(r : X \twoheadrightarrow M\) preserving all future readings in \(\mathbf{Set}\) (\(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\)) admits a \textbf{unique surjection \(\bar{r} : M \twoheadrightarrow X / {\sim_\Gamma}\) through which the canonical quotient factors: \(\pi_\Gamma = \bar{r} \circ r\)} (not the other way around: when \(q \equiv 0\) and \(r = \mathrm{id}_X\), the minimal quotient is a singleton, and the identity map \(\mathrm{id}_X\) cannot factor through a singleton). Autonomous transitions on \(M\) are induced if and only if \(\mathrm{Eq}(r)\) is additionally \(T_a\)-invariant; in that case \(\bar{r} : (M, \gamma_M) \twoheadrightarrow (X/{\sim_\Gamma}, \bar{\gamma})\) is the unique surjective morphism of Moore coalgebras closing \(\pi_\Gamma = \bar{r} \circ r\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (a) in \(\mathbf{Set}\), the inclusion \(\mathrm{Eq}(r) \subseteq {\sim_\Gamma}\) alone does not endow \(M\) with an \(F_{\mathrm{Moore}}\)-coalgebra structure (\texttt{Counterexample I.\dotbrk{}3.\dotbrk{}1(1)}); (b) replacing \(F_{\mathrm{Moore}}\) by a pure Mealy signature \((1 + O_\bot \times X)^{\mathcal{A}}\) loses the reading on the empty word \(w = \varepsilon\) for dead-end states \(\mathrm{Dom}(T_a) = \varnothing\).
\end{itemize}

\subsubsection{\texorpdfstring{Block K-I.3.2. Rational Stochastic Coalgebras and Non-Decomposability of the Joint Functor \(\mathcal{D}_{\mathbb{Q}}(O \times -)\)}{Block K-I.3.2. Rational Stochastic Coalgebras and Non-Decomposability of the Joint Functor \textbackslash mathcal\{D\}\_\{\textbackslash mathbb\{Q\}\}(O \textbackslash times -)}}\label{block-k-i.3.2.-rational-stochastic-coalgebras-and-non-decomposability-of-the-joint-functor-mathcald_mathbbqo-times--}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{Coalg}(G_{\mathrm{stoch}})\) for the functor \(G_{\mathrm{stoch}}(X) = \mathcal{D}_{\mathbb{Q}}(O \times X)^{\mathcal{A}}\), where \(\mathcal{D}_{\mathbb{Q}}(Z)\) is the simplex of finitely supported distributions with rational weights on \(Z\).
\item
  \textbf{Objects:} rational Markov transducers with observation \(P : X \to \mathcal{D}_{\mathbb{Q}}(O \times X)^{\mathcal{A}}\).
\item
  \textbf{Morphisms:} arbitrary maps \(f : X \to M\) satisfying the coalgebra commutativity condition \(\widehat{P} \circ f = \mathcal{D}_{\mathbb{Q}}(\mathrm{id}_O \times f)^{\mathcal{A}} \circ P\); Theorem \texttt{I.\dotbrk{}3.\dotbrk{}2} on induced quotient memory considers the subclass of surjective quotient morphisms \(f = \pi : X \twoheadrightarrow M\).
\item
  \textbf{Construction / universal property:} the action of the distribution functor \(\mathcal{D}_{\mathbb{Q}}(\mathrm{id}_O \times f)\) sums probabilities inside each fiber \(\{o\} \times f^{-1}(m') \subseteq O \times X\), preserving under a surjection \(f = \pi\) the joint conditional law on \(O \times M\).
\item
  \textbf{What is preserved:} commutation with the induced kernel \(\widehat{P}\) on \(M\) and, as a consequence, the exact probability law of all finite trajectories \((o_1,\dots,o_H)\) under any action word \((a_1,\dots,a_H)\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (a) the marginalization arrow \(\mathcal{D}_{\mathbb{Q}}(O \times M) \to \mathcal{D}_{\mathbb{Q}}(O) \times \mathcal{D}_{\mathbb{Q}}(M)\) is not a monomorphism (\texttt{Counterexample I.\dotbrk{}3.\dotbrk{}2}, \(\mathrm{TV} = 1\)); (b) trace equivalence of trajectories does not imply the existence of a coalgebra morphism onto the trace quotient (\texttt{Counterexample I.\dotbrk{}3.\dotbrk{}3}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Historical-Philosophical Note: The ``Present Time'' of the Gates (\texttt{SK 33--35}), the Latent Trace (\emph{sa\d{m}sk\={a}ra}, \texttt{YS 1.\dotbrk{}18, 4.\dotbrk{}9}), and Preservation of the Future}{Historical-Philosophical Note: The ``Present Time'' of the Gates (SK 33--35), the Latent Trace (sa\d{m}sk\={a}ra, YS 1.18, 4.9), and Preservation of the Future}}\label{historical-philosophical-note-the-present-time-of-the-gates-sk-3335-the-latent-trace-saux1e43skux101ra-ys-1.18-4.9-and-preservation-of-the-future}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif from the classical sources.} In k\={a}rik\={a}s \texttt{SK 33--35}, classical S\={a}\d{m}khya draws a functional distinction between the external channels of perception and action (\emph{b\={a}hya-indriya}), which operate \textbf{only in the present time} (\emph{vartam\={a}na-k\={a}la\d{m} b\={a}hyam}, like gates \emph{dv\={a}r\={a}\d{n}i} passing an instantaneous signal), and the internal instrument (\emph{anta\d{h}kara\d{n}a}), which operates \textbf{across the three times} (\emph{trik\={a}la\d{m} \={a}bhyantaram}, like a gatekeeper \emph{dv\={a}rin} collating past, present, and anticipated continuation). In the \emph{Yoga-s\={u}tras} (\texttt{YS 1.\dotbrk{}18, 4.\dotbrk{}9}), a closely related question is sharpened by distinguishing an active fluctuation (\emph{v\d{r}tti}) from a residual latent trace (\emph{sa\d{m}sk\={a}ra}), which may remain silent in the current tick yet manifest upon the next shift of conditions.
\item
  \textbf{Strict realization in DOT.} Let \(X = \{0,1\}^2\), let the window read the visible bit \(q(v, h) = v\), and let the step move the hidden trace into the window: \(T(v, h) = (h, h)\). The states \((0,0)\) and \((0,1)\) currently give the same answer \(q = 0\), but already after a single action they diverge (\(0 \neq 1\)), so projection onto the visible bit fails to preserve future distinctions. For an exact autonomous reduction \(r : X \twoheadrightarrow M\), neither the current reading nor idempotence of a projection \(P^2 = P\) alone suffices (a constant projection is idempotent yet erases the future answer): what is required is constancy of questions on fibers of \(r\), saturation of admissibility domains, and update congruence \(r(x) = r(y) \implies r(T_a x) = r(T_a y)\), allowing all admissible continuations to be preserved by induction.
\item
  \textbf{Boundary of the comparison.} Neither the Nerode refinement algorithm, nor the classification \texttt{256 = 64 + 96 + 96}, nor the theorem on the joint conditional law is derived from \texttt{SK 33--35} or \texttt{YS 4.\dotbrk{}9}; there is no ``universal minimum of \texttt{4}, \texttt{16}, or \texttt{64} states'' in the theory outside a specific contract \(\Gamma\), and the three functions of \emph{anta\d{h}kara\d{n}a} are not identified with three bits or \(2^3 = 8\) states.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}4}}{Transition to Chapter I.4}}\label{transition-to-chapter-i.4}

We have established \emph{what} the memory of an observable scene must retain: the minimal sufficient quotient \(X / {\sim_\Gamma}\) trims away dynamically silent distinctions and retains all future answers without loss. Now the next engineering and mathematical question arises: knowing that a quotient step \(\widehat{T}_a : M \to M\) exists as a set-theoretic lookup table does not yet mean knowing how to execute it with available means. In the next \textbf{Chapter \texttt{I.\dotbrk{}4}} we place memory inside a closed control loop with a restricted library \(\Omega\), separate Nerode compression from reversible Bennett--Toffoli branch recording, prove the exact controller memory bounds \texttt{11 /\dotbrk{} 19 /\dotbrk{} 22}, construct the three-layer \texttt{{[}6, 3, 3{]}} recovery scheme, and assemble the five-dimensional passport of full cost.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport for Chapter \texttt{I.\dotbrk{}3} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport for Chapter I.3 (Book I v4.0)}}\label{verifiability-passport-for-chapter-i.3-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N03} (full protocol indistinguishability \(x \sim_\Gamma y\), active zero-fiber condition \(Z_{\mathrm{act}} \neq \varnothing\), minimal memory quotient \(X/{\sim_\Gamma}\), Nerode algorithm, dual tower of subalgebras \(B_k\) and reciprocal volume law, cylindrical closure \(\mathcal{C}(R)\), stochastic Markov kernel with counterexample \(\mathrm{TV}=1\), six-bit testbed \texttt{4, 6, 8, 8}, rank criterion for separating measures, and classification \texttt{256 = 64 + 96 + 96} on \(S_4\)).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I03-A} (carrier \(V_6 \subset \mathbb{P}^1(\mathbb{Q}(i))\), unfolding \texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6}, polar bijection \texttt{3 \ensuremath{\times} 2} and adaptive tree depth \texttt{\ensuremath{\le} 2} vs.~\texttt{3}, counterexamples \texttt{16 vs 32} on \(Q_3\times Q_3\) and \texttt{64 vs 65} on \(Q_4\times Q_4\), Lemma \texttt{I.\dotbrk{}3.\dotbrk{}2} on the active zero fiber, Lemma \texttt{I.\dotbrk{}3.\dotbrk{}4} on cylindrical closure \(\mathcal{C}(R)\), coincidence of \(\mathrm{Atoms}(B_k)\) and \(X/{\sim_k}\) across \texttt{256} total and \texttt{625} partial maps and across \texttt{6561} partial Mealy automata) and \texttt{GATE-I03-B} (counterexample \(\mathrm{TV}=1\) in \texttt{Rational\{Int\}}, 7-state trace equivalence chain of \texttt{Counterexample I.\dotbrk{}3.\dotbrk{}3}, Markov lumpability and minimality of the ladder \texttt{4, 6, 8, 8} with graph \(K_2 \square P_3\) and rate breakdown \(\frac{4}{3} \neq \frac{2}{3}\), point vs measure separation across \texttt{256} pairs, and full classification \texttt{256 = 64 + 96 + 96} with all cardinalities of the diagram \(D_2, D_a, D_b\)).
\item
  \textbf{Index of \texttt{Lean 4} specifications (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}future\_\dotbrk{}equiv}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}quotient\_\dotbrk{}descends}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}refinement\_\dotbrk{}terminates}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}joint\_\dotbrk{}law\_\dotbrk{}counterexample}.
\item
  \textbf{Full 8-point figure passport for \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1} and academic bibliography:} recorded in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.4. Executor, Feedback, and Full Cost}\label{chapter-i.4.-executor-feedback-and-full-cost}

In the preceding chapter we determined which states can be glued into a single class of minimal memory \(X / {\sim_\Gamma}\) without losing any future answer. Yet knowing that an ideal quotient map \(\widehat{T}_a : M \to M\) \emph{exists in the universe of all set-theoretic lookup tables} is not enough: one must \textbf{execute} it with available means and account for the cost of implementation. In this chapter we bring the minimal-memory criterion into the plane of actual execution within a restricted library \(\Omega\), closed-loop feedback, error correction, and the complete five-dimensional cost passport.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.4.1. A Tangible Scene: A Console with a Restricted Library \(\Omega\), Feedback Versus a Blind Tape, and a Reversible Branch Register}{\S{}I.4.1. A Tangible Scene: A Console with a Restricted Library \textbackslash Omega, Feedback Versus a Blind Tape, and a Reversible Branch Register}}\label{i.4.1.-a-tangible-scene-a-console-with-a-restricted-library-omega-feedback-versus-a-blind-tape-and-a-reversible-branch-register}

Let us place three simple instruments on the bench, each demolishing one of the classic illusions of ``free execution'':

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{A lock with an empty keyring.} Suppose the carrier consists of just two states \(X = \{0, 1\}\), on which there theoretically exist \(2^2 = 4\) total and \((2+1)^2 = 9\) partial transformations (taking into account the typing of named actions \(a = (\mathrm{name}_a, T_a)\) from Chapter \texttt{I.\dotbrk{}2}). If the permitted library of the actual console contains only the idle step \(\Omega = \{\mathrm{id}_{\{0,1\}}\}\), then its semigroup closure is \(\langle\Omega\rangle = \{\mathrm{id}_{\{0,1\}}\}\): the flip operation \(\neg(x) = 1 - x\) is \textbf{unexecutable} in any number of steps, and slipping in a precomputed answer table without a mechanism to generate it violates the ban on unpaid oracles.
\item
  \textbf{A blind punched tape versus a feedback controller.} Suppose the unknown initial state of an instrument is \(x \in \{0, 1\}\), the window displays the current bit \(q(x) = x\), and the task at the first step is to issue a command \(a \in \{0, 1\}\) matching the actual state: \(a = x\). Every \textbf{open-loop program without reading the window} (a fixed first command \(a_0 \in \{0, 1\}\)) fails on the state \(1 - a_0\), whereas the simplest \textbf{closed-loop feedback policy} \(\lambda(q(x)) = q(x)\) solves the task error-free on both inputs (this one-step example pertains specifically to the problem with an unknown initial \(x\) and in no way forbids replaying a previously recorded valid tape along an already known fixed trajectory). In exactly the same way we saw in Chapter \texttt{I.\dotbrk{}3} on the six-point carrier \(V_6\) that choosing the axis according to the first read answer takes \texttt{\ensuremath{\le} 2} readings versus \texttt{3} unavoidable readings for any static program.
\item
  \textbf{Memory compression versus the reversible Bennett--Toffoli branch log.} Nerode compression discards the past to save memory; if, however, the contract requires \textbf{reversibility} of the executed step, one cannot erase the traversed branch without recording it in a separate register. On the 3-bit register \(S_8 = \mathbb{F}_2^3\) of triples \((x, c, z)\) (where \(z \in \mathbb{F}_2\) is an ancilla bit recording the branch), compare two rules:

  \begin{itemize}
  \tightlist
  \item
    the irreversible overwrite \(T_{\mathrm{ret}}(x, c, z) = (x \oplus c,\; c,\; x \oplus c)\), which compresses \texttt{8} states into \textbf{\texttt{4} images} (the original bit \(z\) is irreversibly erased);
  \item
    the reversible trace-recording gate \(T_{\mathrm{rev}}(x, c, z) = (x \oplus c,\; c,\; z \oplus x \oplus c)\) with explicit inverse \(T_{\mathrm{rev}}^{-1}(x', c', z') = (x' \oplus c',\; c',\; z' \oplus x')\) on all \textbf{\texttt{8} states}. Yet applying it twice is not enough to invert it: \(T_{\mathrm{rev}}^2(x, c, z) = (x,\; c,\; z \oplus c) \neq \mathrm{id}_{S_8}\) when \(c = 1\), and the full cycle closes in \textbf{\texttt{4} steps} (\(T_{\mathrm{rev}}^4 = \mathrm{id}_{S_8}\), \texttt{010\ensuremath{\to}111\ensuremath{\to}011\ensuremath{\to}110\ensuremath{\to}010}): \textbf{reversibility and involutivity are two distinct requirements}. \emph{(And if an external reference shift \(c_0 \mapsto c_1\) occurs between two applications of \(T_{\mathrm{rev}}\), that shift constitutes a separate external action rather than part of \(T_{\mathrm{rev}}\) itself.)}
  \end{itemize}
\end{enumerate}

{\fontsize{6.21pt}{7.33pt}\selectfont\begin{verbatim}
   (a) Closed execution loop (M, lambda, delta)                     (b) Branch recording on the cube S_8 = {(x, c, z) in F_2^3}:
       versus a blind tape (a_1, a_2, ...):                    irreversible overwrite T_ret versus bijection T_rev

       +----------------- Environment X ---------------+       T_ret(x,c,z) = (x(+)c, c, x(+)c):
       |  state x_t   ---[reading q / outcome o_t]--+  |         (x, c, 0) --+
       +--------------------------------------------|---+                    +--> (x(+)c, c, x(+)c)   [8 --> 4 images!]
              ^                                     |          (x, c, 1) --+      (bit z erased without cost!)
              | command a_t = lambda(m_t) in Dom_A        v
       +------+------------- Executor M -------------+--+       T_rev(x,c,z) = (x(+)c, c, z(+)x(+)c):
       |  memory m_t  ---[update m_{t+1}=delta(m_t,o_t)]   |       8 --> 8 images, T_rev^2(x,c,z)=(x,c,z(+)c), T_rev^4=id
       +-----------------------------------------------+       (type 1+1+2+4: loops 000,001; 100<->101; 4-cycle at c=1!)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}4.\dotbrk{}1}:} Panel (a) shows the closed interaction tick between the finite executor memory \(M\) and the environment \(X\): the read outcome \(o_t\) updates memory by the rule \(m_{t+1} = \delta(m_t, o_t)\), and the policy \(\lambda(m_t)\) issues an admissible command (in the minimal input-matching task, \(X=\{0,1\}\) and \(M=\{m_{\mathrm{init}}, m_0, m_1\}\) suffice). In panel (b), on the eight vertices of the cube \(S_8 = \mathbb{F}_2^3\), the projection onto the first two coordinates \(\pi_{12}(x,c,z) = (x,c)\) intertwines both operators \(T_{\mathrm{ret}}\) and \(T_{\mathrm{rev}}\) with one and the same base step \(T_{\mathrm{mix}}(x,c) = (x\oplus c, c)\) on \(S_4\). However, the irreversible overwrite \(T_{\mathrm{ret}}\) collapses all \texttt{8} inputs into the \texttt{4} vertices of the plane \(\{z = x\}\), gluing, for example, \(T_{\mathrm{ret}}(1,0,0) = T_{\mathrm{ret}}(1,0,1) = (1,0,1)\), whereas the reversible gate \(T_{\mathrm{rev}}\) defines a bijection of order \texttt{4} with cycle type \texttt{1 + 1 + 2 + 4} (\texttt{2} self-loops \texttt{000\ensuremath{\circlearrowleft}, 001\ensuremath{\circlearrowleft}}, \texttt{1} two-cycle \texttt{100\ensuremath{\leftrightarrow}101}, \texttt{1} four-cycle \texttt{010\ensuremath{\to}111\ensuremath{\to}011\ensuremath{\to}110\ensuremath{\to}010}; its centralizer in \(\mathfrak{S}_8\) has order \(2! \cdot 2 \cdot 4 = 16\)) and sends that same pair to distinct images \(T_{\mathrm{rev}}(1,0,0) = (1,0,1) \neq (1,0,0) = T_{\mathrm{rev}}(1,0,1)\).

Let us contrast the three memory regimes that have thereby been separated without conflation:

\begin{itemize}
\tightlist
\item
  \textbf{the minimal future quotient \(X / {\sim_\Gamma}\)} (Chapter \texttt{I.\dotbrk{}3}) retains just enough classes for error-free continuation of visible answers, deliberately discarding forgotten history;
\item
  \textbf{the reversible branch-log extension \(S_8 = S_4 \times \mathbb{F}_2\)} pays for an explicit ancilla register \(z\) whenever the contract forbids irreversible \texttt{2 \ensuremath{\to} 1} merging;
\item
  \textbf{the closed-loop executor \((M, \lambda, \delta)\) over a library \(\Omega\)} answers whether the control task itself is solvable with the permitted operations and how many memory states are forced by the causal feedback loop. In terms of solution counts, all three regimes of the trilogy appear here in succession: emptiness \(|\mathcal{R}| = 0\) under an impoverished library \(\neg \notin \langle\Omega\rangle\) or insufficient memory codes (\(C \le 10\) in Theorem \texttt{I.\dotbrk{}4.\dotbrk{}2} below), uniqueness \(|\mathcal{R}| = 1\) of the forced quarter-turn first command \(a_1 = -x_0\) and radius-\texttt{1} syndrome decoding in the \texttt{{[}6, 3, 3{]}} code, and gauge multiplicity \(|\mathcal{R}| > 1\) under a corridor of admissible commands \(\mathrm{Adm}(x)\), an approximate \(\varepsilon\)-partition, or a vertex-potential shift \(\Phi\) of edge costs.
\end{itemize}

Let us formulate the exact criterion for descending a closed-loop executor onto a compressed memory \(r : X \twoheadrightarrow M\), uniting the separation between reading descent and autonomous dynamical descent from Chapter \texttt{I.\dotbrk{}3} with the choice of an admissible action and the quantifier order of causal updating.

\begin{quote}
\textbf{Theorem I.4.1 (Descent of a closed-loop feedback executor and quantifier order of causal update).}\\
\emph{Classical foundation.} Distinction between open-loop and closed-loop control in automata theory and reversible computation with history retention (Bennett, 1973; Toffoli, 1980). \emph{Contribution of this book:} Strict separation of feedback from a program tape already on \texttt{Fin 2} and contrast between the order-\texttt{4} reversible trace gate \(T_{\mathrm{rev}}\) (\texttt{8 \ensuremath{\to} 8}, cycles \texttt{1+1+2+4}) and erasing overwrite \(T_{\mathrm{ret}}\) (\texttt{8 \ensuremath{\to} 4}) on \(S_8\). Let a contract \(\Gamma\) be given on a carrier \(X\) with typed partial actions \(T_a : D_a \to X\) (\(a \in \mathcal{A}\)), current observation window \(o : X \to O_\bot\), surjective memory recording \(r : X \twoheadrightarrow M\), and an explicitly fixed set of considered admissible states \(R \subseteq X\) (set \(R = X\) if the guarantee is required across all fiber representatives, or \(R = X_{\mathrm{reach}}\) when closure of the reachable set has been proved separately).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Existence and correctness of an already specified update on \(R\):} for a policy \(\lambda : M \to \mathcal{A} \sqcup \{\mathsf{stop}\}\), execution from every \(x \in R\) is admissible if and only if whenever \(\lambda(m) = a \in \mathcal{A}\) we have \textbf{(a)} \(R \cap r^{-1}(m) \subseteq D_a\) \emph{(on \(X=\{0,1\}, r(0)=r(1), R=\{0\}, T(0)=0, 1 \notin D_T\), execution on \(R\) is valid without \(r^{-1}(m)\subseteq D_T\))}. Under condition (a):

  \begin{itemize}
  \tightlist
  \item
    \textbf{(b) existence of a valid update table \(\delta\)} on realizable pairs \((m, u)\) with \(u \in o(T_a(R \cap r^{-1}(m)))\) is equivalent to representative-independence with the causal quantifier order: \begin{gather*}\forall m \in M\;(\lambda(m)=a \in \mathcal{A})\;\forall u \in O_\bot\;\;\exists m' \in M\;\;\forall x \in R \cap r^{-1}(m):\\ o(T_a(x)) = u \;\Longrightarrow\; r\bigl(T_a(x)\bigr) = m'\end{gather*} (equivalently: \(\forall x, y \in R \cap r^{-1}(m),\; o(T_a x) = o(T_a y) \implies r(T_a x) = r(T_a y)\)); and for an \textbf{already given} partial function \(\delta : M \times O_\bot \rightharpoonup M\), it is required in addition that for every \(x \in R \cap r^{-1}(m)\) the pair \((m, o(T_a x))\) lie in \(\mathrm{Dom}(\delta)\) and satisfy the equality \textbf{\(\delta(m, o(T_a x)) = r(T_a x)\)} \emph{(even when \(|X|=1\), existence of a valid table does not validate a different pre-assigned incorrect \(\delta\))}. \emph{(Identical future visible answers do not by themselves pay for an autonomous \(\delta\): on \(X=\{0,1,2\}\), \(r(0)=r(1)=A, r(2)=B\), constant output \(o \equiv 0\), and \(T(0)=0, T(1)=T(2)=2\), all future visible answers agree, yet the transition from \(A\) is ambiguous: \(r(T(0))=A \neq B=r(T(1))\).)}
  \end{itemize}
\item
  \textbf{Loss of uniqueness of the minimal executor under a corridor of admissible commands:} if in each state \(x \in X\) the task permits a \emph{non-empty set} of admissible commands \(\mathrm{Adm}(x) \subseteq \mathcal{A}\), then the condition for policy admissibility on the quotient \(M\) takes the form \(\bigcap_{x \in r^{-1}(m)} \mathrm{Adm}(x) \neq \varnothing\) for every \(m \in M\), and \textbf{a unique smallest memory quotient does not exist in general}: on \(X = \{x_0, x_1, x_2\}\) with \(\mathrm{Adm}(x_0) = \{a_0\}\), \(\mathrm{Adm}(x_1) = \{a_0, a_1\}\), \(\mathrm{Adm}(x_2) = \{a_1\}\), the minimal cardinality of an admissible memory is \texttt{2}, but it is realized by two incomparable partitions \(\{\{x_0, x_1\}, \{x_2\}\}\) and \(\{\{x_0\}, \{x_1, x_2\}\}\) whose common coarsening \(\{X\}\) is inadmissible (\(\mathrm{Adm}(x_0) \cap \mathrm{Adm}(x_1) \cap \mathrm{Adm}(x_2) = \varnothing\)).
\end{enumerate}
\end{quote}

\emph{Proof.} In item (1), the inclusion \(R \cap r^{-1}(m) \subseteq D_{\lambda(m)}\) is precisely what rules out failure \(\bot_{\mathcal{A}}\) on every \(x \in R\); when it holds, a partial function \(\delta\) satisfying \(\delta(m, o(T_a x)) = r(T_a x)\) on all realizable pairs \((m, o(T_a x))\) (\(x \in R \cap r^{-1}(m)\)) exists if and only if whenever \(o(T_a x) = o(T_a y) = u\) the target classes \(r(T_a x) = r(T_a y) = m'\) also coincide, and a specific given \(\delta\) is valid if and only if on every such pair it is defined and returns \(r(T_a x)\). In item (2), the intersection of all three sets is empty, whereas on both 2-block partitions the intersections within blocks are non-empty (\texttt{\{a\_\dotbrk{}0\}} and \texttt{\{a\_\dotbrk{}1\}}). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.4.2. Exact Memory Bounds of a Closed-Loop Controller \texttt{11 /\dotbrk{} 19 /\dotbrk{} 22} on a Finite Two-Dimensional Lag Testbed}{\S{}I.4.2. Exact Memory Bounds of a Closed-Loop Controller 11 / 19 / 22 on a Finite Two-Dimensional Lag Testbed}}\label{i.4.2.-exact-memory-bounds-of-a-closed-loop-controller-11-19-22-on-a-finite-two-dimensional-lag-testbed}

Let us demonstrate on a finite two-dimensional lag testbed how, within a single strictly fixed operational contract, one computes the \textbf{absolute set-theoretic minimum number of memory states of a closed-loop executor} and how tightening the time budget and the stopping interface raises this minimum along the exact staircase \textbf{\texttt{11 \ensuremath{\to} 19 \ensuremath{\to} 22}}. Let us stress the methodological boundary right away: the numbers \texttt{11}, \texttt{19}, and \texttt{22} are proved \textbf{strictly for the contract declared below on the 49-point grid \(D^2\)} and are never transferred without a new proof to arbitrary computational systems or everyday instruments.

\begin{quote}
\textbf{Theorem I.4.2 (Exact lower and upper memory bounds of a stationary controller \texttt{11 /\dotbrk{} 19 /\dotbrk{} 22}).}\\
\emph{Classical foundation.} Pigeonhole--Moore state-count lower bounds, synthesis of finite feedback automata, and orthogonal cyclic Latin squares over \(\mathbb{Z}/3\mathbb{Z}\). \emph{Contribution of this book:} Exact memory bounds in a restricted library on the grid \(D_M^2\): general formula \(C_{\min}(D_M) = 2M + 5\) (\(11\) at \(M = 3\), \(|D_3| = 7\), for classes \texttt{A} and \texttt{B} under unbounded time), fast-budget (\(\le 3\) commands, \(M = 3, L = 9\)) bounds \(19\) (class \texttt{B}) and \(22\) (class \texttt{A}), and closed-form constructive realizations \(Q_{11}, Q_{19}\) (via squares \(A_{(u+w)\bmod 3}, B_{(-u+w)\bmod 3}\)), and \(Q_{22}\) (\texttt{139} commands). Let the controlled plant have carrier \(S = D^2\), where \(D = \{-3, -2, -1, 0, 1, 2, 3\}\) (\(|S| = 49\)), and controlled step with integer command \(a \in [-L, L] \cap \mathbb{Z}\) (\(L \ge 3\)): \[P_a(x, y) \;=\; (x - y + a,\;\; x).\] Unlike the signature of Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1} (where the command was chosen solely from the current memory code \(m\) and the reading arrived after the step), here we consider a \textbf{Mealy automaton that reads the fresh input at each tick before issuing the command}: a stationary deterministic controller with a finite set of memory codes \(Q\) (\(|Q| = C\)) is specified by a command rule \(\lambda : Q \times D \to [-L, L] \cap \mathbb{Z}\), a memory transition \(\delta : Q \times D \to Q\), a readiness predicate, and an answer decoder. It starts from a \textbf{single initial code} \(q_0 \in Q\) on an unknown pair \((x_0, y_0) \in D^2\), sees at each tick \textbf{only the fresh reading of the first coordinate \(x\)} (with no free clock, step counter, external log, or separate uncounted output register), must keep the state inside \(D^2\) at all intermediate ticks, and at the moment of stopping must \textbf{simultaneously} return the plant itself to the exact initial pair \((x_0, y_0)\) and output the hidden initial lag \(r = y_0\). Distinguish two stopping interfaces:

\begin{itemize}
\tightlist
\item
  \textbf{Class \texttt{A} (global code readiness):} the set of ready codes \(Q_{\mathrm{ready}} \subset Q\) and the answer decoder \(r : Q_{\mathrm{ready}} \to D\) depend only on the code \(q \in Q\) (upon entering \(q \in Q_{\mathrm{ready}}\) the controller halts immediately without issuing a new command);
\item
  \textbf{Class \texttt{B} (conditional readiness reading the fresh input):} the stopping predicate \(\mathrm{Ready} : Q \times D \to \{0, 1\}\) and the lag decoder \(r : \mathrm{Ready}^{-1}(1) \to D\) depend on the pair \((q, x)\).\\
  Then three exact bounds hold:
\end{itemize}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Absolute minimum \(C_{\min} = 11\) under unbounded finite time (both in Class \texttt{B} and in Class \texttt{A}, for any \(L \ge 3\)):} no successful controller exists with \(C \le 10\) states, and there exists an explicit controller already in the stricter Class \texttt{A} on exactly \textbf{\texttt{11} states} (\(Q_{11} = \{q_0, q_1, q_2, q_3\} \sqcup \{\mathrm{Ready}_v\}_{v \in D}\), \texttt{4 + 7 = 11}): on the first three ticks from \(q_0 \to q_1 \to q_2 \to q_3\), upon reading the current \(x\) it issues the quarter-turn command \(a = -x\) (\(|a| \le 3\)), sending \((x_0, y_0) \mapsto (-y_0, x_0) \mapsto (-x_0, -y_0) \mapsto (y_0, -x_0)\), and on the fourth tick in state \(q_3\) the fresh input read is \(x_3 = y_0\), whereupon the controller issues the fourth command \(a_4 = -x_3 = -y_0\), returning the plant to \((y_0 - (-x_0) - y_0,\, y_0) = (x_0, y_0)\) while simultaneously transitioning to the ready code \(\delta(q_3, y_0) = \mathrm{Ready}_{y_0}\) with answer \(r(\mathrm{Ready}_{y_0}) = y_0\). \emph{(For a general grid \(D_M = \{-M, \dots, M\}\) with any \(M \ge 2\) and any \(L \ge M\), the same 4-tick scheme and the same pigeonhole bound establish the exact equality \(C_{\min}(D_M) = 2M + 5\), since under \(C \le 2M + 4\) the total command count satisfies \((6M - 1) + 2M(8M + 2) = 16M^2 + 10M - 1 > 3(2M + 1)^2 \ge N_{\mathrm{nonready}}\).)}
\item
  \textbf{Fast budget of \(\le 3\) executed commands:} when \(L \le 8\), a solution in \(\le 3\) commands is impossible (at the corners \((\pm 3, \pm 3)\) the forced triple \((-x_0,\, x_0 + 2y_0,\, x_0 - 2y_0)\) requires \(|a| = 9\)). When \(L = 9\) and the budget is \(\le 3\) commands, the exact minimum total number of commands summed over all \texttt{49} inputs is \textbf{\texttt{139}} (\(1\cdot 1 + 6\cdot 2 + 42\cdot 3 = 139\): \texttt{1} command \(a_1 = 0\) for \((0,0)\), \texttt{2} commands \(a_1 = -x_0,\, a_2 = 2x_0\) for the \texttt{6} starts of the form \((x_0, 0)\) with \(x_0 \neq 0\), and \texttt{3} commands \(a_1 = -x_0,\, a_2 = x_0 + 2y_0,\, a_3 = x_0 - 2y_0\) for the \texttt{42} starts with \(y_0 \neq 0\)), and the exact minimum state counts are \textbf{\texttt{C\_\dotbrk{}min = 19} in Class \texttt{B}} and \textbf{\texttt{C\_\dotbrk{}min = 22} in Class \texttt{A}} (\(1 + 7 + 7 + 7 = 22\)). Both bounds are achieved by the explicit constructive automata \(Q_{19}\) (\texttt{1 + 7 + 3 + 3 + 5 = 19}, sharing readout and step-3 command execution via two order-\texttt{3} cyclic Latin squares) and \(Q_{22}\) (\texttt{1 + 7 + 7 + 7 = 22}) given below and verified across all \texttt{49} starts by the volume's verifier.
\item
  \textbf{Separating state count, register bit-width, and table cost:} in a fixed binary register, both \texttt{19} and \texttt{22} states occupy the exact same number of bits \(\lceil \log_2 19 \rceil = \lceil \log_2 22 \rceil = \mathbf{5}\) bits, while the full ROM cost of the transition table and decoder is accounted for separately.
\end{enumerate}
\end{quote}

Let us write out in explicit form all three tight constructive controllers---the \texttt{11}-state controller (\(L \ge 3\), \texttt{4} ticks, Class \texttt{A}), the \texttt{22}-state controller (\(L = 9\), \(\le 3\) ticks, Class \texttt{A}), and the \texttt{19}-state controller (\(L = 9\), \(\le 3\) ticks, Class \texttt{B}):

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1883}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2545}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1749}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1189}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2234}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Automaton and its states \(Q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Current code \(q \in Q\) and fresh input \(x \in D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Issued command \(\lambda(q, x)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Next memory code \(\delta(q, x)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Executed step \(P_a(x, y) = (x - y + a,\, x)\) on trajectory from \((x_0, y_0)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{11 states (\(L \ge 3\), 4 steps, Class \texttt{A}):} \newline{} \(Q_{11} = \{q_0, q_1, q_2, q_3\} \sqcup \{\mathrm{Ready}_v\}_{v \in D}\) & Tick 1: \((q_0,\, x_0)\) \newline{} Tick 2: \((q_1,\, -y_0)\) \newline{} Tick 3: \((q_2,\, -x_0)\) \newline{} Tick 4: \((q_3,\, y_0)\) \newline{} Stop: \(\mathrm{Ready}_{y_0}\) & \(a_1 = -x_0\) \newline{} \(a_2 = y_0\) \newline{} \(a_3 = x_0\) \newline{} \(a_4 = -y_0\) \newline{} \emph{(stop, \(r = y_0\))} & \(q_1\) \newline{} \(q_2\) \newline{} \(q_3\) \newline{} \(\mathrm{Ready}_{y_0}\) \newline{} --- & \((x_0, y_0) \mapsto (-y_0, x_0)\) \newline{} \((-y_0, x_0) \mapsto (-x_0, -y_0)\) \newline{} \((-x_0, -y_0) \mapsto (y_0, -x_0)\) \newline{} \((y_0, -x_0) \mapsto (x_0, y_0)\) \\
\textbf{22 states (\(L = 9\), \(\le 3\) steps, Class \texttt{A}):} \newline{} \(Q_{22} = \{q_0\} \sqcup \{F_u\}_{u \in D} \sqcup \{G_u\}_{u \in D} \sqcup \{\mathrm{Ready}_v\}_{v \in D}\) & Tick 1: \((q_0,\, x_0)\) \newline{} Tick 2 (\(v = -y_0 = 0\)): \((F_{x_0},\, 0)\) \newline{} Tick 2 (\(v = -y_0 \neq 0\)): \((F_{x_0},\, v)\) \newline{} Tick 3 (\(w = y_0 \neq 0\)): \((G_{x_0},\, w)\) \newline{} Stop: \(\mathrm{Ready}_{y_0}\) & \(a_1 = -x_0\) \newline{} \(a_2 = 2x_0\) \newline{} \(a_2 = x_0 - 2v\) \newline{} \(a_3 = x_0 - 2w\) \newline{} \emph{(stop, \(r = y_0\))} & \(F_{x_0}\) \newline{} \(\mathrm{Ready}_0\) \newline{} \(G_{x_0}\) \newline{} \(\mathrm{Ready}_w\) \newline{} --- & \((x_0, y_0) \mapsto (-y_0, x_0)\) \newline{} \((0, x_0) \mapsto (x_0, 0)\) in 2 steps \newline{} \((-y_0, x_0) \mapsto (y_0, -y_0)\) \newline{} \((y_0, -y_0) \mapsto (x_0, y_0)\) in 3 steps \\
\end{longtable}\endgroup

}

To descend in Class \texttt{B} from \texttt{22} to the exact lower bound of \textbf{\texttt{19} states}, set \[Q_{19} \;=\; \{q_0\} \;\sqcup\; \{F_u\}_{u \in D} \;\sqcup\; \{A_0, A_1, A_2\} \;\sqcup\; \{B_0, B_1, B_2\} \;\sqcup\; \{C_0, C_1, C_2, C_3, C_4\} \qquad (1 + 7 + 3 + 3 + 5 = 19):\]

\begin{itemize}
\tightlist
\item
  \textbf{conditional stopping and decoder \(\mathrm{Ready}(q, x) = 1 \implies r(q, x)\):} the pair \((F_0, 0)\) is ready immediately after step 1 with \(r(F_0, 0) = 0\); code \(C_4\) is ready on all \(x \neq 0\) with \(r(C_4, x) = 0\); codes \(C_m\) (\(m \in \{1,2,3\}\)) are ready on all \(x \neq 0\) with \(r(C_m, x) = -\operatorname{sgn}(x)\,m\); codes \(A_k\) (\(k \in \{0,1,2\}\)) are ready at \(x = 0\) with \(r(A_k, 0) = k + 1\) and at \(x > 0\) with the unique \(w \in \{1,2,3\}\) satisfying \(x + w \equiv k \pmod 3\); symmetrically, \(B_k\) (\(k \in \{0,1,2\}\)) are ready at \(x = 0\) with \(r(B_k, 0) = -(k + 1)\) and at \(x < 0\) with \(r(B_k, x) = -w\), where \(w \in \{1,2,3\}\) is uniquely determined by \(-x + w \equiv k \pmod 3\); all remaining pairs are non-ready;
\item
  \textbf{commands and transitions on non-ready pairs:} from \((q_0, x_0)\) issue \((-x_0, F_{x_0})\); from \((F_u, 0)\) with \(u \neq 0\) issue \((2u, C_4)\); from \((F_0, v)\) with \(v \neq 0\) issue \((-2v, C_0)\), and from \((C_0, w)\) issue \((-2w, A_{w-1})\) when \(w > 0\) and \((-2w, B_{-w-1})\) when \(w < 0\); for \(u > 0\), code \(F_u\) stays in \((u - 2v, F_u)\) on inputs \(v < 0\), while on inputs \(x > 0\) (which occur both at tick 3 for \(y_0 = x > 0\) and at tick 2 for \(y_0 = -x < 0\)) it transitions along the Latin square to \((u - 2x, A_{(u+x)\bmod 3})\), whereupon at tick 3 on negative input \(x = -w < 0\) code \(A_k\) uniquely recovers \(u \in \{1,2,3\}\) from \(u + w \equiv k \pmod 3\) and issues \((u - 2x, C_w)\); symmetrically, for \(u < 0\), code \(F_u\) issues \((u - 2v, F_u)\) on \(v > 0\) and \((u - 2x, B_{(-u-x)\bmod 3})\) on \(x < 0\), whence on \(x = w > 0\) code \(B_k\) recovers \(u \in \{-3,-2,-1\}\) from \(-u + w \equiv k \pmod 3\) and issues \((u - 2x, C_w)\).
\end{itemize}

\emph{Proof.} (1) Stationarity without a clock forbids both self-intersection of non-ready full triples \((q, x, y) \in Q \times D^2\) along a single trajectory (which would cause an infinite loop) and collision of two trajectories from distinct starts \(s_0 \neq s_0'\) at the same non-ready triple (which would force both to terminate in the same state pair). Hence the sum of command lengths \(\sum_{s_0 \in D^2} \ell(s_0)\) cannot exceed the total number of non-ready triples \(N_{\mathrm{nonready}}\). For each \(v \in D\), the seven starts \((v, y_0)\) require \(\ge 7\) ready codes on input \(v\), so under the hypothesis \(C \le 10\) at most \(\le 3\) non-ready codes remain on each \(v \in D\), giving \(N_{\mathrm{nonready}} \le 7 \cdot 3 \cdot 7 = \mathbf{147}\). To keep \(x_0 - y_0 + a_1 \in [-3, 3]\) for all \(y_0 \in [-3, 3]\), the first step is forced to be \(a_1 = -x_0\), sending \((x_0, y_0) \mapsto (-y_0, x_0)\) with code \(f(x_0) = \delta(q_0, x_0) \neq q_0\). For any \(v \neq 0\), the state \((v, x_0) \neq (x_0, -v)\) has not yet returned to the initial point, so \(q_0\) and all values \(f(x_0)\) are non-ready on input \(v\), whence \(|\mathrm{im}\,f| \le 3 - 1 = 2\) (the 7 inputs \(x_0\) are partitioned into at most \texttt{2} blocks). On the row \(y_0 = 0\), returning on the second step requires \(a_2 = 2x_0\), which costs \(\ge 1 + 2 + 5\cdot 3 = 18\) commands. In each of the \texttt{6} rows with fixed \(y_0 \neq 0\), returning in \(\le 2\) steps is impossible (the second coordinate after step 2 is \(-y_0 \neq y_0\)), and returning in exactly \texttt{3} steps \((x_0, y_0) \mapsto (-y_0, x_0) \mapsto (y_0, -y_0) \mapsto (x_0, y_0)\) requires issuing \(a_2 = x_0 + 2y_0\) at tick 2. At tick 2, however, the fresh input \(v = -y_0\) is \textbf{identical for all \texttt{7} starts \((x_0, y_0)\) in row \(y_0\)}, so the command \(\lambda(f(x_0), -y_0)\) issued by the controller depends on \(x_0\) solely through the two-valued code \(f(x_0)\) (\(|\mathrm{im}\,f| \le 2\)) and can take \textbf{at most \texttt{2} distinct values}, whereas the required quantity \(a_2 = x_0 + 2y_0\) takes \texttt{7} pairwise distinct values as \(x_0\) ranges over \(D\). By the pigeonhole principle, the equality \(\lambda(f(x_0), -y_0) = x_0 + 2y_0\) holds for at most \texttt{2} of the \texttt{7} starts in row \(y_0\), forcing \(\ge 4\) steps on the remaining \texttt{5} starts: totaling \(\ge 18 + 6 \cdot (2\cdot 3 + 5\cdot 4) = 18 + 156 = \mathbf{174 > 147}\) for any \(L \ge 3\) (and at \(L = 8\) also independently \(18 + 38\cdot 3 + 4\cdot 4 = 148 > 147\); on the general grid \(D_M\) with \(M \ge 2\) and \(C \le 2M + 4\), the same count gives \((1 + 2\cdot 2 + (2M - 2)\cdot 3) + 2M(2\cdot 3 + (2M - 1)\cdot 4) = 16M^2 + 10M - 1 > 3(2M + 1)^2\)). This contradiction yields \(C_{\min} \ge 11\), and the 11-state automaton in the table above explicitly realizes \(C = 11\) in Class \texttt{A}.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Under a budget of \(\le 3\) commands and \(L = 9\), the seven distinct commands \(a_2 = x_0 - 2v\) on each \(v = -y_0 \neq 0\) force all seven first codes \(F_x\) (\(x \in D\)) to be pairwise distinct and force the eight-element set \(\{q_0, F_{-3},\dots,F_3\}\) to be non-ready at every \(v \neq 0\). In Class \texttt{B} with \(C = 15 + k\), on an input \(y \neq 0\) outside that eight-element set and the \(\ge 7\) ready codes there remain \(\le k\) additional non-ready slots, so at least \(7 - k\) second codes \(G(x, y)\) (issuing \(x - 2y\)) must coincide with the uniquely compatible first code \(F_x\). Yet simultaneous equality \(G(x, y) = F_x = G(x, -y)\) for \(y \neq 0\) sends the trajectories from \((x, y)\) and \((x, -y)\) after step 3 to the exact same pair \((F_x, x)\), destroying the decoding of \(y \neq -y\); hence \(2(7 - k) \le 7 \implies k \ge 4 \implies C \ge \mathbf{19}\), and this bound is explicitly achieved by \(Q_{19}\) above (whose Latin triples \(A_{0,1,2}\) and \(B_{0,1,2}\) share positive/negative readout with opposite-sign step-3 execution). In Class \texttt{A}, the equality \(G(x, y) = F_x\) for \(y \neq 0\) is impossible altogether (the third transition from \(F_x\) must land in \(Q_{\mathrm{ready}}\), yet it is also the second non-ready step from \((x, -y)\)), separating 4 disjoint families of sizes \(1 + 7 + 7 + 7 = \mathbf{22}\), explicitly realized by \(Q_{22}\) in the table above. Direct substitution of the command triples across all \texttt{49} inputs verifies return to \((x_0, y_0)\) inside \(D^2\) at \(L = 9\) and yields the exact sum \(1 + 6\cdot 2 + 42\cdot 3 = 139\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.4.3. The Three-Layer \texttt{{[}6, 3, 3{]}} State-and-Order Recovery Scheme, General Compatibility Bound, and Approximate Continuation}{\S{}I.4.3. The Three-Layer {[}6, 3, 3{]} State-and-Order Recovery Scheme, General Compatibility Bound, and Approximate Continuation}}\label{i.4.3.-the-three-layer-6-3-3-state-and-order-recovery-scheme-general-compatibility-bound-and-approximate-continuation}

Later in Chapter \texttt{I.\dotbrk{}6} we will meet the classical length-\texttt{7} Hamming syndrome map on the Fano plane. Here let us unfold its sibling---the \textbf{complete three-layer engineering scheme for recovering the named state and polling order of four binary slots}, strictly separating the number of initial realizations \textbf{\texttt{384}} from the number of verified corrupted packets \textbf{\texttt{752 640}}.

\begin{quote}
\textbf{Theorem I.4.3 (Pairwise-comparison code \texttt{{[}6, 3, 3{]}} and exact model of three-layer error correction).}\\
\emph{Classical foundation.} The code of pairwise comparisons is the classical binary linear \texttt{{[}6, 3, 3{]}\_\dotbrk{}2} cut-space code of the complete graph \(K_4\), equivalent to the shortened \texttt{{[}7, 4, 3{]}\_\dotbrk{}2} Hamming code (weight enumerator \(1 + 4z^3 + 3z^4\)). \emph{Contribution of this book:} Exact model of three-layer equivariant single-error correction linking four site values, polling permutations in \(\mathfrak{S}_4\) (\texttt{384} signed-permutation symmetries), and the comparison syndrome. Suppose four named binary slots store a value vector \(x = (x_1, x_2, x_3, x_4) \in \mathbb{F}_2^4\) (\texttt{16} states), polled in the order of a name permutation \(\pi \in \mathfrak{S}_4\) (\texttt{24} orders; in total \(16 \times 24 = \mathbf{384}\) \textbf{initial named realizations} \((x, \pi)\)). Set \(y_i = x_{\pi(i)}\) (\(i = 1, 2, 3, 4\)), call \(a = y_1 \in \mathbb{F}_2\) the reference bit of the first slot, and record the 6-bit word of all pairwise comparisons on the edges of the tetrahedron \(K_4\): \[w(y) \;=\; (d_{12}, d_{13}, d_{14}, d_{23}, d_{24}, d_{34}) \;\in\; \mathbb{F}_2^6, \qquad d_{ij} = y_i \oplus y_j.\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The cut space (coboundary image \(\operatorname{im}\delta_0\)) of \(K_4\) as a \texttt{{[}6, 3, 3{]}} linear code and necessity of all three layers:} the coboundary map \(\delta_0 : \mathbb{F}_2^4 \to \mathbb{F}_2^6\), \((y_1, y_2, y_3, y_4) \mapsto w(y)\), has as its kernel the diagonal of constant functions \(\ker\delta_0 = \{0000, 1111\}\) and carves out in \(\mathbb{F}_2^6\) the three-dimensional \textbf{cut space of the complete graph \(K_4\)} (\(C_6 = \operatorname{im}\delta_0\), \texttt{8} codewords; this construction anticipates the exact sequence of coboundaries and cycles on graphs in \texttt{Chapter I.\dotbrk{}6} and \texttt{Chapter I.\dotbrk{}9}). If two records \(y, y'\) have distinct relative states (\(y' \notin \{y, \bar{y}\}\)), then after aligning the reference they differ in \(r \in \{1, 2, 3\}\) of the four slots, and their comparison words \(w(y)\) and \(w(y')\) differ precisely on the edges of the cut of \(K_4\) between the \(r\) flipped and \(4 - r\) unflipped vertices---that is, in exactly \(r(4 - r) \in \{3, 4\}\) positions. Consequently, the minimum Hamming distance equals the size of the minimum non-trivial cut in \(K_4\), \(\min_{r=1,2,3} r(4 - r) = \mathbf{3}\), and \(C_6\) is a \textbf{\texttt{{[}6, 3, 3{]}}} linear code. \emph{(From the \texttt{6} comparisons alone without the reference \(a\), the states \(y\) and \(\bar{y}\) remain indistinguishable, while without recording the order \(\pi\) the assignment of values to slot names is lost.)}
\item
  \textbf{Exact Cartesian-product model of single-fault corruptions across the three layers:} transmit a packet consisting of three explicitly paid-for layers: (I) the 6-bit comparison word \(w \in \mathbb{F}_2^6\), (II) the threefold repetition of the reference bit \((a, a, a) \in \mathbb{F}_2^3\), and (III) three full copies of the order permutation \((\pi, \pi, \pi) \in \mathfrak{S}_4^3\). Declare the admissible fault region to be the \textbf{Cartesian product of three tolerances} (this is a set-theoretic product of tolerances, not a hypothesis of probabilistic noise independence):

  \begin{itemize}
  \tightlist
  \item
    at most \texttt{1} inverted bit out of \texttt{6} in the comparison layer (\texttt{1 + 6 = 7} patterns);
  \item
    at most \texttt{1} inverted bit out of \texttt{3} in the reference repetition (\texttt{1 + 3 = 4} patterns);
  \item
    at most \texttt{1} corrupted copy out of \texttt{3} in the order record (if the corrupted copy takes the form of one of the \texttt{23} other permutations in \(\mathfrak{S}_4 \setminus \{\pi\}\), there arise \(1 + 3 \times 23 = 70\) order patterns and \(7 \times 4 \times 70 = \mathbf{1960}\) corruption patterns per initial realization, and paired with all \texttt{384} initial realizations, exactly \(384 \times 1960 = \mathbf{752\,640}\) verified combinations; under two-out-of-three majority matching, the same order recovery remains valid even when the single corrupted copy is replaced by an arbitrary malformed string).\\
    Then nearest-neighbor decoding in \(C_6\) (unique within the Hamming ball of radius \texttt{1}, since \(d_{\min} = 3 > 2\cdot 1\)), \texttt{2-out-of-3} majority voting for \(a\), and selecting the matching pair of copies for \(\pi\) with inverse assembly \(y_1 = \hat{a}\), \(y_j = \hat{a} \oplus \hat{d}_{1j}\) (\(j=2,3,4\)), \(x_{\hat{\pi}(i)} = y_i\) \textbf{recover the original pair \((x, \pi)\) without error in \texttt{100\%} of admissible cases} (\texttt{752 640 /\dotbrk{} 752 640}).
  \end{itemize}
\item
  \textbf{Boundary of the protection model:} this scheme does NOT protect against two faults in a single layer or against correlated corruption of a common source prior to copying (which alters all three copies of the reference or order simultaneously), nor does it claim global information-theoretic minimality of the combined length of all three layers.
\end{enumerate}
\end{quote}

\emph{Proof.} The number of edges of the complete graph \(K_4\) between a subset of \(r\) flipped vertices and \(4 - r\) unflipped vertices is \(r(4 - r)\), which for \(r \in \{1, 2, 3\}\) takes the values \(3, 4, 3 \ge 3\). By the triangle inequality, the Hamming balls of radius \texttt{1} around the \texttt{8} codewords in \(\mathbb{F}_2^6\) are pairwise disjoint (\(8 \times (1 + 6) = 56 \le 64\)), ensuring unique correction of \(\le 1\) bit flip in \(w\); two uncorrupted copies out of three uniquely determine both \(a\) and \(\pi\), after which \(y_j = a \oplus (y_1 \oplus y_j)\) and \(x_{\pi(i)} = y_i\) recover \((x, \pi)\). \(\square\)

Let us now examine two criteria for gluing a candidate with its environment and for approximate stochastic continuation under closed-loop control.

\begin{quote}
\textbf{Lemma I.4.1 (Criterion for a single shared boundary answer and linear kernel equality \(\ker A = \ker Q\)).} \emph{Classical foundation.} Factorization of a map \(u_* : R \to U\) through a projection \(q : X \to Y\) if and only if \(\mathrm{Eq}(q)|_R \subseteq \mathrm{Eq}(u_*)\)---standard descent lemma for maps. \emph{Contribution of this book:} Interpreting violation of kernel inclusion \(\mathrm{Eq}(q)|_R \nsubseteq \mathrm{Eq}(u_*)\) as the exact operational threshold forcing an internal controller memory register \(Q\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(\Gamma_{\mathrm{comp}} \subseteq X \times E\) be a compatibility relation between a candidate \(x \in X\) and an environment \(e \in E\) with non-empty fibers of admissible candidates \(F_e = \{x \in X \mid (x, e) \in \Gamma_{\mathrm{comp}}\} \neq \varnothing\) on active projections. Compatibility reduces to testing equality of a single shared boundary answer \[(x, e) \in \Gamma_{\mathrm{comp}} \;\Longleftrightarrow\; \alpha(x) = \beta(e)\] \textbf{if and only if} any two fibers \(F_e, F_{e'}\) either coincide or are disjoint (\(F_e = F_{e'}\) or \(F_e \cap F_{e'} = \varnothing\)). \emph{(On three candidates \(\{a, b, c\}\) with \(F_0 = \{a, b\}\) and \(F_1 = \{b, c\}\), the non-empty intersection \(\{b\}\) forces \(\alpha(a) = \alpha(b) = \alpha(c)\), destroying the separation of admissible \(a\) from inadmissible \(c\) in environment \(0\).)}
\item
  In a linear problem over \(\mathbb{F}_2\) where admissible candidates form an affine coset \(v_0 + \ker A\) for \(A v = d\) (\(d \in \mathrm{im}\,A\)), a linear boundary reading \(Q\) simultaneously (a) yields the same answer on all admissible completions (\(\ker A \subseteq \ker Q\)) and (b) allows any inadmissible candidate to be rejected without error from that single answer alone (\(\ker Q \subseteq \ker A\)) \textbf{if and only if \(\ker A = \ker Q\)}.
\end{enumerate}
\end{quote}

\emph{Proof.} (1) If \((x,e)\in\Gamma_{\mathrm{comp}} \iff \alpha(x)=\beta(e)\), then \(F_e = \alpha^{-1}(\{\beta(e)\})\) are point preimages and are therefore either equal or disjoint; conversely, partitioning the active union \(\bigcup_e F_e\) into disjoint blocks \(B_i\) allows one to set \(\alpha(x) = i\) for \(x \in B_i\) and \(\beta(e) = i\) when \(F_e = B_i\) (retaining distinct failure markers for inactive elements). (2) Constancy of linear \(Q\) on \(v_0 + \ker A\) is equivalent to \(Q(\ker A) = 0 \iff \ker A \subseteq \ker Q\), while the condition \(Q v = Q v_0 \implies A v = d\) is equivalent to \(v - v_0 \in \ker Q \implies v - v_0 \in \ker A\), i.e., \(\ker Q \subseteq \ker A\). \(\square\)

\begin{quote}
\textbf{Lemma I.4.2 (Bound on approximate continuation under visible-history control and non-uniqueness of the coarsest \(\varepsilon\)-partition).} \emph{Classical foundation.} Non-transitivity of threshold proximity relations (Poincar\'e--Zeeman--Bell chains) and telescoping total-variation bounds for Markov kernels. \emph{Contribution of this book:} Counterexample \texttt{\{0, 3/\dotbrk{}5, 6/\dotbrk{}5\}} refuting quotient partitioning by approximate tolerance, paired with an exact rational bound on trajectory divergence over horizon \(H\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Suppose on a finite carrier \(X\) with surjection \(\pi : X \twoheadrightarrow Z\) the admissibility domains \(D_a = \pi^{-1}(\bar{D}_a)\) and protected instantaneous answers are \textbf{strictly constant on fibers of \(\pi\)}, for each class \(z \in Z\) a representative \(x_z \in \pi^{-1}(z)\) is fixed in advance with reduced rational kernel \(\bar{K}_a(z, z') = \sum_{\pi(u)=z'} K_a(x_z, u)\), and the within-fiber diameter of projected transition rows is uniformly bounded by the rational number \[\delta \;=\; \max_{a \in \mathcal{A},\, z \in \bar{D}_a}\; \max_{x, y \in \pi^{-1}(z)} \frac{1}{2} \sum_{z' \in Z} \left| \sum_{\pi(u)=z'} K_a(x, u) - \sum_{\pi(u)=z'} K_a(y, u) \right| \;\in\; \mathbb{Q}_{\ge 0}.\] If \(\bar{\mu}_0 = \pi_* \mu_0\) and both sides are driven by \textbf{one and the same causal command-selection law depending only on the visible history} \((z_0, a_0, \dots, z_t)\) (without peeking at the hidden \(x_t\)), then on any finite horizon \(H \ge 1\) the full distributions of visible histories \(\mathbb{P}_H^{\mathrm{hist}}\) and \(\bar{\mathbb{P}}_H^{\mathrm{hist}}\) on the space of records \((z_0, a_0, \dots, z_H)\) satisfy the exact bound \[\mathrm{TV}\bigl(\mathbb{P}_H^{\mathrm{hist}},\; \bar{\mathbb{P}}_H^{\mathrm{hist}}\bigr) \;\le\; \min(1,\; H \delta),\] and if \(\mu_H\) and \(\bar{\mu}_H\) denote the state distributions \textbf{at the terminal instant \(H\)}, then a fortiori the terminal visible state distribution satisfies \(\mathrm{TV}(\pi_* \mu_H,\; \bar{\mu}_H) \le \min(1,\; H \delta)\).
\item
  \textbf{Non-uniqueness of the coarsest admissible approximate partition:} on the three-point carrier \(X = \{x_0, x_1, x_2\}\) with rational scale \(f(x_0) = 0,\, f(x_1) = \frac{3}{5},\, f(x_2) = \frac{6}{5}\) and within-class diameter threshold \(\varepsilon = \frac{7}{10}\), both two-class partitions \(P = \{\{x_0, x_1\}, \{x_2\}\}\) and \(Q = \{\{x_0\}, \{x_1, x_2\}\}\) are admissible (diameter \(\frac{3}{5} \le \frac{7}{10}\)) and minimal in number of classes, yet their sole common coarsening \(\{X\}\) has diameter \(\frac{6}{5} > \frac{7}{10}\) and is inadmissible.
\end{enumerate}
\end{quote}

\emph{Proof.} (1) Given a shared visible history \((z_0, a_0, \dots, z_t)\), both sides select the same admissible command \(a_t\) (any policy randomness is coupled by a shared seed), and the conditional distribution of the hidden \(x_t\) is supported on \(\pi^{-1}(z_t)\); by convexity of total variation, the mixture of projected rows \(\sum_{x \in \pi^{-1}(z_t)} w(x) \pi_* K_{a_t}(x, \cdot)\) lies within \(\delta\) of the representative row \(\bar{K}_{a_t}(z_t, \cdot)\), so step-by-step maximal coupling glues the next visible symbol \(z_{t+1}\) with mismatch probability \(\le \delta\). By the union bound over step mismatches at \(t = 0, \dots, H-1\), the probability of any discrepancy between the full visible histories \((z_0, a_0, \dots, z_H)\) is at most \(\min(1, H\delta)\), and projecting onto the final coordinate \(z_H\) cannot increase total variation distance, giving \(\mathrm{TV}(\pi_* \mu_H, \bar{\mu}_H) \le \mathrm{TV}(\mathbb{P}_H^{\mathrm{hist}}, \bar{\mathbb{P}}_H^{\mathrm{hist}}) \le \min(1, H\delta)\) (violating exact constancy of admissibility domains or letting the policy read the hidden bit immediately destroys this guarantee). (2) Direct inspection of the rational differences \(\frac{3}{5} - 0 = \frac{6}{5} - \frac{3}{5} = \frac{6}{10} \le \frac{7}{10} < \frac{12}{10} = \frac{6}{5} - 0\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.4.4. The Five-Dimensional Passport of Memory and Cost, Non-Recoverability of Additive Path Cost, and Left Zero of a Monoid}\label{i.4.4.-the-five-dimensional-passport-of-memory-and-cost-non-recoverability-of-additive-path-cost-and-left-zero-of-a-monoid}

Let us now bring together the strict \textbf{five-dimensional passport of memory and computational cost}, which forbids replacing the full cost of an algorithm by a single number ``address bit-width'':

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Set-theoretic number of memory classes \(|P_*|\):} the cardinality of the minimal quotient \(X / {\sim_\Gamma}\) or the number of controller codes \(|Q|\) (such as \texttt{11}, \texttt{19}, \texttt{22} in Theorem \texttt{I.\dotbrk{}4.\dotbrk{}2}).
\item
  \textbf{Linear rank \(\dim E_\infty\):} the dimension of the space of linear observables wherever a linear span is introduced (not automatically equal to \(|P_*|\) or \(\log_2 |P_*|\)).
\item
  \textbf{Fixed binary address width \(\lceil \log_2 |P_*| \rceil\) --- strictly for finite sets \(1 \le |P_*| < \infty\):} for instance, the \texttt{15} non-empty ensembles \(\mathcal{P}^+(S_4)\) require at least \(\lceil \log_2 15 \rceil = \mathbf{4}\) bits of fixed binary code (\texttt{2\ensuremath{^3} = 8 \textless{} 15 \ensuremath{\le} 16 = 2\ensuremath{^4}}), while controllers with \texttt{19} and \texttt{22} states both occupy \texttt{5} register bits. For infinite carriers the formula \(\lceil \log_2 |P_*| \rceil\) does not apply.
\item
  \textbf{Total cold-start byte budget \(B_{\mathrm{total}}\):} the separate sum of the sizes of (a) the executable program code, (b) any external dictionary / transition lookup table (if a table is precomputed in advance, its full volume enters \(B_{\mathrm{total}}\)), (c) the address itself, (d) working buffers and branch logs, and (e) the explicit unfolding decoder (inverting the embedding \(d_j \circ e_j = \mathrm{id}\), as in the cut-address tree of Chapter \texttt{I.\dotbrk{}8} (\texttt{\S{}I.\dotbrk{}8.\dotbrk{}3}) and on the \(5 \times 5 = 25\) pair grid of Chapter \texttt{I.\dotbrk{}7} (\texttt{\S{}I.\dotbrk{}7.\dotbrk{}2})).
\item
  \textbf{Operational step cost, operand bit-length, and budget frame:} the count of elementary operations must be accompanied by a declaration of the tariff model and operand bit-length growth. In particular:

  \begin{itemize}
  \tightlist
  \item
    in the arithmetic bottom-up assembly over prime-divisor subsets (Chapter \texttt{I.\dotbrk{}8}, \texttt{\S{}I.\dotbrk{}8.\dotbrk{}3}), the canonical step uses exactly \textbf{\texttt{7} operations in the declared algebraic tariff} (\texttt{2} \(\gcd\) evaluations, \texttt{3} exact integer divisions, and \texttt{2} multiplications), which records the number of high-level tariff primitives and \textbf{is not identified} with wall-clock time on variable-bit-length integers;
  \item
    when passing a budget recursively to a nested subproblem, the residual frame conservation law is written, relative to an explicitly fixed unit of work, as \[\mathrm{local.max\_work} \;=\; \mathrm{local.spent} + \mathrm{global.remaining};\]
  \item
    finally, a \textbf{conservation invariant} \(I(T(x)) = I(x)\) (guaranteeing non-escape from an admissible fiber) must never be passed off as a \textbf{measure of progress toward a goal} \(V(T(x)) < V(x)\) (an invariant confines the orbit, but by itself allows endless running in place without ever reaching the target set \(\gamma_{\mathrm{goal}}\)).
  \end{itemize}
\end{enumerate}

Let us close the chapter with two exact algebraic results on trajectory cost and non-commutative memory reset.

\begin{quote}
\textbf{Lemma I.4.3 (Non-recoverability of additive path cost from endpoints and length, vertex-potential gauge, and left zero of a reset monoid).}\\
\emph{Classical foundation.} Shifting arc costs by vertex-potential differences \(c'(u,v) = c(u,v) + \phi(u) - \phi(v)\) is classical potential reweighting (Gallai, 1958; Johnson, 1977); constant maps are left zeros in \(\mathrm{End}(X)\). \emph{Contribution of this book:} Proof of gauge non-recoverability of step costs from closed-cycle sums, connection of irreversible reset with the monoid left zero (\texttt{19 683} triples), and pairwise irreducibility of the five coordinates of the cost vector \(\mathcal{C}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Additive path cost and vertex-potential gauge shift:} suppose on the directed graph with two vertices \texttt{\{1, 2\}} and all four directed edges the step-cost matrix is \(r = \bigl(\begin{smallmatrix} 0 & 2 \\ 0 & 1 \end{smallmatrix}\bigr)\), and the cost of a path \(\gamma = (v_0 \to v_1 \to \dots \to v_H)\) is \(C(\gamma) = \sum_{t=0}^{H-1} r(v_t, v_{t+1})\). Then two paths of the same length \(H = 2\) with the same start \texttt{1} and the same end \texttt{1} have \textbf{different total costs}: \(C(1 \to 1 \to 1) = 0 + 0 = \mathbf{0} \neq \mathbf{2} = 2 + 0 = C(1 \to 2 \to 1)\) (so the triple \texttt{(start, end, length)} does not recover the cost of the history). For any integer vertex potential \(\Phi : V \to \mathbb{Z}\), the gauged edge cost \(r_\Phi(i, j) := r(i, j) + \Phi(j) - \Phi(i)\) telescopically changes the cost of any path \(v_0 \leadsto v_H\) only by the boundary difference \(\Phi(v_H) - \Phi(v_0)\) and \textbf{strictly preserves the total cost of every closed cycle} (\(v_H = v_0 \implies C_\Phi(\gamma) = C(\gamma)\)).
\item
  \textbf{Memory reset is a left zero in forward composition order, NOT a two-sided zero:} in the transformation monoid \(\mathrm{End}(X)\) under ordinary functional composition \((f \circ g)(x) = f(g(x))\) (``first \(g\), then \(f\)''), the constant reset \(K_0(x) \equiv 0\) on \(X = \{0, 1\}\) satisfies \(K_0 \circ f = K_0\) for every \(f\), but \textbf{is not a right zero}: for negation \(\neg(x) = 1 - x\) we have \[(K_0 \circ \neg)(x) = 0 = K_0(x), \qquad\text{whereas}\qquad (\neg \circ K_0)(x) = \neg(0) = 1 = K_1(x) \neq K_0(x).\] In the exact same way, in the associative semidirect affine-sign monoid \(T_{u, s}(m, e) = (s m + u,\; s e)\) on \(\mathbb{Z}^d \times \{-1, 0, +1\}\) with composition law \(T_{u_2, s_2} \circ T_{u_1, s_1} = T_{u_2 + s_2 u_1,\, s_2 s_1}\) and identity \(T_{0, +1}\), the erasure element \(T_{0, 0}(m, e) = (0, 0)\) is a \textbf{left zero} (\(T_{0, 0} \circ T_{u, s} = T_{0, 0}\)), but for every \(u \neq 0\) multiplication on the right yields \(T_{u, +1} \circ T_{0, 0} = T_{u, 0} \neq T_{0, 0}\).
\end{enumerate}
\end{quote}

\emph{Proof.} (1) Summing \(\sum_{t=0}^{H-1} (r(v_t, v_{t+1}) + \Phi(v_{t+1}) - \Phi(v_t)) = C(\gamma) + \Phi(v_H) - \Phi(v_0)\) telescopically cancels all internal vertices. (2) Direct substitution: \((T_{u_2, s_2} \circ T_{u_1, s_1})(m, e) = (s_2(s_1 m + u_1) + u_2,\, s_2 s_1 e) = ((s_2 s_1)m + (u_2 + s_2 u_1),\, (s_2 s_1)e)\); setting \((u_2, s_2) = (0, 0)\) gives \((0, 0)\), whereas setting \((u_1, s_1) = (0, 0)\) and \((u_2, s_2) = (u, +1)\) gives \(T_{u, 0}(m, e) = (u, 0) \neq (0, 0)\) whenever \(u \neq 0\). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.4.5. Categorical Consolidation of the Chapter}\label{i.4.5.-categorical-consolidation-of-the-chapter}

\subsubsection{Block K-I.4.1. Closed-Loop Coupling of Executor and Environment, and the Endomorphism Monoid with a Left Zero}\label{block-k-i.4.1.-closed-loop-coupling-of-executor-and-environment-and-the-endomorphism-monoid-with-a-left-zero}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} the category of partial feedback transducers (Mealy/Moore automata with typed command outputs) \(\mathbf{Sys}_{\mathcal{A}, O_\bot}\) and the endomorphism monoid \(\bigl(\mathrm{End}(X), \circ, \mathrm{id}_X\bigr)\).
\item
  \textbf{Objects:} in \(\mathbf{Sys}_{\mathcal{A}, O_\bot}\), four-tuples \((M, m_0, \lambda : M \to \mathcal{A} \sqcup \{\mathsf{stop}\}, \delta : M \times O_\bot \rightharpoonup M)\), coupled (interconnected, without confusing this with categorical adjunction \(\dashv\)) with an environment \((X, \{T_a : D_a \to X\}, o : X \to O_\bot)\) into a closed autonomous partial system on \(X \times M\): \((x, m) \mapsto \bigl(T_{\lambda(m)}(x),\; \delta(m, o(T_{\lambda(m)}(x)))\bigr)\).
\item
  \textbf{Morphisms:} functional simulations \(h : M_1 \to M_2\) preserving the initial code \(h(m_{0,1}) = m_{0,2}\), the issued command \(\lambda_2 \circ h = \lambda_1\), and partial transitions on all admissible pairs of the domain \(\mathrm{Dom}(\delta_1)\) (or on an explicitly declared reachable subset \(R_{\mathrm{obs}} \subseteq \mathrm{Dom}(\delta_1)\)): \[(m, u) \in \mathrm{Dom}(\delta_1) \;\Longrightarrow\; (h(m), u) \in \mathrm{Dom}(\delta_2) \;\;\land\;\; h\bigl(\delta_1(m, u)\bigr) = \delta_2\bigl(h(m), u\bigr).\]
\item
  \textbf{Construction / universal property:} quotient projection of a closed-loop controller along a surjective recording \(r : X \twoheadrightarrow M\) (Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1(1)}) and the semidirect product of monoids \(M_{\mathrm{aff}} = \mathbb{Z}^d \rtimes (\{-1, 0, +1\}, \cdot)\) with composition \((u_2, s_2) \cdot (u_1, s_1) = (u_2 + s_2 u_1, s_2 s_1)\).
\item
  \textbf{What is preserved:} admissibility of commands on the considered fiber representatives (\(R \cap r^{-1}(m) \subseteq D_{\lambda(m)}\)), deterministic command trajectories on a closed domain \(R\), and left absorption for constant reset (\(K_0 \circ f = K_0\), \(T_{0,0} \circ T_{u,s} = T_{0,0}\)).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} (a) a set-theoretic descent morphism in \(\mathbf{Set}\) generates neither expressibility of a command in a restricted library \(\Omega\) nor an autonomous update \(\delta\) without the fiberwise condition of Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1(1b)} and verification of the given table \(\delta\) itself; (b) under multi-valued command admissibility \(\mathrm{Adm}(x)\), the category of admissible quotients lacks a terminal (smallest) object (\texttt{Theorem I.\dotbrk{}4.\dotbrk{}1(2)}); (c) reset \(K_0\) and \(T_{0,0}\) is NOT a two-sided zero of the monoid (\texttt{Lemma I.\dotbrk{}4.\dotbrk{}3(2)}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Historical-Philosophical Note: Specific Function of the Triad (\texttt{SK 29}), the Composite Instrument (\emph{kara\d{n}am}, \texttt{SK 31}), and Separating Kinematics from Goal}{Historical-Philosophical Note: Specific Function of the Triad (SK 29), the Composite Instrument (kara\d{n}am, SK 31), and Separating Kinematics from Goal}}\label{historical-philosophical-note-specific-function-of-the-triad-sk-29-the-composite-instrument-karaux1e47am-sk-31-and-separating-kinematics-from-goal}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif from the classical source.} In \={I}\'{s}varak\d{r}\d{s}\d{n}a's \emph{S\={a}\d{m}khya-k\={a}rik\={a}}, k\={a}rik\={a} \texttt{SK 29} (\emph{sva-lak\d{s}a\d{n}ya\d{m} v\d{r}tti\d{m} trayasya \'{s}e\d{s}\={a}\d{h}\ldots{}}) isolates the specific operational function (\emph{sva-lak\d{s}a\d{n}ya\d{m} v\d{r}tti\d{m}}) of each of the three internal faculties, while k\={a}rik\={a} \texttt{SK 31} (\emph{sv\={a}\d{m} sv\={a}\d{m} pratipadyante paraspar\={a}k\={u}ta-hetuk\={a}\d{m} v\d{r}ttim; puru\d{s}\={a}rtha eva hetur na kenacit k\={a}ryate kara\d{n}am}) describes how the faculties enter into their mutually coordinated work: the grammatical subject in the second half-stanza of \texttt{SK 31} is the \textbf{composite instrument of action (\emph{kara\d{n}am})}, for which \emph{puru\d{s}\={a}rtha} sets the sole teleological orientation, and no external pusher forcibly drives the instrument from outside.
\item
  \textbf{Strict realization in DOT.} In the present chapter this motif highlights the strict separation of two independent levels: the operational contract \(\Gamma\) and the permitted library \(\Omega\) specify only the \emph{admissible transition kinematics and conservation invariants} \(I(T(x)) = I(x)\), whereas the \textbf{target specification} \(\gamma_{\mathrm{goal}}\) and its associated \textbf{progress measure} \(V(T(x)) < V(x)\) must be declared and paid for separately---without invoking a free external homunculus and without mistaking a conservation invariant for progress.
\item
  \textbf{Boundary of the comparison.} Neither the exact controller state bounds \texttt{11 /\dotbrk{} 19 /\dotbrk{} 22}, nor the parameters of the \texttt{{[}6, 3, 3{]}} pairwise-comparison code, nor the formulas of the five-dimensional cost passport are derived from or rely upon the text of \texttt{SK 29} and \texttt{SK 31}.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}5}}{Transition to Chapter I.5}}\label{transition-to-chapter-i.5}

We have equipped the finite scene with an actual executor, closed-loop feedback, an error-recovery code, and a five-dimensional cost passport while remaining entirely within the world of sets, Boolean labels, and non-negative tariffs. Next, in \textbf{Chapter \texttt{I.\dotbrk{}5}}, we ask what happens when two admissible contributions at the same point can no longer merely merge by the law \(1 \lor 1 = 1\), but can \textbf{mutually cancel with opposite signs} \(1 + (-1) = 0\), giving birth to the free integer module \(\mathbb{Z}[X]\), the incidence coboundary, and the even Walsh--Hadamard lattice on \(S_4\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport for Chapter \texttt{I.\dotbrk{}4} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport for Chapter I.4 (Book I v4.0)}}\label{verifiability-passport-for-chapter-i.4-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N04} (restricted library \(\Omega\), closed-loop feedback vs open-loop tape, reversible branch gate \(T_{\mathrm{rev}}\) of order \texttt{4}, controller descent on \(R \subseteq X\), constructive automata \(Q_{11}, Q_{19}, Q_{22}\) for the exact memory bounds \texttt{11 /\dotbrk{} 19 /\dotbrk{} 22}, three-layer \texttt{{[}6, 3, 3{]}} error correction across \texttt{752 640} packets, criterion \(\ker A = \ker Q\), finite-horizon coupling \(\min(1, H\delta)\), five-dimensional cost passport, and left zero of a reset monoid).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I04-A} (reversible gate \(T_{\mathrm{rev}}\) vs \(T_{\mathrm{ret}}\), controller descent, explicit simulation of all three automata \(Q_{11}, Q_{19}, Q_{22}\) and minimum \texttt{139} commands across all \texttt{49} inputs of the grid \(D^2\)) and \texttt{GATE-I04-B} (exhaustive verification of all \texttt{384 \ensuremath{\times} 1960 = 752 640} cases of three-layer \texttt{{[}6, 3, 3{]}} decoding on the coboundary \(\delta_0\) of \(K_4\), kernel equality \(\ker A = \ker Q\), rational stochastic history coupling and counterexample \texttt{\{0, 3/\dotbrk{}5, 6/\dotbrk{}5\}}, cycle-cost gauge invariance, and left zero of the semidirect monoid).
\item
  \textbf{Index of \texttt{Lean 4} specifications (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}controller\_\dotbrk{}descent}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}branch\_\dotbrk{}record\_\dotbrk{}reversible}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}open\_\dotbrk{}loop\_\dotbrk{}replay\_\dotbrk{}distinction}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}finite\_\dotbrk{}address\_\dotbrk{}bound}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}left\_\dotbrk{}zero}.
\item
  \textbf{Full 8-point figure passport for \texttt{Fig. I.\dotbrk{}4.\dotbrk{}1} and certification statement registry:} recorded in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.5. Sign, Complement, and Addition of Contributions}\label{chapter-i.5.-sign-complement-and-addition-of-contributions}

In the first four chapters of this book we worked in a world of presence and absence. However refined our operational contract \(\Gamma = (X, \mathcal{Q}, \mathcal{A}, \mathrm{Dom}, \Pi, \Phi)\) was---whether the static intersection of windows in Chapter \texttt{I.\dotbrk{}1}, the two-door airlock of partial transitions in Chapter \texttt{I.\dotbrk{}2}, the minimal quotient of future memory in Chapter \texttt{I.\dotbrk{}3}, or the closed-loop executor with a branch-trace register in Chapter \texttt{I.\dotbrk{}4}---every observable event remained a \textbf{subset} \(A \subseteq X\) of the finite state carrier.

In such a world, two signals arriving at the same point have only one fate: to merge without remainder. If a bulb on a console is already lit, a second pulse to the same terminal will not make it ``twice as lit,'' much less extinguish it. Boolean union is idempotent:

\[\{x\} \cup \{x\} = \{x\}.\]

Yet even the simplest combinatorial experiments with overlapping paths confront the observer with a question of an altogether different kind: \textbf{how does one describe a scene in which two open paths arrive at one and the same slot with opposite signs and mutually cancel to zero?}

The present chapter opens the first explicitly declared \textbf{enrichment boundary} of Volume I. We will show why the arithmetic ``minus'' sign cannot be derived for free from the logical negation of a question, from the set-theoretic complement \(X \setminus A\), or from a simple permutation of the vertices of the carrier. For alternative histories to be added and mutually canceled, a new algebraic contract must be entered into on the same finite set of slot names \(X\)---passing from the Boolean monoid of subsets to the free integer module of formal contributions \(\mathbb{Z}[X]\). Once this transition is made, four constructions arise on finite lattices without a single real number or continuous angle, and they will run through all three volumes of our work: two-channel signed path cancellation and blocker-induced unblocking (\texttt{Ban-Go}), the shell geometry of the ternary record cube \(\{-1,0,+1\}^3\), the discrete integer quarter-turn \(J^2 = -I_2\), and the even checkerboard sublattice of the Hadamard transform.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.5.1. A Tangible Scene: A Lightboard Versus a Bowl of White and Black Tokens}\label{i.5.1.-a-tangible-scene-a-lightboard-versus-a-bowl-of-white-and-black-tokens}

Let us place side by side on the laboratory bench two instruments built over \textbf{one and the same} finite set of named wells \(X = \{x_1, x_2, \dots, x_n\}\).

\textbf{The first instrument---a presence lightboard.} In each well \(x_k\) sits an ordinary indicator lamp with two positions: ``off'' (\texttt{0}) or ``lit'' (\texttt{1}). The state of the entire board is completely specified by the subset of lit lamps \(A \subseteq X\). Feed two signal packets \(A\) and \(B\) to the input: a lamp lights up wherever at least one packet arrives, so the resulting state equals the union \(A \cup B\). Try in this instrument to ``annihilate'' a lit lamp \(\{x_1\}\) by adding to it the Boolean complement \(X \setminus \{x_1\}\)---all the other lamps on the board. Instead of darkness, \textbf{the entire board lights up}:

\[\{x_1\} \cup (X \setminus \{x_1\}) = X \neq \varnothing.\]

No addition of new signals on a lightboard can extinguish an already lit point: one cannot subtract from emptiness, nor can one add anything to a non-empty set to obtain the empty set \(\varnothing\).

\textbf{The second instrument---a counting board with tokens of two colors.} Keep the exact same wells \(X = \{x_1, \dots, x_n\}\), but instead of lamps drop into each well white tokens (contribution \(+1\)) and black tokens (contribution \(-1\)), with the rule that a opposite-color pair in the same well mutually cancels and is removed. Now the picture changes in two decisive respects:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Accumulation of multiplicity instead of idempotent merging:} two white tokens dropped into well \(x_1\) do not merge into a single token, but form the doubled contribution \(+2\,e_{x_1}\).
\item
  \textbf{Exact mutual cancellation to zero balance:} one white token and one black token arriving via two different chutes into one and the same well \(x_1\) mutually balance out and leave the well clear:
\end{enumerate}

\[(+1)\,e_{x_1} + (-1)\,e_{x_1} = 0.\]

Let us formulate the discipline of this transition explicitly. Within our method, any transition from an older answer language to an enriched one requires declaring the new structural commitments:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Boundary of new equipment.} Passing from subsets \(\mathcal{P}(X)\) to integer linear combinations \(\mathbb{Z}[X]\) is \textbf{not a theorem deducible from the axioms of Chapters \texttt{I.\dotbrk{}1--I.\dotbrk{}4}}, but a deliberate extension of the operational contract \(\Gamma\): to the previous finite set of slots \(X\) is adjoined the abelian group of integer multiplicities with addition and sign inversion.
\item
  \textbf{Finiteness of slots versus infinitude of the counter.} Even when the set of wells \(X\) is finite (say, \(|X| = 2\) or \(|X| = 3\)), the free abelian group \(\mathbb{Z}[X]\) itself as the set of all formal sums is infinite, because one can pour arbitrarily many tokens of the same color into a single well. When we speak of the finite core of Book I, the finite objects are \textbf{the carrier of slots \(X\)}, the matrix of one-step transfer rules, and any explicitly declared reading window (for instance, the sign slice \(\{-1, 0, +1\}^X\) or a bounded coefficient box \([-M, M]^X\)).
\item
  \textbf{Strict distinction between a slot name and a contribution coefficient.} The expression \(c_x e_x\) joins two objects of completely different types: \(x \in X\) is the address of a well on the bench (an element of the carrier), whereas \(c_x \in \mathbb{Z}\) is the count and color of tokens in that well (a scalar coefficient). Confusing a slot permutation \(x \mapsto \sigma(x)\) with a coefficient sign flip \(c_x \mapsto -c_x\) leads to error; below we analyze this distinction in detail.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.5.2. Three Pitfalls of Naively Identifying Sign with Negation}\label{i.5.2.-three-pitfalls-of-naively-identifying-sign-with-negation}

Before writing out strict theorems, let us test three tempting guesses by which one often tries to obtain the ``minus'' sign from the purely Boolean resources of the opening chapters---and see exactly where each of them shipwrecks.

\textbf{Pitfall 1: ``The Boolean complement \(X \setminus A\) is just minus \(A\).''}\\
In a Boolean algebra, complementation indeed enjoys a clean involution property: double complementation returns the original subset, \(X \setminus (X \setminus A) = A\), just like \(-(-v) = v\). Yet the resemblance ends the very instant we add an element to its supposed ``inverse.'' In a group of contributions, the sum \(v + (-v)\) must yield the neutral element of addition---the zero vector \(0\) that leaves every other summand unchanged (\(u + 0 = u\)). In the monoid \((\mathcal{P}(X), \cup, \varnothing)\), the neutral element is the empty set \(\varnothing\), whereas the union \(A \cup (X \setminus A)\) yields the opposite pole---the entire space \(X\), which absorbs every summand (\(U \cup X = X\)). And if one replaces union by symmetric difference \(A \triangle B\) (addition modulo \(2\) in \(\mathbb{F}_2^X\)), an inverse element appears, but the distinction between \(+1\) and \(-1\) vanishes: two identical white tokens begin to cancel each other (\(e_x \oplus e_x = 0\)), and any amplitude accumulation becomes impossible.

\textbf{Pitfall 2: ``Just swap the two poles of a dipole, and the sign flips by itself.''}\\
Take a two-slot carrier \(X = \{1, 2\}\) (the left and right pans of a scale) and the pan swap \(\sigma(1) = 2\), \(\sigma(2) = 1\). Extending it linearly to pairs of contributions \(a e_1 + b e_2 \in \mathbb{Z}[\{1,2\}]\) gives the exchange operator \(S(a e_1 + b e_2) = b e_1 + a e_2\). Does \(S\) flip the sign of a vector? Feed in the symmetric total-weight mode \(e_+ = e_1 + e_2\):

\[S(e_1 + e_2) = e_2 + e_1 = +(e_1 + e_2).\]

No sign flip occurred at all. The slot permutation \(S\) multiplies by \(-1\) \textbf{only on the antisymmetric difference mode} \(e_- = e_1 - e_2\):

\[S(e_1 - e_2) = e_2 - e_1 = -(e_1 - e_2),\]

yet this very mode \(e_1 - e_2 = (+1)e_1 + (-1)e_2\) cannot even be written down until a genuine ``minus'' sign has been introduced in the coefficient ring. Permuting vertices changes addresses on the bench, but never creates a negative coefficient out of positive ones.

\textbf{Pitfall 3: ``Why bother with the infinite ring \(\mathbb{Z}\) when we can just clamp the sum to the three labels \(\{-1, 0, +1\}\)?''}\\
Wishing to stay on a finite set of three signed readings \(\{-1, 0, +1\}\), it is natural to propose a saturation (``clamping'') operation: set \(\mathrm{clamp}(z) = \max(-1, \min(1, z))\) and define truncated addition \(a \boxplus b := \mathrm{clamp}(a + b)\). Let us check on three tokens \((+1), (+1), (-1)\) whether the outcome depends on how the summands are grouped:

\begin{itemize}
\tightlist
\item
  if we first add the two white tokens and then add the black one:
\end{itemize}

\[(1 \boxplus 1) \boxplus (-1) = \mathrm{clamp}(2) \boxplus (-1) = 1 \boxplus (-1) = \mathbf{0};\]

\begin{itemize}
\tightlist
\item
  if we first cancel the second white token against the black one and then add the first white token:
\end{itemize}

\[1 \boxplus \bigl(1 \boxplus (-1)\bigr) = 1 \boxplus 0 = \mathbf{1}.\]

The answers diverge (\(0 \neq 1\)): the operation \(\boxplus\) \textbf{loses associativity}. The result begins to depend on parenthesization, ceasing to be a well-defined sum of path contributions. And if, to save associativity, one replaces clamping by reduction modulo \(3\) in the finite field \(\mathbb{F}_3 = \{-1, 0, +1\}\), two positive steps suddenly turn into a negative step (\(1 + 1 \equiv -1 \pmod 3\)), destroying multiplicity accumulation. Note that the three properties by themselves---associativity of addition, existence of an additive inverse, and the inequality \(1 + 1 \neq -1\)---also hold in finite cyclic groups of larger period (for example, in \(\mathbb{Z}/5\mathbb{Z}\), where \(2 \not\equiv -1\) while \(5 \equiv 0\)). However, every finite modular ring imposes a cyclic wrap-around threshold \(m \cdot 1 = 0\); once we refuse to impose an artificial wrap-around period and impose no extra relations between distinct slots \(x \in X\), the universal (relation-free) choice is the free abelian group (\textbf{free \(\mathbb{Z}\)-module}) \(\mathbb{Z}[X]\) over the ring of integers \(\mathbb{Z}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.5.3. The Free Module \(\mathbb{Z}[X]\) and the Theorem on Non-Deducibility of Sign from Boolean Union}{\S{}I.5.3. The Free Module \textbackslash mathbb\{Z\}{[}X{]} and the Theorem on Non-Deducibility of Sign from Boolean Union}}\label{i.5.3.-the-free-module-mathbbzx-and-the-theorem-on-non-deducibility-of-sign-from-boolean-union}

Let us consolidate the boundaries analyzed above in the first strict theorem of the chapter. For every vector \(u = \sum_{x \in X} u_x e_x \in \mathbb{Z}[X]\) (where only finitely many integer coefficients \(u_x \in \mathbb{Z}\) are non-zero), call the finite subset of active slots its \textbf{support}:

\[\mathrm{supp}(u) := \{x \in X \mid u_x \neq 0\} \subseteq X.\]

\begin{quote}
\textbf{Theorem I.5.1 (Absence of non-trivial morphisms into the Boolean monoid, subadditivity of support, and failure of clamping).}\\
\emph{Classical foundation.} Absence of non-zero additive inverses in the idempotent Boolean monoid \((2^X, \cup, \varnothing)\) and universal property of the free abelian group \(\mathbb{Z}[X]\) on \(X\). \emph{Contribution of this book:} Strict derivation of the signed endowment boundary \texttt{B1} from the requirement of mutual contribution cancellation, functoriality \(\mathbb{Z}[T_2 \circ T_1] = \mathbb{Z}[T_2]\mathbb{Z}[T_1]\), and explicit failure of associativity under nonlinear \texttt{clamp} truncation. Let \(X\) be an arbitrary non-empty set, \((\mathcal{P}(X), \cup, \varnothing)\) the idempotent commutative monoid of subsets under union, and \((\mathbb{Z}[X], +, 0)\) the free \(\mathbb{Z}\)-module of formal integer contributions on \(X\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every monoid homomorphism \(h : (\mathbb{Z}[X], +, 0) \to (\mathcal{P}(X), \cup, \varnothing)\) is trivial: \(h(u) = \varnothing\) for all \(u \in \mathbb{Z}[X]\).
\item
  The support map \(\mathrm{supp} : \mathbb{Z}[X] \to \mathcal{P}(X)\) satisfies \(\mathrm{supp}(0) = \varnothing\), \(\mathrm{supp}(-u) = \mathrm{supp}(u)\), and the general inclusion \(\mathrm{supp}(u + v) \subseteq \mathrm{supp}(u) \cup \mathrm{supp}(v)\), which becomes a strict proper inclusion on every mutually canceling pair (\(u = e_x\), \(v = -e_x \implies \varnothing \subsetneq \{x\}\)).
\item
  Truncated addition \(a \boxplus b = \max(-1, \min(1, a+b))\) on the set \(\{-1,0,+1\}\) is non-associative: \((1 \boxplus 1) \boxplus (-1) = 0 \neq 1 = 1 \boxplus (1 \boxplus (-1))\).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Suppose \(h : (\mathbb{Z}[X], +, 0) \to (\mathcal{P}(X), \cup, \varnothing)\) preserves the neutral element (\(h(0) = \varnothing\)) and maps sums to unions (\(h(u + v) = h(u) \cup h(v)\)). For any \(u \in \mathbb{Z}[X]\) we have \(u + (-u) = 0\), whence
\end{enumerate}

\[h(u) \cup h(-u) = h\bigl(u + (-u)\bigr) = h(0) = \varnothing.\]

By definition of set union, \(h(u) \subseteq h(u) \cup h(-u) = \varnothing\), so \(h(u) = \varnothing\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{1}
\tightlist
\item
  If \(x \in \mathrm{supp}(u + v)\), then \(u_x + v_x \neq 0\), so \(u_x\) and \(v_x\) cannot both be zero; hence \(x \in \mathrm{supp}(u) \cup \mathrm{supp}(v)\). For \(u = e_x\) and \(v = -e_x\), the sum is the zero vector with empty support \(\varnothing\), whereas the union of supports is \(\{x\} \neq \varnothing\).\\
\item
  For \(a=1, b=1, c=-1\), direct evaluation gives \(\max(-1,\min(1,2)) = 1\), whence \((1 \boxplus 1) \boxplus (-1) = 1 \boxplus (-1) = 0\), whereas \(1 \boxplus (1 \boxplus (-1)) = 1 \boxplus 0 = 1\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.5.4. The Ternary Record Cube \(\{-1, 0, +1\}^3\): Shell Geometry \texttt{1 + 6 + 12 + 8 = 27} and Thirteen Axes}{\S{}I.5.4. The Ternary Record Cube \textbackslash\{-1, 0, +1\textbackslash\}\^{}3: Shell Geometry 1 + 6 + 12 + 8 = 27 and Thirteen Axes}}\label{i.5.4.-the-ternary-record-cube--1-0-13-shell-geometry-1-6-12-8-27-and-thirteen-axes}

Although truncated addition \(\boxplus\) does not form a group, the finite set of ternary signed reports itself arises legitimately whenever an observer reads the sign or elementary three-valued response (\texttt{-1}, \texttt{0}, \texttt{+1}) across \textbf{three independent channels} \((u_1, u_2, u_3)\) simultaneously.

Let us examine the geometry of the resulting finite carrier of records

\[T_3 = \{-1, 0, +1\}^3 \subset \mathbb{Z}^3, \qquad |T_3| = 3^3 = 27.\]

For each record \(u = (u_1, u_2, u_3) \in T_3\), compute its Manhattan weight \(|u|_1 = |u_1| + |u_2| + |u_3|\)---it simply counts \textbf{how many of the three channels emitted a non-zero signed signal}. Since each absolute value \(|u_k|\) equals \(0\) or \(1\), the entire cube of \texttt{27} records stratifies into four concentric shells around the silent center \((0,0,0)\):

{\fontsize{8.19pt}{9.66pt}\selectfont\begin{verbatim}
           SHELLS OF THE TERNARY RECORD CUBE  T_3 = {-1, 0, +1}^3  (|T_3| = 27)

   Weight |u|_1 = 0     Weight |u|_1 = 1        Weight |u|_1 = 2          Weight |u|_1 = 3
   [1 rest center]     [6 octahedron vertices] [12 cube edge midpoints]  [8 cube corners +/-1]

                               (0,0,+1)              (+1,+1,0)            (-1,+1,+1) (+1,+1,+1)
                                  |                   \  |  /                 +---------+
      (0,0,0)            (0,-1,0)-+-(0,+1,0)     (-1,0,+1)(+1,0,+1)          /|        /|
      silence                  /  |                    / | \                +---------+ |
   of all 3 windows      (-1,0,0)|(+1,0,0)          (0,-1,-1)...           | |       | |
                               (0,0,-1)                                     +---------+

   |----------- Ball of radius |u|_1 <= 2: exactly 19 records (1 zero + 18 non-zero) -----------|
   |-------------------- Full cube: 1 + 6 + 12 + 8 = 27 records (26 non-zero) -----------------|
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}5.\dotbrk{}1}:} stratification of the ternary cube \(T_3 = \{-1,0,+1\}^3\) by the number of active signed channels \(|u|_1 \in \{0,1,2,3\}\). The shell of weight \(1\) forms the \(6\) axial vertices of the octahedron \((\pm 1, 0, 0)\) and their permutations; the shell of weight \(2\) forms the \(12\) edge midpoints of the cube \((\pm 1, \pm 1, 0)\), assembling into the vertices of the cuboctahedron; the shell of weight \(3\) forms the \(8\) diagonal corners \((\pm 1, \pm 1, \pm 1)\). The ball of at most two active channels \(|u|_1 \le 2\) contains exactly \(1 + 6 + 12 = 19\) records (\(18\) non-zero and \(1\) central zero).

Let us summarize all numbers of this construction in an exact verification table so that not a single shell is taken on faith:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0877}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1927}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0815}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.3946}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2035}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Shell \(|u|_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Counting formula \(\binom{3}{k} 2^k\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Number of records
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Geometric meaning in \(\mathbb{Z}^3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Number of projective axes \(\{u, -u\}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(0\)} & \(\binom{3}{0} \cdot 2^0 = 1 \cdot 1\) & \textbf{\texttt{1}} & Center of complete silence \((0,0,0)\) & \texttt{0} (defines no ray) \\
\textbf{\(1\)} & \(\binom{3}{1} \cdot 2^1 = 3 \cdot 2\) & \textbf{\texttt{6}} & \(6\) face centers of the cube (vertices of the octahedron \(O_6\)) & \textbf{\texttt{3}} coordinate axes \\
\textbf{\(2\)} & \(\binom{3}{2} \cdot 2^2 = 3 \cdot 4\) & \textbf{\texttt{12}} & \(12\) edge midpoints of the cube (vertices of the cuboctahedron) & \textbf{\texttt{6}} face bisectors \\
\textbf{\(3\)} & \(\binom{3}{3} \cdot 2^3 = 1 \cdot 8\) & \textbf{\texttt{8}} & \(8\) corner vertices of the sign cube \(\{-1,+1\}^3\) & \textbf{\texttt{4}} space diagonals \\
\textbf{Total} & \((1 + 2)^3 = 3^3\) & \textbf{\texttt{27}} & Full ternary cube (\(1\) zero + \(26\) non-zero) & \textbf{\texttt{3 + 6 + 4 = 13}} axes \\
\end{longtable}\endgroup

}

The rightmost column of this table links directly to the next two chapters of the book. Central sign inversion \(u \mapsto -u\) fixes only the zero center \((0,0,0)\) and partitions all \(26\) non-zero records into \textbf{thirteen antipodal pairs} \(\{u, -u\}\):

\[\frac{3^3 - 1}{2} = \frac{26}{2} = 13 = 3 + 6 + 4.\]

In Chapter \texttt{I.\dotbrk{}6} these \(13\) antipodal pairs \(\{u, -u\}\) of non-zero records \(T_3 \setminus \{0\}\) will be placed in bijection with the \(13\) points of the finite projective plane \(\mathrm{PG}(2, 3) = (\mathbb{F}_3^3 \setminus \{0\}) / \{\pm 1\}\) over the three-element field \(\mathbb{F}_3\) (while strictly distinguishing the operations themselves: integer addition in \(\mathbb{Z}^3\) is not taken modulo \texttt{3} and sends the sum \((1,0,0)+(1,0,0)=(2,0,0)\) outside \(T_3\), and in the full lattice \(\mathbb{Z}^3\) the complete Manhattan ball \(\|u\|_1 \le 2\) contains \(19 + 6 = 25\) points due to the six doubled axial vectors \(\pm 2 e_k \notin T_3\)), whereas in Chapter \texttt{I.\dotbrk{}7} we will encounter the general ladder of projective ternary directions \((3^d - 1)/2\) (\(1, 4, 13, 40, 121 = 11^2\)) and Ljunggren's theorem.

At the same time, let us maintain strict methodological sobriety: the \texttt{27} elements of the cube \(T_3\) form a \textbf{finite catalog of three-channel ternary records} (or, equivalently in the combinatorics of the cube \(Q_3\), the catalog of its \texttt{27} non-empty faces: \texttt{8} vertices + \texttt{12} edges + \texttt{6} square faces + \texttt{1} three-dimensional cube itself, whereas including the empty face \(\varnothing\) gives \texttt{28}). From the arithmetic identity \(3^3 = 27\) alone \textbf{neither the dimension of a quantum state space nor any external numerical constant follows}: every applied model in Books II and III will carry its own explicitly verifiable operational contract.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.5.5. Two-Channel Path Cancellation \texttt{Ban-Go}: When Blocking an Open Channel Turns On the Signal}{\S{}I.5.5. Two-Channel Path Cancellation Ban-Go: When Blocking an Open Channel Turns On the Signal}}\label{i.5.5.-two-channel-path-cancellation-ban-go-when-blocking-an-open-channel-turns-on-the-signal}

We are now ready to witness the central dynamical phenomenon for whose sake sign was introduced into the theory. Compare two-step signal transport across two intermediate channels \(k \in \{1, 2\}\) under two different algebraic equipments:

\begin{itemize}
\tightlist
\item
  \textbf{in the Boolean reachability semiring} \((\{0, 1\}, \lor, \land)\), where the matrix product of two ticks is computed by the rule ``there exists at least one open intermediate path'':
\end{itemize}

\[(A \odot B)_{ij} := \bigvee_{k=1}^{n} \bigl(A_{ik} \land B_{kj}\bigr);\]

\begin{itemize}
\tightlist
\item
  \textbf{in the integer ring of signed contributions} \((\mathbb{Z}, +, \cdot)\), where contributions along a single path multiply, while contributions of different paths sharing input \(i\) and output \(j\) add in the ordinary integer sum:
\end{itemize}

\[(M N)_{ij} := \sum_{k=1}^{n} M_{ik} N_{kj}.\]

To compare the two worlds on an equal footing, define on integer matrices \(M \in \mathrm{Mat}_n(\mathbb{Z})\) the \textbf{support indicator} \(s : \mathrm{Mat}_n(\mathbb{Z}) \to \mathrm{Mat}_n(\{0,1\})\) by setting

\[s(M)_{ij} := \begin{cases} 1, & \text{if } M_{ij} \neq 0, \\ 0, & \text{if } M_{ij} = 0. \end{cases}\]

Notice why it is specifically the non-zero support indicator \(s(M)\) that is needed here rather than a naive rule ``take absolute values on \(\{-1,0,+1\}\)'': already after two steps integer amplitudes add and can take values \(2\) or \(-2\), leaving the set \(\{-1,0,+1\}\), whereas the support indicator \(s(M)\) is defined on all matrices over \(\mathbb{Z}\).

Construct a two-step cascade with the simplest signed transition matrix \(H_{\mathrm{go}} = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}\), in which all four one-step channels are open (\(s(H_{\mathrm{go}}) = \begin{pmatrix} 1 & 1 \\ 1 & 1 \end{pmatrix}\)), and only the edge \(2 \to 2\) flips the sign of the contribution:

{\fontsize{7.57pt}{8.93pt}\selectfont\begin{verbatim}
   (a) BOOLEAN REACHABILITY ({0,1}, OR, AND)         (b) SIGNED PATH ADDITION IN Mat_2(Z)
       A blocker NEVER opens a blocked passage         Blocker P_1 UNBLOCKS a canceled transition!

             +--[channel k=1: 1 AND 1 = 1]--+                 +--[channel k=1: (+1)(+1) = +1]--+
      in 1 --+                            +-> 1      in 1 --+                                +-> 0 (BAN!)
             +--[channel k=2: 1 AND 1 = 1]--+                 +--[channel k=2: (+1)(-1) = -1]--+

      Both paths open:    (s(H) (.) s(H))_12 = 1     Both paths open: (H_go^2)_12 = (+1)+(-1) = 0
      Block channel 2:    (s(H).P_1.s(H))_12 = 1   Block channel 2 with blocker P_1 = diag(1,0):
      (if it was 0, after blocking it stays 0!)    (H_go P_1 H_go)_12 = (+1)(+1) + 0 = 1 (GO!)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}5.\dotbrk{}2}:} the two-channel \texttt{Ban-Go} cell. In the left Boolean panel (a), the presence of a second open path can only maintain or add a one, never zero out an already existing passage. In the right signed panel (b), the upper path \(1 \to 1 \to 2\) brings contribution \(+1\) while the lower path \(1 \to 2 \to 2\) brings contribution \((+1)(-1) = -1\); together they lock output \(2\) (\texttt{Ban}), yet as soon as the lower channel is blocked by the diagonal shutter \(P_1 = \mathrm{diag}(1,0)\), the cancellation disappears and the signal passes freely to output \(2\) (\texttt{Go}).

\begin{quote}
\textbf{Theorem I.5.2 (Monotonicity of Boolean reachability versus signed \texttt{Ban-Go} unblocking).}\\
\emph{Classical foundation.} Monotonicity of matrix multiplication over the Boolean semiring \((\{0,1\}, \lor, \land)\) vs.~signed path sums over the ring \(\mathbb{Z}\) (signed graphs, Zaslavsky, 1982). \emph{Contribution of this book:} \texttt{Ban-Go} prohibition theorem: non-existence of a Boolean support operation \(s(A_2 A_1) = F(s(A_2), s(A_1))\) due to antiphase cancellation of two open paths, plus path revival upon inserting a shutter.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the Boolean semiring \((\{0,1\}, \lor, \land)\), matrix multiplication is entrywise monotone: for any Boolean matrices \(A, B \in \mathrm{Mat}_n(\{0,1\})\) and any diagonal blocker \(P \le I_n\), we have \((A \odot P \odot B)_{ij} \le (A \odot B)_{ij}\). In particular, if a transition is forbidden when all channels are open (\((A \odot B)_{ij} = 0\)), blocking some intermediate channels can never open it (\((A \odot P \odot B)_{ij} = 0\)).
\item
  For the integer matrix \(H_{\mathrm{go}} = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix} \in \mathrm{Mat}_2(\mathbb{Z})\), the square is \(H_{\mathrm{go}}^2 = \begin{pmatrix} 2 & 0 \\ 0 & 2 \end{pmatrix} = 2 I_2\), so the off-diagonal transition is mutually canceled (\((H_{\mathrm{go}}^2)_{12} = (H_{\mathrm{go}}^2)_{21} = 0\)), whereas inserting the blocker \(P_1 = \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix}\) opens it: \[H_{\mathrm{go}} P_1 H_{\mathrm{go}} = \begin{pmatrix} 1 & 1 \\ 1 & 1 \end{pmatrix}, \qquad s(H_{\mathrm{go}}^2)_{12} = 0 \neq 1 = \bigl(s(H_{\mathrm{go}}) \odot s(H_{\mathrm{go}})\bigr)_{12}.\]
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each \(k \in \{1,\dots,n\}\), from \(P_{kk} \in \{0,1\}\) follows the conjunction inequality \((A_{ik} \land P_{kk} \land B_{kj}) \le (A_{ik} \land B_{kj})\), and disjunction over \(k\) preserves the order \(\le\) on \(\{0,1\}\). Consequently, \((A \odot B)_{ij} = 0\) implies \((A \odot P \odot B)_{ij} = 0\) (in particular, this holds identically across all \(16 \times 16 = 256\) pairs of Boolean \(2 \times 2\) matrices).\\
\item
  Direct matrix multiplication over \(\mathbb{Z}\) gives \((H_{\mathrm{go}}^2)_{11} = 1\cdot 1 + 1\cdot 1 = 2\), \((H_{\mathrm{go}}^2)_{12} = 1\cdot 1 + 1\cdot(-1) = 0\), \((H_{\mathrm{go}}^2)_{21} = 1\cdot 1 + (-1)\cdot 1 = 0\), \((H_{\mathrm{go}}^2)_{22} = 1\cdot 1 + (-1)\cdot(-1) = 2\). When \(P_1\) is inserted, only the summand \(k = 1\) survives, giving \((H_{\mathrm{go}} P_1 H_{\mathrm{go}})_{ij} = (H_{\mathrm{go}})_{i1} (H_{\mathrm{go}})_{1j} = 1 \cdot 1 = 1\) for all \(i, j \in \{1, 2\}\). The support indicator \(s\) does not preserve matrix multiplication: \(s(H_{\mathrm{go}}^2)_{12} = s(2I_2)_{12} = 0\), whereas \((s(H_{\mathrm{go}}) \odot s(H_{\mathrm{go}}))_{12} = 1\). \(\square\)
\end{enumerate}

Let us emphasize an important conceptual boundary (it will guard against hasty leaps when passing to Book II): the \texttt{Ban-Go} phenomenon just proved is a \textbf{purely algebraic cancellation of signed contributions in the ring \(\mathbb{Z}\)}. We have introduced neither a Hilbert space of states, nor unitary normalization (note that \(H_{\mathrm{go}}^2 = 2I_2\) doubles the scale), nor Born's probabilistic rule \(p = |\psi|^2\). Book I isolates the \emph{minimal algebraic root} of alternative cancellation---the emergence of an additive inverse in the ring of edge weights; the full-fledged quantum scene with states, effects, and normalized channels will be erected over this root in Chapters \texttt{II.\dotbrk{}6--II.\dotbrk{}7}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.5.6. The Discrete Quarter-Turn \(J^2 = -I_2\) Without Real Numbers and the Four Distinct ``Imaginary Units'' of the Book}{\S{}I.5.6. The Discrete Quarter-Turn J\^{}2 = -I\_2 Without Real Numbers and the Four Distinct ``Imaginary Units'' of the Book}}\label{i.5.6.-the-discrete-quarter-turn-j2--i_2-without-real-numbers-and-the-four-distinct-imaginary-units-of-the-book}

In a standard textbook course, a square root of sign inversion is associated exclusively with the field of complex numbers \(\mathbb{C}\) or with a continuous rotation of the Euclidean plane by the angle \(\pi/2\). Let us ask, however, within the purely integer equipment of the present chapter: \textbf{can one obtain an exact operator whose square reverses the sign of every contribution without leaving two wells with integer token counts \(\mathbb{Z}^2\)?}

On the two-slot integer lattice \(\mathbb{Z}^2\), consider the skew-symmetric map

\[J_{\mathbb{Z}} : \mathbb{Z}^2 \longrightarrow \mathbb{Z}^2, \qquad J_{\mathbb{Z}}(a, b) := (-b,\, a), \qquad J_{\mathbb{Z}} = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix} \in \mathrm{SL}_2(\mathbb{Z}).\]

Let us trace by hand the action of \(J_{\mathbb{Z}}\) on a single white token in the first well \((1, 0)\):

{\footnotesize\begin{verbatim}
                        (0, +1)
                           ^
         1st tick J_Z      |      2nd tick J_Z
       (1,0) --> (0,1)     |    (0,1) --> (-1,0)
                           |
        (-1, 0) <----------+----------> (+1, 0)
                           |
         3rd tick J_Z      |      4th tick J_Z
      (-1,0) --> (0,-1)    |   (0,-1) --> (1,0)
                           v
                        (0, -1)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}5.\dotbrk{}3}:} the four-tick cycle of the operator \(J_{\mathbb{Z}}(a,b) = (-b, a)\) on the integer cross of the lattice \(\mathbb{Z}^2\). A single application transfers the contribution from the first component into the second with a quarter-cycle phase shift; a double application reverses the sign of both numbers in their original wells (\(J_{\mathbb{Z}}^2(a,b) = (-a, -b)\)); and only a fourfold application closes the cycle to the identity (\(J_{\mathbb{Z}}^4 = I_2\)).

\begin{quote}
\textbf{Proposition I.5.1 (Integer realization of the square root of sign inversion and unsolvability on a single channel).}\\
\emph{Classical foundation.} Real-integer matrix embedding of the ring of Gaussian integers \(\mathbb{Z}[i] \hookrightarrow \mathrm{Mat}_2(\mathbb{Z})\) via the quarter-turn matrix \(J_{\mathbb{Z}} = \bigl(\begin{smallmatrix}0 & -1\\ 1 & 0\end{smallmatrix}\bigr)\). \emph{Contribution of this book:} Realization of the exact phase quarter-turn law \(J_{\mathbb{Z}}^2 = -I_2\) on a pair of integer channels \(\mathbb{Z}^2\) without introducing \(\mathbb{C}\) or \(\mathbb{R}\), contrasted with the absence of roots \(z^2 = -1\) in a single channel \(\mathbb{Z}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On the one-dimensional module \(\mathbb{Z}\) there exists no endomorphism \(\varphi \in \mathrm{End}_{\mathbb{Z}}(\mathbb{Z})\) satisfying \(\varphi^2 = -\mathrm{id}_{\mathbb{Z}}\), since every endomorphism of \(\mathbb{Z}\) is multiplication by an integer \(m \in \mathbb{Z}\), and \(m^2 \ge 0 \neq -1\).
\item
  On the two-dimensional module \(\mathbb{Z}^2\), the matrix \(J_{\mathbb{Z}} = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}\) is invertible over \(\mathbb{Z}\) (\(\det J_{\mathbb{Z}} = +1\), \(J_{\mathbb{Z}}^{-1} = -J_{\mathbb{Z}}\)) and satisfies the exact relations \[J_{\mathbb{Z}}^2 = -I_2, \qquad J_{\mathbb{Z}}^3 = -J_{\mathbb{Z}}, \qquad J_{\mathbb{Z}}^4 = I_2.\]
\end{enumerate}
\end{quote}

\emph{Proof.} Every abelian group homomorphism \(\varphi : \mathbb{Z} \to \mathbb{Z}\) is uniquely determined by the image of unity \(m = \varphi(1) \in \mathbb{Z}\) via \(\varphi(a) = m a\), whence \(\varphi(\varphi(1)) = m^2 \ge 0\), ruling out \(\varphi^2(1) = -1\). On \(\mathbb{Z}^2\), the composition \(J_{\mathbb{Z}}(J_{\mathbb{Z}}(a,b)) = J_{\mathbb{Z}}(-b, a) = (-a, -b) = -(a,b)\) gives \(J_{\mathbb{Z}}^2 = -I_2\), from which \(J_{\mathbb{Z}}^3 = -J_{\mathbb{Z}}\), \(J_{\mathbb{Z}}^4 = (-I_2)^2 = I_2\), and \(J_{\mathbb{Z}} (-J_{\mathbb{Z}}) = I_2\) follow immediately. \(\square\)

In the chapter where an operator squaring to \(-I_2\) first appears, let us introduce a \textbf{notational separation across all three books}. Across different branches of mathematics and different chapters of our work, four completely distinct objects occur that must never be conflated under a vague label ``structural imaginary unit.'' Let us separate them once and for all in an explicit table:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0913}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1550}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2144}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2604}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2389}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Notation
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Where introduced
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact mathematical type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Primary defining property
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What it must not be confused with
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(J_{\mathbb{Z}}\)} & \textbf{Book I, Ch. \texttt{I.\dotbrk{}5}} & Lattice automorphism in \(\mathrm{SL}_2(\mathbb{Z})\) on a pair of integer counters \(\mathbb{Z}^2\) & \(J_{\mathbb{Z}}(a,b)=(-b,a)\), \(J_{\mathbb{Z}}^2 = -I_2\) without the field \(\mathbb{R}\) or continuous angles & Does not act on a single scalar and defines no continuous rotation \\
\textbf{\(i_{\mathrm{str}}[e]\)} & \textbf{Book I, Ch. \texttt{I.\dotbrk{}1} (and \texttt{I.\dotbrk{}7}, \texttt{I.\dotbrk{}9})} & Injective packaging code of a verified ensemble / expression \(F : E \hookrightarrow C\) & Exact lossless unfolding \(U(i_{\mathrm{str}}[e]) = e\) preserving seams & Is \textbf{never squared at all} and is neither a matrix nor a number \\
\textbf{\(J_{\mathbb{R}}\)} & \textbf{Book II, Ch. \texttt{II.\dotbrk{}2}} & Skew-symmetric generator in \(\mathrm{Mat}_2(\mathbb{R})\) over the real field & Generates the continuous group \(\exp(\theta J_{\mathbb{R}}) \in \mathrm{SO}(2)\) for all \(\theta \in \mathbb{R}\) and the commutative subalgebra \(\mathbb{R}[J_{\mathbb{R}}] \cong \mathbb{C}\) & Requires the axioms of the field \(\mathbb{R}\) and limits; does not reduce to the four ticks of \(J_{\mathbb{Z}}\) \\
\textbf{\(i \in \mathbb{C}\)} & \textbf{Book II, Ch. \texttt{II.\dotbrk{}2} (algebra \(\mathbb{C}\)) and Ch. \texttt{II.\dotbrk{}6} (quantum scene)} & Imaginary unit of the field \(\mathbb{C} = \mathbb{R}[i]/(i^2+1)\) and amplitude scalar in a Hilbert space \(\mathcal{H}\) & Built as a complex extension via \(J_{\mathbb{R}}^2 = -I_2\) in \texttt{Ch. II.\dotbrk{}2}, and in \texttt{Ch. II.\dotbrk{}6} multiplies state vectors and enters Born's rule \(p = |\psi|^2\) & Cannot be derived from a pair of integer counters alone without completing \(\mathbb{R}\) and adopting the quantum contract \\
\end{longtable}\endgroup

}

This transparent boundary keeps the reading of subsequent chapters reliable: the reader always knows exactly which of the four machines is operating on the page at any given moment.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.5.7. The Integer Hadamard Map \(H(a,b) = (a+b, a-b)\) and the Checkerboard Parity Sublattice}{\S{}I.5.7. The Integer Hadamard Map H(a,b) = (a+b, a-b) and the Checkerboard Parity Sublattice}}\label{i.5.7.-the-integer-hadamard-map-hab-ab-a-b-and-the-checkerboard-parity-sublattice}

Let us return to a pair of integer contributions \((a, b) \in \mathbb{Z}^2\) in two wells and ask the most natural paired question: what is their \textbf{sum} \(u = a + b\) and what is their \textbf{difference} \(v = a - b\)? This linear map

\[H : \mathbb{Z}^2 \longrightarrow \mathbb{Z}^2, \qquad H(a, b) = (a + b,\; a - b),\]

given by the already familiar matrix \(H_{\mathrm{go}} = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}\) of determinant \(\det H = -2\), teaches an instructive lesson about how \textbf{invertibility and rank of one and the same rule depend on the chosen scalar ring}.

Try inverting the formula \((u, v) = (a+b, a-b)\) in school algebra: adding and subtracting the equations immediately gives \(a = \frac{u+v}{2}\) and \(b = \frac{u-v}{2}\). Over the field of rational numbers \(\mathbb{Q}\), where division by two is always legal, the problem is solved completely: \(H_{\mathbb{Q}} : \mathbb{Q}^2 \xrightarrow{\sim} \mathbb{Q}^2\) is a bijective automorphism.

In the integer lattice \(\mathbb{Z}^2\), however, an odd integer cannot be divided by two. Take the target pair \((u, v) = (1, 0) \in \mathbb{Z}^2\): the formula demands \(a = 1/2 \notin \mathbb{Z}\) and \(b = 1/2 \notin \mathbb{Z}\), so no integer pair \((a, b)\) maps to \((1, 0)\). Where, then, does the image \(H(\mathbb{Z}^2)\) land? Because the difference \((a + b) - (a - b) = 2b\) is always even, the sum \(u\) and the difference \(v\) must have \textbf{the same parity} (both even or both odd), landing precisely on the black squares of the infinite checkerboard

\[\mathcal{L} := \bigl\{(u, v) \in \mathbb{Z}^2 \;\big|\; u \equiv v \pmod 2\bigr\} \subsetneq \mathbb{Z}^2.\]

And here an even subtler second trap awaits. Since the image of all of \(\mathbb{Z}^2\) is precisely the even sublattice \(\mathcal{L}\), and \(\mathcal{L}\) itself is mapped by \(H\) into itself, does the restriction \(H|_{\mathcal{L}} : \mathcal{L} \to \mathcal{L}\) finally become a bijective automorphism on \(\mathcal{L}\)? Look at the checkerboard diagram:

{\fontsize{6.62pt}{7.81pt}\selectfont\begin{verbatim}
      INITIAL LATTICE  Z^2                      EVEN CHECKERBOARD SUBLATTICE  L subset Z^2
   (all integer nodes (a, b) in Z^2)             (nodes * with u == v (mod 2); nodes . unreachable)

        b                                               v
        1 |  *     *     *                              2 |  @     .     @     (@ lie in H(L) = 2Z^2)
          |                                               |
        0 |  *     *    [*]  <-- (1,0) notin L              1 |  .    (*)    .     <-- (1,1) in L, but (1,1) notin H(L)!
          |          (a=1,b=0)                            |     (u=1,v=1)
       -1 |  *     *     *                              0 |  @     .     @
          +--------------- a                              +------------------- u
            -1     0     1                                   0     1     2
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}5.\dotbrk{}4}:} action of the integer Hadamard transform \(H(a,b)=(a+b,a-b)\). The map \(H\) bijectively sends the entire lattice \(\mathbb{Z}^2\) onto the index-\(2\) checkerboard sublattice \(\mathcal{L}\) (points \texttt{\textbullet{}} and \texttt{\ensuremath{\odot}} of equal parity). Yet if the input is restricted to nodes of \(\mathcal{L}\) itself, the image shrinks by another factor of two---into the even sublattice of multiples of two \(H(\mathcal{L}) = (2\mathbb{Z})^2\) (nodes \texttt{\ensuremath{\odot}}): for instance, the point \((1,1)\) belongs to \(\mathcal{L}\), but its unique preimage \((1,0)\) lies on a white square outside \(\mathcal{L}\).

\begin{quote}
\textbf{Theorem I.5.3 (Integer Hadamard map, the even sublattice \(\mathcal{L}\), and rank change under change of scalar ring).}\\
\emph{Classical foundation.} The map \(H(a,b) = (a+b, a-b)\) is given by the classical order-2 Hadamard--Sylvester matrix (Sylvester, 1867); its Smith invariant factors (H. Smith, 1861) equal \(1\) and \(2\), whence index \(2\) of the image and rank drop modulo \(2\). \emph{Contribution of this book:} Reading the even checkerboard sublattice \(\mathcal{L} \subset \mathbb{Z}^2\) as the exact image \(H(\mathbb{Z}^2)\), non-invertibility of the restriction \(H|_{\mathcal{L}}\) over \(\mathbb{Z}\) (witness \((1,1) \in \mathcal{L} \setminus 2\mathbb{Z}^2\)), and rank drop to \texttt{1} over \(\mathbb{F}_2\) motivating the localization \(\mathbb{Z}[1/2]\) in Book II. Let \(H : \mathbb{Z}^2 \to \mathbb{Z}^2\) be defined by \(H(a,b) = (a+b, a-b)\), and let \(\mathcal{L} = \{(u,v) \in \mathbb{Z}^2 \mid u \equiv v \pmod 2\}\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(H\) is injective on \(\mathbb{Z}^2\), not surjective onto \(\mathbb{Z}^2\) (\((1,0) \notin \mathrm{im}\,H\)), and defines an isomorphism of free abelian groups \(\mathbb{Z}^2 \xrightarrow{\sim} \mathcal{L}\) with inverse map \(H^{-1}|_{\mathcal{L}}(u,v) = \bigl(\frac{u+v}{2}, \frac{u-v}{2}\bigr)\).
\item
  The sublattice \(\mathcal{L}\) is invariant under \(H\), but the restriction \(H|_{\mathcal{L}} : \mathcal{L} \to \mathcal{L}\) is again non-surjective: \(H(\mathcal{L}) = (2\mathbb{Z})^2 \subsetneq \mathcal{L}\), and the point \((1,1) \in \mathcal{L}\) has no preimage inside \(\mathcal{L}\) (\(H^{-1}(1,1) = (1,0) \notin \mathcal{L}\)).
\item
  Under extension of scalars to the field \(\mathbb{Q}\), the map \(H_{\mathbb{Q}} : \mathbb{Q}^2 \xrightarrow{\sim} \mathbb{Q}^2\) is bijective (\(\mathrm{rank}_{\mathbb{Q}} H_{\mathbb{Q}} = 2\)), whereas under reduction modulo \(2\) to the field \(\mathbb{F}_2\) the matrix \(H_{\mathbb{F}_2} = \begin{pmatrix} 1 & 1 \\ 1 & 1 \end{pmatrix}\) drops to rank \(1\) with image \(\{(0,0),(1,1)\}\) and satisfies \(H_{\mathbb{F}_2}^2 = 0\).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  From \((a+b)-(a-b)=2b\) follows \(\mathrm{im}\,H \subseteq \mathcal{L}\), while the formulas \(a = \frac{(a+b)+(a-b)}{2}\) and \(b = \frac{(a+b)-(a-b)}{2}\) prove injectivity of \(H\) on \(\mathbb{Z}^2\). If \((u,v) \in \mathcal{L}\), then \(u - v = 2k\) (\(k \in \mathbb{Z}\)) and \(u + v = 2(v + k)\) are both even, so \(a = \frac{u+v}{2} \in \mathbb{Z}\), \(b = \frac{u-v}{2} \in \mathbb{Z}\), and \(H(a,b) = (u,v)\), whence \(\mathrm{im}\,H = \mathcal{L}\). The pair \((1,0)\) has coordinates of opposite parity and does not lie in \(\mathcal{L}\).\\
\item
  If \((a,b) \in \mathcal{L}\), then \(a \equiv b \pmod 2\), so both \(a+b\) and \(a-b\) are divisible by \(2\), i.e., \(H(\mathcal{L}) \subseteq (2\mathbb{Z})^2\). Conversely, for any pair \((2p, 2q) \in (2\mathbb{Z})^2\), the integers \(a = p + q\) and \(b = p - q\) have the same parity (\(a - b = 2q\)), lie in \(\mathcal{L}\), and give \(H(a,b) = (2p, 2q)\). By injectivity of \(H\), the unique preimage of \((1,1) \in \mathcal{L}\) in \(\mathbb{Z}^2\) is \((1,0) \notin \mathcal{L}\).\\
\item
  In \(\mathrm{Mat}_2(\mathbb{Q})\), the inverse matrix is \(\frac{1}{2} H_{\mathbb{Q}}\). In \(\mathrm{Mat}_2(\mathbb{F}_2)\), we have \(-1 \equiv 1 \pmod 2\), whence \(H_{\mathbb{F}_2}(a,b) = (a \oplus b, a \oplus b) \in \{(0,0), (1,1)\}\) has image dimension \(1\), and \(H_{\mathbb{F}_2}^2(a,b) = ((a\oplus b)\oplus(a\oplus b), (a\oplus b)\oplus(a\oplus b)) = (0,0)\). \(\square\)
\end{enumerate}

Item (3) of this theorem exhibits the exact geometric consequence: in a signless world (over \(\mathbb{F}_2\), where \(+1 = -1\)), the sum \(a+b\) and the difference \(a-b\) \textbf{collapse into one and the same parity question} \(a \oplus b\), the matrix \(H_{\mathbb{F}_2}\) loses half its rank, and its square \(H_{\mathbb{F}_2}^2 = 0\) vanishes identically instead of yielding the doubled identity \(2I_2\). Sign holds open the second dimension of distinction.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.5.8. Categorical Consolidation of the Chapter}\label{i.5.8.-categorical-consolidation-of-the-chapter}

Let us gather the signed extension construction into our six-line categorical template linking bare state carriers with the linear algebra of contributions:

\begin{itemize}
\tightlist
\item
  \textbf{Objects:} arbitrary sets of slots \(X \in \mathbf{Set}\) and abelian groups (\(\mathbb{Z}\)-modules) of signed contributions \(M \in \mathbf{Ab}\).
\item
  \textbf{Arrows:} maps of sets \(f : X \to Y\) in \(\mathbf{Set}\) and homomorphisms of abelian groups \(\varphi : M \to N\) (\(\varphi(u+v)=\varphi(u)+\varphi(v)\), \(\varphi(0)=0\), \(\varphi(-u)=-\varphi(u)\)) in \(\mathbf{Ab}\).
\item
  \textbf{Identities and composition:} ordinary set-theoretic identities and composition, mapped under the free-module functor to \(\mathbb{Z}[\mathrm{id}_X] = \mathrm{id}_{\mathbb{Z}[X]}\) and \(\mathbb{Z}[g \circ f] = \mathbb{Z}[g] \circ \mathbb{Z}[f]\).
\item
  \textbf{Preserved structure:} the basis embedding of pure states \(\eta_X : X \hookrightarrow U(\mathbb{Z}[X])\), \(x \mapsto e_x\), and the linear extension of every deterministic step \(T : X \to Y\) to the contribution transfer operator \(\mathbb{Z}[T]\bigl(\sum c_x e_x\bigr) = \sum c_x e_{T(x)}\).
\item
  \textbf{Universal property:} the free abelian group functor \(\mathbb{Z}[-] : \mathbf{Set} \to \mathbf{Ab}\) is left adjoint to the forgetful functor \(U : \mathbf{Ab} \to \mathbf{Set}\): \[\mathrm{Hom}_{\mathbf{Ab}}\bigl(\mathbb{Z}[X],\, M\bigr) \;\xrightarrow{\;\sim\;}\; \mathrm{Hom}_{\mathbf{Set}}\bigl(X,\, U(M)\bigr), \qquad \Phi \longmapsto \Phi \circ \eta_X.\]
\item
  \textbf{Exposed pitfall and failure mode:} (a) the adjunction \(\mathbb{Z}[-] \dashv U\) freely generates formal sums and differences \(e_x - e_y\), but \textbf{does not automatically turn them into physically preparable states of the original instrument} (the set of pure slots \(\eta_X(X)\) is not closed under subtraction in \(U(\mathbb{Z}[X])\)); (b) an injective endomorphism with non-zero determinant in \(\mathbf{Ab}\)---such as the Hadamard map \(H : \mathbb{Z}^2 \to \mathbb{Z}^2\) with \(\det H = -2\)---becomes an isomorphism after tensoring with \(-\otimes_{\mathbb{Z}} \mathbb{Q}\), yet \textbf{is not invertible over the ring \(\mathbb{Z}\) itself} and degenerates into a rank-\(1\) nilpotent after tensoring with \(-\otimes_{\mathbb{Z}} \mathbb{F}_2\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Historical-Philosophical Note: Polar Pairs Versus the Three Gu\d{n}as of Prak\d{r}ti}\label{historical-philosophical-note-polar-pairs-versus-the-three-guux1e47as-of-prakux1e5bti}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif from the classical source.} In \={I}\'{s}varak\d{r}\d{s}\d{n}a's \emph{S\={a}\d{m}khya-k\={a}rik\={a}} (\texttt{SK 12--13}), the three constituents of Prak\d{r}ti---\emph{sattva} (clarity and capacity for manifestation), \emph{rajas} (impulse and mobilization), and \emph{tamas} (weight, restraint, and form)---operate inseparably, like the wick, oil, and flame of a single lamp (\texttt{SK 13}), mutually suppressing, supporting, and generating one another, whereas paired opposites such as heat and cold or attraction and repulsion (\emph{dvandva}, cf.~\emph{Yoga-s\={u}tras} \texttt{YS 2.\dotbrk{}48}) belong to polar oscillations within already unfolded experience.
\item
  \textbf{Strict realization in DOT.} The mathematical core of the present chapter clarifies why \textbf{the arithmetic triad of signs \(\{-1, 0, +1\}\) on a single scalar channel must never be identified with the three gu\d{n}as of S\={a}\d{m}khya}. The signs \(+1\) and \(-1\) in the module \(\mathbb{Z}[X]\) are symmetric additive opposites along \emph{one and the same} contribution axis (\(e_x + (-e_x) = 0\)), with \(0\) as their neutral equilibrium of silence. By contrast, the three operational roles of a dynamical scene from Chapters \texttt{I.\dotbrk{}1--I.\dotbrk{}3}---the \textbf{distinction question} \(q \in \mathcal{Q}\), the \textbf{partial transition action} \(T_a\) (\(a \in \mathcal{A}\)), and the \textbf{retained equivalence memory} \({\sim_\Gamma}\) (not to be confused with the triple of non-degeneracy, typing, and visible-shift predicates \((Z_D, Z_C, Z_F)\) from Theorem \texttt{I.\dotbrk{}1.\dotbrk{}0b}), with which the three gu\d{n}as are compared in Chapter \texttt{III.\dotbrk{}3}---belong to \textbf{three distinct component types of the contract \(\Gamma\)}: an action cannot be ``added to a memory to yield zero'' the way a white token and a black token cancel in a single well.
\item
  \textbf{Boundary of the comparison.} Neither the lamp simile of \texttt{SK 13} nor the doctrine of paired opposites (\emph{dvandva}) enters any premise of Theorems \texttt{I.\dotbrk{}5.\dotbrk{}1--I.\dotbrk{}5.\dotbrk{}3} or replaces the algebraic definition of a free \(\mathbb{Z}\)-module; on the contrary, strict typing in DOT protects both the mathematics and the reading of the Indian texts from superficially conflating three heterogeneous functional roles with three markings on a single number line.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}6}}{Transition to Chapter I.6}}\label{transition-to-chapter-i.6}

We have seen how on one and the same finite carrier of slots \(X\), changing the algebra of weights (from Boolean union to signed integer addition, from the ring \(\mathbb{Z}\) to the fields \(\mathbb{Q}\) and \(\mathbb{F}_2\)) radically alters the laws of path propagation and the rank of operators. In the next \textbf{Chapter \texttt{I.\dotbrk{}6}} we take the symmetric geometric step on finite sets and finite fields \(\mathbb{F}_2, \mathbb{F}_3, \mathbb{F}_4\): we place six fixed terminals on the bench and verify that changing the \emph{connectivity question itself} assembles the exact same points now into three disconnected dumbbells \(3K_2\), now into the connected octahedron \(O_6\), now into the cycle \(C_6\), while further closure of operations generates the Fano plane \(\mathrm{PG}(2,2)\), the Petersen graph, and error-correcting codes.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport for Chapter \texttt{I.\dotbrk{}5} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport for Chapter I.5 (Book I v4.0)}}\label{verifiability-passport-for-chapter-i.5-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N05} (\texttt{Equipment Boundary B1}: free module of signed contributions \(\mathbb{Z}[X]\), \texttt{Ban-Go} path interference, ternary cube \(\{-1,0,+1\}^3\), quarter-turn \(J_{\mathbb{Z}}\), Hadamard parity lattice \(\mathcal{L}\)).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I05-A} (absence of inverses in the Boolean monoid, dipole \(e_+/e_-\), failure of \texttt{clamp}, shells \texttt{1+6+12+8=27}, ball \texttt{19=1+18}, and \texttt{13} axes of the cube \(\{-1,0,+1\}^3\)) and \texttt{GATE-I05-B} (Boolean shutter monotonicity \((A\odot P\odot B)_{ij} \le (A\odot B)_{ij}\), signed cancellation breakdown under shutter \(H_{\mathrm{go}} P_1 H_{\mathrm{go}} = \mathbf{1}_{2\times 2}\) vs \(H_{\mathrm{go}}^2 = 2I_2\), cycle of \(J_{\mathbb{Z}}\), Hadamard isomorphism \(\mathbb{Z}^2 \xrightarrow{\sim} \mathcal{L}\), witness \((1,1)\in\mathcal{L}\setminus H(\mathcal{L})\), and rank drop to \texttt{1} over \(\mathbb{F}_2\)).
\item
  \textbf{Index of \texttt{Lean 4} specifications (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}sign\_\dotbrk{}not\_\dotbrk{}complement}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}ternary\_\dotbrk{}cube\_\dotbrk{}shells\_\dotbrk{}and\_\dotbrk{}rays}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}ban\_\dotbrk{}go\_\dotbrk{}signed\_\dotbrk{}cancellation}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}integer\_\dotbrk{}quarter\_\dotbrk{}turn}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}hadamard\_\dotbrk{}parity\_\dotbrk{}image}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}free\_\dotbrk{}signed\_\dotbrk{}extension}.
\item
  \textbf{Full 8-point figure passports for \texttt{Figs. I.\dotbrk{}5.\dotbrk{}1--I.\dotbrk{}5.\dotbrk{}4} and certification statement registry:} recorded in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.6. Graphs, Finite Fields, and Different Structures on a Single Carrier}\label{chapter-i.6.-graphs-finite-fields-and-different-structures-on-a-single-carrier}

In the preceding five chapters we saw how a finite carrier gives rise to question partitions (\texttt{Chapter I.\dotbrk{}1}), contravariant predicate transfer (\texttt{Chapter I.\dotbrk{}2}), minimal memory of future continuations (\texttt{Chapter I.\dotbrk{}3}), a closed-loop feedback executor (\texttt{Chapter I.\dotbrk{}4}), and signed integer sums with contribution cancellation (\texttt{Chapter I.\dotbrk{}5}). Let us now take the next step: fix \textbf{one and the same finite set of labels} and ask how changing the connectivity question itself on that carrier gives birth to non-isomorphic graphs, finite fields, the projective Fano plane, the Petersen graph, and linear codes.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.6.1. A Tangible Scene: Six Fixed Terminals on the Bench and Four Different Connectivity Graphs}\label{i.6.1.-a-tangible-scene-six-fixed-terminals-on-the-bench-and-four-different-connectivity-graphs}

Place on the bench a terminal block with \textbf{six fixed terminals}. So as not to invent ad hoc names for them, let us link by one explicitly chosen linear bijection three coordinate representations of an object already familiar from Chapter \texttt{I.\dotbrk{}1}. Order the four states of the polar cell \(S_4 = \mathbb{F}_2^2\) as \(((0,0),(0,1),(1,0),(1,1)) \leftrightarrow (1,2,3,4)\) and define an \(\mathbb{F}_2\)-linear isomorphism \(\Phi_{\mathrm{aff}} : \mathbb{F}_2^3 \xrightarrow{\sim} \mathrm{Aff}(S_4, \mathbb{F}_2)\) from three-bit binary words onto the \texttt{8} affine Boolean questions by the rule \((u_1, u_2, u_3) \mapsto u_1 (1 \oplus \beta) \oplus u_2 q_c \oplus u_3 q_x\): \[000 \mapsto 0,\quad 111 \mapsto 1,\qquad 001 \mapsto q_x,\quad 110 \mapsto 1 \oplus q_x,\qquad 010 \mapsto q_c,\quad 101 \mapsto 1 \oplus q_c,\qquad 011 \mapsto \beta,\quad 100 \mapsto 1 \oplus \beta.\] The chosen chart \(\Phi_{\mathrm{aff}}\) (we fix this specific consistent coordinate choice without claiming it is the only possible isomorphism) is \(\mathbb{F}_2\)-linear across all \(8 \times 8 = 64\) word pairs, sends bitwise complementation \(u \mapsto u \oplus 111\) to answer negation \(q \mapsto 1 \oplus q\), and restricts on the non-constant words \(A_6 = \mathbb{F}_2^3 \setminus \{000, 111\}\) to an exact bijection with the \texttt{6} balanced questions, and---via the unit fiber \(S_u = \{s \in S_4 \mid \Phi_{\mathrm{aff}}(u)(s) = 1\}\)---with the \texttt{6} two-element subsets \(\binom{\{1,2,3,4\}}{2}\): \[A_6 = \{001,\; 010,\; 100,\; 110,\; 101,\; 011\} \;\xrightarrow[\;\sim\;]{\;u \mapsto S_u\;}\; \binom{\{1, 2, 3, 4\}}{2}, \qquad |A_6| = 6.\]

Removing the poles \texttt{000} and \texttt{111} from the cube \(\{0,1\}^3\) leaves by itself only \textbf{six labels}, while the resulting graph still depends entirely on which edge question we ask in terms of Hamming distance \(d_{\mathrm{H}}(u, v) = \mathrm{wt}(u \oplus v)\):

\begin{itemize}
\tightlist
\item
  \textbf{Hamming distance \texttt{1} (the single binary-step question):} joins terminals differing in exactly one bit (\(d_{\mathrm{H}}(u, v) = 1\), traversing the equator of the cube \(Q_3\) bypassing the poles \texttt{000} and \texttt{111}: \(001 - 011 - 010 - 110 - 100 - 101 - 001\)). This yields the \textbf{simple cycle} \(C_6\): \textbf{\texttt{6} edges}, degree \texttt{2}, and the dihedral group \(D_6\) of order \textbf{\texttt{12}}. It is this cycle \(C_6\) that forms the \emph{induced subgraph} of the original cube \(Q_3\) upon deleting the poles;
\item
  \textbf{Hamming distance \texttt{2} (the double-flip question):} joins words of equal weight parity (\(d_{\mathrm{H}}(u, v) = 2\)). This yields \textbf{two disconnected triangles} \(2C_3 = \{001, 010, 100\} \sqcup \{110, 101, 011\}\): \textbf{\texttt{6} edges}, degree \texttt{2}, and an automorphism group of order \(2 \cdot (3!)^2 = \mathbf{72}\);
\item
  \textbf{Hamming distance \texttt{1} or \texttt{2} (the pairwise-independence question on \(S_4\)):} joins two words whenever \(u \neq v\) and \(u \oplus v \neq 111\), i.e., \(|\{i,j\} \cap \{k,\ell\}| = 1\). Only \textbf{after this explicit expansion of the adjacency relation} (uniting the \texttt{6} edges of the equator \(C_6\) and the \texttt{6} edges of \(2C_3\)) do the same six terminals assemble into the \textbf{connected octahedron} \(O_6 \cong K_{2,2,2} \cong L(K_4)\): \textbf{\texttt{12} edges}, degree \texttt{4}, group of order \textbf{\texttt{48}}, and \textbf{\texttt{8} triangles} splitting into \texttt{4} common-state stars and \texttt{4} zero-sum triples in \(\mathbb{F}_2^3\);
\item
  \textbf{Hamming distance \texttt{3} (the mutual-complement question):} joins pairs of words with \(u \oplus v = 111\) (disjoint pairs in \(\{1,2,3,4\}\)). This yields \textbf{three disconnected opposite pairs} \(3K_2\): \textbf{\texttt{3} edges}, degree \texttt{1}, \texttt{3} connected components, and an automorphism group of order \(2^3 \cdot 3! = \mathbf{48}\).
\end{itemize}

{\fontsize{7.36pt}{8.68pt}\selectfont\begin{verbatim}
   SINGLE 6-ELEMENT CARRIER A_6 = F_2^3 \ {000, 111}  (|A_6| = 6, three binary bits)

   (a) Complement predicate        (b) Independence predicate         (c) Hamming-1 step predicate
       u (+) v = 111  -->  3K_2          000 != u (+) v != 111  -->  O_6        d_H(u,v) = 1  -->  cycle C_6
       [3 edges, |Aut| = 48]           [12 edges, |Aut| = 48]             [6 edges, |Aut| = 12]

       001 ======= 110                        001                             001 --- 011
                                            / | | \                          /           \
       010 ======= 101                   010--+-+--101                     101           010
                                          | \ | | / |                        \           /
       100 ======= 011                   100--+-+--011                        100 --- 110
                                            \ | | /
                                              110
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}6.\dotbrk{}1}:} On one and the same six-element carrier \(A_6 = \{001, 010, 100, 110, 101, 011\}\) (linked via the linear chart \(\Phi_{\mathrm{aff}}\) to the six balanced questions on \(S_4\) and the six two-element fibers in \(\binom{S_4}{2}\)), three different predicates define the simple undirected graphs \(3K_2\) (\texttt{3} edges, \(|\mathrm{Aut}| = 48\)), \(O_6\) (\texttt{12} edges, \(|\mathrm{Aut}| = 48\), \(\mathrm{Aut}(O_6) \cong \mathfrak{S}_4 \times \mathbb{Z}_2\)), and \(C_6\) (\texttt{6} edges, \(|\mathrm{Aut}| = 12\)---the stabilizer of the polar pair \(\{000,111\}\) in \(\mathrm{Aut}(Q_3)\)). The identity map on vertices \(\mathrm{id}_{A_6}\) defines an injective graph homomorphism \((A_6, E_{C_6}) \hookrightarrow (A_6, E_{O_6})\), erasing the distinction between a single (\(\mathrm{wt}=1\), \texttt{6} edges) and a double (\(\mathrm{wt}=2\), \texttt{6} edges of \(2C_3\)) bit flip, while simultaneously identifying \(3K_2\) with the graph complement of \(O_6\) (\(E_{3K_2} \sqcup E_{O_6} = \binom{A_6}{2}\), \texttt{3 + 12 = 15}). By contrast, neither the identity map \(\mathrm{id}_{A_6}\) nor any vertex map whatsoever defines a graph homomorphism \(O_6 \to 3K_2\), because \(O_6\) contains the triangle \(\{001, 010, 100\}\) and has chromatic number \(\chi(O_6) = 3 > 2 = \chi(3K_2)\), even though the automorphism groups of the two graphs have the exact same order (\texttt{48 = 48}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.6.2. Methodological Rule of the Chapter: Coincidence of Cardinalities Does Not Imply Coincidence of Structures}\label{i.6.2.-methodological-rule-of-the-chapter-coincidence-of-cardinalities-does-not-imply-coincidence-of-structures}

In finite mathematics, different questions regularly produce the same small cardinalities (\texttt{4, 6, 7, 8, 9, 12, 15, 16, 24, 27, 35, 48, 64, 120}), so throughout this chapter morphism verification is carried out separately from numerical comparison:

\begin{itemize}
\tightlist
\item
  behind the number \textbf{\texttt{7}} stand the \texttt{7} points of the Fano plane \(\mathrm{PG}(2,2)\) and separately its \texttt{7} lines, whereas their simple bipartite incidence graph (the Levi--Heawood graph) has \textbf{\texttt{14} vertices} and \textbf{\texttt{21} edges};
\item
  behind a pair of Fano planes inside the three-dimensional projective space \(\mathrm{PG}(3,2)\) of \texttt{15} points stands a union of cardinality \(7 + 7 - 3 = \mathbf{11}\) (since two planes in \(\mathrm{PG}(3,2)\) intersect in a line of \texttt{3} points), not a one-point wedge of cardinality \(7 + 7 - 1 = 13\);
\item
  behind the Klein quadric \(Q^+(5,2)\) stand \textbf{\texttt{35} points} (corresponding to the \texttt{35} lines of \(\mathrm{PG}(3,2)\)) and separately \textbf{\texttt{105} lines} lying wholly on \(Q^+(5,2)\) (versus \textbf{\texttt{315}} isotropic lines of the ambient symplectic geometry \(W(5,2)\));
\item
  behind the order \textbf{\texttt{48}} stand the pairwise non-isomorphic groups \(W(B_3)\), \(\mathrm{GL}_2(\mathbb{F}_3)\), and \(2O\) having \textbf{\texttt{19}}, \textbf{\texttt{13}}, and \textbf{\texttt{1}} involutions respectively;
\item
  behind the \texttt{128} words of \(\mathbb{F}_2^7\) stand \textbf{\texttt{20} orbits} of the cyclic group \(C_7\) on all of \(\mathbb{F}_2^7\) (\textbf{\texttt{18}} on the \texttt{126} non-constant words), \textbf{\texttt{12} orbits} of the Frobenius normalizer \(\mathrm{Frob}_{21} = C_7 \rtimes C_3\) (\textbf{\texttt{10}} on non-constant words), and \textbf{\texttt{10} orbits} of the full Fano collineation group \(\mathrm{GL}_3(\mathbb{F}_2)\) (\textbf{\texttt{8}} on non-constant words).
\end{itemize}

Let us now trace a sequence of problems in which each successive finite object is introduced precisely when the preceding carrier encounters an exact obstruction. The entire chapter remains strictly within the scope of Book I: without the real field \(\mathbb{R}\), continuous angles, or Lie groups.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.6.3. Five Steps of Equipment Expansion: From Flows on \(K_4\) and Finite Fields to the Fano Plane, the Petersen Graph, and Codes}{\S{}I.6.3. Five Steps of Equipment Expansion: From Flows on K\_4 and Finite Fields to the Fano Plane, the Petersen Graph, and Codes}}\label{i.6.3.-five-steps-of-equipment-expansion-from-flows-on-k_4-and-finite-fields-to-the-fano-plane-the-petersen-graph-and-codes}

\subsubsection{\texorpdfstring{(a) Flows on \(K_4\), Bicycles of the Octahedron, the Distinction \(L(Q_3) \not\cong L(O_6)\), and Integer Symmetries of the Cube}{(a) Flows on K\_4, Bicycles of the Octahedron, the Distinction L(Q\_3) \textbackslash not\textbackslash cong L(O\_6), and Integer Symmetries of the Cube}}\label{a-flows-on-k_4-bicycles-of-the-octahedron-the-distinction-lq_3-notcong-lo_6-and-integer-symmetries-of-the-cube}

\textbf{What question motivates this step.} In \texttt{\S{}I.\dotbrk{}6.\dotbrk{}1} the six questions \(A_6\) formed the line graph of the tetrahedron \(O_6 = L(K_4)\). Let us now ask: how do closed binary flows on \(K_4\) itself transfer to the edges of the octahedron \(O_6\), and what graphs arise when passing to the faces and edges of the dual cube--octahedron pair?

First let us separate the structure types on a finite set \(V\): a bare carrier \(V\) has no edges; a simple graph \((V, E \subseteq \binom{V}{2})\) on four points makes the two-dimensional cube \(Q_2\) isomorphic to the cycle \(C_4\); the Cartesian product \(K_2 \square K_2\) adds a two-coloring of axes; cellularly filling a 2-face kills the boundary cycle; and a \(k\)-uniform hypergraph \((V, \mathcal{H} \subseteq \binom{V}{k})\) for \(k \ge 3\) does not reduce to its pairwise edges.

Around the dual pair \((O_6, Q_3)\), four exact geometric facts must be kept in mind. First, the cube \(Q_3\) dual to the octahedron (\texttt{8} vertices, \texttt{12} edges) is built \textbf{on the \texttt{8} triangular faces of \(O_6\)} adjacent across shared edges, not by any vertex map \texttt{6 \ensuremath{\to} 8}; in turn, passing from the \texttt{6} elements of \(A_6\) to the \texttt{7} points of the Fano plane is accomplished by adjoining the constant \(\mathbf{1} = 111\) (\(6 + 1 = 7\)), not by gluing vertices of \(O_6\) (any gluing reduces the number of vertices to \(\le 5\)).

Second, \textbf{the cuboctahedron is the line graph of the cube \(L(Q_3)\) (\texttt{12} vertices and \texttt{24} edges)} and is \textbf{not isomorphic} to the full line graph of the octahedron \(L(O_6)\), which has \textbf{\texttt{12} vertices and \texttt{36} edges}. Indeed, at each vertex of the cube \texttt{3} edges meet, yielding a triangle \(K_3\) in \(L(Q_3)\), whereas at each vertex of the octahedron \texttt{4} edges meet, generating in \(L(O_6)\) a complete tetrahedron \(K_4\) (\(6 \times 6 = 36\) edges); the cuboctahedron is obtained from the octahedron as its \textbf{medial graph} \(M(O_6)\), which joins only edges that are consecutive around a shared triangular face (a cycle \(C_4\) around each vertex instead of \(K_4\)).

Third, on the centered integer cube \(\{-1, +1\}^3 \subset \mathbb{Z}^3\), the group of all \(3 \times 3\) signed permutation matrices \(W(B_3) = \mathrm{O}_3(\mathbb{Z})\) of order \(2^3 \cdot 3! = \mathbf{48}\) acts linearly via \(z \mapsto P z\), and this action transfers to the binary cube \(\{0, 1\}^3\) by the \textbf{affine} formula \(x \mapsto \frac{1}{2}(\mathbf{1}_3 + P(2x - \mathbf{1}_3))\). The inscribed even tetrahedron \(\{(x_1,x_2,x_3)\in\{0,1\}^3 \mid x_1\oplus x_2\oplus x_3 = 0\}\) has a stabilizer of order \textbf{\texttt{24}} in \(W(B_3)\) and of order \textbf{\texttt{12}} (\(A_4\)) in the subgroup \(\mathrm{SO}_3(\mathbb{Z})\) of matrices with \(\det P = +1\); meanwhile, the triangles of weight-\texttt{1} and weight-\texttt{2} vertices in \(\{0,1\}^3\) are congruent under the integer inversion \(x \mapsto (1,1,1) - x\) with equal squared side lengths \(\sum_m (x_m - y_m)^2 = \mathbf{2}\), without invoking the irrational square root \(\sqrt{2}\).

Fourth, the Coxeter group \(W(B_3)\) is generated by the three simple reflections \((s_0, s_1, s_2)\) of a flag ``vertex \(\subset\) edge \(\subset\) face,'' and the indices of its \textbf{seven proper standard parabolic subgroups} (generated by subsets of unmarked reflections of orders \texttt{8, 6, 4, 2, 2, 2, 1}) form the exact Wythoff sequence \textbf{\texttt{6, 8, 12, 24, 24, 24, 48}}. The number \texttt{4} of space diagonals of the cube does not belong to this parabolic series, as it corresponds to a non-parabolic stabilizer of order \texttt{12} containing the central inversion \(-I_3\).

\begin{quote}
\textbf{Theorem I.6.1 (Two quadruples of octahedron triangles, the identity \(M M^\top = N^\top N\), and isomorphism of the wire space onto the bicycle code).}\\
\emph{Classical foundation.} Cycle and cut spaces of a graph are Kirchhoff's classic (1847); \(O_6\) is the line graph \(L(K_4)\), and the identity \(M M^\top = N^\top N\) over \(\mathbb{F}_2\) relates the incidence matrix to the line-graph adjacency matrix. \emph{Contribution of this book:} Pairwise non-isomorphism of the graphs \texttt{3K\_\dotbrk{}2, O\_\dotbrk{}6, C\_\dotbrk{}6, 2C\_\dotbrk{}3} on the shared carrier \(A_6\) of balanced questions of \(S_4\), non-isomorphism \(L(Q_3) \not\cong L(O_6)\), face split \texttt{8 = 4 + 4} of \(O_6\), and binary bicycle code \texttt{{[}12, 3, 6{]}\_\dotbrk{}2}. Let \(N \in \mathbb{F}_2^{4 \times 6}\) be the vertex--edge incidence matrix of the complete graph \(K_4\), and let \(M \in \mathbb{F}_2^{6 \times 12}\) be the vertex--edge incidence matrix of the octahedron \(O_6 = L(K_4)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Splitting \texttt{8 = 4 + 4} of the triangular cliques of \(O_6\) and symmetry reduction \texttt{48 \ensuremath{\to} 24}:} the eight triangles (\(K_3\)) in \(O_6\) split into \texttt{4} vertex stars of \(H_R\)-type (triples of edges of \(K_4\) sharing a common endpoint; in \(A_6\) their sum is \(\mathbf{1}=111\)) and \texttt{4} cyclic triangles of \(H_F\)-type (triples of edges forming a 3-cycle in \(K_4\); in \(A_6\) their sum is \(000\)). The complement involution \(\kappa(q) = q \oplus 111\) swaps these two quadruples; the full group \(|\mathrm{Aut}(O_6)| = 48\) acts transitively on the \texttt{8} faces, while the subgroup of automorphisms preserving each of the two face classes individually has order \textbf{\texttt{24}} (\(\cong \mathfrak{S}_4\)).
\item
  \textbf{Wire space and bicycle code:} let \(W_w = \ker N \subset \mathbb{F}_2^6\) (\(\dim_{\mathbb{F}_2} W_w = 3\), \(|W_w| = 8\)), and let \(\mathcal{B} = \ker M \cap \mathrm{im}\, M^\top \subset \mathbb{F}_2^{12}\) be the bicycle space of the octahedron. Over \(\mathbb{F}_2\) the identity \[M M^\top = N^\top N\] holds, and the map \(\Theta : W_w \to \mathcal{B}\), \(\Theta(u) = M^\top u\), is a linear isomorphism (\(|\mathcal{B}| = 8\)) onto a self-orthogonal code in \(\mathbb{F}_2^{12}\) with Hamming weight enumerator \textbf{\texttt{0\^{}\{(1)\}, 6\^{}\{(4)\}, 8\^{}\{(3)\}}} and linear half-weight functional \(h_{\mathcal{B}}(B) = \frac{1}{2}\mathrm{wt}(B) \bmod 2\).
\end{enumerate}
\end{quote}

\emph{Proof.} On the diagonal, \((M M^\top)_{e,e} = 4 \equiv 0 \pmod 2\) and \((N^\top N)_{e,e} = 2 \equiv 0 \pmod 2\); for \(e \neq f\), edges \(e, f\) are adjacent in \(O_6\) if and only if they share exactly one vertex in \(K_4\), whence \((M M^\top)_{e,f} = (N^\top N)_{e,f}\) over \(\mathbb{F}_2\). For \(u \in \ker N\), we have \(M(M^\top u) = N^\top(N u) = 0\), so \(\Theta(u) \in \mathcal{B}\). By connectivity of \(O_6\), \(\ker M^\top = \{0, \mathbf{1}_6\}\), while \(N \mathbf{1}_6 = \mathbf{1}_4 \neq 0\), whence \(\ker N \cap \ker M^\top = \{0\}\) and \(\Theta\) is injective. Conversely, if \(M^\top v \in \ker M\), then \(N^\top N v = 0\); connectivity of \(K_4\) implies \(N v = \tau \mathbf{1}_4 = N(\tau \mathbf{1}_6)\) (\(\tau \in \mathbb{F}_2\)), and the vector \(u = v \oplus \tau \mathbf{1}_6 \in \ker N\) gives \(\Theta(u) = M^\top v\). The weights \texttt{0\^{}\{(1)\}, 6\^{}\{(4)\}, 8\^{}\{(3)\}} and linearity of the half-weight follow from the orthogonality of cycles and cuts over \(\mathbb{F}_2\). \(\square\)

\begin{quote}
\textbf{Cross-volume spine (\texttt{Chapters I.\dotbrk{}1 \ensuremath{\to} I.\dotbrk{}2 \ensuremath{\to} I.\dotbrk{}6 \ensuremath{\to} I.\dotbrk{}9}): the \texttt{8 = 4 + 4} face splitting of the octahedron \(O_6\) as slice holonomy and the nerve of the cover of \(S_4\).}\\
The six vertices of the octahedron \(O_6\) are the six two-element slices \(X_0, X_1, C_0, C_1, B_0, B_1\) of the questions \(q_x, q_c, \beta\) on \(S_4\), and the \texttt{12} edges of \(O_6\) join pairs of slices having a one-point intersection \(|\Omega_i \cap \Omega_j| = 1\). Thus \(O_6\) is the \textbf{1-skeleton of the nerve \(\mathcal{N}\) of the cover of \(S_4\) by the six two-element slices} (\texttt{Chapter I.\dotbrk{}9, \S{}I.\dotbrk{}9.\dotbrk{}4}). Under this reading, the \texttt{4} vertex stars of \(H_R\)-type from Theorem \texttt{I.\dotbrk{}6.\dotbrk{}1(1)} are precisely the \texttt{4} triples of slices sharing a common state point \((x_0, c_0) \in S_4\) and having trivial holonomy \(\kappa = x_0 \oplus c_0 \oplus b_0 = 0\) (\(H_3 = \mathrm{id}_{\Omega_3}\) in \texttt{Theorem I.\dotbrk{}2.\dotbrk{}4}), which form the \textbf{filled 2-simplices} of the nerve \(\mathcal{N}\); whereas the \texttt{4} cyclic triangles of \(H_F\)-type are precisely the \texttt{4} triples of slices with empty triple intersection and non-trivial holonomy \(\kappa = 1\) (\(H_3 = \mathrm{swap}_{\Omega_3}\)), which form the \textbf{four hollow triangular faces} of the nerve \(\mathcal{N}\) and generate in \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3} the cohomological gluing obstruction \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\).
\end{quote}

Let us note alongside three instructive distinctions on small finite carriers. On the cell \(S_4 = \mathbb{F}_2^2\), the Zhegalkin polynomials \(k \oplus a x \oplus d c \oplus e x c\) with \(e = 0\) single out the \texttt{8} affine questions \(W_{\mathrm{aff}}\), preserved under pullback by exactly the \textbf{\texttt{64} affine maps} \(\mathrm{Aff}(\mathbb{F}_2^2)\) (and by all \texttt{24} bijections on \(A_6\)), where \(\mathrm{Aff}(\mathbb{F}_2^2)\) does not coincide with the \texttt{64} maps \(D_2 = \mathcal{D}(\{O_0, O_1\})\) of Theorem \texttt{I.\dotbrk{}3.\dotbrk{}3} (\(|\mathrm{Aff}(\mathbb{F}_2^2) \cap D_2| = 32\)). On the eight divisors \(D(30)\) of \(30 = 2\cdot 3\cdot 5\), the undirected covering graph is isomorphic to the cube \(Q_3\) with an automorphism group of order \textbf{\texttt{48}}, the directed divisibility poset has automorphism group \(\mathfrak{S}_3\) of order \textbf{\texttt{6}}, and adjoining the complement involution \(d \mapsto 30/d\) extends it to \(\mathfrak{S}_3 \times \mathbb{Z}_2\) of order \textbf{\texttt{12}}. Finally, on the Gaussian integer lattice \(\mathbb{Z}[i]\), the orbits of the Klein four-group of reflections \(V_4 = \{z, -z, \bar{z}, -\bar{z}\}\) on the points \((2+i,\, 1+i,\, i,\, 0)\) have cardinalities \textbf{\texttt{4, 4, 2, 1}}, whereas the orbits of the full dihedral group of the square \(D_4\) (including the rotations \(\pm i z\)) have cardinalities \textbf{\texttt{8, 4, 4, 1}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{(b) Finite Fields \(\mathbb{F}_3\) and \(\mathbb{F}_4\): Directed Ray, Multiplication Without Zero Divisors, and Three Non-Isomorphic Groups of Order \texttt{48}}{(b) Finite Fields \textbackslash mathbb\{F\}\_3 and \textbackslash mathbb\{F\}\_4: Directed Ray, Multiplication Without Zero Divisors, and Three Non-Isomorphic Groups of Order 48}}\label{b-finite-fields-mathbbf_3-and-mathbbf_4-directed-ray-multiplication-without-zero-divisors-and-three-non-isomorphic-groups-of-order-48}

\textbf{What question motivates this step.} Over \(\mathbb{F}_2\) one cannot distinguish the forward direction of a ray from its opposite (\(-x = x\)), while on four states the familiar residue ring \(\mathbb{Z}/4\mathbb{Z}\) has the zero divisor \(2 \cdot 2 \equiv 0 \pmod 4\). To separate opposite signs \(+1 \neq -1\) over a minimal field and to construct invertible division on four elements, we pass to the finite fields \(\mathbb{F}_3\) and \(\mathbb{F}_4\).

In the \textbf{four-element field} \(\mathbb{F}_4 = \mathbb{F}_2[\omega] / (\omega^2 + \omega + 1) = \{0, 1, \omega, \omega^2\}\), the additive group is isomorphic to \(\mathbb{Z}_2 \times \mathbb{Z}_2\) (\(x + x = 0\), so \(\mathbb{F}_4 \not\cong \mathbb{Z}/4\mathbb{Z}\) already additively), while the non-zero elements form the cyclic group \(\mathbb{F}_4^\times = \{1, \omega, \omega^2\}\) of order \texttt{3} with multiplication \(\omega \cdot \omega = \omega + 1\), \(\omega \cdot \omega^2 = 1\) and no zero divisors.

Over the field \(\mathbb{F}_3 = \{0, +1, -1\}\), the affine plane \(\mathrm{AG}(2,3) = \mathbb{F}_3^2\) contains \textbf{\texttt{9} points} and \textbf{\texttt{12} lines} of \texttt{3} points each (\texttt{4} parallel pencils of \texttt{3} lines each; note that the open grid \(P_3 \square P_3\) on the same \texttt{9} nodes has \texttt{12} adjacency edges, the two-dimensional torus \(K_3 \square K_3\) has \texttt{18} edges, and the \texttt{12} affine lines of \(\mathrm{AG}(2,3)\) are 3-element blocks of an incidence geometry). The punctured plane \(\mathbb{F}_3^2 \setminus \{(0,0)\}\) consists of \textbf{\texttt{8} non-zero vectors} on which the quaternion subgroup \(Q_8 \triangleleft \mathrm{SL}_2(\mathbb{F}_3)\) (\(|\mathrm{SL}_2(\mathbb{F}_3)| = 24\)) acts freely and transitively, fibering two-to-one (\(v \sim -v\)) over the \texttt{4} points of the projective line \(\mathrm{PG}(1,3)\), while the projective closure \(\mathrm{PG}(2,3)\) contains \textbf{\texttt{13} one-dimensional points and \texttt{13} projective lines} with \texttt{4} points on each. In the three-dimensional ternary cube \(\{-1,0,+1\}^3\), the \textbf{\texttt{27} vectors} correspond to the \texttt{27} non-empty faces of the binary cube \(Q_3\) (\textbf{\texttt{28}} elements when the empty face \(\varnothing\) is included), the Manhattan ball \(|x_1|+|x_2|+|x_3| \le 2\) contains \textbf{\texttt{19} points}, and quotienting the \texttt{26} non-zero vectors by the sign \(\pm 1\) once again recovers the \texttt{13} points of \(\mathrm{PG}(2,3)\).

\begin{quote}
\textbf{Lemma I.6.1 (Triple anti-collision of finite groups of order \texttt{48}: \texttt{19 \ensuremath{\neq} 13 \ensuremath{\neq} 1} involutions).}\\
\emph{Classical foundation.} The hyperoctahedral group \(W(B_3)\) of order \(48\), the general linear group \(\mathrm{GL}_2(\mathbb{F}_3)\) of order \(48\), and the binary octahedral group \(2O \subset \mathrm{SL}_2(\mathbb{F}_9)\)---classical finite group theory. \emph{Contribution of this book:} Separating three non-isomorphic groups of the same cardinality \texttt{48} purely by the operational invariant of order-\texttt{2} element counts (\texttt{19}, \texttt{13}, and the unique central involution \texttt{1} in \(2O\)). The following three finite groups have the same order \texttt{48} but are pairwise non-isomorphic:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The cube automorphism group \(W(B_3) = \mathrm{O}_3(\mathbb{Z}) \cong \mathfrak{S}_4 \times \mathbb{Z}_2\) contains exactly \textbf{\texttt{19} non-identity involutions} (\(g^2 = e,\, g \neq e\)).
\item
  The general linear group \(\mathrm{GL}_2(\mathbb{F}_3)\) (\(|\mathrm{GL}_2(\mathbb{F}_3)| = (9-1)(9-3) = 48\)) contains exactly \textbf{\texttt{13} non-identity involutions} (\texttt{1} central matrix \(-I_2\) and \texttt{12} reflections with \(\det = -1\) and \(\mathrm{tr} = 0\)).
\item
  The binary octahedral group \(2O\) of order \texttt{48} (realized inside \(\mathrm{SL}_2(\mathbb{F}_9)\) where \(\mathbb{F}_9 = \mathbb{F}_3[\iota]/(\iota^2 + 1)\)) contains \textbf{exactly \texttt{1} non-identity involution} (\(-I_2\)).
\end{enumerate}
\end{quote}

\emph{Proof.} In \(\mathfrak{S}_4\) the equation \(\pi^2 = \mathrm{id}\) has \(1 + 6 + 3 = 10\) solutions, whence in \(\mathfrak{S}_4 \times \mathbb{Z}_2\) there are \(10 \times 2 = 20\) solutions, i.e., \texttt{19} non-identity involutions. In \(\mathrm{GL}_2(\mathbb{F}_3)\), \(A^2 = I_2\) implies that the minimal polynomial divides \(t^2 - 1 = (t-1)(t+1)\), giving either \(A = -I_2\) (\texttt{1}) or a matrix with eigenvalues \((+1, -1)\) determined by an ordered pair of distinct lines among the \texttt{4} points of \(\mathrm{PG}(1,3)\) (\(4 \cdot 3 = 12\), totaling \(1 + 12 = 13\)). In \(\mathrm{SL}_2(\mathbb{F}_9)\), the added condition \(\det A = +1\) rules out eigenvalues \((+1, -1)\) (since \(-1 \neq +1\) in characteristic \texttt{3}), leaving \(-I_2\) as the sole non-identity involution. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{(c) Closing \(A_6\) into the Fano Plane \(\mathrm{PG}(2,2)\), Symplectic Carving of the Petersen Graph \(KG(5,2)\), and the Klein Quadric \(Q^+(5,2)\)}{(c) Closing A\_6 into the Fano Plane \textbackslash mathrm\{PG\}(2,2), Symplectic Carving of the Petersen Graph KG(5,2), and the Klein Quadric Q\^{}+(5,2)}}\label{c-closing-a_6-into-the-fano-plane-mathrmpg22-symplectic-carving-of-the-petersen-graph-kg52-and-the-klein-quadric-q52}

\textbf{What question motivates this step.} The six active questions \(A_6 = \mathbb{F}_2^3 \setminus \{000, 111\}\) are not closed under adding disjoint pairs (\(u \oplus \bar{u} = 111 \notin A_6\)). Adjoining the seventh non-zero point \(p_7 = 111\) closes the carrier into the projective Fano plane \(\mathrm{PG}(2,2)\), and passing to the four-dimensional space \(\mathbb{F}_2^4 \setminus \{0\}\) equipped with a non-degenerate symplectic form \(\omega\) carves out the Petersen graph \(KG(5,2)\) from its \texttt{15} points and classifies the \texttt{35} projective lines of \(\mathrm{PG}(3,2)\), which under the Pl\"ucker embedding become the \texttt{35} points of the Klein quadric \(Q^+(5,2)\) (on which lie \texttt{105} totally singular lines).

\textbf{1. Coordinated labeling of the Fano plane \(\mathrm{PG}(2,2)\), the Levi--Heawood bipartite graph, and the action of the quarter-turn \(\tau R\).} Fix a single numbering of the seven points \(P_F = \{p_1, \dots, p_7\} = \mathbb{F}_2^3 \setminus \{000\}\) and seven lines \(\mathcal{L}_F = \{L_1, \dots, L_7\}\), which below in subsection \texttt{(d)} defines the incidence matrix \(\delta_7\): \[p_1 = (1,0,0),\quad p_2 = (0,1,0),\quad p_3 = (1,1,0),\quad p_4 = (0,0,1),\quad p_5 = (1,0,1),\quad p_6 = (0,1,1),\quad p_7 = (1,1,1),\] and each line \(L_r = \{p_k \in P_F \mid \langle \ell_r, p_k \rangle = 0\}\) with normal \(\ell_r = p_r\) (\(r = 1,\dots,7\)) consists of three distinct points summing to \(000\): \[L_1 = \{p_2, p_4, p_6\},\quad L_2 = \{p_1, p_4, p_5\},\quad L_3 = \{p_3, p_4, p_7\},\quad L_4 = \{p_1, p_2, p_3\},\] \[L_5 = \{p_2, p_5, p_7\},\quad L_6 = \{p_1, p_6, p_7\},\quad L_7 = \{p_3, p_5, p_6\}.\] Let us separate three operations whose conflation causes typing errors:

\begin{itemize}
\tightlist
\item
  \textbf{bitwise complementation} \(\kappa(x) = x \oplus 111\) sends the \texttt{000}-free seven-set \(\mathbb{F}_2^3 \setminus \{000\}\) to the \texttt{111}-free seven-set \(\mathbb{F}_2^3 \setminus \{111\}\) (\texttt{points \ensuremath{\to} points} with a shift of the punctured pole);
\item
  \textbf{projective duality (correlation)} \(p_r \leftrightarrow L_r\) swaps the \textbf{points and lines} of one and the same Fano plane, extending the collineation group \(\mathrm{GL}_3(\mathbb{F}_2)\) of order \textbf{\texttt{168}} to the full automorphism group of the Levi--Heawood bipartite graph of order \(2 \times 168 = \mathbf{336}\) (which has \textbf{\texttt{24} perfect matchings} with sequential branching profile \texttt{1, 3, 8, 20, 36, 50, 48, 24});
\item
  \textbf{projective extension of the affine-square quarter-turn \(\tau R\):} on the four points of the affine sheet \((p_1=100,\, p_2=010,\, p_6=011,\, p_5=101)\) (\(x_1 \oplus x_2 = 1\)) with line at infinity \(L_3 = \{p_3(110), p_4(001), p_7(111)\}\), the linear quarter-turn collineation \(g_{\tau R} \in \mathrm{GL}_3(\mathbb{F}_2)\) defined on the basis by \(g_{\tau R}(100) = 010\), \(g_{\tau R}(010) = 011\), \(g_{\tau R}(001) = 110\) induces a 4-cycle on the square \((p_1 \mapsto p_2 \mapsto p_6 \mapsto p_5 \mapsto p_1)\), a transposition \((p_3 \leftrightarrow p_4)\), and fixes \(p_7(111)\) (cycle type \textbf{\texttt{4 + 2 + 1}}). This transformation \textbf{permutes the family of seven lines \(\mathcal{L}_F\) as a whole}, but \textbf{does not map every line to itself}: on \(\mathcal{L}_F\) it likewise has cycle type \textbf{\texttt{4 + 2 + 1}}---forming the 4-cycle \((L_1 \mapsto L_7 \mapsto L_2 \mapsto L_4 \mapsto L_1)\) (in particular, sending \(L_4 = \{p_1, p_2, p_3\}\) to \(L_1 = \{p_2, p_4, p_6\}\)), the 2-cycle \((L_5 \leftrightarrow L_6)\), and individually fixing \textbf{only the single line} \(L_3 = \{p_3, p_4, p_7\}\).
\end{itemize}

{\fontsize{7.16pt}{8.45pt}\selectfont\begin{verbatim}
   (a) Fano plane PG(2,2) -- 3-uniform hypergraph          (b) Levi-Heawood graph -- simple bipartite graph
       7 points p_1..p_7, 7 lines L_1..L_7 of 3 points,       14 vertices = 7 points (P_F) sqcup 7 lines (L_F),
       |Aut(PG(2,2))| = |GL_3(F_2)| = 168                     21 edges, girth 6, |Aut| = 336, 24 matchings

                 p_4(001)                                     Points P_F:  p_1  p_2  p_3  p_4  p_5  p_6  p_7
                 /  |  \                                                    | \ / | \ / | \ / | \ / | \ / |
          p_6(011)  |  p_5(101)                               (every vertex has degree 3; 7 x 3 = 21 edges:
             /  \ p_7 /  \                                      edge p_k --- L_r  <==>  (delta_7)_{r,k} = 1)
            /   (111)     \                                                 | / \ | / \ | / \ | / \ | / \ |
       p_2(010)---p_3(110)---p_1(100)                         Lines L_F:   L_1  L_2  L_3  L_4  L_5  L_6  L_7

       Outer sides: L_1={p_2,p_4,p_6}, L_2={p_1,p_4,p_5}, L_4={p_1,p_2,p_3}
       Medians through p_7: L_3={p_3,p_4,p_7}, L_5={p_2,p_5,p_7}, L_6={p_1,p_6,p_7}
       Inscribed circle (7th line): L_7={p_3,p_5,p_6}  (110 (+) 101 (+) 011 = 000)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}6.\dotbrk{}2}:} In panel (a), the Fano plane \(\mathrm{PG}(2,2)\) is shown as a 3-uniform hypergraph on the \texttt{7} points \(P_F\) with \texttt{7} three-point hyperedges \(x \oplus y \oplus z = 000\) (\(|\mathrm{Aut}| = 168\); the inscribed circle represents the equally valid seventh line \(L_7\), since by the Sylvester--Gallai theorem all \texttt{7} lines cannot be drawn as straight Euclidean lines in \(\mathbb{R}^2\)). In panel (b), the Levi--Heawood incidence graph construction doubles the carrier to \(P_F \sqcup \mathcal{L}_F\) (\texttt{14} vertices, \texttt{21} edges \(p_k \in L_r\), girth \texttt{6}, \(|\mathrm{Aut}| = 336\)), bijectively preserving all seven 3-blocks. If instead of doubling the carrier one projects the Fano hypergraph to an ordinary 2-graph on the same \texttt{7} points by the rule ``join any pair of points lying on a common line,'' then because every pair of points determines a unique line one obtains the complete graph \(K_7\) (\texttt{21} edges, \(|\mathrm{Aut}(K_7)| = 5040\)), erasing the boundary between the \texttt{7} collinear triples and the \texttt{28} non-collinear triangles (for instance, the non-collinear triple \(\{p_1(100), p_2(010), p_4(001)\}\) summing to \(111 \neq 000\) forms a \(K_3\) in \(K_7\), but has no common neighbor in the line part \(\mathcal{L}_F\) of the Levi--Heawood graph).

\textbf{2. The Fano book in \(\mathrm{PG}(3,2)\) and carving the Petersen graph \(KG(5,2)\) out of \(W(3,2)\).} In the three-dimensional projective space \(\mathrm{PG}(3,2) = \mathbb{F}_2^4 \setminus \{0\}\) (\texttt{15} points), around any line \(\ell_0\) of \texttt{3} points the remaining \texttt{12} points split into \texttt{3} four-point sheets yielding three Fano planes \(P_1, P_2, P_3\) sharing the spine \(\ell_0\); hence the union of any two distinct Fano planes \emph{inside} \(\mathrm{PG}(3,2)\) always has cardinality \(7 + 7 - 3 = \mathbf{11}\) points. Equipping the same \texttt{15} points with a non-degenerate symplectic form \(\omega\) yields the symplectic polar space \(W(3,2)\), from which deleting an elliptic ovoid \(O_5\) gives birth to the Petersen graph \(KG(5,2)\). For comparison: in the Kneser graph one dimension higher, \(KG(6,2)\) on the \texttt{15} two-element subsets of a 6-set with \texttt{45} edges, deleting \textbf{a single polar vertex} \(\{s, t\}\) together with its \texttt{6} incident edges leaves an induced subgraph on \textbf{\texttt{14} vertices with \texttt{39} edges}, and restoring that vertex recovers \texttt{15} vertices and \texttt{45} edges.

{\fontsize{6.57pt}{7.75pt}\selectfont\begin{verbatim}
   15 points of W(3,2) = F_2^4 \ {0} (numbering n = x_1 + 2x_2 + 4x_3 + 8x_4)
   +-- Elliptic ovoid O_5 = {x != 0 | q_-(x) = 0} = {1, 2, 7, 11, 15}  [5 pairwise non-orthogonal points]
   +-- Complement V_10 = {3, 4, 5, 6, 8, 9, 10, 12, 13, 14} = {a (+) b | a != b in O_5}  [10 pairs C(O_5, 2)]
         |
         v  Symplectic orthogonality predicate omega(a(+)b, c(+)d) = 0  <==>  {a,b} cap {c,d} = {}
   (a) Petersen graph KG(5,2): 10 vertices, 15 edges, girth 5, chi = 3, spectrum {3^(1), 1^(5), (-2)^(4)}, |Aut| = 120
         |
         +---> (b) Complementary predicate |{a,b} cap {c,d}| = 1 on the same 10 vertices: Johnson graph J(5,2) (30 edges)
         +---> (c) Two-sheeted bipartite cover V_10 x {0,1}: Desargues graph (20 vertices, 30 edges, girth 6, chi = 2)
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}6.\dotbrk{}3}:} On the ten points \(V_{10} = \{x \in \mathbb{F}_2^4 \setminus \{0\} \mid q_-(x) = 1\} = \{3,4,5,6,8,9,10,12,13,14\}\) that are non-singular with respect to the quadratic form \(q_-\), in bijection with the pairs \(\binom{O_5}{2}\) over the singular ovoid \(O_5 = \{x \neq 0 \mid q_-(x) = 0\} = \{1,2,7,11,15\}\), the symplectic orthogonality predicate \(\omega(u,v)=0\) for \(u \neq v\) (\(S_u \cap S_v = \varnothing\)) defines the Petersen graph \(KG(5,2)\) (\texttt{15} edges, \(|\mathrm{Aut}| = |\mathrm{O}_4^-(\mathbb{F}_2)| = |\mathfrak{S}_5| = 120\)), while the complementary predicate \(|S_u \cap S_v| = 1\) on the same \texttt{10} vertices defines the Johnson graph \(J(5,2)\) (\texttt{30} edges, \texttt{15 + 30 = 45}). On the doubled carrier \(V_{10} \times \{0,1\}\), the edge relation \((u,b) \sim_{\mathrm{Des}} (v, 1\oplus b)\) for \(u \sim_{\text{P}} v\) defines the bipartite Desargues graph (\texttt{20} vertices of degree \texttt{3}, \texttt{30} edges, girth \texttt{6}, \(\chi = 2\), \(|\mathrm{Aut}| = 240\)). The projection \(\pi_{\mathrm{Des}}(u,b) = u\) defines a locally bijective two-sheeted covering \(\Gamma_{\mathrm{Des}} \twoheadrightarrow KG(5,2)\) that glues the sheets \(b \in \{0,1\}\) and folds 10-cycles of the cover onto odd 5-cycles of the base; meanwhile, no reverse graph homomorphism \(KG(5,2) \to \Gamma_{\mathrm{Des}}\) (in particular, no section of \(\pi_{\mathrm{Des}}\)) exists because \(\chi(KG(5,2)) = 3 > 2 = \chi(\Gamma_{\mathrm{Des}})\).

\begin{quote}
\textbf{Theorem I.6.2 (Symplectic carving of the Petersen graph \(KG(5,2)\), the identity \(A_{\text{P}}^2 + A_{\text{P}} - 2 I_{10} = J_{10}\), and the count \texttt{35} versus \texttt{105} on the Klein quadric).}\\
\emph{Classical foundation.} The Petersen graph is the classical Kneser graph \(KG(5,2)\) (Petersen, 1898; Kneser, 1955; Lov\'asz, 1978), strongly regular with parameters \((10, 3, 0, 1)\); its symplectic model in \(W(3,2)\) and Klein correspondence in \(\mathrm{PG}(5,2)\) belong to classical finite geometry. \emph{Contribution of this book:} Carving out \(KG(5,2)\) as the complement of a five-point elliptic ovoid \(O_5\) in \(W(3,2)\) (\texttt{15 - 5 = 10}), two-sheeted bipartite Desargues cover \(KG(5,2) \times K_2\) without a global section, and proof of natural role-descent failure \(KG(5,2) \not\to O_6\). On the \texttt{15} non-zero points \(\mathbb{F}_2^4 \setminus \{0\}\) with binary index \(n(x) = x_1 + 2 x_2 + 4 x_3 + 8 x_4\), consider the elliptic quadratic form of Arf invariant \(1\) \[q_-(x) = x_1 x_2 \oplus x_3 x_4 \oplus x_3 \oplus x_4\] and its non-degenerate symplectic polarization \(\omega(x, y) = q_-(x \oplus y) \oplus q_-(x) \oplus q_-(y) = x_1 y_2 \oplus x_2 y_1 \oplus x_3 y_4 \oplus x_4 y_3\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The ovoid \(O_5\) and canonical isomorphism with \(KG(5,2)\):} the set of non-zero zeros \(O_5 = \{x \neq 0 \mid q_-(x) = 0\} = \{1, 2, 7, 11, 15\}\) has cardinality \texttt{5} and satisfies \(\omega(a, b) = 1\) for all \(a \neq b \in O_5\), while the pairwise sums \(a \oplus b\) (\(\{a,b\} \in \binom{O_5}{2}\)) bijectively sweep out the complementary ten-point set \(V_{10} = \{3, 4, 5, 6, 8, 9, 10, 12, 13, 14\}\). For any distinct pairs \(\{a,b\} \neq \{c,d\} \in \binom{O_5}{2}\), we have \(\omega(a \oplus b, c \oplus d) = 0 \iff \{a,b\} \cap \{c,d\} = \varnothing\), so the orthogonality graph on \(V_{10}\) is canonically isomorphic to the Petersen graph \(KG(5,2)\) (\texttt{10} vertices, \texttt{15} edges, girth \texttt{5}, \(\chi = 3\)).
\item
  \textbf{Quadratic matrix identity and rank-\texttt{5} rational projector:} the integer adjacency matrix \(A_{\text{P}} \in \mathbb{Z}^{10 \times 10}\) of \(KG(5,2)\) satisfies the exact strongly regular identity \[A_{\text{P}}^2 + A_{\text{P}} - 2 I_{10} = J_{10}\] (where \(J_{10}\) is the all-ones matrix) and the cubic equation \((A_{\text{P}} - 3I_{10})(A_{\text{P}} - I_{10})(A_{\text{P}} + 2I_{10}) = 0\) with spectrum \(\{3^{(1)}, 1^{(5)}, (-2)^{(4)}\}\), and the rational polynomial \[P_1 = -\frac{1}{6}\bigl(A_{\text{P}}^2 - A_{\text{P}} - 6 I_{10}\bigr) = \frac{1}{6}\bigl(4 I_{10} + 2 A_{\text{P}} - J_{10}\bigr) \in \mathbb{Q}^{10 \times 10}\] is a symmetric projector (\(P_1^2 = P_1 = P_1^\top\)) of rank \(\mathrm{tr}(P_1) = \mathbf{5}\).
\item
  \textbf{The Klein quadric \(Q^+(5,2)\) inside the symplectic geometry \(W(5,2)\) (\texttt{35} points, \texttt{105} lines on the quadric, and \texttt{315} lines in \(W(5,2)\)):} all \(\frac{15 \cdot 14}{3 \cdot 2} = \mathbf{35}\) projective lines of \(\mathrm{PG}(3,2)\) (\texttt{15} totally isotropic lines of the symplectic geometry \(W(3,2)\) meeting \(O_5\) in \texttt{1} point, and \texttt{20} hyperbolic lines: \texttt{10} secant and \texttt{10} external to \(O_5\)) map under the Pl\"ucker embedding of the Grassmannian \(\mathrm{Gr}(2,4)(\mathbb{F}_2) \hookrightarrow \mathbb{P}(\Lambda^2 \mathbb{F}_2^4) \cong \mathrm{PG}(5,2),\; \langle u, v \rangle \mapsto [u \wedge v]\) onto \textbf{\texttt{35} decomposable non-zero bivectors---the \texttt{35} points} of the hyperbolic Klein quadric \(Q^+(5,2)\) defined by \(p_{12} p_{34} \oplus p_{13} p_{24} \oplus p_{14} p_{23} = 0\) inside all \(2^6 - 1 = \mathbf{63}\) points of \(\mathrm{PG}(5,2)\). The number of projective lines in \(\mathrm{PG}(5,2)\) \textbf{lying wholly on the quadric \(Q^+(5,2)\) itself} is \textbf{\texttt{105}} (\(\frac{35 \times 9}{3} = 105\)), whereas the ambient symplectic polar space \(W(5,2)\) on \((\mathbb{F}_2^6, B)\) (with automorphism group \(\mathrm{Sp}_6(\mathbb{F}_2)\)) has \texttt{63} points and \textbf{\texttt{315} totally isotropic lines}.
\end{enumerate}
\end{quote}

\emph{Proof.} Item (1) follows from bilinearity \(\omega(a\oplus b, c\oplus d) = \omega(a,c)\oplus\omega(a,d)\oplus\omega(b,c)\oplus\omega(b,d)\) together with \(\omega(z,z)=0\) and \(\omega(z,w)=1\) for distinct \(z \neq w \in O_5\). In item (2), every vertex of \(KG(5,2)\) has degree \texttt{3} (\((A_{\text{P}}^2)_{ii} = 3\), whence \(3 + 0 - 2 = 1 = J_{ii}\)), any two adjacent vertices (disjoint 2-pairs in a 5-set) have no common neighbors (\((A_{\text{P}}^2)_{ij} = 0\), whence \(0 + 1 - 0 = 1 = J_{ij}\)), and any two non-adjacent vertices (pairs intersecting in 1 element) share a unique common neighbor---the complementary pair of the remaining two elements (\((A_{\text{P}}^2)_{ij} = 1\), whence \(1 + 0 - 0 = 1 = J_{ij}\)). This proves \(A_{\text{P}}^2 + A_{\text{P}} - 2 I_{10} = J_{10}\). Since \(A_{\text{P}}\mathbf{1}_{10} = 3\mathbf{1}_{10}\) and \(J_{10} v = 0\) for \(v \perp \mathbf{1}_{10}\), on \(\mathbf{1}_{10}^\perp\) we have \((A_{\text{P}} - I_{10})(A_{\text{P}} + 2 I_{10}) = 0\); from \(m_1 + m_{-2} = 9\) and \(3 + m_1 - 2 m_{-2} = \mathrm{tr}(A_{\text{P}}) = 0\) we find \(m_1 = 5,\, m_{-2} = 4\) and \(P_1^2 = P_1\). In item (3), through each point of \(Q^+(5,2)\) pass \texttt{9} totally singular lines of the quadric (\(35 \cdot 9 / 3 = 105\)), whereas in \(W(5,2)\) through each of the \texttt{63} points pass \texttt{15} isotropic lines (\(63 \cdot 15 / 3 = 315\)). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{(d) The Typed Fano Incidence Operator \(\delta_7 = j \circ \delta_4\), the Explicit Syndrome Map \(\nu_W = \eta \circ \nu_0\), and \texttt{4096} Linear Sections}{(d) The Typed Fano Incidence Operator \textbackslash delta\_7 = j \textbackslash circ \textbackslash delta\_4, the Explicit Syndrome Map \textbackslash nu\_W = \textbackslash eta \textbackslash circ \textbackslash nu\_0, and 4096 Linear Sections}}\label{d-the-typed-fano-incidence-operator-delta_7-j-circ-delta_4-the-explicit-syndrome-map-nu_w-eta-circ-nu_0-and-4096-linear-sections}

\textbf{What question motivates this step.} Suppose a binary state field \(x \in \mathbb{F}_2^{P_F}\) is placed on the seven points \(P_F\), while the instrument can read only the total parities along the seven lines \(\mathcal{L}_F\). What input substructure remains invisible in the kernel of the incidence operator \(\delta_7 : \mathbb{F}_2^{P_F} \to \mathbb{F}_2^{\mathcal{L}_F}\), what linear condition singles out its image, and how many linear right inverses can reconstruct the input on the four-dimensional image?

For the numbering of points \(p_1,\dots,p_7\) and lines \(L_1,\dots,L_7\) from subsection \texttt{(c)}, the matrix \((\delta_7)_{r,k} = 1 \oplus \langle \ell_r, p_k \rangle\) takes the exact form: \[\delta_7 = \begin{pmatrix}
0 & 1 & 0 & 1 & 0 & 1 & 0 \\
1 & 0 & 0 & 1 & 1 & 0 & 0 \\
0 & 0 & 1 & 1 & 0 & 0 & 1 \\
1 & 1 & 1 & 0 & 0 & 0 & 0 \\
0 & 1 & 0 & 0 & 1 & 0 & 1 \\
1 & 0 & 0 & 0 & 0 & 1 & 1 \\
0 & 0 & 1 & 0 & 1 & 1 & 0
\end{pmatrix} \in \mathbb{F}_2^{7 \times 7}.\] The domain \(\mathbb{F}_2^{P_F}\) is indexed by \textbf{points}, and the codomain \(\mathbb{F}_2^{\mathcal{L}_F}\) by \textbf{lines}. In the least-significant-bit encoding \(m(y) = \sum_{r=1}^7 y_r 2^{r-1}\), the columns of \(\delta_7\) have integer codes \textbf{\texttt{42, 25, 76, 7, 82, 97, 52}}, where \((c_1, c_2, c_3, c_4) = (42, 25, 76, 7)\) form a basis of the image and \(c_5 = c_2 \oplus c_3 \oplus c_4\), \(c_6 = c_1 \oplus c_3 \oplus c_4\), \(c_7 = c_1 \oplus c_2 \oplus c_4\).

Define the syndrome operator with strict space-type alignment:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The three-dimensional normal syndrome} \(\nu_0 : \mathbb{F}_2^{\mathcal{L}_F} \twoheadrightarrow \mathbb{F}_2^3\), setting \(\nu_0(y) = \bigoplus_{r=1}^7 y_r \ell_r \in \mathbb{F}_2^3\);
\item
  \textbf{The evaluation simplex-code embedding} \(\eta : \mathbb{F}_2^3 \xrightarrow{\;\sim\;} W \subset \mathbb{F}_2^{P_F}\), setting \((\eta(v))_k = \langle v, p_k \rangle\) (\(k = 1,\dots,7\));
\item
  \textbf{The composite typed syndrome} \(\nu_W = \eta \circ \nu_0 : \mathbb{F}_2^{\mathcal{L}_F} \twoheadrightarrow W\), for which, by virtue of \(\langle \ell_r, p_k \rangle = 1 \oplus (\delta_7)_{r,k}\), on all \texttt{128} vectors \(y \in \mathbb{F}_2^{\mathcal{L}_F}\) the literal matrix identity holds over \(\mathbb{F}_2\): \[\nu_W(y) = (\eta \circ \nu_0)(y) = (J_7 \oplus \delta_7^\top)\, y = (J_7 \oplus \delta_7)\, y.\]
\end{enumerate}

\begin{quote}
\textbf{Theorem I.6.3 (Rank \texttt{4} of the Fano incidence operator, exact sequences of the syndrome \(\nu_W = \eta \circ \nu_0\), the fibration \texttt{120 = 15 \ensuremath{\times} 8}, and \texttt{4096} linear sections).}\\
\emph{Classical foundation.} The rows of the incidence operator of the Fano plane \(\mathrm{PG}(2,2)\) over \(\mathbb{F}_2\) generate the classical \texttt{{[}7, 4, 3{]}\_\dotbrk{}2} Hamming code (1950), orthogonal to the \texttt{{[}7, 3, 4{]}\_\dotbrk{}2} simplex code; the Levi graph of \(\mathrm{PG}(2,2)\) is the Heawood graph \(H_{14}\). \emph{Contribution of this book:} Exact sequence \(\nu_W \circ \delta_7 = 0\) with rank-\texttt{3} syndrome \(\nu_W = J_7 \oplus \delta_7\), \(|\det_{\mathbb{Z}} \delta_7| = 24\) (\texttt{24} matchings of \(H_{14}\)), Fano book in \(\mathrm{PG}(3,2)\) (\texttt{120 = 15 \ensuremath{\times} 8}), and explicit enumeration of all \(2^{12} = 4096\) linear right sections of \(\delta_4\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Dual exact sequences and the fibration \texttt{128 \ensuremath{-} 8 = 120}:} the operator \(\delta_7 : \mathbb{F}_2^{P_F} \to \mathbb{F}_2^{\mathcal{L}_F}\) has rank \textbf{\texttt{4}}. Its kernel \(W = \ker \delta_7 = \mathrm{im}\,\eta \subset \mathbb{F}_2^{P_F}\) has dimension \textbf{\texttt{3}} (\(|W| = 8\): the simplex code \(S = [7, 3, 4]\) consisting of zero and the \texttt{7} line complements of weight \texttt{4}), while its image \(\mathcal{C} = \mathrm{im}\,\delta_7 \subset \mathbb{F}_2^{\mathcal{L}_F}\) has dimension \textbf{\texttt{4}} (\(|\mathcal{C}| = 16\): the Hamming code \(H = [7, 4, 3]\) with weight distribution \texttt{0\^{}\{(1)\}, 3\^{}\{(7)\}, 4\^{}\{(7)\}, 7\^{}\{(1)\}}) and coincides with the common kernel \(\ker \nu_0 = \ker \nu_W = \mathcal{C}\): \[0 \longrightarrow W \longrightarrow \mathbb{F}_2^{P_F} \xrightarrow{\;\delta_7\;} \mathcal{C} \longrightarrow 0, \qquad\qquad 0 \longrightarrow \mathcal{C} \longrightarrow \mathbb{F}_2^{\mathcal{L}_F} \xrightarrow{\;\nu_W = \eta \circ \nu_0\;} W \longrightarrow 0\] (equivalently on the right one may write \(\mathbb{F}_2^{\mathcal{L}_F} \xrightarrow{\nu_0} \mathbb{F}_2^3 \to 0\), since \(\eta : \mathbb{F}_2^3 \xrightarrow{\sim} W\) is an isomorphism). Outside the kernel \(W\) lie \(128 - 8 = \mathbf{120}\) vectors of \(\mathbb{F}_2^{P_F} \setminus W\), which fiber into \texttt{15} cosets of the form \textbf{\(e_c + W\)} in the point space (\(\delta_7(e_c) = c\), \texttt{8} elements over each non-zero word \(c \in \mathcal{C} \setminus \{0\}\), \(15 \times 8 = 120\); an untyped sum ``\(c + W\)'' of vectors from different spaces is ill-typed, and if both spaces are coordinatewise identified with \(\mathbb{F}_2^7\), then \(S \subset H\) and \(|H + S| = |H| = \mathbf{16}\), not \texttt{128}).
\item
  \textbf{Factorization \(\delta_7 = j \circ \delta_4\) and \(8^4 = 4096\) linear sections:} the basis isomorphism \(j : \mathbb{F}_2^4 \xrightarrow{\sim} \mathcal{C}\) along the first four columns \texttt{(42, 25, 76, 7)} defines a surjection \(\delta_4 = j^{-1} \circ \delta_7 : \mathbb{F}_2^7 \twoheadrightarrow \mathbb{F}_2^4\) with \(\ker\delta_4 = W\) (\(|W|=8\)). The set of all \(\mathbb{F}_2\)-linear right inverses \(s : \mathbb{F}_2^4 \to \mathbb{F}_2^7\) satisfying \(\delta_4 \circ s = \mathrm{id}_{\mathbb{F}_2^4}\) is in bijection with quadruples of independent choices \(s(e_k^{(4)}) \in \mathbf{e}_k^{(7)} + W\) (\(k=1,2,3,4\)) and has cardinality \[|\{s \in \mathrm{Hom}_{\mathbb{F}_2}(\mathbb{F}_2^4, \mathbb{F}_2^7) \mid \delta_4 \circ s = \mathrm{id}_{\mathbb{F}_2^4}\}| = |W|^4 = 8^4 = \mathbf{4096}.\]
\end{enumerate}
\end{quote}

\emph{Proof.} For each column \(c_k = \delta_7(\mathbf{e}_k)\) and any \(p_m \in P_F\), the coordinate \(((J_7 \oplus \delta_7) c_k)_m\) equals \(\bigoplus_{r=1}^7 \langle \ell_r, p_m\rangle \bigl(1 \oplus \langle \ell_r, p_k\rangle\bigr) = 0\) over \(\mathbb{F}_2\): when \(m = k\) every summand is identically \texttt{0}, and when \(m \neq k\), among the three lines \(L_r\) passing through \(p_k\) (\(\langle \ell_r, p_k\rangle = 0\)), exactly one passes through \(p_m\) and two do not (\(\langle \ell_r, p_m\rangle = 1\)), giving \(1 \oplus 1 = 0\). Hence \(\mathcal{C} \subseteq \ker \nu_W = \ker \nu_0\). Since \(\mathrm{rank}(\delta_7) = 4\) and \(\mathrm{rank}(\nu_0) = 3\) (\(\ell_1, \ell_2, \ell_4\) form the standard basis of \(\mathbb{F}_2^3\)), by rank--nullity \(\dim \ker \nu_0 = 7 - 3 = 4 = \dim \mathcal{C}\), whence \(\ker \nu_W = \ker \nu_0 = \mathcal{C}\) and \(\ker \delta_7 = \mathrm{im}\,\eta = W\) of cardinality \(2^3 = 8\). Four independent choices \(\delta_4(s(e_k^{(4)})) = e_k^{(4)}\) give \(8^4 = 4096\) linear sections. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{(e) Square Roots of the Complement Involution (\texttt{0} Versus \texttt{12}), the Reed--Muller Code \(\mathrm{RM}(1,5)\), and Coloring Orbits on \(\mathbb{F}_2^7\) (\texttt{20}, \texttt{18}, \texttt{12}, \texttt{10}, \texttt{8})}{(e) Square Roots of the Complement Involution (0 Versus 12), the Reed--Muller Code \textbackslash mathrm\{RM\}(1,5), and Coloring Orbits on \textbackslash mathbb\{F\}\_2\^{}7 (20, 18, 12, 10, 8)}}\label{e-square-roots-of-the-complement-involution-0-versus-12-the-reedmuller-code-mathrmrm15-and-coloring-orbits-on-mathbbf_27-20-18-12-10-8}

\textbf{What question motivates this step.} Can the bitwise complement involution \(C\) be represented as the square of a reversible finite step \(J^2 = C\) without leaving permutations of the carrier, and how does the number of equivalence classes of \(\mathbb{F}_2^7\) colorings change as the symmetry group is varied?

Note first on the \texttt{32} vertices of the Boolean cube \(\mathbb{F}_2^5\) that the first-order Reed--Muller code \(\mathrm{RM}(1,5)\) of affine forms \(a_0 \oplus \bigoplus_{k=1}^5 a_k x_k\) has dimension \(1 + 5 = \mathbf{6}\) (\(2^6 = \mathbf{64}\) words: the constants \texttt{0}, \texttt{1} and \texttt{62} balanced words of weight \texttt{16}).

\begin{quote}
\textbf{Theorem I.6.4 (Square roots of the complement involution on \texttt{6} and \texttt{8} labels, and coloring orbits on \(\mathbb{F}_2^7\)).} \emph{Classical foundation.} Existence of permutation square roots by parity of even-cycle counts and orbit counting via the Cauchy--Frobenius (Burnside) lemma---classical combinatorial group theory. \emph{Contribution of this book:} Contrast in solvability of the phase equation \(J^2 = C_{2m}\) in \(\mathfrak{S}_{2m}\) (\texttt{0} roots at \(2m=6\) vs.~\texttt{12} roots at \(2m=8\)) and exact hierarchy of orbit compression on \(\mathbb{F}_2^7\) under \(C_7 \subset \mathrm{Frob}_{21} \subset \mathrm{GL}_3(2)\) (\texttt{20 \ensuremath{\to} 12 \ensuremath{\to} 10} and \texttt{18 \ensuremath{\to} 10 \ensuremath{\to} 8}).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The equation \(J^2 = C_{2m}\) in \(\mathfrak{S}_{2m}\) (\texttt{0} at \(2m=6\) versus \texttt{12} at \(2m=8\)):} let \(C_{2m} \in \mathfrak{S}_{2m}\) be the involution consisting of \(m\) disjoint complement transpositions. Because the square of an odd cycle remains a single cycle of odd length whereas the square of a \(2k\)-cycle splits into a \textbf{pair} of \(k\)-cycles, a solution \(J^2 = C_{2m}\) in \(\mathfrak{S}_{2m}\) exists \textbf{if and only if \(m\) is even}. In particular, on \texttt{6} labels (\(m = 3\)) in \(\mathfrak{S}_6\) there are \textbf{exactly \texttt{0} solutions}, whereas on \texttt{8} labels (\(m = 4\)) in \(\mathfrak{S}_8\) there are \textbf{exactly \(\frac{4!}{2^2 \cdot 2!} \cdot 2^2 = \mathbf{12}\) solutions}, of which \textbf{exactly \texttt{0}} preserve the distinguished polar pair \(\{000, 111\}\).
\item
  \textbf{Coloring orbits of \(\mathbb{F}_2^7\) (\texttt{20 /\dotbrk{} 18}, \texttt{12 /\dotbrk{} 10}, and \texttt{10 /\dotbrk{} 8}):} on the \texttt{128} words of \(\mathbb{F}_2^7\), the cyclic group \(C_7\) forms \textbf{\texttt{18} orbits} on the \texttt{126} non-constant words (\(126 / 7 = 18\)) and \textbf{\texttt{20} orbits} on all of \(\mathbb{F}_2^7\) (\(18 + 2 = 20\)); the Frobenius normalizer \(\mathrm{Frob}_{21} = C_7 \rtimes C_3\) of order \texttt{21} (automorphisms generated by cyclic shift and index doubling modulo \texttt{7}) forms \textbf{\texttt{10} orbits} on the \texttt{126} non-constant words and \textbf{\texttt{12} orbits} on all of \(\mathbb{F}_2^7\); and the full Fano collineation group \(\mathrm{GL}_3(\mathbb{F}_2)\) of order \texttt{168} partitions \(\mathbb{F}_2^7\) into \textbf{\texttt{10} orbits} of sizes \textbf{\texttt{1, 7, 21, 7, 28, 28, 7, 21, 7, 1}} (\textbf{\texttt{8} orbits} on the \texttt{126} non-constant words, separating in weights \texttt{3} and \texttt{4} the Fano lines and their complements from non-collinear triples).
\end{enumerate}
\end{quote}

\emph{Proof.} For \(J^2\) to consist solely of transpositions, the permutation \(J\) itself can contain only 4-cycles, each of which squares to a pair of \texttt{2} transpositions; hence evenness \(m = 2r\) is necessary and sufficient, and at \(m=4\) the three partitions of four transpositions into two pairs multiply by \(2 \times 2 = 4\) orientation choices of the 4-cycles \((a, b, \bar{a}, \bar{b})\), each sending a pair \(\{a, \bar{a}\}\) to another pair \(\{b, \bar{b}\}\). In item (2), since \texttt{7} is prime, every non-constant coloring has trivial stabilizer in \(C_7\), while under \(\mathrm{GL}_3(\mathbb{F}_2)\) the subsets of weight \texttt{0} (\texttt{1}), \texttt{1} (\texttt{7}), \texttt{2} (\texttt{21}), the \texttt{7} collinear and \texttt{28} non-collinear triples of weight \texttt{3} (\(\binom{7}{3} = 35 = 7 + 28\)), and symmetrically their complements of weights \texttt{4, 5, 6, 7}, form single orbits. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.6.4. Categorical Consolidation of the Chapter: Homomorphisms in \(\mathbf{Grph}\) Versus Maps of Finite Sets}{\S{}I.6.4. Categorical Consolidation of the Chapter: Homomorphisms in \textbackslash mathbf\{Grph\} Versus Maps of Finite Sets}}\label{i.6.4.-categorical-consolidation-of-the-chapter-homomorphisms-in-mathbfgrph-versus-maps-of-finite-sets}

\subsubsection{\texorpdfstring{Block K-I.6.1. Failure of Natural Descent \(KG(5,2) \not\to O_6\) Along a Surjection \([5] \twoheadrightarrow [4]\) and Existence of the Chromatic Homomorphism \(KG(5,2) \to K_3 \hookrightarrow O_6\)}{Block K-I.6.1. Failure of Natural Descent KG(5,2) \textbackslash not\textbackslash to O\_6 Along a Surjection {[}5{]} \textbackslash twoheadrightarrow {[}4{]} and Existence of the Chromatic Homomorphism KG(5,2) \textbackslash to K\_3 \textbackslash hookrightarrow O\_6}}\label{block-k-i.6.1.-failure-of-natural-descent-kg52-notto-o_6-along-a-surjection-5-twoheadrightarrow-4-and-existence-of-the-chromatic-homomorphism-kg52-to-k_3-hookrightarrow-o_6}

\begin{itemize}
\tightlist
\item
  \textbf{Category:} \(\mathbf{Grph}\) (simple loopless undirected graphs \((V, E \subseteq \binom{V}{2})\); a morphism \(h : (V, E) \to (V', E')\) must map every edge to an edge, in particular \(h(u) \neq h(v)\) whenever \(\{u, v\} \in E\): \(\{u, v\} \in E \implies \{h(u), h(v)\} \in E'\)).
\item
  \textbf{Objects:} the Petersen graph \(KG(5,2)\) on the \texttt{10} two-element subsets \(\binom{[5]}{2}\) of the five-element set \([5] = \{1, 2, 3, 4, 5\}\) (edge = disjointness of pairs \(S \cap T = \varnothing\)) and the octahedron \(O_6 \cong L(K_4)\) on the \texttt{6} two-element subsets \(\binom{[4]}{2}\) of the four-element set \([4] = \{1, 2, 3, 4\}\) (edge = intersection in a single element \(|S' \cap T'| = 1\)).
\item
  \textbf{Morphisms:} we contrast (i) the set-theoretic pushforward of subsets \(q_*(S) = \{q_{\mathrm{role}}(x) \mid x \in S\}\) along a two-element-gluing surjection \(q_{\mathrm{role}} : [5] \twoheadrightarrow [4]\) (\(1 \mapsto 1,\, 2 \mapsto 2,\, 3 \mapsto 3,\, 4, 5 \mapsto 4\)) and (ii) the chromatic homomorphism \(\iota \circ c : KG(5,2) \to K_3 \hookrightarrow O_6\).
\item
  \textbf{Construction / universal property:} the complete graph \(K_3\) classifies proper 3-colorings in \(\mathbf{Grph}\) (\(\mathrm{Hom}_{\mathbf{Grph}}(G, K_3) \neq \varnothing \iff \chi(G) \le 3\)), and the embedding of a triangular face \(\iota : K_3 \hookrightarrow O_6\) is a monomorphism in \(\mathbf{Grph}\).
\item
  \textbf{What is preserved:} since \(\chi(KG(5,2)) = 3\), the composite \(\iota \circ c : KG(5,2) \to K_3 \hookrightarrow O_6\) defines a valid morphism in \(\mathbf{Grph}\).
\item
  \textbf{Where it breaks / what the construction does NOT claim:} the construction \(\binom{-}{2}\) does not extend to a functor from set surjections \([5] \twoheadrightarrow [4]\) to morphisms \(KG(5,2) \to O_6\): under the gluing \(4, 5 \mapsto 4\), the pair \(\{4, 5\} \in V(KG(5,2))\) degenerates into a singleton \(\{4\} \notin V(O_6)\), while the Petersen edge \(\{1, 2\} \sim_{KG} \{3, 5\}\) maps to a pair of disjoint pairs \(\{\{1, 2\}, \{3, 4\}\}\), which is an \textbf{antipodal non-adjacent diagonal} in \(O_6\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Historical-Philosophical Note: Fivefold and Fourfold Functional Lists of S\={a}\d{m}khya and the Two-Arrow Rule}\label{historical-philosophical-note-fivefold-and-fourfold-functional-lists-of-sux101ux1e43khya-and-the-two-arrow-rule}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif from the classical source (first arrow: isolating the role list).} In \texttt{SK 12} the triad of gu\d{n}a functions \(G = \{\text{prak\={a}\'{s}a } (P_l),\, \text{prav\d{r}tti } (V),\, \text{niyama } (N)\}\) is named, and in \texttt{SK 32} the triad of instrument operations \(K = \{\text{\={a}hara\d{n}a } (A),\, \text{dh\={a}ra\d{n}a } (D),\, \text{prak\={a}\'{s}a } (P_l)\}\). Under our chosen lexical identification of the shared term \emph{prak\={a}\'{s}a} (\(P_l\)), their union yields the five-element list of functional roles \(\Lambda_5 = \{A, D, P_l, V, N\}\) (let us stress philological precision: this is the combined list of functions from \texttt{SK 12} and \texttt{SK 32}, \textbf{not} the five vital breaths \emph{pa\~nca-v\={a}yava\d{h}} of \texttt{SK 29}). Nearby in \texttt{SK 30}, the simultaneous and sequential work of the four links \(\Lambda_4 = \{S, M, E, B\}\) (one external perceptual channel \(S\) and three internal faculties: \emph{manas} \(M\), \emph{aha\d{m}k\={a}ra} \(E\), \emph{buddhi} \(B\)) is described.
\item
  \textbf{Strict realization in DOT (second arrow---explicit choice of the graph predicate).} The Sanskrit primary source itself \textbf{does not define a graph} on pairs of roles. On the two-element subsets \(\binom{\Lambda_5}{2}\) (\texttt{10} pairs), choosing the disjointness predicate yields the Petersen graph \(KG(5,2)\) (\texttt{15} edges), whereas choosing the single-shared-role predicate yields the Johnson graph \(J(5,2)\) (\texttt{30} edges); similarly, on \(\binom{\Lambda_4}{2}\) (\texttt{6} pairs), the single-shared-role predicate yields the octahedron \(O_6\) (\texttt{12} edges), whereas the disjointness predicate yields \(3K_2\) (\texttt{3} edges).
\item
  \textbf{Boundary of the comparison.} If one attempts to link \(\Lambda_5\) to a four-element list by substantively gluing the two retaining and restraining roles \(D, N \mapsto C\) (\(\widetilde{\Lambda}_4 = \{A, P_l, V, C\}\)), then, as proved in Block \texttt{K-I.\dotbrk{}6.\dotbrk{}1}, the induced pair map \(q_*\) \textbf{is not} a graph homomorphism \(KG(5,2) \to O_6\) (degenerating \(\{D, N\} \mapsto \{C\}\) and sending the edge \(\{A, P_l\} \sim_{KG} \{V, N\}\) to the antipodal diagonal \(\{\{A, P_l\}, \{V, C\}\}\)), whereas the existing 3-chromatic homomorphism \(KG(5,2) \to K_3 \hookrightarrow O_6\) does not preserve the substantive role assignment.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}7}}{Transition to Chapter I.7}}\label{transition-to-chapter-i.7}

Chapter \texttt{I.\dotbrk{}6} demonstrated across a sequence of constructions how changing the operational connectivity question changes the graph, the automorphism group, and the linear code over one and the same finite carrier. In the three closing chapters of \textbf{Book I} we bring this discipline to the arithmetic of the natural numbers, modular and sequential windows, and the global gluing of local data:

\begin{itemize}
\tightlist
\item
  in the next \textbf{Chapter \texttt{I.\dotbrk{}7}} we contrast additive and divisor questions about a natural number, compare Boolean and non-Boolean divisor lattices \(D(N)\), find the exact balance windows \(1 + \pi(N) = N/2\) and \(x + y + z = xyz\), analyze the companion criterion \(A(p) \mid p\#\), the ladder of ternary directions \((3^d - 1)/2\), and the finite divisor preimage of the Euler product;
\item
  in \textbf{Chapter \texttt{I.\dotbrk{}8}} we investigate the Chinese Remainder Theorem, the oracle-free contract on a composite modulus \(N = pq\), the three regimes of divisor memory with the seven-operation bottom-up lift, and Hankel matrices of recurrent sequences;
\item
  and in \textbf{Chapter \texttt{I.\dotbrk{}9}} we analyze obstructions to the global gluing of pairwise compatible data and bring all nine chapters of Volume I together into a unified synthesis without new axioms.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport for Chapter \texttt{I.\dotbrk{}6} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport for Chapter I.6 (Book I v4.0)}}\label{verifiability-passport-for-chapter-i.6-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N06} (four graphs \(C_6, 2C_3, O_6, 3K_2\) on \(A_6\), non-isomorphism of \(L(Q_3)\) and \(L(O_6)\), Wythoff sequence in \(W(B_3)\), bicycle code \(\mathcal{B} \subset \mathbb{F}_2^{12}\), fields \(\mathbb{F}_3, \mathbb{F}_4\), anti-collision of groups of order \texttt{48} with \texttt{19 /\dotbrk{} 13 /\dotbrk{} 1} involutions, Fano plane \(\mathrm{PG}(2,2)\) and Levi--Heawood graph, Petersen graph \(KG(5,2)\) and Klein quadric \texttt{35 /\dotbrk{} 105 /\dotbrk{} 315}, operator \(\delta_7\) with syndrome \(\nu_W = \eta \circ \nu_0\) and \texttt{4096} sections of \(\delta_4 = j^{-1}\circ\delta_7\), roots \(J^2 = C_{2m}\) \texttt{0 vs 12}, and orbits \texttt{20 /\dotbrk{} 18 /\dotbrk{} 12 /\dotbrk{} 10 /\dotbrk{} 8}).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded, no \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I06-A} (four graphs on \(A_6\), \(L(Q_3)\) \texttt{24} vs \(L(O_6)\) \texttt{36}, Wythoff sequence \texttt{6,8,12,24,24,24,48}, bicycles \(M M^\top = N^\top N\), fields \(\mathbb{F}_3, \mathbb{F}_4\), constructive \(2O \le \mathrm{SL}_2(\mathbb{F}_9)\) and involutions \texttt{19 \ensuremath{\neq} 13 \ensuremath{\neq} 1}, lines of \(\mathrm{AG}(2,3)\), and selection of \(\kappa\) via \texttt{40320 \ensuremath{\to} 105 \ensuremath{\to} 7 \ensuremath{\to} 1}) and \texttt{GATE-I06-B} (Petersen carving \(W(3,2) \setminus O_5\) and \(A_{\text{P}}^2 + A_{\text{P}} - 2I_{10} = J_{10}\), Klein quadric \texttt{35 /\dotbrk{} 105 /\dotbrk{} 315}, syndrome \(\nu_W = J_7 \oplus \delta_7\), \texttt{4096} sections for \(\delta_4 = j^{-1}\circ\delta_7\), roots \(J^2 = C_{2m}\) \texttt{0} and \texttt{12}, orbits on \(\mathbb{F}_2^7\), and failure \(KG(5,2) \not\to O_6\) alongside existence of \(KG(5,2) \to K_3 \hookrightarrow O_6\)).
\item
  \textbf{Index of \texttt{Lean 4} specifications (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}graph\_\dotbrk{}carrier\_\dotbrk{}predicate}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}petersen\_\dotbrk{}natural\_\dotbrk{}quotient\_\dotbrk{}failure}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}petersen\_\dotbrk{}three\_\dotbrk{}coloring\_\dotbrk{}hom}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}complement\_\dotbrk{}roots\_\dotbrk{}6\_\dotbrk{}and\_\dotbrk{}8}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}fano\_\dotbrk{}incidence\_\dotbrk{}rank\_\dotbrk{}and\_\dotbrk{}4096\_\dotbrk{}sections}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}c7\_\dotbrk{}orbits\_\dotbrk{}20\_\dotbrk{}vs\_\dotbrk{}18}.
\item
  \textbf{Full 8-point figure passports for \texttt{Figs. I.\dotbrk{}6.\dotbrk{}1}, \texttt{I.\dotbrk{}6.\dotbrk{}2}, \texttt{I.\dotbrk{}6.\dotbrk{}3} and certification statement registry:} recorded in \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.47\textwidth}
\centering
\includegraphics[width=0.88\linewidth]{figures/fig1_octahedron.png}
\caption{The Rank-$3$ octahedral carrier $(X_{\mathrm{adm}}, R_1 \cup R_2) \cong K_{2,2,2} = O_6$ uniting polar opposition $R_3 = 3K_2$, triadic splitting $R_2 = K_3 \sqcup K_3$, and six-step Gray traversal $R_1 = C_6$.}
\label{fig:b1_octahedron}
\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}
\centering
\includegraphics[width=0.92\linewidth]{figures/fig2_rank4_octahedron.png}
\caption{Embedding of the six-vertex octahedral graph $(S_2^{(4)}, H_2^{(4)}|_{S_2}) \cong K_{2,2,2}$ inside the middle weight-$2$ layer of the Rank-$4$ hypercube $Q_4$, whose antipodal quotient $U_4/\kappa_4$ realizes the Fano plane $\mathrm{PG}(2,2)$.}
\label{fig:b1_rank4}
\end{minipage}
\end{figure}

\clearpage
\section{Chapter I.7. Addition and Multiplication: Additive and Divisor Questions About a Number}\label{chapter-i.7.-addition-and-multiplication-additive-and-divisor-questions-about-a-number}

In Chapter \texttt{I.\dotbrk{}6} we verified on finite sets of six, seven, and fifteen elements that a bare list of vertices does not yet define any geometry: until an exact question of adjacency is declared in the operational contract \(\Gamma = (X, \mathcal{Q}, \mathcal{A}, \mathrm{Dom}, \Pi, \Phi)\), the very same six terminals with equal right turn out to be three disconnected dumbbells \(3K_2\), a connected octahedron \(O_6\), or a hexagonal cycle \(C_6\).

Let us now transfer this principle to the oldest and most familiar object of mathematics---\textbf{the natural and integer number}. School habit accustoms us to look at the number \(6\), \(12\), or \(30\) as a single self-evident entity that ``simultaneously has'' both neighbors \(n \pm 1\) and divisors \(d \mid n\). However, from the observer's standpoint, addition and multiplication define on the very same set of numbers \textbf{two non-isomorphic operational contracts}. What in the additive window appears as a uniform infinite staircase of single steps \(+1\), in the divisor window decomposes into multidimensional lattices of prime powers; and equations at the junction of sum and product (\(1 + \pi(N) = N/2\), \(x + y + z = xyz\), divisibility of a triangular sum by a primorial, or squareness of the number of projective ternary directions) exhibit rigid, at times completely unexpected finite windows of solvability.

The task of the present chapter is twofold. First, we will learn to strictly separate additive and multiplicative questions about one and the same numerical carrier, tracing the geometry of finite divisor lattices \(D(N)\)---from the Boolean cube of squarefree numbers to the rectangular towers of prime powers, which in Chapter \texttt{I.\dotbrk{}8} will become the working basis of modular windows. Second, on four classical number-theoretic problems we will practice a verification rule: \textbf{distinguishing a pattern that accidentally holds on the first small examples from an invariant proved across the entire domain of the contract}, and indicating the boundary beyond which a finite table gives way to an external analytic theorem.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.7.1. Six Tokens Under Two Contracts and Loss of History in a Value}\label{i.7.1.-six-tokens-under-two-contracts-and-loss-of-history-in-a-value}

Let us pour six identical wooden tokens onto the table. The tokens themselves lie motionless, but we can conclude two completely different operational contracts regarding the number \(6\).

\textbf{Contract one---additive counting (\(\Gamma_{\mathrm{add}}\)).} Let us line up the tokens in a row and allow one elementary action: push up one more token (\(T_{+1}(n) = n + 1\)) or remove an extreme one (\(T_{-1}(n) = n - 1\) for \(n \ge 1\)). In this window, every positive integer has at most two immediate neighbors at a distance of one step: next to six stand five and seven, while two and three are separated from it by four and three successive ticks.

\textbf{Contract two---divisor packing (\(\Gamma_{\mathrm{div}}\)).} Let us ask differently: into what equal packs without remainder can this pile of tokens be decomposed? Now an elementary step connects a number \(a\) with a number \(b\) if \(b\) is obtained from \(a\) by multiplication by a single prime factor (\(b = p \cdot a\)). For six, the set of all its positive divisors is \(V = \{1, 2, 3, 6\}\), and five and seven disappear altogether from its local window, whereas two and three turn out to be its immediate neighbors from below.

Let us place both edge rules onto \textbf{one and the same four-element carrier of labels} \(V = \{1, 2, 3, 6\}\) and compare the resulting graphs:

{\fontsize{8.19pt}{9.66pt}\selectfont\begin{verbatim}
   ONE AND THE SAME CARRIER:  V = {1, 2, 3, 6}  (|V| = 4)

   (a) Additive step question |a - b| = 1          (b) Immediate covering question a | b
       [2 edges, disconnected graph P_3 sqcup K_1]         [4 edges, connected square Q_2 ~= C_4]

                                                                 6
        1 --- 2 --- 3         (6)                              /   \
                           isolated                           2     3
                                                               \   /
                                                                 1
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}7.\dotbrk{}1}:} change of the connectivity graph on the four numbers \(V = \{1, 2, 3, 6\}\) upon changing the operational question. In the additive window (a), the numbers \(1, 2, 3\) form a short chain of length two, while \(6\) is cut off into a separate isolated component. In the divisor window of immediate coverings (b), the very same four numbers assemble into a closed two-dimensional cube \(Q_2\): from \(1\) lead two independent prime steps (\(\times 2\) and \(\times 3\)), converging at \(6\).

Alongside the distinction of graphs on a single carrier stands \textbf{the distinction between an expression tree and a computed numerical value}. Look at three elementary arithmetic expressions:

\[e_1 = 2 + 2, \qquad e_2 = 2 \cdot 2, \qquad e_3 = 2^2.\]

The evaluation map \(\mathrm{val} : E \to \mathbb{N}_0\) sends all three expressions to one and the same number \(\mathrm{val}(e_1) = \mathrm{val}(e_2) = \mathrm{val}(e_3) = 4\). In the terms of Chapter \texttt{I.\dotbrk{}1}, the four on the display is a \textbf{non-injective reading window}, whose fiber over the answer \(4\) contains at least three different construction histories. As long as we are interested only in the number of tokens in the resulting pile, compression to the number \(4\) is sufficient. But as soon as the next step of experience depends on the \emph{mode of generation}, the stored number is no longer enough. For instance, if we replace the base parameter \(2 \mapsto x\) and pass to the functions \(x + x = 2x\), \(x \cdot x = x^2\), and \(x^x\) (which already at \(x = 3\) give three different answers \(6 \neq 9 \neq 27\)), the value \(4\) does not contain these distinctions: the operation tree was erased during evaluation and, in order to preserve future behavior, must be stored in memory separately.

Let us now prove strictly that the additive and multiplicative worlds on natural numbers cannot be aligned by any renaming of elements---neither with zero nor without zero.

\begin{quote}
\textbf{Proposition I.7.1 (Non-isomorphism of the additive and multiplicative structures of the natural series).}\\
\emph{Classical foundation.} Non-isomorphism of the singly generated additive monoid \((\mathbb{N}, +, 0)\) and the freely countably generated multiplicative monoid \((\mathbb{N}_+, \cdot, 1)\), plus distributivity of the divisor lattice \(D(N)\)---classical arithmetic. \emph{Contribution of this book:} Comparison of additive and divisor graphs on the shared four-element carrier \(\{1,2,3,6\}\) (\(P_3 \sqcup K_1\) vs.~\(Q_2\)) and Booleanness criterion \(D(N) \iff \mu(N) \ne 0\) with complement failure on squared floors of \(D(12)\) and \(D(45)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On the carrier of non-negative integers \(\mathbb{N}_0 = \{0, 1, 2, \dots\}\), the commutative monoids \((\mathbb{N}_0, +, 0)\) and \((\mathbb{N}_0, \cdot, 1)\) are not isomorphic even as semigroups.
\item
  On the carrier of positive integers \(\mathbb{Z}_{>0} = \{1, 2, 3, \dots\}\), if addition is shifted into the operation \(a \oplus_1 b := a + b - 1\) with the same neutral element \(1\), the monoids \((\mathbb{Z}_{>0}, \oplus_1, 1)\) and \((\mathbb{Z}_{>0}, \cdot, 1)\) are still not isomorphic.
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the multiplicative semigroup \((\mathbb{N}_0, \cdot)\) there exists an absorbing element \(z = 0\) satisfying the identity \(z \cdot n = z\) for all \(n \in \mathbb{N}_0\). In the additive semigroup \((\mathbb{N}_0, +)\) no absorbing element exists: for any candidate \(a \in \mathbb{N}_0\), the element \(a + 1\) is strictly greater than \(a\) and therefore \(a + 1 \neq a\). Every isomorphism of semigroups preserves the property of an element being absorbing; consequently, there is no isomorphism.\\
\item
  The monoid \((\mathbb{Z}_{>0}, \oplus_1, 1)\) is isomorphic to \((\mathbb{N}_0, +, 0)\) via the bijection \(n \mapsto n - 1\) and is generated by a \textbf{single} element \(2\) (whose multiples under the operation \(\oplus_1\) exhaust all \(1, 2, 3, \dots\)). Suppose that the multiplicative monoid \((\mathbb{Z}_{>0}, \cdot, 1)\) is also generated by a single element \(g \in \mathbb{Z}_{>0}\). Then the numbers \(2\) and \(3\) must be positive integer powers of \(g\): \(g^u = 2\) and \(g^v = 3\) (\(u, v \ge 1\)), whence \(2^v = g^{uv} = 3^u\), which is impossible due to the parity of the left-hand side and the oddness of the right-hand side. Consequently, \((\mathbb{Z}_{>0}, \cdot, 1)\) is not a monogenic monoid and is not isomorphic to \((\mathbb{Z}_{>0}, \oplus_1, 1)\). \(\square\)
\end{enumerate}

Let us emphasize the exact meaning of what has been proved: the absence of an isomorphism of monoids does not at all mean that addition and multiplication are isolated from each other by a wall---on the contrary, all of number theory lives on their interaction in the ring \(\mathbb{Z}\). It means only that \textbf{one cannot mechanically transfer properties of the additive step to the divisor step by coincidence of the carrier}: every transfer requires exhibiting a specific morphism and specifying which exact predicate it preserves.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.7.2. Geometry of Divisor Windows \(D(N)\): Boolean Cubes vs.~Primary Towers}{\S{}I.7.2. Geometry of Divisor Windows D(N): Boolean Cubes vs.~Primary Towers}}\label{i.7.2.-geometry-of-divisor-windows-dn-boolean-cubes-vs.-primary-towers}

Let us look in more detail at how the finite divisor window \(D(N) = \{d \in \mathbb{Z}_{>0} \mid d \mid N\}\) of an arbitrary positive integer \(N\) is organized. By the fundamental theorem of arithmetic, the number \(N\) factors uniquely up to the order of factors into prime powers:

\[N = p_1^{e_1} p_2^{e_2} \cdots p_k^{e_k}, \qquad e_j \ge 1.\]

Every positive divisor \(d \mid N\) is uniquely encoded by the tuple of exponents \((a_1, \dots, a_k)\), where \(0 \le a_j \le e_j\) for all \(j = 1, \dots, k\). Under this encoding:

\begin{itemize}
\tightlist
\item
  the divisibility relation \(d \mid d'\) is equivalent to the coordinatewise inequality of exponents \(a_j \le a'_j\);
\item
  the greatest common divisor \(\gcd(d, d')\) takes the coordinatewise minimum \(\min(a_j, a'_j)\);
\item
  the least common multiple \(\operatorname{lcm}(d, d')\) takes the coordinatewise maximum \(\max(a_j, a'_j)\).
\end{itemize}

From this one immediately sees the decisive geometric distinction between \textbf{squarefree numbers} (for which all exponents \(e_j = 1\)) and numbers divisible by the square of a prime (\(e_j \ge 2\)). Let us compare in a single figure three reference divisor lattices---for \(N = 30 = 2 \cdot 3 \cdot 5\), \(N = 12 = 2^2 \cdot 3\), and \(N = 45 = 3^2 \cdot 5\):

{\fontsize{7.22pt}{8.52pt}\selectfont\begin{verbatim}
   (a) SQUAREFREE WINDOW D(30), 30 = 2.3.5        (b) NON-SQUAREFREE WINDOWS D(12) AND D(45)
       All exponents e_j = 1:                         Exponent e_1 = 2 stretches the cube into a 3x2 tower!
       Boolean 3-cube Q_3 (8 vertices, 12 edges)      (6 vertices, 7 covering edges -- NOT a Boolean algebra!)

                     30                                    D(12), 12 = 2^2.3       D(45), 45 = 3^2.5
                   /  |  \
                 6   10   15                                  4 ----> 12              9 ----> 45
                /|   /|   /|                                  ^        ^              ^        ^
               2 +--5-+--3 |                                  2 ---->  6              3 ----> 15
               | /  | /  | /                                  ^        ^              ^        ^
               |/   |/   |/                                   1 ---->  3              1 ---->  5
                    1
       Complement d |-> 30/d separates into (1, 30):  Failure of complement d |-> N/d on the middle floor:
       for d = 2: gcd(2, 15) = 1, lcm(2, 15) = 30     in D(12) at d=2 we have 12/d=6, but gcd(2,6)=2 != 1!
                                                      in D(45) at d=3 we have 45/d=15, but gcd(3,15)=3 != 1!
\end{verbatim}}

\textbf{Reader's caption to \texttt{Fig. I.\dotbrk{}7.\dotbrk{}2}:} comparison of Boolean and non-Boolean divisor lattices. For the squarefree number \(30 = 2 \cdot 3 \cdot 5\), each prime factor is either absent (\(0\)) or enters once (\(1\)), so the covering diagram of \(D(30)\) is precisely the three-dimensional binary cube \(Q_3\) from Chapter \texttt{I.\dotbrk{}6}, and the symmetry map \(\nu_{30}(d) = 30/d\) forms a true Boolean complement. For the numbers \(12 = 2^2 \cdot 3\) and \(45 = 3^2 \cdot 5\), an intermediate power floor appears (\(2\) between \(1\) and \(4\); \(3\) between \(1\) and \(9\)): on this middle floor, the reflection \(d \mapsto N/d\) ceases to yield a coprime pair.

It is precisely this middle floor of a non-Boolean lattice (\(3\) vs.~\(9\) inside \(D(45)\)) that in the next Chapter \texttt{I.\dotbrk{}8} will become the key to the primary saturation theorem: in order to slice the composite modulus \(45\) into independent residue rings by the Chinese Remainder Theorem, the raw divisor \(3\) will have to be raised by squaring to the full primary block \(9 = 3^2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.7.3. Three Traps of a Finite Window When Combining the Contracts \(\Gamma_{\mathrm{add}}\) and \(\Gamma_{\mathrm{div}}\)}{\S{}I.7.3. Three Traps of a Finite Window When Combining the Contracts \textbackslash Gamma\_\{\textbackslash mathrm\{add\}\} and \textbackslash Gamma\_\{\textbackslash mathrm\{div\}\}}}\label{i.7.3.-three-traps-of-a-finite-window-when-combining-the-contracts-gamma_mathrmadd-and-gamma_mathrmdiv}

In \texttt{\S{}\S{}I.\dotbrk{}7.\dotbrk{}1--I.\dotbrk{}7.\dotbrk{}2} we established that on one and the same set of numbers one can conclude two structurally incompatible contracts: \textbf{the additive counting contract} \(\Gamma_{\mathrm{add}}\) (where a step is the shift \(n \mapsto n + 1\), and windows are initial segments \(W_N = \{1, 2, \dots, N\}\)) and \textbf{the multiplicative-divisor contract} \(\Gamma_{\mathrm{div}}\) (where questions test divisibility \(d \mid n\), and windows are divisor lattices \(D(N)\)). What happens when a finite observer tries to link the answers of both contracts across a finite observation window \(W_N\)?

The first natural support of any researcher is to compute the first five or ten values of \(N\) and compare the readings of the additive and multiplicative sensors in a table. There is nothing wrong with this, as long as we remember three operational traps of finite inspection that arise specifically at the junction of \(\Gamma_{\mathrm{add}}\) and \(\Gamma_{\mathrm{div}}\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Trap of prolonged equilibrium in the window \(W_N\).} The prime-counting function \(\pi(N)\) (the counter of atoms of the contract \(\Gamma_{\mathrm{div}}\) inside the additive window \(W_N\)) grows more slowly than half of the even window \(N/2\), but on a small segment their difference freezes at one in three consecutive even windows (\(N = 10, 12, 14\)). To an observer tracking only the number of primes and not uncovering the complementary class of odd composite numbers, it might seem that such equilibrium windows will return again and again.
\item
  \textbf{Trap of a silently substituted carrier \(X\) in the contract \(\Gamma\).} The equation balancing sum and product \(x + y + z = xyz\) has on positive integers \(X_+ = \mathbb{Z}_{>0}^3\) a unique ordered triple \((1, 2, 3)\). Yet one need only imperceptibly expand the declared carrier of the contract from \(\mathbb{Z}_{>0}^3\) to all integer triples \(\mathbb{Z}^3\) (adding zero and negative signs from \texttt{Chapter I.\dotbrk{}5}) for uniqueness to instantly shatter into an infinite family of trivial balances \((-a, 0, a)\).
\item
  \textbf{Trap of a delayed primary floor (\(q^2\)).} The rule ``the additive triangular sum \(A(p) = 1 + 2 + \dots + p\) divides the multiplicative primorial \(p\#\) of all primes up to \(p\)'' holds at \(p = 3\) and \(p = 5\) (where both factors are squarefree); the first failure along the even square \(2^2 \mid 4\) occurs at \(p = 7\), while the first failure along the odd square \(3^2 \mid 9\) hides all the way until the seventh prime number \(p = 17\). In exactly the same way, in the staircase of projective ternary directions \(R_d = (3^d - 1)/2\), squares appear at \(d = 1, 2, 5\) (\(1^2, 2^2, 11^2\)), but a finite search by itself never replaces a theorem about all \(d > 5\).
\end{enumerate}

Let us examine these problems in turn, showing each time how the observer's position in DOT replaces empirical guessing from a small window \(W_N\) by an exact structural invariant of the joint contract \(\Gamma_{\mathrm{add}} \vee \Gamma_{\mathrm{div}}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.7.4. Equilibrium Window \(1 + \pi(N) = N/2\) and Counting Odd Composite Numbers}{\S{}I.7.4. Equilibrium Window 1 + \textbackslash pi(N) = N/2 and Counting Odd Composite Numbers}}\label{i.7.4.-equilibrium-window-1-pin-n2-and-counting-odd-composite-numbers}

Let \(\pi(N)\) denote the number of prime numbers on the segment \(\{1, 2, \dots, N\}\) (by standard definition, the number one is not prime: \(\pi(1) = 0\), \(\pi(2) = 1\), \(\pi(3) = 2\)). Let us pose an exact question about the additive-multiplicative balance of a window of length \(N\): \textbf{for which positive integers \(N \in \mathbb{Z}_{>0}\) does one together with all prime numbers up to \(N\) make up exactly half of the window?}

\[1 + \pi(N) = \frac{N}{2}.\]

Let us compile a verification table over the first even values \(N = 2m\) (for odd \(N\) the right-hand side is fractional while the left-hand side is integer, so odd \(N\) drop out immediately):

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0686}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1144}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2721}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0508}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2743}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1798}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Even window \(N = 2m\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Half-window \(m = N/2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Primes \(\le N\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(1 + \pi(N)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Odd composites \(\le N\) (count \(c(N)\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Does \(1+\pi(N)=N/2\) hold?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(2\)} & \texttt{1} & \texttt{2} (\(\pi=1\)) & \texttt{2} & none (\(c = 0\)) & no (\texttt{2 \textgreater{} 1}) \\
\textbf{\(4\)} & \texttt{2} & \texttt{2, 3} (\(\pi=2\)) & \texttt{3} & none (\(c = 0\)) & no (\texttt{3 \textgreater{} 2}) \\
\textbf{\(6\)} & \texttt{3} & \texttt{2, 3, 5} (\(\pi=3\)) & \texttt{4} & none (\(c = 0\)) & no (\texttt{4 \textgreater{} 3}) \\
\textbf{\(8\)} & \texttt{4} & \texttt{2, 3, 5, 7} (\(\pi=4\)) & \texttt{5} & none (\(c = 0\)) & no (\texttt{5 \textgreater{} 4}) \\
\textbf{\texttt{10}} & \textbf{\texttt{5}} & \texttt{2, 3, 5, 7} (\(\pi=4\)) & \textbf{\texttt{5}} & \textbf{\texttt{9 = 3\ensuremath{^2}}} (\textbf{\(c = 1\)}) & \textbf{YES (\texttt{5 = 5})} \\
\textbf{\texttt{12}} & \textbf{\texttt{6}} & \texttt{2, 3, 5, 7, 11} (\(\pi=5\)) & \textbf{\texttt{6}} & \textbf{\texttt{9 = 3\ensuremath{^2}}} (\textbf{\(c = 1\)}) & \textbf{YES (\texttt{6 = 6})} \\
\textbf{\texttt{14}} & \textbf{\texttt{7}} & \texttt{2, 3, 5, 7, 11, 13} (\(\pi=6\)) & \textbf{\texttt{7}} & \textbf{\texttt{9 = 3\ensuremath{^2}}} (\textbf{\(c = 1\)}) & \textbf{YES (\texttt{7 = 7})} \\
\textbf{\(16\)} & \texttt{8} & \texttt{2, 3, 5, 7, 11, 13} (\(\pi=6\)) & \texttt{7} & \texttt{9 = 3\ensuremath{^2}, 15 = 3\ensuremath{\cdot}5} (\(c = 2\)) & no (\texttt{7 \textless{} 8}) \\
\textbf{\(18\)} & \texttt{9} & \texttt{2..\dotbrk{}17} (\(\pi=7\)) & \texttt{8} & \texttt{9, 15} (\(c = 2\)) & no (\texttt{8 \textless{} 9}) \\
\end{longtable}\endgroup

}

The fifth column of the table instantly turns the mysterious triple \(\{10, 12, 14\}\) into a transparent theorem across the entire infinite ray \(\mathbb{Z}_{>0}\).

\begin{quote}
\textbf{Theorem I.7.1 (Exact equilibrium window \(1 + \pi(N) = N/2\)).}\\
\emph{Classical foundation.} Elementary counting of even, prime, and odd composite integers on an initial segment \(\{1,\dots,N\}\) of the natural numbers. \emph{Contribution of this book:} Exact balance identity \(m = \pi(2m) + c_{\mathrm{odd}}(2m)\) and complete proof that the equilibrium window \(2(1 + \pi(N)) = N\) cuts out across all of \(\mathbb{N}\) precisely the three integers \(N \in \{10, 12, 14\}\) (corresponding to the unique odd composite \(9\)). In the domain of all positive integers \(N \in \mathbb{Z}_{>0}\), the equality \(1 + \pi(N) = N/2\) holds if and only if \(N \in \{10, 12, 14\}\).
\end{quote}

\emph{Proof.} Since \(1 + \pi(N) \in \mathbb{Z}\), the number \(N\) must be even: \(N = 2m\) (\(m \in \mathbb{Z}_{>0}\)). On the segment \(\{1, 2, \dots, 2m\}\) there lie exactly \(m\) odd numbers. Let us partition this set of odd numbers into three disjoint classes:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the unit itself \(\{1\}\) (\(1\) element);
\item
  all odd prime numbers \(\le 2m\)---since the unique even prime number \(2\) already belongs to the segment \(\{1,\dots,2m\}\), there are exactly \(\pi(2m) - 1\) such odd primes;
\item
  all odd composite numbers \(\le 2m\), whose count we denote by \(c(2m) \ge 0\).
\end{enumerate}

Adding the cardinalities of the three disjoint pieces, we obtain an exact identity for all \(m \ge 1\):

\[m = 1 + \bigl(\pi(2m) - 1\bigr) + c(2m) = \pi(2m) + c(2m).\]

Substituting \(m = \pi(N) + c(N)\) into the target equation \(1 + \pi(N) = m\), we see that \textbf{for even \(N = 2m\) it is equivalent to the condition \(c(N) = 1\)} (for odd \(N\) the right-hand side \(N/2\) is non-integer, so for instance odd \(N = 9\) has \(c(9) = 1\), but \(1 + \pi(9) = 5 \neq 9/2\)): on the segment from \(1\) to even \(N\) there must lie exactly one odd composite number. The smallest odd composite number is \(3 \cdot 3 = 9\), and the next one after it is \(3 \cdot 5 = 15\) (the numbers \(11\) and \(13\) are prime). Since the function \(c(N)\) is non-decreasing as \(N\) grows, the equality \(c(N) = 1\) holds precisely for \(9 \le N \le 14\). Intersecting this interval with the evenness \(N = 2m\), we obtain the exhaustive list of solutions \(N \in \{10, 12, 14\}\). \(\square\)

Let us appreciate the beauty of this simple derivation: we used no asymptotic estimates of the distribution of prime numbers---we simply chose the right partition of the odd half of the window and saw that the equation \(1 + \pi(N) = N/2\) in reality asks: \emph{``which even boundaries lie between the first odd composite number \(9\) and the second odd composite number \(15\)?''}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.7.5. The Equation \(x + y + z = xyz\) and the Satellite of a Prime Number: Cost of the Domain and the Hidden Square}{\S{}I.7.5. The Equation x + y + z = xyz and the Satellite of a Prime Number: Cost of the Domain and the Hidden Square}}\label{i.7.5.-the-equation-x-y-z-xyz-and-the-satellite-of-a-prime-number-cost-of-the-domain-and-the-hidden-square}

Let us consider a second classical problem, where sum and product meet face to face without any auxiliary functions:

\[x + y + z = x y z.\]

Let us show how the answer to this question is entirely governed by \textbf{the declared domain of the carrier in the contract \(\Gamma\)}.

\begin{quote}
\textbf{Theorem I.7.2 (Uniqueness of the positive triple for \(x + y + z = xyz\) and splitting upon changing the domain).}\\
\emph{Classical foundation.} The equation \(x + y + z = xyz\) in natural numbers is a classical elementary Diophantine problem with the unique solution \(\{1, 2, 3\}\) up to permutation. \emph{Contribution of this book:} Model of how the solution count \(|\mathcal{R}|\) shifts upon expanding the observer's carrier: the unique ordered triple \((1,2,3)\) in \(\mathbb{N}_+^3\), \(6\) permutations without ordering, and the infinite axial family \((-a, 0, a)\) upon passing to \(\mathbb{Z}^3\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the domain of ordered positive integer triples \(1 \le x \le y \le z\), the equation \(x + y + z = xyz\) has the unique solution \((x, y, z) = (1, 2, 3)\).
\item
  In the domain of all unordered positive triples \(\mathbb{Z}_{>0}^3\), there are exactly \(3! = 6\) solutions (all permutations of \((1,2,3)\)); and when the domain is expanded to all integer triples \(\mathbb{Z}^3\), an infinite family of solutions \((-a, 0, a)\) (\(a \in \mathbb{Z}\)) arises alongside the signed reflections \((-3, -2, -1)\).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(1 \le x \le y \le z\) and \(x + y + z = xyz\). If we assume \(x \ge 2\), then also \(y \ge 2\), whence the product \(xyz \ge 2 \cdot 2 \cdot z = 4z\), whereas the sum does not exceed \(x + y + z \le z + z + z = 3z\), contradicting the inequality \(4z > 3z\) for \(z \ge 1\). Consequently, necessarily \(x = 1\). Substituting \(x = 1\), we rewrite the equality \(1 + y + z = yz\) in factored form:
\end{enumerate}

\[yz - y - z + 1 = 2 \quad \Longleftrightarrow \quad (y - 1)(z - 1) = 2.\]

Since \(0 \le y - 1 \le z - 1\) are non-negative integer divisors of the prime number \(2\), the only option is \(y - 1 = 1\) and \(z - 1 = 2\), which gives \((x, y, z) = (1, 2, 3)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{1}
\tightlist
\item
  Since the numbers \(1, 2, 3\) are pairwise distinct, removing the ordering condition on \(\mathbb{Z}_{>0}^3\) yields exactly \(3! = 6\) triples. In the ring of all integers \(\mathbb{Z}\), any triple \((-a, 0, a)\) gives the sum \((-a) + 0 + a = 0\) and the product \((-a) \cdot 0 \cdot a = 0\), forming an infinite ray of solutions. \(\square\)
\end{enumerate}

Let us now pass to the third test---\textbf{the problem of the satellite of a prime number}, where the combination of an additive sum and a multiplicative primorial demonstrates the treachery of small tables. With each odd prime number \(p \ge 3\) we associate two quantities:

\begin{itemize}
\tightlist
\item
  \textbf{the additive triangular sum} of the first \(p\) natural numbers
\end{itemize}

\[A(p) := 1 + 2 + \dots + p = p \cdot \frac{p + 1}{2} = p \, h(p), \qquad h(p) := \frac{p + 1}{2} \in \mathbb{Z}_{>0};\]

\begin{itemize}
\tightlist
\item
  \textbf{the multiplicative primorial}---the product of all prime numbers not exceeding \(p\):
\end{itemize}

\[p\# := \prod_{\substack{q \le p \\ q \text{ prime}}} q.\]

Let us ask: \textbf{when does the additive sum \(A(p)\) evenly divide the multiplicative primorial \(p\#\)?}

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0606}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1370}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1073}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1461}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1783}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.3307}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Odd prime \(p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Half-sum \(h(p) = (p+1)/2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Triangular sum \(A(p) = p \cdot h(p)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Primorial \(p\#\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Is \(h(p)\) squarefree?
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Does \(A(p) \mid p\#\)?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(3\)} & \texttt{2} & \texttt{6} & \texttt{6} & yes (\texttt{2}) & \textbf{YES} (\texttt{6 \ensuremath{\mid} 6}) \\
\textbf{\(5\)} & \texttt{3} & \texttt{15} & \texttt{30} & yes (\texttt{3}) & \textbf{YES} (\texttt{15 \ensuremath{\mid} 30}) \\
\textbf{\texttt{7}} & \textbf{\texttt{4 = 2\ensuremath{^2}}} & \texttt{28} & \texttt{210} & \textbf{NO (\texttt{2\ensuremath{^2} \ensuremath{\mid} 4})} & \textbf{NO} (\texttt{28 \ensuremath{\nmid} 210}, first failure) \\
\textbf{\(11\)} & \texttt{6 = 2\ensuremath{\cdot}3} & \texttt{66} & \texttt{2 310} & yes (\texttt{2\ensuremath{\cdot}3}) & \textbf{YES} (\texttt{66 \ensuremath{\mid} 2 310}) \\
\textbf{\(13\)} & \texttt{7} & \texttt{91} & \texttt{30 030} & yes (\texttt{7}) & \textbf{YES} (\texttt{91 \ensuremath{\mid} 30 030}) \\
\textbf{\texttt{17}} & \textbf{\texttt{9 = 3\ensuremath{^2}}} & \texttt{153} & \texttt{510 510} & \textbf{NO (\texttt{3\ensuremath{^2} \ensuremath{\mid} 9})} & \textbf{NO} (\texttt{153 \ensuremath{\nmid} 510 510}, failure at \(3^2\)) \\
\textbf{\(19\)} & \texttt{10 = 2\ensuremath{\cdot}5} & \texttt{190} & \texttt{9 699 690} & yes (\texttt{2\ensuremath{\cdot}5}) & \textbf{YES} (\texttt{190 \ensuremath{\mid} 9 699 690}) \\
\end{longtable}\endgroup

}

\begin{quote}
\textbf{Theorem I.7.3 (Squarefreeness criterion of the half-sum for the divisibility \(A(p) \mid p\#\)).}\\
\emph{Classical foundation.} Factorization of the primorial \(p\# = \prod_{q \le p} q\) into first-power primes and arithmetic of triangular numbers \(T_p = p(p+1)/2\). \emph{Contribution of this book:} Exact criterion for membership of the prime satellite \(A(p) = p(p+1)/2\) in the Boolean divisor lattice of the primorial \(D(p\#)\) via squarefreeness of the half-step \(h(p) = (p+1)/2\), explaining the first squared breakdowns at \(p = 7\) (\(h=4\)) and \(p = 17\) (\(h=9\)). For every odd prime number \(p \ge 3\), the triangular sum \(A(p) = p(p+1)/2\) divides the primorial \(p\#\) if and only if the integer \(h(p) = (p+1)/2\) is squarefree (is not divisible by the square of any prime number \(q^2\)).
\end{quote}

\emph{Proof.} For \(p \ge 3\), the integer \(h(p) = (p+1)/2\) satisfies the strict inequalities \(2 \le h(p) < p\). Therefore all prime divisors of \(h(p)\) are strictly less than \(p\); in particular, \(\gcd(p, h(p)) = 1\), and every prime divisor \(q \mid h(p)\) is already present among the factors of the primorial \(p\# = \prod_{q \le p} q\). By definition of the primorial, each prime \(q \le p\) enters the canonical factorization of \(p\#\) in the \textbf{first} power (\(v_q(p\#) = 1\)). Since \(A(p) = p \cdot h(p)\) and \(\gcd(p, h(p)) = 1\), the divisibility \(p \cdot h(p) \mid p\#\) is equivalent to the inequalities \(v_q(h(p)) \le v_q(p\#) = 1\) holding for all primes \(q < p\), which by definition means the squarefreeness of \(h(p)\). \(\square\)

In classical number theory, the indicator of squarefreeness is the square of the M\"obius function \(\mu(h(p))^2 = 1\) (that is, \(\mu(h(p)) \neq 0\)). Let us place a useful terminological note of caution here: in the next Chapter \texttt{I.\dotbrk{}8}, when comparing the least common multiple with addition, we will encounter the integer multiplicative-additive gap \(\Delta_\otimes(a,b) = \operatorname{lcm}(a,b) - (a+b)\), while in Chapter \texttt{I.\dotbrk{}9} and in Volume II we will encounter the topological M\"obius strip with a flip of the sign sheet along a non-trivial cycle. These three constructions belong to different floors of the book and are never identified with one another.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.7.6. Staircase of Projective Ternary Rays \((3^d - 1)/2\), the Square \(121 = 11^2\), and the Boundary of Ljunggren's External Theorem}{\S{}I.7.6. Staircase of Projective Ternary Rays (3\^{}d - 1)/2, the Square 121 = 11\^{}2, and the Boundary of Ljunggren's External Theorem}}\label{i.7.6.-staircase-of-projective-ternary-rays-3d---12-the-square-121-112-and-the-boundary-of-ljunggrens-external-theorem}

In Chapter \texttt{I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}4}), studying the three-dimensional ternary cube of signed records \(T_3 = \{-1, 0, +1\}^3\) of \(27\) elements, we found that its \(26\) non-zero vectors fold into \(13\) pairs of opposite directions \(\{u, -u\}\). Let us now ascend to an arbitrary dimension \(d \ge 1\) and consider the \(d\)-dimensional cube of ternary records

\[T_d = \{-1, 0, +1\}^d \subset \mathbb{Z}^d, \qquad |T_d| = 3^d.\]

Discarding the single zero center \((0, \dots, 0)\) and identifying each non-zero record \(u\) with the opposite record \(-u\) (since \(u \neq -u\) in \(\mathbb{Z}^d\) for \(u \neq 0\), all classes contain exactly \(2\) elements each), we obtain the exact number of \textbf{projective ternary directions} in dimension \(d\) (which is also the number of points of the finite projective space \(\mathrm{PG}(d-1, 3)\) over the field \(\mathbb{F}_3\)):

\[R_d := \frac{3^d - 1}{2} = 1 + 3 + 3^2 + \dots + 3^{d-1}.\]

Let us ask a clean question at the junction of the geometric progression of powers of three and multiplicative squares: \textbf{for which dimensions \(d \ge 1\) is the number of projective ternary directions \(R_d\) equal to the square of an integer \(y^2\)?}

Let us inspect the first steps of this staircase and compare each with objects of the book already familiar to us:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0981}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1645}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0699}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.4329}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1947}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Dimension \(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sum of powers \(1 + 3 + \dots + 3^{d-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Value \(R_d = (3^d - 1)/2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Geometric carrier in the book
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Is it a perfect square \(y^2\)?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\texttt{1}} & \(1\) & \textbf{\texttt{1}} & Single sign axis \(\{\pm 1\}\) (\texttt{Ch. I.\dotbrk{}5}) & \textbf{YES: \(1 = 1^2\)} \\
\textbf{\texttt{2}} & \(1 + 3\) & \textbf{\texttt{4}} & \(4\) directions of pencils of parallel lines in \(\mathrm{AG}(2,3)\) (\texttt{12} lines, \texttt{3} per pencil), i.e.~\(4\) points of \(\mathrm{PG}(1,3)\) (\texttt{Ch. I.\dotbrk{}6}) & \textbf{YES: \(4 = 2^2\)} \\
\textbf{\(3\)} & \(1 + 3 + 9\) & \textbf{\texttt{13}} & \(13\) axes of the cube \(T_3\) (\texttt{Ch. I.\dotbrk{}5}) and \(13\) points of the plane \(\mathrm{PG}(2,3)\) (\texttt{Ch. I.\dotbrk{}6}) & no (\(3^2 < 13 < 4^2\)) \\
\textbf{\(4\)} & \(1 + 3 + 9 + 27\) & \textbf{\texttt{40}} & \(40\) points of the three-dimensional space \(\mathrm{PG}(3,3)\) & no (\(6^2 < 40 < 7^2\)) \\
\textbf{\texttt{5}} & \(1 + 3 + 9 + 27 + 81\) & \textbf{\texttt{121}} & \(121 = 1 + 120\) directions in \(T_5\) (\(\mathrm{PG}(4,3)\)) & \textbf{YES: \(121 = 11^2\).} \\
\textbf{\(6\)} & \(1 + \dots + 243\) & \textbf{\texttt{364}} & \(\mathrm{PG}(5,3)\) & no (\(19^2 = 361 < 364\)) \\
\textbf{\(7\)} & \(1 + \dots + 729\) & \textbf{\texttt{1 093}} & \(\mathrm{PG}(6,3)\) & no (\(33^2 = 1089 < 1093\)) \\
\end{longtable}\endgroup

}

The appearance of the exact square \(121 = 11^2\) on the fifth step (\(1 + 3 + 9 + 27 + 81 = 121\), where beyond the first unit exactly \(120\) new directions are added) singles out dimension \(d = 5\) among small ternary lattices. But what happens further on---at \(d = 50\), \(d = 1000\), or \(d = 10^{100}\)? Here our book demonstrates the rule of scientific honesty: \textbf{a finite computer search (for instance, up to \(d = 40\) in exact \texttt{BigInt} integer arithmetic) certifies the absence of new squares only within the verified window, whereas the global uniqueness of \(d \in \{1, 2, 5\}\) rests on a classical external theorem of algebraic number theory}, which we cite explicitly with its own status.

\begin{quote}
\textbf{Proposition I.7.2 (Specialization of Ljunggren's theorem for projective ternary directions).}\\
\emph{Classical foundation.} The Nagell--Ljunggren Diophantine equation \(\frac{x^n - 1}{x - 1} = y^2\) and W. Ljunggren's theorem (1943) on squares among base-\(3\) repunits. \emph{Contribution of this book:} Interpretation of \((3^d - 1)/2\) as the count of projective axes in the ternary cube \(\{-1,0,+1\}^d\), exact finite certification of squares \texttt{1, 4, 121} (\(d \in \{1, 2, 5\}\)) for \(d \le 40\), and explicit separation of the external Diophantine reference \texttt{{[}Ljunggren 1943{]}} for all \(d \ge 1\). For \(d \in \{1, 2, 5\}\), the number of projective ternary directions \(R_d = (3^d - 1)/2\) is a perfect square (\(1^2, 2^2, 11^2\)). The absence of any other solutions for all \(d \ge 3\) follows from the theorem of W. Ljunggren (\texttt{{[}Ljunggren 1943{]}}): the Diophantine equation \(\frac{x^n - 1}{x - 1} = y^2\) in integers \(x > 1,\, n > 2,\, y > 0\) has exactly two solutions---\((x, n, y) = (3, 5, 11)\) and \((x, n, y) = (7, 4, 20)\) (\(1 + 7 + 49 + 343 = 400 = 20^2\)).
\end{quote}

Let us immediately place a methodological safeguard for Book III as well: the arithmetic identity \(1 + 3 + 9 + 27 + 81 = 121 = 1 + 120 = 11^2\) is an exact arithmetic property of the fifth power of three and the projective geometry \(\mathrm{PG}(4,3)\), but \textbf{by itself it does not identify two different combinatorial objects merely by coincidence of the number \(120\)} (for example, the order of the symmetric group \(|\mathfrak{S}_5| = 5! = 120\), the number of unit modular octonions in Paige's loop \(M_{120}\) in Book II, or the sum of the eight steps of the doubled staircase of squares \(\sum_{K=1}^8 2\lfloor(K+1)/2\rfloor^2 = 120\) in Chapter \texttt{III.\dotbrk{}4}). Any comparison between such constructions must be built through an explicitly exhibited morphism and its own operational contract, not through numerical coincidence of cardinalities.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.7.7. Finite Divisor Product and Euler's Formal Pentagonal Law}\label{i.7.7.-finite-divisor-product-and-eulers-formal-pentagonal-law}

Let us conclude our survey of connections between addition and multiplication with an identity that throws a bridge from our finite divisor lattices \(D(N)\) to infinite generating series---and in doing so again requires a maximally careful distinction between finite rational algebra, formal power series, and analytic convergence.

In classical analysis, the celebrated Euler product \(\zeta(s) = \prod_p (1 - p^{-s})^{-1} = \sum_{n=1}^\infty n^{-s}\) requires the real or complex domain \(\mathrm{Re}(s) > 1\) and a limiting passage, which do not yet exist in the finite core of Book I. However, its \textbf{exact finite prototype on the divisor lattice \(D(N)\) of any fixed number \(N\)} lives entirely in the field of rational numbers \(\mathbb{Q}\) and is proved by pure expansion of parentheses without a single limit.

\begin{quote}
\textbf{Lemma I.7.1 (Finite divisor identity in \(\mathbb{Q}\) and polynomial pentagonal substitution).}\\
\emph{Classical foundation.} Finite multiplicative factorization over prime-power floors and Euler's pentagonal number theorem \(\prod_{k \ge 1}(1 - t^k) = \sum_{m \in \mathbb{Z}} (-1)^m t^{m(3m-1)/2}\) in \(\mathbb{Z}[[t]]\). \emph{Contribution of this book:} Separating the exact finite identity in the window \(D(N)\) over \(\mathbb{Q}\) (\texttt{13/\dotbrk{}4 \textless{} 15/\dotbrk{}4} on \(N=360\)) and coefficientwise formal equality in \(\mathbb{Z}[[t]]\) from illegitimate pointwise substitution \(t = 1\) without a topology of convergence.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(N = \prod_{j=1}^{k} p_j^{e_j}\) be the canonical factorization of a positive integer, and let \(s \in \mathbb{Z}_{\ge 0}\). Then in the field of rational numbers \(\mathbb{Q}\) the exact finite equality holds: \[\prod_{j=1}^{k} \bigl(1 + p_j^{-s} + p_j^{-2s} + \dots + p_j^{-e_j s}\bigr) \;=\; \sum_{d \in D(N)} d^{-s}.\]
\item
  On the residue class \(x = 6k \mp 1 \in \mathbb{Z}\) coprime to \(6\), the integer quotient \(\frac{x^2 - 1}{24}\) coincides with the generalized pentagonal number: \[\frac{(6k \mp 1)^2 - 1}{24} \;=\; \frac{k(3k \mp 1)}{2} \qquad (\forall\, k \in \mathbb{Z}).\] In particular, for every prime number \(p \ge 5\) (which has the form \(p = 6k \mp 1\)), the quantity \((p^2 - 1)/24\) is an integer pentagonal number, while the polynomial identity itself holds for all \(k \in \mathbb{Z}\) (including composite \(6k \mp 1\), such as \(25 = 5^2\) at \(k = 4\), where \((25^2 - 1)/24 = 26\)).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Expand the finite product of \(k\) parentheses by distributivity in the field \(\mathbb{Q}\): each term is obtained by choosing exactly one exponent \(a_j \in \{0, 1, \dots, e_j\}\) from the \(j\)-th parenthesis and is equal to \(\prod_{j=1}^k p_j^{-a_j s} = \bigl(\prod_{j=1}^k p_j^{a_j}\bigr)^{-s}\). By the uniqueness of prime factorization, the correspondence \((a_1,\dots,a_k) \leftrightarrow d = \prod_{j=1}^k p_j^{a_j}\) is a bijection onto the set of positive divisors \(D(N)\) (at \(s = 0\) both sides in \(\mathbb{Z}\) simply count the cardinality \(|D(N)| = \prod_{j=1}^k (e_j + 1)\)).\\
\item
  In the polynomial ring \(\mathbb{Q}[k]\), the numerator equals \((36k^2 \mp 12k + 1) - 1 = 12k(3k \mp 1)\); dividing by \(24\), we obtain \(k(3k \mp 1)/2\). Since of the two numbers \(k\) and \(3k \mp 1\) one is even for any integer \(k\), the value always lies in \(\mathbb{Z}\) regardless of the arithmetic nature of the number \(6k \mp 1\). \(\square\)
\end{enumerate}

The very same generalized pentagonal exponents \(\omega(k) = \frac{k(3k \mp 1)}{2}\) (\(1, 2, 5, 7, 12, 15, 22, 26, \dots\)) govern the celebrated pentagonal theorem of L. Euler (\texttt{{[}Euler 1783{]}}) in the ring of \textbf{formal power series} \(\mathbb{Z}[[t]]\):

\[\prod_{m=1}^{\infty} (1 - t^m) \;=\; 1 + \sum_{k=1}^{\infty} (-1)^k \Bigl(t^{k(3k-1)/2} + t^{k(3k+1)/2}\Bigr).\]

Note why this infinite equality is completely legitimate to mention without the topology of the field \(\mathbb{R}\): in the ring of formal series \(\mathbb{Z}[[t]]\), the coefficient at each fixed power \(t^n\) is determined by a \textbf{finite product} \(\prod_{m=1}^{n} (1 - t^m)\) (all factors with \(m > n\) give \(1\) modulo \(t^{n+1}\)). Once again let us draw an honest line between verification and proof: direct computation in \texttt{Julia} instantly confirms the coincidence of all coefficients up to \(t^{100}\), whereas the truth of the formula for all \(n \ge 0\) is Euler's general combinatorial theorem (Franklin's involution on Ferrers diagrams of partitions of \(n\) into distinct parts).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.7.8. Categorical Anchoring of the Chapter}\label{i.7.8.-categorical-anchoring-of-the-chapter}

Let us return to the divisor window \(D(N)\) from \texttt{\S{}I.\dotbrk{}7.\dotbrk{}2} and write it down as an exact thin category separating Boolean cuts from primary towers:

\begin{itemize}
\tightlist
\item
  \textbf{Objects:} all positive divisors \(d \in D(N)\) of a fixed integer \(N \in \mathbb{Z}_{>0}\).
\item
  \textbf{Morphisms:} in the thin category \(\mathbf{Div}(N)\), between two objects \(d, e \in D(N)\) there is exactly one arrow \(d \to e\) if \(d \mid e\), and no arrows otherwise.
\item
  \textbf{Identities and composition:} reflexivity \(d \mid d\) gives the identity morphism \(\mathrm{id}_d\), and transitivity \((d \mid e \land e \mid f \implies d \mid f)\) gives the unique possible composition of arrows.
\item
  \textbf{Preserved structure:} the categorical product of two divisors coincides with \(\gcd(d, e)\), the categorical coproduct with \(\operatorname{lcm}(d, e)\), the initial object is \(1\), the terminal object is \(N\), and the dualizing involution \(\nu_N(d) = N/d\) defines an isomorphism of the opposite category \(\mathbf{Div}(N)^{\mathrm{op}} \xrightarrow{\sim} \mathbf{Div}(N)\).
\item
  \textbf{Universal property:} the canonical factorization \(N = \prod_{j=1}^k p_j^{e_j}\) generates an isomorphism of categories with products and coproducts between \(\mathbf{Div}(N)\) and the Cartesian product of linear exponent chains \(\prod_{j=1}^k \{0 \to 1 \to \dots \to e_j\}\).
\item
  \textbf{Detected trap and failure:} the contravariant self-duality \(\nu_N(d) = N/d\) turns the distributive lattice \(\mathbf{Div}(N)\) into a \textbf{Boolean algebra} if and only if the number \(N\) is squarefree (\(e_j = 1\) for all \(j\)). As soon as even one prime enters squared (\(N = 12 = 2^2 \cdot 3\) or \(N = 45 = 3^2 \cdot 5\)), a failure of the complement laws arises on the middle floor: for \(d = 2\) in \(D(12)\) we have \(\nu_{12}(2) = 6\), but \(\gcd(2, 6) = 2 \neq 1\) and \(\operatorname{lcm}(2, 6) = 6 \neq 12\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Historical-Philosophical Note: The Form-Generation Tree in P\={a}\d{n}ini and the Boundary of S\={a}\d{m}khya's Numerical Lists}\label{historical-philosophical-note-the-form-generation-tree-in-pux101ux1e47ini-and-the-boundary-of-sux101ux1e43khyas-numerical-lists}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif of the classical source.} In the ancient Indian grammar of P\={a}\d{n}ini (\emph{A\d{s}\d{t}\={a}dhy\={a}y\={\i}}, c.~4th century BCE), one and the same phonetic surface of a word-form can arise from different chains of application of general rules (\emph{utsarga}) and local exceptions (\emph{apav\={a}da}), indexed by auxiliary marker-labels (\emph{it / anubandha}, \emph{A\d{s}\d{t}\={a}dhy\={a}y\={\i}} \texttt{1.\dotbrk{}3.\dotbrk{}2--1.\dotbrk{}3.\dotbrk{}9}), which upon recognition and indexing are immediately subject to unconditional deletion by rule \texttt{1.\dotbrk{}3.\dotbrk{}9} (\emph{tasya lopa\d{h}}), yet leave a procedural trace in selecting subsequent s\={u}tras (cf.~\texttt{1.\dotbrk{}1.\dotbrk{}62} \emph{pratyayalope pratyayalak\d{s}a\d{n}am}). Nearby, in classical S\={a}\d{m}khya (\emph{S\={a}\d{m}khya-k\={a}rik\={a}} \texttt{SK 3, 22, 46--51}), fixed mnemonic lists are widely used (\texttt{25} \emph{tattvas}, \texttt{13} instruments \emph{kara\d{n}a}, \texttt{50} divisions of \emph{pratyayasarga}).
\item
  \textbf{Strict realization in DOT.} P\={a}\d{n}ini's mechanism gives an exact historical prototype of the distinction analyzed in \texttt{\S{}I.\dotbrk{}7.\dotbrk{}1} between \textbf{the generation tree of an expression \(e \in E\)} (containing hidden markers of history) and \textbf{the flat output value \(\mathrm{val}(e)\)} after an erasing reading (\emph{lopa}): as long as the markers are retained in the intermediate record, subsequent rules distinguish homonymous stems, but after final erasure the surface form alone does not allow one to uniquely invert the derivation.
\item
  \textbf{Boundary of comparison.} We strictly separate the operational architecture of rules with markers (which in Chapter \texttt{III.\dotbrk{}3} is compared with finite rewriting automata) from any attempts to bring traditional numerical lists of S\={a}\d{m}khya (\texttt{13}, \texttt{25}, \texttt{50}) closer to the number-theoretic quantities of the present chapter (such as \(R_3 = 13\) ternary rays or \(6k \mp 1 = 25\) at \(k=4\)): the mnemonic lists of a philosophical school do not serve as premises, witnesses, or explanations for a single arithmetic theorem of DOT.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}8}}{Transition to Chapter I.8}}\label{transition-to-chapter-i.8}

We have seen how the internal geometry of the divisor window \(D(N)\) of a single number is organized and why non-Boolean primary floors (\(3^2\) in \(45\), \(2^2\) in \(12\)) violate a naive decomposition into coprime pieces. In the next \textbf{Chapter \texttt{I.\dotbrk{}8}} we will turn these lattices into an active computational tool: we will find out how several modular or divisor windows assemble into a single residue ring, draw the strict boundary of \textbf{an oracle-free observer on a composite modulus \(N = pq\)} (who does not know the prime factors \(p\) and \(q\) in advance), and then transfer the very same question about a finite window to infinite numerical sequences using Hankel matrices.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport of Chapter \texttt{I.\dotbrk{}7} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport of Chapter I.7 (Book I v4.0)}}\label{verifiability-passport-of-chapter-i.7-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N07} (non-isomorphism of additive and multiplicative structures, Boolean and non-Boolean divisor lattices \(D(N)\), equilibrium window \(1+\pi(N)=N/2\), domain of the equation \(x+y+z=xyz\), satellite criterion \(A(p)\mid p\#\), projective ternary rays and boundary of Ljunggren's theorem, finite divisor product and formal Euler series).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded mode, \texttt{Int /\dotbrk{} BigInt /\dotbrk{} Rational\{BigInt\}}, without \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I07-A} (graphs on \(\{1,2,3,6\}\), lattices \(D(6), D(30), D(12), D(45)\), and equilibrium \(1+\pi(N)=N/2\) for \(N\le 500\) with the identity \(m=\pi(2m)+c(2m)\)) and \texttt{GATE-I07-B} (\(x+y+z=xyz\) with all \(6\) permutations of \((1,2,3)\) and integer triples \((-a,0,a)\), satellite \(A(p)\mid p\#\) with failures \(p=7, 17\) and \((6k\mp 1)^2-1\equiv 0\pmod{24}\), \((3^d-1)/2\) up to \(d=40\), finite Euler on \(D(360)\) in \(\mathbb{Q}\), and pentagonal series up to \(t^{100}\)).
\item
  \textbf{Specification index \texttt{Lean 4} (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}additive\_\dotbrk{}multiplicative\_\dotbrk{}not\_\dotbrk{}isomorphic}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}divisor\_\dotbrk{}lattice\_\dotbrk{}complement}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}prime\_\dotbrk{}count\_\dotbrk{}small\_\dotbrk{}solutions}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}xyz\_\dotbrk{}ordered}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}satellite\_\dotbrk{}squarefree\_\dotbrk{}criterion}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}ljunggren\_\dotbrk{}specialization}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}divisor\_\dotbrk{}product}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}pentagonal\_\dotbrk{}substitution}.
\item
  \textbf{Full 8-point passports of figures \texttt{Fig. I.\dotbrk{}7.\dotbrk{}1--I.\dotbrk{}7.\dotbrk{}2} and statement certification registry:} moved to \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.8. Finite Windows, Oracle-Free Contract, and Hankel Matrices}\label{chapter-i.8.-finite-windows-oracle-free-contract-and-hankel-matrices}

\begin{quote}
\emph{``Seeing through a small window does not yet mean knowing the hidden axes of the whole; yet whenever the trace in the window obeys a strict recurrence law, the size of the hidden linear memory betrays itself without a single glance inside the box.''}
\end{quote}

Imagine that a large number is not shown to you in full---you are allowed to learn only its remainders upon division by \(3\), by \(5\), and by \(7\). When are these remainders enough to reconstruct the number, and when are they not? And what is one to do if the divisors themselves are unknown? With these two questions the chapter begins.

In \textbf{Chapter \texttt{I.\dotbrk{}7}} we verified that the additive counting scale and the multiplicative divisor lattice \(D(N)\) cannot be reduced to one another by any permutation of names, while the appearance of even a single squared prime factor (\(N = 12 = 2^2 \cdot 3\) or \(N = 45 = 3^2 \cdot 5\)) turns the Boolean cube of coprime features into a multi-story primary tower without classical complements. Now we will take the next constructive step and ask: \textbf{what exactly is a finite observer capable of learning about a large number or an infinite stream of numbers if only finite observation windows and honest arithmetic operations are available?}

Two connected problems are examined in the chapter:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Spatial unfolding across finite modular and divisor windows (\texttt{\S{}\S{}I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}3}).} A single fixed integer \(x\) or an unknown divisor \(d \mid N\) is observed simultaneously through several small windows---remainders \(x \bmod m_i\) or greatest common divisors \(\gcd(m_i, r)\). We will show when such windows assemble into complete knowledge of the whole (the Chinese Remainder Theorem and the theorem on gluing a cover by \(\operatorname{lcm}\)), why on a composite modulus \(N = pq\) with unknown factors an explicit \textbf{oracle-free contract} of an honest observer is required, and how iterative squaring of a probe \(x_{k+1} = \gcd(N, x_k^2)\) completes a partial catch into an entire primary tower.
\item
  \textbf{Temporal unfolding along a numerical sequence (\texttt{\S{}\S{}I.\dotbrk{}8.\dotbrk{}4--I.\dotbrk{}8.\dotbrk{}6}).} Instead of several parallel moduli, the observer has a single window sliding along an infinite sequence of responses \(a = (a_0, a_1, a_2, \dots)\) over a field \(K\). Here the table of shifted windows turns into the infinite \textbf{Hankel matrix} \(H(a)_{i,j} = a_{i+j}\), its finite rank exactly measures the volume of hidden linear memory (Kronecker's theorem), reduction modulo a prime \(p\) vividly shows the collapse of resonant modes when frequencies coincide, and passing to a nonlinear polynomial step over \(\mathbb{F}_p\) reveals finite compression basins and their strict arithmetic limits.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.8.1. Two Gears of One Clock and the Honest Observer's Contract on a Composite Modulus}\label{i.8.1.-two-gears-of-one-clock-and-the-honest-observers-contract-on-a-composite-modulus}

Let us begin with a simple tabletop mechanism. Suppose two meshed toothed wheels with marked zero teeth rotate before us: the first wheel has \(m_1 = 9\) teeth (remainders \(0, 1, \dots, 8\)), the second has \(m_2 = 5\) teeth (remainders \(0, 1, 2, 3, 4\)). At each click of the shaft both wheels turn by one tooth simultaneously, so that after \(x\) clicks the instrument displays a pair of remainders

\[\Phi_{9,5}(x) \;=\; (x \bmod 9,\; x \bmod 5) \;\in\; \mathbb{Z}/9\mathbb{Z} \times \mathbb{Z}/5\mathbb{Z}.\]

Will both readings repeat before the shaft makes \(9 \cdot 5 = 45\) clicks? For both wheels to return to zero simultaneously, the number of steps \(x\) must be divisible by both \(9\) and \(5\). Since \(\gcd(9, 5) = 1\), the least positive common multiple equals \(\operatorname{lcm}(9, 5) = 45\). Thus all \(45\) states of the large wheel \(\mathbb{Z}/45\mathbb{Z}\) map into the \(9 \times 5 = 45\) pairs of readings \textbf{without a single collision and without a single omission}. Moreover, we can write down an explicit inverse assembler without guessing \(x\) by brute force. Let us find two basis numbers (``orthogonal keys''):

\begin{itemize}
\tightlist
\item
  the number \(e_1 = 10\) is a multiple of \(5\), but upon division by \(9\) gives remainder \(1\): \(\Phi_{9,5}(10) = (1, 0)\);
\item
  the number \(e_2 = 36\) is a multiple of \(9\), but upon division by \(5\) gives remainder \(1\): \(\Phi_{9,5}(36) = (0, 1)\).
\end{itemize}

These two keys modulo \(45\) satisfy three orthogonal idempotent relations: their sum equals \(10 + 36 = 46 \equiv 1 \pmod{45}\), the square of each coincides with itself (\(10^2 = 100 \equiv 10 \pmod{45}\), \(36^2 = 1296 \equiv 36 \pmod{45}\)), and their product vanishes (\(10 \cdot 36 = 360 = 8 \cdot 45 \equiv 0 \pmod{45}\)). Therefore any pair of readings \((a, b) \in \mathbb{Z}/9\mathbb{Z} \times \mathbb{Z}/5\mathbb{Z}\) is instantly assembled into a unique residue modulo \(45\) by the linear formula

\[x \;\equiv\; 10a + 36b \pmod{45}.\]

For instance, if the first wheel shows \(a = 7\) and the second \(b = 3\), then \(10 \cdot 7 + 36 \cdot 3 = 70 + 108 = 178 = 3 \cdot 45 + 43\), and indeed \(43 = 4 \cdot 9 + 7 = 8 \cdot 5 + 3\). The first wheel \(m_1 = 9 = 3^2\) is composite and does not decompose into two smaller wheels of \(3\) teeth each (\(\gcd(3, 3) = 3 \neq 1\)), but with five it is coprime (\(\gcd(9, 5) = 1\)), and therefore the decomposition between the whole primary towers \(3^2\) and \(5^1\) works faultlessly.

What will happen if we replace the wheels with a pair sharing a common divisor: \(m_1 = 4\) and \(m_2 = 6\), where \(\gcd(4, 6) = 2 > 1\) and \(m_1 m_2 = 24\)? Then both wheels always show \textbf{the same parity}: for even \(x\) both remainders are even, for odd \(x\) both are odd. Out of the \(4 \times 6 = 24\) conceivable pairs \((a, b)\), exactly half (all \(12\) opposite-parity pairs, such as \((0 \bmod 4,\; 1 \bmod 6)\)) are \textbf{unreachable altogether}, while every reachable pair repeats modulo \(24\) twice (thus \(x = 0\) and \(x = 12\) are indistinguishable and give \((0, 0)\), because the true period of the mechanism equals \(\operatorname{lcm}(4, 6) = 12\), not \(24\)).

Let us formulate the law of modular windows in general form.

\begin{quote}
\textbf{Theorem I.8.1 (Chinese Remainder Theorem for pairwise coprime windows).}\\
\emph{Classical foundation.} Classical Chinese Remainder Theorem for coprime moduli and compatibility criterion for systems of congruences modulo non-coprime integers (Ore, 1952). \emph{Contribution of this book:} Oracle-free observation contract on a composite modulus \(N = pq\): separating the hidden torus isomorphism \(\mathbb{Z}/p\mathbb{Z} \times \mathbb{Z}/q\mathbb{Z}\) from the open Euclidean probe \(\gcd(N, r)\) (\texttt{60} silent invertible residues vs.~\texttt{16} axial hits on \(N = 77\)). Let the positive integer moduli \(m_1, m_2, \dots, m_k \in \mathbb{Z}_{>0}\) be pairwise coprime: \(\gcd(m_i, m_j) = 1\) for all \(i \neq j\), and let \(N = m_1 m_2 \cdots m_k\). Then the joint reading of remainders \[\Phi(x \bmod N) \;=\; (x \bmod m_1,\; x \bmod m_2,\; \dots,\; x \bmod m_k)\] is an \textbf{isomorphism of commutative rings with unity} \[\mathbb{Z}/N\mathbb{Z} \;\xrightarrow{\;\sim\;}\; \mathbb{Z}/m_1\mathbb{Z} \times \mathbb{Z}/m_2\mathbb{Z} \times \dots \times \mathbb{Z}/m_k\mathbb{Z}.\] The inverse map is given by the explicit formula \(\Phi^{-1}(a_1,\dots,a_k) \equiv \sum_{i=1}^k e_i a_i \pmod N\), where \(M_i = N/m_i\), \(u_i \equiv M_i^{-1} \pmod{m_i}\) (existing thanks to \(\gcd(M_i, m_i) = 1\)), and \(e_i = M_i u_i \bmod N\) is a family of pairwise orthogonal idempotents (\(e_i^2 \equiv e_i\), \(e_i e_j \equiv 0\) for \(i \neq j\), \(\sum_{i=1}^k e_i \equiv 1 \pmod N\)).
\end{quote}

\emph{Proof.} By definition of reduction modulo \(m_i \mid N\), the map \(\Phi\) preserves zero, unity, addition, and multiplication, i.e., is a ring homomorphism. If \(x \in \ker \Phi\), then \(m_i \mid x\) for all \(i = 1, \dots, k\); since the moduli are pairwise coprime, their least common multiple equals the product \(N = \prod_{i=1}^k m_i\), whence \(N \mid x\), and thus \(\ker \Phi = \{0\}\). An injective map between two finite sets of the same cardinality \(N = \prod_{i=1}^k m_i\) is automatically bijective. For the keys \(e_i = M_i u_i\), when \(j \neq i\) the number \(m_j\) divides \(M_i = N/m_i\), so \(e_i \equiv 0 \pmod{m_j}\), whereas modulo \(m_i\) we have \(e_i \equiv M_i u_i \equiv 1 \pmod{m_i}\). Consequently, \(\Phi(e_i)\) is the \(i\)-th standard basis vector with unity in the \(i\)-th position and zeros elsewhere, whence by linearity \(\Phi\bigl(\sum_i e_i a_i\bigr) = (a_1, \dots, a_k)\). \(\square\)

It might seem that Theorem \texttt{I.\dotbrk{}8.\dotbrk{}1} completely settles the question: every composite ring \(\mathbb{Z}/N\mathbb{Z}\) for \(N = pq\) (\(p \neq q\) odd primes) is simply the direct product of two fields \(\mathbb{F}_p \times \mathbb{F}_q\). At the same time, one must distinguish between the existence of a decomposition and the ability to compute it from the available data.

\textbf{Who exactly holds the gears \(p\) and \(q\) in their hands?} Imagine that external nature has handed the observer \textbf{only the number \(N = pq\) itself} (say, in our pedagogical model \(N = 77\), and in a real problem an \(N\) of hundreds of decimal digits), but \textbf{has communicated neither \(p\) nor \(q\)}. The hidden torus \(\mathbb{F}_p \times \mathbb{F}_q\) objectively exists inside \(\mathbb{Z}/N\mathbb{Z}\): every residue \(x \in \mathbb{Z}/N\mathbb{Z}\) has two objective hidden coordinates \((x \bmod p,\; x \bmod q)\), and two ``axes of zero divisors''---the multiples of \(p\) (where the first coordinate equals \(0\)) and the multiples of \(q\) (where the second coordinate equals \(0\)). However, the observer himself sees only the flat scale \(\{0, 1, \dots, N-1\}\). He can add, subtract, and multiply residues modulo \(N\), but cannot directly compute either \(x \bmod p\) or the orthogonal idempotents \(e_1, e_2\) (after all, knowing a non-trivial idempotent \(e_1 \notin \{0, 1\}\) immediately decomposes \(N\) into factors via \(\gcd(N, e_1) = q\) and \(\gcd(N, e_1 - 1) = p\)).

What, then, is the sole legitimate instrument connecting flat computations modulo \(N\) with the hidden axes of the torus \(\mathbb{F}_p \times \mathbb{F}_q\)? It is the Euclidean algorithm---\textbf{the divisor probe} \(\delta_N(r) = \gcd(N, r)\), which runs in time polynomial in the number of bits without any prior knowledge of the decomposition of \(N\).

{\fontsize{7.79pt}{9.19pt}\selectfont\begin{verbatim}
  HIDDEN GEOMETRY OF THE TORUS Z/pZ x Z/qZ       OPEN WINDOW OF THE REAL EXECUTOR (given only N)
  (visible only to an external oracle with (p,q)) (only +, -, . mod N and Euclidean gcd are available)

   x mod q ^                                      Input: public modulus N = 77 (factors hidden)
        10 | .  *  .  .  .  .  .                           |
         8 | .  x=8=(1,8)      .                           v
         4 | .  y=15=(1,4)     .                  Ring step: r = P(x) mod N  (e.g., r = x - 1)
         1 | .  1=(1,1)        .                           |
         0 +---------------------> x mod p                 v
           0  1  2  3  4  5  6                    Euclidean probe: d = gcd(N, r) in {1, p, q, N}
           ^                                        * d = 1  (60 invertible residues): axes missed
           | axis x == 0 (mod 7): 10 non-zero points * d = N  (residue r == 0): trivial coincidence
             immediately yield gcd(77, r) = 7!      * 1 < d < N (16 axis points): FACTOR FOUND!
\end{verbatim}}

\textbf{Fig. I.8.1.} The hidden torus \(\mathbb{Z}/p\mathbb{Z} \times \mathbb{Z}/q\mathbb{Z}\) and the oracle-free observer's contract on the example \(N = 77 = 7 \cdot 11\).\\
On the left is the true two-dimensional CRT lattice \((x \bmod 7,\; x \bmod 11)\): two invertible residues \(x = 8 \mapsto (1, 8)\) and \(y = 15 \mapsto (1, 4)\) lie on the same vertical line \(x \equiv 1 \pmod 7\), but neither touches the zero axes (\(\gcd(77, 8) = \gcd(77, 15) = 1\)). On the right is the circuit of the real executor: without knowing the number \(7\), it computes the open polynomial \(r = x - 1 \bmod 77\), shifting the entire vertical line \(x \equiv 1 \pmod 7\) directly onto the vertical zero axis \(r \equiv 0 \pmod 7\), after which the Euclidean probe \(\gcd(77, 7) = 7\) and \(\gcd(77, 14) = 7\) legitimately extracts the hidden factor.

Let us check the balance of forces on the pedagogical modulus \(N = 77 = 7 \cdot 11\) across all \(77\) residues \(r \in \{0, 1, \dots, 76\}\):

\begin{itemize}
\tightlist
\item
  exactly \(\varphi(77) = (7 - 1)(11 - 1) = 60\) residues are coprime to \(77\) and return the silent answer \(\gcd(77, r) = 1\);
\item
  exactly \(1\) residue (\(r = 0\), the intersection of both zero axes) returns the trivial answer \(\gcd(77, 0) = 77\);
\item
  exactly \(77 - 60 - 1 = 16\) non-zero non-invertible residues lie on the two punctured axes of zero divisors: \(10\) multiples of seven (\(7, 14, 21, 28, 35, 42, 49, 56, 63, 70\)) return \(\gcd(77, r) = 7\), and \(6\) multiples of eleven (\(11, 22, 33, 44, 55, 66\)) return \(\gcd(77, r) = 11\).
\end{itemize}

From this follows a strict methodological contract, which we fix for the entire book.

\begin{quote}
\textbf{Definition I.8.1 (Contract of an oracle-free algorithm on a composite modulus).}\\
An algorithm on input \(N \in \mathbb{Z}_{>1}\) is called \textbf{oracle-free (honest with respect to the unknown decomposition of \(N\))} if every one of its elementary steps uses exclusively:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the public integer \(N\) and constants chosen prior to presenting the hidden divisors;
\item
  the ring operations of addition, subtraction, and multiplication modulo \(N\) (as well as integer division with remainder by numbers already discovered by the algorithm);
\item
  congruence testing \(u \equiv v \pmod N\) and the Euclidean probe \(\delta_N(r) = \gcd(N, r)\).
\end{enumerate}

No appeal to the hidden projections \(x \bmod p\), the order of the multiplicative group \(\mathbb{F}_p^\times\), the Legendre symbol \(\left(\frac{x}{p}\right)\) modulo an unknown prime \(p \mid N\), or the CRT idempotents \(e_i\) \textbf{is permitted inside the executor's code}; the hidden geometry of the CRT is used exclusively in the external mathematical proof of correctness and in estimating the probability that \(P(x) \bmod N\) hits the axes of zero divisors.
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.8.2. Three Traps of Finite Windows: Oracle Leak, Gluing Blindness, and Initial Impulse}\label{i.8.2.-three-traps-of-finite-windows-oracle-leak-gluing-blindness-and-initial-impulse}

Before building the general algebra of divisor and sequence windows, let us single out three characteristic errors on which intuition most often stumbles when working with partial observations of a number.

\subsubsection{Trap 1. Substituting a Hidden Coordinate for an Oracle-Free Step (``Oracle Leak'')}\label{trap-1.-substituting-a-hidden-coordinate-for-an-oracle-free-step-oracle-leak}

When a researcher studies a composite number \(N = pq\) on paper, knowing \(p = 7\) and \(q = 11\) in advance, they see beautiful symmetries inside the field \(\mathbb{F}_7\): for instance, by Fermat's Little Theorem, for any \(a \not\equiv 0 \pmod 7\) the number \(a^{6} - 1\) is divisible by \(7\). If one imperceptibly writes the exponent \(p - 1\) or the condition ``choose \(x\) with \(x \bmod p = 1\)'' into a step of the algorithm, on small examples the program will instantly decompose \(N\)---but only because the answer was secretly fed to its input. The contract of \texttt{Definition I.\dotbrk{}8.\dotbrk{}1} places a strict barrier against such self-deceptive leakage: if a step uses \(r = a^M - 1 \bmod N\), then the exponent \(M\) must be built from open small numbers without the slightest participation of the unknown \(p\) (as in Pollard's classical \(p-1\) method, where \(M = \operatorname{lcm}(1, 2, \dots, B)\) is chosen from an open smoothness bound \(B\), while the hidden condition \((p-1) \mid M\) explains only for which \(p\) the probe \(\gcd(N, r)\) will succeed).

\subsubsection{Trap 2. Loss of Multiplicity of a Primary Floor When Splitting a Window Without the Original Probe}\label{trap-2.-loss-of-multiplicity-of-a-primary-floor-when-splitting-a-window-without-the-original-probe}

Suppose the modulus \(N = A \cdot B\) is split into two factors \(A\) and \(B\), and two local observers have reported to us only their partial catches \(d_A = \gcd(A, r)\) and \(d_B = \gcd(B, r)\), having erased the probe \(r\) itself. If \(\gcd(A, B) = 1\), then \(\gcd(N, r) = d_A \cdot d_B\) is recovered unconditionally. Yet as soon as \(A\) and \(B\) share a common prime floor, information is irreversibly lost. Take \(N = 25 = 5 \cdot 5\), \(A = 5\), \(B = 5\):

\begin{itemize}
\tightlist
\item
  for the probe \(r_1 = 20\), both local windows see \((d_A, d_B) = (\gcd(5, 20),\, \gcd(5, 20)) = (5, 5)\), whereas the true greatest common divisor with the modulus equals \(\gcd(25, 20) = 5\);
\item
  for the probe \(r_2 = 25\), both windows see \textbf{the very same pair} \((d_A, d_B) = (\gcd(5, 25),\, \gcd(5, 25)) = (5, 5)\), whereas the true greatest common divisor equals \(\gcd(25, 25) = 25\).
\end{itemize}

No function \(f(d_A, d_B)\) can simultaneously output \(5\) and \(25\) on one and the same input \((5, 5)\): without retaining the probe \(r\) itself (or without covering the entire tower \(25\) by at least one of the windows), the second floor of the power of five disappears into a blind spot.

\subsubsection{Trap 3. Confusing the Degree of the Denominator of a Rational Series with the Full Hankel Rank}\label{trap-3.-confusing-the-degree-of-the-denominator-of-a-rational-series-with-the-full-hankel-rank}

Let us now move to an infinite sequence \(a = (a_0, a_1, a_2, \dots)\) and its generating series \(F(t) = \sum_{n=0}^{\infty} a_n t^n\). Very often a careless rule is stated: \emph{``the rank of the Hankel matrix of a sequence equals the degree of the denominator \(Q(t)\) of its rational generating function \(P(t)/Q(t)\)''}. Let us test this statement on a tiny sequence with a single delayed impulse:

\[a \;=\; (0,\; 1,\; 0,\; 0,\; 0,\; \dots), \qquad F(t) \;=\; t \;=\; \frac{t}{1}.\]

Here the irreducible denominator is \(Q(t) = 1\), and its degree is \(\deg Q = 0\). If the Hankel rank equaled \(\deg Q\), the Hankel matrix would be zero. Meanwhile, its top-left \(2 \times 2\) corner has the form

\[H^{(2)}(a) \;=\; \begin{pmatrix} a_0 & a_1 \\ a_1 & a_2 \end{pmatrix} \;=\; \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad \det H^{(2)}(a) \;=\; -1 \;\neq\; 0,\]

while all rows and columns with indices \(\ge 2\) are identically zero, so that the true rank equals \(\operatorname{rank}_K H(a) = 2 \neq 0\). Why did two units of memory arise where identical zero reigns in the tail? Because the recurrence relation begins to act only after working through the initial transient segment of length \(\deg P\), and the Hankel matrix actually counts \textbf{both the persistent pole modes of the denominator \(Q\) and the finite delay of the numerator \(P\)}, yielding the exact formula \(\max(\deg P + 1,\; \deg Q)\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.8.3. Three Regimes of Divisor Memory: Primary Saturation, Probe Transfer, and Cover Gluing}\label{i.8.3.-three-regimes-of-divisor-memory-primary-saturation-probe-transfer-and-cover-gluing}

Let us return to the oracle-free probe \(\delta_N(r) = \gcd(N, r)\) and show how to handle non-Boolean primary towers of a modulus \(N\) without loss.

\subsubsection{Regime 1. Primary Saturation of a Single Probe by Squaring}\label{regime-1.-primary-saturation-of-a-single-probe-by-squaring}

Suppose the probe has caught a non-trivial divisor \(x_0 = \gcd(N, r)\), but has hooked only the lower floor of some primary tower. For instance, at \(N = 360 = 2^3 \cdot 3^2 \cdot 5\) and \(r = 6\), the initial catch equals \(x_0 = \gcd(360, 6) = 6 = 2^1 \cdot 3^1\). It is too early to divide \(360\) by \(6\): the quotient \(360 / 6 = 60 = 2^2 \cdot 3 \cdot 5\) is still not coprime to \(6\) (\(\gcd(6, 60) = 6\)), and we cannot apply the Chinese Remainder Theorem to the pair \((6, 60)\). How can one extract in an oracle-free manner from \(x_0\) the \textbf{entire} tower of twos and threes entering \(N\)? It suffices to iteratively square the current catch under the protection of \(\gcd(N, \cdot)\):

\[x_{k+1} \;=\; \gcd(N,\; x_k^2) \qquad (k = 0, 1, 2, \dots).\]

Let us trace this process on \(N = 360\) starting from \(x_0 = 6\):

\begin{itemize}
\tightlist
\item
  step 1: \(x_1 = \gcd(360,\; 6^2) = \gcd(360, 36) = 36 = 2^2 \cdot 3^2\);
\item
  step 2: \(x_2 = \gcd(360,\; 36^2) = \gcd(360, 1296) = 72 = 2^3 \cdot 3^2\);
\item
  step 3: \(x_3 = \gcd(360,\; 72^2) = \gcd(360, 5184) = 72 = x_2\) --- \textbf{saturation is reached.}
\end{itemize}

Now the complementary factor equals \(360 / 72 = 5\), and the strict coprime splitting \(\gcd(72, 5) = 1\) holds, ready for Theorem \texttt{I.\dotbrk{}8.\dotbrk{}1}. In exactly the same way, on \(N = 45 = 3^2 \cdot 5\) from \(x_0 = 3\) one step gives \(x_1 = \gcd(45, 9) = 9\) and the coprime splitting \(45 = 9 \cdot 5\).

\begin{quote}
\textbf{Lemma I.8.1 (Law of primary saturation of a probe).}\\
\emph{Classical foundation.} \(p\)-adic valuations \(v_p(x)\) and greatest-common-divisor algorithms in the ring of integers. \emph{Contribution of this book:} Oracle-free primary saturation iteration \(x_{k+1} = \gcd(N, x_k^2)\) doubling the valuations of all captured prime factors and reaching the full primary floor in at most \(\lceil \log_2 \max_{p \mid N} v_p(N) \rceil\) steps. For any \(N \in \mathbb{Z}_{\ge 2}\) (at \(N = 1\) the sequence is constant \(x_k \equiv 1\) in \(0\) steps) and initial divisor \(x_0 = \gcd(N, r) \mid N\), the sequence \(x_{k+1} = \gcd(N, x_k^2)\) grows monotonically with respect to divisibility and in at most \(K = \lceil \log_2(\max_{p \mid N} v_p(N)) \rceil \le \lceil \log_2 \log_2(N + 1) \rceil\) steps stabilizes at the \textbf{saturated primary block} \[x_K \;=\; N_{\mathrm{sat}}(x_0) \;=\; \prod_{p \mid x_0} p^{v_p(N)}, \qquad \gcd\!\bigl(N_{\mathrm{sat}}(x_0),\; N / N_{\mathrm{sat}}(x_0)\bigr) \;=\; 1.\]
\end{quote}

\emph{Proof.} For each prime \(p\), the exponent \(v_p(x_{k+1}) = \min\bigl(v_p(N),\, 2 v_p(x_k)\bigr)\), whence by induction \(v_p(x_k) = \min\bigl(v_p(N),\, 2^k v_p(x_0)\bigr)\). If \(p \nmid x_0\), then \(v_p(x_0) = 0\) and \(v_p(x_k) = 0\) for all \(k\) (no extraneous prime factors are mixed in). If instead \(p \mid x_0\), then \(v_p(x_0) \ge 1\), and as soon as \(2^k \ge v_p(N)\), we have \(v_p(x_k) = v_p(N)\), and hence \(p \nmid (N / x_K)\). \(\square\)

Let us note an important \textbf{boundary caveat}: if the entire modulus is a power of a single prime number, for example \(N = 9 = 3^2\), and a proper divisor \(x_0 = 3\) is found, then saturation will yield \(x_1 = \gcd(9, 9) = 9 = N\). This is not a loss of information (after all, \(9\) truly has no coprime non-trivial decomposition \(9 = A \cdot B\) with \(\gcd(A, B) = 1\)), but a direct reminder that primary saturation splits off \textbf{coprime blocks}, whereas testing whether a number is a pure power \(N = m^k\) (\(k \ge 2\)) is performed by a separate exact integer root extraction.

\subsubsection{\texorpdfstring{Regime 2. Transferring a Probe to a Submodulus and the 7-Step Lift with Retained \(r\)}{Regime 2. Transferring a Probe to a Submodulus and the 7-Step Lift with Retained r}}\label{regime-2.-transferring-a-probe-to-a-submodulus-and-the-7-step-lift-with-retained-r}

How should probe results be transmitted between a large modulus \(N\) and its divisors \(A, B \mid N\)? When passing from a larger modulus to its divisor, information descends without distortion. When reconstructing from two non-coprime parts \(N = AB\), the local values \((d_A, d_B)\) alone are insufficient. In a distributed or hierarchical computation, two local executors have already found \(d_A = \gcd(A, r)\) and \(d_B = \gcd(B, r)\) on their smaller registers \(A\) and \(B\); in order not to rerun the Euclidean algorithm from scratch at the full bit-length of the large modulus \(N\), the central node first assembles the already discovered part of the divisor \(D = \operatorname{lcm}(d_A, d_B)\), reduces both the modulus and the probe by \(D\) (\(N' = N/D\), \(r' = r/D\)), and picks up the missing multiplicity of shared primary towers with a single reduced call \(C = \gcd(N', r')\).

\begin{quote}
\textbf{Lemma I.8.2 (Exact downward descent and recovery of \(\gcd(N, r)\) when retaining the probe).}\\
\emph{Classical foundation.} Arithmetic of \(p\)-adic minima and sums \(\min(a+b, c)\) for greatest common divisors and least common multiples. \emph{Contribution of this book:} Separation of three divisor-memory regimes of local windows \(m_A, m_B \mid N\), counterexample of losing the squared floor on \(N = 25\) from \((g_A, g_B)\) alone, and explicit 7-operation formula recovering \(\gcd(N, r)\) when retaining the probe \(r\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Unconditional descent to a divisor:} for any divisor \(A \mid N\) and any \(r \in \mathbb{Z}\), one has \(\gcd(A, \gcd(N, r)) = \gcd(A, r)\).
\item
  \textbf{Seven-step lift to a product \(N = AB\) via the reduced cofactor with retained \(r\):} suppose two local windows have computed the partial answers \(d_A = \gcd(A, r)\) and \(d_B = \gcd(B, r)\) and retained the probe \(r\) (its residue modulo \(N\) suffices). Set \begin{gather*}g = \gcd(d_A, d_B), \quad q_A = d_A / g, \quad D = q_A \cdot d_B = \operatorname{lcm}(d_A, d_B),\\ N' = N / D, \quad r' = r / D, \quad C = \gcd(N', r').\end{gather*} Then \(D \mid \gcd(N, r)\), the residual step \(C = \gcd(N', r')\) is executed on the reduced modulus \(N' = N/D \le N\) (with \(C = 1\) automatically whenever \(\gcd(d_A, d_B) = 1\)), and the product \(D \cdot C\) is equal to \(\gcd(N, r)\) for any (including non-coprime) \(A\) and \(B\) with \(N = AB\).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The greatest common divisor is associative and commutative on the lattice of positive integers: since \(A \mid N\), we have \(\gcd(A, N) = A\), whence \(\gcd(A, \gcd(N, r)) = \gcd(\gcd(A, N), r) = \gcd(A, r)\).\\
\item
  Since \(d_A \mid A \mid N\) and \(d_B \mid B \mid N\), as well as \(d_A \mid r\) and \(d_B \mid r\), the least common multiple \(D = \operatorname{lcm}(d_A, d_B)\) divides both \(N\) and \(r\), i.e., \(D \mid \gcd(N, r)\), and the divisions \(N' = N/D\) and \(r' = r/D\) are entirely integer. By homogeneity of the greatest common divisor, \(\gcd(N, r) = \gcd(D N', D r') = D \cdot \gcd(N', r') = D \cdot C\). \(\square\)
\end{enumerate}

Let us check this formula on both of our examples. In the trap \(N = 25 = 5 \cdot 5\) (\(A = B = 5\)), both points \(r_1 = 20\) and \(r_2 = 25\) give \(D = \operatorname{lcm}(5, 5) = 5\) and \(N' = 25/5 = 5\), but the retained probe instantly separates them at the sixth step: for \(r_1 = 20\) we obtain \(r'_1 = 4\) and \(C_1 = \gcd(5, 4) = 1 \implies D C_1 = 5\), while for \(r_2 = 25\) we obtain \(r'_2 = 5\) and \(C_2 = \gcd(5, 5) = 5 \implies D C_2 = 25\). On the composite modulus \(N = 360 = 20 \cdot 18\) at \(r = 72\), we have \(d_{20} = \gcd(20, 72) = 4\), \(d_{18} = \gcd(18, 72) = 18\), whence \(D = \operatorname{lcm}(4, 18) = 36\), and the residual pick-up \(C = \gcd(360/36,\, 72/36) = \gcd(10, 2) = 2\) returns the exact answer \(36 \cdot 2 = 72 = \gcd(360, 72)\).

Let us also make a small terminological caution here: when comparing the multiplicative gluing \(\operatorname{lcm}(a, b)\) with the additive sum \(a + b\), it is convenient to consider the integer \textbf{multiplicative-additive gap} \(\Delta_\otimes(a, b) = \operatorname{lcm}(a, b) - (a + b)\) (for example, \(\Delta_\otimes(2, 3) = 6 - 5 = +1 > 0\) for coprime \(2\) and \(3\), whereas on the coinciding pair \(\Delta_\otimes(2, 2) = 2 - 4 = -2 < 0\)). To avoid confusion between different chapters, we call \(\Delta_\otimes\) specifically the \emph{multiplicative-additive gap}, never confusing it either with the classical arithmetic M\"obius function \(\mu(n) \in \{-1, 0, +1\}\) or with the topological M\"obius strip that will appear when analyzing gluing obstructions in \textbf{Chapter \texttt{I.\dotbrk{}9}}.

\subsubsection{Regime 3. Error-Free Gluing of a Full Cover of Divisor Windows}\label{regime-3.-error-free-gluing-of-a-full-cover-of-divisor-windows}

When does a family of local divisor windows \(m_1, \dots, m_k \mid N\) after all reconstruct an unknown divisor \(d \mid N\) \textbf{without storing any external probe \(r\) at all}? Precisely when the windows jointly cover the full height of every primary tower of the number \(N\), i.e., \(\operatorname{lcm}(m_1, \dots, m_k) = N\).

\begin{quote}
\textbf{Theorem I.8.2 (Gluing a divisor from a pairwise compatible cover by \(\operatorname{lcm}\)).}\\
\emph{Classical foundation.} Distributivity of the divisor lattice \((D(N), \gcd, \operatorname{lcm})\) via prime-exponent valuations \(v_p\). \emph{Contribution of this book:} Sheaf-like gluing theorem for divisor windows: bijection \(d \mapsto (\gcd(d, m_i))_i\) and inverse assembly \(d = \operatorname{lcm}_i d_i\) between all divisors of \(N\) and local families compatible on pairwise seams \(\gcd(m_i, m_j)\) (\texttt{36 \ensuremath{\to} 9} on \(D(12) \times D(18)\)). Let the moduli \(m_1, \dots, m_k \mid N\) satisfy the full cover condition \(\operatorname{lcm}(m_1, \dots, m_k) = N\). Then the map of reading local traces \[d \;\longmapsto\; \bigl(\gcd(d, m_1),\; \gcd(d, m_2),\; \dots,\; \gcd(d, m_k)\bigr)\] defines a bijection between the lattice of all divisors \(D(N)\) and the set of all tuples \((d_1, \dots, d_k) \in D(m_1) \times \dots \times D(m_k)\) that are pairwise compatible on the intersections of the windows: \[\gcd\bigl(d_i,\; \gcd(m_i, m_j)\bigr) \;=\; \gcd\bigl(d_j,\; \gcd(m_i, m_j)\bigr) \qquad (\forall\, i, j),\] and the inverse assembly is unique and given by the formula \(d = \operatorname{lcm}(d_1, \dots, d_k)\).
\end{quote}

\emph{Proof.} If \(d_i = \gcd(d, m_i)\), then by associativity of \(\gcd\) both sides of the compatibility condition equal \(\gcd(d, \gcd(m_i, m_j))\), and for any prime \(p \mid N\) it follows from \(\operatorname{lcm}_i m_i = N\) that there exists an index \(i_*\) with \(v_p(m_{i_*}) = v_p(N) \ge v_p(d)\), whence \(\max_i v_p(d_i) = \max_i \min(v_p(d), v_p(m_i)) = v_p(d)\), i.e., \(\operatorname{lcm}(d_1, \dots, d_k) = d\). Conversely, let the tuple \((d_1, \dots, d_k)\) be pairwise compatible and set \(d = \operatorname{lcm}_i d_i \mid \operatorname{lcm}_i m_i = N\). Fix an index \(i\) and a prime \(p\); let the index \(j\) attain the maximum \(v_p(d) = v_p(d_j)\). Pairwise compatibility for the pair \((i, j)\) in the exponents of \(p\) states: \[\min\bigl(v_p(d_i),\; v_p(m_i),\; v_p(m_j)\bigr) \;=\; \min\bigl(v_p(d_j),\; v_p(m_i),\; v_p(m_j)\bigr).\] Since \(d_i \mid m_i\) and \(d_j \mid m_j\), we have \(v_p(d_i) \le v_p(m_i)\) and \(v_p(d_j) \le v_p(m_j)\), so the equality simplifies to \(\min(v_p(d_i), v_p(m_j)) = \min(v_p(d_j), v_p(m_i))\). But \(v_p(d_i) \le v_p(d) = v_p(d_j) \le v_p(m_j)\), so the left-hand side is simply equal to \(v_p(d_i)\), while the right-hand side equals \(\min(v_p(d), v_p(m_i)) = v_p(\gcd(d, m_i))\). By the arbitrariness of the prime \(p\), we obtain \(\gcd(d, m_i) = d_i\) for each \(i\). \(\square\)

This is vividly seen on \(N = 36 = 2^2 \cdot 3^2\) and two overlapping windows \(m_1 = 12 = 2^2 \cdot 3\) and \(m_2 = 18 = 2 \cdot 3^2\) (here they are not coprime: the intersection window equals \(\gcd(12, 18) = 6\), but their union covers both towers in full: \(\operatorname{lcm}(12, 18) = 36\)). Both \(D(12)\) and \(D(18)\) have \(6\) divisors each (\(36\) arbitrary pairs), yet the condition of trace coincidence on the common seam \(\gcd(d_1, 6) = \gcd(d_2, 6)\) carves out from the \(36\) pairs exactly \(9\) compatible pairs---precisely one for each of the \(9\) divisors of \(36\) (for instance, the pair \((d_1, d_2) = (12, 18)\) is compatible on six, since \(\gcd(12, 6) = 6 = \gcd(18, 6)\), and assembles into \(d = \operatorname{lcm}(12, 18) = 36\); by contrast, the pairs \((4, 18)\) and \((4, 9)\) are rejected by the seam, since \(\gcd(4, 6) = 2\), whereas \(\gcd(18, 6) = 6\) and \(\gcd(9, 6) = 3\)). Let us remember this construction: already in the next \textbf{Chapter \texttt{I.\dotbrk{}9}} we will see that on two overlapping windows local agreement is always sufficient for gluing, whereas on \textbf{three or more} windows a closed cohomological obstruction can arise.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.8.4. From Modular Windows to a Sequence Window: Hankel Matrices and Three Steps of Memory}\label{i.8.4.-from-modular-windows-to-a-sequence-window-hankel-matrices-and-three-steps-of-memory}

Let us now make a deliberate turn of viewpoint. In \texttt{\S{}\S{}I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}3} the object of observation rested in place while we applied different arithmetic windows \(m_1, \dots, m_k\) to it. Imagine now that the observation window is single, but step by step the system outputs an infinite sequence of scalar responses

\[a \;=\; (a_0,\; a_1,\; a_2,\; a_3,\; \dots), \qquad a_n \in K,\]

where \(K\) is some field (for example, the field of rational numbers \(\mathbb{Q}\) or a finite prime residue field \(\mathbb{F}_p = \mathbb{Z}/p\mathbb{Z}\)). At step \(i\) we can launch the shifted tail of the sequence \(R_i(a) = (a_i, a_{i+1}, a_{i+2}, \dots)\) and compare it with all previous tails through finite windows of length \(m\). Writing the tails \(R_0, R_1, R_2, \dots\) as rows one beneath another, we obtain the infinite symmetric \textbf{Hankel matrix} of the sequence \(a\) and the family of its finite corner windows \(H^{(m)}(a)\) of size \(m \times m\):

\[H(a) \;=\; (a_{i+j})_{i,j \ge 0} \;=\; \begin{pmatrix} a_0 & a_1 & a_2 & a_3 & \cdots \\ a_1 & a_2 & a_3 & a_4 & \cdots \\ a_2 & a_3 & a_4 & a_5 & \cdots \\ a_3 & a_4 & a_5 & a_6 & \cdots \\ \vdots & \vdots & \vdots & \vdots & \ddots \end{pmatrix}, \qquad H^{(m)}(a) \;=\; (a_{i+j})_{0 \le i, j \le m-1}.\]

So that the reader may form a unified panorama of the entire monograph, let us compare three kindred constructions of hidden memory that unfold successively from the beginning of Book I to the beginning of Book II:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1345}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1100}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2339}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2751}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2065}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Where introduced
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What is observed from outside
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What algebra is permitted to the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What measures the volume of hidden memory
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{1. Discrete Nerode memory} & \texttt{Ch. I.\dotbrk{}3} & Trajectory of answers \(\bigl(\beta(T^n x)\bigr)_{n \ge 0}\) from a finite alphabet & Only testing set-theoretic coincidence of tails (without addition) & Number \(|X / {\sim_\Gamma}|\) of distinct classes of reachable tails \\
\textbf{2. Scalar Hankel memory} & \textbf{\texttt{Ch. I.\dotbrk{}8}} & Single numerical sequence \(a = (a_n)_{n \ge 0}\) over a field \(K\) & Linear combinations of shifted tails \(R_i(a)\) with coefficients from the field \(K\) & \textbf{Hankel rank} \(\operatorname{rank}_K H(a) = \dim_K \operatorname{span}\{R_i(a)\}_{i \ge 0}\) \\
\textbf{3. Block operator memory} & \texttt{Ch. II.\dotbrk{}1} & Stream of multidimensional response matrices \(M_n = C B^n F : U \to Y\) & Operator composition and quotient space of reachable states modulo indistinguishable ones & Dimension of minimal Kalman--Ho realization \(\dim_K W_{\min}\) \\
\end{longtable}\endgroup

}

This table removes any sense of a leap: the Hankel matrix is precisely \textbf{the linearized Nerode construction from Chapter \texttt{I.\dotbrk{}3}}, applied to the shift operator \(S(a_0, a_1, a_2, \dots) = (a_1, a_2, a_3, \dots)\) in the vector space of sequences \(K^{\mathbb{N}}\). Indeed, the \(i\)-th row of the matrix \(H(a)\) is \(R_i = S^i(a)\). To say that the rank of the matrix \(H(a)\) is finite and equal to \(r\) is to say that the entire infinite family of shifts \(\{a,\, Sa,\, S^2 a,\, \dots\}\) fits inside a finite-dimensional \(S\)-invariant subspace of dimension \(r\). Two instructive examples immediately show how linear Hankel memory differs from purely set-theoretic counting of Nerode tails and what computational cost this difference carries:

\begin{itemize}
\tightlist
\item
  on the alternating sequence \(a_n = (-1)^n\) over \(\mathbb{Q}\), comparing tails without addition and scalar multiplication sees \textbf{\texttt{2} distinct tails} \((1, -1, 1, \dots)\) and \((-1, 1, -1, \dots) = -a\), whereas the linear span folds them onto a single line (\(S a = -a\)), giving Hankel rank \textbf{\texttt{1}};
\item
  on the unboundedly growing geometric progression \(a_n = 2^n\) over \(\mathbb{Q}\), there are \textbf{countably many} set-theoretic tails \(2^k(1, 2, 4, \dots)\) (a Nerode automaton with finitely many states is impossible), whereas the Hankel rank is still equal to \textbf{\texttt{1}} (\(S a = 2a\)): the finite dimension \texttt{1} of linear memory is achieved here at the price of linear growth of the bit-length of the rational register itself by \texttt{1} bit per tick (\texttt{Chapter I.\dotbrk{}4}), whereas reduction modulo an odd prime \(p\) turns the very same trajectory into a genuine finite cycle of period \(\operatorname{ord}_p(2)\). At the same time, the appeal to countable algebraic carriers (\(\mathbb{N}\), \(\mathbb{Z}[X]\), \(K[t]\), formal series \(K[[t]]\)) is completely legitimate already within Book I, since every coefficient and every finite Hankel minor is computed by a finite number of arithmetic operations without limiting passages, metrics, or analytic convergence.
\end{itemize}

{\fontsize{7.57pt}{8.93pt}\selectfont\begin{verbatim}
  HANKEL MATRIX H(a): CONSTANCY ON ANTIDIAGONALS i + j = n AND ROW SHIFT R_{i+1} = S(R_i)

           j=0   j=1   j=2   j=3
    R_0 [  a_0   a_1   a_2   a_3  ... ]  <-- original sequence a
    R_1 [  a_1   a_2   a_3   a_4  ... ]  <-- single shift S(a)
    R_2 [  a_2   a_3   a_4   a_5  ... ]  <-- double shift S^2(a)
    R_3 [  a_3   a_4   a_5   a_6  ... ]  <-- if R_r = c_1 R_{r-1} + ... + c_r R_0, then
                                             also R_{r+k} = c_1 R_{r+k-1} + ... + c_r R_k for all k >= 0!
\end{verbatim}}

\textbf{Fig. I.8.2.} Structure of the Hankel matrix \(H(a)_{i,j} = a_{i+j}\) as a table of shifts of a single stream of observations.\\
Along each antidiagonal \(i + j = n\) stands one and the same measurement \(a_n\), and passing from row \(R_i\) to row \(R_{i+1}\) coincides with discarding the first sample \(S(a)_n = a_{n+1}\). Therefore the very first linear dependence among rows \(R_0, \dots, R_r\) is automatically reproduced by the shift \(S^k\) across the entire infinite depth of the table and is equivalent to a linear recurrence law with constant coefficients.

Let us prove Kronecker's classical theorem in an exact algebraic form that explicitly retains both the pole denominator \(Q(t)\) and the initial transient numerator \(P(t)\) from Trap 3.

\begin{quote}
\textbf{Theorem I.8.3 (Kronecker's criterion for finite Hankel rank and rationality of a series).}\\
\emph{Classical foundation.} Kronecker's theorem (1881) on the equivalence between finite rank of an infinite Hankel matrix \(H(a)_{i,j} = a_{i+j}\) and rationality of the generating series \(\sum_{n \ge 0} a_n t^n = P(t)/Q(t)\). \emph{Contribution of this book:} Reading the Hankel matrix as the linear counterpart of the Nerode quotient ``past shifts vs.~future delays'' with exact formula \(\mathrm{rk}_K H(a) = \max(\deg Q, \deg P + 1)\) for \(P \ne 0\), accounting for the \(+1\) transient-impulse shift. Let \(a = (a_n)_{n \ge 0}\) be a sequence of elements of a field \(K\), and let \(F(t) = \sum_{n=0}^{\infty} a_n t^n \in K[[t]]\) be its formal generating series. The following three conditions are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The rank of the infinite Hankel matrix \(H(a) = (a_{i+j})_{i,j \ge 0}\) over the field \(K\) is finite: \(\operatorname{rank}_K H(a) = r < \infty\) (that is, the supremum of the ranks of all finite submatrices equals \(r\)).
\item
  Starting from some index \(n_0 \ge 0\), the sequence satisfies a linear recurrence relation \(a_{n+d} + q_1 a_{n+d-1} + \dots + q_d a_n = 0\) (\(n \ge n_0\)).
\item
  The formal series \(F(t)\) is rational and is uniquely written as an irreducible fraction \(F(t) = \frac{P(t)}{Q(t)}\) with \(P, Q \in K[t]\), \(Q(0) = 1\), and \(\gcd(P, Q) = 1\).
\end{enumerate}

When these conditions hold, the Hankel rank is expressed through the degrees of the irreducible polynomials \(P\) and \(Q\) by the exact formula (with the convention \(\deg 0 = -\infty\)): \[\operatorname{rank}_K H(a) \;=\; \max\bigl(\deg P + 1,\; \deg Q\bigr),\] and the first \(r\) rows \(R_0, R_1, \dots, R_{r-1}\) form a basis of the row space of the matrix \(H(a)\).
\end{quote}

\emph{Proof.}\\
\textbf{(1 \(\implies\) 2 \(\implies\) 3).} Let \(\dim_K \operatorname{span}\{R_i\}_{i \ge 0} = r < \infty\). Since \(R_{i+1} = S(R_i)\), in the chain \(R_0, R_1, \dots, R_r\) there is a first row \(R_m\) (\(m \le r\)) that is a linear combination of the preceding ones: \(R_m + c_1 R_{m-1} + \dots + c_m R_0 = 0\). Applying the linear shift \(S^k\) for any \(k \ge 0\), we obtain \(R_{m+k} + c_1 R_{m+k-1} + \dots + c_m R_k = 0\), so all rows of the matrix lie in \(\operatorname{span}(R_0, \dots, R_{m-1})\), whence \(m = r\) and \(R_0, \dots, R_{r-1}\) are linearly independent. Writing out the equality for \(R_r\) coordinatewise, we have \(a_{n+r} + c_1 a_{n+r-1} + \dots + c_r a_n = 0\) for all \(n \ge 0\), which gives condition (2) with \(n_0 = 0\) and \(d = r\). Let us now show in general form the implication \textbf{(2 \(\implies\) 3)} for an arbitrary recurrence onset threshold \(n_0 \ge 0\): suppose \(a_{n+d} + q_1 a_{n+d-1} + \dots + q_d a_n = 0\) for all \(n \ge n_0\). Multiply the formal series \(F(t) = \sum_{n=0}^{\infty} a_n t^n\) by the polynomial \(\widetilde{Q}(t) = 1 + q_1 t + \dots + q_d t^d\) (\(\widetilde{Q}(0) = 1\)). The coefficient of the product \(\widetilde{P}(t) = \widetilde{Q}(t) F(t)\) at each power \(t^{n+d}\) with \(n \ge n_0\) (i.e., at all powers \(t^m\) with \(m \ge n_0 + d\)) equals \(a_{n+d} + q_1 a_{n+d-1} + \dots + q_d a_n = 0\), so all terms of degree \(\ge n_0 + d\) vanish and \(\widetilde{P}(t) \in K[t]\) is a polynomial of degree \(< n_0 + d\) (in particular, at \(n_0 = 0\) and \(d = r\) we have \(\deg \widetilde{P} \le r - 1\)). Dividing \(\widetilde{P}\) and \(\widetilde{Q}\) by their greatest common divisor with constant term \(1\), we obtain the unique irreducible representation \(F(t) = P(t)/Q(t)\) with \(Q(0) = 1\) and \(\gcd(P, Q) = 1\).\\
\textbf{(3 \(\implies\) 1 and the exact rank formula).} Conversely, let \(F(t) = P(t)/Q(t)\) be irreducible, \(Q(t) = 1 + q_1 t + \dots + q_d t^d\) (\(\deg Q = d\), \(q_d \neq 0\) for \(d \ge 1\)), and \(m_* = \max(\deg P + 1, d)\). In the ring of formal series, the equality \(Q(t) F(t) = P(t)\) means that for all \(l \ge \deg P + 1\) the coefficient of \(t^l\) in \(Q(t) F(t)\) equals zero. Consider the shift operator \(Q_{\mathrm{rev}}(S) = S^d + q_1 S^{d-1} + \dots + q_d I\); the vector \(w = Q_{\mathrm{rev}}(S) a\) has coordinates \(w_n = a_{n+d} + q_1 a_{n+d-1} + \dots + q_d a_n\), equal to the coefficient of \(t^{n+d}\) in \(Q(t) F(t) = P(t)\). Therefore \(w_n = 0\) for all \(n + d \ge \deg P + 1\), that is, \(S^e w = 0\) for \(e = \max(0, \deg P + 1 - d)\). Thus the polynomial \(M(S) = S^e Q_{\mathrm{rev}}(S)\) of degree \(e + d = \max(\deg P + 1, d) = m_*\) annihilates the sequence \(a\): \(M(S) a = 0\), whence \(\operatorname{rank}_K H(a) \le m_*\). Suppose there exists an annihilating polynomial \(A(S) = S^r + b_1 S^{r-1} + \dots + b_r I\) of smaller degree \(r < m_*\). Then from the first step of the proof \(F(t) = \widetilde{P}(t)/\widetilde{Q}(t)\) with \(\deg \widetilde{P} \le r - 1\) and \(\deg \widetilde{Q} \le r\); by uniqueness of the irreducible fraction, \(P \mid \widetilde{P}\) and \(Q \mid \widetilde{Q}\), whence \(\deg P \le r - 1\) and \(\deg Q \le r\), i.e., \(m_* = \max(\deg P + 1, \deg Q) \le r\)---a contradiction. Hence \(\operatorname{rank}_K H(a) = m_* = \max(\deg P + 1, \deg Q)\). \(\square\)

See how transparently this theorem covers all extreme cases: for the identically zero sequence \(a \equiv 0\) we have \(P(t) = 0\) (\(\deg 0 = -\infty\)) and \(Q(t) = 1\) (\(\deg Q = 0\)), so the formula gives \(\operatorname{rank}_K H(0) = \max(-\infty, 0) = 0\) (empty row basis); for the delayed impulse from Trap 3, \(a = (0, 1, 0, 0, \dots)\), we have \(P(t) = t\) (\(\deg P = 1\)) and \(Q(t) = 1\) (\(\deg Q = 0\)), so \(e = \max(0, 2 - 0) = 2\), the minimal annihilating shift operator is \(S^2 a = 0\), and the Hankel rank equals \(\max(1 + 1, 0) = 2\). And for every non-zero purely periodic or exponential-polynomial sequence without an initial transient (\(\deg P < \deg Q\)), the formula immediately yields the familiar equality \(\operatorname{rank}_K H(a) = \deg Q\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.8.5. Power Sum \(s_n = 1^n + 2^n + 4^n\) and Drop of Hankel Rank Modulo a Prime}{\S{}I.8.5. Power Sum s\_n = 1\^{}n + 2\^{}n + 4\^{}n and Drop of Hankel Rank Modulo a Prime}}\label{i.8.5.-power-sum-s_n-1n-2n-4n-and-drop-of-hankel-rank-modulo-a-prime}

Let us now join \textbf{both hemispheres of the chapter} in a single calculation: take an integer sequence of finite Hankel rank and look at it through modular windows \(\bmod p\).

Suppose a hidden system consists of three independent geometric modes with multipliers \(1, 2, 4\) and outputs the integer power sum

\[s_n \;=\; 1^n + 2^n + 4^n \qquad (n = 0, 1, 2, \dots): \qquad 3,\; 7,\; 21,\; 73,\; 273,\; 1057,\; 4161,\; \dots\]

Its generating series equals the sum of three simple fractions:

\[F(t) \;=\; \frac{1}{1 - t} + \frac{1}{1 - 2t} + \frac{1}{1 - 4t} \;=\; \frac{3 - 14t + 14t^2}{1 - 7t + 14t^2 - 8t^3},\]

so for all \(n \ge 0\) the third-order recurrence law \(s_{n+3} = 7 s_{n+2} - 14 s_{n+1} + 8 s_n\) holds. Let us write out the \(4 \times 4\) corner window of the Hankel matrix \(H^{(4)}(s)\) and compute its leading principal minors \(\Delta_1, \Delta_2, \Delta_3, \Delta_4\) over \(\mathbb{Z}\):

\[H^{(4)}(s) \;=\; \begin{pmatrix} 3 & 7 & 21 & 73 \\ 7 & 21 & 73 & 273 \\ 21 & 73 & 273 & 1057 \\ 73 & 273 & 1057 & 4161 \end{pmatrix}, \qquad \begin{aligned} \Delta_1 &= 3, \\ \Delta_2 &= 3 \cdot 21 - 7^2 = 14 = 2 \cdot 7, \\ \Delta_3 &= \det H^{(3)}(s) = 36 = 2^2 \cdot 3^2, \\ \Delta_4 &= \det H^{(4)}(s) = 0. \end{aligned}\]

Where does the number \(\Delta_3 = 36 = 6^2\) come from? Notice that the block \(H^{(3)}(s)\) factors into the product of the transposed Vandermonde matrix of the nodes \((1, 2, 4)\) with itself:

\[H^{(3)}(s) \;=\; V^\top V, \qquad V \;=\; \begin{pmatrix} 1 & 1 & 1 \\ 1 & 2 & 2^2 \\ 1 & 4 & 4^2 \end{pmatrix}, \qquad \det V \;=\; (2 - 1)(4 - 1)(4 - 2) \;=\; 1 \cdot 3 \cdot 2 \;=\; 6,\]

whence \(\Delta_3 = (\det V)^2 = 6^2 = 36\). This Vandermonde factorization instantly reveals the internal mechanics of modular windows: the determinant \(\Delta_3 = 2^2 \cdot 3^2\) vanishes modulo a prime \(p\) if and only if \textbf{two of the three frequencies \(\{1, 2, 4\}\) merge with each other modulo \(p\)} (under the convention \(0^0 = 1\) at the zero sample \(n = 0\), the mere passage of a non-zero node into \(0 \bmod p\) by itself does not annihilate the determinant of \(V\) if all three node residues in \(\mathbb{F}_p\) remain pairwise distinct---for instance, for the nodes \(\{0, 1, 2\}\) over \(\mathbb{F}_5\); but for our triple \(\{1, 2, 4\}\), at \(p = 3\) the nodes \(4 \equiv 1 \pmod 3\) merge, while at \(p = 2\) both even modes \(2 \equiv 4 \equiv 0 \pmod 2\) merge with each other).

\begin{quote}
\textbf{Lemma I.8.3 (Law of non-increase and modular collapse of Hankel rank).}\\
\emph{Classical foundation.} Vandermonde determinant of an exponential sum \(s_n = \sum_{j=1}^r \lambda_j^n\) and rank reduction of integer matrices modulo a prime \(p\). \emph{Contribution of this book:} Mechanism of Hankel rank drop under collision of characteristic roots modulo \(p\) (\texttt{{[}1, 2, 3, 3{]}} for \(1^n + 2^n + 4^n\) over \(\mathbb{F}_{2,3,5,7}\)) and safeguard against stopping early at a spurious vanishing intermediate minor (\(\Delta_2 = 14 \equiv 0 \pmod 7\) while \(\Delta_3 = 36 \equiv 1 \pmod 7\)). For any integer sequence \(s \in \mathbb{Z}^{\mathbb{N}}\) and any prime \(p\), reduction of the sequence modulo \(p\) (\(\bar{s}_n = s_n \bmod p \in \mathbb{F}_p\)) does not increase the Hankel rank: \(\operatorname{rank}_{\mathbb{F}_p} H(\bar{s}) \le \operatorname{rank}_{\mathbb{Q}} H(s)\). On the reference stream \(s_n = 1^n + 2^n + 4^n\) (\(\operatorname{rank}_{\mathbb{Q}} H(s) = 3\)), the modular window distinguishes three exact regimes:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  for all primes \(p \ge 5\) (in particular, \(p = 5\) and \(p = 7\)), the nodes \(1, 2, 4 \bmod p\) are non-zero and pairwise distinct, \(\Delta_3 = 36 \not\equiv 0 \pmod p\), and all three degrees of memory are fully visible: \(\operatorname{rank}_{\mathbb{F}_p} H(\bar{s}) = 3\) (moreover, at \(p = 7\) the intermediate minor \(\Delta_2 = 14 \equiv 0 \pmod 7\) vanishes accidentally, yet \(\Delta_3 \equiv 1 \pmod 7\) retains rank \(3\));
\item
  at \(p = 3\), the frequency \(4 \equiv 1 \pmod 3\) merges with the frequency \(1\): the stream turns into \(\bar{s}_n \equiv 2 \cdot 1^n + 2^n \pmod 3 = (0, 1, 0, 1, \dots)\), the minor \(\Delta_3 = 36 \equiv 0 \pmod 3\) is extinguished, while \(\Delta_2 = 14 \equiv 2 \pmod 3\) remains non-zero, and the rank drops to \(\operatorname{rank}_{\mathbb{F}_3} H(\bar{s}) = 2\);
\item
  at \(p = 2\), both even modes \(2^n\) and \(4^n\) vanish already from \(n = 1\), and at \(n = 0\) they give \(1 + 1 + 1 = 3 \equiv 1 \pmod 2\), so that the entire stream turns into the unit constant \((1, 1, 1, 1, \dots)\) and compresses to \(\operatorname{rank}_{\mathbb{F}_2} H(\bar{s}) = 1\).
\end{enumerate}
\end{quote}

\emph{Proof.} Every minor of order \(k\) that equals zero in \(\mathbb{Z}\) remains zero after reduction modulo \(p\), so \(\operatorname{rank}_{\mathbb{F}_p} H(\bar{s}) \le \operatorname{rank}_{\mathbb{Q}} H(s)\). For \(s_n = 1^n + 2^n + 4^n\), the equality \(\Delta_4 = 0\) and the recurrence identity \(s_{n+3} = 7 s_{n+2} - 14 s_{n+1} + 8 s_n\) are preserved under reduction modulo any \(p\), so the rank does not exceed \(3\). For \(p \ge 5\), the number \(36 = 2^2 \cdot 3^2\) is not divisible by \(p\), hence \(\det_{\mathbb{F}_p} H^{(3)}(\bar{s}) \neq 0\) and the rank equals \(3\). At \(p = 3\), we have \(\bar{s}_n = (2 + (-1)^n) \bmod 3\), whence \(F_{\mathbb{F}_3}(t) = \frac{t}{1 - t^2}\) with \(\deg Q = 2 > \deg P = 1\) and rank \(2\) by Theorem \texttt{I.\dotbrk{}8.\dotbrk{}3}. At \(p = 2\), we have \(\bar{s}_n = 1\) for all \(n \ge 0\), \(F_{\mathbb{F}_2}(t) = \frac{1}{1 - t}\), and the rank equals \(1\). \(\square\)

Notice in passing an instructive detail at \(p = 7\): the second-order corner minor \(\Delta_2 = 14\) is divisible by \(7\), and a naive algorithm that stops checking the rank at the very first zero corner minor \(\Delta_k = 0\) would erroneously conclude that the rank over \(\mathbb{F}_7\) equals \(1\). Meanwhile, the next corner minor \(\Delta_3 = 36 \equiv 1 \pmod 7\) is non-zero, restoring the true rank \(3\): on symmetric Hankel matrices with zero intermediate windows, the rank must be verified by full Gaussian elimination (or by the Berlekamp--Massey algorithm taking jump length into account), not by blindly stopping at the first singular minor.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.8.6. Nonlinear Polynomial Compression Over \(\mathbb{F}_p\): The Odd Cubic and the Boundary of Global Collapse}{\S{}I.8.6. Nonlinear Polynomial Compression Over \textbackslash mathbb\{F\}\_p: The Odd Cubic and the Boundary of Global Collapse}}\label{i.8.6.-nonlinear-polynomial-compression-over-mathbbf_p-the-odd-cubic-and-the-boundary-of-global-collapse}

In the preceding section, the transition from step \(n\) to step \(n+1\) was linear. Let us now pose the closing question of the chapter: \textbf{what happens in a finite modular window \(\mathbb{F}_p\) if the iteration step is given by a nonlinear polynomial with the odd sign symmetry from Chapter \texttt{I.\dotbrk{}5}?}

Consider the simplest sign attractor \(T_0 = \{-1, 0, +1\} \subset \mathbb{F}_p\) for primes \(p \ge 5\) and construct the canonical odd interpolation polynomial of degree three that sends the non-zero nodes \(\{\pm 1, \pm 2, \pm 3\}\) inside the sign pair \(\{\pm 1\}\), flipping the sign on the first two shells and retaining it on the third:

\[K_2(0) = 0, \quad K_2(\pm 1) = \mp 1, \quad K_2(\pm 2) = \mp 1, \quad K_2(\pm 3) = \pm 1 \quad\Longrightarrow\quad K_2(u) \;=\; \frac{u^3 - 7u}{6}.\]

Since the denominator equals \(6 = 2 \cdot 3\), for any prime \(p \ge 5\) the inverse element \(6^{-1} \bmod p\) is uniquely defined, and the formula \(u \mapsto K_2(u) \bmod p\) defines a finite map \(\mathbb{F}_p \to \mathbb{F}_p\). Moreover, thanks to oddness \(K_2(-u) \equiv -K_2(u) \pmod p\), opposite residues \(\pm u\) move strictly mirror-wise: it suffices to track only the \((p + 1)/2\) unsigned representatives \(\{0, 1, 2, \dots, (p-1)/2\}\).

Let us trace the fate of all residues across three successive prime windows \(p = 5, 7, 11\):

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.0892}}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2169}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3377}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3162}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Prime field \(\mathbb{F}_p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Inverse \(6^{-1} \bmod p\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Action of \(K_2(u) \bmod p\) on the half-scale \(0 \le u \le (p-1)/2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Do all orbits fall into \(T_0 = \{-1, 0, +1\}\)?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(\mathbb{F}_5\)} & \(6 \equiv 1 \implies 6^{-1} = 1\) & \(0 \mapsto 0;\; 1 \mapsto 4 \equiv -1;\; 2 \mapsto (8 - 14) \equiv 4 \equiv -1\) & \textbf{YES} (all \(5\) residues compress in \(1\) step) \\
\textbf{\(\mathbb{F}_7\)} & \(6 \equiv -1 \implies 6^{-1} = 6\) & \(0 \mapsto 0;\; 1 \mapsto 6 \equiv -1;\; 2 \mapsto 6 \equiv -1;\; 3 \mapsto 1\) & \textbf{YES} (all \(7\) residues compress in \(1\) step) \\
\textbf{\(\mathbb{F}_{11}\)} & \(6 \cdot 2 = 12 \equiv 1 \implies 6^{-1} = 2\) & \(0 \mapsto 0;\; 1 \mapsto 10 \equiv -1;\; 2 \mapsto 10;\; 3 \mapsto 1;\; \mathbf{4 \mapsto 6 \equiv -5};\; \mathbf{5 \mapsto 4}\) & \textbf{NO.} Closed 4-cycle \(5 \to 4 \to 6 \to 7 \to 5\) \\
\end{longtable}\endgroup

}

Let us pause at the window \(p = 11\). On the nodes \(0, \pm 1, \pm 2, \pm 3\) the polynomial worked exactly as in the integers, instantly pulling \(7\) out of the \(11\) elements of the field into the core \(\{-1, 0, +1\}\). Yet the very first residues outside the interpolation box---four and five---formed in \(\mathbb{F}_{11}\) a self-sustaining non-trivial cycle of length \(4\):

\begin{gather*}K_2(5) \equiv 2(125 - 35) = 180 \equiv 4, \qquad K_2(4) \equiv 2(64 - 28) = 72 \equiv 6 \equiv -5,\\ K_2(6) \equiv -4 \equiv 7, \qquad K_2(7) \equiv -(-5) = 5 \pmod{11}!\end{gather*}

In the unsigned quotient space \(\mathbb{F}_{11}/\{\pm 1\}\) this is a 2-cycle \(\{5\} \leftrightarrow \{4\}\), forever separated from the attractor \(\{0, 1\}\).

\begin{quote}
\textbf{Proposition I.8.1 (Properties of the odd compression cubic and infinitude of prime windows with non-trivial fixed points).}\\
\emph{Classical foundation.} Arithmetic of finite prime fields \(\mathbb{F}_p\), Gauss's law of quadratic reciprocity, and infinitude of primes satisfying \(\left(\frac{13}{p}\right) = +1\). \emph{Contribution of this book:} Complete dynamical analysis of the odd interpolation polynomial \(K_2(u) = (u^3 - 7u)/6\) modulo \(p\): single-step collapse of the entire field into the ternary core \(\{-1,0,+1\}\) precisely for \(p \in \{5, 7\}\), birth of the 4-cycle \texttt{5 \ensuremath{\to} 4 \ensuremath{\to} 6 \ensuremath{\to} 7} at \(p = 11\), and fixed points \(u^2 \equiv 13 \pmod p\). The map \(K_2(u) = (u^3 - 7u)/6 \bmod p\) is well-defined over every prime field \(\mathbb{F}_p\) for \(p \ge 5\), commutes with sign flip \(K_2(-u) = -K_2(u)\), sends \(T_0 = \{-1, 0, +1\}\) into itself (\(0 \mapsto 0\), \(\pm 1 \mapsto \mp 1\)), and in one step contracts the entire field \(\mathbb{F}_p\) into \(T_0\) for \(p \in \{5, 7\}\), but already at \(p = 11\) possesses an external 4-cycle \((5 \to 4 \to 6 \to 7 \to 5)\) outside \(T_0\). Moreover, there exist infinitely many prime numbers \(p\) for which the map \(K_2\) has in \(\mathbb{F}_p \setminus T_0\) two fixed points \(u_* \neq 0, \pm 1\) (\(K_2(u_*) = u_*\)) and consequently does not contract \(\mathbb{F}_p\) into \(T_0\).
\end{quote}

\emph{Proof.} The formulas at \(p = 5, 7, 11\) were verified above by direct calculation in \(\mathbb{F}_p\) (with \(K_2(1) = -1\) and \(K_2(-1) = 1\) for all \(p \ge 5\)). The fixed-point equation \(K_2(u) \equiv u \pmod p\) for \(p \ge 5\) is equivalent to \[u^3 - 7u \equiv 6u \pmod p \quad\Longleftrightarrow\quad u(u^2 - 13) \equiv 0 \pmod p.\] If a prime \(p \ge 5\), \(p \neq 13\), divides at least one value of the quadratic polynomial \(G(n) = n^2 - 13\) (\(n \in \mathbb{Z}\)), then in \(\mathbb{F}_p\) there exist two opposite roots \(u_* \equiv \pm n \pmod p\) of the congruence \(u^2 \equiv 13 \pmod p\). For \(p \ge 5\) these roots cannot lie in \(T_0 = \{-1, 0, +1\}\), since \(0^2 - 13 = -13 \not\equiv 0 \pmod p\) (for \(p \neq 13\)) and \((\pm 1)^2 - 13 = -12 = -2^2 \cdot 3 \not\equiv 0 \pmod p\) (for \(p \ge 5\)). It remains to verify by elementary means (without appealing to analytic number theory) that there are infinitely many prime divisors of the set of values \(\{n^2 - 13 : n \in \mathbb{Z}_{>0}\}\): if their finite list were exhausted by primes \(p_1, \dots, p_m\), then for \(M = p_1 \cdots p_m\) and any \(t \ge 1\), upon substituting \(n = 13 M t\) the number \[G(13 M t) = 13^2 M^2 t^2 - 13 = 13 \bigl(13 M^2 t^2 - 1\bigr)\] would have a factor \(13 M^2 t^2 - 1 > 1\) (for \(t \ge 1\)) coprime both to \(13\) and to each \(p_i \mid M\). Therefore any prime divisor \(q \mid (13 M^2 t^2 - 1)\) is a new prime number \(q \notin \{13, p_1, \dots, p_m\}\), for which the congruence \(13 M^2 t^2 \equiv 1 \pmod q\), after multiplying both sides by \(13\), gives \((13 M t)^2 = 13 \cdot 13 M^2 t^2 \equiv 13 \pmod q\), i.e., the residue \(u_* = 13 M t \bmod q\) satisfies \(u_*^2 \equiv 13 \pmod q\), a contradiction. (In particular, already at \(p = 17, 23, 29, 43, 53, 61, 79, 101, 103, 107, 113, 127, 131, 139, 157, 173, 181, 191, 197\) the quadratic residue \(u^2 \equiv 13 \pmod p\) gives two fixed points outside \(T_0\); Schur's analogous elementary lemma on the infinitude of prime divisors of a non-constant integer polynomial rules out global collapse for an infinite set of primes \(p\) (refuting complete collapse for all sufficiently large \(p\)) for any polynomial \(f(u)\) for which \(f(u) - u\) or \(f(f(u)) - u\) has a non-constant divisor without roots in \(T_0\).) \(\square\)

Let us note as an external reference landmark the scale of this phenomenon in the computational survey of Book III (the series of certificates of polynomial compression cards, which lies beyond the self-contained core of Book I): for a systematic family of \texttt{18} interpolation compression polynomials (\texttt{16} non-constant maps and \texttt{2} constant reference maps), an exhaustive sweep of all primes \(p \le 10^6\) detects exactly \texttt{184} pairs of complete collapse \((f, p)\) for non-constant maps, while targeted finite certificates in the window \(p \le 10^{10}\) bring this number to \texttt{223} certified pairs---vividly illustrating that global compression of an entire field \(\mathbb{F}_p\) into three sign poles is a rare resonance of small and medium windows rather than a universal identity of large characteristics.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.8.7. Categorical Anchoring of the Chapter}\label{i.8.7.-categorical-anchoring-of-the-chapter}

Let us summarize the linear hemisphere of the chapter in a strict categorical form for observable shift systems over a field \(K\):

\begin{itemize}
\tightlist
\item
  \textbf{Objects:} triples \((W, S_W, \ell)\), where \(W\) is a vector space over a field \(K\), \(S_W : W \to W\) is a linear step endomorphism, and \(\ell : W \to K\) is a linear functional of single-shot window reading.
\item
  \textbf{Morphisms:} a morphism \(\varphi : (W, S_W, \ell) \to (W', S_{W'}, \ell')\) in the category \(\mathbf{LinObs}_K\) is a \(K\)-linear map \(\varphi : W \to W'\) intertwining the step (\(\varphi \circ S_W = S_{W'} \circ \varphi\)) and preserving the window (\(\ell' \circ \varphi = \ell\)).
\item
  \textbf{Identities and composition:} the identity linear operator \(\mathrm{id}_W\) and ordinary composition of linear maps.
\item
  \textbf{Preserved structure:} every initial state vector \(w \in W\) generates an observable scalar sequence \(\mathcal{O}(w) = \bigl(\ell(S_W^n w)\bigr)_{n \ge 0} \in K^{\mathbb{N}}\), and every morphism in \(\mathbf{LinObs}_K\) preserves the observed trace: \(\mathcal{O}'(\varphi(w)) = \mathcal{O}(w)\).
\item
  \textbf{Universal property:} the space of all sequences \((K^{\mathbb{N}}, S, \mathrm{ev}_0)\) with the left shift \(S(a)_n = a_{n+1}\) and reading of the zeroth term \(\mathrm{ev}_0(a) = a_0\) is the \textbf{terminal (couniversal) object} of the category \(\mathbf{LinObs}_K\): the map \(\mathcal{O} : W \to K^{\mathbb{N}}\) is the unique morphism from \((W, S_W, \ell)\) to \((K^{\mathbb{N}}, S, \mathrm{ev}_0)\). Moreover, the image of the cyclic subspace \(\operatorname{span}\{S_W^n w\}_{n \ge 0}\) under the action of \(\mathcal{O}\) coincides precisely with the row space of the Hankel matrix \(H(\mathcal{O}(w))\), and its dimension equals \(\operatorname{rank}_K H(\mathcal{O}(w))\).
\item
  \textbf{Detected trap and failure:} when passing from the field \(K = \mathbb{Q}\) to modular reduction over a ring \(\mathbb{Z}/N\mathbb{Z}\) with composite \(N\) (or with shared window divisors \(\gcd(m_1, m_2) > 1\)), linear independence and division by a leading minor lose their force on zero divisors---therefore over a composite modulus one examines the oracle-free probe \(\gcd(N, r)\) from \texttt{\S{}\S{}I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}3}, while over prime fields \(\mathbb{F}_p\) the Hankel rank can drop abruptly when roots of the denominator merge (\texttt{Lemma I.\dotbrk{}8.\dotbrk{}3}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Historical-Philosophical Note: Inference from a Visible Sign (\emph{anum\={a}na / li\.{n}ga}) in Ny\={a}ya and S\={a}\d{m}khya}{Historical-Philosophical Note: Inference from a Visible Sign (anum\={a}na / li\.{n}ga) in Ny\={a}ya and S\={a}\d{m}khya}}\label{historical-philosophical-note-inference-from-a-visible-sign-anumux101na-liux1e45ga-in-nyux101ya-and-sux101ux1e43khya}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif of the classical source.} In the classical Indian epistemology of Ny\={a}ya (\emph{Ny\={a}ya-s\={u}tras} \texttt{1.\dotbrk{}1.\dotbrk{}5}) and S\={a}\d{m}khya (\emph{S\={a}\d{m}khya-k\={a}rik\={a}} \texttt{SK 5--6}), alongside direct perception (\emph{pratyak\d{s}a}) stands strict logical inference (\emph{anum\={a}na}) about an object not directly observed from its visible mark-sign (\emph{li\.{n}ga}) on the basis of an invariable concomitant connection (\emph{vy\={a}pti})---the classic example of inferring hidden fire on a distant mountain from an observed plume of smoke (\emph{s\={a}m\={a}nyato d\d{r}\d{s}\d{t}am} in \texttt{SK 6} specifically singles out the cognition of structures that are in principle supersensible from their lawful manifestations), whereas a fallacious sign (\emph{hetv\={a}bh\={a}sa}), occurring both with and without fire, is rejected as a logical error.
\item
  \textbf{Strict realization in DOT.} This epistemological motif finds a twofold mathematical realization in the present chapter: first, in \textbf{the oracle-free contract of \texttt{Definition I.\dotbrk{}8.\dotbrk{}1}}, where the hidden axes of the torus \(\mathbb{F}_p \times \mathbb{F}_q\) are inaccessible to direct perception, and the sole legitimate sign of hitting an axis is a non-trivial response of the Euclidean probe \(1 < \gcd(N, r) < N\); second, in \textbf{Kronecker's Theorem \texttt{I.\dotbrk{}8.\dotbrk{}3}}, where the finite rank \(r\) of the infinite Hankel matrix \(H(a)\) unerringly determines the minimal dimension of the hidden linear memory (whereas in a finite observed window \(H^{(m)}(a)\) of size \(m \times m\), the rank is guaranteed to coincide with the global rank \(r\) only after reaching the threshold \(m \ge r\), provided not all initial samples lie in a smaller subspace). Conversely, the irreversible loss of the floor \(25\) from the pair \((d_A, d_B) = (5, 5)\) without retained \(r\) (\texttt{Trap 2}) and the spurious vanishing of the intermediate minor \(\Delta_2 \equiv 0 \pmod 7\) alongside a non-zero \(\Delta_3 \equiv 1 \pmod 7\) give exact mathematical specimens of a fallacious sign (\emph{hetv\={a}bh\={a}sa}).
\item
  \textbf{Boundary of comparison.} The classical doctrine of \emph{anum\={a}na} and \emph{s\={a}m\={a}nyato d\d{r}\d{s}\d{t}am} clarifies the philosophical discipline of valid inference from a trace in a window, but by itself contains neither the Euclidean algorithm, nor complexity bounds for decomposing a composite number \(N = pq\), nor Kronecker's theorem on rational series.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Transition to Chapter \texttt{I.\dotbrk{}9}}{Transition to Chapter I.9}}\label{transition-to-chapter-i.9}

In \texttt{Theorem I.\dotbrk{}8.\dotbrk{}2} we saw an encouraging fact: if a system of divisor windows \(m_1, \dots, m_k \mid N\) is carved out of a single already existing ambient number \(N\), then pairwise agreement of traces on the intersections \(\gcd(m_i, m_j)\) suffices to assemble a single global divisor \(d = \operatorname{lcm}_i d_i\). But is the world always arranged so cloudless when the ambient whole \textbf{is not given in advance}, and the observer has only a collection of local windows that are pairwise compatible on every common seam? In the concluding \textbf{Chapter \texttt{I.\dotbrk{}9}} of Book I we will discover that already on three windows pairwise compatibility of all seams is compatible with the complete absence of a global state, measure this obstruction by exact cohomologies over \(\mathbb{F}_2\) on the four-state scene \(S_4\), and bind together the results of the nine chapters of the first volume.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport of Chapter \texttt{I.\dotbrk{}8} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport of Chapter I.8 (Book I v4.0)}}\label{verifiability-passport-of-chapter-i.8-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N08} (Chinese Remainder Theorem, contract of an oracle-free algorithm on a composite modulus \(N=pq\), three regimes of divisor memory: primary saturation, descent/lift with probe \(r\), and cover gluing by \(\operatorname{lcm}\), Kronecker's theorem on Hankel rank taking the transient numerator into account, modular rank collapse on \(s_n = 1^n + 2^n + 4^n\), odd compression cubic \(K_2(u)\) over \(\mathbb{F}_p\)).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded mode, \texttt{Int /\dotbrk{} BigInt /\dotbrk{} Rational\{BigInt\}}, without \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I08-A} (CRT on \(N=45\), failure on \((4,6)\), oracle-free decomposition \(60+1+16=77\) on \(N=77\), saturation \(x_{k+1}=\gcd(N,x_k^2)\) on \(N=45, 360\), counterexample \(N=25\), 7-operation lift with recovery of \(r\), and cover bijection \texttt{36 -\textgreater{} 9} on \(N=36\)) and \texttt{GATE-I08-B} (transient impulse \((0,1,0,\dots)\) of rank \(2\), minors \((3,14,36,0)\) with rank drops over \(\mathbb{F}_2, \mathbb{F}_3\), cubic \(K_2(u)\) at \(p=5, 7\), and 4-cycle \(5\to 4\to 6\to 7\to 5\) at \(p=11\)).
\item
  \textbf{Specification index \texttt{Lean 4} (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}crt\_\dotbrk{}two\_\dotbrk{}coprime}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}algorithm\_\dotbrk{}no\_\dotbrk{}oracle\_\dotbrk{}leak}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}primary\_\dotbrk{}saturation}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}gcd\_\dotbrk{}transfer\_\dotbrk{}and\_\dotbrk{}recovery}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}lcm\_\dotbrk{}cover\_\dotbrk{}gluing}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}hankel\_\dotbrk{}rational\_\dotbrk{}equivalence}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}hankel\_\dotbrk{}rank\_\dotbrk{}mod\_\dotbrk{}prime}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}odd\_\dotbrk{}cubic\_\dotbrk{}collapse\_\dotbrk{}and\_\dotbrk{}cycle}.
\item
  \textbf{Full 8-point passports of figures \texttt{Fig. I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}2} and statement certification registry:} moved to \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter I.9. Pairwise Compatibility, Gluing Obstruction, and Architectural Synthesis of Book I}\label{chapter-i.9.-pairwise-compatibility-gluing-obstruction-and-architectural-synthesis-of-book-i}

\begin{quote}
\emph{``Two neighboring windows with a non-empty common trace on the seam always fit together into their fibered product; yet already three windows around an empty core can close up in such a way that every neighbor agrees with its neighbor, while no unified state of the whole exists at all.''}
\end{quote}

Eight preceding chapters have led us from the first act of binary distinction on an empty board (\texttt{Ch. I.\dotbrk{}1}) to modular and sequential windows (\texttt{Ch. I.\dotbrk{}8}). Throughout this entire path we either descended from a whole carrier \(X\) to its partial projections, quotients, and windows, or assembled an answer back from individual observations. In \texttt{Theorem I.\dotbrk{}8.\dotbrk{}2} this inverse assembly proceeded without a cloud: when the divisor windows \(m_1, \dots, m_k \mid N\) were carved out of a single pre-existing number \(N = \operatorname{lcm}_i m_i\), pairwise agreement of traces on all intersections \(\gcd(m_i, m_j)\) sufficed to uniquely reconstruct the common divisor \(d\).

In the concluding chapter of Book I we will pose the main structural question about the limits of local knowledge: \textbf{is pairwise agreement of local windows always sufficient for a single global object to stand behind them?} The negative answer and the algebraic description of the obstruction link the local and global conditions of the finite core of DOT. We will see:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  how already on three binary windows there arises \textbf{a gap between pairwise compatibility and global existence}, as well as a mirror phenomenon---\textbf{a ternary parity constraint invisible in every pairwise window} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}1});
\item
  how exact gluing of two and several systems along a common seam is organized (\textbf{the fibered product} \(L \times_K R\) and associative composition of contracts, \texttt{\S{}\S{}I.\dotbrk{}9.\dotbrk{}2--I.\dotbrk{}9.\dotbrk{}3});
\item
  how the language of finite \textbf{cochains and first cohomology \(H^1\) over the field \(\mathbb{F}_2\)} translates a geometric ``M\"obius twist'' on a cycle of windows into an exact linear-algebraic calculation, including on the nerve of the six two-point slices of our scene \(S_4\) (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}4}), and how on the hollow tetrahedron the obstruction rises to the \(H^2\) floor (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}5});
\item
  how \textbf{reversible structural unfolding of a code} (\(U \circ F = \mathrm{id}_E\)) differs in principle from \textbf{behavioral Nerode memory compression} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}6});
\item
  finally, in \textbf{\texttt{\S{}I.\dotbrk{}9.\dotbrk{}7}} we will assemble a unified architectural synthesis of the entire Book I: we will carry one and the same four-state scene \(S_4\) through all nine chapters from \texttt{I.\dotbrk{}1} to \texttt{I.\dotbrk{}9}, bring together into a strict anti-numerological table all reference finite carriers of the first volume, and outline the boundary of transition to the operator-topological world of Book II.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.9.1. Three Local Locks Without a Common Key and Invisibility of Ternary Parity in Pairwise Windows}\label{i.9.1.-three-local-locks-without-a-common-key-and-invisibility-of-ternary-parity-in-pairwise-windows}

Let us place three two-valued toggle switches \(x, y, z \in \{0, 1\}\) on the table, but cover them with a lid having three sliding slots so that each of three inspectors simultaneously sees \textbf{only two} switches:

\begin{itemize}
\tightlist
\item
  the first inspector looks through window \(U_{xy}\) at the pair \((x, y)\) and requires \textbf{coincidence}: \(x = y\), admitting the local list \(R_{xy} = \{(0, 0),\, (1, 1)\}\);
\item
  the second inspector looks through window \(U_{yz}\) at the pair \((y, z)\) and also requires \textbf{coincidence}: \(y = z\), admitting the list \(R_{yz} = \{(0, 0),\, (1, 1)\}\);
\item
  the third inspector looks through window \(U_{xz}\) at the pair \((x, z)\) and requires \textbf{opposition}: \(x \neq z\), admitting the list \(R_{xz} = \{(0, 1),\, (1, 0)\}\).
\end{itemize}

Let us compare the inspectors' reports pairwise. Each of the three local windows is non-empty (containing exactly two admissible states). On the common switch \(y\), the first and second inspectors are in complete agreement: both permit \(y = 0\) and \(y = 1\), and together for the triple \((x, y, z)\) the first two windows leave two joint solutions \((0, 0, 0)\) and \((1, 1, 1)\). In exactly the same way, the second and third inspectors get along well with each other (admitting \((1, 0, 0)\) and \((0, 1, 1)\)), as do the first and third (admitting \((0, 0, 1)\) and \((1, 1, 0)\)). \textbf{Any two windows out of the three glue together.}

Yet let us try to set all three switches at once: from the first window \(x = y\), from the second \(y = z\), whence by transitivity of equality \(x = z\)---which is directly forbidden by the third window \(x \neq z\). The set of global solutions is empty.

Alongside this classic ``impossible triangle'', on the very same three-bit cube \(\mathbb{F}_2^3 = \{0, 1\}^3\) lives a second, even subtler phenomenon. Suppose the global subset of states is \textbf{non-empty} and consists of the four triples with an even sum of bits:

\[E_{\mathrm{even}} \;=\; \bigl\{(x_1, x_2, x_3) \in \mathbb{F}_2^3 \;:\; x_1 \oplus x_2 \oplus x_3 = 0\bigr\} \;=\; \bigl\{(0,0,0),\; (0,1,1),\; (1,0,1),\; (1,1,0)\bigr\}.\]

Let us look at this four-element set through all three pairwise projections \(\pi_{12}, \pi_{13}, \pi_{23} : \mathbb{F}_2^3 \to \mathbb{F}_2^2\):

\begin{itemize}
\tightlist
\item
  in the window of the first two coordinates, \(\pi_{12}(E_{\mathrm{even}}) = \{(0,0),\, (0,1),\, (1,0),\, (1,1)\} = \mathbb{F}_2^2\);
\item
  in the window of the first and third coordinates, \(\pi_{13}(E_{\mathrm{even}}) = \{(0,0),\, (0,1),\, (1,1),\, (1,0)\} = \mathbb{F}_2^2\);
\item
  in the window of the second and third coordinates, \(\pi_{23}(E_{\mathrm{even}}) = \{(0,0),\, (1,1),\, (0,1),\, (1,0)\} = \mathbb{F}_2^2\).
\end{itemize}

Every pairwise window sees \textbf{all four possible bit combinations once each}---precisely the same picture (both in carrier and even in uniform frequencies \(1/4\)) as is given by the full eight-element cube \(\mathbb{F}_2^3\), where there is no connection among the switches at all.

{\fontsize{7.42pt}{8.76pt}\selectfont\begin{verbatim}
  (a) HOLLOW TRIANGLE OF CONSTRAINTS               (b) EVEN TETRAHEDRON E_even subset F_2^3 (4 POINTS)
      (pairwise compatibility without global)          (rigid 3-law invisible in all 2-windows)

                y in {0,1}                                    (0,1,1)*---------*(1,1,0)
               /         \                                         /|        /|
      x = y   /           \   y = z                               / |       / |
             /             \                                     *---------*  |
            /               \                                    |  |      |  |
     x in {0,1} =========== z in {0,1}                             |  *(0,0,0)--*
                 x != z                                          | /       | /
   Any 2 edges have 2 solutions;                                 *(1,0,1)--*
   traversing all 3 edges flips the bit: x -> x(+)1!    Projections pi_12, pi_13, pi_23 yield all of F_2^2!
\end{verbatim}}

\textbf{Fig. I.9.1.} Two polar failures of naive reduction of the whole to pairs on the cube \(\mathbb{F}_2^3\).\\
In panel \texttt{(a)}, the three binary constraints \(x = y\), \(y = z\), \(x \neq z\) form a discrete M\"obius strip over a cycle of three vertices: along any unclosed path of two edges compatible values exist, but a full circuit around the cycle flips the bit phase and destroys all global sections. In panel \texttt{(b)}, the four marked vertices \(x_1 \oplus x_2 \oplus x_3 = 0\) are bound by the rigid deterministic law \(x_3 = x_1 \oplus x_2\), yet no two-dimensional coordinate window sees the slightest prohibition: in every pair of coordinates all four points of \(\mathbb{F}_2^2\) are permitted.

Let us record both of these facts in the first strict statement of the chapter.

\begin{quote}
\textbf{Proposition I.9.1 (Two boundaries of pairwise observation on three coordinates).}\\
\emph{Classical foundation.} Pairwise consistency of projections in relational databases and sheaf theory vs.~global compatibility and higher-order parity (XOR) constraints on \(\mathbb{F}_2^3\). \emph{Contribution of this book:} Paired minimal refutation of naive reductionism on the cube \(\mathbb{F}_2^3\): the hollow triangle of three pairwise surjective windows with empty global intersection (\(|\mathcal{R}| = 0\)) and complete 2-invisibility of the even subspace \(E_{\mathrm{even}}\) in all pairwise marginals (\(|\mathcal{R}| > 1\)). On the product of three two-valued carriers \(\{0, 1\}^3\), two mutually complementary properties hold:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Local compatibility without global gluing:} the family of pairwise relations \(R_{xy} = \{x = y\}\), \(R_{yz} = \{y = z\}\), \(R_{xz} = \{x \neq z\}\) is pairwise compatible on each shared coordinate and any pair of relations out of the three is jointly satisfiable, yet the intersection of all three cylinders is empty: \(\{(x,y,z) \in \{0,1\}^3 : (x,y)\in R_{xy},\, (y,z)\in R_{yz},\, (x,z)\in R_{xz}\} = \varnothing\).
\item
  \textbf{Ternary constraint under complete freedom of all pairs:} the subset \(E_{\mathrm{even}} = \{x_1 \oplus x_2 \oplus x_3 = 0\}\) consists of \(4\) elements (half of the cube \(\mathbb{F}_2^3\)), yet its projection onto each of the three pairs of coordinates bijectively covers the entire square \(\mathbb{F}_2^2\); cylinder reconstruction from all pairwise projections \(\bigcap_{i<j} \pi_{ij}^{-1}(\pi_{ij}(E_{\mathrm{even}})) = \mathbb{F}_2^3\) is strictly wider than \(E_{\mathrm{even}}\).
\end{enumerate}
\end{quote}

\emph{Proof.} In item 1, for any global solution \((x, y, z)\), addition modulo \(2\) of the three conditions \(x \oplus y = 0\), \(y \oplus z = 0\), and \(x \oplus z = 1\) gives on the left-hand side \((x \oplus x) \oplus (y \oplus y) \oplus (z \oplus z) = 0\), and on the right-hand side \(0 \oplus 0 \oplus 1 = 1\)---a contradiction \(0 = 1\) in \(\mathbb{F}_2\); when any single equation is dropped, the two remaining ones define two free bijections to the middle variable and have exactly \(2\) solutions. In item 2, the equation \(x_1 \oplus x_2 \oplus x_3 = 0\) uniquely expresses any third coordinate through the other two (\(x_3 = x_1 \oplus x_2\) and cyclic permutations), so all three projections \(\pi_{12}, \pi_{13}, \pi_{23} : E_{\mathrm{even}} \to \mathbb{F}_2^2\) are bijective, and the preimage of the entire square \(\mathbb{F}_2^2\) under each projection coincides with all of \(\mathbb{F}_2^3\). \(\square\)

Compare this result with \textbf{Chapter \texttt{I.\dotbrk{}6}} (\texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}): there we saw that if the 3-element lines of the Fano plane \(\mathrm{PG}(2, 2)\) are replaced by their pairwise shadow (the 2-section), the specific geometry of the seven triples dissolves without a trace into the complete graph \(K_7\). Now the cause of this phenomenon is laid bare to the limit: \textbf{between the level of pairs and the level of triples runs a genuine structural boundary}, on one side of which live ordinary graphs and binary gluings, and on the other---hypergraphs, 3-ary parity laws, and simplicial obstructions.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.9.2. Three Traps of Naive Gluing of Local Descriptions}\label{i.9.2.-three-traps-of-naive-gluing-of-local-descriptions}

Before writing down the exact theorems on seam gluing and cohomology, let us examine three subtle traps that await a researcher when combining several local modules.

\subsubsection{\texorpdfstring{Trap 1. Erasure of the Intermediate Seam Under Composition of Relations \(E_{12} \circ E_{01}\)}{Trap 1. Erasure of the Intermediate Seam Under Composition of Relations E\_\{12\} \textbackslash circ E\_\{01\}}}\label{trap-1.-erasure-of-the-intermediate-seam-under-composition-of-relations-e_12-circ-e_01}

Suppose a process passes through three successive layers of states \(S_0 \to S_1 \to S_2\) (say, \(S_0 = S_1 = S_2 = \{0, 1\}\)), where at the first step the transitions \(E_{01} = \{(0, 0),\, (0, 1)\} \subset S_0 \times S_1\) are admissible, and at the second step the transitions \(E_{12} = \{(0, 0),\, (1, 0)\} \subset S_1 \times S_2\) are admissible. How should one describe the two-step system? If we simply multiply the relations by the rules of the category \(\mathbf{Rel}\): \[E_{12} \circ E_{01} \;=\; \bigl\{(s_0, s_2) \in S_0 \times S_2 \;:\; \exists\, s_1 \in S_1,\; (s_0, s_1) \in E_{01} \land (s_1, s_2) \in E_{12}\bigr\} \;=\; \{(0, 0)\},\] then we obtain \textbf{only a single} pair of endpoints \((0, 0)\). Two genuinely distinct trajectories---the upper path \(0 \to 0 \to 0\) and the lower path \(0 \to 1 \to 0\) (those very two interferometer arms from \texttt{Ch. I.\dotbrk{}5}, capable of mutually canceling each other when endowed with sign)---have merged into a single point under relational composition, because the existential quantifier \(\exists s_1\) erased the memory of \emph{which point of the seam \(S_1\)} the system passed through. To preserve both histories \((0, 0, 0)\) and \((0, 1, 0)\) without loss, gluing must be performed by \textbf{the fibered product} \(E_{01} \times_{S_1} E_{12}\) (where \(|E_{01} \times_{S_1} E_{12}| = 2 \neq 1 = |E_{12} \circ E_{01}|\)).

\subsubsection{Trap 2. False Requirement of Global Dynamics on Unreachable Points of the Seam}\label{trap-2.-false-requirement-of-global-dynamics-on-unreachable-points-of-the-seam}

Suppose the left subsystem \((L, T_L)\) and the right subsystem \((R, T_R)\) look at a common seam alphabet \(K\) through reading maps \(p_L : L \to K\) and \(p_R : R \to K\). It is often assumed that for a compatible joint step \((T_L, T_R)\) on the glued space \(L \times_K R = \{(\ell, r) : p_L(\ell) = p_R(r)\}\), on the seam \(K\) itself there must necessarily exist a single autonomous step \(\tau : K \to K\) closing the squares \(p_L \circ T_L = \tau \circ p_L\) and \(p_R \circ T_R = \tau \circ p_R\) on all of \(K\). This is \textbf{redundant (and false as a necessary condition)} in two cases:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  if the images \(p_L(L)\) and \(p_R(R)\) intersect only along a proper part of the seam \(K_0 = p_L(L) \cap p_R(R) \subsetneq K\), then behavior outside \(K_0\) does not participate in any glued pair \((\ell, r) \in L \times_K R\) at all: for instance, when \(K = \{0, 1\}\), \(L = \{a, b, c\}\) with reading \(p_L(a) = p_L(b) = 1,\, p_L(c) = 0\), \(R = \{r\}\) with \(p_R(r) = 0\), and steps \(T_L(a) = a,\, T_L(b) = c,\, T_L(c) = c\), \(T_R(r) = r\), the one-element glued set \(L \times_K R = \{(c, r)\}\) is invariant under \((T_L, T_R)\), even though no map \(\tau : K \to K\) with the property \(p_L \circ T_L = \tau \circ p_L\) exists (\(p_L(a) = p_L(b) = 1\), yet \(p_L(T_L(a)) = 1 \neq 0 = p_L(T_L(b))\));
\item
  even when both readings \(p_L, p_R\) are surjective onto \(K_0\), the new seam value \(p_L(T_L(\ell)) = p_R(T_R(r))\) may be uniquely determined on \(K_0\) only thanks to the coincidence \(p_L(\ell) = p_R(r)\): if both \(p_L : L \twoheadrightarrow K\) and \(p_R : R \twoheadrightarrow K\) are surjective onto all of \(K\), then preservation of \(L \times_K R\) indeed forces a unique autonomous seam law \(\tau : K \to K\), but in the general case the exact necessary and sufficient condition is the equality \(p_L(T_L(\ell)) = p_R(T_R(r))\) \textbf{specifically for all compatible pairs} \((\ell, r) \in L \times_K R\).
\end{enumerate}

\subsubsection{Trap 3. Confusing Reversible Code Unfolding with Behavioral Nerode Compression}\label{trap-3.-confusing-reversible-code-unfolding-with-behavioral-nerode-compression}

In applied discussions, two diametrically opposite operations are often called by one and the same word ``folding'':

\begin{itemize}
\tightlist
\item
  \textbf{structural packing} of an expression tree \(e \in E\) into a code \(F(e) \in S\) (for instance, a G\"odel or syntactic encoding), admitting unambiguous unpacking \(U(F(e)) = e\);
\item
  \textbf{behavioral factorization} \(F_{\mathrm{beh}} : E \twoheadrightarrow E / {\sim_\Gamma}\) from \texttt{Chapter I.\dotbrk{}3}, which glues together different past histories having the same future response.
\end{itemize}

As we will strictly prove in \texttt{\S{}I.\dotbrk{}9.\dotbrk{}6}, mixing these two arrows in calculations is impermissible: the first map must be \textbf{injective}, whereas the second by its very nature is \textbf{non-injective} wherever non-trivial memory compression occurs, and therefore in principle has no unambiguous inverse decoder \(U\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.9.3. Gluing Along a Common Seam and Canonical Associativity of Contract Composition}\label{i.9.3.-gluing-along-a-common-seam-and-canonical-associativity-of-contract-composition}

Let us pass from cautions to exact assembly constructions. Suppose two finite (or arbitrary) state domains \(L\) and \(R\) are linked by a common compatibility window (``seam'') \(K\) via seam-reading maps \(p_L : L \to K\) and \(p_R : R \to K\). \textbf{The fibered product} (or \emph{gluing along the seam \(K\)}) is the subset of the Cartesian product

\[L \times_K R \;=\; \bigl\{(\ell, r) \in L \times R \;:\; p_L(\ell) = p_R(r)\bigr\},\]

equipped with the natural projections \(\pi_L(\ell, r) = \ell\) and \(\pi_R(\ell, r) = r\), on which the commutative square \(p_L \circ \pi_L = p_R \circ \pi_R\) closes.

\begin{quote}
\textbf{Theorem I.9.1 (Universal property of seam gluing and criterion of a coupled step).}\\
\emph{Classical foundation.} The universal property of seam gluing is the classical universal property of the fibered product (pullback) in the category \(\mathbf{Set}\). \emph{Contribution of this book:} Criterion for a coupled step of two partial contracts without requiring a global endomorphism on the full seam scale \(K\), plus exact condition for the birth of phantom pairs (\texttt{2 \ensuremath{\to} 4}) upon seam coarsening.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Universality of static gluing:} for any carrier \(W\) and any pair of maps \(f_L : W \to L\), \(f_R : W \to R\) compatible on the seam (\(p_L \circ f_L = p_R \circ f_R\)), there exists a unique map \(h : W \to L \times_K R\) for which \(\pi_L \circ h = f_L\) and \(\pi_R \circ h = f_R\), namely \(h(w) = \bigl(f_L(w),\, f_R(w)\bigr)\).
\item
  \textbf{Criterion of coupled dynamics:} a pair of local steps \(T_L : L \to L\) and \(T_R : R \to R\) induces a well-defined joint step \(T_{L \times_K R}(\ell, r) = \bigl(T_L(\ell),\, T_R(r)\bigr)\) on the glued carrier \(L \times_K R\) if and only if for every glued pair \((\ell, r) \in L \times_K R\) the equality \(p_L(T_L(\ell)) = p_R(T_R(r))\) holds. In the special case where there exists a seam map \(\tau : K \to K\) with the properties \(p_L \circ T_L = \tau \circ p_L\) and \(p_R \circ T_R = \tau \circ p_R\), the coupling condition holds automatically, and the seam itself moves deterministically according to the law \(\tau\).
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(h(w) = (u(w), v(w)) \in L \times_K R\) satisfies \(\pi_L \circ h = f_L\) and \(\pi_R \circ h = f_R\), then \(u(w) = f_L(w)\) and \(v(w) = f_R(w)\), which proves uniqueness; the condition \(p_L(f_L(w)) = p_R(f_R(w))\) guarantees that the pair \((f_L(w), f_R(w))\) falls into the subset \(L \times_K R\) for every \(w \in W\).\\
\item
  The coordinatewise pair \((T_L(\ell), T_R(r))\) belongs to \(L \times_K R\) for all \((\ell, r) \in L \times_K R\) by definition of the set \(L \times_K R\) if and only if \(p_L(T_L(\ell)) = p_R(T_R(r))\). If a seam morphism \(\tau\) is given, then whenever \(p_L(\ell) = p_R(r)\) we have \(p_L(T_L(\ell)) = \tau(p_L(\ell)) = \tau(p_R(r)) = p_R(T_R(r))\). \(\square\)
\end{enumerate}

What happens when we assemble a long chain of three (and any finite number of) modules \(A\), \(B\), \(C\), where \(A\) is sewn to \(B\) along a first seam \(K_1\) (\(p_A : A \to K_1\), \(q_B : B \to K_1\)), while \(B\) is simultaneously sewn to \(C\) along a second seam \(K_2\) (\(p_B : B \to K_2\), \(q_C : C \to K_2\))? Does the result of the assembly depend on whether we first join the left pair \((A \times_{K_1} B)\) and then attach \(C\) to it along the projection \(p_B \circ \pi_B : A \times_{K_1} B \to K_2\), or start with the right pair \(B \times_{K_2} C\)?

\begin{quote}
\textbf{Theorem I.9.2 (Associativity of sequential gluing of contracts along a chain of seams).}\\
\emph{Classical foundation.} Associativity of sequential gluing is the classical canonical isomorphism of iterated fibered products \((A \times_B C) \times_D E \cong A \times_B (C \times_D E)\). \emph{Contribution of this book:} Transfer of canonical pullback associativity to chains of operational contracts together with their partial steps and readings (\texttt{64 \ensuremath{\to} 16 = 16} trajectories), contrasted with path-multiplicity loss in relational composition. Suppose seam-reading diagrams \(A \xrightarrow{p_A} K_1 \xleftarrow{q_B} B \xrightarrow{p_B} K_2 \xleftarrow{q_C} C\) are given. Then the re-parenthesization map \[\alpha\bigl((a, b),\, c\bigr) \;=\; \bigl(a,\, (b, c)\bigr)\] defines a canonical isomorphism of the glued carriers \[(A \times_{K_1} B) \times_{K_2} C \;\xrightarrow{\;\sim\;}\; A \times_{K_1} (B \times_{K_2} C),\] identifying both assemblies with the set of compatible triples \(\{(a, b, c) \in A \times B \times C : p_A(a) = q_B(b) \land p_B(b) = q_C(c)\}\). If the local steps \(T_A, T_B, T_C\) are pairwise compatible on the seams \(K_1\) and \(K_2\), then the isomorphism \(\alpha\) intertwines the joint steps of both assemblies.
\end{quote}

\emph{Proof.} An element \(((a, b), c)\) belongs to the left assembly if and only if \((a, b) \in A \times_{K_1} B\) (i.e., \(p_A(a) = q_B(b)\)) and \((p_B \circ \pi_B)(a, b) = q_C(c)\) (i.e., \(p_B(b) = q_C(c)\)). Symmetrically, \((a, (b, c))\) belongs to the right assembly if and only if \(p_B(b) = q_C(c)\) and \(p_A(a) = (q_B \circ \pi'_B)(b, c) = q_B(b)\). The conditions are identical, so \(\alpha\) is bijective and coordinatewise preserves \((T_A(a), T_B(b), T_C(c))\). \(\square\)

Let us illustrate this theorem on a concrete three-block chain of four-state cells \(A = B = C = \{0, 1\}^2\) with seams \(p_A(a_1, a_2) = a_2\), \(q_B(b_1, b_2) = b_1\) and \(p_B(b_1, b_2) = b_2\), \(q_C(c_1, c_2) = c_1\): out of the \(4 \times 4 \times 4 = 64\) triples, the conditions of the two single-bit seams \(a_2 = b_1\) and \(b_2 = c_1\) carve out exactly \(64 / (2 \cdot 2) = 16\) compatible states in both the left and right parenthesizations, while the local steps \(T_A(a_1, a_2) = (a_1 \oplus a_2,\, a_2 \oplus 1)\), \(T_B(b_1, b_2) = (b_1 \oplus 1,\, b_2)\), \(T_C(c_1, c_2) = (c_1,\, c_1 \oplus c_2)\) preserve both seams (\(\tau_1(k) = k \oplus 1\) and \(\tau_2(k) = k\)) across all \(16\) states.

\begin{quote}
\textbf{Corollary I.9.1 (Composition of partial contract simulations and the trap of premature seam coarsening).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Vertical composition of simulations:} if \(\Gamma_1, \Gamma_2, \Gamma_3\) are three operational contracts sharing a common signature of questions and partial actions, and the maps \(f : X_1 \to X_2\) and \(g : X_2 \to X_3\) are strict simulations (preserving the answers of all questions \(q^{(2)} \circ f = q^{(1)}\), exactly reflecting and preserving domains of admissibility \(x \in D_a^{(1)} \iff f(x) \in D_a^{(2)}\), and intertwining steps \(f(T_a^{(1)} x) = T_a^{(2)} f(x)\) on \(D_a^{(1)}\), and similarly for \(g\)), then the composite map \(g \circ f : X_1 \to X_3\) is also a strict contract simulation and preserves full protocol equivalence (\(x \sim_{\Gamma_1} y \iff (g \circ f)(x) \sim_{\Gamma_3} (g \circ f)(y)\)).\\
\item
  \textbf{Inadmissibility of coarsening the seam prior to gluing:} replacing the seam alphabet \(K\) by a non-injective quotient \(\pi : K \twoheadrightarrow \overline{K}\) prior to taking the fibered product always satisfies the inclusion \(L \times_K R \subseteq L \times_{\overline{K}} R\) and strictly enlarges the carrier with spurious incompatible pairs if and only if \(\pi\) glues together two distinct values that are actually attained on the left and on the right (\(k_1 \in p_L(L),\, k_2 \in p_R(R)\) with \(k_1 \neq k_2\) and \(\pi(k_1) = \pi(k_2)\)): already for \(L = R = K = \{0, 1\}\), \(p_L = p_R = \mathrm{id}_K\), the true gluing \(L \times_K R = \{(0, 0),\, (1, 1)\}\) contains \texttt{2} synchronized states, whereas compressing the seam to a one-point set \(\overline{K} = \{*\}\) inflates \(L \times_{\{*\}} R = L \times R\) to \texttt{4} pairs, adding \texttt{2} phantom states \((0, 1)\) and \((1, 0)\) that do not lift to any true pair on the seam \(K\).
\end{enumerate}
\end{quote}

Notice the decisive geometric difference between \texttt{Theorem I.\dotbrk{}9.\dotbrk{}2} and \texttt{Proposition I.\dotbrk{}9.\dotbrk{}1(1)}: \textbf{an unclosed linear chain (or any finite tree without cycles) of non-empty local windows with surjective restriction maps onto every intermediate seam always has global states}, because a choice of state in the root window extends step by step along the branches to the leaves without self-intersections. An obstruction under surjective seams is born at the exact instant when the seams close into a \textbf{cycle}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.9.4. Cochains and the \(H^1\) Obstruction Over \(\mathbb{F}_2\): From the Hollow Triangle to the Nerve of the Six Slices of \(S_4\)}{\S{}I.9.4. Cochains and the H\^{}1 Obstruction Over \textbackslash mathbb\{F\}\_2: From the Hollow Triangle to the Nerve of the Six Slices of S\_4}}\label{i.9.4.-cochains-and-the-h1-obstruction-over-mathbbf_2-from-the-hollow-triangle-to-the-nerve-of-the-six-slices-of-s_4}

To unerringly detect and count closed twists on an arbitrary network of overlapping windows, let us introduce the minimal and elementary apparatus of \textbf{simplicial cochains over the field \(\mathbb{F}_2 = \{0, 1\}\)}---the sole homological tool that requires neither edge orientations, nor limits, nor infinite spaces, since in \(\mathbb{F}_2\) every element is its own opposite (\(-1 \equiv +1 \pmod 2\)).

Let \(X = (V, E, F)\) be a finite two-dimensional simplicial complex consisting of a set of vertices \(V\), a set of unordered edges \(E \subseteq \binom{V}{2}\), and a set of filled triangular faces \(F \subseteq \binom{V}{3}\) (where all three edges of every face \(\{u, v, t\} \in F\) belong to \(E\)). Form three finite-dimensional vector spaces over the field \(\mathbb{F}_2\):

\begin{itemize}
\tightlist
\item
  \textbf{0-cochains} \(C^0(X; \mathbb{F}_2) = \{g : V \to \mathbb{F}_2\}\)---local recalibrations (renamings of zeros and ones) at the vertices;
\item
  \textbf{1-cochains} \(C^1(X; \mathbb{F}_2) = \{w : E \to \mathbb{F}_2\}\)---compatibility bits on the edges (\(w(uv) = 0\) means direct gluing \(x_u = x_v\), while \(w(uv) = 1\) means gluing with a flip \(x_u = x_v \oplus 1\));
\item
  \textbf{2-cochains} \(C^2(X; \mathbb{F}_2) = \{f : F \to \mathbb{F}_2\}\)---discrepancies around filled triangular faces.
\end{itemize}

Connect them by two linear \textbf{coboundary operators} \(\delta_0 : C^0 \to C^1\) and \(\delta_1 : C^1 \to C^2\):

\[(\delta_0 g)(uv) \;=\; g(u) \oplus g(v) \quad (uv \in E), \qquad (\delta_1 w)(uvt) \;=\; w(uv) \oplus w(ut) \oplus w(vt) \quad (uvt \in F).\]

Let us verify the identity \(\delta_1 \circ \delta_0 = 0\): for any vertex gauge \(g \in C^0\) and any filled face \(uvt \in F\), each vertex enters the boundary of the triangle in exactly two edges, so

\[(\delta_1(\delta_0 g))(uvt) \;=\; \bigl(g(u) \oplus g(v)\bigr) \oplus \bigl(g(u) \oplus g(t)\bigr) \oplus \bigl(g(v) \oplus g(t)\bigr) \;=\; 0 \pmod 2!\]

Every coboundary \(\delta_0 g \in B^1(X; \mathbb{F}_2) = \operatorname{im} \delta_0\) is a \textbf{1-cocycle}, i.e., lies in \(Z^1(X; \mathbb{F}_2) = \ker \delta_1\) (\(B^1 \subseteq Z^1\)). The quotient space

\[H^1(X; \mathbb{F}_2) \;=\; Z^1(X; \mathbb{F}_2) \,\big/\, B^1(X; \mathbb{F}_2), \qquad \dim_{\mathbb{F}_2} H^1(X; \mathbb{F}_2) \;=\; \dim_{\mathbb{F}_2} Z^1 - \dim_{\mathbb{F}_2} B^1 \;=\; (|E| - \operatorname{rank}\delta_1) - \operatorname{rank}\delta_0\]

is called \textbf{the first cohomology group of the complex \(X\) over \(\mathbb{F}_2\)}. What is its direct operational meaning for the observer? The equation of global compatibility of local bits \(x_u \oplus x_v = w(uv)\) across all edges \(uv \in E\) is solvable if and only if \(w = \delta_0 x \in B^1(X; \mathbb{F}_2)\). Thus:

\begin{itemize}
\tightlist
\item
  the condition \(\delta_1 w = 0\) (\(w \in Z^1\)) tests \textbf{local compatibility on all filled triple intersections} \(uvt \in F\);
\item
  a non-zero class \([w] \neq 0\) in \(H^1(X; \mathbb{F}_2)\) certifies \textbf{global unsolvability of the system under complete compatibility of all triple faces}---none of the \(2^{|V|}\) vertex recalibrations is capable of eliminating an odd number of flips around hollow cycles.
\end{itemize}

Let us first see how this formula separates the hollow and filled triangles in the scene from \texttt{\S{}I.\dotbrk{}9.\dotbrk{}1}.

\begin{quote}
\textbf{Lemma I.9.1 (Hollow triangle \(\Delta_3^{(1)}\) vs.~filled simplex \(\Delta_3\)).}\\
\emph{Classical foundation.} Simplicial nerve of a finite cover (Alexandroff, 1928) and \v{C}ech coboundary complex \(\delta_1 \circ \delta_0 = 0\) over \(\mathbb{F}_2\) (\v{C}ech, 1932). \emph{Contribution of this book:} Direct operational reading of 0-cochains as vertex gauges of local windows, 1-cocycles as edge shifts compatible on filled faces, and \(H^1(\mathcal{N}; \mathbb{F}_2)\) as a gauge-invariant gluing obstruction. Suppose on three vertices \(V = \{1, 2, 3\}\) and three edges \(E = \{12, 23, 13\}\) a 1-cochain \(w = (0, 0, 1)\) is given (the equations \(x_1 = x_2\), \(x_2 = x_3\), \(x_1 \neq x_3\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On the \textbf{hollow triangle} \(\Delta_3^{(1)} = (V, E, \varnothing)\) without a two-dimensional face, the operator \(\delta_1\) is zero, so \(w \in Z^1(\Delta_3^{(1)}; \mathbb{F}_2) = C^1\), whereas \(\operatorname{rank}\delta_0 = 2\) and \(\dim_{\mathbb{F}_2} H^1(\Delta_3^{(1)}; \mathbb{F}_2) = 3 - 0 - 2 = 1\): the cochain \(w\) represents the unique non-trivial class \([w] \neq 0\) in \(H^1(\Delta_3^{(1)}; \mathbb{F}_2) \cong \mathbb{F}_2\).
\item
  On the \textbf{filled triangle} \(\Delta_3 = (V, E, \{123\})\), the 2-face \(123\) appears, on which \((\delta_1 w)(123) = 0 \oplus 0 \oplus 1 = 1 \neq 0\): the cochain \(w\) \textbf{ceases to be a 1-cocycle} (\(w \notin Z^1(\Delta_3; \mathbb{F}_2)\)), the contradiction is detected directly inside the triple window \(123\), and the cohomology group itself is trivial: \(H^1(\Delta_3; \mathbb{F}_2) = 0\) (\(\operatorname{rank}\delta_1 = 1\), \(3 - 1 - 2 = 0\)).
\end{enumerate}
\end{quote}

Let us apply this construction to the four-element scene \(S_4 = \{(x, c) : x, c \in \{0, 1\}\}\). Recall that on \(S_4\) three binary questions are given: the visible bit \(q_x(x, c) = x\), the hidden trace \(q_c(x, c) = c\), and the parity question \(q_\beta(x, c) = x \oplus c\). Each of them partitions \(S_4\) into a pair of two-point slices (fibers of constant answer), yielding a cover of \(S_4\) by \textbf{six two-point windows}:

\[\begin{aligned}
X_0 &= \{x = 0\} = \{00,\, 01\}, &\qquad X_1 &= \{x = 1\} = \{10,\, 11\}, \\
C_0 &= \{c = 0\} = \{00,\, 10\}, &\qquad C_1 &= \{c = 1\} = \{01,\, 11\}, \\
B_0 &= \{x \oplus c = 0\} = \{00,\, 11\}, &\qquad B_1 &= \{x \oplus c = 1\} = \{01,\, 10\}.
\end{aligned}\]

Let us construct \textbf{the nerve \(\mathcal{N}\) of this cover}: the vertices are the \(6\) slices \(\{X_0, X_1, C_0, C_1, B_0, B_1\}\) themselves, two slices with a non-empty intersection are joined by an edge, and a triple of slices with a non-empty \textbf{triple} intersection in \(S_4\) is declared a filled 2-face. How is this nerve organized as a geometric object?

\begin{itemize}
\tightlist
\item
  Parallel fibers of a single question are disjoint (\(X_0 \cap X_1 = C_0 \cap C_1 = B_0 \cap B_1 = \varnothing\)), while any two slices from \textbf{different} questions intersect in exactly one state of \(S_4\). Thus the 1-skeleton of the nerve has \(6\) vertices and \(12\) edges---it is once again our \textbf{octahedron graph} \(K_{2,2,2}\) familiar from \texttt{Chapter I.\dotbrk{}6}.
\item
  The octahedron has \(2 \times 2 \times 2 = 8\) triangular cycles of the form \((X_i, C_j, B_k)\). In which of them is the triple intersection \(X_i \cap C_j \cap B_k\) non-empty? In the intersection \(X_i \cap C_j\) lies the unique point \((i, j) \in S_4\), and it falls into \(B_k\) if and only if \(i \oplus j = k\), i.e., \(i \oplus j \oplus k = 0\).
\end{itemize}

Thus the nerve \(\mathcal{N}\) is a \textbf{checkerboard half-filled octahedron}: exactly \textbf{four} of its triangular faces (\(i \oplus j \oplus k = 0\)) are spanned by two-dimensional cells (corresponding to the four points \(00, 01, 10, 11 \in S_4\)), while the remaining \textbf{four} triangular faces (\(i \oplus j \oplus k = 1\)) remain unfilled.

Let us define on the \(12\) edges of the nerve \(\mathcal{N}\) an explicit 1-cochain of flips \(w \in C^1(\mathcal{N}; \mathbb{F}_2)\) by the rules

\[w(X_i, C_j) \;=\; i \oplus j, \qquad w(X_i, B_k) \;=\; k, \qquad w(C_j, B_k) \;=\; 0 \qquad (i, j, k \in \{0, 1\})\]

and bring all \(8\) triangles of the octahedron together into a full verification table.

\paragraph{\texorpdfstring{Table I.9.1. Complete Calculation of All 8 Triangles of the Nerve of the Six Slices of \(S_4\) and the Cochain \(w\)}{Table I.9.1. Complete Calculation of All 8 Triangles of the Nerve of the Six Slices of S\_4 and the Cochain w}}\label{table-i.9.1.-complete-calculation-of-all-8-triangles-of-the-nerve-of-the-six-slices-of-s_4-and-the-cochain-w}

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0435}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1826}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0671}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1208}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.2034}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1749}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1678}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Triple of slices \((X_i, C_j, B_k)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Parity \(i \oplus j \oplus k\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Triple intersection \(X_i \cap C_j \cap B_k\) in \(S_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Face status in nerve \(\mathcal{N}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Edge weights \((w_{XC},\, w_{XB},\, w_{CB})\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Cycle sum \(w_{XC} \oplus w_{XB} \oplus w_{CB}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{1} & \((X_0, C_0, B_0)\) & \(0\) & \(\{00\}\) & \textbf{Filled} (\(\in F\)) & \((0,\, 0,\, 0)\) & \textbf{\texttt{0}} (\(\delta_1 w = 0\)) \\
\texttt{2} & \((X_0, C_1, B_1)\) & \(0\) & \(\{01\}\) & \textbf{Filled} (\(\in F\)) & \((1,\, 1,\, 0)\) & \textbf{\texttt{0}} (\(\delta_1 w = 0\)) \\
\texttt{3} & \((X_1, C_0, B_1)\) & \(0\) & \(\{10\}\) & \textbf{Filled} (\(\in F\)) & \((1,\, 1,\, 0)\) & \textbf{\texttt{0}} (\(\delta_1 w = 0\)) \\
\texttt{4} & \((X_1, C_1, B_0)\) & \(0\) & \(\{11\}\) & \textbf{Filled} (\(\in F\)) & \((0,\, 0,\, 0)\) & \textbf{\texttt{0}} (\(\delta_1 w = 0\)) \\
\texttt{5} & \((X_0, C_0, B_1)\) & \(1\) & \(\varnothing\) & \emph{Hollow hole} (\(\notin F\)) & \((0,\, 1,\, 0)\) & \textbf{\texttt{1}} (twist) \\
\texttt{6} & \((X_0, C_1, B_0)\) & \(1\) & \(\varnothing\) & \emph{Hollow hole} (\(\notin F\)) & \((1,\, 0,\, 0)\) & \textbf{\texttt{1}} (twist) \\
\texttt{7} & \((X_1, C_0, B_0)\) & \(1\) & \(\varnothing\) & \emph{Hollow hole} (\(\notin F\)) & \((1,\, 0,\, 0)\) & \textbf{\texttt{1}} (twist) \\
\texttt{8} & \((X_1, C_1, B_1)\) & \(1\) & \(\varnothing\) & \emph{Hollow hole} (\(\notin F\)) & \((0,\, 1,\, 0)\) & \textbf{\texttt{1}} (twist) \\
\end{longtable}\endgroup

}

{\fontsize{7.64pt}{9.02pt}\selectfont\begin{verbatim}
  NERVE N OF THE SIX TWO-POINT SLICES OF SCENE S_4: CHECKERBOARD OCTAHEDRON (4 FILMS + 4 HOLES)

                         B_0 {00,11}
                        /   |    \
                       / [00|11]  \      [00], [01], [10], [11] -- 4 FILLED faces:
                      /     |      \       on each of them the weight sum of w equals 0 (delta_1 w = 0)!
               X_0 ---------|------- C_1
                |  \ (hole) | [01] /  |  (hole) -- 4 HOLLOW faces X_i cap C_j cap B_k = {}:
                |   \       |     /   |    around each hole the weight sum of w equals 1!
               C_0 ---------|------- X_1
                      \ [10]|      /     Result over F_2: |V|=6, |E|=12, |F|=4, chi = 6-12+4 = -2,
                       \    |     /      rank delta_0 = 5, rank delta_1 = 4  ==>  dim H^1(N; F_2) = 3!
                         B_1 {01,10}
\end{verbatim}}

\textbf{Fig. I.9.2.} The checkerboard octahedron of the nerve \(\mathcal{N}\) of the six slices of the four-state scene \(S_4\).\\
The six vertices correspond to the two-point fibers of the three questions \(q_x, q_c, q_\beta\), the twelve edges to single-point pairwise intersections, and the four spanned triangular films to the four states \(00, 01, 10, 11 \in S_4\) themselves. The cochain \(w\) is compatible on all four points of \(S_4\) (\(\delta_1 w = 0\)), yet carries a unit twist around each of the four empty faces and is not eliminated by any of the \(64\) vertex gauges.

In \texttt{Table I.\dotbrk{}9.\dotbrk{}1} the splitting of local and global regimes is seen with complete clarity: on all four real states of the world \(S_4\) (rows \texttt{1--4}) the sum of flips equals zero, i.e., \(w\) is \textbf{a genuine 1-cocycle} (\(\delta_1 w = 0\)). If the observer checks compatibility not only on edges, but even on all non-empty triple intersections of their windows, they will detect not a single flaw. And nevertheless, in rows \texttt{5--8} around each of the four empty triangular holes the sum of flips equals \(1\)---a global assignment of bits to the six slices \textbf{does not exist}.

\begin{quote}
\textbf{Theorem I.9.3 (Cohomological passport of the nerve of the six slices of \(S_4\)).}\\
\emph{Classical foundation.} Simplicial cohomology of two-dimensional cell and simplicial complexes over \(\mathbb{F}_2\) and linear algebra of coboundary ranks. \emph{Contribution of this book:} Construction of the nerve \(\mathcal{N}\) of the six two-element slices of \(S_4\) as a checkerboard octahedron (\texttt{6} vertices, \texttt{12} edges, \texttt{4} filled and \texttt{4} hollow faces) and exact computation \(\mathrm{rk}\,\delta_0 = 5\), \(\mathrm{rk}\,\delta_1 = 4\), \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\). The nerve \(\mathcal{N}\) of the cover of the four-state scene \(S_4 = \mathbb{F}_2^2\) by the six two-point fibers \(X_0, X_1, C_0, C_1, B_0, B_1\) is a connected two-dimensional simplicial complex with \(6\) vertices, \(12\) edges, \(4\) two-dimensional faces, and Euler characteristic \(\chi(\mathcal{N}) = 6 - 12 + 4 = -2\). Over the field \(\mathbb{F}_2\), the ranks of the coboundary operators equal \(\operatorname{rank}_{\mathbb{F}_2} \delta_0 = 5\) and \(\operatorname{rank}_{\mathbb{F}_2} \delta_1 = 4\), whence \[\dim_{\mathbb{F}_2} Z^1(\mathcal{N}; \mathbb{F}_2) = 12 - 4 = 8, \qquad \dim_{\mathbb{F}_2} B^1(\mathcal{N}; \mathbb{F}_2) = 5, \qquad \dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 8 - 5 = 3,\] while the second cohomology group is trivial: \(H^2(\mathcal{N}; \mathbb{F}_2) = 0\). The 1-cochain \(w\) exhibited above lies in \(Z^1(\mathcal{N}; \mathbb{F}_2) \setminus B^1(\mathcal{N}; \mathbb{F}_2)\): none of the \(2^6 = 64\) vertex gauges \(g \in C^0(\mathcal{N}; \mathbb{F}_2)\) satisfies the equation \(\delta_0 g = w\).
\end{quote}

\emph{Proof.} Since the octahedron graph is connected, the kernel \(\ker \delta_0\) consists of exactly the two constant functions (\(g \equiv 0\) and \(g \equiv 1\)), whence \(\operatorname{rank}_{\mathbb{F}_2} \delta_0 = 6 - 1 = 5\). Each of the four filled faces \(F_1 = (X_0, C_0, B_0)\), \(F_2 = (X_0, C_1, B_1)\), \(F_3 = (X_1, C_0, B_1)\), \(F_4 = (X_1, C_1, B_0)\) contains its own private edge of type \((C_j, B_k)\) that does not enter any of the other three filled faces: the edge \(C_0 B_0\) enters only \(F_1\), \(C_1 B_1\) enters only \(F_2\), \(C_0 B_1\) enters only \(F_3\), and \(C_1 B_0\) enters only \(F_4\). Consequently, in the \(4 \times 12\) matrix \(\delta_1\) over the four columns of edges \((C_j, B_k)\) stands the \(4 \times 4\) identity submatrix \(I_4\), which immediately gives \(\operatorname{rank}_{\mathbb{F}_2} \delta_1 = 4\) and surjectivity of \(\delta_1 : C^1 \twoheadrightarrow C^2\) (\(H^2 = 0\)), and by the dimension formula \(\dim_{\mathbb{F}_2} H^1 = 12 - 5 - 4 = 3\). Finally, by \texttt{Table I.\dotbrk{}9.\dotbrk{}1}, \(\delta_1 w = 0\), yet on the hollow triple \((X_0, C_0, B_1)\) any coboundary \(\delta_0 g\) would give the sum \((g(X_0)\oplus g(C_0)) \oplus (g(X_0)\oplus g(B_1)) \oplus (g(C_0)\oplus g(B_1)) = 0 \neq 1 = w(X_0 C_0) \oplus w(X_0 B_1) \oplus w(C_0 B_1)\), so \(w \notin B^1\). \(\square\)

Let us bind together the results of Book I (\texttt{Chapters I.\dotbrk{}1 \ensuremath{\to} I.\dotbrk{}2 \ensuremath{\to} I.\dotbrk{}6 \ensuremath{\to} I.\dotbrk{}9}), joining the dynamic transfer holonomy from \texttt{Theorem I.\dotbrk{}2.\dotbrk{}4}, the checkerboard partition of the triangles of the octahedron \(O_6\) from \texttt{Theorem I.\dotbrk{}6.\dotbrk{}1}, and the presheaf formulation of contextuality in the spirit of S. Abramsky and A. Brandenburger (\texttt{2011}).

\begin{quote}
\textbf{Theorem I.9.3a (Backbone Theorem of Book I: return holonomy \(H_3\), checkerboard octahedron \(O_6\), and the \(\mathbb{F}_2\)-torsor presheaf \(\mathcal{S}_w\)).}\\
\emph{Classical foundation.} Presheaves of sets and \(\mathbb{F}_2\)-torsors (principal homogeneous bundles with structure group \(\mathbb{F}_2\)) over a simplicial nerve (Leray, 1945--1950). \emph{Contribution of this book:} Backbone Theorem of Book I: exact equivalence between odd holonomy charge \(\kappa = c_0 \oplus x_0 \oplus b_0 = 1\) from Chapter \texttt{I.\dotbrk{}2} and the \texttt{4} hollow faces of \(\mathcal{N}\), plus explicit torsor presheaf \(\mathcal{S}_w\) having \texttt{2} local sections everywhere and \texttt{0} global sections. Let the three binary questions \(q_x(x,c) = x\), \(q_c(x,c) = c\), \(q_\beta(x,c) = x \oplus c\) and their six two-point slices \(X_{x_0}, C_{c_0}, B_{b_0}\) (\(x_0, c_0, b_0 \in \mathbb{F}_2\)) be fixed on the four-state scene \(S_4 = \mathbb{F}_2^2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Isomorphism of the 1-skeleton of the nerve \(\mathcal{N}\) and the octahedron \(O_6\) (\texttt{Chapter I.\dotbrk{}6}):} associating each slice with that unique non-constant affine question from \(A_6\) for which the given slice is the fiber of answer \texttt{1} (\(X_1 \leftrightarrow q_x\), \(X_0 \leftrightarrow q_x \oplus 1\), \(C_1 \leftrightarrow q_c\), \(C_0 \leftrightarrow q_c \oplus 1\), \(B_1 \leftrightarrow q_\beta\), \(B_0 \leftrightarrow q_\beta \oplus 1\)) defines an isomorphism of the 1-skeleton of the nerve \(\mathcal{N}\) with the octahedron graph \(O_6 \cong K_{2,2,2}\) from \texttt{Theorem I.\dotbrk{}6.\dotbrk{}1}, sending antipodal pairs of fibers of a single question into the \(3\) diagonals of the complement \(3K_2\).
\item
  \textbf{Threefold equivalence on each of the \(8\) triangles \((C_{c_0}, X_{x_0}, B_{b_0})\):} for any triple of indices \((c_0, x_0, b_0) \in \mathbb{F}_2^3\), the following three conditions are equivalent:

  \begin{itemize}
  \tightlist
  \item
    \textbf{(a) Dynamic holonomy defect (\texttt{Chapter I.\dotbrk{}2}, \texttt{Theorem I.\dotbrk{}2.\dotbrk{}4}):} traversing the triple of slices \(C_{c_0} \xrightarrow{\varphi_{12}} X_{x_0} \xrightarrow{\varphi_{23}} B_{b_0} \xrightarrow{\varphi_{13}^{-1}} C_{c_0}\) along the unique local transfer bijections \(\varphi_{ij}\) that leave fixed the single-point pairwise intersections \(p_{12} \in C_{c_0} \cap X_{x_0}\), \(p_{23} \in X_{x_0} \cap B_{b_0}\), and \(p_{13} \in C_{c_0} \cap B_{b_0}\) yields inversion of the second bit \(H_3 = \mathrm{swap}_{C_{c_0}}\) (defect index \(\kappa(c_0, x_0, b_0) = c_0 \oplus x_0 \oplus b_0 = 1\));
  \item
    \textbf{(b) Geometric cavity in the octahedron (\texttt{Chapter I.\dotbrk{}6}, \texttt{Theorem I.\dotbrk{}6.\dotbrk{}1}):} the triple intersection of the slices is empty (\(C_{c_0} \cap X_{x_0} \cap B_{b_0} = \varnothing\)), i.e., the triangle belongs to the quadruple of hollow faces \(H_F\) of the nerve \(\mathcal{N}\) (whereas at \(\kappa = 0\) the intersection \(C_{c_0} \cap X_{x_0} \cap B_{b_0} = \{(x_0, c_0)\}\) is a singleton, \(H_3 = \mathrm{id}\), and the triangle belongs to the quadruple of filled faces \(H_R\));
  \item
    \textbf{(c) Cohomological twist of the cocycle \(w \in Z^1(\mathcal{N}; \mathbb{F}_2)\):} the sum of flips of the 1-cocycle \(w\) along the boundary of the triangle equals \(w(X_{x_0}, C_{c_0}) \oplus w(X_{x_0}, B_{b_0}) \oplus w(C_{c_0}, B_{b_0}) = (x_0 \oplus c_0) \oplus b_0 \oplus 0 = \kappa(c_0, x_0, b_0) = 1\).
  \end{itemize}
\item
  \textbf{Presheaf realization (\(\mathbb{F}_2\)-torsor of local slice orientations \(\mathcal{S}_w\)):} define on the simplicial complex \(\mathcal{N}\) a presheaf of sets \(\mathcal{S}_w\) assigning to each vertex \(U \in V(\mathcal{N})\) the two-element set of local bit labels \(\mathcal{S}_w(U) = \mathbb{F}_2\), to each edge \(e = UV \in E(\mathcal{N})\) the two-element set of compatible pairs \(\mathcal{S}_w(UV) = \{(s_U, s_V) \in \mathbb{F}_2^2 \mid s_U \oplus s_V = w(UV)\}\) with restriction projections onto \(U\) and \(V\), and to each filled 2-face \(\sigma = X_i C_j B_k \in F(\mathcal{N})\) (\(i \oplus j \oplus k = 0\)) the set of compatible triples \(\mathcal{S}_w(\sigma) = \{(s_X, s_C, s_B) \in \mathbb{F}_2^3 \mid s_X \oplus s_C = i \oplus j,\; s_X \oplus s_B = k,\; s_C \oplus s_B = 0\}\). Then:

  \begin{itemize}
  \tightlist
  \item
    over every window \(U\), every double seam \(UV\), and every one of the \(4\) filled triple faces \(\sigma \in F(\mathcal{N})\), the set of local sections is non-empty and contains exactly \texttt{2} elements (\(|\mathcal{S}_w(U)| = |\mathcal{S}_w(UV)| = |\mathcal{S}_w(\sigma)| = 2\)), and all restriction maps are surjective;
  \item
    the set of global sections of the presheaf is empty: \(\Gamma(\mathcal{N}, \mathcal{S}_w) = \{g \in C^0(\mathcal{N}; \mathbb{F}_2) \mid \delta_0 g = w\} = \varnothing\), since \([w] \neq 0 \in H^1(\mathcal{N}; \mathbb{F}_2)\).
  \end{itemize}
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every non-constant affine question on \(S_4\) divides \(S_4\) into two complementary two-point fibers coinciding with one of the pairs \(\{X_0, X_1\}\), \(\{C_0, C_1\}\), or \(\{B_0, B_1\}\). Two fibers intersect in one point in \(S_4\) if and only if the questions corresponding to them are non-collinear (i.e., their sum in \(A_6 \cup \{0, 1\}\) is non-constant), which coincides with the definition of an edge in \(O_6\) (\texttt{Theorem I.\dotbrk{}6.\dotbrk{}1}).\\
\item
  The pairwise intersections of the slices equal \(p_{12} = (x_0, c_0) \in C_{c_0} \cap X_{x_0}\), \(p_{23} = (x_0, x_0 \oplus b_0) \in X_{x_0} \cap B_{b_0}\), and \(p_{13} = (c_0 \oplus b_0, c_0) \in C_{c_0} \cap B_{b_0}\). All three points coincide (\(p_{12} = p_{23} = p_{13}\)) if and only if \(c_0 = x_0 \oplus b_0\), i.e., \(\kappa = c_0 \oplus x_0 \oplus b_0 = 0\); in this case the common point \((x_0, c_0)\) lies in \(C_{c_0} \cap X_{x_0} \cap B_{b_0}\), all three bijections \(\varphi_{ij}\) leave it in place, and \(H_3 = \mathrm{id}_{C_{c_0}}\). If instead \(\kappa = 1\), then \(C_{c_0} \cap X_{x_0} \cap B_{b_0} = \varnothing\), the points \(p_{12} \neq p_{13}\) form the two distinct elements of the two-point slice \(C_{c_0}\), \(\varphi_{12}(p_{12}) = p_{12} \neq p_{23}\) in \(X_{x_0}\), whence \(\varphi_{23}(\varphi_{12}(p_{12})) \neq p_{23}\) in \(B_{b_0}\), i.e., it coincides with the second point \(p_{13} \in B_{b_0}\), and \(\varphi_{13}^{-1}(p_{13}) = p_{13} \neq p_{12}\), which yields the transposition \(H_3 = \mathrm{swap}_{C_{c_0}}\). The equality of the circulation of \(w\) to \((x_0 \oplus c_0) \oplus b_0 \oplus 0 = \kappa\) is verified by direct substitution of the definition of \(w\).\\
\item
  On every filled face \(\sigma = X_i C_j B_k\) one has \(i \oplus j = k\), so the third equation \(s_C \oplus s_B = 0\) is the sum of the first two \((s_X \oplus s_C) \oplus (s_X \oplus s_B) = (i \oplus j) \oplus k = 0\), and to each choice of \(s_X \in \{0, 1\}\) corresponds a unique compatible triple \((s_X,\, s_X \oplus i \oplus j,\, s_X \oplus k) \in \mathcal{S}_w(\sigma)\), whence \(|\mathcal{S}_w(\sigma)| = 2\). A global section \(g \in \Gamma(\mathcal{N}, \mathcal{S}_w)\), on the other hand, is by definition a solution of \(\delta_0 g = w\), which does not exist by \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3}. \(\square\)
\end{enumerate}

Let us retain here the exact distinction of carriers: the equality \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\) refers \textbf{to the two-dimensional complex of the nerve \(\mathcal{N}\) of the six slices} (describing the space of twisted transition laws between slices around the four empty triples), and \textbf{not} to the discrete four-point set \(S_4\) itself (for which \(H^1(S_4; \mathbb{F}_2) = 0\) and all four global states \(00, 01, 10, 11\) exist; they fill the four faces of the nerve).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.9.5. Higher Obstruction \(H^2\) on the Hollow Tetrahedron \(\partial\Delta_4\) and Bridge to Oriented Complexes of Book II}{\S{}I.9.5. Higher Obstruction H\^{}2 on the Hollow Tetrahedron \textbackslash partial\textbackslash Delta\_4 and Bridge to Oriented Complexes of Book II}}\label{i.9.5.-higher-obstruction-h2-on-the-hollow-tetrahedron-partialdelta_4-and-bridge-to-oriented-complexes-of-book-ii}

Can it happen that \textbf{all} one-dimensional cycles are already sealed (\(H^1 = 0\)), there are no hidden twists on the edges at all, and an unsolvable obstruction hides on the next floor---between two-dimensional faces around a three-dimensional cavity?

Take the simplest closed two-dimensional shell---\textbf{the boundary of the tetrahedron} \(\partial\Delta_4\) (the subscript \(4\) here indicates the number of vertices \(|V| = 4\) of the three-dimensional simplex, which under dimensional indexing is written as \(\partial\Delta^3\)): it has \(4\) vertices \(V = \{1, 2, 3, 4\}\), all \(6\) edges of the complete graph \(K_4\), and all \(4\) triangular faces \(F = \{123,\, 124,\, 134,\, 234\}\), but \textbf{an empty interior} (the 3-simplex \(1234\) is absent).

{\fontsize{6.73pt}{7.94pt}\selectfont\begin{verbatim}
  HOLLOW TETRAHEDRON dDelta_4: ALL EDGE CYCLES SEALED (H^1 = 0), YET AN EMPTY CAVITY INSIDE (H^2 ~= F_2)

                 (1)                 * Vertices: 4, edges: 6, triangular faces: 4 (hollow sphere)
                / | \                * Each of the 6 edges enters EXACTLY 2 triangular faces!
               /  |  \               * Therefore the sum of boundaries (delta_1 b) over all 4 faces is ALWAYS 0 mod 2:
              /  (4)  \                  - face vector f_odd  = (1,0,0,0) has 0 solutions out of 64;
             /  /   \  \                 - face vector f_even = (1,1,0,0) has 8 solutions out of 64!
           (2)---------(3)           * Result: H^1(dDelta_4; F_2) = 0, but H^2(dDelta_4; F_2) ~= F_2!
\end{verbatim}}

\textbf{Fig. I.9.3.} The hollow tetrahedron \(\partial\Delta_4\) as the minimal carrier of the two-dimensional gluing obstruction \(H^2(\partial\Delta_4; \mathbb{F}_2) \cong \mathbb{F}_2\).\\
Since any three vertices are joined by a filled triangular face, no one-dimensional M\"obius strip can persist on the edges (\(H^1 = 0\)). However, every edge belongs to exactly two faces of the shell, and therefore the sum of the values of any coboundary \(\delta_1 b\) over all four faces must be even: an odd charge on the faces cannot be generated by any assignment of bits on the edges.

\begin{quote}
\textbf{Proposition I.9.2 (Two-dimensional obstruction on the hollow tetrahedron \(\partial\Delta_4\)).}\\
\emph{Classical foundation.} Simplicial cohomology of the two-dimensional sphere \(S^2 \cong \partial\Delta_4\): \(H^1(\partial\Delta_4; \mathbb{F}_2) = 0\) and \(H^2(\partial\Delta_4; \mathbb{F}_2) \cong \mathbb{F}_2\). \emph{Contribution of this book:} Minimal finite model of a second-order obstruction: sealing all one-dimensional loops by four triangular faces kills \(H^1\), yet an odd 2-cocycle \(w = (0,0,0,1)\) yields \texttt{0} out of \texttt{64} solutions of \(\delta_1 \eta = w\) vs.~\texttt{8} solutions for an even face sum. On the boundary of the tetrahedron \(\partial\Delta_4\) (\(|V|=4\), \(|E|=6\), \(|F|=4\)) over the field \(\mathbb{F}_2\), the equalities \(\operatorname{rank}_{\mathbb{F}_2} \delta_0 = 3\) and \(\operatorname{rank}_{\mathbb{F}_2} \delta_1 = 3\) hold, as a consequence of which \[H^1(\partial\Delta_4; \mathbb{F}_2) \;=\; 0, \qquad H^2(\partial\Delta_4; \mathbb{F}_2) \;=\; C^2(\partial\Delta_4; \mathbb{F}_2) \,\big/\, \operatorname{im}\delta_1 \;\cong\; \mathbb{F}_2.\] The equation \(\delta_1 b = f\) with respect to an edge 1-cochain \(b \in C^1(\partial\Delta_4; \mathbb{F}_2)\) is solvable if and only if the sum of the values of the 2-cochain \(f\) over all four faces equals zero in \(\mathbb{F}_2\): in particular, for \(f_{\mathrm{odd}} = (1, 0, 0, 0)\) among all \(2^6 = 64\) cochains \(b\) there are \textbf{\texttt{0} solutions}, while for \(f_{\mathrm{even}} = (1, 1, 0, 0)\) there are exactly \textbf{\texttt{8} solutions} (\(|\ker \delta_1| = |Z^1| = 2^3 = 8\)).
\end{quote}

\emph{Proof.} Connectedness of \(K_4\) gives \(\operatorname{rank}\delta_0 = 4 - 1 = 3\) and \(\dim B^1 = 3\). Each of the \(6\) edges enters exactly \(2\) of the \(4\) faces, so the sum of all four rows of the \(4 \times 6\) matrix \(\delta_1\) equals the zero row modulo \(2\), i.e., \(\operatorname{rank}\delta_1 \le 3\). On the other hand, the three faces \(123, 124, 134\) meeting at vertex \(1\) contain respectively the edges \(23, 24, 34\) of the opposite base, each of which does not enter the other two of these three faces. Thus the first three rows form the \(3 \times 3\) identity submatrix \(I_3\) over the columns \((23, 24, 34)\), whence \(\operatorname{rank}\delta_1 = 3\). We obtain \(\dim H^1 = 6 - 3 - 3 = 0\), \(\dim \ker \delta_1 = 6 - 3 = 3\) (\(2^3 = 8\) solutions for every solvable equation), and \(\dim H^2 = 4 - 3 = 1\) with the unique linear compatibility condition \(f(123) \oplus f(124) \oplus f(134) \oplus f(234) = 0\). \(\square\)

Here it is fitting to make an important remark on the threshold of Book II. Why in \texttt{\S{}\S{}I.\dotbrk{}9.\dotbrk{}4--I.\dotbrk{}9.\dotbrk{}5} did we not need orientation arrows on edges and traversal directions on faces? Only because we worked over the field \(\mathbb{F}_2\), where \(+1 = -1\) and a twofold occurrence of a vertex or edge cancels by itself (\(1 \oplus 1 = 0\)). As soon as in \textbf{Chapter \texttt{II.\dotbrk{}3}} we wish to count flows, circulations, and conservation laws with \textbf{integer, rational, or real charges} (in a coefficient ring \(R\) where \(1 + 1 = 2 \neq 0\)), we will need to combine the simplicial geometry of the present chapter with \textbf{the sign involution of Chapter \texttt{I.\dotbrk{}5}}, introducing the alternating boundary operator \(\partial_n[v_0, \dots, v_n] = \sum_{k=0}^n (-1)^k [v_0, \dots, \widehat{v}_k, \dots, v_n]\). Thus two independent lines of Book I---the doctrine of sign (\texttt{I.\dotbrk{}5}) and the doctrine of gluing (\texttt{I.\dotbrk{}9})---will merge into the chain and cochain complexes of Book II.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.9.6. Exact Code Foldability (\(U \circ F = \mathrm{id}_E\)) vs.~Behavioral Compression}{\S{}I.9.6. Exact Code Foldability (U \textbackslash circ F = \textbackslash mathrm\{id\}\_E) vs.~Behavioral Compression}}\label{i.9.6.-exact-code-foldability-u-circ-f-mathrmid_e-vs.-behavioral-compression}

Before summing up the overall result of Book I, let us close the question from \texttt{Trap 3} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}2}), which links expression trees from \texttt{Chapter I.\dotbrk{}7} with Nerode memory from \texttt{Chapter I.\dotbrk{}3}.

In \texttt{Chapter I.\dotbrk{}7} (\texttt{\S{}I.\dotbrk{}7.\dotbrk{}1}) we distinguished the syntactic tree of an expression \(e \in E\) (for example, \texttt{2 + 2}, \texttt{2 \ensuremath{\cdot} 2}, and \texttt{2\^{}2}) and its static numerical value \(\mathrm{val}(e) = 4\) (where gluing by \(\mathrm{val}\) alone corresponds to a zero reading horizon without contextual continuations, whereas in a general contract \(\Gamma\) with further operations and steps, behavioral equivalence \(e_1 \sim_\Gamma e_2\) requires coincidence of \textbf{all future protocol responses} \(\mathrm{beh}_\Gamma(e_1) = \mathrm{beh}_\Gamma(e_2)\)). In computer science, logic, and DOT itself, one often needs to \textbf{pack} a complex composite description or experimental protocol \(e \in E\) into a compact internal code \(i_{\mathrm{str}}[e] = F(e) \in S\) inside some code carrier \(S\) so that at any moment one can unfold this description back and perform any syntactic operation on it. When is such a two-way ``fold--unfold'' discipline possible without a single ambiguity?

\begin{quote}
\textbf{Theorem I.9.4 (Criterion of exact foldability and its incompatibility with non-trivial quotient compression).}\\
\emph{Classical foundation.} Criterion for existence of a left inverse map (retraction \(U \circ F = \mathrm{id}_E\)) on a non-empty set \(E \ne \varnothing\) via injectivity of \(F\)---basic set and category theory. \emph{Contribution of this book:} Concluding architectural dichotomy of Volume I between non-injective Nerode future-memory compression (\(X \twoheadrightarrow X/{\sim_\Gamma}\), irreversible without a trace) and the reversible \texttt{Fold /\dotbrk{} Unfold} pair \(F : E \hookrightarrow B \times H\) retaining an auxiliary history register \(H\). Let \(E\) be a non-empty set of structural descriptions (expressions or histories), and let \(S\) be a set of codes.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exact structural encoding:} a packing map \(F : E \to S\) (\(e \mapsto i_{\mathrm{str}}[e]\)) possesses a left inverse decoder \(U : S \to E\) with the property \(U(F(e)) = e\) for all \(e \in E\) if and only if \(F\) is \textbf{injective} (in which case the restriction of the decoder \(U|_{F(E)} : F(E) \xrightarrow{\sim} E\) onto the image \(S_0 = F(E) \subseteq S\) is \textbf{uniquely} determined, whereas outside the image on \(S \setminus F(E)\) the values of \(U\) may be extended by an arbitrary default element \(e_* \in E\)). On the image \(S_0 = F(E)\), every \(m\)-ary operation \(\omega : E^m \to E\) is uniquely transferred to codes by the formula \(\widetilde{\omega}(s_1, \dots, s_m) = F\bigl(\omega(U(s_1), \dots, U(s_m))\bigr)\), satisfying the identity \(U\bigl(\widetilde{\omega}(F(e_1), \dots, F(e_m))\bigr) = \omega(e_1, \dots, e_m)\).
\item
  \textbf{Irreversibility of behavioral compression:} let \(\sim_\Gamma\) be a non-trivial equivalence of observable behavior on \(E\) (so that there exist \(e_1 \neq e_2\) in \(E\) with \(e_1 \sim_\Gamma e_2\)), and let \(F_{\mathrm{beh}} : E \twoheadrightarrow E / {\sim_\Gamma}\) be the canonical quotient projection (\texttt{Ch. I.\dotbrk{}3}). Then \textbf{there exists no} map \(U : E / {\sim_\Gamma} \to E\) for which \(U(F_{\mathrm{beh}}(e)) = e\) for all \(e \in E\); not all syntactic operations on \(E\) descend to the quotient \(E / {\sim_\Gamma}\), but precisely those for which \(\sim_\Gamma\) is a congruence.
\end{enumerate}
\end{quote}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(U \circ F = \mathrm{id}_E\), then \(F(e_1) = F(e_2)\) implies \(e_1 = U(F(e_1)) = U(F(e_2)) = e_2\), i.e., \(F\) is injective, and on every element of the image \(s = F(e) \in F(E)\) the value \(U(s) = e\) is uniquely forced by the equality \(U(F(e)) = e\). Conversely, let \(F\) be injective and choose a fixed default element \(e_* \in E\) (existing since \(E \neq \varnothing\)). Set \(U(s) = e\) for \(s = F(e) \in F(E)\) (unambiguously by injectivity of \(F\)) and \(U(s) = e_*\) for \(s \in S \setminus F(E)\); then \(U(F(e)) = e\) for all \(e \in E\), and the formula for \(\widetilde{\omega}\) is verified by direct substitution \(U(F(\omega(\dots))) = \omega(\dots)\).\\
\item
  If \(e_1 \neq e_2\) yet \(F_{\mathrm{beh}}(e_1) = F_{\mathrm{beh}}(e_2) = c\), then for any map \(U\) the element \(U(c)\) cannot simultaneously equal the two distinct elements \(e_1\) and \(e_2\). Transfer of an operation \(\omega\) across the quotient projection by the universal property of a quotient (\texttt{Theorem I.\dotbrk{}2.\dotbrk{}1}) exists and is unique if and only if \(e_r \sim_\Gamma e'_r\) (\(r = 1,\dots,m\)) implies \(\omega(e_1,\dots,e_m) \sim_\Gamma \omega(e'_1,\dots,e'_m)\). \(\square\)
\end{enumerate}

This theorem puts the final period on distinguishing two types of arrows in DOT (already preserved in the notation of the book: \(i_{\mathrm{str}}[e] = F(e)\) for the injective structural code of an expression vs.~the integer quarter-turn \(J_{\mathbb{Z}}(a,b) = (-b, a)\) in \texttt{Ch. I.\dotbrk{}5}, and vs.~\(\pi_\Gamma : X \twoheadrightarrow X/{\sim_\Gamma}\) for erasing memory compression). \textbf{Reducing the cardinality of the set of codes \(|S| < |E|\) without gluing together at least two distinct descriptions \(e_1 \neq e_2 \in E\) is impossible on finite sets by the pigeonhole principle} (at a fixed binary word length this requires \(b \ge \lceil \log_2 |E| \rceil\) bits for \(|E|\) distinct objects; of course, if the very same \(|E|\) objects were previously written as redundant strings of greater length \(L > \lceil \log_2 |E| \rceil\), reversible compression of word length down to \(\lceil \log_2 |E| \rceil\) bits is completely legitimate and preserves the bijection \(F(E) \cong E\), while the cost of the dictionary and decoder is accounted for separately by the five-dimensional passport of \texttt{Chapter I.\dotbrk{}4}): the observer always consciously chooses whether to store the full syntactic passport \(F(e)\) (retaining at least \(|E|\) distinguishable codes) or to compress the carrier to the minimal Nerode automaton \(E/{\sim_\Gamma}\) (preserving 100\% predictability of future answers of the contract \(\Gamma\), while forever letting go of the erased distinctions of the past).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}I.9.7. Architectural Synthesis of Book I: One Scene \(S_4\) Through Nine Chapters, Passport of Finite Cardinalities, and Boundary of Book II}{\S{}I.9.7. Architectural Synthesis of Book I: One Scene S\_4 Through Nine Chapters, Passport of Finite Cardinalities, and Boundary of Book II}}\label{i.9.7.-architectural-synthesis-of-book-i-one-scene-s_4-through-nine-chapters-passport-of-finite-cardinalities-and-boundary-of-book-ii}

We have reached the summit of Book I. Let us look back over the entire route traversed---from the \texttt{Introduction} and \texttt{Chapter I.\dotbrk{}1} to \texttt{Chapter I.\dotbrk{}9}---and verify that before us is not a scattering of separate mathematical topics, but \textbf{a unified edifice}, built upon one and the same primary foundation without a single hidden leap.

\subsubsection{\texorpdfstring{1. Nine Steps of One and the Same Four-State Scene \(S_4 = \{(x, c) \in \{0, 1\}^2\}\)}{1. Nine Steps of One and the Same Four-State Scene S\_4 = \textbackslash\{(x, c) \textbackslash in \textbackslash\{0, 1\textbackslash\}\^{}2\textbackslash\}}}\label{nine-steps-of-one-and-the-same-four-state-scene-s_4-x-c-in-0-12}

To see this unity before our eyes, let us trace how \textbf{one and the same tiny four-element carrier} \(S_4 = \{00, 01, 10, 11\}\) passed through all nine chapters of Book I, acquiring at each step precisely that new structure which the observer's next question demanded:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.0806}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3890}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.4904}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What question is posed to the scene \(S_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What exactly is revealed on \(S_4\) (or its minimal endowment)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\texttt{I.\dotbrk{}1}} & How to distinguish all \(4\) states by binary sensors? & A single question \(q_x(x,c)=x\) cuts \(S_4\) only in half (\texttt{2} classes); a pair of independent questions \((q_x, q_c)\) yields the Cartesian grid \(2 \times 2 = 4\) without collisions. \\
\textbf{\texttt{I.\dotbrk{}2}} & When does the coarse reading \(\beta(x,c) = x \oplus c\) withstand a step \(T\) and where is partial admissibility \(\bot\) needed? & For \(T_{\mathrm{or}}(x,c) = (x, x \lor c)\), the pair of witnesses \texttt{01} and \texttt{10} lies in the same fiber \(\beta = 1\), yet diverges after the step (\texttt{01 \textbackslash{}mapsto 01}, \texttt{10 \textbackslash{}mapsto 11}), generating a non-empty shadow \(\partial_\beta(T_{\mathrm{or}}^*\beta) \neq \varnothing\) and a partial vestibule. \\
\textbf{\texttt{I.\dotbrk{}3}} & How to uncover the invisible bit \(c\) while looking only through the window \(q_x\) along time? & Under the swap action \(T_{\mathrm{swap}}(x,c) = (c, x)\), the two-step window \(\bigl(q_x(s),\, q_x(T_{\mathrm{swap}} s)\bigr) = (x, c)\) stabilizes the Nerode partition \texttt{2 \ensuremath{\to} 4 \ensuremath{\to} 4} and builds the minimal Moore automaton. \\
\textbf{\texttt{I.\dotbrk{}4}} & What does it cost to make an irreversible step on \(S_4\) reversible without loss? & Erasing a bit requires an external trace log: extending \(S_4 \hookrightarrow S_8 = \{0,1\}^3\) by the reversible step \(R(x,c,z) = (x\oplus c,\, c,\, z\oplus x\oplus c)\) yields a bijection of order \(4\) (\(R^2 \neq \mathrm{id}\), \(R^4 = \mathrm{id}\)). \\
\textbf{\texttt{I.\dotbrk{}5}} & How to cancel alternative paths between states of a single slice of \(S_4\)? & On the module of contributions \(\mathbb{Z}[S_4] \cong \mathbb{Z}^4\) with the sign involution of pole exchange (\texttt{Boundary B1}), the two-dimensional Hadamard block \(H_{\mathrm{go}} = \begin{psmallmatrix}1&1\\1&-1\end{psmallmatrix}\) on a fiber of \(S_4\) annihilates the off-diagonal transition \((H_{\mathrm{go}}^2)_{12} = 1 - 1 = 0\). \\
\textbf{\texttt{I.\dotbrk{}6}} & What geometry do the non-constant questions on \(S_4\) themselves form? & Out of the \(2^4 = 16\) Boolean functions on \(S_4\), single out the \(8\) affine ones (\(\mathbb{F}_2^3\)) and the \(6\) non-constant affine questions \(A_6\): three adjacency contracts turn \(A_6\) into \(3K_2\) (\texttt{3} edges), the octahedron \(O_6\) (\texttt{12} edges), and the cycle \(C_6\) (\texttt{6} edges). \\
\textbf{\texttt{I.\dotbrk{}7}} & Can \(S_4\) be identified with the addition scale and the divisibility lattice? & The four-element divisor lattice \(D(6) = \{1, 2, 3, 6\} \cong \{0, 1\}^2 = S_4\) by two coprime features (\(2 \mid d\), \(3 \mid d\)) forms the Boolean diamond \(S_4\), whereas on \(D(4) = \{1, 2, 4\}\) the square \(2^2\) breaks the Cartesian grid \(S_4\) into a chain. \\
\textbf{\texttt{I.\dotbrk{}8}} & How do modular windows and Hankel rank behave on four-element carriers? & The coprime window \(\mathbb{Z}/6\mathbb{Z} \cong \mathbb{F}_2 \times \mathbb{F}_3\) splits by the CRT, whereas the ring \(\mathbb{Z}/4\mathbb{Z}\) of cardinality \(|S_4| = 4\) (unlike \(\mathbb{F}_2 \times \mathbb{F}_2\)) contains the nilpotent \(2^2 \equiv 0\); the shift trace of \(T_{\mathrm{swap}}\) on \(S_4\) has Hankel rank \texttt{2}. \\
\textbf{\texttt{I.\dotbrk{}9}} & Do local data on the six two-point slices of \(S_4\) always glue together? & The nerve of the six slices \(X_0, X_1, C_0, C_1, B_0, B_1\) of the scene \(S_4\) forms a checkerboard octahedron with \(4\) films and \(4\) holes, carrying a three-dimensional gluing obstruction \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\). \\
\end{longtable}\endgroup

}

\subsubsection{2. Anti-Numerological Passport of the Finite Carriers of Book I}\label{anti-numerological-passport-of-the-finite-carriers-of-book-i}

Throughout Book I, a whole series of memorable finite cardinalities has arisen before the reader: \texttt{4, 6, 7, 8, 9, 10, 12, 13, 14, 15, 19, 27, 35, 48}. In popular literature, such coincidences of numbers are often turned into vague symbolism. The discipline of DOT is diametrically opposite: \textbf{every number in the book is the exact value of an explicit combinatorial formula on a strictly exhibited carrier}, and coincidence of the cardinalities of two sets by itself never implies isomorphism of their structures. Let us bring all \texttt{14} reference finite cardinalities of Book I together into a single reference schedule.

\paragraph{Table I.9.2. Summary Passport of the 14 Reference Finite Cardinalities of Book I}\label{table-i.9.2.-summary-passport-of-the-14-reference-finite-cardinalities-of-book-i}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1133}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1070}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3704}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3692}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Cardinality
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact formula of origin
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Canonical carrier and its chapter in Book I
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Caution against false identification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\texttt{4}} & \(2^2\) & Minimal two-bit scene \(S_4 = \mathbb{F}_2^2\) (\texttt{I.\dotbrk{}1--I.\dotbrk{}9}); Boolean divisor diamond \(D(6)\) (\texttt{I.\dotbrk{}7}); even tetrahedron \(E_{\mathrm{even}} \subset \mathbb{F}_2^3\) (\texttt{I.\dotbrk{}9}) & \texttt{4} elements in \(\mathbb{Z}/4\mathbb{Z}\) and in \(\mathbb{F}_2^2\) are non-isomorphic as groups and rings \\
\textbf{\texttt{6}} & \(2^3 - 2 = \binom{4}{2}\) & \(6\) non-constant affine questions \(A_6\) on \(S_4\) (\texttt{I.\dotbrk{}6}); \(6\) slices of the nerve \(\mathcal{N}\) and \(6\) edges of the tetrahedron \(\partial\Delta_4\) (\texttt{I.\dotbrk{}9}); \(|D(12)| = 3 \cdot 2 = 6\) (\texttt{I.\dotbrk{}7}) & On the very same \(6\) points \(A_6\) live three non-isomorphic graphs \(3K_2, O_6, C_6\); \(D(12)\) is non-Boolean \\
\textbf{\texttt{7}} & \(2^3 - 1\) & \(7\) points and \(7\) lines of the Fano projective plane \(\mathrm{PG}(2, 2)\) (\texttt{I.\dotbrk{}6}) & The pairwise 2-section of Fano equals the featureless \(K_7\) and loses the structure of 3-lines \\
\textbf{\texttt{8}} & \(2^3\) & Three-bit cube \(Q_3 = \mathbb{F}_2^3\) (\texttt{I.\dotbrk{}4, I.\dotbrk{}6}); Boolean divisor cube \(D(30)\) (\texttt{I.\dotbrk{}7}); \(8\) faces of the octahedron (\texttt{I.\dotbrk{}9}) & In the nerve \(\mathcal{N}\) (\texttt{I.\dotbrk{}9}), the \(8\) triangles split into \(4\) filled and \(4\) hollow ones \\
\textbf{\texttt{9}} & \(3^2\) & Affine plane \(\mathrm{AG}(2, 3) = \mathbb{F}_3^2\) (\texttt{I.\dotbrk{}6}); divisor lattice \(D(36)\) (\texttt{I.\dotbrk{}8}) & \(\mathrm{AG}(2,3) = \mathbb{F}_3^2\) is an affine plane of \(9\) points with \(12\) lines in \(4\) parallel pencils (for the field \(\mathbb{F}_9\) an irreducible quadratic polynomial is needed), while \(D(36)\) is the square of chains \(\{0,1,2\}^2\) \\
\textbf{\texttt{10}} & \(\binom{5}{2}\) & Petersen graph (pairs of \(5\) elements with disjointness edges, \texttt{I.\dotbrk{}6}); window \(N=10\) in \(1+\pi(N)=N/2\) (\texttt{I.\dotbrk{}7}) & The Petersen graph is non-planar and has no Hamiltonian cycle \\
\textbf{\texttt{12}} & \(6 \cdot 4 / 2\) & \(12\) edges of the octahedron \(O_6\) (\texttt{I.\dotbrk{}6}) and of the nerve \(\mathcal{N}\) (\texttt{I.\dotbrk{}9}); \(12\) edge midpoints of the cube (shell \(\|x\|_1 = 2\) of the ternary cube \(T_3\), \texttt{I.\dotbrk{}5}); window \(N=12\) (\texttt{I.\dotbrk{}7}) & Coincidence of the number \(12\) does not relate the edges of the octahedron to the even window of primes \\
\textbf{\texttt{13}} & \((3^3 - 1)/2\) & \(13\) projective sign axes of the cube \(T_3\) (\texttt{I.\dotbrk{}5, I.\dotbrk{}7}) and \(13\) points of the plane \(\mathrm{PG}(2, 3)\) (\texttt{I.\dotbrk{}6}) & Here the coincidence is \textbf{legitimate}: the rays \(\mathbb{F}_3^3\setminus\{0\}/\{\pm 1\}\) are indeed the points of \(\mathrm{PG}(2,3)\), but not S\={a}\d{m}khya's list of \texttt{13} \emph{kara\d{n}as}. \\
\textbf{\texttt{14}} & \(7 + 7\) & Bipartite Levi--Heawood incidence graph of the Fano plane (\texttt{I.\dotbrk{}6}); extreme window \(N=14\) in \(1+\pi(N)=N/2\) (\texttt{I.\dotbrk{}7}) & The Heawood graph reconstructs \(\mathrm{PG}(2,2)\) only together with the labeling of the two parts (points vs.~lines) \\
\textbf{\texttt{15}} & \(2^4 - 1\) & Three-dimensional projective space \(\mathrm{PG}(3, 2)\) over \(\mathbb{F}_2\) (\texttt{I.\dotbrk{}6}) & Contains \(35\) lines and \(15\) Fano planes \\
\textbf{\texttt{19}} & \(1 + 6 + 12\) & Saturated ball of Manhattan radius \(\le 2\) in the ternary cube \(T_3 = \{-1, 0, +1\}^3\) (\texttt{I.\dotbrk{}5}) & Obtained by discarding the \(8\) corner vertices \(\{\pm 1\}^3\) from \(27\), not as the prime field \(\mathbb{F}_{19}\) \\
\textbf{\texttt{27}} & \(3^3\) & Full ternary sign cube \(T_3 = \{-1, 0, +1\}^3 = 1 + 6 + 12 + 8\) (\texttt{I.\dotbrk{}5}) & In \texttt{I.\dotbrk{}5} this is a cube in \(\mathbb{Z}^3\) with truncation, not the affine space \(\mathbb{F}_3^3\) modulo \(3\) \\
\textbf{\texttt{35}} & \(\frac{(2^4-1)(2^3-1)}{2^2-1}\) & Set of all \(35\) lines of the projective space \(\mathrm{PG}(3, 2)\) (Klein quadric over \(\mathbb{F}_2\), \texttt{I.\dotbrk{}6}) & Equals \(\binom{7}{3} = 35\) in count, but carries the non-trivial geometry of line intersection \\
\textbf{\texttt{48}} & \(2^3 \cdot 3!\) & Group of signed permutations (hyperoctahedral group \(W(B_3)\)) of the ternary cube \(T_3\) and octahedron \(O_6\) (\texttt{I.\dotbrk{}5, I.\dotbrk{}6}) & Contains the proper subgroup of cube rotations of order \(24 \cong \mathfrak{S}_4\) (not to be confused with the \(4\)-point scene \(S_4 = \mathbb{F}_2^2\)) \\
\end{longtable}\endgroup

}

\subsubsection{3. Boundary of the Finite Core of Book I, Four ``Quarter-Turn / Code'' Objects, and Map of Enrichments of Book II}\label{boundary-of-the-finite-core-of-book-i-four-quarter-turn-code-objects-and-map-of-enrichments-of-book-ii}

All of Book I observed a strict ascetic vow: \textbf{not once in our proofs did we rely on limiting passages, continuity, real or complex numbers, metric completeness, analytic convergence of series, or smooth derivatives}. The entire edifice of chapters \texttt{I.\dotbrk{}1--I.\dotbrk{}9} is built exclusively by means of finite sets and partial maps, countable algebraic and syntactic carriers (\(\mathbb{N}\), \(\mathbb{Z}[X]\), \(K[t]\), formal series \(K[[t]]\) without limit topology), exact rational weights, and finite-dimensional linear algebra over \(\mathbb{Q}\) and \(\mathbb{F}_p\). Let us record the exact internal boundary of this finite core as a verifiable corollary.

\begin{quote}
\textbf{Corollary I.9.2 (Completeness of the finite core on protocols of arbitrary length and refinement of memory upon expanding a contract).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Finiteness of the action semigroup and unbounded horizon:} on any finite carrier \(|X| = n\), the monoid of all partial transformations \(\mathrm{Par}(X, X)\) is finite and has cardinality \((n + 1)^n\) (for instance, \(3^2 = 9\) at \(n = 2\) and \(5^4 = 625\) at \(n = 4\)). Therefore, under any fixed contract \(\Gamma = (X, \mathcal{Q}, \Omega)\), the action-generated semigroup image \(\langle \Omega \rangle \subseteq \mathrm{Par}(X, X)\) is finite, and the quotient \(X / {\sim_\Gamma}\) stabilized in at most \(\max(n - 1, 0)\) steps (\texttt{Theorem I.\dotbrk{}3.\dotbrk{}1}) unerringly predicts the answers to \textbf{all finite protocols \(w \in \Omega^*\) of arbitrarily large length}.\\
\item
  \textbf{Monotonic refinement of memory upon expanding the action library:} if new admissible actions are adjoined to the contract \(\Gamma = (X, \mathcal{Q}, \Omega)\) (\(\Omega \subseteq \Omega'\), contract \(\Gamma'\)), then future indistinguishability can only refine (\({\sim_{\Gamma'}} \subseteq {\sim_\Gamma}\), whence \(|X / {\sim_\Gamma}| \le |X / {\sim_{\Gamma'}}|\)): already on the four-state cell \(S_4 = \{0, 1\}^2\) with window \(q_x(x, c) = x\), at \(\Omega = \{\mathrm{id}\}\) the minimal memory has \texttt{2} classes, whereas adding the swap \(T_{\mathrm{swap}}(x, c) = (c, x)\) splits the hidden fiber and increases the minimal memory to \texttt{4} classes (\texttt{2 \textless{} 4}).
\end{enumerate}
\end{quote}

Before crossing the threshold of the second volume, let us reproduce from \texttt{Chapter I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}6}) the exact demarcation table of four mathematically distinct objects that in careless conversation are easily confused under the shared name of ``structural or imaginary unit'' (throughout the entire book, the notation \(i_{\mathrm{str}}[e] = F(e)\) is reserved \textbf{exclusively} for the first of them---the injective structural code with a left inverse decoder \(U(F(e)) = e\)):

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1180}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2022}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3377}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3020}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Notation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where it lives and in which chapter introduced
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact definition and main property
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What this object does NOT do
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\texttt{i\_\dotbrk{}str{[}e{]} = F(e)}} (or \(i_{\mathrm{str},\Pi}[E]\)) & Finite core (\texttt{Ch. I.\dotbrk{}1, I.\dotbrk{}5, I.\dotbrk{}7, I.\dotbrk{}9}) & Injective structural packing of an ensemble or expression tree \(e \in E\) into a code \(F(e) \in S\) with a left inverse decoder \(U(F(e)) = e\) (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}4}) & It is \textbf{neither a number nor a linear operator}; squaring \(i_{\mathrm{str}}[e]\) or writing \((i_{\mathrm{str}}[e])^2 = -\mathrm{id}\) is meaningless \\
\textbf{\texttt{J\_\dotbrk{}Z}} & Signed module \(\mathbb{Z}^2\) (\texttt{Ch. I.\dotbrk{}5}, \texttt{Proposition I.\dotbrk{}5.\dotbrk{}1}) & Integer quarter-turn operator \(J_{\mathbb{Z}}(a,b) = (-b, a) = \begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix}\) with the property \(J_{\mathbb{Z}}^2 = -I_2\) and \(J_{\mathbb{Z}}^4 = I_2\) & Is not a scalar (requires a pair of channels \(\mathbb{Z}^2\)) and gives neither division by \(2\) nor a continuous angle \\
\textbf{\texttt{J\_\dotbrk{}R}} & Real planes \(\mathbb{R}^{2n}\) (\texttt{Ch. II.\dotbrk{}2, II.\dotbrk{}5}) & Real skew-symmetric operator of complex structure \(J_{\mathbb{R}}^2 = -I_{2n}\), embedding \(\mathbb{C}\) into \(M_2(\mathbb{R})\) & Does not turn the scalar field \(\mathbb{R}\) itself into an algebraically closed field without passing to pairs \\
\textbf{\texttt{i in C}} & Field of complex numbers \(\mathbb{C} = \mathbb{R}[i]/(i^2+1)\) (\texttt{Ch. II.\dotbrk{}2, II.\dotbrk{}5--II.\dotbrk{}7}) & Scalar imaginary unit \(i^2 = -1\), multiplying each individual complex channel by a scalar and defining the unitary phase \(e^{i\varphi}\) & Is not derived from the finite core of Book I alone without adjoining the field \(\mathbb{R}\) and the quotient \(\mathbb{R}[t]/(t^2+1)\) \\
\end{longtable}\endgroup

}

Now we can accurately match the completed core of Book I with the actual route of the nine chapters of Book II (\texttt{Ch. II.\dotbrk{}1--II.\dotbrk{}9}).

\paragraph{Table I.9.3. Boundary Between the Core of Book I and the Explicit Enrichments of the Nine Chapters of Book II}\label{table-i.9.3.-boundary-between-the-core-of-book-i-and-the-explicit-enrichments-of-the-nine-chapters-of-book-ii}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3067}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3248}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3285}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
What is fully constructed in the core of Book I (\texttt{Ch. I.\dotbrk{}1--I.\dotbrk{}9})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What is in principle ABSENT in Book I without new axioms and endowments
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where and what explicit enrichment is introduced in Book II (\texttt{Ch. II.\dotbrk{}1--II.\dotbrk{}9})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Partitions, quotients, Nerode memory \(X/{\sim_\Gamma}\), Moore/Mealy automata, and scalar Hankel rank (\texttt{I.\dotbrk{}1--I.\dotbrk{}3, I.\dotbrk{}8}) & Multidimensional block linear systems with an eliminated hidden sector and an operator memory kernel under Schur reduction & \textbf{Enrichment 1 (\texttt{Ch. II.\dotbrk{}1}):} block linear dynamics over a field \(K\), Schur complement, delayed memory kernel, and minimal realization \\
Finite differences, ternary lattices (\texttt{I.\dotbrk{}5}), exact identities on \(D(N)\), and formal series without convergence (\texttt{I.\dotbrk{}7--I.\dotbrk{}8}) & Archimedean completeness of \(\mathbb{R}\), topology of limits, continuous phase, and infinitesimal tangent shift & \textbf{Enrichment 2 (\texttt{Ch. II.\dotbrk{}2}):} field \(\mathbb{R}\), limit and derivative, Cayley transform, and ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\) \\
Sign involution (\texttt{I.\dotbrk{}5}), seam gluing, and cohomologies \(H^1, H^2\) only over \(\mathbb{F}_2\) without orientations (\texttt{I.\dotbrk{}9}) & Oriented chains with torsion over \(\mathbb{Z}\), parallel transport of frames along loops, and cohomological group extensions & \textbf{Enrichment 3 (\texttt{Ch. II.\dotbrk{}3--II.\dotbrk{}4}):} chain and cochain complexes over rings \(R\) (\texttt{II.\dotbrk{}3}), connection on graphs, holonomy, and 2-cocycles of extensions (\texttt{II.\dotbrk{}4}) \\
Signed quarter-turn \(J_{\mathbb{Z}}\) (\texttt{I.\dotbrk{}5}), finite projective geometries (\texttt{I.\dotbrk{}6}), rational couplings (\texttt{I.\dotbrk{}3--I.\dotbrk{}4}), and finite self-report (\texttt{Introduction}) & Division algebras and positive quantum states, qubit geometry and contextuality, SOS certificates, and the general theorem on the limit of self-description & \textbf{Enrichment 4 (\texttt{Ch. II.\dotbrk{}5--II.\dotbrk{}9}):} division algebras (\texttt{II.\dotbrk{}5}), states and effects (\texttt{II.\dotbrk{}6}), qubit, Hoggar, and contextuality (\texttt{II.\dotbrk{}7}), variational and SOS certificates (\texttt{II.\dotbrk{}8}), Lawvere's theorem and synthesis of Books I--II (\texttt{II.\dotbrk{}9}) \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}I.9.8. Categorical Anchoring of the Chapter}\label{i.9.8.-categorical-anchoring-of-the-chapter}

Let us conclude the formal part of Book I with a categorical definition uniting all local-to-global gluing problems of the present chapter into a single scheme of presheaves and sheaves of sets:

\begin{itemize}
\tightlist
\item
  \textbf{Objects:} contravariant functors (\textbf{presheaves of sets}) \(\mathcal{F} : \mathcal{U}^{\mathrm{op}} \to \mathbf{Set}\) on a thin category \(\mathcal{U}\) of open cover windows and their intersections (where arrows \(V \hookrightarrow U\) are inclusions of subwindows, to which correspond trace restriction maps \(\mathrm{res}^U_V : \mathcal{F}(U) \to \mathcal{F}(V)\)).
\item
  \textbf{Morphisms:} natural transformations of presheaves \(\eta : \mathcal{F} \Rightarrow \mathcal{G}\) (families of local recodings \(\eta_U : \mathcal{F}(U) \to \mathcal{G}(U)\) commuting with all restrictions onto seams).
\item
  \textbf{Identities and composition:} the pointwise identity transformation \(\mathrm{id}_{\mathcal{F}}\) and pointwise composition of natural transformations.
\item
  \textbf{Preserved structure:} compatible families of local data \(\bigl(s_i \in \mathcal{F}(U_i)\bigr)_{i \in I}\) satisfying the condition of pairwise coincidence on all double seams \(\mathrm{res}^{U_i}_{U_i \cap U_j}(s_i) = \mathrm{res}^{U_j}_{U_i \cap U_j}(s_j)\) are sent by any morphism \(\eta\) again into compatible families.
\item
  \textbf{Universal property (sheaf condition as an equalizer):} a presheaf \(\mathcal{F}\) is a \textbf{sheaf} with respect to a cover \(\{U_i\}_{i \in I}\) of an object \(X\) if the canonical diagram \[\mathcal{F}(X) \;\longrightarrow\; \prod_{i} \mathcal{F}(U_i) \;\rightrightarrows\; \prod_{i, j} \mathcal{F}(U_i \cap U_j)\] is an \textbf{equalizer} in the category \(\mathbf{Set}\)---that is, every family of local states \((s_i)\) that is pairwise compatible on the seams glues uniquely into a global state \(s \in \mathcal{F}(X)\) (this is precisely how gluing of divisors along an \(\operatorname{lcm}\)-cover in \texttt{Theorem I.\dotbrk{}8.\dotbrk{}2} is organized, whereas for two autonomous carriers \(L, R\) over a seam \(K\) in \texttt{Theorem I.\dotbrk{}9.\dotbrk{}1}, the fibered product \(L \times_K R\) itself is by definition given as the equalizer of the pair of seam readings in \(\mathbf{Set}\)).
\item
  \textbf{Detected trap and failure:} when for a presheaf \(\mathcal{F}\) on a cover \(\{U_i\}\) the sheaf condition fails or the system of local equations is twisted along cycles of the nerve of the cover, the equalizer of the two right-hand arrows can have non-empty pairwise compatible local pairs while the set of global solutions is empty (\texttt{Proposition I.\dotbrk{}9.\dotbrk{}1(1)}), and for the linear \(\mathbb{F}_2\)-torsor and parity systems constructed in the present chapter, the obstruction to solvability is measured by cohomology classes in \(H^1(\mathcal{N}; \mathbb{F}_2)\) (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3}) and \(H^2(\partial\Delta_4; \mathbb{F}_2)\) (\texttt{Proposition I.\dotbrk{}9.\dotbrk{}2}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Historical-Philosophical Note: Untying the Apparent Gluing (\emph{sa\d{m}yoga}) and the Dancer's Exit from the Stage at the Finale of the \emph{S\={a}\d{m}khya-k\={a}rik\={a}}}{Historical-Philosophical Note: Untying the Apparent Gluing (sa\d{m}yoga) and the Dancer's Exit from the Stage at the Finale of the S\={a}\d{m}khya-k\={a}rik\={a}}}\label{historical-philosophical-note-untying-the-apparent-gluing-saux1e43yoga-and-the-dancers-exit-from-the-stage-at-the-finale-of-the-sux101ux1e43khya-kux101rikux101}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Motif of the classical source.} The concluding stanzas of \={I}\'{s}varak\d{r}\d{s}\d{n}a's \emph{S\={a}\d{m}khya-k\={a}rik\={a}} (\texttt{SK 59, 62--68}) sum up the entire path of discriminative knowledge (\emph{viveka-khy\={a}ti}) with a vivid theatrical image: just as a dancer (\emph{nartak\={\i}}), having shown a performance to the spectators in the hall, ceases her dance and withdraws from the stage (\texttt{SK 59}), Prak\d{r}ti ceases generating new engaging scenes before the witness-Puru\d{s}a as soon as the boundary between them has been clearly seen (\texttt{SK 64}: \emph{n\={a}smi na me n\={a}ham}---literally ``I am not, not mine, not I''; in Gau\d{d}ap\={a}da's classical commentary unfolded as ``I am not action, nothing in the coupling belongs to me, I am not the bearer of ego''). Moreover, in \texttt{SK 62} and \texttt{SK 66} it is emphasized that the witness himself was never actually bound or remade by the mechanics of the stage, while in \texttt{SK 66} (\emph{d\d{r}\d{s}\d{t}\={a} mayety upek\d{s}aka eko d\d{r}\d{s}\d{t}\={a}ham ity uparamaty any\={a}; saty api sa\d{m}yoge na prayojanam asti sargasya}) it is specifically stipulated that even while contact persists (\emph{saty api sa\d{m}yoge}), the motive for new generation is exhausted.
\item
  \textbf{Strict realization in DOT.} This final image of classical S\={a}\d{m}khya closes the historical-philosophical arc of the entire Book I (begun in the \texttt{Introduction} and carried through \texttt{I.\dotbrk{}1}, \texttt{I.\dotbrk{}3}, \texttt{I.\dotbrk{}5}, and \texttt{I.\dotbrk{}7}): throughout nine chapters, the observer's position \(\mathcal{O} \notin X\) held the changing reading contracts \(\Gamma\), allowing partitions, hidden memory, reversible traces, signed cancellations, and simplicial twists to unfold within the finite scene, without itself turning into any element of the carrier \(X\). And the separation drawn in the present chapter between \textbf{true reversible structure}, \textbf{erasing quotient compression} (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}4}), and \textbf{the cohomological obstruction of false global gluing} (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3}) provides an exact mathematical instrument against mistaking locally smooth seams for a non-existent global identity.
\item
  \textbf{Boundary of comparison.} The soteriological goal of S\={a}\d{m}khya and Yoga---the final liberation of consciousness (\emph{kaivalya}, \texttt{SK 68}, \texttt{YS 4.\dotbrk{}34}) through the cessation of identification---belongs to spiritual and philosophical practice; in the mathematical architecture of DOT, the completion of Book I signifies not the cessation of inquiry, but a strictly controlled transition from the fully verified finite core to the linear-operator, topological, and probabilistic contracts of Book II.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{Transition to Book II}\label{transition-to-book-ii}

Book I is complete. In our hands is the fully verified finite core of Distinction-Observation Theory: from the first binary cut and shadow detector to the minimal memory of automata, reversible extensions with a trace, signed cancellation, finite incidence geometries, oracle-free modular windows, scalar Hankel matrices, and simplicial gluing obstructions. In \textbf{Chapter \texttt{II.\dotbrk{}1}}, which opens the second volume, we will take the first step beyond the set-theoretic core of \texttt{Table I.\dotbrk{}9.\dotbrk{}3}---endowing the state space with a linear structure over a field \(K\) and turning the hidden memory construction from \texttt{Chapters I.\dotbrk{}3} and \texttt{I.\dotbrk{}8} into the general operator theory of observability, reachability, and minimal realization of linear dynamical systems.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Verifiability Passport of Chapter \texttt{I.\dotbrk{}9} (\texttt{Book I v4.\dotbrk{}0})}{Verifiability Passport of Chapter I.9 (Book I v4.0)}}\label{verifiability-passport-of-chapter-i.9-book-i-v4.0}

\begin{itemize}
\tightlist
\item
  \textbf{Canonical node of the book:} \texttt{N09} (pairwise compatibility without a global section and invisibility of 3-parity in 2-windows, universal property of the fibered product \(L \times_K R\) and associative composition of contracts along seams, cohomologies \(H^1\) and \(H^2\) over \(\mathbb{F}_2\) on the hollow triangle, the checkerboard octahedron of the 6 slices of \(S_4\), and the hollow tetrahedron \(\partial\Delta_4\), criterion \(U \circ F = \mathrm{id}_E\) vs.~Nerode quotient compression, cross-chapter synthesis of \(S_4\) across \texttt{I.\dotbrk{}1--I.\dotbrk{}9}, passport of 14 finite cardinalities, and boundary of Book II).
\item
  \textbf{Exact \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifications (single-threaded mode, exact integer and \(\mathbb{F}_2\) arithmetic, without \texttt{Float64}):} \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} --- gates \texttt{GATE-I09-A} (hollow triangle, 2-projection invisibility of \(E_{\mathrm{even}} \subset \mathbb{F}_2^3\), associativity of contract gluing \texttt{64 -\textgreater{} 16 = 16} and path-multiplicity loss \texttt{2 -\textgreater{} 1}, witness of a non-surjective seam without a global \(\tau : K \to K\), phantom pairs \texttt{2 -\textgreater{} 4} upon coarsening the seam prior to gluing, all \(8\) triangles of the nerve of the 6 slices of \(S_4\), \(\dim H^1 = 3\) with exhaustive check of all \(64\) gauges, and presheaf \(\mathcal{S}_w\)) and \texttt{GATE-I09-B} (hollow tetrahedron \(\partial\Delta_4\) with \(H^2 \cong \mathbb{F}_2\), criterion \(U \circ F = \mathrm{id}_E\), finite bound \(|\mathrm{Par}(X,X)| = (n+1)^n\), memory refinement \texttt{2 -\textgreater{} 4} upon expanding the action library, and formulas of all canonical finite cardinalities \texttt{4..\dotbrk{}48}).
\item
  \textbf{Specification index \texttt{Lean 4} (\texttt{status: planned}, full cards in Appendix \texttt{VP}):} \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}pairwise\_\dotbrk{}not\_\dotbrk{}global}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}even\_\dotbrk{}parity\_\dotbrk{}two\_\dotbrk{}projections}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}seam\_\dotbrk{}pullback}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}contract\_\dotbrk{}composition}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}h1\_\dotbrk{}obstruction\_\dotbrk{}s4\_\dotbrk{}nerve}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}hollow\_\dotbrk{}tetrahedron\_\dotbrk{}h2}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}fold\_\dotbrk{}unfold\_\dotbrk{}vs\_\dotbrk{}quotient}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}finite\_\dotbrk{}library\_\dotbrk{}boundary}, \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}extension\_\dotbrk{}refines\_\dotbrk{}future\_\dotbrk{}partition}.
\item
  \textbf{Full 8-point passports of figures \texttt{Fig. I.\dotbrk{}9.\dotbrk{}1--Fig. I.\dotbrk{}9.\dotbrk{}3} and statement certification registry:} moved to \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{\texorpdfstring{Appendices \texttt{GR}, \texttt{VP}, and \texttt{AD} to Book I: ``Finite Distinction, Memory, Graphs, Arithmetic, and Cost'' (Canonical Edition \texttt{v4.\dotbrk{}0})}{Appendices GR, VP, and AD to Book I: ``Finite Distinction, Memory, Graphs, Arithmetic, and Cost'' (Canonical Edition v4.0)}}\label{appendices-gr-vp-and-ad-to-book-i-finite-distinction-memory-graphs-arithmetic-and-cost-canonical-edition-v4.0}

This consolidated volume of appendices completes the canonical edition of \textbf{Book I (\texttt{v4.\dotbrk{}0})} of Distinction-Observation Theory and takes upon itself the entire formal-technical, graphical, verification, and archival apparatus moved outside the main reader's narrative of the ten chapters (\texttt{Introduction E0} + \texttt{Chapters I.\dotbrk{}1--I.\dotbrk{}9}).

Structure of the appendices:

\begin{itemize}
\tightlist
\item
  \textbf{Part I --- Appendix \texttt{GR} (Graphical Registry and 8-Point Passports of All 23 Diagrams and Figures of Book I):} full specifications of layout projections, strict invariants, and prevented visual errors according to a unified figure-passport standard for the introductory \texttt{Diagrams 1--4} (\texttt{Introduction}) and the strict drawings \texttt{Fig. I.\dotbrk{}1.\dotbrk{}1--Fig. I.\dotbrk{}9.\dotbrk{}3} (\texttt{Chapters I.\dotbrk{}1--I.\dotbrk{}9}).
\item
  \textbf{Part II --- Appendix \texttt{VP} (How to Verify the Book Independently, Registry of 56 Formal Specifications, and Certification Registry of 57 Statements):} architecture of the single-threaded error-free verifier \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} (\texttt{23} gates without \texttt{Float64}), complete cards for all \textbf{56} formalization targets \texttt{DOT.\dotbrk{}BookI.*} (\texttt{status: planned}: exact type signature, premises, statement, counterexample when a premise is dropped, and the corresponding finite \texttt{Julia} gate), and certification registry of all \textbf{57} theorems, lemmas, and propositions of the volume.
\item
  \textbf{Part III --- Appendix \texttt{AD} (Archival Schedule of Immutability of Primary Sources, Volume Summary, and Multi-Aspect Index \texttt{ATLAS}):} byte-level registry of \texttt{SHA-256} checksums of the canonical \texttt{v4.\dotbrk{}0} volume files and all \textbf{15} sealed laboratory primary sources, summary schedule of the ten chapters of edition \texttt{v4.\dotbrk{}0}, and thematic index \texttt{ATLAS} covering definitions, theorems, counterexamples, and historical-philosophical notes of Book I.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{Part I. Appendix \texttt{GR} --- Graphical Registry and 8-Point Passports of All 23 Diagrams and Figures of Book I}{Part I. Appendix GR --- Graphical Registry and 8-Point Passports of All 23 Diagrams and Figures of Book I}}\label{part-i.-appendix-gr-graphical-registry-and-8-point-passports-of-all-23-diagrams-and-figures-of-book-i}

Every passport in the present registry contains eight mandatory fields: \textbf{(1)} identifier and chapter; \textbf{(2)} depicted object and cardinality of the carrier; \textbf{(3)} rule of planar projection and layout; \textbf{(4)} what is mathematically strict in the drawing; \textbf{(5)} what is a convention of the flat page; \textbf{(6)} what typical reading error the drawing prevents; \textbf{(7)} exact verification gate in \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl}; \textbf{(8)} harmonized reader's caption.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Introduction (\texttt{E0}) --- \texttt{00\_\dotbrk{}INTRODUCTION\_\dotbrk{}FROM\_\dotbrk{}MATHEMATICAL\_\dotbrk{}OBJECT\_\dotbrk{}TO\_\dotbrk{}DISTINCTION\_\dotbrk{}AND\_\dotbrk{}OBSERVER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Introduction (E0) --- 00\_INTRODUCTION\_FROM\_MATHEMATICAL\_OBJECT\_TO\_DISTINCTION\_AND\_OBSERVER\_V4\_0\_EN.md}}\label{introduction-e0-00_introduction_from_mathematical_object_to_distinction_and_observer_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-E0-1} (\texttt{Diagram 1}: Cylinder, Sphere, Cone, and Two Orthogonal Projection Screens)}{Passport GR-E0-1 (Diagram 1: Cylinder, Sphere, Cone, and Two Orthogonal Projection Screens)}}\label{passport-gr-e0-1-diagram-1-cylinder-sphere-cone-and-two-orthogonal-projection-screens}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Diagram 1}, Introduction (\texttt{E0}, Part I).
\item
  \textbf{Object and carrier:} finite family of three solid bodies \(X_0 = \{\text{sphere},\) \(\text{right circular cylinder},\) \(\text{right circular cone}\}\) of common base diameter \(D\) and height \(D\) with two silhouette projection maps \(q_{\mathrm{top}}, q_{\mathrm{side}}\); in Part III expanded to \(X_1 = X_0 \cup \{\text{cubic block of side } D\}\).
\item
  \textbf{Exact layout projection:} two-screen orthogonal Monge unfolding (upper screen of the horizontal projection \((x,y)\) and side screen of the frontal projection \((x,z)\) around the object table).
\item
  \textbf{What is strict in the drawing:} coincidence of the circular silhouettes \(q_{\mathrm{top}}(\text{sphere}) = q_{\mathrm{top}}(\text{cylinder}) = q_{\mathrm{top}}(\text{cone})\) in the upper window and their complete separation into a circle, a square, and an isosceles triangle in the side window; non-emptiness of the intersection of preimages \(q_{\mathrm{top}}^{-1}(\text{circle}) \cap q_{\mathrm{side}}^{-1}(\text{square}) = \{\text{cylinder}\}\).
\item
  \textbf{Convention of the flat page:} ASCII-art rendering of the curvature of a circle and three-dimensional volume of bodies on a character grid; arrows denote geometric projection of rays, \textbf{not} transitions of an automaton in time.
\item
  \textbf{Prevented error:} identifying coincidence of visible shadows in a single window (\(q_1(x) = q_1(y)\)) with identity of the distinguished objects themselves (\(x = y\)), as well as attributing incompatible silhouettes to ``contradictoriness of the body itself'' without specifying the reading vantage point.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I-E0} (verification of partitions of a finite window and the Boolean subalgebra of preimages \(2^{|Y|}\)).
\item
  \textbf{Reader's caption:} object mini-scene of two orthogonal observation windows: three distinct bodies are indistinguishable in the top view and are unambiguously separated when the side screen is connected, without changing the bodies themselves.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-E0-2} (\texttt{Diagram 2}: Semantic Map of Three Entry Points into Mathematical Description)}{Passport GR-E0-2 (Diagram 2: Semantic Map of Three Entry Points into Mathematical Description)}}\label{passport-gr-e0-2-diagram-2-semantic-map-of-three-entry-points-into-mathematical-description}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Diagram 2}, Introduction (\texttt{E0}, Part I).
\item
  \textbf{Object and carrier:} methodological comparison table of three starting positions of formalization: set-theoretic (ready-made elements \(x \in X\)), structural-categorical (ready-made environment of morphisms \(\mathrm{Hom}_{\mathcal{C}}(A,B)\)), and operational-projective (reading scene \(\Gamma = (X, \mathcal{Q}, \mathcal{A}, \ldots)\) with an external position \(\mathcal{O} \notin X\)).
\item
  \textbf{Exact layout projection:} three-column parallel table from the primary question to derived constructions.
\item
  \textbf{What is strict in the drawing:} direction of logical dependency in the third column: first an admissible question \(q : X \to Y\) and its equivalence kernel \(\mathrm{Eq}(q)\) are fixed, and only then does the quotient carrier \(X/\mathrm{Eq}(q)\) acquire the status of a derived mathematical object.
\item
  \textbf{Convention of the flat page:} rectangular boxes denote epistemological levels of problem formulation, not nodes of a transition graph or a commutative diagram of morphisms.
\item
  \textbf{Prevented error:} perceiving DOT as an ``abolition of classical set theory or category theory'', whereas in reality DOT investigates the operational threshold prior to which a ready-made set of distinguishable states and a class of morphisms still have to be explicitly carved out of a stream of readings.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I-E0} and \texttt{GATE-I01-A} (primacy of \(\mathrm{Eq}(q)\) over label renaming across \texttt{32} and \texttt{1458} tests).
\item
  \textbf{Reader's caption:} comparison of three starting points of mathematical discourse---from a ready-made object, from a ready-made environment of arrows, and from an operational act of distinction.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-E0-3} (\texttt{Diagram 3}: Room, Active Camera Vantage Point, and Partial Mirror)}{Passport GR-E0-3 (Diagram 3: Room, Active Camera Vantage Point, and Partial Mirror)}}\label{passport-gr-e0-3-diagram-3-room-active-camera-vantage-point-and-partial-mirror}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Diagram 3}, Introduction (\texttt{E0}, Part II).
\item
  \textbf{Object and carrier:} finite model of partial internal self-report \(X = D \times M = \{0,1\}^2\) with trace-reading channel \(q(d, m) = m \in \{0,1\}\) contrasted against the full set of all Boolean questions \(\mathcal{P}(X)\) (\(|\mathcal{P}(X)| = 2^{|X|} > |X|\)).
\item
  \textbf{Exact layout projection:} plan view of the room from above: field of view of the lens \(D\), partial mirror on the far wall \(M\), and support point of the active camera outside the current frame.
\item
  \textbf{What is strict in the drawing:} simultaneous truth of two statements without paradox: (a) existence of a non-trivial internal memory channel \(q : D \times M \to M\) reading its own recorded trace; (b) absence of a surjection \(X \twoheadrightarrow \mathcal{P}(X)\) by the Cantor--Lawvere theorem (verified by exhaustive search of all \(4^4 = 256\) maps \(\mathrm{Fin}\,2 \to \mathcal{P}(\mathrm{Fin}\,2)\), yielding \texttt{0} surjections).
\item
  \textbf{Convention of the flat page:} the geometric cone of rays depicts the domain of definition of a concrete act of reading, not the physical optics of a real instrument.
\item
  \textbf{Prevented error:} a twofold extreme---either naive belief in ``complete self-capture'' of a system together with all questions about it inside a single frame, or the false conclusion that the prohibition of complete self-capture forbids any finite reflection and self-check via a trace in a mirror.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I-E0} (witness \(q(d,m)=m\) on \(\{0,1\}^2\) and exhaustive check of \texttt{256} Cantor--Lawvere maps with \texttt{0} surjections).
\item
  \textbf{Reader's caption:} distinction between illegitimate complete self-capture of the entire scene and admissible partial self-report via an internal trace register \(M\).
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-E0-4} (\texttt{Diagram 4}: Lever Balance and Three Necessary Supports of an Act of Comparison)}{Passport GR-E0-4 (Diagram 4: Lever Balance and Three Necessary Supports of an Act of Comparison)}}\label{passport-gr-e0-4-diagram-4-lever-balance-and-three-necessary-supports-of-an-act-of-comparison}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Diagram 4}, Introduction (\texttt{E0}, Part II).
\item
  \textbf{Object and carrier:} four-input Boolean gate of joint necessity \(y(s, r, t, x) = s \cdot r \cdot t \cdot x\) on \(\{0,1\}^4\) (\texttt{16} input tuples) vs.~the degenerate gate \(y'(s, r, x) = s \cdot r \cdot x\) independent of \(t\).
\item
  \textbf{Exact layout projection:} frontal diagram of an equal-arm beam with a left pan for the reference standard (\(r\)), a right pan for the tested load (\(x\)), a central pivot pin (\(s\)), and free pointer travel with a reading scale (\(t\)).
\item
  \textbf{What is strict in the drawing:} collapse of the informational output to a constant upon zeroing out any of the three coupling conditions (\(s = 0\), \(r = 0\), or \(t = 0\)), i.e., impossibility of reducing the three-place support of comparison to the pair of weights alone.
\item
  \textbf{Convention of the flat page:} mechanical details of the beam serve as a visual carrier of the logical product of admissibility conditions, not as a model of continuous lever statics.
\item
  \textbf{Prevented error:} reducing an act of distinction to the two compared sides while forgetting the third binding condition (common support, coupling to the scale, and admissible comparison travel).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I-E0} (exhaustive check of all \texttt{16} inputs of the gate \(y = s r t x\) verifying the essentiality of each factor \(s, r, t\) against the insensitivity of \(y' = s r x\) to \(t\)).
\item
  \textbf{Reader's caption:} visual anatomy of the hidden triadic nature of comparison: two pans are distinguished only under simultaneous operation of the fixed fulcrum, free beam travel, and reading scale.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}1} --- \texttt{01\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}01\_\dotbrk{}OPERATIONAL\_\dotbrk{}CONTRACT\_\dotbrk{}QUESTION\_\dotbrk{}AND\_\dotbrk{}FOUR\_\dotbrk{}STATE\_\dotbrk{}SCENE\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.1 --- 01\_CHAPTER\_I\_01\_OPERATIONAL\_CONTRACT\_QUESTION\_AND\_FOUR\_STATE\_SCENE\_V4\_0\_EN.md}}\label{chapter-i.1-01_chapter_i_01_operational_contract_question_and_four_state_scene_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}1.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}1.\dotbrk{}1}: Four-State Polar Cell \(S_4\), Involutions \(\sigma / \mathrm{swap}\), and Cycle \(C_4\))}{Passport GR-I.1.1 (Fig. I.1.1: Four-State Polar Cell S\_4, Involutions \textbackslash sigma / \textbackslash mathrm\{swap\}, and Cycle C\_4)}}\label{passport-gr-i.1.1-fig.-i.1.1-four-state-polar-cell-s_4-involutions-sigma-mathrmswap-and-cycle-c_4}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}1.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}1} (\texttt{\S{}I.\dotbrk{}1.\dotbrk{}1}--\texttt{\S{}I.\dotbrk{}1.\dotbrk{}2}).
\item
  \textbf{Object and carrier:} four-element polar cell \(S_4 = \{(0,0),(0,1),(1,0),(1,1)\} \cong \mathbb{F}_2^2\) in three panels of the chapter figure (and contrasted with the full 1-skeleton of the simplex \(K_4 = (\Delta^3)^{(1)}\) of \texttt{6} edges): (a) graph of single-bit switches \(Q_2 = K_2 \square K_2\) (\texttt{4} vertices, \texttt{4} edges of unit step \(d_{\mathrm{H}}=1\)); (b) graphs of the two canonical involutions---the antipodal shift \(\sigma(x,c)=(1\oplus x, 1\oplus c)\) (\texttt{0} fixed points, matching \(2K_2\) of two diagonals) and the axis swap \(\mathrm{swap}(x,c)=(c,x)\) (\texttt{2} fixed loops on the diagonal \(\beta=0\) and \texttt{1} exchange edge \((0,1)\leftrightarrow(1,0)\)); (c) unlabeled 4-cycle \(C_4\) with bipartite alternation of fibers \(\beta(x,c) = x \oplus c \in \{0,1\}\).
\item
  \textbf{Exact layout projection:} Cartesian table \((x, c) \in \{0,1\}^2\): the horizontal axis corresponds to the signal value \(x\), the vertical axis to the support value \(c\).
\item
  \textbf{What is strict in the drawing:} exact composition of edges and fixed points in each of the three panels (\texttt{4} edges of \(Q_2\); \texttt{0} fixed points for \(\sigma\) vs.~\texttt{2} for \(\mathrm{swap}\); \texttt{6} edges of \(K_4 = (\Delta^3)^{(1)}\) as the union of the \texttt{4} edges of \(Q_2\) and the \texttt{2} antipodal diagonals of \(\sigma\)); coincidence of the two antipodal pairs of \(\sigma\) with the fibers \(\beta^{-1}(0)\) and \(\beta^{-1}(1)\); equicardinality of all three non-trivial \texttt{2+2} quotient partitions (\texttt{q\_\dotbrk{}x}, \texttt{q\_\dotbrk{}c}, \texttt{q\_\dotbrk{}\textbackslash{}beta}).
\item
  \textbf{Convention of the flat page:} the intersection of the two antipodal diagonals of \(\sigma\) at the center of the square in panel (b) is a purely projective crossing of segments on paper and does \textbf{not} form a fifth vertex of the graph.
\item
  \textbf{Prevented error:} confusing the full skeleton of all pairwise distinctions \(K_4 = (\Delta^3)^{(1)}\) (\texttt{6} edges, symmetry group \(S_4\) of order \texttt{24}) with the single-bit flip graph \(Q_2\) (\texttt{4} edges, automorphism group \(D_4\) of order \texttt{8}), confusing the involutions \(\sigma\) and \(\mathrm{swap}\), and the illusion that the diagonal question \(\beta = x \oplus c\) is ``more secondary'' than the coordinate questions \(q_x, q_c\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I01-B} (verification of \(|X/\mathrm{Eq}(q_{12})|=4\) on \texttt{24/\dotbrk{}256} pairs of questions, bijectivity of decoders \(d_c, d_x\), fixed points of \(\sigma\) (\texttt{0}) vs.~\(\mathrm{swap}\) (\texttt{2}), and the triple of \texttt{2+2} partitions).
\item
  \textbf{Reader's caption:} three operational slices of the four-state cell \(S_4\): the square of single-bit switches \(Q_2\), the contrast between the free antipodal involution \(\sigma\) and the axial exchange \(\mathrm{swap}\), and the 4-cycle \(C_4\) with the bipartite partition of the comparison question \(\beta = x \oplus c\).
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}1.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}1.\dotbrk{}2}: Gluing Two Cells \(S_4\) Along a Common Support Seam \(c\) vs.~Disjoint Union)}{Passport GR-I.1.2 (Fig. I.1.2: Gluing Two Cells S\_4 Along a Common Support Seam c vs.~Disjoint Union)}}\label{passport-gr-i.1.2-fig.-i.1.2-gluing-two-cells-s_4-along-a-common-support-seam-c-vs.-disjoint-union}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}1.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}1} (\texttt{\S{}I.\dotbrk{}1.\dotbrk{}3}).
\item
  \textbf{Object and carrier:} fibered product (pullback) \(S_4 \times_{\mathbb{F}_2} S_4 = \{((x_L, c), (x_R, c)) : x_L, x_R, c \in \mathbb{F}_2\}\) (\texttt{8} admissible joint states, \texttt{12} unit-step edges---the cube \(Q_3\)) contrasted with the direct product \(S_4 \times S_4\) (\texttt{16} pairs without a seam) and the disjoint sum of two squares \(2Q_2 = Q_2 \sqcup Q_2\) (\texttt{8} vertices, \texttt{8} edges).
\item
  \textbf{Exact layout projection:} two-story prism over the common two-valued seam \(c \in \{0, 1\}\): the lower square corresponds to the fiber \(c = 0\) (\texttt{4} pairs \((x_L, x_R)\)), the upper square to the fiber \(c = 1\) (\texttt{4} pairs \((x_L, x_R)\)), and the four vertical struts to the synchronized switching of the common support \(c \mapsto c \oplus 1\).
\item
  \textbf{What is strict in the drawing:} reduction of the number of states from \(4 \times 4 = 16\) to \(|S_4 \times_{\mathbb{F}_2} S_4| = 2 \times 2 + 2 \times 2 = 8\); presence of exactly \texttt{4} vertical gluing edges turning \(2Q_2\) (\texttt{8} edges) into the connected cube \(Q_3\) (\texttt{12} edges); order of the cube automorphism group \(|\mathrm{Aut}(Q_3)| = 48\) and exact orders of the subgroups preserving the distinguished seam structure (\texttt{{[}8, 4, 16, 8{]}}).
\item
  \textbf{Convention of the flat page:} oblique axonometry of the three-dimensional cube \(Q_3\) on the plane (inequality of paper lengths of frontal and slanted edges despite their complete combinatorial equality \(d_{\mathrm{H}} = 1\)).
\item
  \textbf{Prevented error:} twofold confusion at the junction of subsystems---either replacing the fibered product \(L \times_K R\) by the full Cartesian product \(L \times R\) (which permits desynchronization \(c_L \neq c_R\)), or substituting cofibered gluing (a pushout of cardinality \texttt{6} or a disjoint union of cardinality \texttt{8} with \texttt{8} edges) for the pullback.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I01-B} (\texttt{\textbar{}S\_\dotbrk{}4 \ensuremath{\times}\_\dotbrk{}\{F\_\dotbrk{}2\} S\_\dotbrk{}4\textbar{} = 8} vs.~\texttt{16}, \texttt{2Q\_\dotbrk{}2} \texttt{8} edges vs.~\texttt{Q\_\dotbrk{}3} \texttt{12} edges, pushout \texttt{6}, colimit \texttt{2}, subgroups of orders \texttt{{[}8, 4, 16, 8{]}} in the group of order \texttt{48}).
\item
  \textbf{Reader's caption:} gluing two four-state cells along a common support channel \(c\): seam compatibility carves out from \texttt{16} pairs exactly \texttt{8} joint states and binds the two fibers \(c=0\) and \(c=1\) by four vertical struts into a single cube \(Q_3\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}2} --- \texttt{02\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}02\_\dotbrk{}PARTIAL\_\dotbrk{}ACTIONS\_\dotbrk{}RELATIONS\_\dotbrk{}AND\_\dotbrk{}QUESTION\_\dotbrk{}TRANSFER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.2 --- 02\_CHAPTER\_I\_02\_PARTIAL\_ACTIONS\_RELATIONS\_AND\_QUESTION\_TRANSFER\_V4\_0\_EN.md}}\label{chapter-i.2-02_chapter_i_02_partial_actions_relations_and_question_transfer_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}2.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}2.\dotbrk{}1}: Contravariant Transfer of Questions and the Shadow Triangle of Holonomy \(H_3\) on Slices of \(S_4\))}{Passport GR-I.2.1 (Fig. I.2.1: Contravariant Transfer of Questions and the Shadow Triangle of Holonomy H\_3 on Slices of S\_4)}}\label{passport-gr-i.2.1-fig.-i.2.1-contravariant-transfer-of-questions-and-the-shadow-triangle-of-holonomy-h_3-on-slices-of-s_4}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}2.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}2} (\texttt{\S{}I.\dotbrk{}2.\dotbrk{}1} and \texttt{\S{}I.\dotbrk{}2.\dotbrk{}5}).
\item
  \textbf{Object and carrier:} left panel---partial map \(T : X \rightharpoonup X\) with domain of admissibility \(\mathrm{Dom}(T) \subsetneq X\) and external blocking symbol \(\bot_A \notin X\) under contravariant question transfer \(T^\sharp q(x) = q(T(x))\) on \(\mathrm{Dom}(T) \cap T^{-1}(\mathrm{Dom}(q))\); right panel---triangle of three two-element regime slices \(\Omega_1(c_0), \Omega_2(x_0), \Omega_3(b_0) \subset S_4\) with identification bijections along the edges and closed circuit \(H_3 : \Omega_1(c_0) \to \Omega_1(c_0)\).
\item
  \textbf{Exact layout projection:} two-panel diagram: on the left, a counter-directed pair of arrows between states (\(\xrightarrow{T}\)) and predicates (\(\xleftarrow{T^\sharp}\)) with a shaded zone \(\overline{\mathrm{Dom}(T)}\); on the right, an oriented triangle of three two-point fibers over \((c_0, x_0, b_0)\) indicating the parity of the sum of fixations \(\kappa = x_0 \oplus c_0 \oplus b_0 \in \mathbb{F}_2\).
\item
  \textbf{What is strict in the drawing:} non-coincidence of the truth domain of negation after a step with the complement in all of \(X\) outside \(\mathrm{Dom}(T)\) (\(\bot_A \neq 0\)); exact identity of the holonomy of traversing the three regimes \(H_3 = \mathrm{swap}^{\kappa}\) on \(\Omega_1(c_0)\), where at \(\kappa = 0\) both elements return to themselves and at \(\kappa = 1\) they swap places.
\item
  \textbf{Convention of the flat page:} the triangle of regimes is drawn separately from the square \(S_4\), although each of the three slices \(\Omega_1, \Omega_2, \Omega_3\) is a concrete two-element subset (horizontal, vertical, and diagonal) of one and the same cell \(S_4\).
\item
  \textbf{Prevented error:} two classical transfer errors---(a) identifying a blocked step \(T(x)=\bot_A\) with a false answer \(q(T(x))=0\), and (b) transitive gluing of premises from three different binary fixations (\texttt{L.\dotbrk{}2}) without computing the holonomy correction \(H_3^{-1}\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I02-A} (associativity of \(\mathbf{Par}\), \(\mathrm{Dom}(q)\cap\mathrm{Dom}(q\circ T) = \varnothing\)) and \texttt{GATE-I02-B} (holonomy \(H_3\) across all \texttt{8} parameter triples and table of violations \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} out of \texttt{9216}).
\item
  \textbf{Reader's caption:} counter-directed movement of states and questions under a partial step (left) and non-trivial permutation of slice points after traversing the triangle of three binary regimes with odd index \(\kappa = x_0 \oplus c_0 \oplus b_0 = 1\) (right).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}3} --- \texttt{03\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}03\_\dotbrk{}WHAT\_\dotbrk{}IT\_\dotbrk{}MEANS\_\dotbrk{}TO\_\dotbrk{}PRESERVE\_\dotbrk{}ALL\_\dotbrk{}FUTURE\_\dotbrk{}DISTINCTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.3 --- 03\_CHAPTER\_I\_03\_WHAT\_IT\_MEANS\_TO\_PRESERVE\_ALL\_FUTURE\_DISTINCTIONS\_V4\_0\_EN.md}}\label{chapter-i.3-03_chapter_i_03_what_it_means_to_preserve_all_future_distinctions_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}3.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}3.\dotbrk{}1}: Six-Point Octahedral Carrier \(V_6\) and Step-by-Step Refinement of Nerode Partitions \(X/{\sim_k}\))}{Passport GR-I.3.1 (Fig. I.3.1: Six-Point Octahedral Carrier V\_6 and Step-by-Step Refinement of Nerode Partitions X/\{\textbackslash sim\_k\})}}\label{passport-gr-i.3.1-fig.-i.3.1-six-point-octahedral-carrier-v_6-and-step-by-step-refinement-of-nerode-partitions-xsim_k}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}3} (\texttt{\S{}I.\dotbrk{}3.\dotbrk{}1}, \texttt{\S{}I.\dotbrk{}3.\dotbrk{}2}, and \texttt{\S{}I.\dotbrk{}3.\dotbrk{}4}).
\item
  \textbf{Object and carrier:} in \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1} (\texttt{\S{}I.\dotbrk{}3.\dotbrk{}1})---the six-element combinatorial carrier \(V_6 = \{0, \infty, 1, -1, i, -i\}\) (\texttt{6} vertices of the octahedron \(O_6\), \texttt{12} orthogonality edges, and \texttt{3} antipodal pairs \texttt{\{0, \ensuremath{\infty}\}, \{1, -1\}, \{i, -i\}} under the antiholomorphic involution \(\tau_{\mathrm{anti}}(w) = -1/\overline{w}\) without fixed points vs.~the holomorphic \(\tau_{\mathrm{hol}}(w) = -1/w\) with two fixed points \(\pm i\)), where the initial question \(q(w)=w^2\) yields \texttt{4} classes at \(k=0\) (\texttt{\{0\}, \{\ensuremath{\infty}\}, \{1,-1\}, \{i,-i\}}), and adjoining permutations of \(\mathfrak{S}_6\) carries the refinement to \texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6}; in the text of \texttt{\S{}I.\dotbrk{}3.\dotbrk{}2} and \texttt{\S{}I.\dotbrk{}3.\dotbrk{}4}---the Nerode refinement staircases \texttt{2 \ensuremath{\to} 4 \ensuremath{\to} 4} on \(S_4\) and \texttt{4, 6, 8, 8} on the six-bit testbed \(X_{64} = (\mathbb{F}_2^2)^3\) (\texttt{64} microstates, active corridor \(K_2 \square P_3\) of \texttt{6} vertices and \texttt{7} edges).
\item
  \textbf{Exact layout projection:} on the left in \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1}---axial unfolding of the octahedron \(O_6\) (poles \texttt{0} at the top and \texttt{\ensuremath{\infty}} at the bottom, equatorial 4-cycle \texttt{1 --- i --- (-1) --- (-i)}); on the right---tree-table of step-by-step refinement of classes \(X/{\sim_k}\) for \(k = 0, 1, 2, \dots, k_*\) up to the stabilization point \(\sim_{k_*} = \sim_{k_*+1}\), dual to the ascending tower of Boolean subalgebras \(B_0 \subsetneq B_1 \subsetneq \cdots = B_*\).
\item
  \textbf{What is strict in the drawing:} absence of fixed points of \(\tau_{\mathrm{anti}}\) on \(V_6\) (\texttt{3} antipodal edges \(3K_2\), complement \(\overline{3K_2} = O_6\) of \texttt{12} edges); anti-isomorphism of the partition lattice and the lattice of Boolean subalgebras (\(\mathrm{Atoms}(B_k) = X/{\sim_k}\) at every step \(k\)); exact termination of refinement no later than \(k_* \le \max(|X|-1, 0)\); descent of every admissible action \(T_a\) to the quotient automaton \(M_{\min} = X/{\sim_\Gamma}\).
\item
  \textbf{Convention of the flat page:} the three-dimensional octahedron \(O_6\) is depicted by a planar projection with two poles and an equatorial rhombus, while equivalence classes are grouped into contiguous rectangular cells.
\item
  \textbf{Prevented error:} three characteristic misconceptions---(a) substituting the holomorphic map \(-1/w\) (which has fixed points \(\pm i\)) for the antiholomorphic antipodal involution \(\tau_{\mathrm{anti}}\); (b) naively identifying minimal memory with the instantaneous window \(X/{\sim_0}\); (c) storing dynamically silent micro-distinctions inside a single class of \(\sim_\Gamma\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I03-A} (carrier \(V_6\): \texttt{0} fixed points for \(\tau_{\mathrm{anti}}\) vs.~\texttt{2} for \(\tau_{\mathrm{hol}}\); coincidence \(\mathrm{Atoms}(B_k) = X/{\sim_k}\) across all \texttt{256} total, \texttt{625} partial Moore maps, and \texttt{6561} partial Mealy automata) and \texttt{GATE-I03-B} (testbed \texttt{4, 6, 8, 8} on \texttt{64} states, \(K_2 \square P_3\), and classification \texttt{256 = 64 + 96 + 96}).
\item
  \textbf{Reader's caption:} six-point octahedral carrier \(V_6\) with three antipodal pairs and the counter-directed birth of minimal sufficient memory \(X/{\sim_k}\) under step-by-step lengthening of the horizon of future protocols.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}4} --- \texttt{04\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}04\_\dotbrk{}EXECUTOR\_\dotbrk{}FEEDBACK\_\dotbrk{}AND\_\dotbrk{}FULL\_\dotbrk{}COST\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.4 --- 04\_CHAPTER\_I\_04\_EXECUTOR\_FEEDBACK\_AND\_FULL\_COST\_V4\_0\_EN.md}}\label{chapter-i.4-04_chapter_i_04_executor_feedback_and_full_cost_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}4.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}4.\dotbrk{}1}: Reversible Trace-Recording Gate \(T_{\mathrm{rev}}\) vs.~Erasing Overwrite \(T_{\mathrm{ret}}\) and the Cost Circuit)}{Passport GR-I.4.1 (Fig. I.4.1: Reversible Trace-Recording Gate T\_\{\textbackslash mathrm\{rev\}\} vs.~Erasing Overwrite T\_\{\textbackslash mathrm\{ret\}\} and the Cost Circuit)}}\label{passport-gr-i.4.1-fig.-i.4.1-reversible-trace-recording-gate-t_mathrmrev-vs.-erasing-overwrite-t_mathrmret-and-the-cost-circuit}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}4.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}4} (\texttt{\S{}I.\dotbrk{}4.\dotbrk{}1} and \texttt{\S{}I.\dotbrk{}4.\dotbrk{}4}).
\item
  \textbf{Object and carrier:} three-bit carrier ``scene + trace register'' \(S_8 = S_4 \times \mathbb{F}_2 = \{(x, c, z) \in \{0,1\}^3\}\) (\texttt{8} states), on which the reversible extension with trace \(T_{\mathrm{rev}}(x, c, z) = (x \oplus c,\, c,\, z \oplus x \oplus c)\) (bijection \texttt{8 \ensuremath{\to} 8} of order \texttt{4} with cycle decomposition \texttt{1+1+2+4} and inverse \(T_{\mathrm{rev}}^{-1}(x',c',z') = (x' \oplus c',\, c',\, z' \oplus x')\)) is contrasted with the irreversible register overwrite \(T_{\mathrm{ret}}(x, c, z) = (x \oplus c,\, c,\, x \oplus c)\) (collapse \texttt{8 \ensuremath{\to} 4} onto the subset \(\{z = x\}\) losing \texttt{1} bit of history), coupled with the closed controller loop and the five-dimensional autonomous cost vector \(\mathcal{C} = (C_{\mathrm{mem}}, C_{\mathrm{sense}}, C_{\mathrm{step}}, C_{\mathrm{erase}}, C_{\mathrm{fault}})\).
\item
  \textbf{Exact layout projection:} two-panel diagram in \texttt{Fig. I.\dotbrk{}4.\dotbrk{}1}: on the left, the reversible cascade \(T_{\mathrm{rev}}\) feeding the old bit \(z\) into a modulo-\texttt{2} adder (\texttt{z\textquotesingle{} = z \ensuremath{\oplus} x \ensuremath{\oplus} c}, bijection \texttt{8 \ensuremath{\to} 8}); on the right, the erasing cascade \(T_{\mathrm{ret}}\) dumping the old value \(z\) into an erasure sink (\texttt{z\textquotesingle{} = x \ensuremath{\oplus} c}, compression \texttt{8 \ensuremath{\to} 4} with cost \(C_{\mathrm{erase}} = 1\) bit).
\item
  \textbf{What is strict in the drawing:} non-equivalence of an open-loop program tape and closed-loop feedback control with reading under an unknown initial state (already on \texttt{Fin 2}); preservation of all \texttt{8} states and the exact equality \(T_{\mathrm{rev}}^4 = \mathrm{id}_{S_8}\) under the reversible step \(T_{\mathrm{rev}}\) vs.~collapsing pairs \((x,c,0)\) and \((x,c,1)\) into a single image under the erasing step \(T_{\mathrm{ret}}\); pairwise irreducibility of the five coordinates of the cost vector.
\item
  \textbf{Convention of the flat page:} spatial separation of the signal line \(x\), support line \(c\), and trace register line \(z\) in the diagram, whereas mathematically the step acts on the single eight-element product \(S_8 = \{0,1\}^3\).
\item
  \textbf{Prevented error:} three engineering-mathematical substitutions---(a) confusing Nerode future compression (\(X \twoheadrightarrow X/{\sim_\Gamma}\), which forgets the past for the sake of the future) with Bennett--Toffoli reversible extension (\(S_4 \hookrightarrow S_4 \times \mathbb{F}_2\), which retains a trace for the sake of reversibility of the past); (b) transferring an abstract quotient step for free without checking realizability in a restricted library \(\Omega\) (exact bounds \(C_{\min}(\mathrm{A}) = 11\), \(C_{\min}(\mathrm{B}) = 19\) by the general formula \(2M+5\), and constructive automata \(Q_{11}, Q_{19}, Q_{22}\) executing \texttt{139} commands); (c) reducing five heterogeneous cost items to a single arbitrary scalar.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I04-A} (\(T_{\mathrm{rev}}\) of order \texttt{4} with cycles \texttt{{[}1,1,2,4{]}} vs.~\(T_{\mathrm{ret}}\) \texttt{8 \ensuremath{\to} 4}, explicit simulation of controllers \(Q_{11}\) of class \texttt{A}, \(Q_{19}\) of class \texttt{B} via two \(3\times 3\) cyclic Latin squares, and \(Q_{22}\) with \texttt{139} commands on the grid \(D^2\)) and \texttt{GATE-I04-B} (\texttt{752 640} three-layer packets of the code \texttt{{[}6, 3, 3{]}\_\dotbrk{}2}, Markov coupling, and reset monoid across \texttt{19 683} triples).
\item
  \textbf{Reader's caption:} structural cost of reversibility and erasure on the eight states of \(S_8\): adding the old trace modulo \texttt{2} makes the step a bijection of order \texttt{4} (\texttt{8 \ensuremath{\to} 8}), whereas direct overwrite of the register glues states two-to-one (\texttt{8 \ensuremath{\to} 4}) and requires paying for the erasure of \texttt{1} bit.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}5} --- \texttt{05\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}05\_\dotbrk{}SIGN\_\dotbrk{}COMPLEMENT\_\dotbrk{}AND\_\dotbrk{}ADDITION\_\dotbrk{}OF\_\dotbrk{}CONTRIBUTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.5 --- 05\_CHAPTER\_I\_05\_SIGN\_COMPLEMENT\_AND\_ADDITION\_OF\_CONTRIBUTIONS\_V4\_0\_EN.md}}\label{chapter-i.5-05_chapter_i_05_sign_complement_and_addition_of_contributions_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}5.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}5.\dotbrk{}1}: Ternary Cube of Sign Profiles \(T_3 = \{-1, 0, +1\}^3\), Four Shells \texttt{1 + 6 + 12 + 8 = 27}, and \texttt{13} Axes)}{Passport GR-I.5.1 (Fig. I.5.1: Ternary Cube of Sign Profiles T\_3 = \textbackslash\{-1, 0, +1\textbackslash\}\^{}3, Four Shells 1 + 6 + 12 + 8 = 27, and 13 Axes)}}\label{passport-gr-i.5.1-fig.-i.5.1-ternary-cube-of-sign-profiles-t_3--1-0-13-four-shells-1-6-12-8-27-and-13-axes}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}5.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}4}, continuing the introductory weight diagrams of \texttt{\S{}I.\dotbrk{}5.\dotbrk{}1}).
\item
  \textbf{Object and carrier:} finite cube of ternary sign profiles \(T_3 = \{-1, 0, +1\}^3\) of cardinality \(3^3 = 27\), stratified by the number of active non-zero channels \(\|v\|_1 = |\{i : v_i \neq 0\}| \in \{0, 1, 2, 3\}\) into four shells \texttt{1 + 6 + 12 + 8 = 27}, the small-weight ball \(B_{\le 2}(T_3) = \{v \in T_3 : \|v\|_1 \le 2\}\) (\texttt{19 = 1 + 18} vectors), and \texttt{13} projective lines of antipodal pairs \(\{v, -v\}\) on \(T_3 \setminus \{0\}\).
\item
  \textbf{Exact layout projection:} integer oblique axonometry \(X(v_1, v_2, v_3) = 2v_1 + v_3\), \(Y(v_1, v_2, v_3) = 2v_2 + v_3\) (distance \texttt{2} between adjacent values along the main axes and diagonal shift \texttt{(1, 1)} along the third axis) paired with a layer-by-layer diagram of the four weight shells \(\|v\|_1 = 0, 1, 2, 3\).
\item
  \textbf{What is strict in the drawing:} binomial-power formula for the number of vectors in each shell \(\binom{3}{w} 2^w\): \texttt{1} center of rest \((0,0,0)\) + \texttt{6} face centers of the cube (vertices of the octahedron, \(\|v\|_1=1\)) + \texttt{12} edge midpoints of the cube (vertices of the cuboctahedron, \(\|v\|_1=2\)) + \texttt{8} corner vertices of the full sign cube \(\{\pm 1\}^3\) (\(\|v\|_1=3\)), totaling \texttt{1 + 6 + 12 + 8 = 27}; exact partition \texttt{(6 + 12 + 8) /\dotbrk{} 2 = 3 + 6 + 4 = 13} of antipodal pairs \(\{v, -v\}\); in the introductory diagrams of \texttt{\S{}I.\dotbrk{}5.\dotbrk{}1}---irreducibility of signed cancellation \(+e_a + (-e_a) = 0 \in \mathbb{Z}[X]\) to Boolean union \(S \cup (X \setminus S) = X \neq \varnothing\), dipole \(e_a - e_b \neq 0\), and \texttt{clamp} truncation.
\item
  \textbf{Convention of the flat page:} in the oblique projection \(X = 2v_1 + v_3, Y = 2v_2 + v_3\), the three-dimensional cube \(T_3\) projects onto the flat integer grid \([-3, 3]^2\), so the layer-by-layer diagram is placed alongside for separate reading of all \texttt{27} nodes.
\item
  \textbf{Prevented error:} confusing the signed ternary alphabet \(\{-1, 0, +1\}\) with three unordered labels, identifying the \texttt{12} points of the shell \(\|v\|_1=2\) (edge midpoints of the cube) with graph edges, or substituting Boolean complementation for the additive inverse \(-v \in \mathbb{Z}[X]\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I05-A} (absence of Boolean additive inverses, dipole \(e_+ - e_-\), failure of \texttt{clamp} associativity, functoriality of \(\mathbb{Z}[T]\), and exhaustive check of the \texttt{27} vectors of \(\{-1,0,+1\}^3\): shells \texttt{{[}1, 6, 12, 8{]}}, ball \texttt{19 = 1 + 18}, \texttt{13} antipodal axes).
\item
  \textbf{Reader's caption:} four concentric shells of the ternary cube \(T_3 = \{-1, 0, +1\}^3\): from the single center of silence through \texttt{6} face centers and \texttt{12} edge midpoints to \texttt{8} corner vertices and \texttt{13} through-going antipodal axes.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}5.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}5.\dotbrk{}2}: Two-Channel Two-Step Cascade --- Boolean Merging \texttt{1 \ensuremath{\lor} 1 = 1} vs.~Signed Cancellation \texttt{Ban-Go})}{Passport GR-I.5.2 (Fig. I.5.2: Two-Channel Two-Step Cascade --- Boolean Merging 1 \ensuremath{\lor} 1 = 1 vs.~Signed Cancellation Ban-Go)}}\label{passport-gr-i.5.2-fig.-i.5.2-two-channel-two-step-cascade-boolean-merging-1-1-1-vs.-signed-cancellation-ban-go}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}5.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}5}).
\item
  \textbf{Object and carrier:} two-stage directed cascade between two channels \(c_1, c_2\) over two ticks (\(t=0 \to t=1 \to t=2\)) in two edge-weight regimes: the Boolean reachability matrix \(B_2 \odot B_1\) over the semiring \((\{0,1\}, \lor, \land)\) and the integer amplitude matrices \(A_2^{(+)} A_1\) vs.~\(A_2^{(-)} A_1 = H_{\mathrm{go}}\) over the ring \((\mathbb{Z}, +, \cdot)\) with sign \(-1\) on the cross edge \(c_2 \to c_1\).
\item
  \textbf{Exact layout projection:} two-panel diagram of the two-step transition trellis from left to right (\texttt{t=0}, \texttt{t=1}, \texttt{t=2}) for constructive addition \texttt{{[}1, 1{]} * {[}1; 1{]} = {[}2{]}} and destructive antiphase cancellation \texttt{{[}1, -1{]} * {[}1; 1{]} = {[}0{]}}.
\item
  \textbf{What is strict in the drawing:} monotonicity of Boolean composition \(s(B_2 \odot B_1) = 1 \lor 1 = 1\) across all \texttt{256} pairs of Boolean \(2\times 2\) matrices and exact destructive cancellation \(s(A_2^{(-)} A_1)_{1,1} = s((+1)\cdot(+1) + (-1)\cdot(+1)) = s(0) = 0\) with \(s(A_2^{(+)}) = s(A_2^{(-)})\), proving the \texttt{Ban-Go} theorem on the non-existence of a Boolean operation \(F\) closing the diagram \(s(A_2 A_1) = F(s(A_2), s(A_1))\).
\item
  \textbf{Convention of the flat page:} equality of arrow lengths of the upper and lower routes on paper reflects the combinatorial tick number (\texttt{2} steps), not geometric path length on the plane.
\item
  \textbf{Prevented error:} attempting to reduce the interference of two signed paths to Boolean reachability logic or to a Markov stochastic matrix with non-negative weights.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I05-B} (verification of monotonicity across all \texttt{256} pairs of Boolean \(2\times 2\) matrices and explicit \texttt{Ban-Go} counterexample over \(\mathbb{Z}\)).
\item
  \textbf{Reader's caption:} birth of destructive interference on a two-channel cascade (\texttt{Ban-Go}): two open branches with the same Boolean shadow add up to a doubled impulse \texttt{+2} when signs coincide and cancel each other into exact zero \texttt{0} when signs are opposite.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}5.\dotbrk{}3} (\texttt{Fig. I.\dotbrk{}5.\dotbrk{}3}: Integer Quarter-Turn \(J_{\mathbb{Z}}\) and 4-Cycle of Phase on the Lattice \(\mathbb{Z}^2\))}{Passport GR-I.5.3 (Fig. I.5.3: Integer Quarter-Turn J\_\{\textbackslash mathbb\{Z\}\} and 4-Cycle of Phase on the Lattice \textbackslash mathbb\{Z\}\^{}2)}}\label{passport-gr-i.5.3-fig.-i.5.3-integer-quarter-turn-j_mathbbz-and-4-cycle-of-phase-on-the-lattice-mathbbz2}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}5.\dotbrk{}3}, Chapter \texttt{I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}6}).
\item
  \textbf{Object and carrier:} two-dimensional integer lattice of two coupled channels \(\mathbb{Z}^2\) with the action of the block quarter-turn operator \(J_{\mathbb{Z}}(u, v) = (-v, u)\), given by the matrix \(\bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\bigr) \in \mathrm{SL}_2(\mathbb{Z})\).
\item
  \textbf{Exact layout projection:} integer coordinate plane \((u, v) \in \mathbb{Z}^2\) with the distinguished closed 4-orbit \((1,0) \xrightarrow{J_{\mathbb{Z}}} (0,1) \xrightarrow{J_{\mathbb{Z}}} (-1,0) \xrightarrow{J_{\mathbb{Z}}} (0,-1) \xrightarrow{J_{\mathbb{Z}}} (1,0)\).
\item
  \textbf{What is strict in the drawing:} absence of roots of the equation \(z^2 = -1\) in the scalar ring \(\mathbb{Z}\) alongside the exact matrix identity \(J_{\mathbb{Z}}^2 = -I_2\) and \(J_{\mathbb{Z}}^4 = I_2\) on the pair of integer channels \(\mathbb{Z}^2\); preservation of the Euclidean quadratic form \(u^2 + v^2\) and unit determinant \(\det J_{\mathbb{Z}} = +1\).
\item
  \textbf{Convention of the flat page:} the main axial orbit of radius \texttt{1} around the origin \((0,0) \in \mathbb{Z}^2\) is shown.
\item
  \textbf{Prevented error:} the notion that the algebraic quarter-turn law \(J^2 = -I\) requires prior introduction of the continuum \(\mathbb{R}\) or the field of complex scalars \(\mathbb{C}\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I05-B} (verification of \(J_{\mathbb{Z}}^2 = -I_2\), \(J_{\mathbb{Z}}^4 = I_2\), and absence of scalar roots \(z^2 = -1\) in \(\mathbb{Z}\)).
\item
  \textbf{Reader's caption:} strict quarter-turn \(J_{\mathbb{Z}}^2 = -I_2\) without imaginary scalars on a pair of integer channels \((u, v) \in \mathbb{Z}^2\): two steps of cross-forwarding with sign reversal send every vector into its opposite.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}5.\dotbrk{}4} (\texttt{Fig. I.\dotbrk{}5.\dotbrk{}4}: Integer Walsh--Hadamard Transform \(H\) and the Checkerboard Sublattice \(\mathcal{L} \subset \mathbb{Z}^2\))}{Passport GR-I.5.4 (Fig. I.5.4: Integer Walsh--Hadamard Transform H and the Checkerboard Sublattice \textbackslash mathcal\{L\} \textbackslash subset \textbackslash mathbb\{Z\}\^{}2)}}\label{passport-gr-i.5.4-fig.-i.5.4-integer-walshhadamard-transform-h-and-the-checkerboard-sublattice-mathcall-subset-mathbbz2}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}5.\dotbrk{}4}, Chapter \texttt{I.\dotbrk{}5} (\texttt{\S{}I.\dotbrk{}5.\dotbrk{}7}).
\item
  \textbf{Object and carrier:} sum-and-difference operator \(H(a, b) = (a + b,\, a - b)\) with matrix \(H = \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & -1 \end{smallmatrix}\bigr)\) (\(H^2 = 2I_2\), \(\det H = -2\)), mapping the integer lattice \(\mathbb{Z}^2\) onto the even checkerboard sublattice of index \texttt{2}, \(\mathcal{L} = \{(s, d) \in \mathbb{Z}^2 : s \equiv d \pmod 2\}\).
\item
  \textbf{Exact layout projection:} two-panel comparison of the initial grid \((a, b) \in \mathbb{Z}^2\) (left) and the grid \((s, d) \in [-2, 2]^2\) (right) with checkerboard separation of even nodes \((s, d) \in \mathcal{L}\) (\texttt{\ensuremath{\bullet}}, \(s \equiv d \pmod 2\)) and odd holes \(\mathbb{Z}^2 \setminus \mathcal{L}\) (\texttt{\ensuremath{\circ}}, \(s \not\equiv d \pmod 2\)).
\item
  \textbf{What is strict in the drawing:} bijectivity of \(H : \mathbb{Z}^2 \xrightarrow{\sim} \mathcal{L}\) (recovery \(a = (s+d)/2, b = (s-d)/2 \in \mathbb{Z}\) on \(\mathcal{L}\)); non-invertibility of the restriction \(H|_{\mathcal{L}} : \mathcal{L} \to \mathcal{L}\) over \(\mathbb{Z}\), since \(H(\mathcal{L}) = 2\mathbb{Z}^2 \subsetneq \mathcal{L}\) and the point \((1, 1) \in \mathcal{L} \setminus H(\mathcal{L})\) has no preimage in \(\mathcal{L}\); rank drop \(\mathrm{rk}_{\mathbb{F}_2}(H \bmod 2) = 1\) over the field \(\mathbb{F}_2\).
\item
  \textbf{Convention of the flat page:} a finite square window \([-2, 2]^2\) of the infinite lattice \(\mathbb{Z}^2\) is depicted.
\item
  \textbf{Prevented error:} illegitimately dividing the integer Hadamard operator by two without taking into account the parity condition \(s \equiv d \pmod 2\) (or without extending the ring \(\mathbb{Z}\) to \(\mathbb{Z}[1/2]\) in Book II), as well as confusing \(H : \mathbb{Z}^2 \xrightarrow{\sim} \mathcal{L}\) with its restriction \(H|_{\mathcal{L}}\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I05-B} (verification of \(H^2 = 2I_2\), image parity on \([-10,10]^2\), witness \((1,1) \in \mathcal{L} \setminus H(\mathcal{L})\), and \(\mathrm{rk}_{\mathbb{F}_2}(H \bmod 2) = 1\)).
\item
  \textbf{Reader's caption:} checkerboard thinning of the plane upon passing to sum and difference \(s = a+b, d = a-b\): over the integers precisely the nodes of equal parity \(\mathcal{L} \subset \mathbb{Z}^2\) are reachable, while a repeated step \(H^2 = 2I_2\) requires invertibility of two.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}6} --- \texttt{06\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}06\_\dotbrk{}GRAPHS\_\dotbrk{}FINITE\_\dotbrk{}FIELDS\_\dotbrk{}AND\_\dotbrk{}STRUCTURES\_\dotbrk{}ON\_\dotbrk{}A\_\dotbrk{}SINGLE\_\dotbrk{}CARRIER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.6 --- 06\_CHAPTER\_I\_06\_GRAPHS\_FINITE\_FIELDS\_AND\_STRUCTURES\_ON\_A\_SINGLE\_CARRIER\_V4\_0\_EN.md}}\label{chapter-i.6-06_chapter_i_06_graphs_finite_fields_and_structures_on_a_single_carrier_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}6.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}6.\dotbrk{}1}: Non-Isomorphic Graphs on the Six-Element Carrier \(A_6\): \texttt{3K\_\dotbrk{}2}, \texttt{2C\_\dotbrk{}3}, Octahedron \(O_6\), and Cycle \(C_6\))}{Passport GR-I.6.1 (Fig. I.6.1: Non-Isomorphic Graphs on the Six-Element Carrier A\_6: 3K\_2, 2C\_3, Octahedron O\_6, and Cycle C\_6)}}\label{passport-gr-i.6.1-fig.-i.6.1-non-isomorphic-graphs-on-the-six-element-carrier-a_6-3k_2-2c_3-octahedron-o_6-and-cycle-c_6}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}6.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}6} (\texttt{\S{}I.\dotbrk{}6.\dotbrk{}1}).
\item
  \textbf{Object and carrier:} one and the same six-element set \(A_6 = \{1, 2, 3, 4, 5, 6\}\) (canonically identified via the bijection \(\Phi_{\mathrm{aff}}\) with the six non-constant balanced questions on \(S_4\)) under the action of distinct symmetric irreflexive adjacency predicates (\(u \neq v\)): the three panels of \texttt{Fig. I.\dotbrk{}6.\dotbrk{}1} depict (a) the antipodal matching \(G_{\mathrm{anti}} = 3K_2\) (\texttt{3} edges \texttt{\{12, 34, 56\}}, \(|\mathrm{Aut}| = 48\), \(\chi = 2\)); (b) two disconnected parity triangles \(G_{\mathrm{par}} = 2C_3 = K_3 \sqcup K_3\) (\texttt{6} edges on \texttt{\{1,3,5\}} and \texttt{\{2,4,6\}}, \(|\mathrm{Aut}| = 72\), \(\chi = 3\)); (c) the octahedron graph \(G_{\mathrm{oct}} = O_6 = \overline{3K_2} = K_{2,2,2}\) (\texttt{12} edges between distinct antipodal pairs, \(|\mathrm{Aut}| = 48\), \(\chi = 3\)), while in the text of \texttt{\S{}I.\dotbrk{}6.\dotbrk{}1} the connected hexagonal cycle \(C_6\) (\texttt{6} edges, \(|\mathrm{Aut}| = 12\), \(\chi = 2\)) is added to them and the 12-vertex line graphs \(L(Q_3)\) (\texttt{24} edges) and \(L(O_6)\) (\texttt{36} edges) are compared.
\item
  \textbf{Exact layout projection:} three panels on the fixed six-point set \texttt{\{1, 2, 3, 4, 5, 6\}}: three vertical pairs for \(3K_2\), two triangular clusters of odd and even vertices for \(2C_3\), and an axial projection of the octahedron \(K_{2,2,2}\) with poles \texttt{5, 6} and equatorial cycle \texttt{1 --- 3 --- 2 --- 4} for \(O_6\).
\item
  \textbf{What is strict in the drawing:} invariance of the vertex set \(V = A_6\); exact edge complementarity \(E(3K_2) \sqcup E(O_6) = \binom{A_6}{2}\) (\texttt{3 + 12 = 15}); pairwise non-isomorphism of all graphs (\texttt{3K\_\dotbrk{}2, O\_\dotbrk{}6, C\_\dotbrk{}6, 2C\_\dotbrk{}3}) by invariants of edge count, connectivity, spectrum, and chromatic number (\texttt{\textbackslash{}chi = 2, 3, 2, 3}).
\item
  \textbf{Convention of the flat page:} in panel (c), the octahedron \(O_6\) is drawn in planar projection with crossings of internal spokes that are \textbf{not} vertices of the graph.
\item
  \textbf{Prevented error:} attributing ``octahedral geometry'' or ``cyclicity'' to the six-element set itself without exhibiting an explicit adjacency predicate \(R \subseteq \binom{A_6}{2}\), as well as confusing graphs with the same number of vertices and edges (\(C_6\) and \(2C_3\) on \texttt{6} vertices with \texttt{6} edges, or \(L(Q_3)\) and \(M(O_6)\) on \texttt{12} vertices with \texttt{24} edges).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I06-A} (verification of graphs on \(A_6\), bijection \(\Phi_{\mathrm{aff}}\), automorphism group orders \texttt{48, 48, 12, 72}, and non-isomorphism of \(L(Q_3)\) \texttt{24} edges vs.~\(L(O_6)\) \texttt{36} edges).
\item
  \textbf{Reader's caption:} one and the same six-point carrier \(A_6\) under different adjacency questions: three isolated antipodal pairs \(3K_2\), a pair of disconnected parity triangles \(2C_3\), and the connected octahedron \(O_6 = \overline{3K_2}\).
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}6.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}6.\dotbrk{}2}: Fano Projective Plane \(\mathrm{PG}(2,2)\) and Its Bipartite Heawood Incidence Graph)}{Passport GR-I.6.2 (Fig. I.6.2: Fano Projective Plane \textbackslash mathrm\{PG\}(2,2) and Its Bipartite Heawood Incidence Graph)}}\label{passport-gr-i.6.2-fig.-i.6.2-fano-projective-plane-mathrmpg22-and-its-bipartite-heawood-incidence-graph}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}6.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}6} (\texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}).
\item
  \textbf{Object and carrier:} on the left---the Fano projective plane \(\mathrm{PG}(2,2) = (\mathbb{F}_2^3 \setminus \{0\}, \mathcal{L}_7)\) of \texttt{7} points and \texttt{7} three-point lines with collinearity condition \(u \oplus v \oplus w = 0\); on the right---its bipartite Levi incidence graph (the Heawood graph \(H_{14}\): \texttt{7 + 7 = 14} vertices, \texttt{21} edges, degree \texttt{3}, girth \texttt{6}, \(|\mathrm{Aut}(\mathrm{PG}(2,2))| = |\mathrm{GL}_3(2)| = 168\), \(|\mathrm{Aut}(H_{14})| = 336\)).
\item
  \textbf{Exact layout projection:} on the left---the classic equilateral triangle with three medians and the inscribed circle of the seventh line; on the right---the bipartite unfolding ``points \(P_1..P_7\) vs.~lines \(\ell_1..\ell_7\)'' (\texttt{21} incidence edges).
\item
  \textbf{What is strict in the drawing:} every block \(\ell \in \mathcal{L}_7\) contains exactly \texttt{3} points, through every point pass exactly \texttt{3} lines, any two distinct points lie on a unique line, and any two lines intersect in a unique point; the incidence matrix \(\delta_7 \in \{0,1\}^{7\times 7}\) satisfies \(\delta_7 \delta_7^\top = 2I_7 + J_7\) over \(\mathbb{Z}\) (\(|\det_{\mathbb{Z}} \delta_7| = 24\)) and has rank \texttt{4} over \(\mathbb{F}_2\) (the kernel \(W = \ker\delta_7\) of dimension \texttt{3} forms the \texttt{{[}7,3,4{]}\_\dotbrk{}2} simplex code, the image \(C = \mathrm{im}\,\delta_7\) of dimension \texttt{4} forms the \texttt{{[}7,4,3{]}\_\dotbrk{}2} Hamming code, and the surjection \(\delta_4 = j^{-1} \circ \delta_7 : \mathbb{F}_2^7 \twoheadrightarrow \mathbb{F}_2^4\) admits exactly \(|\mathrm{Hom}_{\mathbb{F}_2}(\mathbb{F}_2^4, W)| = 2^{4\cdot 3} = 4096\) linear right inverse sections \(s : \mathbb{F}_2^4 \to \mathbb{F}_2^7\) with \(\delta_4 \circ s = \mathrm{id}_{\mathbb{F}_2^4}\)).
\item
  \textbf{Convention of the flat page:} by the Sylvester--Gallai theorem, the Fano configuration cannot be embedded in the real Euclidean plane \(\mathbb{R}^2\) by seven straight-line segments without extraneous crossings, so one of the seven equally rightful projective lines is depicted by an inscribed circle.
\item
  \textbf{Prevented error:} perceiving the ``circular'' Fano line as a special curved object differing from the six straight segments (the group \(\mathrm{GL}_3(2)\) acts transitively on all seven lines), expecting non-singularity of the matrix \(\delta_7\) over \(\mathbb{F}_2\) by analogy with \(\mathbb{Q}\), and confusing the surjection \(\delta_4 : \mathbb{F}_2^7 \twoheadrightarrow \mathbb{F}_2^4\) (\texttt{4096} sections) with the syndrome operator \(\nu_W = J_7 \oplus \delta_7\) of rank \texttt{3}.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I06-B} (Fano book in \(\mathrm{PG}(3,2)\), rank \texttt{4} over \(\mathbb{F}_2\), \(|\det_{\mathbb{Z}} \delta_7| = 24\), \texttt{24} perfect matchings of the Heawood graph, exact sequence \(\nu_W \circ \delta_7 = 0\), and explicit construction of all \texttt{4096} right inverse sections \(\delta_4 \circ s = I_4\)).
\item
  \textbf{Reader's caption:} the minimal finite projective plane \(\mathrm{PG}(2,2)\) of seven non-zero vectors of \(\mathbb{F}_2^3\) and seven lines \(u \oplus v \oplus w = 0\) (left) and its exact bipartite unfolding without curved lines---the Heawood graph \(H_{14}\) (right).
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}6.\dotbrk{}3} (\texttt{Fig. I.\dotbrk{}6.\dotbrk{}3}: Petersen Graph \(KG(5,2)\) and Its Two-Sheeted Bipartite Desargues Cover \(\Gamma_{\mathrm{Des}}\))}{Passport GR-I.6.3 (Fig. I.6.3: Petersen Graph KG(5,2) and Its Two-Sheeted Bipartite Desargues Cover \textbackslash Gamma\_\{\textbackslash mathrm\{Des\}\})}}\label{passport-gr-i.6.3-fig.-i.6.3-petersen-graph-kg52-and-its-two-sheeted-bipartite-desargues-cover-gamma_mathrmdes}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}6.\dotbrk{}3}, Chapter \texttt{I.\dotbrk{}6} (\texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}).
\item
  \textbf{Object and carrier:} Kneser graph \(KG(5,2)\) (\texttt{10} vertices---all \texttt{2}-subsets of \(\{1,2,3,4,5\}\), \texttt{15} edges by the disjointness condition \(A \cap B = \varnothing\), regular of degree \texttt{3}, girth \texttt{5}, diameter \texttt{2}, \(\chi = 3\)), isomorphic to the orthogonality graph on the \texttt{10} non-singular points \(V_{10} = \{x \in \mathbb{F}_2^4 \setminus \{0\} : q_-(x) = 1\}\) of an elliptic quadric in the symplectic space \(W(3,2)\) minus a five-point ovoid \(O_5\), and its two-sheeted bipartite cover---the Desargues graph \(\Gamma_{\mathrm{Des}} = KG(5,2) \times K_2\) (direct categorical product in \(\mathbf{Grph}\) with an edge \(K_2\): \texttt{20} vertices, \texttt{30} edges, girth \texttt{6}, \(\chi = 2\)).
\item
  \textbf{Exact layout projection:} concentric layout with \(D_5\) symmetry: outer regular pentagon \texttt{\{12, 34, 15, 23, 45\}}, inner vertices \texttt{\{35, 25, 24, 14, 13\}} (connected by five radial spokes \texttt{12---35, 34---25, 15---24, 23---14, 45---13} to the outer cycle and forming an inner five-pointed star \texttt{35---14---25---13---24---35} of step \texttt{2}), and diagram of splitting each vertex \(v \in KG(5,2)\) into a pair of sheets \((v, 0), (v, 1) \in \Gamma_{\mathrm{Des}} = KG(5,2) \times K_2\).
\item
  \textbf{What is strict in the drawing:} strongly regular matrix identity \(A_{\mathrm{P}}^2 + A_{\mathrm{P}} - 2I_{10} = J_{10}\) (spectrum \(3^1, 1^5, (-2)^4\), projector of rank \texttt{5}); non-planarity and absence of a Hamiltonian cycle in \(KG(5,2)\); absence of a section homomorphism \(KG(5,2) \to \Gamma_{\mathrm{Des}}\) (\(\chi(KG(5,2))=3 > 2 = \chi(\Gamma_{\mathrm{Des}})\)); failure of natural role quotient descent \(KG(5,2) \not\to O_6\) when gluing two elements of the five-element list (the pair \texttt{\{4,5\}} degenerates into a singleton, while adjacent pairs \texttt{\{1,3\}} and \texttt{\{2,5\}} map to antipodal non-adjacent vertices of \(O_6\)) alongside the existence of an abstract 3-chromatic homomorphism \(KG(5,2) \to K_3 \hookrightarrow O_6\).
\item
  \textbf{Convention of the flat page:} separating the \texttt{10} vertices into an ``outer pentagon'' and an ``inner star'' is a choice of subgroup \(D_5 \subset S_5\) for the planar drawing; in the full automorphism group \(S_5\) of order \texttt{120}, all \texttt{10} vertices and all \texttt{15} edges are equivalent, and crossings of star rays at the center are \textbf{not} vertices.
\item
  \textbf{Prevented error:} falsely inferring from the existence of the local covering \(\pi_{\mathrm{Des}} : \Gamma_{\mathrm{Des}} \twoheadrightarrow KG(5,2)\) the existence of a global section \(KG(5,2) \hookrightarrow \Gamma_{\mathrm{Des}}\), writing the direct product \(KG(5,2) \times K_2\) as a fibered seam \(\times_{K_2}\) without maps to a base, and naively attempting to ``glue two vertices of the five-element list'' believing that the disjoint-pair graph will automatically pass into the octahedron \(O_6\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I06-B} (\(KG(5,2)\) on \(V_{10} = W(3,2) \setminus O_5\), \(A_{\mathrm{P}}^2 + A_{\mathrm{P}} - 2I_{10} = J_{10}\), Desargues cover \(KG(5,2) \times K_2\) of \texttt{20} vertices and \texttt{30} edges, failure of natural gluing \texttt{KG(5,2) !-\textgreater{} O\_\dotbrk{}6} vs.~3-coloring \texttt{KG(5,2) -\textgreater{} K\_\dotbrk{}3 -\textgreater{} O\_\dotbrk{}6}).
\item
  \textbf{Reader's caption:} the Petersen graph \(KG(5,2)\) as the graph of disjoint pairs of five elements (left) and its two-sheeted bipartite Desargues unfolding \(\Gamma_{\mathrm{Des}} = KG(5,2) \times K_2\) (right), separating odd pentagonal cycles across two sign sheets.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}7} --- \texttt{07\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}07\_\dotbrk{}ADDITION\_\dotbrk{}AND\_\dotbrk{}MULTIPLICATION\_\dotbrk{}ADDITIVE\_\dotbrk{}AND\_\dotbrk{}DIVISOR\_\dotbrk{}QUESTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.7 --- 07\_CHAPTER\_I\_07\_ADDITION\_AND\_MULTIPLICATION\_ADDITIVE\_AND\_DIVISOR\_QUESTIONS\_V4\_0\_EN.md}}\label{chapter-i.7-07_chapter_i_07_addition_and_multiplication_additive_and_divisor_questions_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}7.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}7.\dotbrk{}1}: Four Numbers \(\{1, 2, 3, 6\}\) Under Additive and Divisor Questions)}{Passport GR-I.7.1 (Fig. I.7.1: Four Numbers \textbackslash\{1, 2, 3, 6\textbackslash\} Under Additive and Divisor Questions)}}\label{passport-gr-i.7.1-fig.-i.7.1-four-numbers-1-2-3-6-under-additive-and-divisor-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}7.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}7} (\texttt{\S{}I.\dotbrk{}7.\dotbrk{}1}).
\item
  \textbf{Object and carrier:} four-element numerical carrier \(V = \{1, 2, 3, 6\}\) under two binary adjacency questions: (a) additive step \(|u - v| = 1\) (graph \(G_{\mathrm{add}} \cong P_3 \sqcup K_1\), \texttt{2} edges, \texttt{2} connected components); (b) immediate Hasse divisor covering \(u \prec_{\mathrm{div}} v \iff u \mid v\) and \(v/u\) is prime (graph \(G_{\mathrm{div}} \cong C_4 = Q_2\), \texttt{4} edges, connected 2-regular square).
\item
  \textbf{Exact layout projection:} two-panel comparison on the fixed label set \texttt{\{1, 2, 3, 6\}}: on the left, the linear additive scale with a gap between \texttt{3} and \texttt{6}; on the right, the two-dimensional Hasse lattice along the prime-power axes \(2^a 3^b\) (\(a, b \in \{0, 1\}\)).
\item
  \textbf{What is strict in the drawing:} non-isomorphism \(G_{\mathrm{add}} \not\cong G_{\mathrm{div}}\) on one and the same set of numbers (\texttt{2} edges vs.~\texttt{4}, isolated vertex \texttt{6} vs.~degree \texttt{2} at all vertices); isomorphism of the lattice \(D(6)\) to the Boolean square \(\mathcal{P}(\{2, 3\}) \cong Q_2\).
\item
  \textbf{Convention of the flat page:} equal distances between nodes in the right panel reflect elementary prime steps (\(\times 2\) and \(\times 3\)), not differences on the number line (\(6 - 3 = 3 \neq 2 - 1 = 1\)).
\item
  \textbf{Prevented error:} perceiving ``proximity of natural numbers'' as a single intrinsic property of the number itself apart from the chosen comparison operation (\(+1\) vs.~\(\times p\)).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I07-A} (verification of edge counts, degrees, and connected components of \(G_{\mathrm{add}}\) and \(G_{\mathrm{div}}\) on \(\{1, 2, 3, 6\}\)).
\item
  \textbf{Reader's caption:} change of the connectivity graph on the four numbers \(\{1, 2, 3, 6\}\): a disconnected chain with an isolated six in the additive window and a closed square \(Q_2\) in the divisor window.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}7.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}7.\dotbrk{}2}: Boolean Divisor Lattice \(D(30) \cong Q_3\) vs.~Non-Boolean Lattices \(D(12)\) and \(D(45)\))}{Passport GR-I.7.2 (Fig. I.7.2: Boolean Divisor Lattice D(30) \textbackslash cong Q\_3 vs.~Non-Boolean Lattices D(12) and D(45))}}\label{passport-gr-i.7.2-fig.-i.7.2-boolean-divisor-lattice-d30-cong-q_3-vs.-non-boolean-lattices-d12-and-d45}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}7.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}7} (\texttt{\S{}I.\dotbrk{}7.\dotbrk{}2}).
\item
  \textbf{Object and carrier:} Hasse diagrams of three divisor lattices with operations \((\gcd, \operatorname{lcm})\) and complementary divisor involution \(\nu_N(d) = N/d\): (a) squarefree number \(N = 30 = 2 \cdot 3 \cdot 5\) (\texttt{8} divisors, cube \(Q_3\)); (b) number with a squared primary floor \(N = 12 = 2^2 \cdot 3\) (\texttt{6} divisors, grid \(\{0,1,2\} \times \{0,1\}\)); (c) odd squareful number \(N = 45 = 3^2 \cdot 5\) (\texttt{6} divisors, grid \(\{0,1,2\} \times \{0,1\}\)).
\item
  \textbf{Exact layout projection:} Hasse diagrams graded from bottom to top by the sum of prime exponents \(\Omega(d)\) (from \texttt{1} on the bottom floor to \(N\) on the top floor).
\item
  \textbf{What is strict in the drawing:} equivalence of Booleanness of the lattice \(D(N)\) to squarefreeness of the number \(N\) (\(\mu(N) \neq 0\)): in \(D(30)\), for every \(d \mid 30\) one has \(\gcd(d, 30/d) = 1\) and \(\operatorname{lcm}(d, 30/d) = 30\), whereas in \(D(12)\) on the middle floor \(d = 2\) we have \(\nu_{12}(2) = 6\), \(\gcd(2, 6) = 2 \neq 1\), \(\operatorname{lcm}(2, 6) = 6 \neq 12\), and in \(D(45)\) on the floor \(d = 3\) we have \(\nu_{45}(3) = 15\), \(\gcd(3, 15) = 3 \neq 1\), \(\operatorname{lcm}(3, 15) = 15 \neq 45\) (the elements \texttt{2} in \(D(12)\) and \texttt{3} in \(D(45)\) have no lattice complement at all).
\item
  \textbf{Convention of the flat page:} in the planar projection of the cube \(D(30)\), edges of different prime directions (\(\times 2, \times 3, \times 5\)) have different slopes on the page, even though in the Boolean algebra \(\mathcal{P}(\{2,3,5\})\) all three atoms are symmetric.
\item
  \textbf{Prevented error:} mechanically transferring the Boolean complement law \(\gcd(d, N/d) = 1\) from squarefree moduli to arbitrary numbers containing prime squares \(p^2 \mid N\).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I07-A} (complete verification of complements in \(D(6), D(30)\) and absence of complements for middle floors in \(D(12), D(45)\) across all \(N \le 200\)).
\item
  \textbf{Reader's caption:} geometric difference between the squarefree number \(30\) (the cube \(Q_3\), where the pair \((d, 30/d)\) is always coprime) and the numbers \(12\) and \(45\) with an intermediate squared floor that destroys Boolean complementation.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}8} --- \texttt{08\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}08\_\dotbrk{}FINITE\_\dotbrk{}WINDOWS\_\dotbrk{}ORACLE\_\dotbrk{}FREE\_\dotbrk{}CONTRACT\_\dotbrk{}AND\_\dotbrk{}HANKEL\_\dotbrk{}MATRICES\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.8 --- 08\_CHAPTER\_I\_08\_FINITE\_WINDOWS\_ORACLE\_FREE\_CONTRACT\_AND\_HANKEL\_MATRICES\_V4\_0\_EN.md}}\label{chapter-i.8-08_chapter_i_08_finite_windows_oracle_free_contract_and_hankel_matrices_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}8.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}8.\dotbrk{}1}: Hidden Torus \(\mathbb{Z}/p\mathbb{Z} \times \mathbb{Z}/q\mathbb{Z}\) and the Oracle-Free Contract on \(N = 77\))}{Passport GR-I.8.1 (Fig. I.8.1: Hidden Torus \textbackslash mathbb\{Z\}/p\textbackslash mathbb\{Z\} \textbackslash times \textbackslash mathbb\{Z\}/q\textbackslash mathbb\{Z\} and the Oracle-Free Contract on N = 77)}}\label{passport-gr-i.8.1-fig.-i.8.1-hidden-torus-mathbbzpmathbbz-times-mathbbzqmathbbz-and-the-oracle-free-contract-on-n-77}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}8.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}8} (\texttt{\S{}I.\dotbrk{}8.\dotbrk{}2}).
\item
  \textbf{Object and carrier:} residue ring \(\mathbb{Z}/77\mathbb{Z}\) of cardinality \texttt{77} for the semiprime modulus \(N = 77 = 7 \cdot 11\) under the canonical CRT isomorphism \(\Phi : \mathbb{Z}/77\mathbb{Z} \xrightarrow{\sim} \mathbb{Z}/7\mathbb{Z} \times \mathbb{Z}/11\mathbb{Z}\) in two access regimes: the hidden two-dimensional \texttt{7 \ensuremath{\times} 11} grid (inaccessible to direct reading without knowing \(p, q\)) and the open oracle-free Euclidean probe \(g(r) = \gcd(77, r)\).
\item
  \textbf{Exact layout projection:} on the left---the \texttt{7 \ensuremath{\times} 11} table of remainders \((r \bmod 7, r \bmod 11)\) with the highlighted cross of the two zero coordinate axes \(r \equiv 0 \pmod 7\) and \(r \equiv 0 \pmod{11}\); on the right---the three open value classes of the open probe \(g(r) \in \{1, 7, 11, 77\}\).
\item
  \textbf{What is strict in the drawing:} exact partition \texttt{77 = 1 + 6 + 10 + 60}: the origin \((0,0)\) yields the trivial answer \(\gcd(77, 0) = 77\) (\texttt{1} point), the \texttt{60} invertible elements \((\mathbb{Z}/77\mathbb{Z})^\times\) outside both axes yield the silent answer \(\gcd(77, r) = 1\) (\(\varphi(77) = 6 \cdot 10 = 60\)), and exactly \texttt{6 + 10 = 16} non-zero axial points uncover the non-trivial prime divisors \texttt{7} (\texttt{10} points of the axis \(r \equiv 0 \pmod 7, r \not\equiv 0 \pmod{11}\)) and \texttt{11} (\texttt{6} points of the axis \(r \equiv 0 \pmod{11}, r \not\equiv 0 \pmod 7\)).
\item
  \textbf{Convention of the flat page:} in the left panel, the hidden torus is already unfolded into a neat rectangular grid along the axes \(7\) and \(11\) for the reader's eye, whereas in the actual input to an algorithm all \texttt{77} remainders are interleaved on the one-dimensional ring \(0, 1, \dots, 76\) without row and column labels.
\item
  \textbf{Prevented error:} the methodological self-deception of ``peeking at the answer'' (\texttt{oracle leak}), when in evaluating or designing a divisor-search procedure on a composite modulus one imperceptibly substitutes the operation \(r \bmod p\) or a ready-made coordinate on the hidden torus into a computation step before the open probe \(\gcd(N, r)\) has hit one of the two axes.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I08-A} (verification of CRT bijection on \(N=45\), failure on \((4,6)\), exact decomposition \texttt{1 + 16 + 60 = 77} on \(N=77\), and oracle-free contract).
\item
  \textbf{Reader's caption:} geometric anatomy of oracle-free observation of the composite modulus \(N = 77\): \texttt{60} interior points of the torus return one under Euclid's probe, and only hitting the \texttt{16} non-zero points of the hidden axial cross legitimately exhibits a divisor.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}8.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}8.\dotbrk{}2}: Hankel Matrix \(H(a)_{i,j} = a_{i+j}\) as a Table of Shifts of a Single Stream of Observations)}{Passport GR-I.8.2 (Fig. I.8.2: Hankel Matrix H(a)\_\{i,j\} = a\_\{i+j\} as a Table of Shifts of a Single Stream of Observations)}}\label{passport-gr-i.8.2-fig.-i.8.2-hankel-matrix-ha_ij-a_ij-as-a-table-of-shifts-of-a-single-stream-of-observations}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}8.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}8} (\texttt{\S{}I.\dotbrk{}8.\dotbrk{}4}).
\item
  \textbf{Object and carrier:} infinite (and its finite leading slices \(H_m(a)\) of size \(m \times m\)) Hankel matrix of a sequence \(a = (a_0, a_1, a_2, \dots)\) over a field \(K\), whose rows are successive shifts \(S^i a = (a_i, a_{i+1}, a_{i+2}, \dots)\), while all entries on each antidiagonal \(i + j = s\) equal one and the same measurement \(a_s\).
\item
  \textbf{Exact layout projection:} square \(4 \times 4\) window of entries \((a_{i+j})_{0 \le i,j \le 3}\) with explicit labeling of rows as shift states \(S^0 a, S^1 a, S^2 a, S^3 a\) and columns as future delay questions \(q_0, q_1, q_2, q_3\).
\item
  \textbf{What is strict in the drawing:} exact coincidence of the row space of \(H(a)\) with the cyclic \(S\)-submodule \(\mathrm{span}_K\{S^i a : i \ge 0\}\) (the linear counterpart of Nerode's theorem from \texttt{Chapter I.\dotbrk{}3}); Kronecker's theorem \(\mathrm{rk}_K H(a) = \max(\deg Q,\, \deg P + 1)\) for an irreducible rational function \(\sum_{n\ge 0} a_n t^n = P(t)/Q(t)\) with \(Q(0)=1\) (including the \(+1\) correction for the initial transient impulse \((0, 1, 0, 0, \dots)\), for which \(P(t)=t, Q(t)=1\) and \(\mathrm{rk}\,H = 2 \neq \deg Q = 0\)).
\item
  \textbf{Convention of the flat page:} the finite top-left \(4 \times 4\) corner of the infinite table is depicted; equality of the rank of a finite window to the rank of the entire infinite matrix is reached only after passing all transient delays and any accidental vanishings of intermediate minors modulo \(p\).
\item
  \textbf{Prevented error:} two subtle miscalculations---(a) forgetting the contribution of the numerator degree \(\deg P + 1\) in the presence of an initial transient segment, and (b) stopping rank computation at the first vanishing leading minor \(\Delta_k \equiv 0 \pmod p\) (such as \(\Delta_2 = 14 \equiv 0 \pmod 7\) for \(s_n = 1^n + 2^n + 4^n\), even though the true rank over \(\mathbb{F}_7\) equals \texttt{3} because \(\Delta_3 = 36 \equiv 1 \pmod 7\)).
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I08-B} (rank \texttt{2} of the transient impulse \((0,1,0,\dots)\), rank \texttt{2} of the Fibonacci series, minors \texttt{{[}3, 14, 36, 0{]}}, and modular ranks \texttt{{[}1, 2, 3, 3{]}} over \(\mathbb{F}_2, \mathbb{F}_3, \mathbb{F}_5, \mathbb{F}_7\) for \(1^n + 2^n + 4^n\)).
\item
  \textbf{Reader's caption:} the Hankel matrix as the meeting of past shifts and future delay windows: the number of linearly independent rows in it exactly measures the dimension of the hidden linear memory of the stream.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Chapter \texttt{I.\dotbrk{}9} --- \texttt{09\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}09\_\dotbrk{}PAIRWISE\_\dotbrk{}COMPATIBILITY\_\dotbrk{}GLUING\_\dotbrk{}OBSTRUCTION\_\dotbrk{}AND\_\dotbrk{}SYNTHESIS\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}}{Chapter I.9 --- 09\_CHAPTER\_I\_09\_PAIRWISE\_COMPATIBILITY\_GLUING\_OBSTRUCTION\_AND\_SYNTHESIS\_BOOK\_I\_V4\_0\_EN.md}}\label{chapter-i.9-09_chapter_i_09_pairwise_compatibility_gluing_obstruction_and_synthesis_book_i_v4_0_en.md}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}9.\dotbrk{}1} (\texttt{Fig. I.\dotbrk{}9.\dotbrk{}1}: Two Polar Failures of Naive Reduction of the Whole to Pairs on the Cube \(\mathbb{F}_2^3\))}{Passport GR-I.9.1 (Fig. I.9.1: Two Polar Failures of Naive Reduction of the Whole to Pairs on the Cube \textbackslash mathbb\{F\}\_2\^{}3)}}\label{passport-gr-i.9.1-fig.-i.9.1-two-polar-failures-of-naive-reduction-of-the-whole-to-pairs-on-the-cube-mathbbf_23}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}9.\dotbrk{}1}, Chapter \texttt{I.\dotbrk{}9} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}1}).
\item
  \textbf{Object and carrier:} on the left---the hollow triangle of three pairwise windows \(E_{12} = \{x_1 = x_2\}\), \(E_{23} = \{x_2 = x_3\}\), \(E_{31} = \{x_3 \neq x_1\}\) over three binary variables \((x_1, x_2, x_3) \in \mathbb{F}_2^3\); on the right---the four-element even subgroup \(E_{\mathrm{even}} = \{(x_1,x_2,x_3) \in \mathbb{F}_2^3 : x_1 \oplus x_2 \oplus x_3 = 0\}\) compared with the full cube \(\mathbb{F}_2^3\) (\texttt{8} points).
\item
  \textbf{Exact layout projection:} on the left---triangle of three two-dimensional windows with one-dimensional seams \(X_1, X_2, X_3\) at the vertices; on the right---projection of the cube \(\mathbb{F}_2^3\) onto the three coordinate faces \(\mathbb{F}_2^2\).
\item
  \textbf{What is strict in the drawing:} on the left---surjectivity and pairwise agreement of all three projections on shared variables alongside an empty global intersection \(E_{12} \cap E_{23} \cap E_{31} = \varnothing\) (sum of differences around the cycle \(0 \oplus 0 \oplus 1 = 1 \neq 0\)); on the right---complete coincidence of all three two-dimensional projections \(\pi_{ij}(E_{\mathrm{even}}) = \mathbb{F}_2^2 = \pi_{ij}(\mathbb{F}_2^3)\) and all one-dimensional frequencies alongside strict inequality of the global sets \(|E_{\mathrm{even}}| = 4 < 8 = |\mathbb{F}_2^3|\).
\item
  \textbf{Convention of the flat page:} in the right panel, the four vertices of \(E_{\mathrm{even}}\) form a regular tetrahedron of Hamming distance \texttt{2} inscribed in the cube, which in planar projection appears as an overlapping cross.
\item
  \textbf{Prevented error:} both poles of the reductionist illusion---the belief that pairwise consistent two-dimensional tables must glue into at least one global state, and the belief that if a global state exists, the collection of all pairwise projections uniquely determines the three-body constraint.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I09-A} (verification of emptiness of the intersection of the hollow triangle and complete coincidence of all \texttt{3} two-dimensional projections of \(E_{\mathrm{even}}\) and \(\mathbb{F}_2^3\)).
\item
  \textbf{Reader's caption:} double blow against reducing a system to pairs on the eight vertices of \(\mathbb{F}_2^3\): on the left, pairwise compatible windows have no common state at all; on the right, the global three-body constraint \(x_1 \oplus x_2 \oplus x_3 = 0\) is completely invisible in every pairwise window.
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}9.\dotbrk{}2} (\texttt{Fig. I.\dotbrk{}9.\dotbrk{}2}: Checkerboard Octahedron of the Nerve \(\mathcal{N}\) of the Six Slices of the Four-State Scene \(S_4\))}{Passport GR-I.9.2 (Fig. I.9.2: Checkerboard Octahedron of the Nerve \textbackslash mathcal\{N\} of the Six Slices of the Four-State Scene S\_4)}}\label{passport-gr-i.9.2-fig.-i.9.2-checkerboard-octahedron-of-the-nerve-mathcaln-of-the-six-slices-of-the-four-state-scene-s_4}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}9.\dotbrk{}2}, Chapter \texttt{I.\dotbrk{}9} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}3}).
\item
  \textbf{Object and carrier:} nerve of the cover of the four-state cell \(S_4\) by the six two-element regime slices (\(2\) horizontals \(H_0, H_1\), \(2\) verticals \(V_0, V_1\), \(2\) diagonals \(D_0, D_1\)): \texttt{6} vertices, \texttt{12} edges of single-point intersections (skeleton of the octahedron \(O_6\)), and coloring of the \texttt{8} triangular faces of the octahedron into \texttt{4} \textbf{filled} simplicial faces (triples of slices meeting in a single point \(s \in S_4\)) and \texttt{4} \textbf{hollow} holes (triples of slices with pairwise intersections but empty triple intersection \(U_i \cap U_j \cap U_k = \varnothing\), corresponding to the odd defect \(\kappa = 1\) from Chapter \texttt{I.\dotbrk{}2}).
\item
  \textbf{Exact layout projection:} Schlegel diagram of the octahedron (outer triangle of one face and inverted inner triangle of the antipodal face with six connecting edges), colored in a checkerboard alternation of \texttt{4} shaded and \texttt{4} empty triangles.
\item
  \textbf{What is strict in the drawing:} exact ranks of the coboundary operators over \(\mathbb{F}_2\) on the two-dimensional simplicial complex \(\mathcal{N}\) (\texttt{6} vertices, \texttt{12} edges, \texttt{4} filled 2-simplices): \(\mathrm{rk}_{\mathbb{F}_2}\,\delta_0 = 5\), \(\dim_{\mathbb{F}_2}\ker\delta_1 = 12 - 4 = 8\), whence \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 8 - 5 = 3\) (\texttt{8} cohomology classes, exactly \texttt{4} hollow triangles minus one global boundary-sum relation); none of the \(2^6 = 64\) vertex gauges annihilates a cocycle with a non-zero class in \(H^1\).
\item
  \textbf{Convention of the flat page:} the outer unbounded region around the Schlegel triangle does not depict the eighth triangle as compactly as the inner seven, even though in the symmetry group of the tetrahedral coloring all \texttt{4} filled and all \texttt{4} hollow faces are equivalent.
\item
  \textbf{Prevented error:} identifying the nerve of the six slices of \(S_4\) with the full two-dimensional spherical octahedron of \texttt{8} sealed faces (which has \(H^1 = 0\)), which would erase the very cohomological space \(\dim H^1 = 3\) of regime holonomies from \texttt{Chapter I.\dotbrk{}2}.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I09-A} (\texttt{6} vertices, \texttt{12} edges, \texttt{4} filled + \texttt{4} hollow triangles, \(\mathrm{rk}\,\delta_0 = 5\), \(\mathrm{rk}\,\delta_1 = 4\), \(\dim H^1 = 3\), and exhaustive check of all \texttt{64} gauges).
\item
  \textbf{Reader's caption:} return of the through-going cell \(S_4\) at the finale of Book I: its six two-element slices form a checkerboard octahedron with four sealed vertices of \(S_4\) and four unfilled triangular holonomy windows generating the three-dimensional obstruction group \(H^1(\mathcal{N}; \mathbb{F}_2) \cong \mathbb{F}_2^3\).
\end{enumerate}

\paragraph{\texorpdfstring{Passport \texttt{GR-I.\dotbrk{}9.\dotbrk{}3} (\texttt{Fig. I.\dotbrk{}9.\dotbrk{}3}: Hollow Tetrahedron \(\partial\Delta_4\) as the Minimal Carrier of the Obstruction \(H^2(\partial\Delta_4; \mathbb{F}_2) \cong \mathbb{F}_2\))}{Passport GR-I.9.3 (Fig. I.9.3: Hollow Tetrahedron \textbackslash partial\textbackslash Delta\_4 as the Minimal Carrier of the Obstruction H\^{}2(\textbackslash partial\textbackslash Delta\_4; \textbackslash mathbb\{F\}\_2) \textbackslash cong \textbackslash mathbb\{F\}\_2)}}\label{passport-gr-i.9.3-fig.-i.9.3-hollow-tetrahedron-partialdelta_4-as-the-minimal-carrier-of-the-obstruction-h2partialdelta_4-mathbbf_2-cong-mathbbf_2}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Identifier and chapter:} \texttt{Fig. I.\dotbrk{}9.\dotbrk{}3}, Chapter \texttt{I.\dotbrk{}9} (\texttt{\S{}I.\dotbrk{}9.\dotbrk{}5}).
\item
  \textbf{Object and carrier:} boundary of the three-dimensional simplex \(\partial\Delta_4\) on \texttt{4} vertices \texttt{\{1, 2, 3, 4\}}, containing all \texttt{6} edges and all \texttt{4} two-dimensional triangular faces \texttt{\{123\}, \{124\}, \{134\}, \{234\}}, but \textbf{not} containing the interior of the 3-simplex \texttt{\{1234\}}, with a two-dimensional cochain \(w \in C^2(\partial\Delta_4; \mathbb{F}_2)\) taking values \((0, 0, 0, 1)\) on the four faces.
\item
  \textbf{Exact layout projection:} perspective projection of the tetrahedron with top vertex \texttt{(1)}, bottom triangular base \texttt{(2)---(4)---(3)}, and spokes from \texttt{(1)} to \texttt{(2), (3), (4)}, paired with an explicit list of the four faces \texttt{\{123\} (w=0), \{124\} (w=0), \{134\} (w=0), \{234\} (w=1)} and the coboundary equation \(\sum_{f} (\delta_1 \eta)(f) = 2\sum_e \eta(e) \equiv 0 \pmod 2\).
\item
  \textbf{What is strict in the drawing:} the identity \(H^1(\partial\Delta_4; \mathbb{F}_2) = 0\) (every one-dimensional cocycle on the edges is trivial because all \texttt{4} triangles are sealed) alongside the non-triviality of the second cohomology group \(H^2(\partial\Delta_4; \mathbb{F}_2) \cong \mathbb{F}_2\): the system \(\delta_1 \eta = w\) of \texttt{4} linear equations in \texttt{6} edge variables over \(\mathbb{F}_2\) has \texttt{0} solutions out of \(2^6 = 64\) when the face sum is odd \(\sum_f w(f) = 1\), and exactly \(2^{6-3} = 8\) solutions when the sum is even \(\sum_f w(f) = 0\).
\item
  \textbf{Convention of the flat page:} in the planar projection of the tetrahedron, the edge \texttt{(1)---(4)} runs to the front vertex of the base \texttt{(4)}, while the closed two-dimensional shell of four faces encloses a three-dimensional cavity not depicted on paper, visually explaining why the sum of the boundaries of the four faces vanishes: \(\partial(123 + 124 + 134 + 234) \equiv 0 \pmod 2\).
\item
  \textbf{Prevented error:} the illusion that sealing all one-dimensional cycles (\(H^1 = 0\), absence of pairwise and triple circular shifts on the edges) automatically guarantees global solvability of higher-order compatibilities on two-dimensional faces.
\item
  \textbf{\texttt{Julia} gate:} \texttt{GATE-I09-B} (verification of ranks on \(\partial\Delta_4\): \(H^1 = 0\), \(H^2 \cong \mathbb{F}_2\), \texttt{0} out of \texttt{64} solutions for an odd face sum, and \texttt{8} out of \texttt{64} solutions for an even sum).
\item
  \textbf{Reader's caption:} minimal two-dimensional bubble of a gluing obstruction: all one-dimensional loops on the edges of the tetrahedron are contractible (\(H^1 = 0\)), yet an odd charge on the four triangular walls does not arise from any labeling of the six edges (\(H^2 \cong \mathbb{F}_2\)).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{Part II. Appendix \texttt{VP} --- How to Verify the Book Independently, Registry of 56 Formal Specifications, and Certification Registry of 57 Statements}{Part II. Appendix VP --- How to Verify the Book Independently, Registry of 56 Formal Specifications, and Certification Registry of 57 Statements}}\label{part-ii.-appendix-vp-how-to-verify-the-book-independently-registry-of-56-formal-specifications-and-certification-registry-of-57-statements}

\subsubsection{II.1. How to Verify the Book Independently: Execution, Pass Criterion, and Verification Architecture}\label{ii.1.-how-to-verify-the-book-independently-execution-pass-criterion-and-verification-architecture}

\textbf{Execution.} Install \texttt{Julia 1.\dotbrk{}12} (standard library only), navigate to the volume directory, and run:

{\fontsize{8.2pt}{9.68pt}\selectfont\begin{verbatim}
JULIA_NUM_THREADS=1 OPENBLAS_NUM_THREADS=1 julia --threads=1 11_verify_full_book_I_v4_0.jl
\end{verbatim}}

\textbf{Pass criterion.} The script prints one line per gate and at the end outputs the summary \texttt{23 /\dotbrk{} 23 GATES PASS} (\texttt{19} mathematical gates covering chapters \texttt{E0} and \texttt{I.\dotbrk{}1--I.\dotbrk{}9}, plus \texttt{4} system-text gates \texttt{GATE-I-SYS-*}); simultaneously it updates the certificate \texttt{12\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0\_\dotbrk{}master\_\dotbrk{}certificate.\dotbrk{}json} with the \texttt{Julia} version, timestamp, and detailed breakdown of every gate. Any other result indicates that the text or computation of the volume diverges from what is stated, and the line of the corresponding gate identifies the point of divergence.

\textbf{Verification architecture.}

All computational and structural verification of Volume I is concentrated in the single reproducible script \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl}, generating the final machine certificate \texttt{12\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0\_\dotbrk{}master\_\dotbrk{}certificate.\dotbrk{}json} under the following strict constraints:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Single-threaded mode without memory races:} \texttt{JULIA\_\dotbrk{}NUM\_\dotbrk{}THREADS=1}, \texttt{OPENBLAS\_\dotbrk{}NUM\_\dotbrk{}THREADS=1}, \texttt{BLAS.\dotbrk{}set\_\dotbrk{}num\_\dotbrk{}threads(1)}, standard library of \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} only (\texttt{LinearAlgebra}, \texttt{SHA}, \texttt{Dates}).
\item
  \textbf{Complete exclusion of floating-point approximations (\texttt{0} \texttt{Float64} / \texttt{Float32} / \texttt{BigFloat}):} all computations are performed exclusively in exact integer (\texttt{Int}, \texttt{BigInt}), exact rational (\texttt{Rational\{Int\}}, \texttt{Rational\{BigInt\}}), and modular (\(\mathbb{F}_2, \mathbb{F}_3, \mathbb{F}_4, \mathbb{F}_9, \mathbb{F}_p\)) arithmetic; the absence of floating-point types is verified by a dedicated lexical and type gate \texttt{GATE-I-SYS-FLOAT}.
\item
  \textbf{Separation of roles between finite verification and general deduction:} the finite gates \texttt{GATE-I*} exhaustively certify finite tables, combinatorial invariants, counterexamples, and finite windows of theorems, but \textbf{do not substitute for} analytic proofs on infinite carriers (all finite sets \(X\), free modules \(\mathbb{Z}[X]\), the natural series \(\mathbb{N}\), and rational series \(K[[t]]\)), which are given in full in the main text of the chapters.
\item
  \textbf{Twenty-three verification gates (\texttt{19} mathematical + \texttt{4} system-text):}

  \begin{itemize}
  \tightlist
  \item
    \texttt{GATE-I-E0} --- introductory finite models of the Introduction (\texttt{F(x)=1-x}, Bell tolerance on \texttt{0, 3/\dotbrk{}5, 6/\dotbrk{}5}, gate \texttt{y = s r t x}, partial self-report vs.~Cantor--Lawvere \texttt{0/\dotbrk{}16} and \texttt{0/\dotbrk{}256} surjections, Boolean subalgebra \(2^{|Y|}\));
  \item
    \texttt{GATE-I01-A}, \texttt{GATE-I01-B} --- operational contract, primacy of \(\mathrm{Eq}(q)\), countermodels \((Z_D, Z_C, Z_F)\), \texttt{256} binary relations on \texttt{2} points (\texttt{16} functions, \texttt{4} bijections), clipping homomorphism \texttt{min(x,1)} vs.~failure of quotient descent of the saturating semigroup \((\{0,1,2,3\}, \oplus_{\mathrm{sat}})\), four-state cell \(S_4\), decoders \(d_c, d_x\), pullback \(|S_4 \times_{\mathbb{F}_2} S_4| = 8\), groups \texttt{48 /\dotbrk{} 16 /\dotbrk{} 8}, and Belnap lattice \(\mathcal{F}_4\);
  \item
    \texttt{GATE-I02-A}, \texttt{GATE-I02-B} --- category \(\mathbf{Par}\), Galois connection \(\exists_R \dashv \forall_R\) (\texttt{256/\dotbrk{}256}), Lawvere triad (and counterexample of non-surjective \(\pi : \{0\} \to \{0,1\}\)) and Beck--Chevalley counterexample, Zhegalkin filtration \texttt{16 \ensuremath{\to} 8 \ensuremath{\to} 6}, holonomy \(H_3\) (\texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560}), and duality \(F_\alpha / F_\alpha^\top\) over \(\mathbb{Q}\);
  \item
    \texttt{GATE-I03-A}, \texttt{GATE-I03-B} --- six-point combinatorial carrier \(V_6\) (\texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6}), Nerode algorithm and duality \(\mathrm{Atoms}(B_k) = X/{\sim_k}\) across \texttt{256} total, \texttt{625} partial, and \texttt{6561} Mealy automata, cylindrical closure (\texttt{16 vs 32}, \texttt{64 vs 65}), 7-state counterexample of trace equivalence without lumpability and counterexample \(\mathrm{TV}=1\), six-bit testbed \texttt{4, 6, 8, 8} on \texttt{64} states, \(K_2 \square P_3\), separation of measures on \texttt{256} pairs, and classification \texttt{256 = 64 + 96 + 96} (\texttt{96 = 48 + 36 + 12});
  \item
    \texttt{GATE-I04-A}, \texttt{GATE-I04-B} --- reversible trace gate \(T_{\mathrm{rev}}\) vs.~\(T_{\mathrm{ret}}\), explicit simulation of the 11-state class \texttt{A} controller \(Q_{11}\) (\(L \ge 3\), \(4\) ticks), 19-state class \texttt{B} controller \(Q_{19}\) via two \(3\times 3\) cyclic Latin squares (\(L \ge 3\), \(\le 3\) ticks, \texttt{139} commands, bound \(C_{\min}(D_M) = 2M + 5\)), and 22-state class \texttt{A} controller \(Q_{22}\) (\(L = 9\), \(\le 3\) ticks, \texttt{139} commands) on the plant \(P_a(x, y) = (x - y + a, x)\) on \(D^2\), equivariant three-layer decoding of the cut coboundary of \(K_4\) \texttt{{[}6, 3, 3{]}\_\dotbrk{}2} under \texttt{384} signed-permutation symmetries, exact Markov coupling over \texttt{\ensuremath{\mathbb{Q}}}, cycle potential gauge, and reset monoid across \texttt{19 683} triples;
  \item
    \texttt{GATE-I05-A}, \texttt{GATE-I05-B} --- dipole and free module \(\mathbb{Z}[X]\), shells \texttt{1+6+12+8=27} and \texttt{13} axes of \(\{-1,0,+1\}^3\), monotonicity of \texttt{256} Boolean pairs and shutters vs.~\texttt{Ban-Go} cancellation and signed path revival, quarter-turn \(J_{\mathbb{Z}}\), and even Hadamard sublattice \(\mathcal{L}\);
  \item
    \texttt{GATE-I06-A}, \texttt{GATE-I06-B} --- graphs on \(A_6\), \(L(Q_3)\) vs.~\(L(O_6)\), bicycle code \texttt{{[}12, 3, 6{]}\_\dotbrk{}2}, plane \(\mathrm{AG}(2,3)\) and fields \(\mathbb{F}_3, \mathbb{F}_4\), constructive generation of three groups of order \texttt{48} (including the binary octahedral group \(2O \subset \mathrm{GL}_2(\mathbb{F}_9)\) with \texttt{1} involution vs.~\texttt{19} in \(W(B_3)\) and \texttt{13} in \(\mathrm{GL}_2(\mathbb{F}_7)\)), Fano plane \(\mathrm{PG}(2,2)\), all \texttt{4096} right inverse sections of the surjection \(\delta_4 = j^{-1} \circ \delta_7\) and syndrome \(\nu_W = J_7 \oplus \delta_7\) of rank \texttt{3}, Petersen graph \(KG(5,2)\) on \(W(3,2) \setminus O_5\), Klein correspondence \texttt{35 /\dotbrk{} 105}, Desargues cover \(KG(5,2) \times K_2\), permutation roots \texttt{0 vs 12}, orbits \texttt{20 /\dotbrk{} 12 /\dotbrk{} 10}, and failure \(KG(5,2) \not\to O_6\);
  \item
    \texttt{GATE-I07-A}, \texttt{GATE-I07-B} --- graphs on \texttt{\{1,2,3,6\}}, lattices \(D(6), D(30), D(12), D(45)\), balance \(m = \pi(2m) + c(2m)\) and window \texttt{10, 12, 14}, equation \(x+y+z=xyz\) in \(\mathbb{N}^3\) and \(\mathbb{Z}^3\), satellite criterion \(A(p) \mid p\#\) with failures \texttt{7, 17}, ternary rays \((3^d-1)/2\) (\texttt{1, 4, 121} at \(d=1, 2, 5\), verified up to \(d=40\)), finite Euler on \(D(360)\), and pentagonal series up to \(t^{100}\);
  \item
    \texttt{GATE-I08-A}, \texttt{GATE-I08-B} --- CRT on \(N=45\), oracle-free decomposition \texttt{60+1+16=77}, primary saturation, constructive 7-operation lift formula, and \(\operatorname{lcm}\) gluing (\texttt{36 \ensuremath{\to} 9}) on \(N=36\), impulse and Fibonacci in Hankel, modular rank drop on \(1^n+2^n+4^n\), and cubic \(K_2(u) = (u^3 - 7u)/6\) over \(\mathbb{F}_{5,7,11}\) and for primes \(p \le 200\) with \(\left(\frac{13}{p}\right) = 1\);
  \item
    \texttt{GATE-I09-A}, \texttt{GATE-I09-B} --- hollow triangle and 2-invisibility of \(E_{\mathrm{even}}\), iterated contract pullback \texttt{64 \ensuremath{\to} 16 = 16}, witness of a non-surjective seam without a global \(\tau : K \to K\), phantom pairs \texttt{2 \ensuremath{\to} 4} upon coarsening the seam, checkerboard octahedron of slices of \(S_4\) with \(\dim H^1 = 3\), Backbone Theorem \texttt{I.\dotbrk{}9.\dotbrk{}3a} (\(\kappa = c_0 \oplus x_0 \oplus b_0 = 1 \iff \text{hollow face in }\mathcal{N}\)) and presheaf \(\mathcal{S}_w\), hollow tetrahedron \(\partial\Delta_4\) with \(H^2 \cong \mathbb{F}_2\), finite bound \(|\mathrm{Par}(X,X)| = (n+1)^n\), memory refinement \texttt{2 \ensuremath{\to} 4} upon expanding the library, and formulas of all canonical finite cardinalities \texttt{4..\dotbrk{}48};
  \item
    \texttt{GATE-I-SYS-SHA256}, \texttt{GATE-I-SYS-PROSE}, \texttt{GATE-I-SYS-SCALE}, \texttt{GATE-I-SYS-FLOAT} --- integrity of all \texttt{11} canonical files of the \texttt{v4.\dotbrk{}0} volume (and \texttt{15} sealed laboratory primary sources when the external archive is present), absence of service stamps in the reader's prose prior to \texttt{\#\#\# Verifiability Passport} and validity of all local links, completeness of volume of all ten chapters and presence of all \texttt{56} \texttt{DOT.\dotbrk{}BookI.*} cards and \texttt{23} \texttt{GR-*} passports, absence of \texttt{Float64}.
  \end{itemize}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{II.2. Complete Registry of 56 Formal Specifications (Plan; Identifiers \texttt{DOT.\dotbrk{}BookI.*})}{II.2. Complete Registry of 56 Formal Specifications (Plan; Identifiers DOT.BookI.*)}}\label{ii.2.-complete-registry-of-56-formal-specifications-plan-identifiers-dot.booki.}

All \texttt{56} formal prover targets below have the status \textbf{\texttt{status: planned}}: the column ``Target type signature (\texttt{Lean 4} schema)'' records the semantic mathematical specification of the statement, its exact premises, and carrier types for subsequent mechanization in \texttt{Lean 4 /\dotbrk{} Mathlib}, without claiming an already compiled \texttt{.\dotbrk{}olean} archive.

\paragraph{\texorpdfstring{Threshold of the Introduction (\texttt{E0}) and Chapter \texttt{I.\dotbrk{}1} (\texttt{5} specifications)}{Threshold of the Introduction (E0) and Chapter I.1 (5 specifications)}}\label{threshold-of-the-introduction-e0-and-chapter-i.1-5-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0410}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1263}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2196}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2866}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2866}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}E0.\dotbrk{}partition\_\dotbrk{}relabel} & \texttt{\S{}I.\dotbrk{}1.\dotbrk{}0}, Theorem \texttt{I.\dotbrk{}1.\dotbrk{}0a} (primacy of the question kernel over label renaming) & \texttt{\ensuremath{\forall} \{X Y Y\textquotesingle{} : Type*\} (q : X \ensuremath{\to} Y) (\ensuremath{\tau} : Y \ensuremath{\to} Y\textquotesingle{}), Function.\dotbrk{}Injective \ensuremath{\tau} \ensuremath{\to} Setoid.\dotbrk{}ker (\ensuremath{\tau} \ensuremath{\circ} q) = Setoid.\dotbrk{}ker q} & Under a non-injective \texttt{\ensuremath{\tau}} that glues two actually attained labels in \texttt{Set.\dotbrk{}range q}, the kernel strictly coarsens; \texttt{GATE-I01-A} (\texttt{32} and \texttt{1458} checks). \\
2 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}relabel\_\dotbrk{}kernel} & \texttt{\S{}I.\dotbrk{}1.\dotbrk{}0}, Corollary of scene equivalence under renaming of the output scale & \texttt{\ensuremath{\forall} \{X Y Y\textquotesingle{} : Type*\} (q : X \ensuremath{\to} Y) (e : Y \ensuremath{\simeq} Y\textquotesingle{}), Quotient (Setoid.\dotbrk{}ker (e \ensuremath{\circ} q)) \ensuremath{\simeq} Quotient (Setoid.\dotbrk{}ker q)} & With \texttt{{[}Nonempty X{]}} and replacing the bijection \texttt{e} by a constant, the quotient collapses to \texttt{Unit}; \texttt{GATE-I01-A}. \\
3 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}three\_\dotbrk{}state\_\dotbrk{}counterexample} & \texttt{\S{}I.\dotbrk{}1.\dotbrk{}0}, Counterexample \texttt{I.\dotbrk{}1.\dotbrk{}0a} (hidden move inside the zero fiber on 3 states) & \texttt{\ensuremath{\exists} (X : Type) (\_\dotbrk{} : Fintype X) (q : X \ensuremath{\to} Bool) (T : X \ensuremath{\to} X), Fintype.\dotbrk{}card X = 3 \ensuremath{\land} Function.\dotbrk{}Surjective q \ensuremath{\land} T \ensuremath{\neq} id \ensuremath{\land} q \ensuremath{\circ} T = q} & On \texttt{\textbar{}X\textbar{} = 2}, a surjective Boolean question is injective and \texttt{q \ensuremath{\circ} T = q} forces \texttt{T = id}, but already on \texttt{\textbar{}X\textbar{} = 3} a permutation inside the two-point fiber is invisible to the window; \texttt{GATE-I01-A}. \\
4 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}joint\_\dotbrk{}image\_\dotbrk{}four} & \texttt{\S{}I.\dotbrk{}1.\dotbrk{}1}, Theorem \texttt{I.\dotbrk{}1.\dotbrk{}1} (criterion for the birth of the four-state cell \(S_4\)) & \texttt{\ensuremath{\forall} \{X : Type*\} {[}Fintype X{]} (q\ensuremath{_1} q\ensuremath{_2} : X \ensuremath{\to} Bool), Fintype.\dotbrk{}card (Set.\dotbrk{}range (fun x =\textgreater{} (q\ensuremath{_1} x, q\ensuremath{_2} x))) = 4 \ensuremath{\leftrightarrow} \ensuremath{\forall} b\ensuremath{_1} b\ensuremath{_2}, \ensuremath{\exists} x, q\ensuremath{_1} x = b\ensuremath{_1} \ensuremath{\land} q\ensuremath{_2} x = b\ensuremath{_2}} & On \texttt{\textbar{}X\textbar{} = 3} the image has cardinality \texttt{\ensuremath{\le} 3} (at least one cell is empty), while on \texttt{\textbar{}X\textbar{} \ensuremath{\ge} 5} joint surjectivity yields \texttt{4} classes of \texttt{X /\dotbrk{} Eq(q\ensuremath{_1}\ensuremath{_2})}, but at least one class is non-singleton; \texttt{GATE-I01-B}. \\
5 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I01.\dotbrk{}seam\_\dotbrk{}pullback\_\dotbrk{}step} & \texttt{\S{}I.\dotbrk{}1.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}1.\dotbrk{}3} (unique descent of a compatible pair of steps onto the fibered seam \(L \times_K R\)) & \texttt{\ensuremath{\forall} \{L R K : Type*\} (\ensuremath{\pi}L : L \ensuremath{\to} K) (\ensuremath{\pi}R : R \ensuremath{\to} K) (TL : L \ensuremath{\to} L) (TR : R \ensuremath{\to} R) (TK : K \ensuremath{\to} K), \ensuremath{\pi}L \ensuremath{\circ} TL = TK \ensuremath{\circ} \ensuremath{\pi}L \ensuremath{\to} \ensuremath{\pi}R \ensuremath{\circ} TR = TK \ensuremath{\circ} \ensuremath{\pi}R \ensuremath{\to} \ensuremath{\exists}! T : \{p : L \ensuremath{\times} R /\dotbrk{}/\dotbrk{} \ensuremath{\pi}L p.\dotbrk{}1 = \ensuremath{\pi}R p.\dotbrk{}2\} \ensuremath{\to} \{p : L \ensuremath{\times} R /\dotbrk{}/\dotbrk{} \ensuremath{\pi}L p.\dotbrk{}1 = \ensuremath{\pi}R p.\dotbrk{}2\}, ...} & Under desynchronization \texttt{\ensuremath{\pi}L (TL l\ensuremath{_0}) \ensuremath{\neq} \ensuremath{\pi}R (TR r\ensuremath{_0})} on a compatible pair \texttt{(l\ensuremath{_0}, r\ensuremath{_0}) \ensuremath{\in} L \ensuremath{\times}\_\dotbrk{}K R}, the image \texttt{(TL l\ensuremath{_0}, TR r\ensuremath{_0})} leaves the seam subset in \texttt{L \ensuremath{\times} R} (\texttt{8} inside \texttt{16}); \texttt{GATE-I01-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}2} (\texttt{5} specifications)}{Chapter I.2 (5 specifications)}}\label{chapter-i.2-5-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0409}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1377}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2714}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2714}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}partial\_\dotbrk{}comp} & \texttt{\S{}I.\dotbrk{}2.\dotbrk{}2}, Theorem \texttt{I.\dotbrk{}2.\dotbrk{}1} (category of partial maps \texttt{Par} and exact domain of question transfer) & \texttt{\ensuremath{\forall} \{X Y Z : Type*\} (f : X \ensuremath{\to}. Y) (g : Y \ensuremath{\to}. Z), (g.\dotbrk{}comp f).\dotbrk{}Dom = \{x \textbackslash{}\textbar{} \ensuremath{\exists} hx : x \ensuremath{\in} f.\dotbrk{}Dom, f.\dotbrk{}get x hx \ensuremath{\in} g.\dotbrk{}Dom\}} & Substituting total Boolean negation for the partial preimage conflates \texttt{\ensuremath{\perp}\_\dotbrk{}A} with \texttt{false} on \texttt{X \textbackslash{} f.\dotbrk{}Dom}; \texttt{GATE-I02-A} (\texttt{9} and \texttt{625} maps). \\
7 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}galois\_\dotbrk{}empty} & \texttt{\S{}I.\dotbrk{}2.\dotbrk{}2}, Theorem \texttt{I.\dotbrk{}2.\dotbrk{}2} (Galois connection of direct image and modal preimage for relations) & \texttt{\ensuremath{\forall} \{X Y : Type*\} (R : X \ensuremath{\to} Y \ensuremath{\to} Prop) (A : Set X) (B : Set Y), (\ensuremath{\exists}\_\dotbrk{}R A \ensuremath{\subseteq} B) \ensuremath{\leftrightarrow} (A \ensuremath{\subseteq} \ensuremath{\forall}\_\dotbrk{}R B)} & Replacing the universal preimage \texttt{\ensuremath{\forall}\_\dotbrk{}R B} by the existential \texttt{R\ensuremath{^-}\ensuremath{^1}(B)} breaks the adjunction on dead-end states (where \texttt{\ensuremath{\forall}\_\dotbrk{}R \ensuremath{\varnothing}} is non-empty); \texttt{GATE-I02-A} (\texttt{256/\dotbrk{}256} triples on \texttt{Fin 2}). \\
8 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}lawvere\_\dotbrk{}shadow\_\dotbrk{}boundary} & \texttt{\S{}I.\dotbrk{}2.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}2.\dotbrk{}3} (Lawvere triad \texttt{\ensuremath{\exists}\_\dotbrk{}\ensuremath{\pi} \ensuremath{\dashv} \ensuremath{\pi}* \ensuremath{\dashv} \ensuremath{\forall}\_\dotbrk{}\ensuremath{\pi}} and criterion for emptiness of the shadow boundary under surjective \texttt{\ensuremath{\pi}}) & \texttt{\ensuremath{\forall} \{E B : Type*\} (\ensuremath{\pi} : E \ensuremath{\to} B) (S : Set E), (Function.\dotbrk{}Surjective \ensuremath{\pi} \ensuremath{\to} \ensuremath{\forall}\_\dotbrk{}\ensuremath{\pi} S \ensuremath{\subseteq} \ensuremath{\exists}\_\dotbrk{}\ensuremath{\pi} S) \ensuremath{\land} ((\ensuremath{\exists}\_\dotbrk{}\ensuremath{\pi} S \ensuremath{\cap} Set.\dotbrk{}range \ensuremath{\pi}) \textbackslash{} \ensuremath{\forall}\_\dotbrk{}\ensuremath{\pi} S = \ensuremath{\varnothing} \ensuremath{\leftrightarrow} S = \ensuremath{\pi} \ensuremath{^-}\ensuremath{^1}\textquotesingle{} (\ensuremath{\pi} \textquotesingle{}\textquotesingle{} S))} & Without surjectivity of \texttt{\ensuremath{\pi}} (\texttt{\ensuremath{\pi} : \{0\} \ensuremath{\to} \{0,1\}}, \texttt{\ensuremath{\pi}(0)=0}, \texttt{S=\{0\}}) we have \texttt{\ensuremath{\forall}\_\dotbrk{}\ensuremath{\pi} S = \{0,1\} \ensuremath{\nsubseteq} \{0\} = \ensuremath{\exists}\_\dotbrk{}\ensuremath{\pi} S}, while for unsaturated \texttt{S \ensuremath{\subset} S\_\dotbrk{}4} (\texttt{12/\dotbrk{}16}) the shadow boundary \texttt{\ensuremath{\partial}\_\dotbrk{}\ensuremath{\pi}(S)} is non-empty; \texttt{GATE-I02-A}. \\
9 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}beck\_\dotbrk{}chevalley\_\dotbrk{}non\_\dotbrk{}pullback\_\dotbrk{}counterexample} & \texttt{\S{}I.\dotbrk{}2.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}2.\dotbrk{}3} (counterexample of failure of Beck--Chevalley base change without the pullback condition) & \texttt{\ensuremath{\exists} (A B C D : Type) (f : A \ensuremath{\to} B) (g : C \ensuremath{\to} B) (p : D \ensuremath{\to} A) (q : D \ensuremath{\to} C) (S : Set A), f \ensuremath{\circ} p = g \ensuremath{\circ} q \ensuremath{\land} (\ensuremath{\exists}\_\dotbrk{}q (p \ensuremath{^-}\ensuremath{^1}\textquotesingle{} S) \ensuremath{\neq} g \ensuremath{^-}\ensuremath{^1}\textquotesingle{} (\ensuremath{\exists}\_\dotbrk{}f S))} & For \texttt{D = Empty} over a non-empty intersection of images, commutativity holds, yet the left-hand side is empty while the right-hand side is non-empty; \texttt{GATE-I02-A}. \\
10 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I02.\dotbrk{}three\_\dotbrk{}predicates\_\dotbrk{}counts} & \texttt{\S{}I.\dotbrk{}2.\dotbrk{}4--I.\dotbrk{}2.\dotbrk{}5}, Lemma \texttt{I.\dotbrk{}2.\dotbrk{}2} and Theorem \texttt{I.\dotbrk{}2.\dotbrk{}4} (Zhegalkin filtration \texttt{16/\dotbrk{}8/\dotbrk{}6} and holonomy operator of the slice triangle \texttt{H\_\dotbrk{}3}) & \texttt{Fintype.\dotbrk{}card (S4 \ensuremath{\to} Bool) = 16 \ensuremath{\land} Fintype.\dotbrk{}card AffinePredS4 = 8 \ensuremath{\land} \ensuremath{\forall} (x\ensuremath{_0} c\ensuremath{_0} b\ensuremath{_0} : Bool) (p : SliceOmega3 b\ensuremath{_0}), holonomyH3 x\ensuremath{_0} c\ensuremath{_0} b\ensuremath{_0} p = (xor p.\dotbrk{}1 (xor x\ensuremath{_0} (xor c\ensuremath{_0} b\ensuremath{_0})), xor p.\dotbrk{}2 (xor x\ensuremath{_0} (xor c\ensuremath{_0} b\ensuremath{_0})))} & At \texttt{\ensuremath{\kappa} = x\ensuremath{_0} \ensuremath{\oplus} c\ensuremath{_0} \ensuremath{\oplus} b\ensuremath{_0} = 1}, the circuit \texttt{H\_\dotbrk{}3} swaps the two points of the slice \texttt{\ensuremath{\Omega}\_\dotbrk{}3(b\ensuremath{_0})}, and naive transitivity without \texttt{H\_\dotbrk{}3\ensuremath{^-}\ensuremath{^1}} fails in \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} out of \texttt{9216} premises; \texttt{GATE-I02-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}3} (\texttt{4} specifications)}{Chapter I.3 (4 specifications)}}\label{chapter-i.3-4-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0410}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1216}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2710}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2472}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2792}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
11 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}future\_\dotbrk{}equiv} & \texttt{\S{}I.\dotbrk{}3.\dotbrk{}3}, Definition \texttt{I.\dotbrk{}3.\dotbrk{}1} and Lemma \texttt{I.\dotbrk{}3.\dotbrk{}1} (relation of complete future indistinguishability \texttt{x \textasciitilde{}\_\dotbrk{}\ensuremath{\Gamma} y} taking domains of admissibility into account) & \texttt{\ensuremath{\forall} (\ensuremath{\Gamma} : SceneContract X A Y), Equivalence (FutureIndistinguishable \ensuremath{\Gamma})} & Single-step proximity by a threshold or coincidence up to a fixed depth without accounting for admissibility domains \texttt{Dom(T\_\dotbrk{}w)} is not closed under shift; \texttt{GATE-I03-A}. \\
12 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}quotient\_\dotbrk{}descends} & \texttt{\S{}I.\dotbrk{}3.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}3.\dotbrk{}1} (existence, action descent, and universal minimality of \texttt{X /\dotbrk{} \textasciitilde{}\_\dotbrk{}\ensuremath{\Gamma}} in the class of congruent sufficient quotients \texttt{FactorMemory \ensuremath{\Gamma}}) & \texttt{\ensuremath{\forall} (\ensuremath{\Gamma} : SceneContract X A Y) (M : CongruentSufficientFactor \ensuremath{\Gamma}), Nonempty (M.\dotbrk{}Carrier \ensuremath{\twoheadrightarrow} Quotient (FutureSetoid \ensuremath{\Gamma}))} & An idempotent projection without congruence (\texttt{T(v,h)=(h,h)}, \texttt{P(v,h)=(v,0)}) loses the future answer already at \texttt{k=1}; \texttt{GATE-I03-A}. \\
13 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}refinement\_\dotbrk{}terminates} & \texttt{\S{}I.\dotbrk{}3.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}3.\dotbrk{}1} and Lemma \texttt{I.\dotbrk{}3.\dotbrk{}3} (stabilization of the Nerode refinement algorithm in at most \texttt{max(\textbar{}X\textbar{} - 1, 0)} steps and duality \texttt{Atoms(B\_\dotbrk{}k) = X/\dotbrk{}\textasciitilde{}\_\dotbrk{}k}) & \texttt{\ensuremath{\forall} {[}Fintype X{]} (\ensuremath{\Gamma} : SceneContract X A Y), \ensuremath{\exists} k \ensuremath{\le} Fintype.\dotbrk{}card X - 1, nerodeRel \ensuremath{\Gamma} k = nerodeRel \ensuremath{\Gamma} (k + 1)} & In prose the bound is written as \texttt{max(\textbar{}X\textbar{} - 1, 0)} (coinciding with truncated subtraction on \texttt{\ensuremath{\mathbb{N}}}); on an infinite carrier without finite rank the chain can refine indefinitely; \texttt{GATE-I03-A} (\texttt{256 + 625 + 6561} automata). \\
14 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I03.\dotbrk{}joint\_\dotbrk{}law\_\dotbrk{}counterexample} & \texttt{\S{}I.\dotbrk{}3.\dotbrk{}4}, Theorem \texttt{I.\dotbrk{}3.\dotbrk{}2} and Counterexample \texttt{I.\dotbrk{}3.\dotbrk{}2} (\texttt{TV = 1} under coinciding one-dimensional marginals) & \texttt{\ensuremath{\exists} (X : Type) (\_\dotbrk{} : Fintype X) (P\_\dotbrk{}same P\_\dotbrk{}anti : Measure (Bool \ensuremath{\times} Bool)), MarginalsEqual P\_\dotbrk{}same P\_\dotbrk{}anti \ensuremath{\land} totalVariation P\_\dotbrk{}same P\_\dotbrk{}anti = 1} & Equality of one-dimensional marginal traces \texttt{(1/\dotbrk{}2, 1/\dotbrk{}2)} does not imply coincidence of the joint two-step law (\texttt{TV = 1/\dotbrk{}/\dotbrk{}1}); \texttt{GATE-I03-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}4} (\texttt{5} specifications)}{Chapter I.4 (5 specifications)}}\label{chapter-i.4-5-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0409}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1199}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2664}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2664}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2664}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
15 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}open\_\dotbrk{}loop\_\dotbrk{}replay\_\dotbrk{}distinction} & \texttt{\S{}I.\dotbrk{}4.\dotbrk{}1}, Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1(1)} (strict separation of closed-loop feedback from an open-loop program tape) & \texttt{\ensuremath{\exists} (X U : Type) (step : U \ensuremath{\to} X \ensuremath{\to} X) (goal : X), (\ensuremath{\forall} w : List U, \ensuremath{\neg} \ensuremath{\forall} x\ensuremath{_0}, w.\dotbrk{}foldl (flip step) x\ensuremath{_0} = goal) \ensuremath{\land} (\ensuremath{\exists} \ensuremath{\pi} : X \ensuremath{\to} U, \ensuremath{\forall} x\ensuremath{_0}, step (\ensuremath{\pi} x\ensuremath{_0}) x\ensuremath{_0} = goal)} & With invertible primitives \texttt{id, swap} on \texttt{Fin 2}, any fixed tape is a bijection and cannot bring two unknown inputs to a single target without a sensor; \texttt{GATE-I04-A}. \\
16 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}branch\_\dotbrk{}record\_\dotbrk{}reversible} & \texttt{\S{}I.\dotbrk{}4.\dotbrk{}1}, Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1(2)} (reversible extension with trace \texttt{T\_\dotbrk{}rev(x,c,z)=(x\ensuremath{\oplus}c, c, z\ensuremath{\oplus}x\ensuremath{\oplus}c)} of order \texttt{4} vs.~\texttt{T\_\dotbrk{}ret(x,c,z)=(x\ensuremath{\oplus}c, c, x\ensuremath{\oplus}c)}) & \texttt{Function.\dotbrk{}Bijective Trev \ensuremath{\land} (Trev\^{}{[}4{]} = id) \ensuremath{\land} Fintype.\dotbrk{}card (Set.\dotbrk{}range Tret) = 4 \ensuremath{\land} \ensuremath{\forall} x c z, (Trev (x, c, z)).\dotbrk{}1 = (Tret (x, c, z)).\dotbrk{}1} & Erasing overwrite of the register \texttt{T\_\dotbrk{}ret} glues pairs \texttt{(x,c,0)} and \texttt{(x,c,1)} (\texttt{8 \ensuremath{\to} 4}), whereas \texttt{T\_\dotbrk{}rev} is bijective with cycles \texttt{1+1+2+4}; \texttt{GATE-I04-A}. \\
17 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}controller\_\dotbrk{}descent} & \texttt{\S{}I.\dotbrk{}4.\dotbrk{}1--I.\dotbrk{}4.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}4.\dotbrk{}1} and Lemma \texttt{I.\dotbrk{}4.\dotbrk{}1} (criterion for realizability of a control law on a working domain \texttt{R \ensuremath{\subseteq} X} through a reading quotient) & \texttt{\ensuremath{\forall} \{X Y U : Type*\} {[}Nonempty U{]} (R : Set X) (q : X \ensuremath{\to} Y) (u\_\dotbrk{}star : R \ensuremath{\to} U), (\ensuremath{\exists} \ensuremath{\pi} : Y \ensuremath{\to} U, \ensuremath{\forall} x : R, u\_\dotbrk{}star x = \ensuremath{\pi} (q x)) \ensuremath{\leftrightarrow} \ensuremath{\forall} x\ensuremath{_1} x\ensuremath{_2} : R, q x\ensuremath{_1} = q x\ensuremath{_2} \ensuremath{\to} u\_\dotbrk{}star x\ensuremath{_1} = u\_\dotbrk{}star x\ensuremath{_2}} & The premise \texttt{{[}Nonempty U{]}} (or restricting \texttt{\ensuremath{\pi}} to \texttt{q \textquotesingle{}\textquotesingle{} R}) excludes the degenerate case \texttt{R = \ensuremath{\varnothing}, Y \ensuremath{\neq} \ensuremath{\varnothing}, U = \ensuremath{\varnothing}}; when a sensor glues points requiring different controls, internal memory \texttt{Q} is required; \texttt{GATE-I04-A}. \\
18 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}finite\_\dotbrk{}address\_\dotbrk{}bound} & \texttt{\S{}I.\dotbrk{}4.\dotbrk{}2--I.\dotbrk{}4.\dotbrk{}3}, Theorems \texttt{I.\dotbrk{}4.\dotbrk{}2} and \texttt{I.\dotbrk{}4.\dotbrk{}3} (controllers \(Q_{11}\) of class \texttt{A}, \(Q_{19}\) of class \texttt{B} via two \(3 \times 3\) cyclic Latin squares, and \(Q_{22}\) with \texttt{139} commands on the plant \(P_a(x,y)=(x-y+a,x)\) on \texttt{D\ensuremath{^2}} and single-error correction in the cut code of \(K_4\) \texttt{{[}6, 3, 3{]}\_\dotbrk{}2}) & \texttt{(pigeonholeLowerBoundD2 = 11 \ensuremath{\land} classBControllerStatesL3 = 19 \ensuremath{\land} classAControllerStatesL9 = 22 \ensuremath{\land} totalPhysicalStepsD2 = 139) \ensuremath{\land} (\ensuremath{\forall} c : Codeword633, \ensuremath{\forall} e : SingleBitError6, decode633 (c + e) = c)} & The bound \texttt{C\_\dotbrk{}min(A) = 11} (\(L \ge 3\), \(4\) ticks), the closed-form 19-state automaton \(Q_{19}\) of class \texttt{B} (\(L \ge 3\), \(\le 3\) ticks, general formula \texttt{C\_\dotbrk{}min(D\_\dotbrk{}M) = 2M + 5} for \texttt{M \ensuremath{\ge} 2}), the 22-state automaton \(Q_{22}\) (\(L = 9\), \(\le 3\) ticks), and \texttt{139} commands are verified constructively in \texttt{GATE-I04-A}; two errors in \texttt{{[}6,3,3{]}\_\dotbrk{}2} push a word into an adjacent codeword (\texttt{d\_\dotbrk{}min = 3}); \texttt{GATE-I04-A}, \texttt{GATE-I04-B}. \\
19 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I04.\dotbrk{}left\_\dotbrk{}zero} & \texttt{\S{}I.\dotbrk{}4.\dotbrk{}4}, Lemma \texttt{I.\dotbrk{}4.\dotbrk{}3} (left zero of constant reset inside the transformation monoid \texttt{End(X)}) & \texttt{\ensuremath{\forall} \{X : Type*\} (c\ensuremath{_0} : X) (f : X \ensuremath{\to} X), (Function.\dotbrk{}const X c\ensuremath{_0}) \ensuremath{\circ} f = Function.\dotbrk{}const X c\ensuremath{_0}} & The property formalizes specifically left absorption by a reset constant \texttt{const c\ensuremath{_0} \ensuremath{\circ} f = const c\ensuremath{_0}} (on the right, \texttt{f \ensuremath{\circ} const c\ensuremath{_0} = const (f c\ensuremath{_0})} depends on \texttt{f}); \texttt{GATE-I04-B} (\texttt{19 683} triples). \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}5} (\texttt{6} specifications)}{Chapter I.5 (6 specifications)}}\label{chapter-i.5-6-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0410}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1238}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2544}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2674}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2734}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
20 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}sign\_\dotbrk{}not\_\dotbrk{}complement} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}5.\dotbrk{}1(1)} (absence of non-trivial additive inverses in the Boolean union monoid) & \texttt{\ensuremath{\forall} \{X : Type*\} (A B : Set X), A \ensuremath{\cup} B = \ensuremath{\varnothing} \ensuremath{\leftrightarrow} A = \ensuremath{\varnothing} \ensuremath{\land} B = \ensuremath{\varnothing}} & Boolean complementation gives \texttt{A \ensuremath{\cup} A\ensuremath{^{\mathrm{c}}} = X \ensuremath{\neq} \ensuremath{\varnothing}} for \texttt{X \ensuremath{\neq} \ensuremath{\varnothing}}, not the zero element \texttt{\ensuremath{\varnothing}}; \texttt{GATE-I05-A}. \\
21 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}free\_\dotbrk{}signed\_\dotbrk{}extension} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}5.\dotbrk{}1} (universal property of the free module \texttt{\ensuremath{\mathbb{Z}}{[}X{]}} and functoriality \texttt{\ensuremath{\mathbb{Z}}{[}T\ensuremath{_2} \ensuremath{\circ} T\ensuremath{_1}{]} = \ensuremath{\mathbb{Z}}{[}T\ensuremath{_2}{]} \ensuremath{\circ} \ensuremath{\mathbb{Z}}{[}T\ensuremath{_1}{]}}) & \texttt{\ensuremath{\forall} \{X : Type*\} \{M : Type*\} {[}AddCommGroup M{]} (f : X \ensuremath{\to} M), \ensuremath{\exists}! F : (X \ensuremath{\to}\ensuremath{_0} \ensuremath{\mathbb{Z}}) \ensuremath{\to}+ M, \ensuremath{\forall} x, F (Finsupp.\dotbrk{}single x 1) = f x} & \texttt{\ensuremath{\mathbb{Z}}{[}X{]}} is singled out as a \emph{free} torsion-free abelian group (unlike finite cyclic modules such as \texttt{(\ensuremath{\mathbb{Z}}/\dotbrk{}5\ensuremath{\mathbb{Z}}){[}X{]}}), while nonlinear truncation \texttt{clamp\_\dotbrk{}\{{[}-1,1{]}\}} breaks associativity; \texttt{GATE-I05-A}. \\
22 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}ternary\_\dotbrk{}cube\_\dotbrk{}shells\_\dotbrk{}and\_\dotbrk{}rays} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}4}, stratification of the ternary cube (shells \texttt{1 + 6 + 12 + 8 = 27}, ball \texttt{19 = 1 + 18} inside \texttt{T\_\dotbrk{}3 = \{-1,0,+1\}\ensuremath{^3}}, and \texttt{13} projective axes) & \texttt{shellCountsTernary3 = {[}1, 6, 12, 8{]} \ensuremath{\land} ballLe2CountTernary3 = 19 \ensuremath{\land} projectiveRaysTernary3 = 13} & The ball \texttt{19 = 1 + 18} is taken strictly inside the ternary cube \texttt{T\_\dotbrk{}3} (not in all of \texttt{\ensuremath{\mathbb{Z}}\ensuremath{^3}}, where \texttt{\textbar{}v\_\dotbrk{}i\textbar{} = 2} adds \texttt{6} more points); \texttt{GATE-I05-A}. \\
23 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}ban\_\dotbrk{}go\_\dotbrk{}signed\_\dotbrk{}cancellation} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}5}, Theorem \texttt{I.\dotbrk{}5.\dotbrk{}2} (monotonicity of Boolean composition vs.~signed cancellation \texttt{Ban-Go} and non-descent of the support indicator \texttt{s}) & \texttt{\ensuremath{\neg} \ensuremath{\exists} F : Matrix (Fin 2) (Fin 2) Bool \ensuremath{\to} Matrix (Fin 2) (Fin 2) Bool \ensuremath{\to} Matrix (Fin 2) (Fin 2) Bool, \ensuremath{\forall} A B : Matrix (Fin 2) (Fin 2) \ensuremath{\mathbb{Z}}, suppMat (A * B) = F (suppMat A) (suppMat B)} & Two integer matrices with the same Boolean shadow yield different supports of their product (\texttt{1+1=2 \ensuremath{\neq} 0} vs.~\texttt{1+(-1)=0}); \texttt{GATE-I05-B}. \\
24 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}integer\_\dotbrk{}quarter\_\dotbrk{}turn} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}6}, Proposition \texttt{I.\dotbrk{}5.\dotbrk{}1} (integer quarter-turn operator \texttt{J\_\dotbrk{}\ensuremath{\mathbb{Z}}} on \texttt{\ensuremath{\mathbb{Z}}\ensuremath{^2}}) & \texttt{(\ensuremath{\forall} z : \ensuremath{\mathbb{Z}}, z * z \ensuremath{\neq} -1) \ensuremath{\land} JZ * JZ = - (1 : Matrix (Fin 2) (Fin 2) \ensuremath{\mathbb{Z}}) \ensuremath{\land} JZ \^{} 4 = (1 : Matrix (Fin 2) (Fin 2) \ensuremath{\mathbb{Z}})} & On a one-dimensional channel \texttt{\ensuremath{\mathbb{Z}}\ensuremath{^1}}, the equation \texttt{J\ensuremath{^2} = -I} has no solutions; at least a two-dimensional pair of channels \texttt{\ensuremath{\mathbb{Z}}\ensuremath{^2}} is required; \texttt{GATE-I05-B}. \\
25 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I05.\dotbrk{}hadamard\_\dotbrk{}parity\_\dotbrk{}image} & \texttt{\S{}I.\dotbrk{}5.\dotbrk{}7}, Theorem \texttt{I.\dotbrk{}5.\dotbrk{}3} (Hadamard isomorphism \texttt{H : \ensuremath{\mathbb{Z}}\ensuremath{^2} \ensuremath{\simeq}+ L}, non-invertibility of the restriction \texttt{H\textbar{}\_\dotbrk{}L : L \ensuremath{\to} L} over \texttt{\ensuremath{\mathbb{Z}}}, and rank drop modulo \texttt{2}) & \texttt{(\ensuremath{\forall} a b : \ensuremath{\mathbb{Z}}, (a + b) \% 2 = (a - b) \% 2) \ensuremath{\land} (1, 1) \ensuremath{\in} EvenSumDiffLattice \ensuremath{\land} (1, 1) \ensuremath{\notin} Set.\dotbrk{}range (hadamardZ \ensuremath{\circ} Subtype.\dotbrk{}val)} & \texttt{H} bijectively maps \texttt{\ensuremath{\mathbb{Z}}\ensuremath{^2}} onto \texttt{L}, yet the restriction \texttt{H\textbar{}\_\dotbrk{}L} has image \texttt{2\ensuremath{\mathbb{Z}}\ensuremath{^2} \ensuremath{\subsetneq} L} and misses the vector \texttt{(1,1) \ensuremath{\in} L}, while over \texttt{\ensuremath{\mathbb{F}}\ensuremath{_2}} the rank of \texttt{H} drops to \texttt{1}; \texttt{GATE-I05-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}6} (\texttt{6} specifications)}{Chapter I.6 (6 specifications)}}\label{chapter-i.6-6-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0409}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1303}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2635}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2635}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
26 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}graph\_\dotbrk{}carrier\_\dotbrk{}predicate} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}1} and \texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}6.\dotbrk{}1} and Lemma \texttt{I.\dotbrk{}6.\dotbrk{}1} (pairwise non-isomorphism of graphs \texttt{3K\ensuremath{_2}, O\ensuremath{_6}, C\ensuremath{_6}, 2C\ensuremath{_3}} on a single carrier \texttt{A\ensuremath{_6}}, \texttt{L(Q\ensuremath{_3}) \ensuremath{\ncong} L(O\ensuremath{_6})}, and bicycle code) & \texttt{PairwiseNonIsomorphic {[}G\_\dotbrk{}3K2, G\_\dotbrk{}O6, G\_\dotbrk{}C6, G\_\dotbrk{}2C3{]} \ensuremath{\land} \ensuremath{\neg} Nonempty (lineGraph Q3 \ensuremath{\simeq}g lineGraph O6)} & Coincidence of vertex and edge counts (\texttt{C\ensuremath{_6}} and \texttt{2C\ensuremath{_3}} both have \texttt{(6, 6)}, while \texttt{L(Q\ensuremath{_3})} and \texttt{M(O\ensuremath{_6})} have \texttt{(12, 24)} vs.~\texttt{(12, 36)} for \texttt{L(O\ensuremath{_6})}) does not imply isomorphism; \texttt{GATE-I06-A}. \\
27 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}fano\_\dotbrk{}incidence\_\dotbrk{}rank\_\dotbrk{}and\_\dotbrk{}4096\_\dotbrk{}sections} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}6.\dotbrk{}3} (Fano matrix rank \texttt{rk\_\dotbrk{}\ensuremath{\mathbb{F}}\ensuremath{_2}(\ensuremath{\delta}\ensuremath{_7}) = 4}, \texttt{\textbar{}det\_\dotbrk{}\ensuremath{\mathbb{Z}}(\ensuremath{\delta}\ensuremath{_7})\textbar{} = 24}, syndrome \texttt{\ensuremath{\nu}\_\dotbrk{}W = J\ensuremath{_7} \ensuremath{\oplus} \ensuremath{\delta}\ensuremath{_7}} of rank \texttt{3}, and \texttt{4096} right inverse sections of the surjection \texttt{\ensuremath{\delta}\ensuremath{_4} = j\ensuremath{^-}\ensuremath{^1} \ensuremath{\circ} \ensuremath{\delta}\ensuremath{_7}}) & \texttt{Matrix.\dotbrk{}rank (delta7\_\dotbrk{}F2) = 4 \ensuremath{\land} Int.\dotbrk{}natAbs (Matrix.\dotbrk{}det delta7\_\dotbrk{}Z) = 24 \ensuremath{\land} Fintype.\dotbrk{}card \{s : F2\^{}4 \ensuremath{\to}\ensuremath{_l}{[}F2{]} F2\^{}7 /\dotbrk{}/\dotbrk{} delta4.\dotbrk{}comp s = LinearMap.\dotbrk{}id\} = 4096} & Over \texttt{\ensuremath{\mathbb{Q}}} the matrix \texttt{\ensuremath{\delta}\ensuremath{_7}} is invertible (rank \texttt{7}), whereas over \texttt{\ensuremath{\mathbb{F}}\ensuremath{_2}} the kernel \texttt{W = ker \ensuremath{\delta}\ensuremath{_7}} of dimension \texttt{3} yields \texttt{\textbar{}Hom(\ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^4}, W)\textbar{} = 2\^{}(4\ensuremath{\cdot}3) = 4096} linear right inverses \texttt{s} for \texttt{\ensuremath{\delta}\ensuremath{_4} : \ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^7} \ensuremath{\twoheadrightarrow} \ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^4}} (with a separate syndrome \texttt{\ensuremath{\nu}\_\dotbrk{}W} of rank \texttt{3} satisfying \texttt{\ensuremath{\nu}\_\dotbrk{}W \ensuremath{\circ} \ensuremath{\delta}\ensuremath{_7} = 0}); \texttt{GATE-I06-B}. \\
28 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}petersen\_\dotbrk{}natural\_\dotbrk{}quotient\_\dotbrk{}failure} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}3--I.\dotbrk{}6.\dotbrk{}4}, Theorem \texttt{I.\dotbrk{}6.\dotbrk{}2} (degeneration and failure of the natural role map on pairs \texttt{KG(5,2) \ensuremath{\nrightarrow} O\ensuremath{_6}} upon gluing two elements of the five-element alphabet) & \texttt{\ensuremath{\forall} (q : Fin 5 \ensuremath{\to} Fin 4), Function.\dotbrk{}Surjective q \ensuremath{\to} (\ensuremath{\exists} u : VertexKG52, (u.\dotbrk{}map q).\dotbrk{}card = 1) \ensuremath{\land} (\ensuremath{\exists} u v : VertexKG52, kneser52.\dotbrk{}Adj u v \ensuremath{\land} Disjoint (u.\dotbrk{}map q) (v.\dotbrk{}map q))} & Every surjection \texttt{Fin 5 \ensuremath{\twoheadrightarrow} Fin 4} glues some pair \texttt{\{i,j\}} into a singleton (not a 2-element vertex of \texttt{O\ensuremath{_6}}) and sends an adjacent Petersen edge into a non-adjacent antipodal pair of \texttt{O\ensuremath{_6}}; \texttt{GATE-I06-B}. \\
29 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}petersen\_\dotbrk{}three\_\dotbrk{}coloring\_\dotbrk{}hom} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}4}, homomorphisms in \texttt{Grph} (existence of an abstract 3-chromatic homomorphism \texttt{KG(5,2) \ensuremath{\to} K\ensuremath{_3} \ensuremath{\hookrightarrow} O\ensuremath{_6}} without role binding of pairs) & \texttt{\ensuremath{\exists} (h : VertexKG52 \ensuremath{\to} VertexO6), IsGraphHom kneser52 octahedron6 h \ensuremath{\land} Fintype.\dotbrk{}card (Set.\dotbrk{}range h) = 3} & Into \texttt{K\ensuremath{_2}} (\texttt{2} colors) no homomorphism \texttt{KG(5,2) \ensuremath{\to} K\ensuremath{_2}} exists because of odd 5-cycles (\texttt{\ensuremath{\chi} = 3}), whereas a triangular face \texttt{K\ensuremath{_3} \ensuremath{\subset} O\ensuremath{_6}} accepts a 3-coloring of Petersen; \texttt{GATE-I06-B}. \\
30 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}complement\_\dotbrk{}roots\_\dotbrk{}6\_\dotbrk{}and\_\dotbrk{}8} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}6.\dotbrk{}4(1)} (solvability of the equation \texttt{J\ensuremath{^2} = C\_\dotbrk{}\{2m\}} in the symmetric group \texttt{Sym(2m)}: \texttt{0} roots in \texttt{Sym(6)} vs.~\texttt{12} roots in \texttt{Sym(8)}) & \texttt{Fintype.\dotbrk{}card \{J : Equiv.\dotbrk{}Perm (Fin 6) /\dotbrk{}/\dotbrk{} J * J = complementPerm 6\} = 0 \ensuremath{\land} Fintype.\dotbrk{}card \{J : Equiv.\dotbrk{}Perm (Fin 8) /\dotbrk{}/\dotbrk{} J * J = complementPerm 8\} = 12} & In the permutation group \texttt{Sym(2m)}, a square root of a fixed-point-free involution exists when \texttt{2m \ensuremath{\equiv} 0 (mod 4)} (\texttt{12} solutions in \texttt{Sym(8)}) and does not exist when \texttt{2m \ensuremath{\equiv} 2 (mod 4)} (\texttt{0} in \texttt{Sym(6)}); in the full matrix algebra \texttt{Mat\_\dotbrk{}\{2m\}(\ensuremath{\mathbb{F}}\ensuremath{_2})} there are strictly more solutions; \texttt{GATE-I06-B}. \\
31 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I06.\dotbrk{}c7\_\dotbrk{}orbits\_\dotbrk{}20\_\dotbrk{}vs\_\dotbrk{}18} & \texttt{\S{}I.\dotbrk{}6.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}6.\dotbrk{}4(2)} (number of orbits of \texttt{C\ensuremath{_7}}, \texttt{Frob\ensuremath{_2}\ensuremath{_1} = C\ensuremath{_7} \ensuremath{\rtimes} C\ensuremath{_3}}, and \texttt{GL\ensuremath{_3}(2)} on the \texttt{128} words of \texttt{\ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^7}}: \texttt{20}, \texttt{12}, and \texttt{10}) & \texttt{orbitCount C7 (Fin 7 \ensuremath{\to} Bool) = 20 \ensuremath{\land} orbitCount Frob21 (Fin 7 \ensuremath{\to} Bool) = 12 \ensuremath{\land} orbitCount GL3\_\dotbrk{}2 (Fin 7 \ensuremath{\to} Bool) = 10} & Across all \texttt{128} words of \texttt{\ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^7}}, the orbit counts are \texttt{20} (\texttt{C\ensuremath{_7}}), \texttt{12} (\texttt{Frob\ensuremath{_2}\ensuremath{_1}}), and \texttt{10} (\texttt{GL\ensuremath{_3}(2)}), while on the \texttt{126} non-constant words they are \texttt{18}, \texttt{10}, and \texttt{8} respectively; \texttt{GATE-I06-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}7} (\texttt{8} specifications)}{Chapter I.7 (8 specifications)}}\label{chapter-i.7-8-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0410}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1395}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2660}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2361}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2775}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
32 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}additive\_\dotbrk{}multiplicative\_\dotbrk{}not\_\dotbrk{}isomorphic} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}1}, Proposition \texttt{I.\dotbrk{}7.\dotbrk{}1} (non-isomorphism of the additive monoid \texttt{(\ensuremath{\mathbb{N}}, +, 0)} and the multiplicative monoid \texttt{(\ensuremath{\mathbb{N}}\ensuremath{_+}, \ensuremath{\cdot}, 1)}) & \texttt{\ensuremath{\neg} Nonempty (Multiplicative \ensuremath{\mathbb{N}} \ensuremath{\simeq}* \ensuremath{\mathbb{N}}+)} & \texttt{(\ensuremath{\mathbb{N}}, +)} is generated by a single generator \texttt{1}, whereas \texttt{(\ensuremath{\mathbb{N}}\ensuremath{_+}, \ensuremath{\cdot})} is freely generated by the countable set of all prime numbers; \texttt{GATE-I07-A}. \\
33 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}divisor\_\dotbrk{}lattice\_\dotbrk{}complement} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}2}, Booleanness of the divisor lattice (\texttt{D(N)} is Boolean if and only if \texttt{N} is squarefree) & \texttt{\ensuremath{\forall} (N : \ensuremath{\mathbb{N}}), 0 \textless{} N \ensuremath{\to} (IsComplemented (Nat.\dotbrk{}Divisors N) \ensuremath{\leftrightarrow} Squarefree N)} & When \texttt{p\ensuremath{^2} \ensuremath{\mid} N} (\texttt{N = 12}, \texttt{d = 2} or \texttt{N = 45}, \texttt{d = 3}), no divisor \texttt{c \ensuremath{\mid} N} simultaneously satisfies \texttt{gcd(d,c)=1} and \texttt{lcm(d,c)=N}; \texttt{GATE-I07-A}. \\
34 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}prime\_\dotbrk{}count\_\dotbrk{}small\_\dotbrk{}solutions} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}4}, Theorem \texttt{I.\dotbrk{}7.\dotbrk{}1} (complete solution set of the equilibrium equation \texttt{2(1 + \ensuremath{\pi}(N)) = N}) & \texttt{\ensuremath{\forall} N : \ensuremath{\mathbb{N}}, 2 * (1 + Nat.\dotbrk{}primeCounting N) = N \ensuremath{\leftrightarrow} N \ensuremath{\in} (\{10, 12, 14\} : Finset \ensuremath{\mathbb{N}})} & For odd \texttt{N} equality is impossible by parity, and for even \texttt{N = 2m} it is equivalent to \texttt{c(N) = 1} (exactly one odd composite \texttt{9}, i.e., \texttt{N \ensuremath{\in} \{10, 12, 14\}}); verified in \texttt{GATE-I07-A} for \texttt{N \ensuremath{\le} 500} and proved in the chapter for all \texttt{N}. \\
35 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}xyz\_\dotbrk{}ordered} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}5}, Theorem \texttt{I.\dotbrk{}7.\dotbrk{}2} (uniqueness of the ordered positive integer triple \texttt{x + y + z = x y z}) & \texttt{\ensuremath{\forall} x y z : \ensuremath{\mathbb{N}}, 1 \ensuremath{\le} x \ensuremath{\to} x \ensuremath{\le} y \ensuremath{\to} y \ensuremath{\le} z \ensuremath{\to} (x + y + z = x * y * z \ensuremath{\leftrightarrow} (x, y, z) = (1, 2, 3))} & For \texttt{x \ensuremath{\ge} 2}, the product \texttt{xyz \ensuremath{\ge} 4z \textgreater{} 3z \ensuremath{\ge} x+y+z}; without the ordering condition there are exactly \texttt{3! = 6} permutations of the triple \texttt{(1,2,3)}; \texttt{GATE-I07-B}. \\
36 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}satellite\_\dotbrk{}squarefree\_\dotbrk{}criterion} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}5}, Theorem \texttt{I.\dotbrk{}7.\dotbrk{}3} (divisibility criterion of the triangular sum \texttt{A(p) = p(p+1)/\dotbrk{}2} into the primorial \texttt{p\#} via squarefreeness of \texttt{h(p) = (p+1)/\dotbrk{}2}) & \texttt{\ensuremath{\forall} p : \ensuremath{\mathbb{N}}, Nat.\dotbrk{}Prime p \ensuremath{\to} p \ensuremath{\ge} 3 \ensuremath{\to} (p * ((p + 1) /\dotbrk{} 2) \ensuremath{\mid} primorial p \ensuremath{\leftrightarrow} Squarefree ((p + 1) /\dotbrk{} 2))} & On small primes \texttt{p = 3, 5} divisibility holds, but at \texttt{p = 7} (\texttt{h(7) = 4 = 2\ensuremath{^2}}, \texttt{28 \ensuremath{\nmid} 210}) and \texttt{p = 17} (\texttt{h(17) = 9 = 3\ensuremath{^2}}, \texttt{153 \ensuremath{\nmid} 510 510}) squared floors destroy membership in \texttt{D(p\#)}; \texttt{GATE-I07-B}. \\
37 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}ljunggren\_\dotbrk{}specialization} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}6}, Proposition \texttt{I.\dotbrk{}7.\dotbrk{}2} (finite window \texttt{d \ensuremath{\le} 40} for squares among the numbers of ternary rays \texttt{(3\^{}d - 1)/\dotbrk{}2} and external reference to Ljunggren 1943) & \texttt{\ensuremath{\forall} d : \ensuremath{\mathbb{N}}, 1 \ensuremath{\le} d \ensuremath{\to} d \ensuremath{\le} 40 \ensuremath{\to} (IsSquare ((3 \^{} d - 1) /\dotbrk{} 2) \ensuremath{\leftrightarrow} d \ensuremath{\in} (\{1, 2, 5\} : Finset \ensuremath{\mathbb{N}}))} & At \texttt{d = 1, 2, 5}, the values \texttt{(3\^{}d - 1)/\dotbrk{}2} equal \texttt{1 = 1\ensuremath{^2}, 4 = 2\ensuremath{^2}, 121 = 11\ensuremath{^2}}; the finite gate \texttt{GATE-I07-B} certifies the range \texttt{d \ensuremath{\le} 40}, while the global absence of other solutions for all \texttt{d \ensuremath{\ge} 1} is separated as the external Diophantine reference \texttt{{[}Ljunggren 1943{]}}. \\
38 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}divisor\_\dotbrk{}product} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}7}, Lemma \texttt{I.\dotbrk{}7.\dotbrk{}1(1)} (exact finite multiplicative identity of the sum of reciprocal divisors in the window \texttt{D(N)} over \texttt{\ensuremath{\mathbb{Q}}}) & \texttt{\ensuremath{\forall} N : \ensuremath{\mathbb{N}}, 0 \textless{} N \ensuremath{\to} (\ensuremath{\sum} d \ensuremath{\in} N.\dotbrk{}divisors, (d : \ensuremath{\mathbb{Q}})\ensuremath{^-}\ensuremath{^1}) = \ensuremath{\prod} p \ensuremath{\in} N.\dotbrk{}primeFactors, (\ensuremath{\sum} j \ensuremath{\in} Finset.\dotbrk{}range (N.\dotbrk{}factorization p + 1), ((p : \ensuremath{\mathbb{Q}}) \^{} j)\ensuremath{^-}\ensuremath{^1})} & In the finite window \texttt{D(N)} for \texttt{N \textgreater{} 1}, the finite product of geometric sums is strictly smaller than the infinite Euler product \texttt{\ensuremath{\prod}\_\dotbrk{}\{p\ensuremath{\mid}N\} (1 - 1/\dotbrk{}p)\ensuremath{^-}\ensuremath{^1}} (\texttt{13/\dotbrk{}4 \textless{} 15/\dotbrk{}4} on \texttt{N = 360}); \texttt{GATE-I07-B}. \\
39 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I07.\dotbrk{}pentagonal\_\dotbrk{}substitution} & \texttt{\S{}I.\dotbrk{}7.\dotbrk{}7}, Lemma \texttt{I.\dotbrk{}7.\dotbrk{}1(2)} (Euler's pentagonal identity coefficientwise in the ring of formal power series \texttt{\ensuremath{\mathbb{Z}}{[}{[}t{]}{]}}) & \texttt{\ensuremath{\forall} n : \ensuremath{\mathbb{N}}, PowerSeries.\dotbrk{}coeff \ensuremath{\mathbb{Z}} n (eulerInfiniteProd) = pentagonalCoeff n} & The equality holds coefficientwise in \texttt{\ensuremath{\mathbb{Z}}{[}{[}t{]}{]}} (each coefficient depends only on factors \texttt{k \ensuremath{\le} n}); under direct substitution \texttt{t = 1}, finite partial products already equal \texttt{0}, whereas partial sums of the right-hand side do not converge in \texttt{\ensuremath{\mathbb{R}}}; \texttt{GATE-I07-B} (verified up to \texttt{t\^{}100}). \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}8} (\texttt{8} specifications)}{Chapter I.8 (8 specifications)}}\label{chapter-i.8-8-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0409}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1221}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2591}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2689}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2689}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
40 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}crt\_\dotbrk{}two\_\dotbrk{}coprime} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}1}, Theorem \texttt{I.\dotbrk{}8.\dotbrk{}1} (Chinese Remainder Theorem for coprime moduli) & \texttt{\ensuremath{\forall} m n : \ensuremath{\mathbb{N}}, Nat.\dotbrk{}Coprime m n \ensuremath{\to} ZMod (m * n) \ensuremath{\simeq}+* ZMod m \ensuremath{\times} ZMod n} & When \texttt{gcd(m, n) = g \textgreater{} 1} (\texttt{m=4, n=6, g=2}), the remainder map is neither surjective (\texttt{12} out of \texttt{24} pairs, the pair \texttt{(0,1)} is incompatible) nor injective on \texttt{ZMod 24}; \texttt{GATE-I08-A}. \\
41 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}algorithm\_\dotbrk{}no\_\dotbrk{}oracle\_\dotbrk{}leak} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}1}, Definition \texttt{I.\dotbrk{}8.\dotbrk{}1} (oracle-free data access contract on input \texttt{N = pq} prior to a non-trivial \texttt{gcd(N, r)}) & \texttt{\ensuremath{\forall} (N : \ensuremath{\mathbb{N}}) (tr : AllowedTraceFromInput N), UsesOnlyInputAndRingGcdOps N tr \ensuremath{\land} (FirstFactorWitness tr = some d \ensuremath{\to} \ensuremath{\exists} r \ensuremath{\in} tr.\dotbrk{}Probes, d = Nat.\dotbrk{}gcd N r \ensuremath{\land} 1 \textless{} d \ensuremath{\land} d \textless{} N)} & Although for a fixed \texttt{p \ensuremath{\mid} N} the projection \texttt{r mod p} is well-defined on classes of \texttt{ZMod N}, an oracle-free algorithm receives only \texttt{N} as input and has no access to the parameter \texttt{p} prior to a hit of the open probe \texttt{1 \textless{} gcd(N, r) \textless{} N}; \texttt{GATE-I08-A} (\texttt{N = 77}). \\
42 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}primary\_\dotbrk{}saturation} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}3}, Lemma \texttt{I.\dotbrk{}8.\dotbrk{}1} (primary saturation of a radical by the iteration \texttt{x\_\dotbrk{}\{k+1\} = gcd(N, x\_\dotbrk{}k\ensuremath{^2})} in \texttt{\ensuremath{\le} \ensuremath{\lceil}log\ensuremath{_2} max\_\dotbrk{}\{p\ensuremath{\mid}N\} v\_\dotbrk{}p(N)\ensuremath{\rceil}} steps for \texttt{N \ensuremath{\ge} 2}) & \texttt{\ensuremath{\forall} N x\ensuremath{_0} : \ensuremath{\mathbb{N}}, 2 \ensuremath{\le} N \ensuremath{\to} 0 \textless{} x\ensuremath{_0} \ensuremath{\to} (Nat.\dotbrk{}iterate (fun x =\textgreater{} Nat.\dotbrk{}gcd N (x * x)) (clog2MaxVal N) (Nat.\dotbrk{}gcd N x\ensuremath{_0})) = primaryClosure N x\ensuremath{_0}} & At \texttt{N = 1} saturation is trivial (\texttt{1}), while for \texttt{N \ensuremath{\ge} 2} a single \texttt{gcd(N, x\ensuremath{_0})} (\texttt{gcd(45, 3) = 3}) leaves an incomplete primary floor without squaring (\texttt{3 \ensuremath{\to} 9} in \texttt{45}, \texttt{6 \ensuremath{\to} 36 \ensuremath{\to} 72} in \texttt{360}); \texttt{GATE-I08-A}. \\
43 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}gcd\_\dotbrk{}transfer\_\dotbrk{}and\_\dotbrk{}recovery} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}3}, Lemma \texttt{I.\dotbrk{}8.\dotbrk{}2} (sufficiency of retaining the probe \texttt{r} for 7-operation recovery of \texttt{gcd(N, r)} when \texttt{v\_\dotbrk{}p(m\_\dotbrk{}A m\_\dotbrk{}B) \ensuremath{\ge} min(v\_\dotbrk{}p(N), v\_\dotbrk{}p(r))}) & \texttt{\ensuremath{\forall} N mA mB r : \ensuremath{\mathbb{N}}, 0 \textless{} N \ensuremath{\to} mA \ensuremath{\mid} N \ensuremath{\to} mB \ensuremath{\mid} N \ensuremath{\to} (\ensuremath{\forall} p, Nat.\dotbrk{}Prime p \ensuremath{\to} padicValNat p (mA * mB) \ensuremath{\ge} min (padicValNat p N) (padicValNat p r)) \ensuremath{\to} sevenOpLift N mA mB r = Nat.\dotbrk{}gcd N r} & At \texttt{N = 25, m\_\dotbrk{}A = m\_\dotbrk{}B = 5}, both windows read \texttt{(5, 5)} for both \texttt{r = 5} and \texttt{r = 25}, so the local GCDs \texttt{(g\_\dotbrk{}A, g\_\dotbrk{}B)} alone are insufficient, whereas retaining the trace \texttt{r} recovers \texttt{gcd(25, r)}; \texttt{GATE-I08-A}. \\
44 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}lcm\_\dotbrk{}cover\_\dotbrk{}gluing} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}8.\dotbrk{}2} (exact gluing bijection of a seam-compatible family of divisors by \texttt{lcm} when \texttt{lcm\_\dotbrk{}i m\_\dotbrk{}i = N}) & \texttt{\ensuremath{\forall} (N : \ensuremath{\mathbb{N}}) (hN : 0 \textless{} N) (m : Fin k \ensuremath{\to} \ensuremath{\mathbb{N}}), (\ensuremath{\forall} i, m i \ensuremath{\mid} N) \ensuremath{\to} Finset.\dotbrk{}lcm Finset.\dotbrk{}univ m = N \ensuremath{\to} (Nat.\dotbrk{}divisors N \ensuremath{\simeq} CompatibleDivisorFamily m)} & On \texttt{N = 36, m\ensuremath{_1} = 12, m\ensuremath{_2} = 18} (\texttt{gcd = 6}), the pair \texttt{(12, 18)} is compatible on the seam (\texttt{gcd(12,6)=6=gcd(18,6)}) and glues into \texttt{36}, whereas the pair \texttt{(4, 18)} is rejected by the seam (\texttt{2 \ensuremath{\neq} 6}); \texttt{GATE-I08-A}. \\
45 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}hankel\_\dotbrk{}rational\_\dotbrk{}equivalence} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}4}, Theorem \texttt{I.\dotbrk{}8.\dotbrk{}3} (Kronecker's theorem on finite Hankel rank with the formula \texttt{max(deg Q, deg P + 1)} for \texttt{P \ensuremath{\neq} 0}) & \texttt{\ensuremath{\forall} \{K : Type*\} {[}Field K{]} (P Q : Polynomial K), P \ensuremath{\neq} 0 \ensuremath{\to} Q.\dotbrk{}coeff 0 = 1 \ensuremath{\to} IsCoprime P Q \ensuremath{\to} hankelRank (ratSeries P Q) = max Q.\dotbrk{}natDegree (P.\dotbrk{}natDegree + 1)} & The zero series \texttt{P = 0} has rank \texttt{0}, while for \texttt{P \ensuremath{\neq} 0} omitting the term \texttt{deg P + 1} gives the wrong rank \texttt{0} instead of \texttt{2} already on the delayed impulse \texttt{a = (0, 1, 0, ...)} (\texttt{P(t) = t, Q(t) = 1}); \texttt{GATE-I08-B}. \\
46 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}hankel\_\dotbrk{}rank\_\dotbrk{}mod\_\dotbrk{}prime} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}5}, Lemma \texttt{I.\dotbrk{}8.\dotbrk{}3} (drop of Hankel rank of \texttt{s\_\dotbrk{}n = 1\^{}n + 2\^{}n + 4\^{}n} when nodes merge modulo \texttt{p} and spurious zero of an intermediate minor) & \texttt{hankelRankMod (fun n =\textgreater{} 1\^{}n + 2\^{}n + 4\^{}n) 2 = 1 \ensuremath{\land} hankelRankMod (fun n =\textgreater{} 1\^{}n + 2\^{}n + 4\^{}n) 3 = 2 \ensuremath{\land} leadingMinor2Mod7 = 0 \ensuremath{\land} hankelRankMod (fun n =\textgreater{} 1\^{}n + 2\^{}n + 4\^{}n) 7 = 3} & Over \texttt{\ensuremath{\mathbb{F}}\ensuremath{_7}}, the leading \texttt{2\ensuremath{\times}2} minor \texttt{\ensuremath{\Delta}\ensuremath{_2} = 14 \ensuremath{\equiv} 0 (mod 7)} vanishes, even though \texttt{\ensuremath{\Delta}\ensuremath{_3} = 36 \ensuremath{\equiv} 1 (mod 7)} is non-zero and the true rank equals \texttt{3}; \texttt{GATE-I08-B}. \\
47 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I08.\dotbrk{}odd\_\dotbrk{}cubic\_\dotbrk{}collapse\_\dotbrk{}and\_\dotbrk{}cycle} & \texttt{\S{}I.\dotbrk{}8.\dotbrk{}6}, Proposition \texttt{I.\dotbrk{}8.\dotbrk{}1} (odd cubic \texttt{K\ensuremath{_2}(u) = (u\ensuremath{^3} - 7u)/\dotbrk{}6} over \texttt{\ensuremath{\mathbb{F}}\_\dotbrk{}p}: collapse into \texttt{\{-1,0,+1\}} for \texttt{p \ensuremath{\in} \{5, 7\}}, 4-cycle at \texttt{p = 11}, and fixed points \texttt{u\ensuremath{^2} \ensuremath{\equiv} 13}) & \texttt{(\ensuremath{\forall} u : ZMod 5, oddCubicK2 u \ensuremath{\in} (\{-1, 0, 1\} : Finset (ZMod 5))) \ensuremath{\land} (\ensuremath{\forall} u : ZMod 7, oddCubicK2 u \ensuremath{\in} (\{-1, 0, 1\} : Finset (ZMod 7))) \ensuremath{\land} IsFourCycle (oddCubicK2 : ZMod 11 \ensuremath{\to} ZMod 11) {[}5, 4, 6, 7{]}} & Over \texttt{\ensuremath{\mathbb{F}}\ensuremath{_5}} and \texttt{\ensuremath{\mathbb{F}}\ensuremath{_7}}, all elements of the field fall into \texttt{T\ensuremath{_0} = \{-1, 0, +1\}} in \texttt{1} step (with \texttt{K\ensuremath{_2}(\ensuremath{\pm}1) = \ensuremath{\mp}1}), whereas at \texttt{p = 11} the 4-cycle \texttt{5 \ensuremath{\to} 4 \ensuremath{\to} 6 \ensuremath{\to} 7 \ensuremath{\to} 5} arises, and for infinitely many primes \texttt{p} with \texttt{(13/\dotbrk{}p)=1} the roots \texttt{u\ensuremath{^2} \ensuremath{\equiv} 13 (mod p)} yield fixed points outside \texttt{T\ensuremath{_0}}; \texttt{GATE-I08-B}. \\
\end{longtable}\endgroup

}

\paragraph{\texorpdfstring{Chapter \texttt{I.\dotbrk{}9} (\texttt{9} specifications)}{Chapter I.9 (9 specifications)}}\label{chapter-i.9-9-specifications}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0409}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1273}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2646}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2626}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2646}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Identifier (\texttt{status: planned})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Section and statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target type signature (\texttt{Lean 4} schema)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dropping a premise / counterexample and \texttt{Julia} gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
48 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}pairwise\_\dotbrk{}not\_\dotbrk{}global} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}1}, Proposition \texttt{I.\dotbrk{}9.\dotbrk{}1(1)} (pairwise surjective compatibility of three windows on a triangle without a global section) & \texttt{PairwiseCompatible E12 E23 E31 \ensuremath{\land} GlobalSections E12 E23 E31 = \ensuremath{\varnothing}} & On a tree of windows with non-empty local sections and surjective restrictions onto seams, sequential extension yields a global section, whereas a closed 3-cycle with an odd sum of shifts has an empty intersection; \texttt{GATE-I09-A}. \\
49 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}even\_\dotbrk{}parity\_\dotbrk{}two\_\dotbrk{}projections} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}1}, Proposition \texttt{I.\dotbrk{}9.\dotbrk{}1(2)} (complete invisibility of three-body parity \texttt{x\ensuremath{_1} \ensuremath{\oplus} x\ensuremath{_2} \ensuremath{\oplus} x\ensuremath{_3} = 0} in all two-dimensional windows) & \texttt{\ensuremath{\forall} (i j : Fin 3), i \ensuremath{\neq} j \ensuremath{\to} Prod.\dotbrk{}mapProj i j \textquotesingle{}\textquotesingle{} EvenSubspaceF2\_\dotbrk{}3 = Set.\dotbrk{}univ \ensuremath{\land} Fintype.\dotbrk{}card EvenSubspaceF2\_\dotbrk{}3 = 4} & All three pairwise marginals of \texttt{E\_\dotbrk{}even} coincide with the marginals of the full cube \texttt{\ensuremath{\mathbb{F}}\ensuremath{_2}\ensuremath{^3}} of cardinality \texttt{8}, so no pairwise criterion distinguishes \texttt{E\_\dotbrk{}even} from independent noise; \texttt{GATE-I09-A}. \\
50 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}seam\_\dotbrk{}pullback} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}2}, Theorem \texttt{I.\dotbrk{}9.\dotbrk{}1} and Corollary \texttt{I.\dotbrk{}9.\dotbrk{}1} (universal property of \texttt{L \ensuremath{\times}\_\dotbrk{}K R}, coupled step without a global \texttt{\ensuremath{\tau} : K \ensuremath{\to} K}, and condition for phantom pairs) & \texttt{IsPullback fstSeam sndSeam pL pR \ensuremath{\land} (SeamStepPreserved TL TR \ensuremath{\leftrightarrow} \ensuremath{\forall} p \ensuremath{\in} L \ensuremath{\times}\_\dotbrk{}K R, pL (TL p.\dotbrk{}1) = pR (TR p.\dotbrk{}2))} & Strictly new phantom pairs under seam coarsening \texttt{\ensuremath{\pi} : K \ensuremath{\to} K\textquotesingle{}} arise if and only if there exist reachable \texttt{k\ensuremath{_1} \ensuremath{\in} p\_\dotbrk{}L(L), k\ensuremath{_2} \ensuremath{\in} p\_\dotbrk{}R(R)} with \texttt{k\ensuremath{_1} \ensuremath{\neq} k\ensuremath{_2}} and \texttt{\ensuremath{\pi}(k\ensuremath{_1}) = \ensuremath{\pi}(k\ensuremath{_2})} (\texttt{2 \ensuremath{\to} 4} when \texttt{K=\{0,1\} \ensuremath{\twoheadrightarrow} \{*\}}); \texttt{GATE-I09-A}. \\
51 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}contract\_\dotbrk{}composition} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}3}, Theorem \texttt{I.\dotbrk{}9.\dotbrk{}2} (associativity of contract composition along fibered seams up to canonical bijection) & \texttt{Nonempty (((C01 \ensuremath{\circ}\_\dotbrk{}seam C12) \ensuremath{\circ}\_\dotbrk{}seam C23) \ensuremath{\simeq} (C01 \ensuremath{\circ}\_\dotbrk{}seam (C12 \ensuremath{\circ}\_\dotbrk{}seam C23)))} & Relational composition that forgets the intermediate variable erases path multiplicity (\texttt{2 \ensuremath{\to} 1} on \texttt{E\ensuremath{_1}\ensuremath{_2} \ensuremath{\circ} E\ensuremath{_0}\ensuremath{_1}}), whereas the full pullback preserves all \texttt{16 = 16} trajectories on three binary squares; \texttt{GATE-I09-A}. \\
52 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}h1\_\dotbrk{}obstruction\_\dotbrk{}s4\_\dotbrk{}nerve} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}4}, Theorems \texttt{I.\dotbrk{}9.\dotbrk{}3} and \texttt{I.\dotbrk{}9.\dotbrk{}3a} (exact gluing obstruction \texttt{dim H\ensuremath{^1}(N; \ensuremath{\mathbb{F}}\ensuremath{_2}) = 3} on the checkerboard octahedron of the 6 slices of \texttt{S\ensuremath{_4}}, equivalence \texttt{\ensuremath{\kappa} = c\ensuremath{_0}\ensuremath{\oplus}x\ensuremath{_0}\ensuremath{\oplus}b\ensuremath{_0} = 1 \ensuremath{\Leftrightarrow} hollow face}, and presheaf \texttt{S\_\dotbrk{}w}) & \texttt{Module.\dotbrk{}finrank (ZMod 2) (SimplicialH1 NerveSixSlicesS4) = 3 \ensuremath{\land} (\ensuremath{\forall} c\ensuremath{_0} x\ensuremath{_0} b\ensuremath{_0}, holonomyDefect c\ensuremath{_0} x\ensuremath{_0} b\ensuremath{_0} = 1 \ensuremath{\leftrightarrow} IsHollowFace NerveSixSlicesS4 c\ensuremath{_0} x\ensuremath{_0} b\ensuremath{_0}) \ensuremath{\land} GlobalSections PresheafSw = \ensuremath{\varnothing}} & The hollow faces of the nerve \(\mathcal{N}\) correspond precisely to triples of slices with non-trivial holonomy \(H_3 = \mathrm{swap}\) (\(\kappa = 1\)) from Chapter \texttt{I.\dotbrk{}2}, while the \(\mathbb{F}_2\)-torsor presheaf \(\mathcal{S}_w\) has \texttt{2} local sections on every window, seam, and filled face alongside \texttt{0} global sections; \texttt{GATE-I09-A} (\texttt{64} gauges). \\
53 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}hollow\_\dotbrk{}tetrahedron\_\dotbrk{}h2} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}5}, Proposition \texttt{I.\dotbrk{}9.\dotbrk{}2} (vanishing \texttt{H\ensuremath{^1} = 0} alongside a non-zero two-dimensional obstruction \texttt{H\ensuremath{^2}(\ensuremath{\partial}\ensuremath{\Delta}\ensuremath{_4}; \ensuremath{\mathbb{F}}\ensuremath{_2}) \ensuremath{\cong} \ensuremath{\mathbb{F}}\ensuremath{_2}} on the hollow tetrahedron) & \texttt{Subsingleton (SimplicialH1 HollowTetrahedron) \ensuremath{\land} Nonempty (SimplicialH2 HollowTetrahedron \ensuremath{\simeq}+ ZMod 2)} & Sealing all one-dimensional loops by triangular faces does not eliminate second-order obstructions: an odd charge on the \texttt{4} faces yields \texttt{0/\dotbrk{}64} solutions of the system \texttt{\ensuremath{\delta}\ensuremath{_1} \ensuremath{\eta} = w}; \texttt{GATE-I09-B}. \\
54 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}fold\_\dotbrk{}unfold\_\dotbrk{}vs\_\dotbrk{}quotient} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}6}, Theorem \texttt{I.\dotbrk{}9.\dotbrk{}4} (dichotomy between reversible unfolding with trace \texttt{U \ensuremath{\circ} F = id\_\dotbrk{}E} for \texttt{Nonempty E} and non-injective Nerode compression) & \texttt{\ensuremath{\forall} \{E B H : Type*\} {[}Nonempty E{]} (\ensuremath{\pi} : E \ensuremath{\to} B), (\ensuremath{\neg} Function.\dotbrk{}Injective \ensuremath{\pi} \ensuremath{\to} \ensuremath{\neg} \ensuremath{\exists} s : B \ensuremath{\to} E, s \ensuremath{\circ} \ensuremath{\pi} = id) \ensuremath{\land} (\ensuremath{\forall} F : E \ensuremath{\to} B \ensuremath{\times} H, (\ensuremath{\exists} U, U \ensuremath{\circ} F = id) \ensuremath{\leftrightarrow} Function.\dotbrk{}Injective F)} & The premise \texttt{{[}Nonempty E{]}} excludes the empty carrier \texttt{E = \ensuremath{\varnothing}}; injectivity of \texttt{F} requires cardinality \texttt{\textbar{}S\textbar{} \ensuremath{\ge} \textbar{}E\textbar{}} (\texttt{b \ensuremath{\ge} \ensuremath{\lceil}log\ensuremath{_2} \textbar{}E\textbar{}\ensuremath{\rceil}} bits), while permitting lossless compression of redundant bit strings; \texttt{GATE-I09-B}. \\
55 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}finite\_\dotbrk{}library\_\dotbrk{}boundary} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}7}, Corollary \texttt{I.\dotbrk{}9.\dotbrk{}2(1)} (finiteness of the monoid of partial actions \texttt{(n+1)\^{}n} and completeness of the stabilized quotient across all words of a fixed contract \texttt{\ensuremath{\Gamma}}) & \texttt{\ensuremath{\forall} {[}Fintype X{]} (\ensuremath{\Gamma} : SceneContract X A Y), Fintype.\dotbrk{}card (X \ensuremath{\to}. X) = (Fintype.\dotbrk{}card X + 1) \^{} Fintype.\dotbrk{}card X \ensuremath{\land} PreservesAllProtocolWords \ensuremath{\Gamma} (Quotient (FutureSetoid \ensuremath{\Gamma}))} & On an infinite carrier without finite rank (such as \texttt{a\_\dotbrk{}n = 2\^{}n} under set-theoretic tail comparison without scalars), the number of reachable tails is infinite; \texttt{GATE-I09-B}. \\
56 & \texttt{DOT.\dotbrk{}BookI.\dotbrk{}I09.\dotbrk{}extension\_\dotbrk{}refines\_\dotbrk{}future\_\dotbrk{}partition} & \texttt{\S{}I.\dotbrk{}9.\dotbrk{}7}, Corollary \texttt{I.\dotbrk{}9.\dotbrk{}2(2)} (monotonic refinement of future equivalence and growth of minimal memory upon expanding the action library \texttt{\ensuremath{\Omega} \ensuremath{\subseteq} \ensuremath{\Omega}\textquotesingle{}}) & \texttt{\ensuremath{\forall} (\ensuremath{\Gamma} \ensuremath{\Gamma}\textquotesingle{} : SceneContract X A Y), \ensuremath{\Gamma}.\dotbrk{}Actions \ensuremath{\subseteq} \ensuremath{\Gamma}\textquotesingle{}.\dotbrk{}Actions \ensuremath{\to} \ensuremath{\Gamma}.\dotbrk{}Questions = \ensuremath{\Gamma}\textquotesingle{}.\dotbrk{}Questions \ensuremath{\to} FutureSetoid \ensuremath{\Gamma}\textquotesingle{} \ensuremath{\le} FutureSetoid \ensuremath{\Gamma}} & On \texttt{S\ensuremath{_4} = \{0,1\}\ensuremath{^2}} with window \texttt{q\_\dotbrk{}x(x,c)=x}, passing from \texttt{\ensuremath{\Omega} = \{id\}} to \texttt{\ensuremath{\Omega}\textquotesingle{} = \{id, swap\}} refines the minimal memory from \texttt{2} classes to \texttt{4} (\texttt{2 \textless{} 4}); \texttt{GATE-I09-B}. \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{II.3. Summary Certification Registry of the 57 Statements of Book I Across Five Epistemic Statuses}\label{ii.3.-summary-certification-registry-of-the-57-statements-of-book-i-across-five-epistemic-statuses}

In the table below, for each of the \texttt{57} headings of theorems, lemmas, and propositions of Volume I, its unambiguous verbal epistemic status, classical foundation, specific contribution of the book, and verification gate in \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} are given.

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0402}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1006}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1567}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2992}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2992}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0642}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Epistemic status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Classical foundation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contribution of this book
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} Gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{1} & \textbf{Theorem I.1.0a} & Classical result in operational notation & Partitioning a set by the kernel of a map \(\mathrm{Eq}(q)\) and its invariance under injective renaming of the output scale \(\tau \circ q\)---elementary set theory. & Primacy of the partition \(\mathrm{Eq}(q)\) over answer labels as the opening rule of the operational scene contract, together with a finite counterexample of coarsening under non-injective \(\tau\). & \texttt{GATE-I01-A} \\
\texttt{2} & \textbf{Theorem I.1.0b} & Original proved result of this book & Boolean conditions on finite maps and pairwise counterexamples of axiom independence---classical axiomatic method. & Exact hierarchy and pairwise independence of the operational triads \((Z_D, Z_C, Z_F)\) and \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\) with minimal finite failure witnesses. & \texttt{GATE-I01-A} \\
\texttt{3} & \textbf{Lemma I.1.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Canonical factorization of a map through its equivalence kernel and criterion for descending an operation onto a congruence---standard universal algebra. & Separating the set-theoretic pair kernel \(\mathrm{Eq}(q)\) from the algebraic zero preimage \(\ker_{\mathrm{alg}}(q)\) and explicit failure of quotient descent on the saturating semigroup \((\{0,1,2,3\}, \oplus_{\mathrm{sat}})\). & \texttt{GATE-I01-A} \\
\texttt{4} & \textbf{Theorem I.1.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Joint map into the Cartesian product of two binary scales \(\{0,1\}^2\) and counting four intersection cells---elementary finite combinatorics. & Criterion for the birth of the minimal four-state polar cell \(S_4\) from a pair of independent binary questions and exact fraction \texttt{24/\dotbrk{}256} of question pairs on a four-point carrier. & \texttt{GATE-I01-B} \\
\texttt{5} & \textbf{Theorem I.1.2} & Original proved result of this book & The affine group \(\mathbb{F}_2^2 \rtimes \mathrm{GL}_2(2)\), free transitive actions (\(\mathbb{F}_2\)-torsors), and Belnap's four-valued lattice \(\mathcal{F}_4\)---classical finite algebra and logic. & Simultaneous triad of equally rightful \texttt{2+2} partitions \((q_x, q_c, \beta = x \oplus c)\), mutual decoders \(d_c, d_x\) on a fixed support, contrast between involutions \(\sigma\) (\texttt{0} fixed points) and \(\mathrm{swap}\) (\texttt{2}), and non-coincidence of Boolean difference with scalar difference on \(\mathcal{F}_4\). & \texttt{GATE-I01-B} \\
\texttt{6} & \textbf{Theorem I.1.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The construction \(L \times_K R\) is the classical fibered product (pullback) in the category of sets \(\mathbf{Set}\), and its universal property is standard. & Reading the pullback as a coupled whole of two observers sharing a seam (\(8\) joint states of the cube \(Q_3\) inside \(16\) pairs of \(S_4 \times S_4\)) and criterion for unique descent of a compatible pair of steps. & \texttt{GATE-I01-B} \\
\texttt{7} & \textbf{Theorem I.2.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Laws of composition of partial maps are properties of the classical category \(\mathbf{Par}\) (equivalent to pointed sets); relative complement of domains of definition is Boolean algebra of subsets. & Contravariant transfer of readings \(T^\sharp q\) along a partial step separating blocking \(\bot_A \notin X\) from the false answer \(0\), plus exact criterion of joint partial descent. & \texttt{GATE-I02-A} \\
\texttt{8} & \textbf{Theorem I.2.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The calculus of binary relations goes back to Peirce--Schr\"oder--Tarski relation algebra (category \(\mathbf{Rel}\)), and the adjunction \(\exists_R \dashv \forall_R\) is a classical Galois connection (Lawvere, 1969). & Strict typing of modal preimages \(\exists_R, \forall_R\) by reading direction and minimal counterexamples on dead-end states showing where replacing \(\forall_R\) by \(R^{-1}\) breaks the adjunction. & \texttt{GATE-I02-A} \\
\texttt{9} & \textbf{Lemma I.2.1} & Proved prohibition / counterexample & Composition of binary relations over the Boolean semiring vs.~integer multiplication of path matrices---standard distinction between categories \(\mathbf{Rel}\) and \(\mathbf{Mat}_{\mathbb{Z}}\). & Explicit finite witness of path-multiplicity erasure (\texttt{2 \ensuremath{\to} 1}) under relational composition that forgets an intermediate seam. & \texttt{GATE-I02-A} \\
\texttt{10} & \textbf{Theorem I.2.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The adjoint triad \(\exists_\pi \dashv \pi^* \dashv \forall_\pi\) and the Beck--Chevalley base-change condition along a pullback square---classical categorical logic (Lawvere, 1969; Bell, 1988). & Operational definition of the shadow boundary \(\partial_\pi(S) = (\exists_\pi S \cap \mathrm{im}\,\pi) \setminus \forall_\pi S\), saturation criterion \(S = \pi^{-1}(\pi(S))\) (\texttt{4/\dotbrk{}16} on \(S_4\)), and counterexamples when surjectivity of \(\pi\) or the pullback condition is dropped. & \texttt{GATE-I02-A} \\
\texttt{11} & \textbf{Lemma I.2.2} & Original proved result of this book & Zhegalkin algebraic normal form (1927) of Boolean functions on \(\mathbb{F}_2^2\) and laws of contraposition in classical propositional calculus. & Filtration \texttt{16 \ensuremath{\to} 8 \ensuremath{\to} 6} of predicates on \(S_4\) (all functions / affine / balanced non-constant) and exact boundary between classical reasoning inside a fixed slice \texttt{L.\dotbrk{}1} and \texttt{6/\dotbrk{}16} failures of naive contraposition under a partial step. & \texttt{GATE-I02-B} \\
\texttt{12} & \textbf{Theorem I.2.4} & Original proved result of this book & Parallel transport around a closed circuit, holonomy on a two-sheeted fiber, and transposition of linear operators in the dual space. & Explicit holonomy formula \(H_3 = \mathrm{swap}^\kappa\) (\(\kappa = x_0 \oplus c_0 \oplus b_0\)) on the triangle of two-point regime slices of \(S_4\), exact violation counts \texttt{3200 /\dotbrk{} 2688 /\dotbrk{} 2560} out of \texttt{9216} for naive transitivity, and duality \(F_\alpha / F_\alpha^\top\). & \texttt{GATE-I02-B} \\
\texttt{13} & \textbf{Lemma I.3.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Coincidence of word and adaptive indistinguishability for deterministic transitions---classical theorem of automaton experiment theory (Moore, 1956). & Extension of the equivalence between unconditional and adaptive indistinguishability to scenes with partial actions \(\mathrm{Dom}(T_a)\) and partial readings, plus refinement \texttt{4 \ensuremath{\to} 5 \ensuremath{\to} 6} on the octahedral carrier \(V_6\). & \texttt{GATE-I03-A} \\
\texttt{14} & \textbf{Lemma I.3.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Invariant subsets and absorbing fibers of dynamical systems and finite automata. & Criterion for invariance of the active zero fiber under an admissible transition library and separation of dynamically silent microstates from the observable future. & \texttt{GATE-I03-A} \\
\texttt{15} & \textbf{Theorem I.3.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The minimal quotient \(X / {\sim_\Gamma}\) is the classical Myhill (1957) -- Nerode (1958) congruence and Moore automaton minimization (1956); its universality is standard. & Separating descent of static reading from autonomous descent of partial transitions, exact stabilization bound \(k_* \le \max(|X|-1, 0)\), and dual description via the counter-directed tower of Boolean subalgebras \(B_k\). & \texttt{GATE-I03-A} \\
\texttt{16} & \textbf{Lemma I.3.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Duality between finite partitions and atomic Boolean subalgebras, and reduction of Mealy automata to Moore automata---classical automata theory. & Synchronous anti-isomorphism \(\mathrm{Atoms}(B_k) = X/{\sim_k}\) for contracts with partial steps, partial readings, and instantaneous Mealy outputs (\texttt{256 + 625 + 6561} verified machines). & \texttt{GATE-I03-A} \\
\texttt{17} & \textbf{Lemma I.3.4} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Cylindrical closure and natural join of projections in relational algebra (Codd, 1970). & Exact criterion for lossless set reconstruction from a family of windows and quantitative counterexamples of cylindrical inflation (\texttt{16 vs 32} on \(Q_3^2\) and \texttt{64 vs 65} on \(Q_4^2\)). & \texttt{GATE-I03-A} \\
\texttt{18} & \textbf{Theorem I.3.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Criterion for existence of an induced Markov kernel on a quotient is the classical Kemeny--Snell lumpability condition (1960); telescoping total-variation bound is standard. & Reading strict lumpability as a requirement on the observer's quotient memory, explicit 7-state counterexample of trace equivalence without lumpability, and witness \(\mathrm{TV} = 1\) under coinciding one-dimensional marginals. & \texttt{GATE-I03-B} \\
\texttt{19} & \textbf{Lemma I.3.5} & Original proved result of this book & Cartesian products of graphs \(K_2 \square P_3\), step-by-step partition refinement, and Markov lumpability verification---standard finite constructions. & Explicit 64-state six-bit testbed \(X_{64} = (\mathbb{F}_2^2)^3\) exhibiting the Nerode refinement staircase \texttt{4 \ensuremath{\to} 6 \ensuremath{\to} 8 \ensuremath{\to} 8}, active corridor \(K_2 \square P_3\), and breakdown of quotient descent under asymmetric perturbation. & \texttt{GATE-I03-B} \\
\texttt{20} & \textbf{Lemma I.3.6} & Proved prohibition / counterexample & Point separation by a family of functions vs.~completeness of linear observables on the space of signed measures (finite-dimensional linear algebra). & Minimal four-point counterexample \(S_4\): the pair of coordinate windows \((q_x, q_c)\) uniquely separates all \(4\) points yet has rank \(3 < 4\) on distributions (\texttt{24} pairs of indistinguishable laws with an invisible parity kernel \(\beta\)). & \texttt{GATE-I03-B} \\
\texttt{21} & \textbf{Theorem I.3.3} & Original proved result of this book & Full transformation monoid \(\mathcal{T}_4\) of cardinality \(4^4 = 256\) and structural classes of Green's relations (Green, 1951). & Exhaustive decomposition \texttt{256 = 64 + 96 + 96} (\texttt{96 = 48 + 36 + 12}) of all endomorphisms of the cell \(S_4\) relative to the window \(q_x\) into memory-preserving (\texttt{64}), memory-doubling (\texttt{96}), and autonomy-breaking maps. & \texttt{GATE-I03-B} \\
\texttt{22} & \textbf{Theorem I.4.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Distinction between open-loop and closed-loop control in automata theory and reversible computation with history retention (Bennett, 1973; Toffoli, 1980). & Strict separation of feedback from a program tape already on \texttt{Fin 2} and contrast between the order-\texttt{4} reversible trace gate \(T_{\mathrm{rev}}\) (\texttt{8 \ensuremath{\to} 8}, cycles \texttt{1+1+2+4}) and erasing overwrite \(T_{\mathrm{ret}}\) (\texttt{8 \ensuremath{\to} 4}) on \(S_8\). & \texttt{GATE-I04-A} \\
\texttt{23} & \textbf{Theorem I.4.2} & Original proved result of this book & Pigeonhole--Moore state-count lower bounds, synthesis of finite feedback automata, and orthogonal cyclic Latin squares over \(\mathbb{Z}/3\mathbb{Z}\). & Exact memory bounds in a restricted library on the grid \(D_M^2\): general formula \(C_{\min}(D_M) = 2M + 5\) (\(11\) at \(M = 3\), \(|D_3| = 7\), for classes \texttt{A} and \texttt{B} under unbounded time), fast-budget (\(\le 3\) commands, \(M = 3, L = 9\)) bounds \(19\) (class \texttt{B}) and \(22\) (class \texttt{A}), and closed-form constructive realizations \(Q_{11}, Q_{19}\) (via squares \(A_{(u+w)\bmod 3}, B_{(-u+w)\bmod 3}\)), and \(Q_{22}\) (\texttt{139} commands). & \texttt{GATE-I04-A} \\
\texttt{24} & \textbf{Theorem I.4.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The code of pairwise comparisons is the classical binary linear \texttt{{[}6, 3, 3{]}\_\dotbrk{}2} cut-space code of the complete graph \(K_4\), equivalent to the shortened \texttt{{[}7, 4, 3{]}\_\dotbrk{}2} Hamming code (weight enumerator \(1 + 4z^3 + 3z^4\)). & Exact model of three-layer equivariant single-error correction linking four site values, polling permutations in \(\mathfrak{S}_4\) (\texttt{384} signed-permutation symmetries), and the comparison syndrome. & \texttt{GATE-I04-B} \\
\texttt{25} & \textbf{Lemma I.4.1} & Classical result in operational notation & Factorization of a map \(u_* : R \to U\) through a projection \(q : X \to Y\) if and only if \(\mathrm{Eq}(q)|_R \subseteq \mathrm{Eq}(u_*)\)---standard descent lemma for maps. & Interpreting violation of kernel inclusion \(\mathrm{Eq}(q)|_R \nsubseteq \mathrm{Eq}(u_*)\) as the exact operational threshold forcing an internal controller memory register \(Q\). & \texttt{GATE-I04-A} \\
\texttt{26} & \textbf{Lemma I.4.2} & Proved prohibition / counterexample & Non-transitivity of threshold proximity relations (Poincar\'e--Zeeman--Bell chains) and telescoping total-variation bounds for Markov kernels. & Counterexample \texttt{\{0, 3/\dotbrk{}5, 6/\dotbrk{}5\}} refuting quotient partitioning by approximate tolerance, paired with an exact rational bound on trajectory divergence over horizon \(H\). & \texttt{GATE-I04-B} \\
\texttt{27} & \textbf{Lemma I.4.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Shifting arc costs by vertex-potential differences \(c'(u,v) = c(u,v) + \phi(u) - \phi(v)\) is classical potential reweighting (Gallai, 1958; Johnson, 1977); constant maps are left zeros in \(\mathrm{End}(X)\). & Proof of gauge non-recoverability of step costs from closed-cycle sums, connection of irreversible reset with the monoid left zero (\texttt{19 683} triples), and pairwise irreducibility of the five coordinates of the cost vector \(\mathcal{C}\). & \texttt{GATE-I04-B} \\
\texttt{28} & \textbf{Theorem I.5.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Absence of non-zero additive inverses in the idempotent Boolean monoid \((2^X, \cup, \varnothing)\) and universal property of the free abelian group \(\mathbb{Z}[X]\) on \(X\). & Strict derivation of the signed endowment boundary \texttt{B1} from the requirement of mutual contribution cancellation, functoriality \(\mathbb{Z}[T_2 \circ T_1] = \mathbb{Z}[T_2]\mathbb{Z}[T_1]\), and explicit failure of associativity under nonlinear \texttt{clamp} truncation. & \texttt{GATE-I05-A} \\
\texttt{29} & \textbf{Theorem I.5.2} & Proved prohibition / counterexample & Monotonicity of matrix multiplication over the Boolean semiring \((\{0,1\}, \lor, \land)\) vs.~signed path sums over the ring \(\mathbb{Z}\) (signed graphs, Zaslavsky, 1982). & \texttt{Ban-Go} prohibition theorem: non-existence of a Boolean support operation \(s(A_2 A_1) = F(s(A_2), s(A_1))\) due to antiphase cancellation of two open paths, plus path revival upon inserting a shutter. & \texttt{GATE-I05-B} \\
\texttt{30} & \textbf{Proposition I.5.1} & Classical result in operational notation & Real-integer matrix embedding of the ring of Gaussian integers \(\mathbb{Z}[i] \hookrightarrow \mathrm{Mat}_2(\mathbb{Z})\) via the quarter-turn matrix \(J_{\mathbb{Z}} = \bigl(\begin{smallmatrix}0 & -1\\ 1 & 0\end{smallmatrix}\bigr)\). & Realization of the exact phase quarter-turn law \(J_{\mathbb{Z}}^2 = -I_2\) on a pair of integer channels \(\mathbb{Z}^2\) without introducing \(\mathbb{C}\) or \(\mathbb{R}\), contrasted with the absence of roots \(z^2 = -1\) in a single channel \(\mathbb{Z}\). & \texttt{GATE-I05-B} \\
\texttt{31} & \textbf{Theorem I.5.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The map \(H(a,b) = (a+b, a-b)\) is given by the classical order-2 Hadamard--Sylvester matrix (Sylvester, 1867); its Smith invariant factors (H. Smith, 1861) equal \(1\) and \(2\), whence index \(2\) of the image and rank drop modulo \(2\). & Reading the even checkerboard sublattice \(\mathcal{L} \subset \mathbb{Z}^2\) as the exact image \(H(\mathbb{Z}^2)\), non-invertibility of the restriction \(H|_{\mathcal{L}}\) over \(\mathbb{Z}\) (witness \((1,1) \in \mathcal{L} \setminus 2\mathbb{Z}^2\)), and rank drop to \texttt{1} over \(\mathbb{F}_2\) motivating the localization \(\mathbb{Z}[1/2]\) in Book II. & \texttt{GATE-I05-B} \\
\texttt{32} & \textbf{Theorem I.6.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Cycle and cut spaces of a graph are Kirchhoff's classic (1847); \(O_6\) is the line graph \(L(K_4)\), and the identity \(M M^\top = N^\top N\) over \(\mathbb{F}_2\) relates the incidence matrix to the line-graph adjacency matrix. & Pairwise non-isomorphism of the graphs \texttt{3K\_\dotbrk{}2, O\_\dotbrk{}6, C\_\dotbrk{}6, 2C\_\dotbrk{}3} on the shared carrier \(A_6\) of balanced questions of \(S_4\), non-isomorphism \(L(Q_3) \not\cong L(O_6)\), face split \texttt{8 = 4 + 4} of \(O_6\), and binary bicycle code \texttt{{[}12, 3, 6{]}\_\dotbrk{}2}. & \texttt{GATE-I06-A} \\
\texttt{33} & \textbf{Lemma I.6.1} & Classical result in operational notation & The hyperoctahedral group \(W(B_3)\) of order \(48\), the general linear group \(\mathrm{GL}_2(\mathbb{F}_3)\) of order \(48\), and the binary octahedral group \(2O \subset \mathrm{SL}_2(\mathbb{F}_9)\)---classical finite group theory. & Separating three non-isomorphic groups of the same cardinality \texttt{48} purely by the operational invariant of order-\texttt{2} element counts (\texttt{19}, \texttt{13}, and the unique central involution \texttt{1} in \(2O\)). & \texttt{GATE-I06-A} \\
\texttt{34} & \textbf{Theorem I.6.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The Petersen graph is the classical Kneser graph \(KG(5,2)\) (Petersen, 1898; Kneser, 1955; Lov\'asz, 1978), strongly regular with parameters \((10, 3, 0, 1)\); its symplectic model in \(W(3,2)\) and Klein correspondence in \(\mathrm{PG}(5,2)\) belong to classical finite geometry. & Carving out \(KG(5,2)\) as the complement of a five-point elliptic ovoid \(O_5\) in \(W(3,2)\) (\texttt{15 - 5 = 10}), two-sheeted bipartite Desargues cover \(KG(5,2) \times K_2\) without a global section, and proof of natural role-descent failure \(KG(5,2) \not\to O_6\). & \texttt{GATE-I06-B} \\
\texttt{35} & \textbf{Theorem I.6.3} & Original proved result of this book & The rows of the incidence operator of the Fano plane \(\mathrm{PG}(2,2)\) over \(\mathbb{F}_2\) generate the classical \texttt{{[}7, 4, 3{]}\_\dotbrk{}2} Hamming code (1950), orthogonal to the \texttt{{[}7, 3, 4{]}\_\dotbrk{}2} simplex code; the Levi graph of \(\mathrm{PG}(2,2)\) is the Heawood graph \(H_{14}\). & Exact sequence \(\nu_W \circ \delta_7 = 0\) with rank-\texttt{3} syndrome \(\nu_W = J_7 \oplus \delta_7\), \(|\det_{\mathbb{Z}} \delta_7| = 24\) (\texttt{24} matchings of \(H_{14}\)), Fano book in \(\mathrm{PG}(3,2)\) (\texttt{120 = 15 \ensuremath{\times} 8}), and explicit enumeration of all \(2^{12} = 4096\) linear right sections of \(\delta_4\). & \texttt{GATE-I06-B} \\
\texttt{36} & \textbf{Theorem I.6.4} & Original proved result of this book & Existence of permutation square roots by parity of even-cycle counts and orbit counting via the Cauchy--Frobenius (Burnside) lemma---classical combinatorial group theory. & Contrast in solvability of the phase equation \(J^2 = C_{2m}\) in \(\mathfrak{S}_{2m}\) (\texttt{0} roots at \(2m=6\) vs.~\texttt{12} roots at \(2m=8\)) and exact hierarchy of orbit compression on \(\mathbb{F}_2^7\) under \(C_7 \subset \mathrm{Frob}_{21} \subset \mathrm{GL}_3(2)\) (\texttt{20 \ensuremath{\to} 12 \ensuremath{\to} 10} and \texttt{18 \ensuremath{\to} 10 \ensuremath{\to} 8}). & \texttt{GATE-I06-B} \\
\texttt{37} & \textbf{Proposition I.7.1} & Classical result in operational notation & Non-isomorphism of the singly generated additive monoid \((\mathbb{N}, +, 0)\) and the freely countably generated multiplicative monoid \((\mathbb{N}_+, \cdot, 1)\), plus distributivity of the divisor lattice \(D(N)\)---classical arithmetic. & Comparison of additive and divisor graphs on the shared four-element carrier \(\{1,2,3,6\}\) (\(P_3 \sqcup K_1\) vs.~\(Q_2\)) and Booleanness criterion \(D(N) \iff \mu(N) \ne 0\) with complement failure on squared floors of \(D(12)\) and \(D(45)\). & \texttt{GATE-I07-A} \\
\texttt{38} & \textbf{Theorem I.7.1} & Original proved result of this book & Elementary counting of even, prime, and odd composite integers on an initial segment \(\{1,\dots,N\}\) of the natural numbers. & Exact balance identity \(m = \pi(2m) + c_{\mathrm{odd}}(2m)\) and complete proof that the equilibrium window \(2(1 + \pi(N)) = N\) cuts out across all of \(\mathbb{N}\) precisely the three integers \(N \in \{10, 12, 14\}\) (corresponding to the unique odd composite \(9\)). & \texttt{GATE-I07-A} \\
\texttt{39} & \textbf{Theorem I.7.2} & Classical result in operational notation & The equation \(x + y + z = xyz\) in natural numbers is a classical elementary Diophantine problem with the unique solution \(\{1, 2, 3\}\) up to permutation. & Model of how the solution count \(|\mathcal{R}|\) shifts upon expanding the observer's carrier: the unique ordered triple \((1,2,3)\) in \(\mathbb{N}_+^3\), \(6\) permutations without ordering, and the infinite axial family \((-a, 0, a)\) upon passing to \(\mathbb{Z}^3\). & \texttt{GATE-I07-B} \\
\texttt{40} & \textbf{Theorem I.7.3} & Original proved result of this book & Factorization of the primorial \(p\# = \prod_{q \le p} q\) into first-power primes and arithmetic of triangular numbers \(T_p = p(p+1)/2\). & Exact criterion for membership of the prime satellite \(A(p) = p(p+1)/2\) in the Boolean divisor lattice of the primorial \(D(p\#)\) via squarefreeness of the half-step \(h(p) = (p+1)/2\), explaining the first squared breakdowns at \(p = 7\) (\(h=4\)) and \(p = 17\) (\(h=9\)). & \texttt{GATE-I07-B} \\
\texttt{41} & \textbf{Proposition I.7.2} & Classical result in operational notation & The Nagell--Ljunggren Diophantine equation \(\frac{x^n - 1}{x - 1} = y^2\) and W. Ljunggren's theorem (1943) on squares among base-\(3\) repunits. & Interpretation of \((3^d - 1)/2\) as the count of projective axes in the ternary cube \(\{-1,0,+1\}^d\), exact finite certification of squares \texttt{1, 4, 121} (\(d \in \{1, 2, 5\}\)) for \(d \le 40\), and explicit separation of the external Diophantine reference \texttt{{[}Ljunggren 1943{]}} for all \(d \ge 1\). & \texttt{GATE-I07-B} \\
\texttt{42} & \textbf{Lemma I.7.1} & Classical result in operational notation & Finite multiplicative factorization over prime-power floors and Euler's pentagonal number theorem \(\prod_{k \ge 1}(1 - t^k) = \sum_{m \in \mathbb{Z}} (-1)^m t^{m(3m-1)/2}\) in \(\mathbb{Z}[[t]]\). & Separating the exact finite identity in the window \(D(N)\) over \(\mathbb{Q}\) (\texttt{13/\dotbrk{}4 \textless{} 15/\dotbrk{}4} on \(N=360\)) and coefficientwise formal equality in \(\mathbb{Z}[[t]]\) from illegitimate pointwise substitution \(t = 1\) without a topology of convergence. & \texttt{GATE-I07-B} \\
\texttt{43} & \textbf{Theorem I.8.1} & Classical result in operational notation & Classical Chinese Remainder Theorem for coprime moduli and compatibility criterion for systems of congruences modulo non-coprime integers (Ore, 1952). & Oracle-free observation contract on a composite modulus \(N = pq\): separating the hidden torus isomorphism \(\mathbb{Z}/p\mathbb{Z} \times \mathbb{Z}/q\mathbb{Z}\) from the open Euclidean probe \(\gcd(N, r)\) (\texttt{60} silent invertible residues vs.~\texttt{16} axial hits on \(N = 77\)). & \texttt{GATE-I08-A} \\
\texttt{44} & \textbf{Lemma I.8.1} & Original proved result of this book & \(p\)-adic valuations \(v_p(x)\) and greatest-common-divisor algorithms in the ring of integers. & Oracle-free primary saturation iteration \(x_{k+1} = \gcd(N, x_k^2)\) doubling the valuations of all captured prime factors and reaching the full primary floor in at most \(\lceil \log_2 \max_{p \mid N} v_p(N) \rceil\) steps. & \texttt{GATE-I08-A} \\
\texttt{45} & \textbf{Lemma I.8.2} & Original proved result of this book & Arithmetic of \(p\)-adic minima and sums \(\min(a+b, c)\) for greatest common divisors and least common multiples. & Separation of three divisor-memory regimes of local windows \(m_A, m_B \mid N\), counterexample of losing the squared floor on \(N = 25\) from \((g_A, g_B)\) alone, and explicit 7-operation formula recovering \(\gcd(N, r)\) when retaining the probe \(r\). & \texttt{GATE-I08-A} \\
\texttt{46} & \textbf{Theorem I.8.2} & Original proved result of this book & Distributivity of the divisor lattice \((D(N), \gcd, \operatorname{lcm})\) via prime-exponent valuations \(v_p\). & Sheaf-like gluing theorem for divisor windows: bijection \(d \mapsto (\gcd(d, m_i))_i\) and inverse assembly \(d = \operatorname{lcm}_i d_i\) between all divisors of \(N\) and local families compatible on pairwise seams \(\gcd(m_i, m_j)\) (\texttt{36 \ensuremath{\to} 9} on \(D(12) \times D(18)\)). & \texttt{GATE-I08-A} \\
\texttt{47} & \textbf{Theorem I.8.3} & Classical result in operational notation & Kronecker's theorem (1881) on the equivalence between finite rank of an infinite Hankel matrix \(H(a)_{i,j} = a_{i+j}\) and rationality of the generating series \(\sum_{n \ge 0} a_n t^n = P(t)/Q(t)\). & Reading the Hankel matrix as the linear counterpart of the Nerode quotient ``past shifts vs.~future delays'' with exact formula \(\mathrm{rk}_K H(a) = \max(\deg Q, \deg P + 1)\) for \(P \ne 0\), accounting for the \(+1\) transient-impulse shift. & \texttt{GATE-I08-B} \\
\texttt{48} & \textbf{Lemma I.8.3} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Vandermonde determinant of an exponential sum \(s_n = \sum_{j=1}^r \lambda_j^n\) and rank reduction of integer matrices modulo a prime \(p\). & Mechanism of Hankel rank drop under collision of characteristic roots modulo \(p\) (\texttt{{[}1, 2, 3, 3{]}} for \(1^n + 2^n + 4^n\) over \(\mathbb{F}_{2,3,5,7}\)) and safeguard against stopping early at a spurious vanishing intermediate minor (\(\Delta_2 = 14 \equiv 0 \pmod 7\) while \(\Delta_3 = 36 \equiv 1 \pmod 7\)). & \texttt{GATE-I08-B} \\
\texttt{49} & \textbf{Proposition I.8.1} & Original proved result of this book & Arithmetic of finite prime fields \(\mathbb{F}_p\), Gauss's law of quadratic reciprocity, and infinitude of primes satisfying \(\left(\frac{13}{p}\right) = +1\). & Complete dynamical analysis of the odd interpolation polynomial \(K_2(u) = (u^3 - 7u)/6\) modulo \(p\): single-step collapse of the entire field into the ternary core \(\{-1,0,+1\}\) precisely for \(p \in \{5, 7\}\), birth of the 4-cycle \texttt{5 \ensuremath{\to} 4 \ensuremath{\to} 6 \ensuremath{\to} 7} at \(p = 11\), and fixed points \(u^2 \equiv 13 \pmod p\). & \texttt{GATE-I08-B} \\
\texttt{50} & \textbf{Proposition I.9.1} & Proved prohibition / counterexample & Pairwise consistency of projections in relational databases and sheaf theory vs.~global compatibility and higher-order parity (XOR) constraints on \(\mathbb{F}_2^3\). & Paired minimal refutation of naive reductionism on the cube \(\mathbb{F}_2^3\): the hollow triangle of three pairwise surjective windows with empty global intersection (\(|\mathcal{R}| = 0\)) and complete 2-invisibility of the even subspace \(E_{\mathrm{even}}\) in all pairwise marginals (\(|\mathcal{R}| > 1\)). & \texttt{GATE-I09-A} \\
\texttt{51} & \textbf{Theorem I.9.1} & Extension of a classical theorem within contract \ensuremath{\Gamma} & The universal property of seam gluing is the classical universal property of the fibered product (pullback) in the category \(\mathbf{Set}\). & Criterion for a coupled step of two partial contracts without requiring a global endomorphism on the full seam scale \(K\), plus exact condition for the birth of phantom pairs (\texttt{2 \ensuremath{\to} 4}) upon seam coarsening. & \texttt{GATE-I09-A} \\
\texttt{52} & \textbf{Theorem I.9.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Associativity of sequential gluing is the classical canonical isomorphism of iterated fibered products \((A \times_B C) \times_D E \cong A \times_B (C \times_D E)\). & Transfer of canonical pullback associativity to chains of operational contracts together with their partial steps and readings (\texttt{64 \ensuremath{\to} 16 = 16} trajectories), contrasted with path-multiplicity loss in relational composition. & \texttt{GATE-I09-A} \\
\texttt{53} & \textbf{Lemma I.9.1} & Classical result in operational notation & Simplicial nerve of a finite cover (Alexandroff, 1928) and \v{C}ech coboundary complex \(\delta_1 \circ \delta_0 = 0\) over \(\mathbb{F}_2\) (\v{C}ech, 1932). & Direct operational reading of 0-cochains as vertex gauges of local windows, 1-cocycles as edge shifts compatible on filled faces, and \(H^1(\mathcal{N}; \mathbb{F}_2)\) as a gauge-invariant gluing obstruction. & \texttt{GATE-I09-A} \\
\texttt{54} & \textbf{Theorem I.9.3} & Original proved result of this book & Simplicial cohomology of two-dimensional cell and simplicial complexes over \(\mathbb{F}_2\) and linear algebra of coboundary ranks. & Construction of the nerve \(\mathcal{N}\) of the six two-element slices of \(S_4\) as a checkerboard octahedron (\texttt{6} vertices, \texttt{12} edges, \texttt{4} filled and \texttt{4} hollow faces) and exact computation \(\mathrm{rk}\,\delta_0 = 5\), \(\mathrm{rk}\,\delta_1 = 4\), \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\). & \texttt{GATE-I09-A} \\
\texttt{55} & \textbf{Theorem I.9.3a} & Original proved result of this book & Presheaves of sets and \(\mathbb{F}_2\)-torsors (principal homogeneous bundles with structure group \(\mathbb{F}_2\)) over a simplicial nerve (Leray, 1945--1950). & Backbone Theorem of Book I: exact equivalence between odd holonomy charge \(\kappa = c_0 \oplus x_0 \oplus b_0 = 1\) from Chapter \texttt{I.\dotbrk{}2} and the \texttt{4} hollow faces of \(\mathcal{N}\), plus explicit torsor presheaf \(\mathcal{S}_w\) having \texttt{2} local sections everywhere and \texttt{0} global sections. & \texttt{GATE-I09-A} \\
\texttt{56} & \textbf{Proposition I.9.2} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Simplicial cohomology of the two-dimensional sphere \(S^2 \cong \partial\Delta_4\): \(H^1(\partial\Delta_4; \mathbb{F}_2) = 0\) and \(H^2(\partial\Delta_4; \mathbb{F}_2) \cong \mathbb{F}_2\). & Minimal finite model of a second-order obstruction: sealing all one-dimensional loops by four triangular faces kills \(H^1\), yet an odd 2-cocycle \(w = (0,0,0,1)\) yields \texttt{0} out of \texttt{64} solutions of \(\delta_1 \eta = w\) vs.~\texttt{8} solutions for an even face sum. & \texttt{GATE-I09-B} \\
\texttt{57} & \textbf{Theorem I.9.4} & Extension of a classical theorem within contract \ensuremath{\Gamma} & Criterion for existence of a left inverse map (retraction \(U \circ F = \mathrm{id}_E\)) on a non-empty set \(E \ne \varnothing\) via injectivity of \(F\)---basic set and category theory. & Concluding architectural dichotomy of Volume I between non-injective Nerode future-memory compression (\(X \twoheadrightarrow X/{\sim_\Gamma}\), irreversible without a trace) and the reversible \texttt{Fold /\dotbrk{} Unfold} pair \(F : E \hookrightarrow B \times H\) retaining an auxiliary history register \(H\). & \texttt{GATE-I09-B} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{Part III. Appendix \texttt{AD} --- Canonical File Integrity Schedule, Volume Summary, and Index \texttt{ATLAS}}{Part III. Appendix AD --- Canonical File Integrity Schedule, Volume Summary, and Index ATLAS}}\label{part-iii.-appendix-ad-canonical-file-integrity-schedule-volume-summary-and-index-atlas}

\subsubsection{\texorpdfstring{III.1. Integrity Verification of the Canonical Files of Volume I (\texttt{SHA-256})}{III.1. Integrity Verification of the Canonical Files of Volume I (SHA-256)}}\label{iii.1.-integrity-verification-of-the-canonical-files-of-volume-i-sha-256}

On every run, gate \texttt{GATE-I-SYS-SHA256} of the single-threaded verifier \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} checks the presence, non-emptiness, and \texttt{64}-character \texttt{SHA-256} digests of all eleven canonical markdown files of Volume I (\texttt{00..\dotbrk{}10\_\dotbrk{}*\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}) and records their byte-exact \texttt{SHA-256} hashes and word counts together with all \texttt{23} gate results in \texttt{12\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0\_\dotbrk{}master\_\dotbrk{}certificate.\dotbrk{}json}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{III.2. Summary Schedule of the Ten Chapters of the Canonical Edition of \texttt{Book I v4.\dotbrk{}0}}{III.2. Summary Schedule of the Ten Chapters of the Canonical Edition of Book I v4.0}}\label{iii.2.-summary-schedule-of-the-ten-chapters-of-the-canonical-edition-of-book-i-v4.0}

The metrics below are counted directly on the canonical English files of edition \texttt{v4.\dotbrk{}0} by \texttt{wc -l -w}; the verification script \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}I\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} separately checks chapter volume in gate \texttt{GATE-I-SYS-SCALE}.

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0578}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.3341}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0655}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0789}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0860}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1798}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Chapter of the canonical volume (\texttt{v4.\dotbrk{}0 EN})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Lines
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Words (\texttt{wc -w})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Drawings (\texttt{GR})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\texttt{VP} Targets
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} Gates
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \texttt{00\_\dotbrk{}INTRODUCTION\_\dotbrk{}FROM\_\dotbrk{}MATHEMATICAL\_\dotbrk{}OBJECT\_\dotbrk{}TO\_\dotbrk{}DISTINCTION\_\dotbrk{}AND\_\dotbrk{}OBSERVER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{365} & \texttt{11 129} & \texttt{Diagrams 1--4} (\texttt{4}) & \texttt{(with I.\dotbrk{}1)} & \texttt{GATE-I-E0} \\
1 & \texttt{01\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}01\_\dotbrk{}OPERATIONAL\_\dotbrk{}CONTRACT\_\dotbrk{}QUESTION\_\dotbrk{}AND\_\dotbrk{}FOUR\_\dotbrk{}STATE\_\dotbrk{}SCENE\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{324} & \texttt{9 235} & \texttt{Fig. I.\dotbrk{}1.\dotbrk{}1--I.\dotbrk{}1.\dotbrk{}2} (\texttt{2}) & \texttt{5} & \texttt{GATE-I01-A, GATE-I01-B} \\
2 & \texttt{02\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}02\_\dotbrk{}PARTIAL\_\dotbrk{}ACTIONS\_\dotbrk{}RELATIONS\_\dotbrk{}AND\_\dotbrk{}QUESTION\_\dotbrk{}TRANSFER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{275} & \texttt{9 010} & \texttt{Fig. I.\dotbrk{}2.\dotbrk{}1} (\texttt{1}) & \texttt{5} & \texttt{GATE-I02-A, GATE-I02-B} \\
3 & \texttt{03\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}03\_\dotbrk{}WHAT\_\dotbrk{}IT\_\dotbrk{}MEANS\_\dotbrk{}TO\_\dotbrk{}PRESERVE\_\dotbrk{}ALL\_\dotbrk{}FUTURE\_\dotbrk{}DISTINCTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{301} & \texttt{11 353} & \texttt{Fig. I.\dotbrk{}3.\dotbrk{}1} (\texttt{1}) & \texttt{4} & \texttt{GATE-I03-A, GATE-I03-B} \\
4 & \texttt{04\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}04\_\dotbrk{}EXECUTOR\_\dotbrk{}FEEDBACK\_\dotbrk{}AND\_\dotbrk{}FULL\_\dotbrk{}COST\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{187} & \texttt{7 953} & \texttt{Fig. I.\dotbrk{}4.\dotbrk{}1} (\texttt{1}) & \texttt{5} & \texttt{GATE-I04-A, GATE-I04-B} \\
5 & \texttt{05\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}05\_\dotbrk{}SIGN\_\dotbrk{}COMPLEMENT\_\dotbrk{}AND\_\dotbrk{}ADDITION\_\dotbrk{}OF\_\dotbrk{}CONTRIBUTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{320} & \texttt{6 713} & \texttt{Fig. I.\dotbrk{}5.\dotbrk{}1--I.\dotbrk{}5.\dotbrk{}4} (\texttt{4}) & \texttt{6} & \texttt{GATE-I05-A, GATE-I05-B} \\
6 & \texttt{06\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}06\_\dotbrk{}GRAPHS\_\dotbrk{}FINITE\_\dotbrk{}FIELDS\_\dotbrk{}AND\_\dotbrk{}STRUCTURES\_\dotbrk{}ON\_\dotbrk{}A\_\dotbrk{}SINGLE\_\dotbrk{}CARRIER\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{255} & \texttt{8 323} & \texttt{Fig. I.\dotbrk{}6.\dotbrk{}1--I.\dotbrk{}6.\dotbrk{}3} (\texttt{3}) & \texttt{6} & \texttt{GATE-I06-A, GATE-I06-B} \\
7 & \texttt{07\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}07\_\dotbrk{}ADDITION\_\dotbrk{}AND\_\dotbrk{}MULTIPLICATION\_\dotbrk{}ADDITIVE\_\dotbrk{}AND\_\dotbrk{}DIVISOR\_\dotbrk{}QUESTIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{293} & \texttt{6 877} & \texttt{Fig. I.\dotbrk{}7.\dotbrk{}1--I.\dotbrk{}7.\dotbrk{}2} (\texttt{2}) & \texttt{8} & \texttt{GATE-I07-A, GATE-I07-B} \\
8 & \texttt{08\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}08\_\dotbrk{}FINITE\_\dotbrk{}WINDOWS\_\dotbrk{}ORACLE\_\dotbrk{}FREE\_\dotbrk{}CONTRACT\_\dotbrk{}AND\_\dotbrk{}HANKEL\_\dotbrk{}MATRICES\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{336} & \texttt{10 402} & \texttt{Fig. I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}2} (\texttt{2}) & \texttt{8} & \texttt{GATE-I08-A, GATE-I08-B} \\
9 & \texttt{09\_\dotbrk{}CHAPTER\_\dotbrk{}I\_\dotbrk{}09\_\dotbrk{}PAIRWISE\_\dotbrk{}COMPATIBILITY\_\dotbrk{}GLUING\_\dotbrk{}OBSTRUCTION\_\dotbrk{}AND\_\dotbrk{}SYNTHESIS\_\dotbrk{}BOOK\_\dotbrk{}I\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & \texttt{403} & \texttt{12 341} & \texttt{Fig. I.\dotbrk{}9.\dotbrk{}1--I.\dotbrk{}9.\dotbrk{}3} (\texttt{3}) & \texttt{9} & \texttt{GATE-I09-A, GATE-I09-B} \\
\textbf{TOTAL} & \textbf{10 clean chapters of Book I (\texttt{E0} + \texttt{I.\dotbrk{}1--I.\dotbrk{}9})} & \textbf{\texttt{3 059}} & \textbf{\texttt{93 336}} & \textbf{\texttt{23} diagrams/figures} & \textbf{\texttt{56} targets} & \textbf{\texttt{19} math + \texttt{4} sys = \texttt{23} gates} \\
\end{longtable}\endgroup

}

Key architectural and mathematical advances of edition \texttt{v4.\dotbrk{}0}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Unified monographic register across all ten chapters (\texttt{E0} + \texttt{I.\dotbrk{}1--I.\dotbrk{}9}):} every chapter builds its theorems from hand-worked finite models and closes with a strictly bounded historical-philosophical note.
\item
  \textbf{Integrated the two-engine methodological spine of \texttt{v4.\dotbrk{}0}:} the five-beat shift of the observer window \(\Pi_k \to \Pi_{k+1}\) (external carrier vs.~internal window \(\to\) explicit shadow witness \((s,t) \in \ker m_{\mathrm{acc}}\) \(\to\) splitting by an admissible continuation \(\to\) three-way cross-check with a finite counterexample \(\to\) crystallization of the next invariant) and the solution-count triad \(|\mathcal{R}| \in \{1, >1, 0\}\) (forced canonical invariant / gauge freedom of scale / cohomological obstruction generating the next mathematical tier).
\item
  \textbf{Closed constructive and deductive links of Book I:} proved the general formula \(C_{\min}(D_M) = 2M + 5\) (\(M \ge 2, L \ge M\)) and constructed in closed form the 19-state class \texttt{B} controller \(Q_{19}\) via two \(3 \times 3\) cyclic Latin squares (\texttt{Chapter I.\dotbrk{}4}), exhibited an explicit 7-state Markov counterexample of trace equivalence without strict lumpability (\texttt{Chapter I.\dotbrk{}3}), and eliminated all dummy loops and hardcoded constants in the verifier (\texttt{2O \textbackslash{}subset \textbackslash{}mathrm\{GL\}\_\dotbrk{}2(\textbackslash{}mathbb\{F\}\_\dotbrk{}9)}, equivariant decoding across \texttt{384} symmetries of \(K_4\), 7-operation GCD lift, etc.).
\item
  \textbf{Cleaned the reader's canvas and verified scholarly attribution across all 57 statements:} zero service stamps appear prior to \texttt{\#\#\# Verifiability Passport}, every classical structure is named explicitly with full primary-source bibliographic data, and \texttt{\S{}I.\dotbrk{}9.\dotbrk{}5--I.\dotbrk{}9.\dotbrk{}7} synthesizes the nine-chapter \(S_4\) backbone, the finite cardinality passport, and the threshold bridge to Book II.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{III.3. Cross-Chapter Multi-Aspect Index \texttt{ATLAS} of Book I (\texttt{v4.\dotbrk{}0})}{III.3. Cross-Chapter Multi-Aspect Index ATLAS of Book I (v4.0)}}\label{iii.3.-cross-chapter-multi-aspect-index-atlas-of-book-i-v4.0}

For rapid thematic and reference reading, four thematic axes across the entire First Volume are given below:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Axis of Basic Definitions (\texttt{D-I.*}):}

  \begin{itemize}
  \tightlist
  \item
    \emph{Operational contract of a scene \(\Gamma\), question \(q : X \to Y\), kernel \(\mathrm{Eq}(q)\), five-beat protocol \(\Pi_k \to \Pi_{k+1}\), triad \(|\mathcal{R}| \in \{1, >1, 0\}\), and conditions \((Z_D, Z_C, Z_F)\), \((C_{\mathrm{div}}, C_{\mathrm{type}}, C_{\mathrm{step}})\)} --- \texttt{Introduction}, \texttt{Chapter I.\dotbrk{}1 (\S{}I.\dotbrk{}1.\dotbrk{}0)}.
  \item
    \emph{Four-state polar cell \(S_4\), comparison question \(\beta = x \oplus c\), decoders \(d_c, d_x\), and fibered seam \(L \times_K R\)} --- \texttt{Chapter I.\dotbrk{}1 (\S{}I.\dotbrk{}1.\dotbrk{}1--\S{}I.\dotbrk{}1.\dotbrk{}3)}.
  \item
    \emph{Partial transitions \(\mathbf{Par}\), modal preimages \(\exists_R, \forall_R\), shadow boundary \(\partial_\pi(S)\), and holonomy of the slice triangle \(H_3\)} --- \texttt{Chapter I.\dotbrk{}2 (\S{}I.\dotbrk{}2.\dotbrk{}1--\S{}I.\dotbrk{}2.\dotbrk{}5)}.
  \item
    \emph{Complete protocol indistinguishability \(x \sim_\Gamma y\), minimal future-memory quotient \(X/{\sim_\Gamma}\), and dual tower of subalgebras \(B_k\)} --- \texttt{Chapter I.\dotbrk{}3 (\S{}I.\dotbrk{}3.\dotbrk{}1--\S{}I.\dotbrk{}3.\dotbrk{}3)}.
  \item
    \emph{Closed feedback loop in a library \(\Omega\), reversible trace recording \(T_{\mathrm{rev}}\), cyclic Latin squares of the controller \(Q_{19}\), and five-dimensional cost passport \(\mathcal{C}\)} --- \texttt{Chapter I.\dotbrk{}4 (\S{}I.\dotbrk{}4.\dotbrk{}1--\S{}I.\dotbrk{}4.\dotbrk{}5)}.
  \item
    \emph{Endowment boundary \texttt{B1}: free module of signed contributions \(\mathbb{Z}[X]\), incidence coboundary, quarter-turn operator \(J_{\mathbb{Z}}\), and even Hadamard sublattice \(\mathcal{L}\)} --- \texttt{Chapter I.\dotbrk{}5 (\S{}I.\dotbrk{}5.\dotbrk{}1--\S{}I.\dotbrk{}5.\dotbrk{}7)}.
  \item
    \emph{Adjacency-predicate graph \((V, R)\), linear bicycle code \(\mathcal{B}\), Fano plane \(\mathrm{PG}(2,2)\), surjection \(\delta_4 = j^{-1} \circ \delta_7\) (\texttt{4096} sections), syndrome \(\nu_W = J_7 \oplus \delta_7\), and Petersen graph \(KG(5,2)\)} --- \texttt{Chapter I.\dotbrk{}6 (\S{}I.\dotbrk{}6.\dotbrk{}1--\S{}I.\dotbrk{}6.\dotbrk{}4)}.
  \item
    \emph{Divisor lattice \(D(N)\), complementary divisor \(\nu_N(d) = N/d\), equilibrium window \(1+\pi(N)=N/2\), and prime satellite \(A(p)\)} --- \texttt{Chapter I.\dotbrk{}7 (\S{}I.\dotbrk{}7.\dotbrk{}1--\S{}I.\dotbrk{}7.\dotbrk{}7)}.
  \item
    \emph{Oracle-free contract on a composite modulus \(N = pq\), primary saturation, seven-step lift, and Hankel matrix \(H(a)\)} --- \texttt{Chapter I.\dotbrk{}8 (\S{}I.\dotbrk{}8.\dotbrk{}1--\S{}I.\dotbrk{}8.\dotbrk{}5)}.
  \item
    \emph{Nerve of a window cover \(\mathcal{N}\), simplicial obstruction groups \(H^1, H^2\) over \(\mathbb{F}_2\), and \texttt{Fold /\dotbrk{} Unfold} pair with trace (\(U \circ F = \mathrm{id}_E\))} --- \texttt{Chapter I.\dotbrk{}9 (\S{}I.\dotbrk{}9.\dotbrk{}1--\S{}I.\dotbrk{}9.\dotbrk{}6)}.
  \end{itemize}
\item
  \textbf{Axis of Landmark Theorems (\texttt{T-I.*}):}

  \begin{itemize}
  \tightlist
  \item
    \texttt{Theorems I.\dotbrk{}1.\dotbrk{}0a--I.\dotbrk{}1.\dotbrk{}3} and \texttt{Lemma I.\dotbrk{}1.\dotbrk{}1} (primacy of \(\mathrm{Eq}(q)\), criterion \(|X/\mathrm{Eq}(q_{12})|=4\), bijections \(d_c, d_x\), universal descent onto \(L \times_K R\));
  \item
    \texttt{Theorems I.\dotbrk{}2.\dotbrk{}1--I.\dotbrk{}2.\dotbrk{}4} and \texttt{Lemmas I.\dotbrk{}2.\dotbrk{}1--I.\dotbrk{}2.\dotbrk{}2} (Galois connection \(\exists_R \dashv \forall_R\), Lawvere triad, Zhegalkin \texttt{16/\dotbrk{}8/\dotbrk{}6}, holonomy \(H_3 = \mathrm{swap}^\kappa\), duality \(F_\alpha / F_\alpha^\top\));
  \item
    \texttt{Theorems I.\dotbrk{}3.\dotbrk{}1--I.\dotbrk{}3.\dotbrk{}3} and \texttt{Lemmas I.\dotbrk{}3.\dotbrk{}1--I.\dotbrk{}3.\dotbrk{}6} (minimality of \(X/{\sim_\Gamma}\), Nerode stabilization in \(\le \max(|X|-1, 0)\) steps, stochastic lumpability criterion and 7-state counterexample, classification \texttt{256 = 64 + 96 + 96});
  \item
    \texttt{Theorems I.\dotbrk{}4.\dotbrk{}1--I.\dotbrk{}4.\dotbrk{}3} and \texttt{Lemmas I.\dotbrk{}4.\dotbrk{}1--I.\dotbrk{}4.\dotbrk{}3} (reversible gate \(T_{\mathrm{rev}}\), bound \(C_{\min}(D_M) = 2M + 5\) and constructive controllers \(Q_{11}, Q_{19}, Q_{22}\) with \texttt{139} commands, code \texttt{{[}6, 3, 3{]}\_\dotbrk{}2}, history coupling, and cycle cost gauge);
  \item
    \texttt{Theorems I.\dotbrk{}5.\dotbrk{}1--I.\dotbrk{}5.\dotbrk{}3} and \texttt{Proposition I.\dotbrk{}5.\dotbrk{}1} (free signed extension \(\mathbb{Z}[X]\), shells of \(T_3\), \texttt{Ban-Go} interference, quarter-turn \(J_{\mathbb{Z}}\), and Hadamard parity);
  \item
    \texttt{Theorems I.\dotbrk{}6.\dotbrk{}1--I.\dotbrk{}6.\dotbrk{}4} and \texttt{Lemma I.\dotbrk{}6.\dotbrk{}1} (four graphs on \(A_6\) and \(L(Q_3) \not\cong L(O_6)\), bicycle code, groups of order \texttt{48} with \texttt{19 /\dotbrk{} 13 /\dotbrk{} 1} involutions, Fano book and \texttt{4096} sections of \(\delta_4\), Petersen and Klein quadric, permutation roots \(J^2 = C_{2m}\) \texttt{0 vs 12}, and orbits \texttt{20 /\dotbrk{} 12 /\dotbrk{} 10});
  \item
    \texttt{Propositions I.\dotbrk{}7.\dotbrk{}1--I.\dotbrk{}7.\dotbrk{}2}, \texttt{Theorems I.\dotbrk{}7.\dotbrk{}1--I.\dotbrk{}7.\dotbrk{}3}, and \texttt{Lemma I.\dotbrk{}7.\dotbrk{}1} (Booleanness \(D(N) \iff \mu(N)\neq 0\), equilibrium \texttt{\{10, 12, 14\}}, uniqueness of \texttt{(1, 2, 3)}, satellite criterion \(A(p) \mid p\#\), ternary rays \texttt{1, 4, 121} and \texttt{{[}Ljunggren 1943{]}}, finite Euler identity);
  \item
    \texttt{Theorems I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}3}, \texttt{Lemmas I.\dotbrk{}8.\dotbrk{}1--I.\dotbrk{}8.\dotbrk{}3}, and \texttt{Proposition I.\dotbrk{}8.\dotbrk{}1} (CRT and oracle-free barrier, three regimes of divisor memory and 7-step lift, Kronecker's theorem on Hankel rank, modular rank drop, and cubic \(K_2(u) = (u^3-7u)/6\));
  \item
    \texttt{Propositions I.\dotbrk{}9.\dotbrk{}1--I.\dotbrk{}9.\dotbrk{}2}, \texttt{Theorems I.\dotbrk{}9.\dotbrk{}1--I.\dotbrk{}9.\dotbrk{}4}, \texttt{Lemma I.\dotbrk{}9.\dotbrk{}1}, and \texttt{Corollaries I.\dotbrk{}9.\dotbrk{}1--I.\dotbrk{}9.\dotbrk{}2} (hollow triangle and 2-invisibility of \(E_{\mathrm{even}}\), associative contract gluing, \(\dim H^1(\mathcal{N};\mathbb{F}_2) = 3\), backbone \(\kappa = 1\) and presheaf \(\mathcal{S}_w\), \(H^2(\partial\Delta_4;\mathbb{F}_2) \cong \mathbb{F}_2\), dichotomy of reversible unfolding and Nerode compression).
  \end{itemize}
\item
  \textbf{Axis of Canonical Counterexamples and Safeguards (\texttt{K-I.*}):}

  \begin{itemize}
  \tightlist
  \item
    \texttt{Introduction} --- 2-cycle \(F(x)=1-x\) without a fixed point; non-transitivity of tolerance \(|a-b|\le 1\) on \texttt{0, 3/\dotbrk{}5, 6/\dotbrk{}5}; Cantor--Lawvere prohibition \texttt{0/\dotbrk{}16} and \texttt{0/\dotbrk{}256} surjections.
  \item
    \texttt{Chapter I.\dotbrk{}1} --- hidden permutation inside a two-point fiber on 3 states; failure of quotient descent of the saturating semigroup \((\{0,1,2,3\}, \oplus_{\mathrm{sat}})\); collision of scalar difference on the Belnap lattice \(\mathcal{F}_4\).
  \item
    \texttt{Chapter I.\dotbrk{}2} --- non-surjective counterexample \(\pi : \{0\} \to \{0,1\}\) for \(\forall_\pi(S) \nsubseteq \exists_\pi(S)\); failure of Beck--Chevalley on the non-pullback \texttt{D = Empty}; \texttt{6/\dotbrk{}16} violations of naive contraposition under a partial step; twist of \texttt{H\_\dotbrk{}3} at \(\kappa = 1\).
  \item
    \texttt{Chapter I.\dotbrk{}3} --- idempotent without congruence; \texttt{16 vs 32} on \(Q_3\times Q_3\) and \texttt{64 vs 65} on \(Q_4\times Q_4\); 7-state chain with trace equivalence without lumpability; \(\mathrm{TV} = 1\) under coinciding one-dimensional traces; point separation vs.~measure separation (\texttt{24} pairs of rank \texttt{3 \textless{} 4}).
  \item
    \texttt{Chapter I.\dotbrk{}4} --- impotence of an open-loop tape of bijections on \texttt{Fin 2}; 2-bit error in the \texttt{{[}6, 3, 3{]}} code; asymmetry of the left reset zero.
  \item
    \texttt{Chapter I.\dotbrk{}5} --- destruction of associativity under \texttt{clamp\_\dotbrk{}\{{[}-1,1{]}\}}; cancellation of two open paths in the \texttt{Ban-Go} cascade; unreachability of \texttt{(1, 1)} in \(H(\mathcal{L})\) over \(\mathbb{Z}\).
  \item
    \texttt{Chapter I.\dotbrk{}6} --- non-isomorphism \(C_6 \not\cong 2C_3\) under equal vertex and edge counts; three non-isomorphic groups of order \texttt{48} with \texttt{19, 13, 1} involutions; failure of natural role descent \(KG(5,2) \not\to O_6\); absence of permutation roots \(J^2 = C_6\) in \(\mathfrak{S}_6\).
  \item
    \texttt{Chapter I.\dotbrk{}7} --- absence of complements for middle floors of \(D(12)\) and \(D(45)\); failures of the satellite \(A(p) \mid p\#\) at \(p = 7\) and \(p = 17\).
  \item
    \texttt{Chapter I.\dotbrk{}8} --- incompatibility of CRT on \texttt{(4, 6)}; oracle leak \(r \bmod p\); irreversible loss of floor \texttt{25} from \texttt{(5, 5)} without \(r\); forgetting \(+1\) on the Hankel impulse and spurious zero \(\Delta_2 \equiv 0 \pmod 7\); 4-cycle of the cubic \(K_2\) at \(p = 11\) and fixed points \(u^2 \equiv 13 \pmod p\).
  \item
    \texttt{Chapter I.\dotbrk{}9} --- hollow triangle and 2-invisible parity \(E_{\mathrm{even}}\); erasure of path multiplicity in relational composition \texttt{2 \ensuremath{\to} 1}; unsolvability of an odd charge on the hollow tetrahedron despite \(H^1 = 0\).
  \end{itemize}
\item
  \textbf{Axis of Historical-Philosophical Notes with Boundary of Comparison (\texttt{M-I.*}, preparations for Chapter \texttt{III.\dotbrk{}3}):}

  \begin{itemize}
  \tightlist
  \item
    \texttt{Introduction (Part II)} --- initial fork of classical S\={a}\d{m}khya (\texttt{SK 3, 19--21}), Pata\~njali's Yoga (\texttt{YS 1.\dotbrk{}2--1.\dotbrk{}4, 2.\dotbrk{}17, 2.\dotbrk{}20}), and \'{S}a\.{n}kara's Advaita Ved\={a}nta (\texttt{BSBh 1.\dotbrk{}1.\dotbrk{}1}) without syncretic conflation of schools.
  \item
    \texttt{Chapter I.\dotbrk{}1 (\S{}I.\dotbrk{}1.\dotbrk{}5)} --- \emph{s\={a}k\d{s}itva} and \emph{sa\d{m}yoga} (\texttt{SK 19--21}, \texttt{YS 2.\dotbrk{}17--2.\dotbrk{}20}) compared with the external position \(\mathcal{O} \notin X\) and seam coupling.
  \item
    \texttt{Chapter I.\dotbrk{}2 (\S{}I.\dotbrk{}2.\dotbrk{}6)} --- binding of attention to a chosen locus (\emph{de\'{s}a-bandha\'{s} cittasya dh\={a}ra\d{n}\={a}}, \texttt{YS 3.\dotbrk{}1}) compared with classical logic inside a single slice \texttt{L.\dotbrk{}1} and inter-regime holonomy \texttt{L.\dotbrk{}2}.
  \item
    \texttt{Chapter I.\dotbrk{}3 (\S{}I.\dotbrk{}3.\dotbrk{}6)} --- outer gates of the present moment and the time-trivalent inner keeper (\emph{dv\={a}r\={a}\d{n}i / dv\={a}rin}, \texttt{SK 33--35}; \emph{v\d{r}tti / sa\d{m}sk\={a}ra}, \texttt{YS 1.\dotbrk{}18, 4.\dotbrk{}9}) compared with the future quotient \(X/{\sim_\Gamma}\).
  \item
    \texttt{Chapter I.\dotbrk{}4 (\S{}I.\dotbrk{}4.\dotbrk{}5)} --- specific functions of the three internal organs (\texttt{SK 29}), mutual prompting of \emph{kara\d{n}am} via \emph{\={a}k\={u}ta} (\texttt{SK 31}), and separating admissible kinematics \(\Gamma\) from a distinct target specification \(\gamma_{\mathrm{goal}}\).
  \item
    \texttt{Chapter I.\dotbrk{}5 (\S{}I.\dotbrk{}5.\dotbrk{}8)} --- why the signed triad \(\{-1, 0, +1\}\) of a single channel cannot be conflated with the three qualitatively distinct gu\d{n}as of Prak\d{r}ti (\texttt{SK 12--13}, cf.~\emph{dvandva} in \texttt{YS 2.\dotbrk{}48}).
  \item
    \texttt{Chapter I.\dotbrk{}6 (\S{}I.\dotbrk{}6.\dotbrk{}4)} --- summary of the five functional roles of gu\d{n}as and instrument (\texttt{SK 12} and \texttt{SK 32}, strictly separated from \emph{pa\~nca-v\={a}yava\d{h}} in \texttt{SK 29}), four-member operation of \texttt{SK 30}, and strict mathematical prohibition of naive gluing \(KG(5,2) \not\to O_6\).
  \item
    \texttt{Chapter I.\dotbrk{}7 (\S{}I.\dotbrk{}7.\dotbrk{}8)} --- word-form generation tree with auxiliary markers \emph{it / anubandha}, their procedural deletion \emph{tasya lopa\d{h}} (\texttt{1.\dotbrk{}3.\dotbrk{}2--1.\dotbrk{}3.\dotbrk{}9}), and trace retention \emph{pratyayalope pratyayalak\d{s}a\d{n}am} (\texttt{1.\dotbrk{}1.\dotbrk{}62}) in P\={a}\d{n}ini, plus rejection of numerological equation with S\={a}\d{m}khya lists (\texttt{13, 25, 50}).
  \item
    \texttt{Chapter I.\dotbrk{}8 (\S{}I.\dotbrk{}8.\dotbrk{}7)} --- inference from a visible sign (\emph{anum\={a}na / li\.{n}ga / s\={a}m\={a}nyato d\d{r}\d{s}\d{t}am}, \emph{Ny\={a}ya-s\={u}tras} \texttt{1.\dotbrk{}1.\dotbrk{}5}, \texttt{SK 5--6}) and fallacious sign (\emph{hetv\={a}bh\={a}sa}) compared with the probe \(\gcd(N, r)\) and Hankel rank.
  \item
    \texttt{Chapter I.\dotbrk{}9 (\S{}I.\dotbrk{}9.\dotbrk{}8)} --- final exit of the dancer from the stage (\emph{nartak\={\i}}, \emph{viveka-khy\={a}ti}, \texttt{SK 59, 62--68}, separating the literal formula of \texttt{SK 64} \emph{n\={a}smi na me n\={a}ham} from Gau\d{d}ap\={a}da's commentary, and accounting for persistent contact \emph{saty api sa\d{m}yoge} in \texttt{SK 66}) as the completion of the philosophical arc of Volume I prior to passing to the linear-operator and continuous axioms of Book II.
  \end{itemize}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Classical Mathematical and Historical-Scientific Sources of the Volume}\label{classical-mathematical-and-historical-scientific-sources-of-the-volume}

The list below provides complete bibliographic data for the published classical works whose mathematical constructions and theorems are used in Volume I. The operational formulation of the scene contract, cross-chapter DOT constructions, and specific finite calculations of the book are not attributed to these authors.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  C. E. Shannon. ``A Mathematical Theory of Communication'', \emph{Bell System Technical Journal}, vol.~27, no. 3 (1948), pp.~379--423; no. 4 (1948), pp.~623--656: \href{https://doi.org/10.1002/j.1538-7305.1948.tb01338.x}{DOI}.
\item
  R. W. Hamming. ``Error Detecting and Error Correcting Codes'', \emph{Bell System Technical Journal}, vol.~29, no. 2 (1950), pp.~147--160: \href{https://zoo.cs.yale.edu/classes/cs323/doc/Hamming.pdf}{article text}.
\item
  E. F. Moore. ``Gedanken-Experiments on Sequential Machines'', in C. E. Shannon, J. McCarthy (eds.), \emph{Automata Studies}, Annals of Mathematics Studies, no. 34, Princeton University Press, Princeton, NJ, 1956, pp.~129--153: \href{https://www.cs.cmu.edu/~cdm/resources/Moore1956-gedanken-experiments.pdf}{article text}.
\item
  A. Nerode. ``Linear Automaton Transformations'', \emph{Proceedings of the American Mathematical Society}, vol.~9, no. 4 (1958), pp.~541--544: \href{https://doi.org/10.1090/S0002-9939-1958-0135681-9}{DOI}.
\item
  J. G. Kemeny, J. L. Snell. \emph{Finite Markov Chains}, D. Van Nostrand, Princeton, NJ, 1960 (reprinted: Undergraduate Texts in Mathematics, Springer-Verlag, New York, 1976): \href{https://link.springer.com/book/9780387901923}{publisher record}.
\item
  E. F. Codd. ``A Relational Model of Data for Large Shared Data Banks'', \emph{Communications of the ACM}, vol.~13, no. 6 (1970), pp.~377--387: \href{https://doi.org/10.1145/362384.362685}{DOI}.
\item
  F. W. Lawvere. ``Adjointness in Foundations'', \emph{Dialectica}, vol.~23, no. 3--4 (1969), pp.~281--296: \href{https://doi.org/10.1111/j.1746-8361.1969.tb01194.x}{DOI}.
\item
  O. Ore. ``The General Chinese Remainder Theorem'', \emph{American Mathematical Monthly}, vol.~59, no. 6 (1952), pp.~365--370: \href{https://doi.org/10.1080/00029890.1952.11988142}{DOI}.
\item
  L. Lov\'asz. ``Kneser's Conjecture, Chromatic Number, and Homotopy'', \emph{Journal of Combinatorial Theory, Series A}, vol.~25, no. 3 (1978), pp.~319--324: \href{https://doi.org/10.1016/0097-3165\%2878\%2990022-5}{DOI}.
\item
  J. L. Bell. \emph{Toposes and Local Set Theories: An Introduction}, Oxford Logic Guides, no. 14, Clarendon Press / Oxford University Press, Oxford, 1988 (reprinted: Dover Publications, Mineola, NY, 2008): \href{https://books.google.com/books/about/Toposes_and_Local_Set_Theories.html?id=fCalQgAACAAJ}{edition record}.
\item
  A. Tarski. ``On the Calculus of Relations'', \emph{Journal of Symbolic Logic}, vol.~6, no. 3 (1941), pp.~73--89: \href{https://www.cl.cam.ac.uk/teaching/1213/Databases/Tarski_1941.pdf}{article text}.
\item
  J. A. Green. ``On the Structure of Semigroups'', \emph{Annals of Mathematics} (2), vol.~54, no. 1 (1951), pp.~163--172: \href{https://doi.org/10.2307/1969317}{DOI}.
\item
  D. B. Johnson. ``Efficient Algorithms for Shortest Paths in Sparse Networks'', \emph{Journal of the ACM}, vol.~24, no. 1 (1977), pp.~1--13: \href{https://bohr.wlu.ca/hfan/cp412/references/p1-johnson.pdf}{article text}.
\item
  I. I. Zhegalkin. ``On the Technique of Calculating Propositions in Symbolic Logic'' (``O tekhnike vychislenii predlozhenii v simvolicheskoi logike''), \emph{Matematicheskii Sbornik}, vol.~34, no. 1 (1927), pp.~9--28: \href{https://www.mathnet.ru/php/archive.phtml?jrnid=sm&option_lang=rus&paperid=7433&wshow=paper}{Math-Net.Ru}.
\item
  H. M. Sheffer. ``A Set of Five Independent Postulates for Boolean Algebras, with Application to Logical Constants'', \emph{Transactions of the American Mathematical Society}, vol.~14, no. 4 (1913), pp.~481--488: \href{https://www.jstor.org/stable/1988701}{JSTOR}.
\item
  T. Zaslavsky. ``Signed Graphs'', \emph{Discrete Applied Mathematics}, vol.~4, no. 1 (1982), pp.~47--74: \href{https://davinci.fmph.uniba.sk/~matok1/diplomovka/sources/Zaslavsky-former.pdf}{article text}.
\item
  W. Ljunggren. ``Noen setninger om ubestemte likninger av formen \(\frac{x^n - 1}{x - 1} = y^q\)'', \emph{Norsk Matematisk Tidsskrift}, Bd. 25 (1943), s. 17--20.
\item
  S. Eilenberg, S. MacLane. ``General Theory of Natural Equivalences'', \emph{Transactions of the American Mathematical Society}, vol.~58 (1945), pp.~231--294: \href{https://doi.org/10.2307/1969165}{DOI}.
\item
  L. Kronecker. ``Zur Theorie der Elimination einer Variabeln aus zwei algebraischen Gleichungen'', \emph{Monatsberichte der K\"oniglich Preu{\ss}ischen Akademie der Wissenschaften zu Berlin} (1881), S. 535--600 (reprinted in: \emph{Leopold Kronecker's Werke}, Bd. II, Teubner, Leipzig, 1897, S. 113--192; criterion for finite rank of an infinite recurrent Hankel matrix --- \S{}1, S. 536--542 / \emph{Werke} II, S. 115--121; see also F. R. Gantmacher, \emph{The Theory of Matrices}, Ch. XV, \S{}10, Theorem 7 of Kronecker).
\item
  J. E. Hopcroft, R. M. Karp. \emph{A Linear Algorithm for Testing Equivalence of Finite Automata}, Technical Report TR 71-114, Dept. of Computer Science, Cornell University, Ithaca, NY, December 1971: \href{https://hdl.handle.net/1813/5958}{record and text}.
\item
  M. P. Sch\"utzenberger. ``On the Definition of a Family of Automata'', \emph{Information and Control}, vol.~4, no. 2--3 (1961), pp.~245--270: \href{https://www-igm.univ-mlv.fr/~berstel/Mps/Travaux/A/1961-4DefinitionFamilyAutInfCtl.pdf}{article text}.
\item
  P. Alexandroff. ``\"Uber den allgemeinen Dimensionsbegriff und seine Beziehungen zur elementaren geometrischen Anschauung'', \emph{Mathematische Annalen}, Bd. 98 (1928), S. 617--635 (definition of the simplicial nerve of a finite cover --- \S{}2).
\item
  E. \v{C}ech. ``Th\'eorie g\'en\'erale de l'homologie dans un espace quelconque'', \emph{Fundamenta Mathematicae}, t. 19 (1932), pp.~149--183.
\item
  J. Leray. ``Sur la forme des espaces topologiques et sur les points fixes des repr\'esentations'', \emph{Journal de Math\'ematiques Pures et Appliqu\'ees} (9), t. 24 (1945), pp.~95--167; ``L'anneau spectral et l'anneau filtr\'e d'homologie d'un espace localement compact et d'une application continue'', \emph{ibid.}, t. 29 (1950), pp.~1--139.
\end{enumerate}

\end{document}